\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[german,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{paracol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Friedrich Schottky, Papers on Conformal Mapping, Schottky Groups and Abelian Functions, 1877–1906. AI-transcribed German and AI-translated English},
pdfsubject={Five papers by Friedrich Schottky (1877–1904) and his remark of 1906 on paper 5. They concern conformal mapping, groups of linear transformations, Abelian functions of four variables and Picard’s theorem. AI-transcribed German with an AI translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Friedrich Schottky},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Schottky-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Schottky}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Schottky}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsLine}{{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}}
\def\ps@contents{\let\@mkboth\@gobbletwo\let\@oddhead\@empty\let\@evenhead\@empty\def\@oddfoot{\ContentsLine}\let\@evenfoot\@oddfoot}
\newcommand{\ContentsFoot}{}
\newcommand{\PlacePrint}[6]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[14mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3#6}{\ifcsname Vol@#2\endcsname{\scriptsize\csname Vol@#2\endcsname}\,\fi#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NF@place}[3]{\AtKey{\Here-f-#1-#2#3}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}{#3}}}\X}
\newcommand{\NFolio}[2]{\NF@place{#1}{#2}{}}
\newcommand{\NFolioR}[2]{\leavevmode\NF@place{#1}{#2}{r}}
\makeatother
\input{book}
\UnitName{or}{1}{1\enspace Conforme Abbildung}
\UnitName{or}{2}{2\enspace Eine specielle Function}
\UnitName{or}{3}{3\enspace Abelsche Functionen von vier Variabeln}
\UnitName{or}{4}{4\enspace Functionen vierten Ranges}
\UnitName{or}{5}{5\enspace Der Picard’sche Satz}
\UnitName{or}{5a}{5a\enspace Bemerkung zum Picard’schen Satz}
\UnitName{en}{1}{1\enspace Conformal mapping}
\UnitName{en}{2}{2\enspace A special function}
\UnitName{en}{3}{3\enspace Abelian functions of four variables}
\UnitName{en}{4}{4\enspace Functions of rank four}
\UnitName{en}{5}{5\enspace Picard’s theorem}
\UnitName{en}{5a}{5a\enspace Remark on Picard’s theorem}

\begin{document}
\makeatletter\@ifpackagewith{babel}{german}{\shorthandoff{"}}{}\makeatother
\Drop{cover}{0}{Friedrich Schottky}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1877 to 1906}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Friedrich Schottky}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Papers on Conformal Mapping, Schottky Groups and Abelian Functions\par}
\vskip 3.5mm
\noindent{\large\color{Ink}Five papers and a remark of 1906\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large Reflect a domain across one of its boundary circles and then across another. Which functions come back unchanged? Schottky follows these functions from the plane to an algebraic curve. In two later papers he looks for the relation that distinguishes the theta functions of a curve of genus four, and in the last one he proves Picard's theorem by inequalities.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 8pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{or-1}{Original text, AI-transcribed}{German}
\ReadingChoice{en-1}{English translation}{AI translation of the papers and the remark}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents}\par\smallskip
\Go{en-1}{Conformal mapping}\par\smallskip
\Go{en-2}{The group of circles}\par\smallskip
\Go{en-3}{Four variables}\par\smallskip
\Go{en-5}{Picard's theorem}\par\smallskip
\Go{en-5a}{The remark of 1906}\par
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}
\Series{TO CONSULT}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same paper in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\pagestyle{contents}\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers in the order of the years}
\THead
\URow{1}{1}{Ueber die conforme Abbildung mehrfach zusammenhängender ebener Flächen}{On the Conformal Mapping of Multiply Connected Plane Surfaces}{\emph{J.\ reine angew.\ Math.} 83 (1877), pp.~300--351. See \href{https://www.numdam.org/item/AFST_1902_2_4__45_0.pdf}{R.~Le Vavasseur (1902)}, French exposition in part, through \S\,8, examples I and II.}
\URow{2}{2}{Ueber eine specielle Function, welche bei einer bestimmten linearen Transformation ihres Arguments unverändert bleibt}{On a Special Function That Remains Unchanged under a Particular Linear Transformation of Its Argument}{\emph{J.\ reine angew.\ Math.} 101 (1887), pp.~227--272. See \href{https://archive.org/details/abelstheoremalli00bake/page/343/mode/1up}{H.~F.~Baker (1897), ch.~XII}, English account.}
\URow{3}{3}{Zur Theorie der Abelschen Functionen von vier Variabeln}{On the Theory of Abelian Functions of Four Variables}{\emph{J.\ reine angew.\ Math.} 102 (1888), pp.~304--352}
\URow{4}{4}{Ueber specielle Abelsche Functionen vierten Ranges}{On Special Abelian Functions of the Fourth Rank}{\emph{J.\ reine angew.\ Math.} 103 (1888), pp.~185--203}
\URow{5}{5}{Über den Picard'schen Satz und die Borel'schen Ungleichungen}{On Picard's Theorem and Borel's Inequalities}{\emph{Sitzungsber.\ Preuss.\ Akad.\ Wiss.} (1904), pp.~1244--1262}
\URow{5a}{5a}{Bemerkung zu meiner Mittheilung: Über den Picardschen Satz und die Borel'schen Ungleichungen}{A Remark on My Communication: On Picard's Theorem and Borel's Inequalities}{\emph{Sitzungsber.\ Preuss.\ Akad.\ Wiss.} (1906), pp.~32--36. Supplement to no.~5.}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Schottky-or-1,level=0]{AI-transcribed original text}
% Five papers by Friedrich Schottky (1877–1904) and his remark of 1906 on paper 5. AI-transcribed German.
% Claude Opus 5.6 and Claude Sonnet 5.6 at effort low. Comparison of differences by Claude Opus 5.6 at effort medium.
% CC0 1.0 applies only to the project’s own contributions.
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Conforme Abbildung (1877)}
\Source{\emph{J.\ reine angew.\ Math.} 83 (1877), pp.~300--351. See \href{https://www.numdam.org/item/AFST_1902_2_4__45_0.pdf}{R.~Le Vavasseur (1902)}, French exposition in part, through \S\,8, examples I and II.}
\PaperTitle{\NFolio{SC77}{300}Ueber die conforme Abbildung mehrfach zusammenhängender ebener Flächen.}
\Center{(Von Herrn \emph{F. Schottky}.)}
In einer Ebene, deren Punkte durch die Werthe einer complexen Variablen \(x=\xi+i\eta\) bestimmt sind, sei eine geschlossene sich nicht selbst schneidende Linie \(L\) gezogen. Den von dieser Linie umschlossenen einfach zusammenhängenden Bereich bezeichnen wir mit \(A\). Durch eine Transformation der Variablen: \(x'=f(x)\) lässt sich diese Fläche auf eine andere Ebene \(x'\) conform abbilden, und zwar so, dass die Grenze des Abbildes \(A'\) eine beliebig vorgeschriebene einfache geschlossene Linie der Ebene \(x'\) wird. Die Abbildung wird eine völlig bestimmte, wenn man je einen Punkt im Innern und je einen Punkt auf den Grenzen beider Flächen einander zuordnet; diese Punkte aber kann man willkürlich wählen.

Wir nehmen für \(A'\) einen bestimmten Bereich der Ebene \(x'\), nämlich die positive Halbebene; die Grenze von \(A'\) ist dann die reelle Linie. In diesem Falle nimmt der eben angeführte Satz folgende Form an: Es lässt sich eine Function \(x'=f(x)\) bestimmen, welche im Innern des Bereichs \(A\) alle complexen Werthe der positiven Halbebene, und zwar jeden einmal annimmt. Diese Function ist vollständig bestimmt, wenn wir einen Punkt im Innern von \(A\) angeben, in welchem \(f(x)=i\), und einen zweiten auf der Grenze, in welchem \(f(x)=0\) sein soll. Es möge hier kurz angegeben werden, in welcher Weise man zu dieser Function durch einen allgemeinen, von Herrn \emph{Schwarz} bewiesenen Satz gelangt\Fn{Ueber die Integration der partiellen Differentialgleichung \(\frac{\partial^{2}u}{\partial x^{2}}+\frac{\partial^{2}u}{\partial y^{2}}=0\) unter vorgeschriebenen Grenz- und Unstetigkeitsbedingungen. Von Herrn \emph{H. A. Schwarz}. Aus dem Monatsberichte der Königl. Akademie der Wissenschaften zu Berlin vom October 1870.}. Dieser Satz lautet:

Ist \(A\) ein einfach oder mehrfach zusammenhängender Bereich von endlicher Ausdehnung, und wird für alle Punkte der Begrenzung desselben eindeutig eine endliche, stetig veränderliche Grösse \(z\) definirt, so giebt es eine und nur eine im Innern von \(A\) mit ihren sämmtlichen Differentialquotienten \NFolio{SC77}{301}endliche, stetige und eindeutige Function \(u\), welche der Differentialgleichung \(\frac{\partial^{2}u}{\partial\xi^{2}}+\frac{\partial^{2}u}{\partial\eta^{2}}=0\) genügt, und deren Werth an der Begrenzung von \(A\) mit dem von \(z\) übereinstimmt\Fn{Herr \emph{Schwarz} hat zwei Beweise dieses Satzes angegeben, von denen der eine sich auf eine Fläche bezieht, die einfach oder mehrfach zusammenhängend sein kann, deren Grenze aber aus einer endlichen Anzahl von Theilen analytischer Linien zusammengesetzt ist, der zweite auf ein einfach zusammenhängendes Gebiet, dessen Grenze dieser Bedingung nicht unterworfen ist, aber überall convex gekrümmt ist. Mit Hülfe dieses letzteren Resultats lässt sich durch das alternirende Verfahren, dessen Herr \emph{Schwarz} sich bedient, der allgemeine Satz in der angegebenen Form beweisen.}.

Von diesem Satze lässt sich, zunächst für das einfach zusammenhängende Gebiet \(A\), folgende Anwendung machen:

Es sei \(p(x)\) eine rationale Function von \(x\) mit willkürlichen reellen oder complexen Coefficienten, die nur der Bedingung unterworfen ist, dass keine der Stellen, wofür sie unendlich wird, auf der Linie \(L\) liegt. Dann folgt aus dem angeführten Theorem, dass eine Function \(F(x)\) existirt, deren imaginärer Theil an der Grenze von \(A\) mit dem imaginären Theile von \(p(x)\) übereinstimmt, und die im Innern dieses Bereichs überall den Charakter einer ganzen rationalen Function besitzt. Hieraus ergiebt sich die Existenz einer Function \(K(x)=p(x)-F(x)\), welche sich im Innern von \(A\) verhält wie die rationale \(p(x)\) und an der Linie \(L\) reelle Werthe annimmt.

Durch diese beiden Bedingungen ist zugleich \(K(x)\) bis auf eine additive reelle Constante völlig bestimmt. Wird \(p(x)\) an keiner Stelle des Bereichs unendlich, so ist \(K(x)\) eine reelle Constante. Ferner: Bildet man aus mehreren Functionen dieser Art einen rationalen Ausdruck mit reellen Coefficienten, so wird durch diesen gleichfalls eine Function derselben Art dargestellt.

Wir bilden nun zwei besondere Functionen \(K(x)\), indem wir einmal \(p(x)=\frac{1}{x-a}\) setzen (wo \(x=a\) einen Punkt im Innern des Bereichs bedeuten soll), das andere Mal \(p(x)=\frac{i}{x-a}\). Dann lassen sich diese beiden Functionen in der Nähe des Punktes \(x=a\) in folgender Weise entwickeln:
\[\begin{aligned} u&=\frac{1}{x-a}+u_{0}+u_{1}(x-a)+\text{etc.}, \\ v&=\frac{i}{x-a}+v_{0}+v_{1}(x-a)+\text{etc.} \end{aligned}\]

Es lässt sich zuerst beweisen, dass alle Functionen \(K(x)\) sich rational und reell durch \(u\) und \(v\) darstellen lassen. Aber \(u\) und \(v\) selbst \NFolio{SC77}{302}sind durch eine quadratische Gleichung verbunden. Setzt man \(u_{0}+v_{0}i=g+hi\), wo \(g\) und \(h\) reelle Grössen bedeuten sollen, so ergiebt sich aus den beiden Entwickelungen von \(u\) und \(v\), dass der Ausdruck
\[(u-g)^{2}+(v-h)^{2}\]
an der Stelle \(x=a\) nicht unendlich wird. Er hat also überall im Innern und an der Grenze einen endlichen Werth und ist reell an der Grenze; er muss daher einer Constanten gleich sein, die wir, da sie jedenfalls positiv ist, durch \(R^{2}\) bezeichnen. Es ist also
\[(u-g)^{2}+(v-h)^{2}=R^{2}.\]

Setzen wir nun \(t=\frac{v-h+R}{u-g}\), so lassen sich \(u\) und \(v\) und daher auch alle übrigen Functionen \(K(x)\) rational und reell durch \(t\) ausdrücken. Weiter kann bewiesen werden: \(t\) nimmt im Innern von \(A\) nur solche complexen Werthe an, deren zweite Coordinate positiv ist (im Punkte \(x=a\) ist \(t=i\)); und zwar jeden derselben einmal. Alles dies gilt noch wenn wir \(t\) ersetzen durch eine lineare Function mit reellen Coefficienten: \(\tau=\frac{\alpha+\beta t}{\gamma+\delta t}\). Nur müssen die Coefficienten der Ungleichheit \(\beta\gamma-\alpha\delta>0\) genügen, damit für \(t=i\) auch die zweite Coordinate von \(\tau\) positiv wird. Man kann \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) so bestimmen, dass im Punkte \(x=a\) wieder \(\tau=i\) wird; dann ist \(\tau=\frac{t-\varkappa}{1+\varkappa t}\), und über \(\varkappa\) wiederum so verfügen, dass \(\tau\) an einer vorgeschriebenen Stelle der Grenze verschwindet. --- Die Untersuchung der Beziehungen, welche zwischen den Functionen \(K(x)\) besteht\Sic{1}, führt also hier zur Kenntniss der Bedingungen, unter denen die conforme Abbildung des Bereichs in die Halbebene möglich ist.

\Head{\SecKey{1-s1}§. 1.}
Es möge zunächst wieder von der unendlichen Ebene der complexen Grösse \(x=\xi+\eta i\) durch eine einfache geschlossene Linie \(L_{0}\) ein endlicher Bereich abgesondert werden; in diesem sollen noch \(n-1\) andere Linien \(L_{1}\), \(L_{2}\), \(\ldots\) \(L_{n-1}\) von derselben Beschaffenheit, deren jede ein besonderes Gebiet einschliesst, gezogen sein. Dann entsteht ein \(n\)-fach zusammenhängender Theil der Ebene, der nach aussen durch \(L_{0}\), nach innen durch \(L_{1}L_{2}\ldots L_{n-1}\) begrenzt ist. Diesen bezeichnen wir mit \(A\).

Wir bilden jetzt folgenden Ausdruck:
\[p(x)=R(x)+iC_{1}\log R_{1}(x)+iC_{2}\log R_{2}(x)+\text{ etc.}\] \NFolio{SC77}{303}\(C_{1}\), \(C_{2}\) etc. sollen reelle Constanten, \(R(x)\), \(R_{1}(x)\) etc. rationale Functionen von \(x\) mit willkürlichen reellen oder complexen Coefficienten bedeuten, die nur so beschränkt werden müssen, dass \(p(x)\) an keiner Stelle der Begrenzung von \(A\) unendlich wird. Zerlegen wir dann \(p(x)\) in seinen reellen und imaginären Theil:
\[p(\xi+i\eta)=p_{1}(\xi,\eta)+ip_{2}(\xi,\eta),\]
so ist \(p_{2}(\xi,\eta)\) eine eindeutige Function, welche an jeder Stelle der Begrenzung einen bestimmten endlichen Werth besitzt. Ausserdem nehmen wir ein System von \(n\) willkürlichen reellen Constanten an:
\[c_{0}, \quad c_{1}, \quad \ldots, \quad c_{n-1},\]
und bestimmen eine Grösse \(z\) für alle Punkte der Begrenzung durch die Bedingungen: es soll \(z=c_{0}+p_{2}(\xi,\eta)\) auf der Linie \(L_{0}\) sein, \(=c_{1}+p_{2}(\xi,\eta)\) auf \(L_{1}\), und s. f.; endlich \(z=c_{n-1}+p_{2}(\xi,\eta)\) auf der Linie \(L_{n-1}\). Dann genügt \(z\) allen Bedingungen des in der Einleitung ausgesprochenen allgemeinen Theorems. Es giebt also eine Function \(\varphi(\xi,\eta)\), welche der Differentialgleichung \(\frac{\partial^{2}\varphi}{\partial\xi^{2}}+\frac{\partial^{2}\varphi}{\partial\eta^{2}}=0\) genügt, im Innern der Fläche \(A\) überall endlich und regulär ist, und an dem Rande derselben der eben definirten Grösse \(z\) gleich wird.

Aus der Differentialgleichung folgt, dass
\[\frac{\partial\varphi}{\partial\eta}d\xi-\frac{\partial\varphi}{\partial\xi}d\eta\]
das vollständige Differential einer neuen Function \(\psi(\xi,\eta)\) ist. Diese braucht nicht eindeutig zu sein; aber da ihre Differentialquotienten es sind, so kann sie sich auf einem geschlossenen Wege im Innern des Gebietes \(A\) nur um eine Periode vermehren. Eine solche wird durch das über diesen Weg auszudehnende Integral
\[\int\left(\frac{\partial\varphi}{\partial\eta}d\xi-\frac{\partial\varphi}{\partial\xi}d\eta\right)=2\omega\]
ausgedrückt. Wir wählen \(n-1\) bestimmte Periodenwege \(L_{1}'\), \(L_{2}'\), \(\ldots\), \(L_{n-1}'\). Die Linie \(L_{\nu}'\) soll so gezogen sein, dass sie von den Grenzlinien \(L_{1}\), \(L_{2}\), \(\ldots\), \(L_{n-1}\) nur \(L_{\nu}\) umschliesst, die übrigen aber ausschliesst. Die auf diesem Integrationswege gewonnene Periode \(2\omega_{\nu}\) ist dann unabhängig von der speziellen Form desselben. Denn es sei \(L_{\nu}''\) eine zweite Linie, von der \(L_{\nu}'\) in derselben Weise umschlossen wird, wie \(L_{\nu}\) von \(L_{\nu}'\); dann ist das Doppelintegral
\[\int\left(\frac{\partial^{2}\varphi}{\partial\xi^{2}}+\frac{\partial^{2}\varphi}{\partial\eta^{2}}\right)d\xi d\eta,\] \NFolio{SC77}{304}ausgedehnt über den von \(L_{\nu}'\) und \(L_{\nu}''\) begrenzten Bereich, gleich
\[\int\left(\frac{\partial\varphi}{\partial\eta}d\xi-\frac{\partial\varphi}{\partial\xi}d\eta\right),\]
wenn wir dieses Integral über die beiden Grenzlinien \(L_{\nu}'\) und \(L_{\nu}''\) erstrecken. Nun ist das erstere Integral offenbar gleich Null; wir erhalten also:
\[2\omega_{\nu}-2\overline{\omega}_{\nu}=0.\]
\(\psi(\xi,\eta)\) besitzt also die Perioden \(2\omega_{1}\), \(2\omega_{2}\), \(\ldots\) \(2\omega_{n-1}\), und da jeder Integrationsweg sich aus Wegen der angegebenen Art zusammensetzen lässt, so lässt sich jede Periode von \(\psi\) in der Form darstellen:
\[2\omega=2m_{1}\omega_{1}+2m_{2}\omega_{2}+\cdots+2m_{n-1}\omega_{n-1},\]
wo \(m_{1}\), \(m_{2}\), \(\ldots\), \(m_{n-1}\) positive oder negative ganze Zahlen bedeuten.

Wir bilden jetzt aus \(\varphi\) und \(\psi\) die complexe Function:
\[f=\psi+i\varphi.\]
Das Differential dieser Function ist
\[\begin{aligned} df&=\frac{\partial\varphi}{\partial\eta}d\xi-\frac{\partial\varphi}{\partial\xi}d\eta+i\left(\frac{\partial\varphi}{\partial\xi}d\xi+\frac{\partial\varphi}{\partial\eta}d\eta\right) \\ &=\left(\frac{\partial\varphi}{\partial\eta}+i\frac{\partial\varphi}{\partial\xi}\right)(d\xi+id\eta). \end{aligned}\]
Hieraus geht hervor, dass \(f\) eine Function \emph{einer} complexen Variablen \(x=\xi+i\eta\) ist:
\[\psi(\xi,\eta)+i\varphi(\xi,\eta)=f(x).\]

Die sämmtlichen Differentialquotienten von \(f\) sind im Innern des Gebietes endliche, stetige und eindeutige Functionen. Ist daher \(x=x_{0}\) ein Punkt im Innern von \(A\), so lässt sich \(f\) nach ganzen positiven Potenzen von \(x-x_{0}\) in eine convergente Reihe entwickeln.

Bildet man jetzt die Differenz
\[p(x)-f(x)=F(x),\]
so erhält man eine Function von folgenden Eigenschaften: \(F(x)\) verhält sich im Innern von \(A\) wie die willkürlich gegebene logarithmisch-rationale \(p(x)\) (d. h. die Differenz beider hat überall den Charakter einer ganzen Function). Zweitens: Der Werth ihres imaginären Theiles ist auf jeder der \(n\) Grenzlinien ein constanter, der willkürlich angenommen werden kann. Drittens: Die Perioden von \(F(x)\) sind sämmtlich reell und setzen sich ganzzahlig zusammen aus denen von \(p(x)\) und den \(n-1\) von \(f(x)\). Es bleibt noch zu erörtern, in welcher Weise sich \(F(x)\) in der Nähe eines Punktes \NFolio{SC77}{305}\(x=x_{0}\) der Grenze darstellen lässt. Es sei \(\lambda\) eine Strecke der Grenze \(L_{\nu}\), auf welcher der Punkt \(x_{0}\) liegt; wir verbinden die Endpunkte derselben durch eine Linie \(\mu\). Dadurch entsteht ein einfach zusammenhängender Bereich \(\alpha\), der in der Nähe des Punktes \(x_{0}\) mit \(A\) zusammenfällt. Diesen bilden wir ab durch eine Transformation \(t=\varphi(x)\) auf die positive Halbebene, und zwar so, dass dem Punkte \(x_{0}\) der Nullpunkt entspricht. Durch diese Transformation verwandelt sich \(F(x)+c_{\nu}i\) in eine Function \(f(t)\), welche reell ist für alle reellen Werthe von \(t\), die innerhalb einer bestimmten Entfernung vom Nullpunkt liegen und den Charakter einer ganzen Function besitzt für alle Punkte in der Nähe des Nullpunktes, die auf der positiven Seite der reellen Linie liegen. Nun kann man für die negative Halbebene eine zweite Function \(g(t)\) definiren, die an jedem Punkte den conjugirten Werth besitzt zu demjenigen, welchen \(f(t)\) an dem entsprechenden Punkte der positiven Halbebene hat. Dann stimmen \(f(t)\) und \(g(t)\) an der reellen Linie in ihren Werthen überein; folglich ist \(g(t)\) als die analytische Fortsetzung von \(f(t)\) zu betrachten. Daraus aber geht hervor, dass \(f(t)\) nach ganzen positiven Potenzen von \(t\) entwickelt werden kann; und da diese Function für reelle Werthe von \(t\) selbst reell ist, so müssen die Coefficienten dieser Entwickelung selbst reelle Grössen sein. Es lässt sich also \(F(x)\) durch die Grösse \(t\) in der Nähe des Punktes \(x_{0}\) in folgender Weise darstellen:
\[F(x)=-c_{\nu}i+F_{0}+F_{1}t+F_{2}t^{2}+\text{ etc.},\]
wo \(F_{0}\), \(F_{1}\), \(F_{2}\) etc. reelle Coefficienten bedeuten.

\Head{\SecKey{1-s2}§. 2.}
Wir betrachten zunächst eine speciellere Gattung der im vorigen Paragraphen definirten Functionen, indem wir erstens festsetzen, dass die Constanten \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) \(c_{n-1}\) sämmtlich gleich Null sein sollen, und zweitens für \(p(x)\) eine rationale Function \(R(x)\) nehmen. Die Functionen, welche wir dann erhalten und die wir mit \(H(x)\) bezeichnen, besitzen im Innern von \(A\) überall den Charakter rationaler Functionen und nehmen an der Grenze desselben reelle Werthe an.

Ein Aggregat aus mehreren \(H\)-Functionen
\[H=c_{1}H_{1}+c_{2}H_{2}+c_{3}H_{3}+\text{etc.},\]
wo \(c_{1}\), \(c_{2}\), \(c_{3}\) etc. reelle Constanten bedeuten, ist natürlich wieder eine Function derselben Art, und wenn sich auf einem Periodenwege die einzelnen \NFolio{SC77}{306}\(H_{1}\), \(H_{2}\), \(H_{3}\) etc. um \(2\omega_{1}\), \(2\omega_{2}\), \(2\omega_{3}\) verändern, so ist
\[2c_{1}\omega_{1}+2c_{2}\omega_{2}+2c_{3}\omega_{3}+\cdots\]
die zu diesem Wege gehörige Periode von \(H\). Die Coefficienten \(c_{1}\), \(c_{2}\) u. s. f. kann man so bestimmen, dass alle \(n-1\) Perioden verschwinden. Daraus geht hervor, dass es unter den Functionen \(H(x)\) solche giebt, die im Innern des Gebiets den Charakter \emph{eindeutiger} rationaler Functionen haben. Diese bezeichnen wir durch \(K(x)\). Wird aus mehreren dieser Functionen ein ganzer rationaler Ausdruck mit reellen Coefficienten gebildet, so stellt dieser wiederum eine Function der Gattung \(K(x)\) dar.

Ferner: Jede Function \(H(x)\) oder \(K(x)\), welche an keiner Stelle unendlich wird, ist nothwendig eine reelle Constante.

Es sei jetzt \(x=a\) ein Punkt im Innern von \(A\) und \(p(x)\) eine rationale Function, die nur an der Stelle \(x=a\) unendlich wird. Wir denken uns diese dargestellt in der Form
\[p(x)=C+\frac{C_{1}}{x-a}+\frac{C_{2}}{(x-a)^{2}}+\cdots+\frac{C_{m}}{(x-a)^{m}}.\]
Jetzt soll eine aus zwei \(H\)-Functionen complex zusammengesetzte Function \(\mathfrak{H}(x)=H(x)+iH'(x)\) aufgestellt werden, welche sich im Innern des Gebietes \(A\) verhält wie \(p(x)\), während die ihr conjugirte \(\overline{\mathfrak{H}}(x)=H(x)-iH'(x)\) an jeder Stelle dieses Bereichs einen endlichen Werth behält. Damit diese Bedingungen erfüllt seien, ist nothwendig und hinreichend, dass sich \(H(x)\) im Gebiete \(A\) verhalte wie \(\frac{1}{2}p(x)\), \(H'(x)\) wie \(\frac{-i}{2}p(x)\). Die Function \(\mathfrak{H}(x)\) ist also bis auf eine additive Constante völlig bestimmt.

Setzen wir \(p(x)=\frac{1}{(x-a)^{\mu}}\), so erhalten wir eine specielle \(\mathfrak{H}\)-Function \(\mathfrak{H}_{\mu}(x)\); und es ist klar, dass sich die allgemeine durch diese in folgender Weise ausdrücken lässt:
\[\mathfrak{H}(x)=\text{const.}+C_{1}\mathfrak{H}_{1}(x)+C_{2}\mathfrak{H}_{2}(x)+\cdots+C_{m}\mathfrak{H}_{m}(x).\]

Wir nehmen aber mit diesem System von Functionen noch eine Veränderung vor. Fasst man irgend eine derselben, \(\mathfrak{H}_{\mu}(x)\), in's Auge, so ist entweder möglich, dass man zu \(\mathfrak{H}_{\mu}(x)\) ein Aggregat niederer Ordnung
\[c_{1}\mathfrak{H}_{\mu-1}(x)+c_{2}\mathfrak{H}_{\mu-2}(x)+\cdots+c_{\mu-1}\mathfrak{H}_{1}(x)\]
in der Weise hinzufügen kann, dass die Summe eine eindeutige Function \(\mathfrak{K}_{\mu}(x)\) wird. Dazu ist nur nöthig, dass, wenn wir die Perioden von \(\mathfrak{H}_{\mu}(x)\) durch \(2\omega_{1}^{(\mu)}\), \(2\omega_{2}^{(\mu)}\), \(\ldots\) \(2\omega_{n-1}^{(\mu)}\) bezeichnen, das System linearer Gleichungen
\[2\omega_{h}^{(\mu)}+2c_{1}\omega_{h}^{(\mu-1)}+2c_{2}\omega_{h}^{(\mu-2)}+\cdots+2c_{\mu-1}\omega_{h}^{(1)}=0, \quad (h=1,2,3,\ldots n-1)\] \NFolio{SC77}{307}eine Auflösung zulässt. In diesem Falle ersetzen wir \(\mathfrak{H}_{\mu}(x)\) durch \(\mathfrak{K}_{\mu}(x)\). Oder es giebt keine eindeutige durch \(\mathfrak{H}_{1}\), \(\mathfrak{H}_{2}\), \(\ldots\) \(\mathfrak{H}_{\mu}\) linear darstellbare Function, die von der \(\mu^{\text{ten}}\) Ordnung unendlich wird; dann behalten wir \(\mathfrak{H}_{\mu}(x)\) bei.

Demnach zerfällt die Reihe der Indices \(\mu\) in zwei Gruppen. \(\alpha\), \(\beta\), \(\gamma\ldots\) seien, in steigender Aufeinanderfolge, die Indices derjenigen \(\mathfrak{H}_{\mu}\), die wir durch die eindeutigen \(\mathfrak{K}_{\mu}\) ersetzen konnten; \(k_{1}\), \(k_{2}\), \(k_{3}\ldots\) seien die übrigen. Die Anzahl \(\varrho\) der Glieder dieser letzteren Gruppe ist endlich und kleiner oder gleich \(n-1\). Denn angenommen, dass es \(n\) Zahlen \(k_{1}\), \(k_{2}\), \(\ldots\) \(k_{n}\) gäbe, so wäre es nicht möglich, ein System von Null verschiedener Coefficienten \(c\) so zu wählen, dass
\[c_{1}\mathfrak{H}_{k_{1}}+c_{2}\mathfrak{H}_{k_{2}}+\cdots+c_{n}\mathfrak{H}_{k_{n}}\]
eine eindeutige Function wird. Daraus würde folgen, dass das Gleichungssystem
\[2c_{1}\omega_{h}^{(k_{1})}+2c_{2}\omega_{h}^{(k_{2})}+\cdots+2c_{n}\omega_{h}^{(k_{n})}=0, \quad (h=1,2,\ldots n-1)\]
eine Auflösung nicht zulässt. Nun ist aber ein solches System immer lösbar; daher sieht man, dass die Annahme falsch ist. Es ist also \(\varrho\leqq n-1\). (Wir werden später beweisen, dass nur das untere Zeichen gilt).

Es ist nun möglich jede Function \(\mathfrak{H}(x)\) in folgender Weise darzustellen:
\[\mathfrak{H}(x)=C_{1}\mathfrak{H}_{k_{1}}(x)+C_{2}\mathfrak{H}_{k_{2}}(x)+\cdots+C_{\varrho}\mathfrak{H}_{k_{\varrho}}(x)+A\mathfrak{K}_{\alpha}(x)+B\mathfrak{K}_{\beta}(x)+\text{etc.}+\text{const.}\]

Das Aggregat
\[C_{1}\mathfrak{H}_{k_{1}}(x)+C_{2}\mathfrak{H}_{k_{2}}(x)+\cdots+C_{\varrho}\mathfrak{H}_{k_{\varrho}}(x)\]
kann für sich nie eine eindeutige Function darstellen. Ist daher \(\mathfrak{H}(x)\) eindeutig, so müssen alle \(\varrho\) Coefficienten \(C_{1}\), \(C_{2}\), \(\ldots\) \(C_{\varrho}\) verschwinden. In diesem Falle müssen auch die beiden Functionen \(H(x)\) und \(H'(x)\), aus denen \(\mathfrak{H}(x)\) zusammengesetzt ist, der Gattung \((K)\) angehören. Denn angenommen, es verändere sich auf einem Periodenwege \(H(x)\) um \(2\omega\), \(H'(x)\) um \(2\omega'\), so ändert sich \(\mathfrak{H}(x)\) um die Periode \(2\omega+2\omega'i\). Soll diese Periode verschwinden, so muss sowohl \(\omega\) als \(\omega'=0\) sein. Wir haben also den Satz:

Alle Functionen \(\mathfrak{K}(x)=K(x)+iK'(x)\), welche nur an der Stelle \(x=a\) unendlich werden, während ihre conjugirte \(\overline{\mathfrak{K}}(x)=K(x)-iK'(x)\) auch an dieser Stelle endlich bleibt, lassen sich in der Form darstellen:
\[\mathfrak{K}(x)=\text{const.}+A\mathfrak{K}_{\alpha}(x)+B\mathfrak{K}_{\beta}(x)+C\mathfrak{K}_{\gamma}(x)+\text{etc.}\]

\Head{\SecKey{1-s3}§. 3.}
Wir bezeichnen \(\mathfrak{K}_{a}\Sic{2}(x)\), diejenige Function \(\mathfrak{K}(x)\), welche an der Stelle \(x=a\) von der niedrigsten Ordnung unendlich wird, mit \(u\). Es sei ferner \NFolio{SC77}{308}\(\mu\) irgend eine Zahl der Reihe \(\alpha\), \(\beta\), \(\gamma\ldots\) Dann können wir setzen:
\[\mu=m\alpha+\mu',\]
wo \(\mu'\) entweder \(=0\) oder die kleinste in dieser Reihe enthaltene Zahl sein soll, welche \(\equiv\mu \mon{\alpha}\) ist. Alsdann ist \(u^{m}\mathfrak{K}_{\mu'}(x)\) eine der Functionen \(\mathfrak{K}(x)\), und da sie im Punkte \(x=a\) von der \(\mu^{\text{ten}}\) Ordnung unendlich wird, lässt sie sich darstellen in der Form
\[u^{m}\mathfrak{K}_{\mu'}(x)=\mathfrak{K}_{\mu}(x)+\cdots+B\mathfrak{K}_{\beta}(x)+A\mathfrak{K}_{\alpha}+\text{const.}\]
Daraus geht hervor, dass in der Reihe \(\mathfrak{K}_{\alpha}(x)\), \(\mathfrak{K}_{\beta}(x)\), \(\mathfrak{K}_{\gamma}(x)\) etc. \(\mathfrak{K}_{\mu}(x)\) ersetzt werden kann durch \(u^{m}\mathfrak{K}_{\mu'}(x)\). Führen wir das durch für alle Zahlen der Reihe \(\alpha\), \(\beta\), \(\gamma\ldots\), so bekommen wir ausser \(\mu'=0\), \(\alpha-1\) verschiedene Werthe von \(\mu'\). Die zu diesen Indices gehörigen Functionen \(\mathfrak{K}_{\mu'}\) bezeichnen wir der Reihe nach durch \(u_{1}\), \(u_{2}\), \(\ldots\) \(u_{\alpha-1}\) und setzen \(u_{0}=1\); jede Function \(\mathfrak{K}_{\mu}(x)\) hat dann die Form \(u^{m}u_{h}(h=0,\penalty300 1,\penalty300 2,\penalty300 \ldots\alpha-1)\); daraus folgt, dass die allgemeine Function \(\mathfrak{K}(x)\) sich in dieser Weise darstellen lässt:
\[\mathfrak{K}(x)=\sum_{h=0}^{\alpha-1}G_{h}(u)u_{h},\]
wo \(G_{0}\), \(G_{1}\), \(\ldots\) \(G_{\alpha-1}\) ganze Functionen von \(u\) bezeichnen. Nun gehört aber jede Potenz einer \(\mathfrak{K}\)-Function wiederum derselben Gattung an. Es sei \(\alpha'\) die kleinste unter den Zahlen \(\alpha\), \(\beta\), \(\gamma\) etc., welche relativ prim zu \(\alpha\) ist, und es sei \(v=\mathfrak{K}_{\alpha'}(x)\); dann ist \(v\) und jede Potenz dieser Grösse eine lineare Function von \(u_{0}\), \(u_{1}\), \(\ldots\) \(u_{\alpha-1}\):
\[\begin{aligned} v&=\sum G_{h}^{(1)}(u)u_{h}, \\ v^{2}&=\sum G_{h}^{(2)}(u)u_{h}, \\ \hdotsfor{2} \\ v^{\alpha-1}&=\sum G_{h}^{(\alpha-1)}(u)u_{h}. \end{aligned}\]
Diese Gleichungen lassen sich nach \(u_{1}\), \(u_{2}\), \(\ldots\) \(u_{\alpha-1}\) auflösen (\(u_{0}\) ist gleich Eins). Denn wenn dies nicht der Fall wäre, so müsste schon zwischen den Grössen \(v\), \(v^{2}\), \(\ldots\) \(v^{\alpha-1}\) eine lineare Gleichung bestehen, deren Coefficienten rationale Functionen von \(u\) sind. Dies ist nicht möglich. Denn die Functionen \(u\) und \(v\) lassen sich in der Nähe der Stelle \(x=a\) folgendermassen entwickeln:
\[\begin{aligned} u&=\frac{1}{(x-a)^{\alpha}}+\frac{u_{\alpha-1}}{(x-a)^{\alpha-1}}+\frac{u_{\alpha-2}}{(x-a)^{\alpha-2}}+\text{etc.} \\ v&=\frac{1}{(x-a)^{\alpha'}}+\frac{v_{\alpha'-1}}{(x-a)^{\alpha'-1}}+\text{etc.} \end{aligned}\]
Diese Reihen, in die Gleichung \(G(u,v)=0\) eingesetzt, müssen dieselbe identisch befriedigen. Nun ergeben sich aber aus den beiden Entwickelungen \NFolio{SC77}{309}von \(u\) und \(v\) zu einem unendlich grossen Werthe von \(u\), \(\alpha\) verschiedene unendlich grosse Werthe von \(v\). Die Gleichung \(G(u,v)=0\) muss daher in Bezug auf \(v\) mindestens vom Grade \(\alpha\) sein. Daraus geht hervor, dass sich die Grössen \(u_{1}\), \(u_{2}\), \(\ldots\) \(u_{\alpha-1}\) in folgender Weise durch \(u\) und \(v\) ausdrücken lassen
\[u_{h}=R_{h}+R_{h}'.v+R_{h}^{(2)}.v^{2}+\cdots+R_{h}^{(\alpha-1)}.v^{\alpha-1},\]
wo \(R_{h}\), \(R_{h}'\) u. s. w. rationale Functionen von \(u\) sind. Da nun die allgemeine Function \(\mathfrak{K}\) schon auf die Form \(\sum G_{h}(u)u_{h}\) gebracht worden war, so ergiebt sich jetzt: \emph{Jede Function \(\mathfrak{K}(x)\) lässt sich rational durch \(u\) und \(v\) darstellen, und zwar in der Form:}
\[\mathfrak{K}(x)=R(u)+R'(u)v+\cdots+R^{(\alpha-1)}(u)v^{\alpha-1}.\]
\(v^{\alpha}\) ist aber selbst eine solche Function; daher folgt: \emph{\(u\) und \(v\) sind durch eine algebraische Gleichung \(G(u,v)=0\) verbunden, die in Bezug auf \(v\) vom Grade \(\alpha\) ist.}

\Head{\SecKey{1-s4}§. 4.}
Wir beweisen jetzt, dass jede eindeutige Function \(K(x)\), die im Innern von \(A\) sich verhält wie eine rationale Function, und an der Begrenzung endliche reelle Werthe hat, sich rational durch \(u\) und \(v\) ausdrücken lässt.

Es seien
\[x_{1}, \quad x_{2}, \quad x_{3}, \quad \ldots \quad x_{m}\]
die Stellen, an denen \(K(x)\) unendlich wird, und
\[\alpha_{1}, \quad \alpha_{2}, \quad \alpha_{3}, \quad \ldots \quad \alpha_{m}\]
die zugehörigen Ordnungszahlen.

Die Function \(u'=K_{\alpha}(x)-iK_{\alpha}'(x)\), die zu unserem \(u=K_{\alpha}(x)+iK_{\alpha}'(x)\) conjugirt ist, hat an jeder Stelle des Gebietes einen endlichen Werth. Die Werthe von \(u'\) an den Stellen \(x_{1}\), \(x_{2}\), \(\ldots\) \(x_{m}\) mögen mit \(g_{1}'\), \(g_{2}'\), \(\ldots\) \(g_{m}'\) bezeichnet werden; bildet man dann den Ausdruck
\[P'=(u'-g_{1}')^{\alpha_{1}}(u'-g_{2}')^{\alpha_{2}}\ldots(u'-g_{m}')^{\alpha_{m}},\]
so wird das Product \(K(x).P'\) an keiner Stelle des Gebietes \(A\) mehr unendlich. Dieses Product ist aber rational zusammengesetzt aus \(K(x)\), \(K_{\alpha}(x)\) und \(K_{\alpha}'(x)\); man kann es daher in zwei \(K\)-Functionen zerlegen
\[K(x)P'=K_{1}(x)-iK_{2}(x).\]
Hiervon erhält man den conjugirten Ausdruck, indem man \(u'\) in \(u\) verwandelt \NFolio{SC77}{310}und die Grössen \(g_{1}'\), \(g_{2}'\), \(\ldots\) \(g_{m}'\) durch ihre conjugirten Werthe \(g_{1}\), \(g_{2}\), \(\ldots\) \(g_{m}\) ersetzt. Bezeichnet man also mit \(P\) das Product
\[P=(u-g_{1})^{\alpha_{1}}(u-g_{2})^{\alpha_{2}}\ldots(u-g_{m})^{\alpha_{m}},\]
so ist \(K(x)P\) eine Function \(K_{1}(x)+iK_{2}(x)\), deren conjugirte an keiner Stelle des Gebietes \(A\) unendlich wird.

Es seien ferner \(h_{1}\), \(h_{2}\), \(\ldots\) \(h_{m}\) die Werthe der Function \(u\) an den Punkten \(x_{1}\), \(x_{2}\), \(\ldots\) \(x_{m}\); dann bilden wir das Product
\[Q=(u-h_{1})^{\alpha_{1}}(u-h_{2})^{\alpha_{2}}\ldots(u-h_{m})^{\alpha_{m}}.\]
(Wenn der Punkt \(a\) sich unter den singulären befindet, fällt in dem Ausdruck \(Q\) der auf diesen Punkt bezügliche Factor fort.) Dann ist \(K(x).P.Q\) eine Function, welche nur an der Stelle \(x=a\) unendlich wird, und welche ausserdem die Eigenschaft besitzt, dass ihre conjugirte an jedem Punkte des Gebietes \(A\) einen endlichen Werth besitzt. Eine solche aber ist rational durch \(u\) und \(v\) ausdrückbar, wie im vorigen Paragraphen bewiesen wurde. Es ist daher \(K(x).P.Q\) und folglich auch \(K(x)\) selbst eine rationale Function von \(u\) und \(v\), und somit ist der aufgestellte Satz bewiesen.

\(u\) und \(v\) sind aber Grössen, die an der Grenze nicht reelle Werthe annehmen und daher nicht zu der Klasse der Grössen \(K\) gehören, obgleich sie aus solchen rational zusammengesetzt sind. Wir wollen sie deshalb ersetzen durch zwei \(K\)-Functionen \(p\) und \(q\). Damit nun jede Function dieser Gattung rational durch \(p\) und \(q\) ausdrückbar sei, ist nur nothwendig, dass wir \(p\) und \(q\) in der Weise wählen, dass \(u\) und \(v\) rationale Functionen von \(p\) und \(q\) werden. Wir setzen \(u=u_{1}+iu_{2}\), \(v=v_{1}+iv_{2}\), wo \(u_{1}\), \(v_{1}\), \(u_{2}\), \(v_{2}\) \(K\)-Functionen sind. Wir können deshalb \(u_{2}\), \(v_{1}\), \(v_{2}\) auffassen als algebraische Functionen von \(u_{1}\). Setzen wir dann \(u_{1}=p\), \(\lambda u_{2}+\mu v_{1}+\nu v_{2}=q\), wo \(\lambda\), \(\mu\), \(\nu\) reelle Constanten bedeuten sollen, so ist aus der Algebra bekannt, dass sich \(u_{2}\), \(v_{1}\), \(v_{2}\) rational durch \(p\) und \(q\) ausdrücken lassen, falls den Grössen \(\lambda\), \(\mu\), \(\nu\) nicht bestimmte singuläre Werthe beigelegt werden. Wir können also \(p\) und \(q\) so wählen, dass \(u_{1}+iu_{2}\), \(v_{1}+iv_{2}\) rationale Functionen dieser Grössen werden: \(u=R(p,q)\), \(v=R'(p,q)\). \(p\) und \(q\) sind dann ebenfalls durch eine Gleichung \(\mathfrak{G}(p,q)=0\) verbunden, die wir aus \(G(u,v)=0\) erhalten, wenn wir diese Ausdrücke in die letztere Gleichung einsetzen. Die Gleichung \(\mathfrak{G}(p,q)=0\) muss aber reell sein in ihren Coefficienten; denn da die Functionen \(p\) und \(q\) an jedem Punkte der Begrenzung reelle Werthe haben, so giebt es unendlich viele reelle Werthepaare \((p,q)\). Nach dieser Transformation lässt sich der obige Satz folgendermassen aussprechen:

\NFolio{SC77}{311}Alle Functionen der Gattung \(K\) sind mit einander durch algebraische Gleichungen mit reellen Coefficienten verbunden. Aus denselben lassen sich zwei besondere \(p\) und \(q\) in der Weise auswählen, dass jede Function \(K(x)\) eine rationale Function von \(p\) und \(q\) wird, und zwar mit reellen Coefficienten. Letzteres ist unmittelbar klar. Denn wäre \(K(x)=R_{1}(p,q)+iR_{2}(p,q)\), so müsste \(R_{2}(p,q)\), als Function von \(x\) betrachtet, an jedem Punkte der Grenze verschwinden; es müsste also \(R_{2}(p,q)\) für unendlich viele Werthepaare \((p,q)\) den Werth Null haben. Daraus folgt, dass \(R_{2}(p,q)\) identisch Null sein muss.

Es fragt sich jetzt, in welcher Weise die im Anfang definirten allgemeinsten Functionen \(F(x)\) durch \(p\) und \(q\) dargestellt werden können.

Es sei \(F(x)\) irgend eine derselben. Da \(F(x)\) im Innern von \(A\) der Definition zufolge überall den Charakter eines Logarithmus oder einer rationalen Function besitzt und nur periodisch vielwerthig sein kann, so hat die Ableitung \(\frac{dF(x)}{dx}\) überall den Charakter einer eindeutigen rationalen Function. Dasselbe gilt von \(\frac{dp}{dx}=\frac{dK(x)}{dx}\), also auch von dem Quotienten \(\frac{F'(x)}{K'(x)}=\frac{dF}{dp}\).

Betrachten wir jetzt das Verhalten dieses Quotienten an einem Punkte \(x_{0}\) der Grenze. Wenn wir, wie im ersten Paragraphen, für \(x\) die Grösse \(t\) einsetzen, so geht \(\frac{F'(x)}{K'(x)}\) über in
\[\frac{dF}{dp}=\frac{\frac{dF}{dt}}{\frac{dp}{dt}}.\]
Hier lässt sich sowohl der Zähler als der Nenner in eine Reihe nach ganzen positiven Potenzen von \(t\) mit reellen Coefficienten entwickeln. Führt man die Division aus, so ergiebt sich:
\[\frac{dF}{dp}=C_{\mu}t^{\mu}+C_{\mu+1}t^{\mu+1}+C_{\mu+2}t^{\mu+2}+\text{etc.}\ldots,\]
wo \(\mu\) eine positive oder negative ganze Zahl oder Null sein kann, \(C_{\mu}\), \(C_{\mu+1}\) etc. reelle Coefficienten sind. Wir können leicht eine ganze Function \(G(p)\) mit reellen Coefficienten bilden, so dass das Product \(G(p)\frac{dF}{dp}\) an keiner Stelle der Grenze unendlich wird; dann hat dasselbe alle Eigenschaften einer Function \(K(x)\) und ist daher rational durch \(p\) und \(q\) ausdrückbar. Es ist also auch \(\frac{dF}{dp}\) eine rationale Function von \(p\) und \(q\), mithin \(F\) eine Integralfunction dieser Grössen. Daraus folgt der Satz:

\NFolio{SC77}{312}\emph{Alle Functionen der Gattungen \(F(x)\) und \(H(x)\) sind reelle Integralfunctionen der Grössen \(p\) und \(q\).}

\Head{\SecKey{1-s5}§. 5.}
I. Es sei \(x=x_{0}\) ein beliebiger Punkt im Innern von \(A\). Dann können wir, wie gezeigt worden ist, zwei Functionen \(K_{1}(x)\), \(K_{2}(x)\) bilden, welche sich in der Nähe dieses Punktes in folgender Weise entwickeln lassen:
\[\begin{aligned} K_{1}(x)&=i(x-x_{0})^{-\mu}+C_{1}(x-x_{0})^{-\mu+1}+\cdots \\ K_{2}(x)&=(x-x_{0})^{-\mu}+C_{1}'(x-x_{0})^{-\mu+1}+\cdots \end{aligned}\]
Beide sind rationale Functionen von \(p\) und \(q\) mit reellen Coefficienten, also auch ihr Quotient
\[\frac{K_{1}(x)}{K_{2}(x)}=R(p,q).\]
Dieser rationale Ausdruck muss einen reellen Werth erhalten, wenn für \((p,q)\) ein reelles Werthepaar eingesetzt wird. Nun ist aber, wenn wir mit \((p_{0},q_{0})\) die Werthe von \(p\) und \(q\) im Punkte \(x_{0}\) bezeichnen,
\[R(p_{0},q_{0})=i;\]
folglich kann \((p_{0},q_{0})\) kein reelles Werthepaar sein. Es gilt daher der Satz:

An jeder Stelle im Innern von \(A\) muss wenigstens eine der Grössen \((p,q)\) einen imaginären Werth besitzen.

II. Nach der von meinem hochverehrten Lehrer Herrn Professor \emph{Weierstrass} als Einleitung zu den \emph{Abel}schen Functionen (Wintersemester 1873|74) gegebenen Theorie der algebraischen Functionen und ihrer Integrale, aus welcher die ganze Methode dieser Untersuchung geschöpft ist, ist es stets möglich, rationale Functionen der durch eine irreductible Gleichung \(\mathfrak{G}(p,q)=0\) verbundenen Grössen \(p\), \(q\) zu bilden, welche nur an einer willkürlich gewählten Stelle des durch diese Gleichung definirten Gebildes unendlich werden.

Es sei \((p_{0},q_{0})\) ein reelles Werthepaar, das der Gleichung \(\mathfrak{G}(p,q)=0\) genügt; dann giebt es jedenfalls eine rationale Function \(R(p,q)\) mit reellen Coefficienten, welche nur an dieser Stelle des algebraischen Gebildes unendlich wird. Denken wir uns jetzt \(p\) und \(q\) als Functionen von \(x\), so geht \(R(p,q)\) über in eine Function von \(x\), die an der Grenze des Gebietes \(A\) reelle Werthe annimmt und nur für solche Werthe des \(x\) unendlich wird, wofür \(p\) den Werth \(p_{0}\), \(q\) den Werth \(q_{0}\) hat. Im Innern von \(A\) kann daher nach dem vorigen Satze \(f(x)\) nicht unendlich werden. Eine eindeutige \NFolio{SC77}{313}Function, welche an den Grenzen reell ist und weder im Innern noch auf der Begrenzung unendlich wird, existirt aber nicht, ausser der Constanten; daraus folgt, dass \(f(x)\) mindestens an einem Punkte der Begrenzung unendlich werden muss. Es muss also auch mindestens einen Punkt auf den Linien \(L\) geben, in dem \(p=p_{0}\), \(q=q_{0}\) wird. Wir sehen also:

Jeder reellen Stelle des Gebildes \((p,q)\) entspricht mindestens ein Punkt auf der Begrenzung von \(A\).

III. Es sei jetzt \(p_{0}=a+bi\), \(q_{0}=c+di\) eine imaginäre Stelle des Gebildes. Bilden wir dann eine Function \(R(p,q)\), welche nur an dieser Stelle unendlich wird, so ist diese nothwendig complex in ihren Coefficienten; sie möge deshalb dargestellt sein in der Form
\[R(p,q)=R_{1}(p,q)+iR_{2}(p,q),\]
wo \(R_{1}\) und \(R_{2}\) alsdann reelle Ausdrücke sind, die nur an der Stelle \((p_{0},q_{0})\) und der zu ihr conjugirten \(p_{0}'=a-bi\), \(q_{0}'=c-di\) unendlich werden. Setzen wir nun \(R_{1}(p,q)=f(x)\), \(R_{2}(p,q)=g(x)\), so sind dieses Functionen von der Gattung \(K(x)\); denn da \(R_{1}\) und \(R_{2}\) für jedes reelle Werthepaar \(p\), \(q\) endlich sind, so können \(f(x)\) und \(g(x)\) an keiner Stelle der Begrenzung unendlich werden. Folglich muss wenigstens ein Punkt im Innern von \(A\) vorhanden sein, an welchem \(f(x)\) und \(g(x)\) unendlich grosse Werthe erhalten. Dies ist aber nur möglich, wenn dort entweder \(p=p_{0}\), \(q=q_{0}\), oder \(p=p_{0}'\), \(q=q_{0}'\) wird. Hieraus ergiebt sich:

\emph{Sind \((p_{0},q_{0})\) und \((p_{0}',q_{0}')\) zwei conjugirte imaginäre Stellen des Gebildes, so muss einem dieser Werthepaare ein Punkt im Innern des Gebietes entsprechen.}

IV. \emph{Aber es giebt auch nur einen Punkt, an welchem \(p\) und \(q\) die Werthe des einen Paares annehmen, dem anderen Paare entspricht dann gar kein Punkt im Innern von \(A\).} Denn im Punkte \(x_{0}\) möge \(p=p_{0}\), \(q=q_{0}\) sein. Dann bilden wir eine Function \(K(x)\), die nur an dieser Stelle unendlich wird. Drücken wir diese durch \(p\) und \(q\) aus, \(K(x)=R(p,q)\), so wird \(R(p,q)\) unendlich, wenn \(p=p_{0}\), \(q=q_{0}\) oder \(p=p_{0}'\), \(q=q_{0}'\) gesetzt wird. Einen Punkt, an welchem \(p=p_{0}'\), \(q=q_{0}'\) wird, kann es demnach im Innern der Fläche nicht geben. Aber es kann auch kein anderer Punkt existiren ausser \(x=x_{0}\), an welchem \(p=p_{0}\), \(q=q_{0}\) wird, weil sonst in diesem \(R(p,q)\) ebenfalls unendlich werden würde.

Fasst man nun zu jedem Punkte \(x_{0}\) des Gebietes \(A\) die entsprechende Stelle \((p_{0},q_{0})\) des algebraischen Gebildes \((p,q)\) auf, so erhält man einen continuirlichen Theil desselben, den wir mit \(B\) bezeichnen. Dann folgt zunächst \NFolio{SC77}{314}aus dem zuletzt bewiesenen Satze, dass man jede Stelle von \(B\) nur einmal erhält. Es sei \(B'\) der Ort der zu den Stellen von \(B\) conjugirten Punkte, so folgt zweitens, dass \(B\) und \(B'\) sich an keiner Stelle decken, und aus dem dritten Satze ergiebt sich, dass jede imaginäre Stelle des Gebildes in einem dieser Theile liegen muss.

Das Gebilde \((p,q)\) zerfällt also in zwei conjugirte Hälften, \(B\) und \(B'\), in der Weise, dass man von jedem Punkte der einen Hälfte zu jedem Punkte derselben Hälfte gelangen kann, ohne die reelle Linie zu überschreiten, dagegen zu keinem Punkte der anderen Hälfte.

V. Fassen wir einen Punkt \(x_{0}\) auf, der auf einer der Linien \(L\) liegt; in diesem sei \(p=p_{0}\), \(q=q_{0}\). Wir bezeichnen nun mit \(\alpha\) denjenigen Theil des Gebietes \(A\), in welchem \(|p-p_{0}|<\delta\), \(|q-q_{0}|<\varepsilon\) ist, wo \(\delta\) und \(\varepsilon\) beliebig klein anzunehmende positive Grössen sind. Dadurch kann dieser Bereich beliebig klein gemacht werden; es kann also bewirkt werden, dass alle seine Punkte dem Punkte \(x_{0}\) beliebig nahe liegen. Jeder zweite Punkt \(x_{0}'\), in welchem ebenfalls \(p=p_{0}\), \(q=q_{0}\) würde, müsste nun auf der Grenze von \(\alpha\) liegen; daraus erkennt man, dass er mit \(x_{0}\) zusammenfallen muss.

Es wurde bewiesen, dass zu jedem reellen Werthepaare \((p_{0},q_{0})\) mindestens ein Punkt \(x_{0}\) auf der Grenze gehört; hier sehen wir, dass nur ein einziger Punkt dazu gehört. Es entspricht also jeder Stelle im Innern oder auf der Grenze von \(B\) ein bestimmter Punkt im Innern oder auf der Grenze von \(A\), und umgekehrt. Die Grenze von \(B\) ist die reelle Curve \(\mathfrak{G}(p,q)=0\). Jedem geschlossenen Zweige dieser Curve muss nun eine geschlossene Linie der Begrenzung des Gebietes \(A\) entsprechen, und umgekehrt; daraus erkennen wir, dass die Curve \(\mathfrak{G}(p,q)=0\) aus \(n\) geschlossenen und von einander getrennten Theilen bestehen muss.

\Head{\SecKey{1-s6}§. 6.}
Die Function \(\mathfrak{K}_{\mu}(x)\) war so definirt worden, dass sie nur an der Stelle \(x=a\) unendlich wurde, während die conjugirte überall einen endlichen Werth behielt. Es sei \(\mathfrak{K}_{\mu}(x)=R(p,q;i)\); dann ist \(\overline{\mathfrak{K}}_{\mu}(x)=R(p,q;-i)\).

Ist \((g,h)\) die dem Punkte \(x=a\) entsprechende Stelle, so hat \(R(p,q;i)\) in dem Theile \(B\) des algebraischen Gebildes überall einen endlichen Werth, mit Ausnahme der Stelle \((g,h)\). Es sei nun \((p_{0}',q_{0}')\) irgend ein dem Innern von \(B'\) angehöriges Werthepaar, und \((p_{0},q_{0})\) das conjugirte in \(B\); da \(\overline{\mathfrak{K}}_{\mu}(x)\) im Innern von \(A\) überall endlich sein soll, so hat dann \(R(p_{0},q_{0};-i)\) einen \NFolio{SC77}{315}endlichen Werth, den wir durch \(P+Qi\) bezeichnen. Daraus folgt aber \(R(p_{0}',q_{0}';i)=P-Qi\); mithin hat \(R(p,q;i)\) an jeder Stelle von \(B'\) einen endlichen Werth. Es wird also \(R(p,q;i)\) überhaupt nur an der einen Stelle \((g,h)\) des Gebildes unendlich, und zwar, wie man leicht erkennt, von der \(\mu^{\text{ten}}\) Ordnung.

Nun giebt es, wie wir gesehen haben, Functionen dieser Art, welche nur an der einen Stelle \((g,h)\) unendlich werden, stets wenn \(\mu\) eine der Zahlen \(\alpha\), \(\beta\), \(\gamma\ldots\) ist; dagegen giebt es keine solche Function, wenn \(\mu\) eine Zahl aus der Reihe \(k_{1}\), \(k_{2}\), \(\ldots\) \(k_{\varrho}\) ist. Die Anzahl \(\varrho\) dieser in der Reihe \(\alpha\), \(\beta\), \(\gamma\ldots\) nicht vorkommenden Zahlen, welche unabhängig ist von der Wahl der Stelle \((g,h)\), nennt Herr \emph{Weierstrass} den Rang der Gleichung \(\mathfrak{G}(p,q)=0\)\Fn{\(\varrho\) ist identisch mit der von \emph{Riemann} durch \(p\) bezeichneten Zahl.}.

Wir haben früher gesehen, dass \(\varrho\leqq n-1\) ist. Es soll jetzt gezeigt werden, dass nur das untere Zeichen gilt.

Zu diesem Zweck betrachten wir diejenigen Functionen \(F(x)\), welche im Innern des Gebietes \(A\) überall den Charakter ganzer Functionen haben, und bezeichnen dieselben durch \(J(x)\). Es sei \(J_{\mu}(x)\) diejenige Function \(J(x)\), deren imaginärer Theil an der Linie \(L_{\mu}\) den Werth \(i\), an allen anderen Grenzlinien den Werth Null besitzt. Dann erhalten wir die allgemeinste \(J\)-Function, deren imaginärer Theil an den Linien \(L_{0}\), \(L_{1}\), \(\ldots\) \(L_{n-1}\) die willkürlich gewählten Werthe \(c_{0}i\), \(c_{1}i\), \(\ldots\) \(c_{n-1}i\) besitzt, wenn wir setzen:
\[J(x)=c_{0}i+\sum_{\mu=1}^{n-1}(c_{\mu}-c_{0})J_{\mu}(x).\]

Angenommen es bestände zwischen \(J_{1}(x)\), \(J_{2}(x)\), \(\ldots\) \(J_{n-1}(x)\) eine lineare Relation
\[\sum_{\mu=1}^{n-1}(A_{\mu}+B_{\mu}i)J_{\mu}(x)=A+Bi,\]
so würde sich, da
\[J_{\mu}(x)=\int R_{\mu}(p,q)dp\]
eine reelle Integralfunction der Grössen \(p\) und \(q\) ist, durch Differentiation ergeben:
\[\sum(A_{\mu}+B_{\mu}i)R_{\mu}(p,q)=0,\]
welche Gleichung nur dann bestehen kann, wenn gleichzeitig
\[\sum A_{\mu}R_{\mu}=0, \quad \sum B_{\mu}R_{\mu}=0\]
ist. Es braucht also nur gezeigt zu werden, dass keine Relation von dieser \NFolio{SC77}{316}Form
\[\sum A_{\mu}J_{\mu}(x)=A+Bi\]
bestehen darf.

An der Linie \(L_{0}\) haben alle Grössen \(J_{\mu}\) reelle Werthe; daraus folgt, dass \(B=0\) sein muss. An einer anderen Linie \(L_{\mu}\) aber wird der imaginäre Theil von \(J_{\mu}(x)\) gleich \(i\), während alle übrigen Grössen reelle Werthe haben. Daraus folgt: \(A_{\mu}=0\). Eine lineare Gleichung zwischen \(J_{1}\), \(J_{2}\), \(\ldots\) \(J_{n-1}\) kann daher nicht bestehen.

Nun ist leicht zu sehen, dass das Integral \(\int R_{\mu}(p,q)dp\) von der ersten Gattung ist. Denn im Innern von \(B\) und auf der Grenze dieses Bereichs wird dasselbe nicht unendlich; ebensowenig aber, da \(R_{\mu}\) eine reelle Function von \(p\) und \(q\) ist, an den entsprechenden Stellen von \(B'\); daher hat dieses Integral an jeder Stelle des Gebildes \((p,q)\) den Charakter einer ganzen Function.

Wir wissen, dass die Zahl \(\varrho\), welche den Rang der Gleichung \(\mathfrak{G}(p,q)=0\) angiebt, kleiner oder gleich \(n-1\) ist. Da nun \(n-1\) linear unabhängige Integrale erster Gattung existiren, so kann \(\varrho\) nicht kleiner als \(n-1\) sein. Damit ist folgender Satz bewiesen:

VI. \emph{Die Gleichung \(\mathfrak{G}(p,q)=0\) ist vom Range \(\varrho=n-1\).}

Wir haben bisher unter \(H(x)\) und \(K(x)\) nur solche Functionen verstanden, die an der Grenze von \(A\) nicht unendlich werden. Diese konnten dargestellt werden durch rationale Functionen von \(p\) und \(q\) mit reellen Coefficienten, oder durch Integrale solcher Ausdrücke. Aber diese rationalen und Integralfunctionen durften nur an imaginären Stellen des Gebildes unendlich werden. Wir geben jetzt diese Beschränkung auf und verstehen unter \(K(x)\) irgend eine rationale Function von \(p\) und \(q\) mit reellen Coefficienten, unter \(H(x)\) eine reelle Integralfunction zweiter Gattung. Dann ist erstens klar, dass \(H(x)\) und \(K(x)\) sich im Innern von \(A\) wie rationale Functionen verhalten, zweitens, dass ihre imaginären Theile auf den Grenzlinien constante Werthe haben (bei den Functionen \(K(x)\) den Werth Null), drittens dass \(H(x)\) nur \(n-1\) Perioden besitzen kann, welche sämmtlich reell sind, während \(K(x)\) eindeutig ist. Insofern stimmen sie also mit den früher definirten überein. Wenn aber die Function von \(p\) und \(q\), durch welche \(H(x)\) oder \(K(x)\) dargestellt wird, an einer reellen Stelle \((p_{0},q_{0})\) des Gebildes unendlich wird, so wird auch \(H(x)\) an dem entsprechenden Punkte \(x_{0}\) der Grenze von \(A\) unendlich. Es sei wiederum \(t\) die zu diesem Punkte \NFolio{SC77}{317}gehörige transformirende Function; dann gehört zu einem kleinen Werthe von \(t\) nur eine Stelle \((p,q)\) in der Nähe von \((p_{0},q_{0})\), und umgekehrt. Daraus folgt, dass \(H(x)\), als abhängig von \(t\) betrachtet, für \(t=0\) von derselben Ordnung unendlich wird, wie das entsprechende Integral an der Stelle \((p_{0},q_{0})\).

Es sei jetzt \((g,h)\) irgend ein der Gleichung \(\mathfrak{G}(p,q)=0\) genügendes Werthepaar. \(\xi_{\alpha}\) sei diejenige rationale Function, welche nur an dieser Stelle und von der niedrigsten Ordnung \(\alpha\) unendlich wird, \(\xi_{\beta}\) eine solche Function von der nächst höheren Ordnung, u. s. f. Wenn \((g,h)\) im Innern von \(B\) liegt, stimmt diese Reihe überein mit denjenigen Functionen, welche wir früher mit \(\mathfrak{K}_{\alpha}\), \(\mathfrak{K}_{\beta}\), \(\mathfrak{K}_{\gamma}\) bezeichnet haben; liegt \((g,h)\) im Innern von \(B'\), so entsprechen diese Functionen der Reihe \(\overline{\mathfrak{K}}_{\alpha}\), \(\overline{\mathfrak{K}}_{\beta}\), \(\overline{\mathfrak{K}}_{\gamma}\) etc.; ist dagegen \((g,h)\) ein Punkt der reellen Curve, so sind \(\xi_{\alpha}\), \(\xi_{\beta}\), \(\xi_{\gamma}\) etc. reelle Functionen von \(p\) und \(q\), und, als abhängig von \(x\) betrachtet, sind es \(K\)-Functionen, die im Innern des Gebietes gar nicht und nur an einer Stelle der Grenze unendlich werden.

Herr \emph{Weierstrass} hat gezeigt, dass es immer eine beschränkte Anzahl von Stellen \((g,h)\) giebt, für welche eine Function \(\xi_{\alpha}\) von niedrigerer Ordnung als der \((\varrho+1)^{\text{ten}}\) existirt.

Wir nehmen an, dass \((g,h)\) eine dieser besonderen Stellen sei. Dann ist \(\lambda\xi_{\alpha}+\mu\) die allgemeinste Function, welche hier von der Ordnung \(\alpha\), \(\lambda'\xi_{\beta}+\mu'\xi_{\alpha}+\nu'\) die allgemeinste Function, welche von der Ordnung \(\beta\) unendlich wird u. s. f. Wenn man über diese Constanten in bestimmter Weise verfügt, so erhält man ein System von Grössen, das unabhängig von jeder Transformation der Gleichung \(\mathfrak{G}(p,q)=0\) definirt ist. Dies hat den Vortheil, dass man zwischen \(u=\xi_{\alpha}'\) und \(v=\xi_{\alpha'}'\) eine Gleichung \(G(u,v)=0\) erhält, die nur die nothwendigen wesentlichen Constanten des Gebildes in ihren Coefficienten enthält. Herr \emph{Weierstrass} hat die verschiedenen Formen einer solchen Normalgleichung für die Fälle \(\varrho=1\), \(2\), und \(3\) angegeben.

Betrachten wir zunächst den Fall \(\varrho=1\), welcher der zweifach zusammenhängenden Fläche entspricht. Es sei \((g,h)\) irgend eine Stelle des Gebildes \((p,q)\); dann existirt kein \(\xi_{1}\), weil sonst in der Reihe \(\alpha\), \(\beta\), \(\gamma\ldots\) keine Zahl fehlen könnte; da aber in derselben auch nur eine Zahl fehlt, so müssen alle übrigen: \(\xi_{2}\), \(\xi_{3}\) u. s. w. vorhanden sein. Nach dem, was in \Go{or-1-s3}{§. 3} bewiesen wurde, muss nun jede rationale Function, welche nur an der Stelle \((g,h)\) unendlich wird, sich darstellen lassen in der Form:
\[\xi=G(\xi_{2})+\xi_{3}G'(\xi_{2}),\] \NFolio{SC77}{318}wo \(G\) und \(G'\) ganze Functionen von \(\xi_{2}\) bedeuten, und ihr Grad ist dadurch bestimmt, dass die Ordnung jedes der beiden Terme \(G\) und \(\xi_{3}G'\) kleiner oder gleich der Ordnung von \(\xi\) ist. Daraus folgt:
\[\xi_{3}^{2}=G_{3}(\xi_{2})+G_{1}'(\xi_{2})\xi_{3},\]
wo \(G_{3}\) vom dritten, \(G_{1}'\) vom ersten Grade ist. Wir setzen \(v=\xi_{3}-\frac{1}{2}G'\Sic{3}(\xi_{2})\); dann besteht folgende Gleichung
\[v^{2}=R(\xi_{2}),\]
wo \(R\) eine ganze Function dritten Grades bezeichnet. Indem man \(u=c\xi_{2}+c'\) einführt, lässt sich dieser Gleichung folgende Form geben:
\[v^{2}=4u^{3}-g_{2}u-g_{3},\]
und dadurch dass man \(u\) und \(v\) mit constanten Factoren multiplicirt, sogar erreichen, dass eine dieser noch übrig bleibenden Constanten \(g_{2}\) und \(g_{3}\) einen vorgeschriebenen Werth erhält.

Ist \(\varrho=2\), so können wir \((g,h)\) so wählen, dass eine Function \(\xi_{2}\) existirt. Es ist dann \(k_{1}=1\), \(k_{2}\) muss \(=3\) sein; für jeden anderen Index \(\mu\) giebt es eine Function \(\xi_{\mu}\). Auch hier lässt sich jede Function, die nur im Punkte \((g,h)\) unendlich wird, darstellen in der Form:
\[\xi=G(\xi_{2})+\xi_{5}G'(\xi_{2});\]
es ist daher auch
\[\xi_{5}^{2}=G(\xi_{2})+\xi_{5}G'(\xi_{2}),\]
hier muss \(G\) vom fünften, \(G'\) vom dritten\Sic{4} Grade sein. Diese Gleichung lässt sich ebenso wie die vorige auf die Form
\[v^{2}=R(\xi_{2})\]
bringen, wo \(R\) eine ganze Function fünften Grades ist, in der drei Coefficienten noch willkürliche Werthe erhalten können.

Ist \(\varrho=3\), so können drei Fälle eintreten.

Es kann erstens \(k_{1}=1\), \(k_{2}=3\), \(k_{3}=5\) sein.

Dann besteht zwischen \(v=\xi_{7}\) und \(u=\xi_{2}\) eine Gleichung \(v^{2}=R(u)\), die in Bezug auf \(v\) quadratisch, in Bezug auf \(\xi_{2}\) vom siebenten Grade ist und die ebenso erhalten wird, wie die vorige.

Zweitens kann \(k_{1}=1\), \(k_{2}=2\), \(k_{3}=5\) sein. Dann ist jede Function, die nur an der Stelle \((g,h)\) unendlich wird, darstellbar in der Form:
\[\xi=G(\xi_{3})+\xi_{4}G'(\xi_{3})+\xi_{4}^{2}G''(\xi_{3}),\]
also auch \(\xi_{4}^{3}\); wir bekommen also zwischen \(\xi_{3}\) und \(\xi_{4}\) die Gleichung:
\[\xi_{4}^{3}+G_{1}\xi_{4}^{2}+G_{2}\xi_{4}+G_{3}=0.\] \NFolio{SC77}{319}Der Coefficient \(G_{1}\) ist in Bezug auf \(\xi_{3}\) vom ersten, \(G_{2}\) vom zweiten, \(G_{3}\) vom vierten Grade. Ueber fünf von den zehn in dieser Gleichung vorkommenden Constanten kann nach Belieben verfügt werden, da wir \(\xi_{3}\) durch \(\xi_{3}'=c\xi_{3}+c'\), \(\xi_{4}\) durch \(\xi_{4}'=c_{1}\xi_{4}+c_{1}'\xi_{3}+c_{1}''\) ersetzen können.

Nun ist noch ein dritter Fall möglich: \(k_{1}=1\), \(k_{2}=2\), \(k_{3}=4\). Hier lässt sich jedes \(\xi\) darstellen durch die Form:
\[G(\xi_{3})+\xi_{5}G'(\xi_{3})+\xi_{7}G''(\xi_{3}).\]

Demnach lassen sich folgende Gleichungen aufstellen:
\[\EqKey{or-eq-76-1}\xi_{5}^{2}=\alpha\xi_{5}+\beta\xi_{7}+\gamma, \tag{1.}\]
\[\EqKey{or-eq-76-2}\xi_{5}\xi_{7}=\alpha_{1}\xi_{5}+\beta_{1}\xi_{7}+\gamma_{1}, \tag{2.}\]
\[\xi_{7}^{2}=\alpha_{2}\xi_{5}+\beta_{2}\xi_{7}+\gamma_{2}, \tag{3.}\]
\(\alpha\), \(\beta\), \(\gamma\); \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\); \(\alpha_{2}\), \(\beta_{2}\), \(\gamma_{2}\) sind ganze Functionen von \(\xi_{3}\), und zwar wird ihr Grad durch folgende Zahlen angegeben: 1, 1, 3; 2, 1, 4; 3, 2, 4. Wir können daher \(\xi_{5}\) durch \(\xi_{5}'=\xi_{5}-\beta_{1}\)\Sic{5} \(\xi_{7}\) durch \(\xi_{7}-\alpha_{1}\) ersetzen. Hieraus sehen wir, dass wir \(\alpha_{1}\) und \(\beta_{1}\) gleich Null annehmen können.

Dann ergiebt sich, wenn man \Go{or-eq-76-1}{(1.)} mit \(\xi_{7}\), \Go{or-eq-76-2}{(2.)} mit \(\xi_{5}\) multiplicirt:
\[\alpha\gamma_{1}+\beta(\alpha_{2}\xi_{5}+\beta_{2}\xi_{7}+\gamma_{2})+\gamma\xi_{7}=\gamma_{1}\xi_{5}.\]
Hieraus folgt:
\[\alpha\gamma_{1}+\beta\gamma_{2}=0; \quad \beta\alpha_{2}-\gamma_{1}=0; \quad \beta\beta_{2}+\gamma=0;\]
oder:
\[\gamma=-\beta\beta_{2}, \quad \gamma_{1}=\beta\alpha_{2}, \quad \gamma_{2}=-\alpha\alpha_{2}.\]

Die Gleichungen haben also folgende Form:
\[\begin{aligned} \xi_{5}^{2}&=\alpha\xi_{5}+\beta\xi_{7}-\beta\beta_{2}, \\ \xi_{5}\xi_{7}&=\beta\alpha_{2}, \\ \xi_{7}^{2}&=\alpha_{2}\xi_{5}+\beta_{2}\xi_{7}-\alpha\alpha_{2}. \end{aligned}\]
Daraus ergiebt sich die Gleichung zwischen \(\xi_{3}\) und \(\xi_{5}\):
\[\xi_{5}^{3}-\alpha\xi_{5}^{2}+\beta\beta_{2}\xi_{5}-\beta^{2}\alpha_{2}=0.\]

\Head{\SecKey{1-s7}§. 7.}
I. Im vierten Paragraphen wurde gezeigt, dass es möglich ist, unter den Functionen \(K(x)\), welche zu dem Gebiete \(A\) gehören, zwei besondere
\[p=K_{1}(x), \quad q=K_{2}(x)\]
auszuwählen, durch welche alle übrigen Functionen der Gattung \(K\) rational \NFolio{SC77}{320}mit reellen Coefficienten ausgedrückt werden können. Wir fanden, dass dann \(p\) und \(q\) durch eine Gleichung \(\mathfrak{G}(p,q)=0\) mit reellen Coefficienten verbunden sind, die vom Range \(n-1\) ist, und dass die Curve \(\mathfrak{G}(p,q)=0\) aus \(n\) geschlossenen Theilen besteht.

Wir können \(p\) und \(q\) auf unendlich viele Arten wählen. Es sei \((p_{1},q_{1})\) ein zweites Functionenpaar von derselben Beschaffenheit, und \(\mathfrak{G}_{1}(p_{1},q_{1})=0\) die Gleichung, welche \(p_{1}\) und \(q_{1}\) erfüllen; dann lässt sich \(p_{1}\) und \(q_{1}\) rational durch \((p,q)\), aber auch \(p\) und \(q\) rational durch \((p_{1},q_{1})\) ausdrücken, und diese Transformationen sind reell in ihren Coefficienten. Wir erhalten so eine unendliche Anzahl von Gleichungen \((n-1)^{\text{ten}}\) Ranges:
\[\mathfrak{G}(s,t)=0, \quad \mathfrak{G}_{1}(s,t)=0, \quad \text{etc.},\]
die für das Gebiet \(A\) charakteristisch sind. Aus irgend einer dieser Gleichungen gehen alle übrigen durch rationale, umkehrbare Transformationen mit reellen Coefficienten hervor.

Es sei \(\varphi(x)\) irgend eine der Functionen \(H(x)\) oder \(K(x)\). Diese lässt sich zerlegen in \(\varphi_{1}(\xi,\eta)+i\varphi_{2}(\xi,\eta)\). Vertauschen wir \(i\) mit \(-i\), so bekommen wir eine Function \(\varphi'(y)=\varphi_{1}(\xi,\eta)-i\varphi_{2}(\xi,\eta)\) der Variablen \(y=\xi-i\eta\), und es ist klar, dass dem Gebiete \(A\) in der Ebene der complexen Grösse \(y\) ein congruentes und symmetrisches Gebiet \(A'\) entspricht, an dessen Grenzen \(\varphi'(y)\) reelle Werthe annimmt. Ersetzen wir in den Ausdrücken \(K_{1}(x)\) und \(K_{2}(x)\) für \(p\) und \(q\) auf diese Weise \(i\) durch \(-i\), so sind, da die Coefficienten der Gleichung \(\mathfrak{G}(p,q)=0\) reell sind, die neuen Functionen \(p'\) und \(q'\) durch dieselben Gleichungen verbunden. Daraus folgt:

Zwei Gebiete \(A\) und \(A'\), deren Form symmetrisch ist, haben dieselben charakteristischen Gleichungen.

Es ist nur folgender Unterschied: Während dem Gebiete \(A\) die Hälfte \(B\) des algebraischen Gebildes \((s,t)\) entspricht, gehört zu \(A'\) die conjugirte Hälfte \(B'\). \(A\) und \(A'\) bilden zusammen die beiden Seiten einer geschlossenen Fläche \(\mathfrak{A}\); wir können dann sagen, dass jedem Punkte der Fläche \(\mathfrak{A}\) ein und nur ein Punkt des algebraischen Gebildes \((s,t)\) entspricht, und zwar der einen Seite \(A\) die eine Hälfte des Gebildes, der anderen Seite \(A'\) die andere Hälfte, und den beiden gemeinsamen Linien \(L\) die reelle Curve \(\mathfrak{G}(s,t)=0\).

II. Jetzt ist es leicht zu zeigen, dass dieselben charakteristischen Gleichungen auch zu jedem anderen Gebiete \(A_{1}\) gehören, in welches \(A\) durch conforme Abbildung verwandelt werden kann.

\NFolio{SC77}{321}Denn es sei \(x=f(x')\) die abbildende Function. Diese ist eindeutig und rational im Innern des Gebietes \(A_{1}\). Ersetzen wir daher in \(p=K_{1}(x)\), \(q=K_{2}(x)\) die Variable \(x\) durch \(f(x')\), so geht \(p\) über in \(K_{1}(f(x'))=k_{1}(x')\), \(q\) in \(K_{2}(f(x'))=k_{2}(x')\). Dann besitzen \(p\) und \(q\) im Gebiete \(A_{1}\) den Charakter eindeutiger rationaler Functionen, und nehmen an der Grenze reelle Werthe an. In derselben Weise verwandelt sich jede Function \(K(x)\) in eine andere \(k(x')\). Da auch das Umgekehrte gilt, so erkennt man sofort:

Alle Functionen \(k(x')\) des zweiten Gebiets lassen sich rational durch zwei specielle \(k_{1}(x')\), \(k_{2}(x')\) ausdrücken, die durch die Gleichung \(\mathfrak{G}(p,q)=0\) verbunden sind.

Also jede charakteristische Gleichung des Gebietes \(A\) ist zugleich eine solche für das transformirte Gebiet \(A_{1}\). Hieraus und aus dem vorhin bewiesenen Satze folgt sofort:

Wenn zwei Gebiete sich entweder auf einander conform abbilden lassen, oder das eine Gebiet sich auf die symmetrische Ergänzung des anderen abbilden lässt, so gehören ihre charakteristischen Gleichungen zu derselben Klasse und lassen sich durch reelle Substitutionen in einander überführen.

Wenn wir also zwei \emph{geschlossene} ebene Flächen \(\mathfrak{A}\) und \(\mathfrak{A}_{1}\) auffassen, die sich in einander entweder so abbilden lassen, dass die Seiten \(A\) und \(A_{1}\), \(A'\) und \(A_{1}'\), oder dass \(A\) und \(A_{1}'\), \(A'\) und \(A_{1}\) sich gegenseitig entsprechen, so gehören zu beiden dieselben charakteristischen Gleichungen.

III. Es seien \(\mathfrak{G}(s,t)=0\) und \(\mathfrak{G}_{1}(s',t')=0\) zwei charakteristische Gleichungen der geschlossenen ebenen Flächen \(\mathfrak{A}\) und \(\mathfrak{A}_{1}\). Damit dieselben sich conform in einander abbilden lassen, ist alsdann erforderlich und hinreichend: erstens, dass \(\mathfrak{G}=0\), \(\mathfrak{G}_{1}=0\) derselben Klasse algebraischer Gleichungen angehören; zweitens, dass sich die Gleichung \(\mathfrak{G}=0\) durch eine reelle Substitution in \(\mathfrak{G}_{1}=0\) überführen lasse.

Denn es seien \(p=K_{1}(x)\), \(q=K_{2}(x)\) diejenigen zu dem Gebiete \(A\) gehörigen Functionen, welche durch die Gleichung \(\mathfrak{G}(p,q)=0\) verbunden sind; ebenso \(p'=K_{3}(x)\), \(q'=K_{4}(x)\Sic{6}\) die Functionen des Gebietes \(A_{1}\), welche der Gleichung \(\mathfrak{G}_{1}(p',q')=0\) genügen. Dann lässt sich, der Voraussetzung zufolge, mindestens ein Paar rationaler Functionen von \(p'\) und \(q'\) mit reellen Coefficienten angeben:
\[p_{1}=R_{1}(p',q'), \quad q_{1}=R_{2}(p',q'),\]
durch welche sich umgekehrt \((p',q')\) rational ausdrücken lassen und welche \NFolio{SC77}{322}dieselbe Gleichung \(\mathfrak{G}=0\) erfüllen wie die Grössen \(p\) und \(q\). Diese neuen Functionen von \(x'\) bezeichnen wir mit \(K_{5}(x')\) und \(K_{6}(x')\).

Nun wird, wenn wir
\[s=K_{1}(x), \quad t=K_{2}(x)\]
setzen, das Gebiet \(A\) mit der einen Hälfte \(B\) des durch die Gleichung \(\mathfrak{G}(s,t)=0\) definirten Gebildes in eindeutige Beziehung gesetzt. Ebenso, wenn wir
\[s=K_{5}(x'), \quad t=K_{6}(x')\]
setzen, wird das Gebiet \(A_{1}\) mit der einen Hälfte dieses Gebildes in Correlation gesetzt. Dies kann entweder \(B\) oder \(B'\) sein. Im ersten Falle können wir setzen:
\[K_{1}(x)=K_{5}(x'), \quad K_{2}(x)=K_{6}(x'),\]
und es ist durch diese Gleichungen zwischen \(x\) und \(x'\) eine Beziehung hergestellt von der Art, dass jedem Punkte im Innern oder auf der Grenze des einen Gebietes nur ein Punkt im Innern oder auf der Grenze des andern entspricht. Entspricht aber dem Bereiche \(A_{1}\) die andere Hälfte \(B'\) des Gebildes, so bilden wir die zu \(K_{5}(x')\) und \(K_{6}(x')\) conjugirten Functionen und setzen diese gleich \(s\) und \(t\). Dadurch wird die symmetrische Ergänzung von \(A_{1}\) eindeutig auf \(B\) bezogen:
\[\overline{K}_{5}(y')=s, \quad \overline{K}_{6}(y')=t.\]
Setzt man nun \(s=K_{1}(x)\), \(t=K_{2}(x)\), so entspricht jedem Punkte der Fläche \(A_{1}'\) ein und nur ein dem Theile \(B\) des Gebildes \((s,t)\) angehöriges Werthepaar, jedem solchen Werthepaar aber ein und nur ein Punkt der Fläche \(A\). In diesem Falle entsprechen sich also \(A\) und \(A_{1}'\), \(A'\) und \(A_{1}\), und es ist, um die Fläche \(\mathfrak{A}\) in \(\mathfrak{A}_{1}\) überzuführen, ausser der Transformation \(x=f(x')\) noch eine Drehung der einen Fläche im Raume nothwendig.

Die Forderung, dass die charakteristischen Gleichungen für beide Flächen dieselben sein sollen, ist, da die allgemeinste algebraische Gleichung vom Range \(\varrho\) \(3\varrho-3\) wesentliche Constanten enthält, gleichbedeutend mit \(3\varrho-3\) Relationen zwischen den Parametern der beiden Flächen. Aber die Forderung, dass \(A_{1}\) auch \(A\) entspreche und nicht dem ergänzenden Bereiche \(A'\), lässt sich in der Form einer Gleichung nicht geben.

Wir können sie so aufstellen: Es sei \(\mathfrak{G}(s,t)=0\) irgend eine den Flächen \(A\) und \(A'\Sic{7}\) gemeinsame charakteristische Gleichung, \((s_{1},t_{1})\) sei ein Werthepaar, das irgend einem Punkte \(x_{0}\) im Innern von \(A\), \((s_{2},t_{2})\) ein Werthepaar, das einem im Innern von \(A_{1}\) gelegenen Punkte \(x_{0}'\) entspricht; \NFolio{SC77}{323}dann entsprechen sich \(A\) und \(A_{1}\), \(A'\) und \(A_{1}'\), wenn man von \((s_{1},t_{1})\) nach \((s_{2},t_{2})\) gelangen kann, ohne die reelle Linie zu überschreiten, dagegen \(A\) und \(A_{1}'\), \(A_{1}\) und \(A'\), wenn dies nicht möglich ist.

Wenn es mehrere rationale umkehrbare Transformationen der Gleichung \(\mathfrak{G}(s,t)=0\) in \(\mathfrak{G}_{1}(s',t')=0\) giebt, so lassen sich mehrere Functionenpaare \(K_{5}(x')\), \(K_{6}(x')\) aufstellen, die durch dieselbe Gleichung verbunden sind wie \(K_{1}(x)\) und \(K_{2}(x)\); es giebt also ebensoviel verschiedene Arten die Fläche \(\mathfrak{A}\) auf \(\mathfrak{A}_{1}\) abzubilden, als es verschiedene reelle Transformationen der einen Gleichung in die andere giebt.

Ist ferner \(\mathfrak{G}=0\) auf mehr als eine Weise reell in \(\mathfrak{G}_{1}=0\) transformirbar, so muss die Gleichung \(\mathfrak{G}=0\) reell in sich selbst transformirbar sein. Die Fläche \(\mathfrak{A}\) besitzt dann die Eigenschaft, dass sie sich in sich selbst abbilden lässt.

V\Sic{8}. Ist \(\mathfrak{A}\) eine einfach zusammenhängende Fläche, so sind alle charakteristischen Gleichungen vom Range 0; ist daher \(\mathfrak{G}(s,t)=0\) eine derselben, so lässt sich eine rationale Function von \(s\) und \(t\) mit reellen Coefficienten: \(z=R(s,t)\) angeben, durch welche sowohl \(s\) als auch \(t\) rational ausgedrückt werden kann:
\[s=f(z), \quad t=g(z).\]
Setzen wir nun
\[s'=f\left(\frac{\alpha+\beta z}{\gamma+\delta z}\right), \quad t'=g\left(\frac{\alpha+\beta z}{\gamma+\delta z}\right),\]
wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) reelle Coefficienten bedeuten, so lassen sich \(s'\) und \(t'\) rational und reell durch \(s\) und \(t\) ausdrücken, und umgekehrt; ferner sind \(s'\) und \(t'\) durch dieselbe Gleichung \(\mathfrak{G}(s',t')=0\) verbunden. Zugleich erkennt man, dass man auf diese Weise die allgemeinste reelle Transformation der Gleichung \(\mathfrak{G}=0\) in sich selbst erhält. Und zwar geht \(B\) wieder in \(B\), \(B'\) in \(B'\) über, wenn \(\beta\gamma-\alpha\delta>0\), dagegen \(B\) in \(B'\), \(B'\) in \(B\), wenn \(\beta\gamma-\alpha\delta<0\) ist. Die Gleichungen vom Range 0 gehören alle in dieselbe Klasse; daher ist die Lösung des Abbildungsproblems in diesem Falle immer möglich und enthält drei reelle unbestimmte Constanten.

Ist \(n=2\), so ist jede charakteristische Gleichung \(\mathfrak{G}(s,t)=0\) vom Range 1; es lassen sich also \(s\) und \(t\) als elliptische Functionen einer Grösse \(u\) auffassen:
\[s=\varphi(u), \quad t=\psi(u).\]
Dieselbe Gleichung besteht aber auch zwischen
\[s'=\varphi(\alpha u+\beta), \quad t'=\psi(\alpha u+\beta).\]

\NFolio{SC77}{324}Damit sich \(s'\) und \(t'\) rational durch \(s\) und \(t\), und umgekehrt \(s\), \(t\) rational durch \((s',t')\) ausdrücken lässt, muss \(\alpha=\pm1\), und damit die Transformation eine reelle sei, entweder \(\beta\) reell, oder \(\beta\) gleich einer reellen Grösse \(+\omega'\) sein, wo \(\omega'\) die halbe imaginäre Periode bedeutet. Wir erhalten also folgende Transformationen der Gleichung \(\mathfrak{G}(s,t)=0\) in sich selbst:
\[\begin{gathered} s=\varphi(u), \quad t=\psi(u) \\ s'=\varphi(\pm u+c), \quad t'=\psi(\pm u+c) \end{gathered}\]
oder
\[s'=\varphi(\pm u+\omega'+c), \quad t'=\psi(\pm u+\omega'+c).\]
Soll bei dieser Transformation \(B\) in \(B\), \(B'\) in \(B'\) übergehen, so muss im ersten Falle das Vorzeichen positiv, im zweiten negativ genommen werden. Wir sehen also, dass die zweifach zusammenhängende Fläche \(A\) sowohl in sich selbst, als auch in ihre symmetrische Ergänzung verwandelt werden kann, und zwar können wir diese Abbildung zu einer völlig bestimmten machen, wenn wir einem gegebenen Punkte der Begrenzung einen anderen willkürlich zuordnen. Daher gilt der Satz:

Zwei doppelt zusammenhängende Gebiete \(A\) und \(A'\) lassen sich conform in einander abbilden, wenn die Invariante der charakteristischen Gleichungen in beiden Fällen denselben Werth hat; und zwar auf unendlich viele Arten; die Abbildung wird eine völlig bestimmte, wenn wir zwei willkürlich gewählte Punkte der Grenze von \(A\) und \(A'\) einander zuordnen.

Ist \(\varrho>1\), so giebt es im Allgemeinen keine Transformation der Gleichung \(\mathfrak{G}(s,t)=0\) in sich selbst, sondern dies tritt nur in besonderen Fällen ein und die Anzahl dieser Transformationen ist dann eine endliche. Ist \(\varrho=2\), so lässt die Gleichung \(\mathfrak{G}(s,t)=0\) noch eine reelle Transformation zu, nämlich, wenn wir die Normalform
\[t^{2}=4s^{5}-g_{2}s^{3}-g_{3}s^{2}-g_{4}s-g_{5}\]
nehmen, die Transformation \(s'=s\), \(t'=-t\). Durch diese wird aber \(B\) in \(B'\), \(B'\) in \(B\) verwandelt. Obwohl deshalb die ganze Fläche \(\mathfrak{A}\) eine conforme Abbildung in sich selbst erlaubt, so ist es doch nicht möglich \(A\) in sich selbst, sondern nur \(A\) in seine symmetrische Ergänzung \(A'\) abzubilden.

\Head{\SecKey{1-s8}§. 8.}
Wir wollen nun für einige besondere Gebiete untersuchen, welches die zu ihnen gehörigen Functionen \(F(x)\), \(H(x)\), \(K(x)\) sind, und wie sich diese Flächen in andere abbilden lassen.

\NFolio{SC77}{325}I. Wir betrachten zuerst ein zweifach zusammenhängendes Gebiet, das von zwei Kreisen begrenzt ist, einem umschliessenden \(L_{0}\) und einem von dem Gebiet umschlossenen \(L_{1}\). Es ist dann bekannt, dass es zwei Punkte \(P\) und \(Q\) in der Ebene giebt, die in solcher Beziehung zu den beiden Kreisen stehen, dass das Verhältniss der Strecken \(\frac{RP}{RQ}\) ein constantes ist, sowohl wenn der Punkt \(R\) den einen, als wenn er den anderen Kreis durchläuft. Es seien \(g\) und \(h\) die beiden Werthe dieses Verhältnisses, und es sei \(x=a\) im Punkte \(P\), \(x=b\) im Punkte \(Q\); dann ist der absolute Betrag von \(\frac{x-a}{x-b}=g\) auf der Linie \(L_{0}\), \(=h\) auf der Linie \(L_{1}\). Wir erhalten also alle Punkte der ersten Linie, wenn wir \(\frac{x-a}{x-b}=ge^{i\varphi}\) setzen und der Grösse \(\varphi\) alle reellen Werthe von 0 bis \(2\pi\) geben; ebenso alle Punkte der zweiten, wenn wir \(\frac{x-a}{x-b}=he^{i\varphi}\) setzen und ebenfalls \(\varphi\) von 0 bis \(2\pi\) wachsen lassen.

Setzen wir \(\log\frac{x-a}{x-b}=iF(x)\), so ist \(F(x)=\varphi-i\log g\) auf der Linie \(L_{0}\), \(F(x)=\varphi-i\log h\) auf der Linie \(L_{1}\). Der imaginäre Theil von \(F(x)\) hat also auf beiden Linien constante Werthe, und zwar auf \(L_{0}\) den Werth \(-i\log g\), auf \(L_{1}\) den Werth \(-i\log h\). Da die beiden Punkte \(x=a\) und \(x=b\) ausserhalb des von diesen Linien umschlossenen Ringes liegen, so hat ausserdem \(F(x)\) an jeder Stelle des Gebietes und auf den Grenzen desselben den Charakter einer ganzen Function; daraus folgt, dass \(F(x)\) eine solche Function ist, wie wir sie in \Go{or-1-s6}{§. 6}. mit \(J(x)\) bezeichnet haben.

Setzen wir jetzt \(-i\log\frac{x-a}{x-b}+i\log g=u\) und bezeichnen die rein imaginäre Grösse \(i(\log(g)-\log(h))\) mit \(\omega'\); dann ist auf der Linie \(L_{0}\) \(u\) reell, auf \(L_{1}\) ist \(u-\omega'\) reell. Betrachten wir jetzt die Functionen \(K(x)\). Da \(x\) eine eindeutige Function von \(u\) ist und sich im Innern von \(A\) nicht ändert, wenn \(u\) sich auf einer geschlossenen Linie um \(2\pi\) vermehrt, so ist erstens klar, dass \(K(x)\), als abhängig von \(u\) betrachtet, für alle Werthe dieser Grösse, deren imaginärer Theil zwischen Null und \(\omega'\) liegt, den Charakter einer rationalen Function besitzen muss, und dass sich \(K(x)=f(u)\) nicht ändern darf, wenn \(u\) um \(2\pi\) vermehrt wird. Ferner muss für reelle Werthe von \(u\) sowohl \(f(u)\) als \(f(u-\omega')\) reell sein. Da nun \(\omega'\) rein imaginär ist, so folgt daraus:
\[f(u-\omega')=f(u+\omega') \text{ oder } f(u+2\omega')=f(u),\] \NFolio{SC77}{326}\(f(u)\) ist also eine doppelt periodische Function, die im Innern eines Periodenparallelogramms den Charakter einer rationalen Function besitzt. Eigentlich ist durch die Punkte \(u=0\), \(u=2\pi\), \(u=\omega'\), \(u=\omega'+2\pi\) nur die Hälfte eines Periodenparallelogramms bestimmt; aber da \(f(u)\) eine reelle Function von \(u\) sein soll, so setzt sie sich über die reelle Linie hinaus symmetrisch fort; woraus folgt, dass sie in der anderen Hälfte ebenfalls einen rationalen Charakter hat.

Die Functionen \(K(x)\) können wir daher definiren als reelle elliptische Functionen von \(u\) mit den Perioden \(2\pi\) und \(2\omega'\). Dass sich diese rational durch zwei bestimmte \(\wp(u)\) und \(\wp'(u)=\sqrt{4\wp^{3}-g_{2}\wp-g_{3}}\) ausdrücken lassen, ist aus der Theorie der elliptischen Functionen bekannt.

Setzen wir \(x'=\frac{1}{g}\left(\frac{x-a}{x-b}\right)\), so wird dadurch die Fläche \(A\) in eine von zwei um den Mittelpunkt gezogenen concentrischen Kreisen begrenzte Fläche verwandelt. Der eine dieser Kreise, \(L_{0}\), hat den Radius Eins, der andere, \(L_{1}\), den Radius \(\frac{h}{g}=e^{-i\omega'}\Sic{9}\). Dieser Radius ist aber ein bestimmter, denn er ist von dem Parameter \(\frac{\omega'}{\pi}\) der elliptischen Functionen abhängig. Wir können daher jede zweifach zusammenhängende Fläche in eine von zwei concentrischen Kreisen begrenzte verwandeln, und auch bestimmen, dass der grössere den Radius Eins haben soll; der Radius des kleineren hat aber dann einen bestimmten, nicht willkürlich anzunehmenden Werth.

Untersuchen wir jetzt, welche Transformationen in sich selbst diese Ringfläche, die jedenfalls von allen doppelt zusammenhängenden die einfachste Form besitzt, zulässt. Es sind folgende Transformationen von \(u\) erlaubt
\[\begin{aligned} u'&=u+\alpha, \\ u'&=\omega'-u+\alpha, \end{aligned}\]
wo \(\alpha\) eine beliebige reelle Grösse bedeutet. Diesen entsprechen die Transformationen von \(x'\):
\[x''=x'e^{i\alpha} \text{ und } x''=\frac{h}{g}\cdot\frac{e^{i\alpha}}{x'}.\]
Die erste derselben ist eine reine Drehung; durch die zweite geht \(L_{0}\) in \(L_{1}\), \(L_{1}\) in \(L_{0}\) über.

II. Wir stellen uns jetzt die Aufgabe, einen Bereich, der von zwei confocalen Ellipsen begrenzt ist, in einen von zwei concentrischen Kreisen \NFolio{SC77}{327}begrenzten zu verwandeln. Die Gleichungen dieser Ellipsen seien
\[\frac{\xi^{2}}{a^{2}}+\frac{\eta^{2}}{b^{2}}=1, \quad \frac{\xi^{2}}{a_{1}^{2}}+\frac{\eta^{2}}{b_{1}^{2}}=1.\]
Damit dieselben confocal seien, muss die Bedingung stattfinden:
\[a^{2}-b^{2}=a_{1}^{2}-b_{1}^{2}.\]
Wir können für die Punkte der ersten Ellipse setzen:
\[\xi=a\cos\varphi, \quad \eta=b\sin\varphi.\]
Daraus folgt:
\[x=\xi+i\eta=a\cos\varphi+ib\sin\varphi.\]

Es sei \(a\) die grössere Halbaxe, und \(\varrho\) gleich der positiven Grösse \(\sqrt{a^{2}-b^{2}}\). Dann können wir setzen:
\[a=\varrho\cos i\alpha, \quad b=\varrho\frac{\sin i\alpha}{i}.\]

Es ist dann
\[e^{\alpha}=\frac{a+b}{\varrho}=\sqrt{\frac{a+b}{a-b}},\]
also \(\alpha\) eine positive Grösse. Wir bekommen dann:
\[x=\varrho\cos(\varphi-i\alpha).\]
Daraus sehen wir, dass \(\operatorname{arc\,cos}\left(\frac{x}{\varrho}\right)+i\alpha\) eine auf der Linie \(L_{0}\) reelle Function ist.

Da \(\sqrt{a_{1}^{2}-b_{1}^{2}}=\sqrt{a^{2}-b^{2}}=\varrho\) ist, können wir ebenso für alle Punkte der zweiten Linie setzen:
\[x=\xi+i\eta=\varrho\cos(\varphi-i\alpha_{1}),\]
wo
\[e^{\alpha_{1}}=\frac{a_{1}+b_{1}}{\varrho}=\sqrt{\frac{a_{1}+b_{1}}{a_{1}-b_{1}}}\]
ist. Daher nimmt \(\operatorname{arc\,cos}\left(\frac{x}{\varrho}\right)+i\alpha_{1}\) auf der Linie \(L_{1}\) reelle Werthe an. Folglich ist
\[u=\operatorname{arc\,cos}\left(\frac{x}{\varrho}\right)+i\alpha\]
eine Function, die auf der Linie \(L_{0}\) reell ist, auf der Grenze \(L_{1}\) dagegen sich von einer reellen Function nur um die Grösse \(i(\alpha_{1}-\alpha)\) unterscheidet. Unstetig wird dieselbe nur für \(x=\pm\varrho\), d. h. für die Brennpunkte der beiden \NFolio{SC77}{328}Ellipsen, die im Innern der Linie \(L_{1}\) liegen. Sie hat daher für alle Punkte des Bereichs den Charakter einer ganzen Function, und ändert sich auf einem geschlossenen Wege, der die Linie \(L_{1}\) umgiebt, um die Periode \(2\pi\). \(u\) ist also wiederum eine Function \(J(x)\).

Um daher den Bereich in einen von zwei concentrischen Kreisen begrenzten abzubilden, haben wir nur \(J(x)\) der entsprechenden Function für diese zweite Figur gleichzusetzen. Die Gleichung des grösseren Kreises \(L_{0}'\) sei \(\xi'^{2}+\eta'^{2}=r^{2}\), die des kleineren \(L_{1}'\): \(\xi'^{2}+\eta'^{2}=r_{1}^{2}\); dann ist \(u'=-i\log(x')+i\log r\) auf dem grösseren Kreise reell, auf dem kleineren unterscheidet sie sich von einer reellen Function um die Grösse \(i\log(r_{1})-i\log r\), und bei dem Umgange um \(L_{1}\Sic{10}\) ändert sie sich um \(2\pi\). Damit also die Abbildung möglich ist, muss
\[i(\alpha_{1}-\alpha)=i\log r_{1}-i\log r\]
sein, und dann wird die Art der Abbildung angegeben durch die Formel
\[\operatorname{arc\,cos}\left(\frac{x}{\varrho}\right)+i\alpha=-i\log(x')+i\log r,\]
\(\alpha\) ist gleich \(\log\left(\frac{a+b}{\varrho}\right)\), \(\alpha_{1}\) gleich \(\log\left(\frac{a_{1}+b_{1}}{\varrho}\right)\) und \(\operatorname{arc\,cos}\left(\frac{x}{\varrho}\right)\) gleich \(-i\log\left(\frac{x+\sqrt{x^{2}-\varrho^{2}}}{\varrho}\right)\); wir bekommen also folgende Formeln:
\[\begin{aligned} -i\log\left(\frac{x+\sqrt{x^{2}+b^{2}-a^{2}}}{\varrho}\right)+i\log\left(\frac{a+b}{\varrho}\right)&=i\Sic{11}\log(x')+i\log(r), \\ i\log\left(\frac{a+b}{\varrho}\right)-i\log\left(\frac{a_{1}+b_{1}}{\varrho}\right)&=i\log(r)-i\log(r_{1}), \end{aligned}\]
oder, indem wir von den Logarithmen zu den Zahlen übergehen:
\[\begin{aligned} \frac{x+\sqrt{x^{2}+b^{2}-a^{2}}}{a+b}&=\frac{x'}{r}, \\ \frac{a_{1}+b_{1}}{a+b}&=\frac{r_{1}}{r}. \end{aligned}\]

Das Vorzeichen der Quadratwurzel muss so gewählt werden, dass \(\sqrt{x^{2}+b^{2}-a^{2}}\) für \(x=a\) in \(b\) übergeht; dann entsprechen sich die Punkte \(x=a\) und \(x'=r\). --- Wir haben also den Satz:

Damit ein von zwei confocalen Ellipsen begrenzter Bereich in einen von zwei concentrischen Kreisen begrenzten sich abbilden lasse, ist nothwendig und hinreichend, dass die Radien dieser Kreise sich verhalten wie die Summen der Axen der beiden Ellipsen. \NFolio{SC77}{329}Will man umgekehrt \(x\) durch \(x'\) ausdrücken, so erhält man:
\[x=\frac{a+b}{2}\frac{x'}{r}+\frac{a-b}{2}\frac{r}{x'}.\]

III. Wir haben zwar bei der Herleitung der allgemeinen Sätze angenommen, dass das Gebiet \(A\) von endlichem Flächeninhalt sei und dass es von einer \(L_{0}\) von endlicher Länge umschlossen sei. Aber die gefundenen Sätze gelten auch, wenn das Gebiet sich ins Unendliche erstreckt; man kann einen solchen Fall stets durch eine einfache Transformation auf den früheren zurückführen. Wenn eine der Linien \(L\) sich bis ins Unendliche erstreckt, so sagen wir, dass der unendlich ferne Punkt der Ebene auf der Grenze von \(A\) liegt; wenn das Gebiet sich ins Unendliche erstreckt, die Linien \(L\) aber alle im Endlichen liegen, so sagen wir, dass der unendlich ferne Punkt im Innern des Gebietes liegt. Um dann die Functionen \(F(x)\) in der Umgebung des unendlich fernen Punktes zu entwickeln, setzen wir \(\frac{1}{x}=t\); wir sagen dann, dass \(F(x)\) an dem unendlich fernen Punkte den Charakter einer ganzen Function besitzt, wenn sie nach ganzen positiven Potenzen von \(t\) entwickelbar ist, und dass sie von der \(\mu^{\text{ten}}\) Ordnung unendlich wird, wenn negative Potenzen von \(t\) bis zur \(\mu^{\text{ten}}\) in der Entwicklung vorkommen. Auch hindert nichts, dass wir statt ganzer Linien, Strecken von Linien als Begrenzung annehmen; denn insofern eine solche Strecke zwei Seiten hat, ist sie auch eine geschlossene Linie.

Wir nehmen nun für das Gebiet \(A\) die ganze Ebene mit Ausschluss einzelner endlicher geradliniger Strecken \(L_{0}\), \(L_{1}\), \(\ldots\) \(L_{n-1}\), die wir der reellen Linie parallel annehmen. Die Entfernung dieser Linie von \(L_{0}\) sei \(a_{0}\), von \(L_{1}\): \(a_{1}\), u. s. f., endlich von \(L_{n-1}\): \(a_{n-1}\).

Es seien nun \(p\), \(q\) irgend zwei \(K\)-Functionen, die durch eine Gleichung \(\mathfrak{G}(p,q)=0\) vom \((n-1)^{\text{ten}}\) Range verbunden sind, und durch die sich alle übrigen rational ausdrücken lassen; \((p_{0},q_{0})\) seien die Werthe, welche diese Functionen für \(x=\infty\) annehmen. Fassen wir nun die zu diesem Gebiete gehörigen Functionen \(F(x)\) auf, so ist leicht zu erkennen, dass \(x\) selbst zu ihnen gehören muss. Denn der imaginäre Theil von \(x\) nimmt auf jeder der Linien \(L\) einen constanten Werth an; ausserdem aber hat \(x\) an jeder Stelle des Gebietes natürlich den Charakter einer ganzen Function mit Ausnahme des Punktes \(x=\infty\), an welchem \(x\) von der ersten Ordnung unendlich wird. Betrachten wir daher \(x\) als Function von \(p\) und \(q\), so ist es ein Integral zweiter Gattung, dessen imaginäre Perioden \(2(a_{1}-a_{0})\), \NFolio{SC77}{330}\(2(a_{2}-a_{0})\), \(\ldots\) \(2(a_{n-1}-a_{0})\) sind, und dessen reelle Perioden sämmtlich den Werth Null haben. Dasselbe ist an jeder Stelle von \(B\) endlich, mit Ausnahme der Stelle \((p_{0},q_{0})\), wo \(x\) von der ersten Ordnung unendlich wird. Da \(x-a_{0}\Sic{12}\) ausserdem eine reelle Function von \(p\) und \(q\) ist, so wird \(x\) nur noch an der zu \((p_{0},q_{0})\) conjugirten Stelle \((p_{0}',q_{0}')\) in \(B'\) unendlich. Wir haben also aus \(p\) und \(q\) ein Integral zweiter Gattung zu bilden, welches sich in der Nähe der Stelle \((p_{0},q_{0})\) in folgender Weise entwickeln lässt:
\[H(p,q)=\frac{A+Bi}{p-p_{0}}+\mathfrak{P}(p-p_{0})\]
und in der Nähe des Punktes \((p_{0}',q_{0}')\) die entsprechende Entwicklung hat:
\[H(p,q)=\frac{A-Bi}{p-p_{0}'}+\mathfrak{P}'(p-p_{0}').\]
Ausserdem haben wir \(H(p,q)\) so zu bestimmen, dass die sämmtlichen \(n-1\) reellen Perioden verschwinden; hierdurch ist aber \(H(p,q)\) bis auf einen constanten Factor und eine additive Constante völlig definirt.

Es ist noch etwas zu beachten. Die Gestalt der Fläche \(A\) hängt von \(3n\) Constanten ab; von diesen lassen sich durch eine lineare Transformation \(x'=ax+b+ci\) drei willkürlich bestimmen; es bleiben also \(3n-3=3\varrho\) wesentliche Parameter. \(H(p,q)\) enthält erstens das imaginäre Werthepaar \((p_{0},q_{0})\), welches für zwei Constanten zu rechnen ist; ausserdem die beiden Grössen \(A\) und \(B\), von denen wir aber die eine gleich Eins annehmen können. Die Gleichung \(\mathfrak{G}(p,q)=0\) selbst muss also \(3n-6=3\varrho-3\) wesentliche Constanten enthalten, d. h. die höchste Zahl, die eine Gleichung vom Range \(\varrho\) besitzen kann. Daraus geht hervor, dass sich jede Fläche in eine von lauter geradlinigen parallelen Strecken begrenzte abbilden lässt.

Nimmt man an, dass die Strecken \(L_{0}\), \(L_{1}\), \(\ldots\) \(L_{n-1}\) sämmtlich Theile der reellen Linie sind, so ist \(a_{0}=a_{1}=a_{2}=\cdots=a_{n-1}=0\), daher \(H(p,q)\) eine eindeutige Function von \(u\Sic{13}\). Daraus folgt, dass sich in diesem Falle \(x\) rational durch \(p\) und \(q\) ausdrücken lassen muss. Rationale Functionen vom zweiten Grade giebt es aber nur, wenn die Gleichung \(\mathfrak{G}(p,q)=0\) auf die der hyperelliptischen zurück geführt werden kann. Wir dürfen also setzen
\[p=x, \quad q^{2}=c(x-c_{1})(x-c_{2})\ldots(x-c_{2n}).\]
Es ist leicht zu erkennen, dass die Werthe der Constanten \(c_{1}\), \(c_{2}\), \(\ldots\) \(c_{2n}\) keine anderen sein können als die des \(x\) an den Endpunkten der Strecken \(L\).

\NFolio{SC77}{331}\Head{\SecKey{1-s9}§. 9.}
Es sei \(\mathfrak{G}(p,q)=0\) eine Gleichung vom Range \(\varrho\) mit reellen Coefficienten und von der Beschaffenheit, dass die reelle Curve \(\mathfrak{G}(p,q)=0\) aus \(\varrho+1\) geschlossenen Linien besteht. Dann zerfällt durch diese Curve das algebraische Gebilde \((p,q)\) in zwei conjugirte Hälften \(B\) und \(B'\). Ferner sei \(A\) ein \((\varrho+1)\)-fach zusammenhängendes Gebiet der Ebene einer complexen Grösse \(x\), zu welchem \(\mathfrak{G}(p,q)=0\) als eine der charakteristischen Gleichungen gehört; dann ist es möglich, zwei durch die Gleichung \(\mathfrak{G}(p,q)=0\) verbundene Functionen
\[\EqKey{or-eq-124-1}p=K_{1}(x), \quad q=K_{2}(x) \tag{1.}\]
zu bilden, durch welche das Gebiet \(A\) und die Hälfte \(B\) des Gebildes in der Weise in Beziehung gebracht werden, dass jedem Punkte \(x_{0}\) im Innern oder auf der Grenze von \(A\) eine und nur eine Stelle \((p_{0},q_{0})\) im Innern oder auf der Grenze von \(B\) entspricht, und umgekehrt.

Durch Umkehrung der Gleichungen \Go{or-eq-124-1}{(1.)} lässt sich \(x\) für alle Punkte des Gebildes, die im Innern oder auf der Grenze von \(B\) liegen, als eindeutige Function von \(p\) und \(q\) darstellen: \(x=f(p,q)\). Diese Grösse nimmt im Innern von \(B\) keinen Werth mehr als einmal an; wenn daher \(x=a\) oder \(x=\infty\) wird, so verschwindet \(x-a\) oder \(\frac{1}{x}\) nur von der ersten Ordnung. Wir stellen uns jetzt die Aufgabe, diese Grösse durch Differentialgleichungen zu bestimmen für den Fall, dass die geschlossenen Linien, welche den Rand der Fläche bilden, ganz aus Theilen von Kreisen und geraden Linien zusammengesetzt sind. Es wird sich zeigen, dass dann \(x\) der Quotient zweier particulären Integrale einer Differentialgleichung von der Form:
\[\frac{d^{2}y}{dp^{2}}+R_{1}(p,q)\frac{dy}{dp}+R_{2}(p,q)y=0\]
ist. Da über die Gestalt der Fläche \(A\) nur eine sehr allgemeine Voraussetzung getroffen ist, so wird auch die Klasse der linearen Differentialgleichungen, welche wir auf diese Weise erhalten, eine sehr ausgedehnte sein.

Wir nehmen also an, dass die Linien, welche die Begrenzung von \(A\) bilden, Kreispolygone seien. Die Eckpunkte dieser Polygone nennen wir die singulären Punkte der Grenze.

Es sei zuerst \(x_{0}\) ein nicht singulärer Punkt der Grenze. Dann setzen wir
\[\frac{x-x_{0}}{ax+b}=t\]
und bestimmen die beiden Constanten \(a\) und \(b\) so, dass \(t\) ausser im Punkte \NFolio{SC77}{332}\(x_{0}\) noch an zwei anderen Punkten desselben Kreises, auf welchem \(x_{0}\) liegt, reelle Werthe annimmt. Durch diese Gleichung wird die Fläche \(A\) auf die Ebene \(t\) conform abgebildet, und zwar so, dass dem Kreise, auf welchem \(x_{0}\) liegt, die reelle Gerade, dem Punkte \(x_{0}\) selbst der Nullpunkt entspricht. Daraus folgt, dass wir \(t\) als die zu diesem Punkte der Grenze gehörige transformirende Function wählen können.

Es sei zweitens \(x_{0}\) einer der singulären Punkte. Dann treffen hier zwei benachbarte Strecken zusammen unter einem Winkel, den wir mit \(\lambda\pi\) bezeichnen wollen (es ist dann \(\lambda\) eine positive Grösse zwischen den Grenzen 0 und 2). Setzen wir
\[\frac{ax+b}{x-x_{0}}=x',\]
so entspricht dem Punkte \(x_{0}\) der unendlich ferne Punkt in der Ebene \(x'\); die beiden Kreise, welche hier zusammentreffen, müssen sich also in gerade Linien verwandeln. Ist \(\lambda\) weder \(=0\), noch \(=1\), noch \(=2\), so schneiden sich diese beiden Geraden unter dem Winkel \(\lambda\pi\), und wir können \(a\) und \(b\) so bestimmen, dass der Durchschnittspunkt der Nullpunkt in der Ebene \(x'\), eine der beiden Geraden die reelle Linie wird; die andere bildet dann mit dieser den Winkel \(\lambda\pi\). Setzen wir nun \(x'=t^{-\lambda}\), so entspricht dem Punkte \(x'=\infty\) der Nullpunkt \(t=0\), die beiden Geraden gehen in den positiven und negativen Theil der reellen Linie über. Die zu \(x_{0}\) gehörige transformirende Function \(t\) wird also durch die Formel:
\[x'=\frac{ax+b}{x-x_{0}}=t^{-\lambda}\]
gegeben. Ist dagegen \(\lambda=0\), \(1\) oder \(2\), so gehen die beiden Strecken über in zwei parallele Gerade, und der unendlich ferne Punkt, in dem sie sich berühren, ist der dem Punkte \(x_{0}\) entsprechende. Da es, wenn man die transformirende Function finden will, nur auf die Gestalt der Fläche in der Nähe des betrachteten Punktes ankommt, so können wir, um \(t\) zu bilden, eine Fläche annehmen, die nur von diesen beiden Linien begrenzt ist. Ist \(\lambda=0\), so können wir voraussetzen, dass sie nach beiden Richtungen ins Unendliche fortgehe; dann finden wir
\[x'=\frac{ax+b}{x-x_{0}}=c\log(t),\]
wo \(c\) eine reelle Constante bedeuten soll. Ist \(\lambda=1\), so muss eine der Geraden an einem Punkte aufhören; man erhält dann:
\[x'=\frac{ax+b}{x-x_{0}}=c\log(t)+t^{-1}.\] \NFolio{SC77}{333}Ist \(\lambda=2\), so dürfen beide Geraden nur nach einer Richtung ins Unendliche fortgehen. Nehmen wir die Endpunkte an als senkrecht zu der Richtung der Parallelen übereinanderliegend, so ergiebt sich hier:
\[x'=\frac{ax+b}{x-x_{0}}=c\log(t)+t^{-2}.\]
Die Constante \(c\) kann in allen drei Fällen \(=1\) angenommen werden, wenn sie nicht Null ist; was eintritt, wenn die Entfernung der beiden Parallelen gleich Null ist.

Nun ist es aber noch auf eine andere Weise möglich, für jeden Punkt \(x_{0}\) der Grenze eine transformirende Function zu erhalten. Es sei \((p_{0},q_{0})\) die dem Punkte \(x_{0}\) entsprechende Stelle auf der reellen Curve des Gebildes; dann bilden wir eine rationale Function \(\tau\) von \(p\) und \(q\) mit reellen Coefficienten, die an der Stelle \((p_{0},q_{0})\) von der ersten Ordnung verschwindet. Zu jedem unendlich kleinen Werthe von \(\tau\) gehört dann ein bestimmtes Werthepaar \((p,q)\) in der Nähe von \((p_{0},q_{0})\), welches reell ist, wenn \(\tau\) reell ist; und umgekehrt.

Hieraus folgt, dass durch die Function \(\tau\) derjenige Theil der Fläche \(A\), welcher in der Nähe des Punktes \(x_{0}\) liegt, conform abgebildet wird, und zwar so, dass \(\tau=0\) dem Punkte \(x_{0}\) entspricht, und der Strecke, auf welcher \(x_{0}\) liegt, die reelle Gerade. --- Nun gehört zu jedem unendlich kleinen Werthe von \(\tau\) ein und nur ein unendlich kleiner Werth von \(t\), und umgekehrt; daraus folgt, dass \(t\) sich in dieser Weise entwickeln lässt:
\[t=\alpha\tau+\beta\tau^{2}+\gamma\tau^{3}+\text{etc.},\]
wo \(\alpha\) von Null verschieden ist. Da zu einem reellen \(\tau\) auch ein reeller Werth von \(t\) gehört, so müssen die Coefficienten \(\alpha\), \(\beta\), \(\gamma\) etc. reelle Grössen sein.

\Head{\SecKey{1-s10}§. 10.}
Wir können jetzt den analytischen Charakter der Function \(x=f(p,q)\), zunächst für die eine Hälfte \(B\) des Gebildes, dann aber auch für das ganze Gebilde, vollständig bestimmen. Um eine Function \(F\) von \(p\) und \(q\) in der Nähe irgend eines Punktes \((p_{0},q_{0})\) darzustellen, ist es zunächst nöthig eine rationale Function \(\tau\) von \(p\) und \(q\) zu bilden, welche in diesem Punkte von der ersten Ordnung verschwindet. Eine solche ist im Allgemeinen \(p-p_{0}\); es giebt aber Stellen, in denen \(p-p_{0}\) von einer höheren Ordnung verschwindet; für diese und für die unendlich fernen Punkte des Gebildes muss für \(\tau\) eine andere rationale Function gewählt werden. \(p\) und \(q\) lassen \NFolio{SC77}{334}sich dann nach aufsteigenden ganzen Potenzen von \(\tau\) entwickeln, und diese Reihen hat man in den Ausdruck \(F(p,q)\) einzusetzen, um eine Darstellung zu erhalten, welche für alle Punkte des Gebildes in der Umgebung von \((p_{0},q_{0})\) gültig ist. Wir setzen ausserdem voraus, dass \(\tau\), wenn die Stelle \((p_{0},q_{0})\) auf der reellen Curve des Gebildes liegt, eine reelle Function von \(p\) und \(q\) ist.

Nehmen wir zunächst an, dass \((p_{0},q_{0})\) ein Punkt im Innern von \(B\) ist, so giebt es eine lineare Function \(x'\) von \(x\), welche an dieser Stelle von der ersten Ordnung verschwindet. Diese muss also darstellbar sein in der Form:
\[x'=c_{1}\tau+c_{2}\tau^{2}+c_{3}\tau^{3}+\text{etc.},\]
wo \(c_{1}\) von Null verschieden ist.

Dasselbe gilt, wenn \((p_{0},q_{0})\) eine solche Stelle auf der Grenze von \(B\), also auf der reellen Curve, ist, der ein nicht singulärer Punkt auf der Grenze von \(A\) entspricht. Dann nehmen wir \(x'=t\), und es sind dann, wie wir gesehen haben, die sämmtlichen Coefficienten \(c_{1}\), \(c_{2}\), \(c_{3}\) etc. reelle Grössen.

Entspricht der Stelle \((p_{0},q_{0})\) ein singulärer Punkt der Begrenzung, so geht durch Einsetzung von \(\tau\) die Formel
\[x'=c\log(t)+t^{-\lambda}\]
über in
\[x'=c\log(\tau)+c_{1}\tau^{-\lambda}+c_{2}\tau^{-\lambda+1}+c_{3}\tau^{-\lambda+2}+\text{etc.},\]
wo wiederum \(c_{1}\) von Null verschieden ist, und \(c\), \(c_{1}\), \(c_{2}\) etc. reelle Grössen bedeuten. \(c\) muss von Null verschieden sein, wenn \(\lambda=0\) ist; es kann einen von Null verschiedenen Werth haben, wenn\Sic{14} \(\lambda=2\) ist; in allen übrigen Fällen aber ist \(c=0\).

Diese Formel geht in die für nicht singuläre Punkte geltende über, wenn wir \(c=0\) und \(\lambda=-1\) setzen.

Fassen wir irgend eine Strecke \(s\) der reellen Curve des Gebildes ins Auge, auf der kein singulärer Punkt liegt; dann giebt es eine lineare Function \(t=\frac{x-x_{0}}{ax+b}\), welche an jedem Punkte derselben einen reellen Werth hat. Hierdurch wird klar, wie die Function \(x\) über diese Strecke hinaus in die zweite Hälfte \(B'\) des Gebildes fortgesetzt werden muss; nämlich so, dass \(t\) an jedem Punkte \(p_{0}'\), \(q_{0}'\) von \(B'\) den conjugirten Werth erhält zu demjenigen, welchen \(t\) an dem entsprechenden Punkte \((p_{0},q_{0})\) von \(B\) hat.

\NFolio{SC77}{335}Es seien jetzt \(s_{1}\), \(s_{2}\) zwei Strecken, die entweder auf zwei von einander getrennten Zweigen der reellen Curve liegen, oder einem Zweige derselben angehören, aber durch einen oder mehrere singuläre Punkte von einander getrennt sind. Dann sind die entsprechenden Linien der Fläche zwei Kreisbogen, die im Allgemeinen verschiedenen Kreisen angehören. Es giebt also zwei lineare Functionen von \(x\): \(t_{1}=\frac{x-x_{0}}{ax+b}\), \(t_{2}=\frac{x-x_{0}'}{a'x+b'}\), von denen die erste auf \(s_{1}\), die zweite auf \(s_{2}\) reelle Werthe annimmt; und wenn wir \(t_{1}\) durch \(t_{2}\) ausdrücken: \(t_{1}=\frac{\alpha t_{2}+\beta}{\gamma t_{2}+\delta}\), so sind im Allgemeinen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) complexe Grössen. Bewegt man sich im Innern von \(B\) von \(s_{1}\) nach \(s_{2}\), so verwandelt sich \(t_{1}\) in \(\frac{\alpha t_{2}+\beta}{\gamma t_{2}+\delta}\), wo \(t_{2}\) eine reelle Grösse bedeutet. Auf dem entsprechenden Wege in \(B'\) geht daher \(t_{1}\) in \(\frac{\alpha't_{2}+\beta'}{\gamma't_{2}+\delta'}\) über, wo \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\) die zu \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) conjugirten complexen Grössen sind. Daraus folgt, dass auf dem geschlossenen Wege, der aus beiden zusammengesetzt ist, \(t_{2}\) in eine lineare Function von sich selbst übergeht; und da \(t_{1}\) und \(x\) selbst lineare Functionen von \(t_{2}\) sind, so gilt dasselbe von diesen Grössen.

Wenn wir also \(x\) in dem ganzen Bereich des Gebildes als Function von \(p\) und \(q\) auffassen, so ist dieselbe eine vielwerthige; und zwar lassen sich alle Werthe, die \(x\) an irgend einem Punkte des Gebildes annehmen kann, in der Form darstellen: \(\frac{\alpha x+\beta}{\gamma x+\delta}\), wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) von \(p\) und \(q\) unabhängig sind. Als nicht singuläre Stellen bezeichnen wir diejenigen, für die es möglich ist, eine lineare Function von \(x\) zu bilden, welche dort unendlich klein von der ersten Ordnung wird; von den singulären, die sämmtlich auf der reellen Curve liegen, wissen wir, dass es für sie eine lineare Function \(x'\) von \(x\) giebt, die sich in der Form
\[x'=c\log(\tau)+\tau^{-\lambda}\mathfrak{P}(\tau)\]
in der Umgebung der Stelle darstellen lässt\Fn{\(\mathfrak{P}(\tau)\) bedeutet hier und im Folgenden immer eine Reihe nach ganzen positiven Potenzen von \(\tau\), deren constantes Anfangsglied von Null verschieden ist.}.

\Head{\SecKey{1-s11}§. 11.}
Wir gehen jetzt dazu über, \(x\) in einen Quotienten zweier Functionen \(z_{1}\) und \(z_{2}\) zu zerlegen, welche so beschaffen sind, dass alle Werthepaare \NFolio{SC77}{336}\((z_{1}',z_{2}')\), welche sich aus einem herleiten lassen, in der Form
\[\begin{aligned} z_{1}'&=\alpha z_{1}+\beta z_{2}, \\ z_{2}'&=\gamma z_{1}+\delta z_{2} \end{aligned}\]
dargestellt werden können.

Wir bilden irgend eine rationale oder Integralfunction \(w\) von \(p\) und \(q\), und differentiiren diese nach \(x\). Wenn wir jetzt \(p\) und \(q\) eine beliebige geschlossene Linie des Gebildes durchlaufen lassen, so kann \(w\) sich um eine Periode vermehren und \(x\) in eine lineare Function \(\frac{\alpha x+\beta}{\gamma x+\delta}\) von sich selbst übergehen; wir nehmen der Einfachheit wegen \(\alpha\delta-\beta\gamma=1\) an; alsdann verwandelt sich auf diesem Wege:
\[\begin{aligned} \frac{dw}{dx}&\text{ in }(\gamma x+\delta)^{2}\frac{dw}{dx}, \\ x^{2}\frac{dw}{dx}&\text{ in }(\alpha x+\beta)^{2}\frac{dw}{dx}. \end{aligned}\]
Wenn wir
\[z_{1}=x\sqrt{\frac{dw}{dx}}, \quad z_{2}=\sqrt{\frac{dw}{dx}}\]
setzen, so geht auf dem Wege, auf welchem \(x\) sich in \(\frac{\alpha x+\beta}{\gamma x+\delta}\) verwandelt,
\[\begin{aligned} z_{1}&\text{ in }\alpha z_{1}+\beta z_{2}, \\ z_{2}&\text{ in }\gamma z_{1}+\delta z_{2} \end{aligned}\]
über. Damit sind zwei Functionen gefunden, welche die verlangte Eigenschaft haben. Untersuchen wir jetzt, wie sich diese Functionen in der Nähe irgend einer Stelle \((p_{0},q_{0})\) des Gebildes durch die Grösse \(\tau\) ausdrücken lassen. Zunächst lässt sich \(\frac{dw}{d\tau}\) in dieser Form entwickeln:
\[\frac{dw}{d\tau}=\tau^{\mu}\mathfrak{P}(\tau),\]
wo \(\mu\) im Allgemeinen gleich Null ist, und nur bei einer besonderen Wahl der Stelle \((p_{0},q_{0})\) von Null verschieden sein kann, dann aber eine ganze positive oder negative Zahl ist.

Wir wissen ferner, dass, gleichviel ob \((p_{0},q_{0})\) ein singuläres Werthepaar ist oder nicht, eine lineare Function \(x'\) von \(x\) existirt, die sich folgendermassen entwickeln lässt:
\[x'=c\log(\tau)+\tau^{-\lambda}\mathfrak{P}(\tau).\] \NFolio{SC77}{337}Hieraus folgt:
\[\frac{dx'}{d\tau}=\tau^{-\lambda-1}\mathfrak{P}(\tau).\]
Denn, wenn \(\lambda=0\) ist, so ist \(c\) von Null verschieden; es wird also \(\frac{dx'}{d\tau}\) für \(\tau=0\) von der ersten Ordnung unendlich. Für \(\lambda=1\) und \(\lambda=2\) übt das Glied \(c\tau^{-1}\) auf die Ordnung von \(\frac{dx'}{d\tau}\) keinen Einfluss, und für alle übrigen Werthe von \(\lambda\) ist \(c=0\). Hieraus folgt:
\[\begin{gathered} \frac{dw}{dx'}=\tau^{\mu+\lambda+1}\mathfrak{P}(\tau), \\ z_{2}'=\sqrt{\frac{dw}{dx'}}=\tau^{\frac{\mu+\lambda+1}{2}}\mathfrak{P}_{2}(\tau), \\ z_{1}'=x'\sqrt{\frac{dw}{dx'}}=cz_{2}'\log(\tau)+\tau^{\frac{\mu-\lambda+1}{2}}\mathfrak{P}_{1}(\tau). \end{gathered}\]

Da \(x'\) eine lineare Function von \(x\) ist, so lassen sich \(z_{1}\) und \(z_{2}\) linear durch diese beiden Ausdrücke darstellen:
\[z_{1}=fz_{1}'+gz_{2}', \quad z_{2}=hz_{1}'+kz_{2}'.\]

Diejenigen Stellen, in denen \(\lambda\) von \(-1\) verschieden ist, die also den Eckpunkten der Fläche \(A\) entsprechen, nennen wir wesentlich singuläre Punkte. Fällt \((p_{0},q_{0})\) nicht mit einem von diesen zusammen, so ist \(\lambda=-1\), \(c=0\), also:
\[z_{2}'=\tau^{\frac{\mu}{2}}\mathfrak{P}_{2}(\tau), \quad z_{1}'=\tau^{\frac{\mu}{2}+1}\mathfrak{P}_{1}(\tau).\]
Ist \(\mu\) von Null verschieden, so nennen wir \((p_{0},q_{0})\) eine ausserwesentlich singuläre Stelle. An den nicht singulären Stellen lassen sich also \(z_{1}\) und \(z_{2}\) linear durch zwei Potenzreihen darstellen, von denen die eine für \(\tau=0\) einen von Null verschiedenen Werth hat, die andere von der ersten Ordnung unendlich klein wird.

Es seien
\[(g_{0},h_{0}), \quad (g_{1},h_{1}), \quad \ldots \quad (g_{n},h_{n})\]
die singulären Stellen des Gebildes, und
\[(\lambda_{0},\mu_{0}), \quad (\lambda_{1},\mu_{1}), \quad \ldots \quad (\lambda_{n},\mu_{n})\]
die zugehörigen Werthe von \(\lambda\) und \(\mu\). Dann bilden wir für jede der Stellen \((g_{1},h_{1})\), \((g_{2},h_{2})\), \(\ldots\) \((g_{n},h_{n})\) das Normalintegral dritter Gattung \(J(pq,g_{\nu}h_{\nu})\), welches nur an dieser Stelle und der Stelle \((g_{0},h_{0})\) unendlich wird. Aus \NFolio{SC77}{338}diesen Integralen setzen wir folgende Summe zusammen:
\[\vartheta=\sum_{\nu=1}^{n}\left\{\frac{\mu_{\nu}+\lambda_{\nu}+1}{2}J(pq,g_{\nu}h_{\nu})\right\}.\]
Dann lässt sich dieser Ausdruck, wenn wir von der besonderen Stelle \((g_{0},h_{0})\) absehen, in der Umgebung jeder anderen Stelle \((p_{0},q_{0})\) des Gebildes in folgender Weise entwickeln:
\[\vartheta=\frac{\mu+\lambda+1}{2}\log(\tau)+\vartheta_{0}+\vartheta_{1}\tau+\vartheta_{2}\tau^{2}+\cdots\]
(denn es ist \(\mu+\lambda+1=0\), wenn die Stelle \((p_{0},q_{0})\) keine singuläre ist). Bezeichnen wir die Summe \(\sum\left(\frac{\mu+\lambda+1}{2}\right)\), ausgedehnt über alle singulären Stellen, die ausgezeichnete \((g_{0},h_{0})\) eingeschlossen, mit \(\sigma\), so ist an dieser letzteren Stelle:
\[\vartheta=\left(\frac{\mu_{0}+\lambda_{0}+1}{2}-\sigma\right)\log(\tau)+\vartheta_{0}'+\vartheta_{1}'\tau+\text{etc.}\]
Die Constante \(\sigma\) ist unabhängig von der Wahl der Function \(w\). Denn \(\sum(\mu)\) ist nach einem Satze aus der Theorie der Integrale gleich \(2\varrho-2\), folglich:
\[\sigma=\varrho-1+\frac{1}{2}\sum_{\nu=0}^{n}(\lambda_{\nu}+1).\]
Bilden wir jetzt die Exponentialgrösse \(e^{\vartheta}\), so lässt sich diese in der Nähe einer Stelle \((p_{0},q_{0})\) entwickeln in der Form:
\[\EqKey{or-eq-146-1}e^{\vartheta}=\tau^{\frac{\mu+\lambda+1}{2}}\mathfrak{P}(\tau), \tag{1.}\]
wenn \((p_{0},q_{0})\) von \((g_{0},h_{0})\) verschieden ist; und wenn \((p_{0},q_{0})\) mit dieser letzteren Stelle zusammenfällt, in der Form:
\[e^{\vartheta}=\tau^{\frac{\mu_{0}+\lambda_{0}+1}{2}-\sigma}\mathfrak{P}(\tau). \tag{1.\('\)}\]
\(z_{1}\) und \(z_{2}\) lassen sich in jedem dieser beiden Fälle linear darstellen durch zwei Ausdrücke von der Form:
\[\EqKey{or-eq-146-2}z_{2}'=\tau^{\frac{\mu+\lambda+1}{2}}\mathfrak{P}_{2}(\tau), \quad z_{1}'=cz_{2}'\log(\tau)+\tau^{\frac{\mu-\lambda+1}{2}}\mathfrak{P}_{1}(\tau). \tag{2.}\]

Setzen wir nun:
\[y_{1}=z_{1}e^{-\vartheta}, \quad y_{2}=z_{2}e^{-\vartheta},\]
so haben diese Grössen dieselben wesentlichen Eigenschaften wie \(z_{1}\) und \(z_{2}\). Denn es ist erstens \(\frac{y_{1}}{y_{2}}=x\). Zweitens, da \(e^{\vartheta}\) sich auf einem geschlossenen \NFolio{SC77}{339}Wege nur um einen constanten Factor vermehren kann, so sind alle Werthe, die \(y_{1}\) und \(y_{2}\) annehmen können, durch zwei bestimmte derselben darstellbar in der Form:
\[y=fy_{1}+gy_{2},\]
wo \(f\) und \(g\) Constanten bedeuten. In ihrem Verhalten an den singulären Punkten sind diese Functionen aber einfacher als die vorigen. Denn aus den Gleichungen \Go{or-eq-146-1}{(1.)} und \Go{or-eq-146-2}{(2.)} folgt, wenn \((p_{0},q_{0})\) von \((g_{0},h_{0})\) verschieden ist, dass sich \(y_{1}\) und \(y_{2}\) in der Umgebung von \((p_{0},q_{0})\) linear und homogen durch zwei Ausdrücke von der Form:
\[y_{2}'=\mathfrak{P}_{2}(\tau), \quad y_{1}'=c\mathfrak{P}_{2}(\tau)\log(\tau)+\tau^{-\lambda}\mathfrak{P}_{1}(\tau) \tag{3.}\]
darstellen lassen; es giebt also jedenfalls eine Function \(fy_{1}+gy_{2}\), welche für \(\tau=0\) weder Null noch unendlich wird. An der ausgezeichneten Stelle dagegen ist:
\[y_{2}'=\tau^{\sigma}\mathfrak{P}_{2}(\tau), \quad y_{1}'=c\tau^{\sigma}\mathfrak{P}_{2}(\tau)\log(\tau)+\tau^{\sigma-\lambda_{0}}\mathfrak{P}_{1}(\tau). \tag{3.\('\)}\]

Die ausserwesentlich singulären Punkte der Functionen \(z_{1}\) und \(z_{2}\) sind also hier in einen einzigen vereinigt worden.

\Head{\SecKey{1-s12}§. 12.}
Wir beweisen jetzt, dass \(fz_{1}+gz_{2}\), \(fy_{1}+gy_{2}\) die vollständigen Integrale zweier linearen homogenen Differentialgleichungen sind; was man nach den Eigenschaften der Functionen \(z_{1}\), \(z_{2}\) und \(y_{1}\), \(y_{2}\) erwarten konnte. Aus den Gleichungen:
\[z_{1}=x\sqrt{\frac{dw}{dx}}, \quad z_{2}=\sqrt{\frac{dw}{dx}}\]
folgt:
\[z_{2}^{2}\frac{dx}{dw}=1, \quad x=\frac{z_{1}}{z_{2}};\]
mithin:
\[z_{2}\frac{dz_{1}}{dw}-z_{1}\frac{dz_{2}}{dw}=1.\]

Differentiiren wir diese Gleichung noch einmal nach \(w\), so erhalten wir:
\[z_{2}\frac{d^{2}z_{1}}{dw^{2}}-z_{1}\frac{d^{2}z_{2}}{dw^{2}}=0,\]
oder, wenn wir den Quotienten \(\frac{1}{z_{1}}\frac{d^{2}z_{1}}{dw^{2}}\) mit \(F(p,q)\) bezeichnen:
\[\frac{d^{2}z_{1}}{dw^{2}}=z_{1}F(p,q), \quad \frac{d^{2}z_{2}}{dw^{2}}=z_{2}F(p,q).\]

\NFolio{SC77}{340}Hieraus folgt, wenn \(z=\alpha z_1+\beta z_2\) gesetzt wird, wo \(\alpha\) und \(\beta\) willkürliche Constanten sind:
\[\EqKey{or-eq-152-1}\frac{d^{2}z}{dw^{2}}=zF(p,q). \tag{1.}\]

Man erkennt somit, dass \(F(p,q)\) seinen Werth nicht ändert, wenn auf einem geschlossenen Wege \(z_1\) und \(z_2\) in lineare Functionen ihrer selbst übergehen. \(F(p,q)\) ist also eine eindeutige Function von \(p\) und \(q\).

Es sei \((p_0,q_0)\) eine beliebige Stelle des Gebildes; dann giebt es wenigstens eine Grösse \(z=\alpha z_1+\beta z_2\), welche sich in der Nähe derselben durch eine Reihe von folgender Form darstellen lässt:
\[z=\tau^{\nu}+c_1\tau^{\nu+1}+c_2\tau^{\nu+2}+\text{etc.},\]
wo \(\nu\) keine ganze Zahl zu sein braucht. \(dw\) ist ein rationales Differential; folglich lassen sich die Quotienten \(\frac{1}{z}\frac{dz}{dw}\) und \(\frac{1}{z}\frac{d^{2}z}{dw^{2}}\) nach aufsteigenden ganzen Potenzen von \(\tau\) entwickeln. Nun gilt aber der Satz: Eine eindeutige Function von \(p\) und \(q\), welche an jeder Stelle des Gebildes den Charakter einer rationalen Function besitzt, ist eine rationale Function. Folglich ist \(F(p,q)\) eine rationale Function von \(p\) und \(q\).

Setzen wir \(z=ye^{\vartheta}\), so erhalten wir:
\[\begin{aligned}\frac{dz}{dw}&=e^{\vartheta}\left(\frac{dy}{dw}+y\frac{d\vartheta}{dw}\right),\\ \frac{d^{2}z}{dw^{2}}&=e^{\vartheta}\left(\frac{d^{2}y}{dw^{2}}+2\frac{dy}{dw}\frac{d\vartheta}{dw}+y\left[\frac{d^{2}\vartheta}{dw^{2}}+\left(\frac{d\vartheta}{dw}\right)^{2}\right]\right).\end{aligned}\]
Mithin geht die Gleichung \Go{or-eq-152-1}{(1.)} über in folgende:
\[\frac{d^{2}y}{dw^{2}}+2\frac{d\vartheta}{dw}\frac{dy}{dw}+\left(\frac{d^{2}\vartheta}{dw^{2}}+\left(\frac{d\vartheta}{dw}\right)^{2}-F(p,q)\right)y=0;\]
oder, wenn wir die Coefficienten
\[\begin{gathered}2\frac{d\vartheta}{dw}\text{ mit }\varphi(p,q),\\ \frac{d^{2}\vartheta}{dw^{2}}+\left(\frac{d\vartheta}{dw}\right)^{2}-F(p,q)\text{ mit }\psi(p,q)\end{gathered}\]
bezeichnen, in:
\[\frac{d^{2}y}{dw^{2}}+\varphi(p,q)\frac{dy}{dw}+\psi(p,q)y=0. \tag{2.}\]

Da \(d\vartheta\) und \(dw\) rationale Differentiale sind, so sind \(\varphi(p,q)\) und \(\psi(p,q)\) rationale Functionen von \(p\) und \(q\).

\NFolio{SC77}{341}\Head{\SecKey{1-s13}§. 13.}
Wir haben jetzt zu untersuchen, wie die Coefficienten \(\varphi\) und \(\psi\) einer solchen Differentialgleichung zu bestimmen sind, damit die particulären Integrale derselben sich an jeder Stelle des Gebildes in der Form, welche wir im vorletzten Paragraphen angegeben haben, entwickeln lassen. Wir würden finden, dass \(\frac{1}{2}\int\varphi(p,q)dw\) ein Integral dritter Gattung sein muss, welches sich von dem angegebenen, \(\vartheta\), nur um ein Integral erster Gattung unterscheiden kann, und können deshalb geradezu \(\varphi(p,q)=2\frac{d\vartheta}{dw}\) setzen, wo
\[\vartheta=\sum_{\nu=1}^{n}\frac{\mu_{\nu}+\lambda_{\nu}+1}{2}J(pq,g_{\nu}h_{\nu})\]
ist. --- Um für eine beliebige Stelle \((p_0,q_0)\) das Verhalten von \(\psi(p,q)\) zu bestimmen, ersetzen wir das Differential \(dw\) durch das Differential \(d\tau\). Die Gleichung \(\frac{d^{2}y}{dw^{2}}+\varphi\frac{dy}{dw}+\psi y=0\) geht dann über in folgende:
\[\frac{d^{2}y}{d\tau^{2}}+A\frac{dy}{d\tau}+By=0,\]
wo
\[\begin{aligned}A&=\frac{d}{d\tau}\left(2\vartheta-\log\frac{dw}{d\tau}\right),\\ B&=\psi\left(\frac{dw}{d\tau}\right)^{2}\end{aligned}\]
ist. Es sei nun zuerst \((p_0,q_0)\) von \((g_0,h_0)\) verschieden; dann muss es ein particuläres Integral \(y\) geben, welches durch eine gewöhnliche, für \(\tau=0\) nicht verschwindende Potenzreihe \(\mathfrak{P}(\tau)\) ausgedrückt wird. In diesem Falle ist
\[\begin{aligned}\vartheta&=\frac{\mu+\lambda+1}{2}\log(\tau)+\vartheta_0+\vartheta_1\tau+\text{etc.},\\ \log\left(\frac{dw}{d\tau}\right)&=\mu\log\tau+\eta_0+\eta_1\tau+\text{etc.};\end{aligned}\]
folglich
\[A=(\lambda+1)\tau^{-1}+A_0+A_1\tau+\text{etc.}\]
Es kann also \(\frac{1}{y}\left(\frac{d^{2}y}{d\tau^{2}}+A\frac{dy}{d\tau}\right)\) für \(\tau=0\) nur von der ersten Ordnung unendlich werden, und zwar auch dies nur in dem Falle, dass \((p_0,q_0)\) einer der wesentlich singulären Punkte ist, weil sonst \(\lambda+1=0\) ist. Hieraus erkennt man:

\(\psi\left(\frac{dw}{d\tau}\right)^{2}\) bleibt endlich für \(\tau=0\), wenn \((p_0,q_0)\) nicht mit einem der \NFolio{SC77}{342}wesentlich singulären Punkte zusammenfällt; dagegen, wenn \((p_0,q_0)\) eine der wesentlich singulären Stellen ist, kann \(\psi\left(\frac{dw}{d\tau}\right)^{2}\) für \(\tau=0\) von der ersten Ordnung unendlich gross werden.

Es sei jetzt \((p_0,q_0)\) die ausgezeichnete Stelle \((g_0,h_0)\). Dann können wir setzen:
\[\begin{aligned}y&=\tau^{\sigma}+c_1\tau^{\sigma+1}+c_2\tau^{\sigma+2}+\text{etc.},\\ \vartheta&=\left(\frac{\lambda_0+\mu_0+1}{2}-\sigma\right)\log(\tau)+\vartheta_0'+\vartheta_1'\tau+\cdots,\\ \log\left(\frac{dw}{d\tau}\right)&=\mu_0\log(\tau)+\eta_0'+\eta_1'\tau+\cdots,\end{aligned}\]
folglich:
\[A=(\lambda_0+1-2\sigma)\tau^{-1}+A_0+A_1\tau+\text{etc.}\]
Hieraus ergiebt sich:
\[B=-\frac{1}{y}\left(\frac{d^{2}y}{d\tau^{2}}+A\frac{dy}{d\tau}\right)=\sigma(\sigma-\lambda_0)\tau^{-2}+(\sigma A_0+(\lambda_0+1)c_1)\tau^{-1}+\text{etc.}\]

Hier wird also \(B=\psi\left(\frac{dw}{d\tau}\right)^{2}\) von der zweiten Ordnung unendlich; aber der Coefficient des ersten Gliedes, und wenn \((g_0,h_0)\) keiner der wesentlich singulären Punkte ist, sogar die der beiden ersten Glieder sind bekannte Grössen.

Hiernach lassen sich die Coefficienten \(\varphi\) und \(\psi\) aufstellen. Aber es stellt sich heraus, nachdem dieses geschehen, dass die durch die Differentialgleichung definirten Functionen \(y_1\) und \(y_2\) von mehr wesentlichen Parametern abhängen, als die direct durch das Abbildungsproblem definirten. Dies hat folgende Ursache. Auf einem geschlossenen Wege im Innern von \(B\), der einen Zweig der reellen Curve umschliesst, geht im Allgemeinen \(y_1\) in \(\alpha y_1+\beta y_2\), \(y_2\) in \(\gamma y_1+\delta y_2\) über. Soll nun \(\frac{y_1}{y_2}\) eine im Innern von \(B\) eindeutige Function sein, was für das Abbildungsproblem nothwendig ist, so muss \(\beta=\gamma=0\), \(\alpha=\delta\) sein. Zur vollständigen Bestimmung der Coefficienten \(\varphi\) und \(\psi\) tritt daher, wenn \(\varrho>0\) ist, noch eine Anzahl transcendenter Gleichungen hinzu.

\Head{\SecKey{1-s14}§. 14.}
Wir wollen jetzt, soweit dies nach dem Vorhergehenden möglich ist, die Form der Differentialgleichung für einige specielle Fälle bestimmen.

\NFolio{SC77}{343}Zunächst für den Fall, dass \(A\) ein\Sic{15} zusammenhängendes Gebiet ist. Dann ist \(\varrho=0\). Für \(\mathfrak{G}(p,q)=0\) können wir die einfachste Gleichung vom Range Null nehmen, nämlich \(q=\text{Const.}\); das Gebilde geht dann über in die Ebene der complexen Grösse \(p\), \(B\) und \(B'\) in die positive und negative Halbebene. Wir setzen ferner \(w=p\). Für einen endlichen Punkt \(p_0\) der Ebene \(p\) können wir setzen \(\tau=p-p_0\), es ist daher \(\frac{dw}{d\tau}=1\) und \(\mu=0\). Für den unendlich fernen setzen wir \(\tau=\frac{1}{p}\), dann ist \(\frac{dw}{d\tau}=\tau^{-2}\Sic{16}\), daher \(\mu=-2\). Den letzteren Punkt lassen wir mit einem der wesentlich singulären zusammenfallen, was stets möglich ist.

Die den Eckpunkten des Kreispolygons \(A\) entsprechenden Werthe von \(p\) seien demnach
\[\infty,\quad p_1,\quad p_2,\quad\ldots\quad p_n;\]
an die Stelle des Integrals \(J(pq,g_{\nu}h_{\nu})\) tritt dann \(\log(p-p_{\nu})\); es ist also
\[\vartheta=\frac{1}{2}\sum_{\nu=1}^{n}(\lambda_{\nu}+1)\log(p-p_{\nu}),\]
und mithin:
\[\varphi=\sum_{\nu=1}^{n}\frac{\lambda_{\nu}+1}{p-p_{\nu}}.\]
Der andere Coefficient \(\psi\) kann im Endlichen nur unendlich werden an den Stellen \(p_1\), \(p_2\), \(\ldots\) \(p_n\), und zwar an jeder dieser Stellen nur von der ersten Ordnung; er hat daher die Form:
\[\psi=\frac{G(p)}{(p-p_1)(p-p_2)\ldots(p-p_n)},\]
wo \(G(p)\) eine ganze Function von \(p\) bedeutet. An der ausgezeichneten Stelle \(p=\infty\) ist
\[B=\psi\tau^{-4}=\sigma(\sigma-\lambda_0)\tau^{-2}+\text{etc.}\]
Folglich muss \(G(p)\) vom Grade \(n-2\) und der Coefficient der höchsten Potenz \(p^{n-2}\) gleich \(\sigma(\sigma-\lambda_0)\) sein. Es ist also
\[G(p)=\sigma(\sigma-\lambda_0)p^{n-2}+G_{n-1}p^{n-1}+G_{n-2}p^{n-2}\Sic{17}+\cdots+G_0.\]
Hiermit ist die Form der Differentialgleichung, in diesem Falle vollständig, bestimmt.

\Head{\SecKey{1-s15}§. 15.}
Ist die Fläche zweifach zusammenhängend, also \(\varrho=1\), so können wir für \(\mathfrak{G}(p,q)=0\) die Normalgleichung vom Range Eins:
\[q^{2}=4p^{3}-g_2p-g_3,\] \NFolio{SC77}{344}und für \(w\) das Integral erster Gattung
\[u=\int\frac{dp}{q}\]
nehmen. Wir setzen voraus, dass \(u\) in einem der singulären Punkte, dem mit \((g_0,h_0)\) bezeichneten, verschwindet, und dass in diesem \(p\) und \(q\) unendlich gross werden. Bei dieser Wahl der Grösse \(w\) ist \(\mu\) überall gleich Null; das Integral dritter Gattung ist:
\[J(pq,p'q')=\frac{1}{2}\int\frac{q+q'}{p-p'}du;\]
es ist also, wenn wir die übrigen singulären Punkte, ausser \(p=\infty\), \(q=\infty\), mit
\[(p_1,q_1),\quad(p_2,q_2),\quad\ldots\quad(p_n,q_n)\]
bezeichnen,
\[\varphi(p,q)=2\frac{d\vartheta}{du}=\sum_{\nu=1}^{n}\left(\frac{\lambda_{\nu}+1}{2}\frac{q+q_{\nu}}{p-p_{\nu}}\right).\]
Der andere Coefficient \(\psi(p,q)\) wird im Endlichen ebenfalls nur an diesen \(n\) Stellen unendlich; er muss also die Form haben:
\[\psi(p,q)=\sum_{\nu=1}^{n}c_{\nu}\left(\frac{q+q_{\nu}}{p-p_{\nu}}\right)+\psi_0(p,q),\]
wo \(\psi_0(p,q)\) eine ganze Function von \(p\) und \(q\) bedeutet.

An der unendlich fernen Stelle können wir \(\tau\) durch \(u\) ersetzen, welches für \(p=\infty\), \(q=\infty\) von der ersten Ordnung verschwindet. Es ist dann
\[\begin{aligned}p&=\frac{1}{u^{2}}+c_0+c_1u^{2}+\cdots,\\ q&=\frac{-2}{u^{3}}+2c_1u+\cdots\end{aligned}\]
und, nach der bewiesenen Formel
\[\psi=\sigma(\sigma-\lambda_0)u^{-2}+\text{etc.}\]
Es wird also \(\psi(p,q)\) von der zweiten Ordnung unendlich. \(\sum c_{\nu}\left(\frac{q+q_{\nu}}{p-p_{\nu}}\right)\) wird aber nur von der ersten Ordnung unendlich; es muss daher \(\psi_0(p,q)\) von der zweiten Ordnung unendlich werden und die Form haben:
\[\psi_0(p,q)=\sigma(\sigma-\lambda_0)p+c_0.\]
In der Gleichung
\[\frac{d^{2}y}{du^{2}}+\varphi\frac{dy}{du}+\psi y=0\] \NFolio{SC77}{345}ist, also zu setzen:
\[\begin{aligned}\varphi&=\frac{1}{2}\sum_{\nu=1}^{n}(\lambda_{\nu}+1)\frac{q+q_{\nu}}{p-p_{\nu}},\\ \psi&=\sigma(\sigma-\lambda_0)p+c_0+\sum_{\nu=1}^{n}c_{\nu}\frac{q+q_{\nu}}{p-p_{\nu}}.\end{aligned}\]

Es ist zuweilen vortheilhaft, die ausgezeichnete Stelle \(p=\infty\), \(q=\infty\) nach einem nicht singulären Punkte zu verlegen. Alsdann hat man nur \(\lambda_0=-1\) zu setzen, dann aber \(\psi\) so zu bestimmen, dass für kleine Werthe von \(u\):
\[\psi=\sigma(\sigma+1)u^{-2}+\sigma A_0u^{-1}+\text{etc.}\]
wird, wo \(A_0\) den Coefficienten von \(u^{0}\) in der Entwickelung von \(A=2\frac{d\vartheta}{du}\) nach Potenzen von \(u\) bedeutet. \(A\) ist hier gleich \(\varphi(p,q)\). Nehmen wir z. B. den einfachen Fall, dass die Fläche begrenzt sei durch zwei unter einem Winkel \(\lambda\pi\) sich schneidende Gerade und einen Kreis, der innerhalb der Schenkel dieses Winkels liegt. Dann sind nur zwei singuläre Punkte vorhanden, und für beide hat \(\lambda\) denselben Werth; es ist also \(\sigma=\lambda+1\). Wir denken uns \(u\) so gewählt, dass in dem einen dieser Punkte \(u=u'\), in dem anderen \(u=-u'\) ist; alsdann gehören zu denselben zwei Werthepaare \((p',q')\) und \((p',-q')\). Es ist also
\[\varphi(p,q)=\frac{\lambda+1}{2}\left(\frac{q+q'}{p-p'}+\frac{q-q'}{p-p'}\right)=\frac{(\lambda+1)q}{p-p'}.\]
Dies ist eine ungerade Function von \(u\), also \(A_0=0\).

Ferner ergiebt sich
\[\psi(p,q)=(\lambda+1)(\lambda+2)p+c_0+c_1\frac{q+q'}{p-p'}+c_2\frac{q-q'}{p-p'}.\]
Nun darf, da \(A_0=0\) ist,
\[\psi(p,q)-(\lambda+1)(\lambda+2)p\]
für unendlich grosse Werthe von \(p\) und \(q\) nicht mehr unendlich werden. Daraus folgt, dass \(c_1+c_2=0\) sein muss; es ist also
\[\psi(p,q)=(\lambda+1)(\lambda+2)p+c+\frac{c'}{p-p'},\]
und die Differentialgleichung lautet daher in diesem Falle:
\[\frac{d^{2}y}{du^{2}}+\frac{(\lambda+1)q}{p-p'}\frac{dy}{du}+\left((\lambda+1)(\lambda+2)p+c+\frac{c'}{p-p'}\right)y=0.\]

\NFolio{SC77}{346}Ersetzt man das Differential \(du\) durch \(dp\), so verschwindet \(q\) ganz aus dieser Gleichung, und die Coefficienten werden rationale Functionen von \(p\) allein:
\[\frac{d^{2}y}{dp^{2}}+\left(\frac{\lambda+1}{p-p'}+\frac{\frac{1}{2}R'(p)}{R(p)}\right)\frac{dy}{dp}+\frac{(\lambda+1)(\lambda+2)p^{2}+G_1p+G_0}{(p-p')R(p)}y=0.\]

\Head{\SecKey{1-s16}§. 16.}
Ist jede der Linien, welche die Grenze der Fläche \(A\) bilden, ein vollständiger Kreis, so ist in dem Gebilde \((p,q)\) gar kein singulärer Punkt vorhanden. Für jede Stelle des Gebildes giebt es dann eine lineare Function \(x'\) von \(x\), welche dort von der ersten Ordnung unendlich klein wird; so dass in der Nähe jedes Punktes das Gebilde durch Potenzreihen einer solchen Grösse \(x'\) dargestellt werden kann.

\(p\) und \(q\), als abhängig von \(x\) betrachtet, haben im Innern und auf der Grenze des Gebietes \(A\) den Charakter eindeutiger rationaler Functionen. Setzt man diese Functionen fort über eine der Grenzlinien \(L\) hinaus, so erhält man zunächst \(p\) und \(q\) definirt für ein zweites Gebiet \(A'\), das aus dem vorigen durch Transformation der reciproken Radien entsteht und nur die Linie \(L\) mit \(A\) gemeinsam hat. In dem aus \(A\) und \(A'\) zusammengesetzten Gebiete sind daher \(p\) und \(q\) eindeutige rationale Functionen von \(x\). Dieses Gebiet ist durch \(2\varrho+1\Sic{18}\) Kreise begrenzt, und wir können es wieder über einen der Kreise hinaus erweitern, u. s. f.; aber da jedes neue Gebiet von dem früheren durch eine geschlossene Linie getrennt ist, so sind \(p\) und \(q\) eindeutige Functionen, wie weit man auch das Gebiet derselben ausdehnen mag. Ihre charakteristische Eigenschaft ist, dass sie bei bestimmten linearen Transformationen, die sich auf \(\varrho\) primitive zurückführen lassen, unverändert bleiben.

Die Functionen \(y_1\) und \(y_2\), als deren Quotient \(x\) dargestellt wird, haben jetzt nur einen singulären Punkt, nämlich die ausgezeichnete Stelle \((g_0,h_0)\), behalten aber auch an dieser den Charakter ganzer Functionen. Hier ist nämlich, da \(\sigma=\varrho-1\),
\[y_1'=\tau^{\varrho}\mathfrak{P}_1(\tau),\quad y_2'=\tau^{\varrho-1}\mathfrak{P}_2(\tau).\]
An jeder anderen Stelle dagegen:
\[y_1'=\tau\mathfrak{P}_1(\tau),\quad y_2'=\mathfrak{P}_2(\tau).\]
Für \(\varrho=1\) nimmt die Differentialgleichung folgende Form an:
\[\frac{d^{2}y}{du^{2}}+cy=0,\] \NFolio{SC77}{347}wo \(u\) das Integral erster Gattung, \(c\) eine Constante bedeutet. Denn setzen wir \(w=u\), so ist an jeder Stelle des Gebildes \(\mu=0\) und deshalb auch \(\varphi(p,q)=0\); \(\psi(p,q)\) aber kann nur an der ausgezeichneten Stelle \((g_0,h_0)\) unendlich werden. An dieser aber muss die Entwickelung von \(\psi(p,q)\) mit folgenden Gliedern beginnen:
\[\psi(p,q)=\sigma(\sigma+1)u^{-2}+\sigma A_0u^{-1}+\text{etc.}\]
Nun ist aber \(\sigma=\varrho-1=0\); folglich kann \(\psi\) an keiner Stelle unendlich gross werden und muss somit eine Constante sein. Zwei particuläre Integrale dieser Gleichung sind
\[y'=e^{u\sqrt{-c}}\text{ und }y''=e^{-u\sqrt{-c}}.\]
Der Quotient beider muss eine lineare Function von \(x\) sein; wir erhalten also:
\[\begin{gathered}\sqrt{-e}\Sic{19}u=\frac{1}{2}\log\frac{\alpha x+\beta}{\gamma x+\delta},\\ du\Sic{20}=\int\frac{dp}{\sqrt{R(p)}},\quad q^{2}=R(p).\end{gathered}\]

Bezeichnen wir mit \(2\omega\) die reelle, mit \(2\omega'\) die imaginäre Periode des Integrals \(u\), so muss \(\log\frac{\alpha x+\beta}{\gamma x+\delta}\) sich um \(\pm2\pi i\) vermehren, wenn \(u\) in \(u+2\omega\) übergeht. Daraus folgt:
\[\begin{gathered}\sqrt{-c}2\omega=\pi i,\\ \text{oder: }c=\frac{\pi^{2}}{4\omega^{2}}.\end{gathered}\]
Die Differentialgleichung für \(y_1\) und \(y_2\) lautet also vollständig:
\[\frac{d^{2}y}{du^{2}}+\frac{\pi^{2}}{4\omega^{2}}y=0.\]

In dem Falle \(\varrho=2\), wo das Gebiet \(A\) von drei Kreisen begrenzt ist, können wir für \(\mathfrak{G}(p,q)=0\) die Normalgleichung vom Range 2:
\[q^{2}=4p^{5}-g_2p^{3}-g_3p^{2}-g_4p-g_5=R(p)\]
setzen, und für \(w\) das Integral erster Gattung:
\[w=\int\frac{dp}{\sqrt{R(p)}}.\]

Hier ist \(\mu\) nur an der unendlich fernen Stelle von Null verschieden, und zwar ist hier \(\mu=2\). Wenn wir daher diese als die ausgezeichnete annehmen, \NFolio{SC77}{348}so ist \(\varphi=0\) und \(\psi(p,q)\) eine ganze Function von \(p\) und \(q\), da sie nur für unendlich grosse Werthe von \(p\) und \(q\) unendlich wird.

Wir setzen, um die Entwickelung von \(\psi\) in der Nähe dieser Stelle zu erhalten, \(p=\tau^{-2}\). Dann geht, durch Einführung des Differentials \(d\tau\), die Gleichung für \(y\) in folgende über:
\[\frac{d^{2}y}{d\tau^{2}}+A\frac{dy}{d\tau}+By=0,\]
wo
\[\begin{aligned}A&=-\frac{d}{d\tau}\log\left(\frac{dw}{d\tau}\right)=-2\tau^{-1}+A_0+A_1\tau+\text{etc.},\\ B&=\psi\left(\frac{dw}{d\tau}\right)^{2}=2\tau^{-2}+A_0\tau^{-1}+\text{etc.}\end{aligned}\]
ist. Nun ist offenbar \(q\) eine ungerade, \(\frac{dw}{d\tau}\) eine gerade Function von \(\tau\). Daraus folgt, dass auch \(A\) ungerade und deshalb \(A_0=0\) ist. \(\frac{dw}{d\tau}\) beginnt mit dem Gliede \(-\tau^{-2}\Sic{21}\); es ist also
\[\psi=2\tau^{-6}+c_1\tau^{-4}+c_2\tau^{-3}+\text{etc.}\]
Hieraus folgt, dass \(\psi\) diese Form haben muss:
\[\psi=2p^{3}+h_1p^{2}+h_2p+h_3.\]
Die Differentialgleichung wird also folgende:
\[\frac{d^{2}y}{dw^{2}}+(2p^{3}+h_1p^{2}+h_2p+h_3)y=0.\]

Es möge dieselbe Untersuchung noch für den Fall \(\varrho=3\) durchgeführt werden. Hier kann die Normalgleichung, welche nur ein unendlich fernes Element besitzt, drei verschiedene Formen annehmen:
\[\mathfrak{G}(p,q)=q^{2}-R(p)\Sic{22}, \tag{I.}\]
wo
\[R(p)=p^{7}+g_2p^{5}+\cdots+g_7\]
ist.
\[\mathfrak{G}(p,q)=q^{3}+G_2(p)q-G_3(p)=0, \tag{II.}\]
wo
\[\begin{aligned}G_2(p)&=g_1p^{2}+g_2p+g_3,\\ G_3(p)&=p^{4}+g_2'p^{2}+g_3'p+g_4'.\end{aligned}\]
\[\mathfrak{G}(p,q)=q^{3}-gq^{2}+pF(p)q-p^{2}G(p)=0, \tag{III.}\]
wo \(g\) eine Constante,
\[\begin{aligned}F(p)&=g_1p^{2}+g_2p+g_3,\\ G(p)&=p^{3}+g_1'p^{2}+g_2'p+g_3'\end{aligned}\]
ist.

\NFolio{SC77}{349}Die beiden ersten Fälle haben das Gemeinsame, dass die Gleichung keinen Doppelpunkt besitzt; woraus folgt, dass jede rationale Function von \(p\) und \(q\), welche nur an der unendlich fernen Stelle des Gebildes unendlich gross wird, sich als ganze Function dieser Grössen darstellen lassen muss. Wir können in diesen beiden Fällen
\[dw=\frac{dp}{\frac{\partial}{\partial q}\mathfrak{G}(p,q)}\]
setzen; nehmen wir dann \(p=\infty\), \(q=\infty\) als die ausgezeichnete Stelle, so ist \(\mu_0=4\), und für jede andere Stelle \(\mu=0\). Daraus folgt, dass die Gleichung für \(y\) die Form hat:
\[\frac{d^{2}y}{dw^{2}}+\psi(p,q)y=0,\]
wo \(\psi(p,q)\) eine ganze Function von \(p\) und \(q\) bedeutet, und zwar von dem zehnten Grade, da \(\frac{dw}{d\tau}\) von der vierten Ordnung unendlich klein, \(\psi\left(\frac{dw}{d\tau}\right)^{2}\) aber von der zweiten Ordnung unendlich gross wird. Es muss in Folge dessen im ersten Falle
\[\psi(p,q)=h_0p^{5}+h_1p^{4}+\cdots+h_5+(h_0'p+h_1')q,\]
im zweiten:
\[\psi(p,q)=hq^{2}+(h_0p^{2}+h_1p+h_2)q+h_0'p^{3}+\cdots+h_3'\]
sein. Von den acht Coefficienten \(h\) lassen sich zwei bestimmen durch die Formel
\[\psi\left(\frac{dw}{d\tau}\right)^{2}=\sigma(\sigma-\lambda_0)\tau^{-2}+(\sigma A_0+(\lambda_0+1)c_1)\tau^{-1}+\text{etc.}\]
Diese nimmt hier, da \(\sigma=\varrho-1=2\), \(\lambda_0=-1\) ist, folgende Gestalt an:
\[\psi\left(\frac{dw}{d\tau}\right)^{2}=6\tau^{-2}+2A_0\tau^{-1}+\text{etc.}\]
Wir können für das erstere Gebilde, wo \(p\) an der unendlich fernen Stelle von der zweiten Ordnung unendlich wird, setzen: \(p=\tau^{-2}\), und ebenso für das zweite: \(p=\tau^{-3}\); dann wird \(A_0=0\),
\[\begin{aligned}\frac{dw}{d\tau}&=-\tau^{4}+\alpha\tau^{6}+\beta\tau^{7}+\text{etc.},\\ \psi(p,q)&=6\tau^{-10}+c_1\tau^{-8}+c_2\tau^{-7}+\text{etc.}\end{aligned}\]
Hieraus ergiebt sich in beiden Fällen:
\[h_0=6,\quad h_0'=0.\]

\NFolio{SC77}{350}Es bleibt noch der dritte Fall übrig. Dieser ist allgemeiner als die beiden vorigen, weil nur in diesem die Gleichung \(\mathfrak{G}(p,q)=0\) die volle Anzahl wesentlicher Constanten, nämlich 6, enthält. Hier setzen wir
\[dw=\frac{pdp}{\frac{\partial}{\partial q}\mathfrak{G}(p,q)}.\]
Dies ist ein Integral erster Gattung. Die Entwickelung von \(\frac{dw}{d\tau}\) an der unendlich fernen Stelle beginnt, wenn wir dort \(p=\tau^{-3}\) setzen, mit \(-\tau^{3}\); da nun \(\sum\mu=4\) ist, so muss noch eine Stelle \(g_1h_1\) vorhanden sein, für welche \(\mu=1\) ist. Dies ist die Stelle \(p=0\), \(q=g\).

Wir haben also ein Integral dritter Gattung \(\vartheta\) zu bilden, welches sich an dieser Stelle in folgender Weise entwickeln lässt:
\[\vartheta=\frac{1}{2}\log\tau+\vartheta_0+\vartheta_1\tau+\text{etc.},\]
und an der unendlich fernen Stelle:
\[\vartheta=-\frac{1}{2}\log\tau+\vartheta_0'+\vartheta_1'\tau+\text{etc.},\]
sonst aber überall den Charakter einer ganzen Function hat. Ein solches ist
\[\vartheta=\frac{1}{2}\int\frac{q^{2}dp}{p\frac{\partial}{\partial q}\mathfrak{G}(p,q)}=\frac{1}{2}\int\frac{q^{2}dw}{p^{2}}.\]
Es ist also
\[\varphi(p,q)=\frac{q^{2}}{p^{2}}.\]
\(\psi(p,q)\) kann ausser an der unendlich fernen Stelle nur unendlich werden für \(p=0\), \(q=g\), und zwar da \(\psi\left(\frac{dw}{d\tau}\right)^{2}\) an dieser letzteren Stelle nur ganze\Sic{23} Potenzen von \(\tau\) enthalten darf, von nicht höherer als der zweiten Ordnung. An der ausgezeichneten Stelle \(p=\infty\), \(q=\infty\) wird dagegen \(\psi\) von der achten Ordnung unendlich, da \(\frac{dw}{d\tau}\) mit \(-\tau^{3}\) anfängt.

\(p^{2}\psi(p,q)=F(p,q)\) ist also eine Function, die nur an der unendlich fernen Stelle unendlich wird, und die an dem Doppelpunkte des Gebildes: \(p=0\), \(q=0\) von der zweiten Ordnung unendlich klein wird. Eine solche Function muss sich darstellen in der Form:
\[F(p,q)=p^{2}L(p)+pqM(p)+q^{2}N(p),\]
wo \(L\), \(M\), \(N\) ganze Functionen von \(p\) bedeuten. Ferner, da, für unendlich grosse Werthe von \(p\) und \(q\), \(F(p,q)\) von der vierzehnten Ordnung unendlich \NFolio{SC77}{351}wird, müssen \(L(p)\) und \(M(p)\) vom zweiten, \(N(p)\) vom ersten Grade sein. Wir erhalten also:
\[F(p,q)=(h_0p+h_1)q^{2}+(h_0'p^{3}+h_1'p^{2}+h_2'p)q+h_0''p^{4}+h_1''p^{3}+h_2''p^{2}.\]

Von diesen acht Coefficienten werden wiederum zwei durch die für unendlich grosse Werthe von \(p\) und \(q\) geltende Formel
\[\psi\left(\frac{dw}{d\tau}\right)^{2}=6\tau^{-2}+2A_0\tau^{-1}+\text{etc.}\]
bestimmt, und zwar ergiebt die Entwickelung:
\[h_0'=6,\quad h_0=-2g_1.\]
Wir bekommen also folgende Differentialgleichung:
\[p^{2}\frac{d^{2}y}{dw^{2}}+q^{2}\frac{dy}{dw}+F(p,q)y=0,\]
\(p\) und \(q\) sind durch die Gleichung
\[\mathfrak{G}(p,q)=q^{3}-gq^{2}+(g_1p^{3}+g_2p^{2}+g_3p)q-(p^{5}+g_1'p^{4}+g_2'p^{3}+g_3'p^{2})=0\]
verbunden,
\[F(p,q)=(-2g_1p+h_1)q^{2}+(6p^{3}+h_1'p^{2}+h_2'p)q+h_0''p^{4}+h_1''p^{3}+h_2''p^{2}\]
und
\[dw=\frac{dp}{\mathfrak{G}_2}\Sic{24},\]
wenn \(\mathfrak{G}_2\) die Ableitung von \(\mathfrak{G}(p,q)\) nach \(q\) bedeutet.

\Right{Berlin, 1877.}
\selectlanguage{german}\frenchspacing
\UnitStart{2}{No. 2}{2. Eine specielle Function (1887)}
\Source{\emph{J.\ reine angew.\ Math.} 101 (1887), pp.~227--272. See \href{https://archive.org/details/abelstheoremalli00bake/page/343/mode/1up}{H.~F.~Baker (1897), ch.~XII}, English account.}
\PaperTitle{\NFolio{SC87}{227}Ueber eine specielle Function, welche bei einer bestimmten linearen Transformation ihres Arguments unverändert bleibt.}
\Center{(Von Herrn \emph{F. Schottky} in Zürich.)}
Am Schluss der Arbeit: „Ueber conforme Abbildung mehrfach zusammenhängender ebener Flächen“\Fn{Dieses Journal Bd. 83, S. 300--351.} hatte ich die Aufgabe behandelt, diejenigen Functionen einer Variabeln \(x\) zu bestimmen, welche auf \(\varrho+1\) gegebenen Kreisen reelle Werthe annehmen und in dem Gebiet, das durch diese Kreise begrenzt wird, den Charakter eindeutiger rationaler Functionen haben. Alle diese Functionen sind durch algebraische Gleichungen unter einander verbunden, und es ist möglich, zwei derselben \(p\), \(q\) so auszuwählen, dass alle übrigen rational durch \(p\) und \(q\) dargestellt werden können; \(x\) selbst, eine unendlich-vieldeutige transcendente Function von \(p\) und \(q\), genügt einer Differentialgleichung dritter Ordnung.

Die Kreise seien \(K_0\), \(K_1\), \(\ldots\) \(K_{\varrho}\). Aus der Bedingung, dass \(F(x)\) längs \(K_0\) reelle Werthe besitzt, folgt, dass \(F(x)\) conjugirte Werthe hat in zwei Punkten \(x\), \(x'\), die einander in Bezug auf den Kreis \(K_0\) vermöge der Transformation der reciproken Radien entsprechen. Beschränkt man nun \(x'\) auf einen der Kreise \(K_{\alpha}\) \((\alpha=1,2,\ldots\varrho)\), so wird \(x\) beschränkt auf einen Kreis \(K_{\alpha'}\), der innerhalb \(K_0\) liegt. Nun ist \(F(x')\) reell, \(F(x)\) und \(F(x')\) haben conjugirte Werthe; folglich ist \(F(x')=F(x)\). Ferner ist \(x\) mit dem zu \(x'\) conjugirten Werthe \(y'\) durch eine bilineare Gleichung verbunden --- die Gleichung für die Transformation der reciproken Radien. Andererseits ist aber \(x'\) mit \(y'\) durch eine ebensolche Gleichung verbunden, da \(x'\) auf den Kreis \(K_{\alpha}\) beschränkt ist. Dadurch ist eine linear-gebrochene Function \(x'=f_{\alpha}(x)\) definirt, die den Kreis \(K_{\alpha'}\) in \(K_{\alpha}\) überführt, und die Function \(F(x)\) besitzt die Eigenschaft, durch die \(\varrho\) verschiedenen Substitutionen \(x'=f_{\alpha}(x)\) für \(x\) nicht geändert zu werden.

\NFolio{SC87}{228}Herr \emph{Poincaré} hat in seinen Untersuchungen über die eindeutigen Functionen mit linearen Substitutionen an Stelle des Abbildungsproblems ein allgemeineres gesetzt. Dadurch sind wir hier im Stande, Functionen zu betrachten, die im Wesentlichen die gleichen Eigenschaften haben, wie die eben erwähnten, sich aber dadurch unterscheiden, dass constante Parameter, die beim Abbildungsproblem nothwendig als reelle Grössen aufgefasst werden müssen, hier auch complexe Werthe haben können. Für diese Functionen sollen hier einige Entwickelungen gegeben werden. Namentlich wird eine Function \(E(x,\xi)\) aufgestellt, der für \(\varrho=1\), wenn man \(0\) und \(\infty\) als Doppelpunkte der Substitution wählt, das bekannte Product
\[(x-\xi)\prod_{n=1}^{\infty}\frac{(x-\xi q^{n})(\xi-xq^{n})}{(x-xq^{n})(\xi-\xi q^{n})}\]
entspricht. Für \(\varrho>1\) besteht allerdings ein wesentlicher Unterschied zwischen dieser und den Thetafunctionen; indem zwar \(E(x,\xi)=0\) wird nur für einen Werth \(x=\xi\) und die congruenten, aber an einer Stelle unendlich gross (dagegen nicht an den congruenten). Es hat dies einen Einfluss auf die Eigenschaften der Function, der nicht dadurch gehoben wird, dass man diese Stelle mit einer wesentlich singulären zusammenfallen lässt. Neben diesen treten auch die Thetafunctionen auf, als solche, die für \(\varrho\) Punktgruppen verschwinden; ein Productausdruck für diese freilich hat sich hier nicht ergeben. --- Diejenige Function, welche der mit der Aufgabe zusammenhängenden linearen Differentialgleichung genügt, lässt sich auffassen als Quotient einer Thetafunction durch \(E(x,\xi)\).

\Head{\SecKey{2-s1}§ 1.}
Wir nehmen\Fn{Vgl. \emph{H. Poincaré}, Mémoire sur les groupes kleinéens, § 7, Acta math. Bd. 3, S. 75--76.} in der Ebene \(x\) \(2\varrho\) Kreise an, deren Flächen sich weder decken noch berühren. Diese Linien ordnen wir paarweise einander zu:
\[K_1,\ K_{1'};\quad K_2,\ K_{2'},\ \ldots\ K_{\varrho},\ K_{\varrho'}.\]

Das unendlich grosse Gebiet der Ebene, welches nach Ausschluss der \(2\varrho\) Kreisflächen übrig bleibt, nennen wir Nullgebiet oder Nullfläche; und zwar möge bei jedem der \(\varrho\) Kreispaare, welche die Begrenzung der Nullfläche bilden, der eine, gleichgültig welcher, noch zu diesem Gebiet hinzu gerechnet werden, der andere nicht. Im Zusammenhang mit dieser \NFolio{SC87}{229}Figur mögen ferner \(2\varrho\) lineare gebrochene Functionen
\[f_1(x),\ f_{1'}(x);\quad f_2(x),\ f_{2'}(x),\ \ldots\ f_{\varrho}(x),\ f_{\varrho'}(x)\]
eingeführt werden, die folgenden Bedingungen genügen: \(f_1(x)\) sei so gewählt, dass jedem Punkte \(x\) der Linie \(K_{1'}\) ein Punkt \(f_1(x)\) der Linie \(K_1\) entspricht, dagegen jedem \(x\) ausserhalb \(K_{1'}\) ein \(f_1(x)\) innerhalb \(K_1\). --- Diese Art der Transformation eines Kreises in einen andern nennen wir negativ; bei positiver würde dem Innern des einen Kreises auch wieder das Innere des andern entsprechen. --- Es wird hierdurch \(f_1(x)\) nur bestimmt bis auf drei reelle Constanten, die willkürlich angenommen werden können.

Unter \(f_{1'}(x)\) verstehen wir dann die zu \(f_1(x)\) inverse Function; sodass gleichzeitig
\[y=f_1(x)\text{ und }x=f_{1'}(y)\]
ist. \(f_{1'}\) führt dann, ebenfalls negativ, den Kreis \(K_1\) in \(K_{1'}\) über.

In der gleichen Weise denken wir uns die \(2\varrho-2\) übrigen Functionen gewählt. Ist dann \(\alpha\) einer der \(2\varrho\) Indices \(1\), \(2\), \(\ldots\) \(\varrho\), \(1'\), \(2'\), \(\ldots\) \(\varrho'\), so existirt in derselben Reihe ein entgegengesetzter \(\alpha'\), sodass \(f_{\alpha}\), \(f_{\alpha'}\) inverse Functionen sind. Nimmt man \(x\) auf dem Kreise \(K_{\alpha'}\) an, so ist \(f_{\alpha}(x)\) ein Punkt des Kreises \(K_{\alpha}\). Ist dagegen \(x\) ein Punkt ausserhalb \(K_{\alpha'}\), so liegt \(f_{\alpha}(x)\) im Innern des Kreises \(K_{\alpha}\). --- Ist \(\alpha=1'\), so ist natürlich \(\alpha'=1\).

Alle Werthe, die man aus einem gegebenen \(x\), durch diese \(2\varrho\) Substitutionen und deren Wiederholung erhält, sollen congruent genannt und in folgender Weise bezeichnet werden: der Werth \(f_{\mu}(x)\) durch \(x_{\mu}\), \(f_{\lambda}(x_{\mu})\) mit \(x_{\lambda\mu}\), \(f_{\varkappa}(x_{\lambda\mu})\) mit \(x_{\varkappa\lambda\mu}\) u. s. f. Jeder zu \(x\) congruente Werth wird demnach bezeichnet durch eine Combination \(m\) der \(2\varrho\) Elemente
\[1,\quad2,\quad\ldots\quad\varrho,\quad1',\quad2',\quad\ldots\quad\varrho'.\]

Auszuschliessen sind hierbei solche Combinationen, in denen zwei unmittelbar auf einander folgende Elemente entgegengesetzt sind, d. h. inverse Substitutionen bezeichnen. Denn offenbar kann \(x_{\lambda\lambda'}\) durch \(x\), \(x_{\varkappa\lambda\lambda'}\) durch \(x_{\varkappa}\) ersetzt werden, u. s. f.; \(f_0(x)\) möge \(x\) selbst bezeichnen.

Zu jedem Index \(m\) giebt es einen entgegengesetzten \(m'\), sodass gleichzeitig
\[f_m(x)=y,\quad f_{m'}(y)=x\]
ist, und zu je zweien \(m\), \(n\) einen dritten, \(p\), sodass, wenn
\[f_n(x)=y,\quad f_m(y)=z,\] \NFolio{SC87}{230}gleichzeitig
\[f_p(x)=z\]
ist. Dieser möge mit \(mn\) bezeichnet werden, sodass allgemein \(f_m(x_n)=x_{mn}\) ist.

Einen Index \(m\), der aus \(h\) Elementen besteht, nennen wir einen Index \(h^{\text{ter}}\) Stufe. Zu einem Index \(m\) erhält man den entgegengesetzten, indem man jedes Element durch das entgegengesetzte ersetzt und die Reihenfolge umkehrt. Entgegengesetzte Indices sind also von gleicher Stufe. Ist ferner \(m\) von der \(h^{\text{ten}}\), \(n\) von der \(k^{\text{ten}}\) Stufe, so wird \(mn\) von der \((h+k)^{\text{ten}}\) Stufe sein, wenn das letzte Element von \(m\) und das erste von \(n\) nicht entgegengesetzt sind. Tritt aber dieser letztere Fall ein, so erniedrigt sich die Stufe von \(mn\) um eine gerade Zahl.

Fügt man zu einem Index \(m\) der \(h^{\text{ten}}\) Stufe der Reihe nach alle \(2\varrho\) Elemente hinzu, so erhält man \(2\varrho\) neue Indices \(m\varkappa\), von denen einer von der \((h-1)^{\text{ten}}\) Stufe, die übrigen von der \((h+1)^{\text{ten}}\) Stufe sind. Wir wollen diese die zu \(m\) benachbarten Indices nennen, und zwar denjenigen, welcher von niedrigerer Stufe ist, als den \(m\) vorangehenden, die übrigen \(2\varrho-1\) als die auf \(m\) folgenden bezeichnen. So ist zunächst leicht zu erkennen, dass die Anzahl der Indices \(h^{\text{ter}}\) Stufe \(=2\varrho(2\varrho-1)^{h-1}\) ist.

Beschränkt man \(x\) auf die Nullfläche, so wird \(x_m=f_m(x)\) beschränkt auf eine Fläche, die der Nullfläche conform ist und gleichfalls von \(2\varrho\) Kreisen begrenzt wird. Diese nennen wir die Fläche \((m)\). Nehmen wir zunächst für \(m\) einen Index \(\alpha\) der Reihe \(1\), \(1'\), \(\ldots\) \(\varrho\), \(\varrho'\). Liegt \(x\) im Innern des Nullgebiets, also ausserhalb \(K_{\alpha'}\), so liegt \(x_{\alpha}\) innerhalb \(K_{\alpha}\); und liegt \(x\) auf der Grenzlinie \(K_{\alpha'}\), so liegt \(x_{\alpha}\) auf dem Kreise \(K_{\alpha}\). Daraus folgt: das Gebiet \((\alpha)\) wird umschlossen von dem Kreise \(K_{\alpha}\); letzterer ist die gemeinsame Grenze der Gebiete \((0)\) und \((\alpha)\). Der Kreis selbst gehört entweder dem einen oder dem andern Gebiete an, aber nicht beiden zugleich. Denn gehört \(K_{\alpha}\) noch zum Nullgebiet, so gehört der Kreis \(K_{\alpha'}\) nicht dazu, also auch \(K_{\alpha}\) nicht zum Gebiete \((\alpha)\); gehört aber \(K_{\alpha}\) nicht zum Nullgebiet, so gehört \(K_{\alpha'}\) dazu, folglich \(K_{\alpha}\) zum Gebiete \((\alpha)\).

Ist nun \(m\) ein beliebiger Index, so gehen durch die gleiche Transformation \(f_m\) die Gebiete \((0)\) und \((\alpha)\) über in \((m)\) und \((m\alpha)\); benachbarten Indices entsprechen also auch benachbarte Gebiete. Macht man die Voraussetzung, dass \((m)\) umschlossen werde von demjenigen Gebiete, welches dem vorangehenden Index entspricht, so müssen, da es nur ein umschliessendes Gebiet geben kann, die \(2\varrho-1\) übrigen Gebiete \((m\varkappa)\) selbst von \((m)\) umschlossen \NFolio{SC87}{231}werden. Wenn also alle Flächen \((m)\) \(h^{\text{ter}}\) Stufe umschlossen werden von Flächen \((h-1)^{\text{ter}}\), so werden alle Flächen \((h+1)^{\text{ter}}\) Stufe umschlossen von Flächen \(h^{\text{ter}}\) Stufe. Alle \(2\varrho\) Flächen erster Stufe werden umschlossen vom Nullgebiet; folglich wird jede Fläche \(h^{\text{ter}}\) Stufe umschlossen von derjenigen Fläche, die dem vorangehenden Index entspricht. Z. B. \((\alpha\beta\gamma)\) von \((\alpha\beta)\), \((\alpha\beta)\) von \((\alpha)\), dieses Gebiet von der Nullfläche.

Den Kreis, der das Gebiet \((m)\) umschliesst, bezeichnen wir allgemein mit \(K_m\). Vom Gebiete \((\alpha\beta\gamma)\) gelangt man durch den Kreis \(K_{\alpha\beta\gamma}\) nach \((\alpha\beta)\), von hier durch \(K_{\alpha\beta}\) nach \((\alpha)\), von \((\alpha)\) durch \(K_{\alpha}\) in die Nullfläche. Allgemein kann man aus einer Fläche \(h^{\text{ter}}\) Stufe nach der Nullfläche gelangen auf einer Linie, die nicht mehr als \(h\) Kreise trifft. Das erste Element eines Index \(m\) bezeichnet denjenigen Grundkreis, innerhalb dessen \(K_m\) liegt.

Jeder Kreis umschliesst nur Kreise höherer Stufe. Fasst man daher die Gesammtheit aller Kreise \(h^{\text{ter}}\) Stufe ins Auge, so liegt jeder ausserhalb des andern. Diese Kreise begrenzen also ein zusammenhängendes Gebiet \(G_h\), welches alle Flächen \((m)\) von niedrigerer Stufe als \(h\) und nur diese enthält. Von jedem Punkte von \(G_h\) kann man nach der Nullfläche gelangen, indem man höchstens \(h-1\) Kreise \(K_m\) durchschneidet. Also ist es immer möglich, zwei beliebige Punkte \(\xi\), \(\eta\) von \(G_h\) durch eine Linie zu verbinden, die nicht mehr als \(2h-2\) Kreise trifft.

\Head{\SecKey{2-s2}§ 2.}
Es lässt sich folgender Satz beweisen:

\noindent Wenn es möglich ist, die Nullfläche durch eine Anzahl neuer Kreise \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\) \(\mathfrak{K}_n\), die sich weder gegenseitig noch mit den \(2\varrho\) gegebenen schneiden, in eine Reihe nur dreifach zusammenhängender Gebiete zu zerlegen, so ist die Summe der Radien aller Kreise \(K_m\) eine endliche\Fn{Die allgemein gültigen Convergenzbetrachtungen von Herrn \emph{Poincaré} sind von einer solchen Beschränkung frei; sie beweisen aber nur, dass die Kreisflächen, also die Quadrate der Radien, eine endliche Summe haben. Vgl. \emph{H. Poincaré}, Mémoire sur les fonctions \emph{Fuchs}iennes, § 1, Acta math. Bd. 2, S. 193.}.

Um das Wesen dieser Voraussetzung deutlich zu machen, betrachten wir zwei besondere Fälle.

I. Es werde eine Reihe von mindestens vier Kreisen angenommen, deren Flächen sich weder decken noch berühren, und deren Mittelpunkte \NFolio{SC87}{232}auf einer Geraden liegen. Der Reihenfolge der Mittelpunkte auf der Geraden entspreche die Bezeichnung \(K_1\), \(K_2\), \(\ldots\) \(K_r\). Dann lässt sich sicher ein Kreis \(\overline{K}_1\) construiren, dessen Mittelpunkt auf der gleichen Geraden liegt und der \(K_1\), \(K_2\) umschliesst, \(K_3\) und die folgenden ausschliesst; ferner in derselben Weise ein zweiter \(\overline{K}_2\), der \(\overline{K}_1\) und \(K_3\) umschliesst, die auf \(K_3\) folgenden ausschliesst u. s. f. So kann man fortfahren bis zu einem letzten Hülfskreise \(\overline{K}_{r-3}\), ausserhalb dessen nur noch \(K_{r-1}\) und \(K_r\) liegen. Auf diese Weise erhält man eine Reihe von Hülfskreisen, deren jeder von dem folgenden umschlossen wird. Zwischen zwei auf einander folgenden liegt immer nur einer der \(r\) gegebenen Kreise, dagegen schliesst der innerste zwei Kreise \(K_1\), \(K_2\) ein, der äusserste zwei, \(K_{r-1}\) und \(K_r\), aus. Es wird also vermöge der Hülfskreise \(\overline{K}\) das durch \(K_1\), \(\ldots\) \(K_r\) begrenzte Gebiet zerlegt in \(r-2\) Theilgebiete, deren jedes nur von drei Kreisen begrenzt ist; eins davon, das letzte, ist natürlich unendlich gross.

II. Wir nehmen eine endliche Anzahl von Punkten, und zwar wieder mindestens vier, beliebig in der Ebene an. Es ist dann sicher möglich, einen Kreis \(\overline{K}_1\) zu construiren, der durch keinen der gegebenen Punkte hindurchgeht und zwei derselben umschliesst, die übrigen ausschliesst. Dann ist es ebenfalls möglich, einen zweiten Kreis \(\overline{K}_2\) zu ziehen, der \(\overline{K}_1\) und einen dritten Punkt umschliesst, die übrigen ausschliesst; u. s. f. Es lässt sich also wieder eine Folge von Kreisen construiren, sodass jeder von dem folgenden umschlossen wird, zwischen je zwei auf einander folgenden nur ein Punkt liegt, und der innerste Kreis zwei Punkte umschliesst, der äusserste zwei ausschliesst. Ersetzt man jetzt die gegebenen Punkte durch Kreise mit hinlänglich kleinen Radien, so bekommt man genau wie vorhin eine Folge dreifach zusammenhängender Gebiete; die Mittelpunkte von \(K_1\), \(K_2\), \(\ldots\) \(K_r\) sind aber willkürlich angenommen.

Man sieht demnach, dass die Voraussetzung sich erfüllen lässt, wenn die Mittelpunkte der Kreise \(K_1\), \(K_{1'}\), \(\ldots\) \(K_{\varrho}\), \(K_{\varrho'}\) auf einer Geraden liegen. Liegen die Mittelpunkte nicht auf einer Geraden, so kann unter Umständen, damit die Construction ausführbar wird, eine neue Ungleichheitsbedingung nöthig werden, welche die Grösse der Radien beschränkt. Allerdings giebt es Fälle, in denen die Construction der Hülfskreise nicht ausgeführt werden kann. Für diese muss ich die Frage, ob der Satz gilt, unentschieden lassen.

Wir gehen jetzt zum Beweise über. Nimmt man die Voraussetzung \NFolio{SC87}{233}als erfüllt an und denkt sich nun auch die entsprechenden Kreise in jedem der Gebiete \((m)\), so wird hierdurch die ganze Ebene, soweit sie vorher bedeckt war durch die Flächen \((m)\), zerlegt in eine Schaar dreifach zusammenhängender Flächen, deren jede einem Theilgebiet der Nullfläche vermöge einer linearen Substitution conform ist. Mit Ausnahme einer einzigen, die unendlich gross ist, wird jede von einem Kreise umschlossen und umschliesst selbst zwei andere Kreise. --- Nun gilt der Satz:

Sind \(R\), \(r\) die Radien zweier Kreise in der Ebene \(x\), \(e\) die Entfernung ihrer Mittelpunkte, so ist
\[\frac{(R^{2}+r^{2}-e^{2})^{2}}{4R^{2}r^{2}}-1=K\]
ein Ausdruck, der durch lineare Transformation von \(x\) seine Bedeutung nicht ändert\Fn{Dies ist offenbar richtig, wenn die Kreise sich schneiden; denn dann ist \(K=-\sin^{2}\varphi\), und \(\varphi\) der Winkel, unter dem beide Kreise zusammentreffen. Dieser bleibt bekanntlich bei linearer Abbildung ungeändert. Denkt man sich im allgemeinen Falle die Gleichungen der beiden Kreise aufgestellt in rechtwinkligen Coordinaten, so ist \(K\) sicher eine rationale Function der Coefficienten dieser Gleichungen: \[K=R(c,c',\ldots).\] Durch eine lineare Substitution erhält man zwei andere Kreise, deren Coefficienten rational sind in \(c\), \(c'\), etc. und den Coordinaten \(\gamma\), \(\gamma'\), etc. der Substitutionscoefficienten. Der Ausdruck \(K\), gebildet für diese beiden neuen Kreise, den wir mit \(\overline{K}\) bezeichnen wollen, kann also nur rational abhängen von den Grössen \(c\), \(c'\), etc. \(\gamma\), \(\gamma'\), etc. Wenn die Kreise sich schneiden, d. h. eine bestimmte Ungleichheitsbedingung besteht zwischen den \(c\), so ist \(K\Sic{25}\) unabhängig von den Grössen \(\gamma\). Dann muss \(\overline{K}\) aber auch unabhängig sein von den Substitutionscoefficienten, wenn die Ungleichheitsbedingung nicht besteht.}.

\(K\) ist \(0\), wenn die Kreise sich berühren, negativ, wenn sie sich schneiden, in jedem anderen Falle positiv, gleichviel ob der eine Kreis im Innern des anderen liegt oder beide ausserhalb einander.

Diesen Ausdruck \(K\) denken wir uns aufgestellt für je zwei der drei Kreise, welche irgend eins der \(n\) Theilgebiete der Nullfläche begrenzen. So bekommen wir \(3n\) charakteristische Constanten, deren jede einen positiven Werth hat. Die kleinste derselben sei \(\varkappa\). Wenn wir nun irgend eins der unendlich vielen dreifach zusammenhängenden Gebiete betrachten, und für zwei dasselbe begrenzende Kreise den Ausdruck \(K\) bilden, so muss dieser einer der \(3n\) charakteristischen Constanten gleich, also jedenfalls \(\geqq\varkappa\) sein.

Es sei \(R\) der Radius des umschliessenden Kreises, \(r\) der eines der \NFolio{SC87}{234}beiden eingeschlossenen, \(e\) die Entfernung der Mittelpunkte. Dann ist ausserdem \(R^{2}+r^{2}-e^{2}\) positiv; daher
\[R^{2}+r^{2}-e^{2}\geqq2Rr\sqrt{1+\varkappa}.\]
Ferner ist \(R-e>r\), also
\[R^{2}-2Re+e^{2}>r^{2};\]
somit
\[\begin{gathered}2R^{2}-2Re>2Rr\sqrt{1+\varkappa},\\ e<R-r\sqrt{1+\varkappa}.\end{gathered}\]
Dasselbe muss gelten für den umschliessenden und den anderen eingeschlossenen Kreis; es ist also:
\[e+e'<2R-(r+r')\sqrt{1+\varkappa},\]
wenn \(r\), \(r'\) die Radien der beiden eingeschlossenen Kreise sind, und \(e\), \(e'\) die Entfernungen ihrer Mittelpunkte vom Mittelpunkt des umschliessenden Kreises.

Nun ist aber, da von den beiden inneren Kreisen jeder ausserhalb des anderen liegt, die Summe der Radien \(r+r'\) kleiner als die gegenseitige Entfernung ihrer Mittelpunkte, also auch kleiner als \(e+e'\); man hat demnach
\[r+r'<e+e'<2R-(r+r')\sqrt{1+\varkappa}\]
oder, wenn
\[\frac{2}{1+\sqrt{1+\varkappa}}=\varepsilon\]
gesetzt wird:
\[r+r'<R\varepsilon,\]
wo \(\varepsilon\) eine positive Grösse bedeutet, die \(<1\) ist.

Betrachtet man nun die Gesammtheit der Radien aller unendlich vielen Kreise, die von einem mit dem Radius \(R\) umschlossen werden, so ist die Summe der beiden auf \(R\) zunächst folgenden Radien \(r+r'<R\varepsilon\). Dringt man in das Innere dieser beiden kleineren Kreise ein, so kommt man zu zwei Gebieten, für die dasselbe gilt. \(r\) und \(r'\) sind hier die Radien der umschliessenden Kreise. Die der vier umschlossenen sind demnach zusammengenommen kleiner als \(r\varepsilon+r'\varepsilon\), mithin kleiner als \(R\varepsilon^{2}\). Dann folgen, wenn man in diese vier Kreise eindringt, acht, deren Radiensumme \NFolio{SC87}{235}kleiner ist als \(R\varepsilon^{3}\), u. s. f. Die Summe der Radien aller unendlich vielen Kreise, welche innerhalb des einen mit dem Radius \(R\) liegen, ist demnach kleiner als
\[R\varepsilon+R\varepsilon^{2}+R\varepsilon^{3}+\text{etc.}\quad\text{in inf.}\quad=\frac{R\varepsilon}{1-\varepsilon}.\]
Da dies gilt für jeden Grundkreis, so ist der Satz bewiesen.

Ohne die Voraussetzung, welche diesem Beweise zu Grunde liegt, lässt sich auf dieselbe Art wenigstens zeigen, dass die Radien der Kreise \(K_m\) unbegrenzt abnehmen. Denkt man sich für je zwei Grundkreise den Ausdruck \(K\) gebildet und bezeichnet das Minimum dieser \(\frac{2\varrho(2\varrho-1)}{2}\) Werthe mit \(\varkappa\), so gilt für den Radius \(r\) eines Kreises \((h-1)^{\text{ter}}\Sic{26}\) Stufe und den des umschliessenden Kreises \(h^{\text{ter}}\) Stufe, \(R\), die Ungleichung
\[R^{2}+r^{2}-e^{2}>2\Sic{27}Rr\sqrt{1+\varkappa},\]
also auch
\[\begin{gathered}2R^{2}>2Rr\sqrt{1+\varkappa},\\ \frac{r}{R}<\frac{1}{\sqrt{1+\varkappa}}.\end{gathered}\]

Wenn man auf diese Weise fortschreitet, bis man zum Nullgebiet gelangt, und mit \(G\) den Radius des grössten unter den \(2\varrho\) gegebenen Kreisen bezeichnet, so folgt, dass der Radius jedes Kreises \(h^{\text{ter}}\) Stufe kleiner ist als
\[\frac{G}{(\sqrt{1+\varkappa})^{h-1}}.\]
Bestimmt man also eine reelle Zahl \(M\) durch die Gleichung
\[(\sqrt{1+\varkappa})^{M-1}\delta=G,\]
wo \(\delta\) eine beliebige positive Zahl bedeutet, so kann der Radius eines Kreises \(K_m\) nur dann \(\geqq\delta\) sein, wenn die Anzahl der Elemente von \(m\) kleiner als \(M\) ist. Die Anzahl dieser Kreise ist aber eine endliche.

Für den Fall \(\varrho=1\), wo nur zwei Grundkreise gegeben sind, ist der erste Beweis nicht anwendbar, aber hier genügt schon das letzte Resultat. Denn da in diesem Falle nur zwei Kreise \(h^{\text{ter}}\) Stufe existiren, so muss die Summe aller Radien kleiner sein als
\[2G\left(1+\frac{1}{\sqrt{1+\varkappa}}+\frac{1}{(\sqrt{1+\varkappa})^{2}}+\text{etc.}\right)\] \NFolio{SC87}{236}d. h. kleiner als
\[\frac{2G\sqrt{1+\varkappa}}{\sqrt{1+\varkappa}-1}.\]

\Head{\SecKey{2-s3}§ 3.}
Jeder Punkt \(X\) der Ebene, welcher keiner Fläche \((m)\) angehört, muss wenigstens im Innern eines bestimmten Grundkreises \(K_{\alpha}\) liegen; da er aber der Voraussetzung nach dem Gebiete \((\alpha)\) nicht angehört, so muss er im Innern eines der \(2\varrho-1\) auf \(K_{\alpha}\) folgenden Kreise \(K_{\alpha\beta}\) liegen. Dieser Schluss lässt sich unbegrenzt fortsetzen; daher wird durch einen solchen Punkt \(X\) eine unendliche Reihe von Elementen
\[\alpha\ \beta\ \gamma\ldots\quad\text{in inf.}\]
bestimmt, übrigens von der gleichen Beschaffenheit wie die endlichen Combinationen, dass nicht zwei entgegengesetzte Elemente direct auf einander folgen.

Jeder solchen willkürlich gebildeten Reihe entspricht auch immer ein und nur ein Punkt \(X\), der im Innern aller Kreise
\[K_{\alpha},\quad K_{\alpha\beta},\quad K_{\alpha\beta\gamma},\quad\text{etc.}\quad\text{in inf.}\]
liegt und somit keinem der Gebiete \((m)\) angehört; denn jeder Kreis liegt im Innern des vorhergehenden, und die Radien nehmen unbegrenzt ab.

Diese Punkte können wesentlich singuläre oder Grenzpunkte genannt werden aus folgendem Grunde. Ist \(x\) ein Punkt, der einem Gebiete \((m)\) \(h^{\text{ter}}\) Stufe angehört, und bildet man die Grössenreihe:
\[f_{\alpha}(x)=\overset{(1)}{u},\quad f_{\alpha\beta}(x)=\overset{(2)}{u},\quad f_{\alpha\beta\gamma}(x)=\overset{(3)}{u},\quad\text{etc.},\]
so convergirt diese gegen den von \(x\) unabhängigen Werth \(X\). Denn die Punkte
\[\overset{(1)}{u},\quad\overset{(2)}{u},\quad\overset{(3)}{u},\quad\text{etc.}\]
liegen der Reihe nach in den Gebieten
\[(\alpha m),\quad(\alpha\beta m),\quad(\alpha\beta\gamma m),\quad\text{etc.}\]
Durch die Zusammensetzung \(nm\) eines andern Index mit \(m\) können höchstens \(h\) Elemente von \(n\) aufgehoben werden; es liegt deswegen \(\overset{(h+1)}{u}\) innerhalb \(K_{\alpha}\), \(\overset{(h+2)}{u}\) innerhalb \(K_{\alpha\beta}\) u. s. f. Folglich ist
\[\overset{(h+k)}{u}-X\] \NFolio{SC87}{237}kleiner als der Diameter eines Kreises \(k^{\text{ter}}\) Stufe, mithin:
\[\operatorname*{Lim}_{k=\infty}(\overset{k}{u})=X.\]

Irgend ein endlicher Index \(m\) kann mit dem unendlich grossen zusammengesetzt werden:
\[(m\alpha\beta\gamma\ldots),\]
wobei eine Reduction vorzunehmen ist, wenn das letzte Element von \(m\) zu \(\alpha\) entgegengesetzt ist. Bezeichnet man diesen neuen Grenzpunkt mit \(Y\), so ist
\[Y=f_m(X);\]
denn es ist
\[Y=\operatorname{Lim}f_m(\overset{k}{u})=f_m(\operatorname{Lim}(\overset{k}{u}))=f_m(X).\]

Denkt man sich die sämmtlichen Kreise \(h^{\text{ter}}\) Stufe construirt, so kann man durch Vergrösserung von \(h\) bewirken, dass die Radien dieser Kreise, und sogar, wenn der Satz des vorigen Paragraphen gilt, die Summe der Flächen und Umfänge beliebig klein wird. Es umschliesst aber jeder solche Kreis unendlich viele Gebiete \((m)\) und unendlich viele singuläre Punkte. Daraus geht hervor, dass eine eindeutige analytische Function \(F(x)\), wenn sie die Eigenschaft besitzt: \(F(x_m)=F(x)\), bei der Annäherung an einen Grenzpunkt nothwendig unbestimmt werden muss.

Wichtig sind für uns besonders diejenigen singulären Punkte, deren Indices-Entwickelung von einem bestimmten Gliede an periodisch ist. Jedem endlichen Index \(m\) kann man einen derartigen Grenzpunkt \(\overset{m}{A}\) auf folgende Weise zuordnen:

Wenn das erste und letzte Element von \(m\) entgegengesetzt sind, so mögen beide fortgelassen werden. Mit dem so reducirten Index verfahre man in derselben Weise, und so fort; dann muss schliesslich eine Combination \(p\) übrig bleiben, deren letztes Element dem ersten nicht entgegengesetzt ist; diese nennen wir die Periode von \(m\). \(m\) selbst lässt sich dann in der Form darstellen: \(m=cpc'\), wo \(c\) und \(c'\) entgegengesetzte Indices sind, die auch \(0\) sein können. Unter \(\overset{(m)}{A}\) verstehen wir dann denjenigen singulären Punkt, dessen Entwickelung durch die Reihe
\[(cppp\text{ etc. in inf.})\]
gegeben ist. --- Hieraus folgt sofort, da \(c\), \(c'\) bei der Zusammensetzung \NFolio{SC87}{238}sich gegenseitig aufheben, dass
\[f_m(\overset{(m)}{A})=(cpc'cpp\ldots)=\overset{(m)}{A}\]
ist. --- Ist \(m'\) der zu \(m\) entgegengesetzte Index, so ist \(m'=cp'c'\), wo \(p'\) die zu \(p\) entgegengesetzte Periode bedeutet. \(\overset{(m')}{A}\) ist dann definirt durch die Entwickelung
\[(cp'p'p'\ldots)\]
und genügt der Gleichung
\[f_{m'}(\overset{m'}{A})=\overset{(m')}{A}.\]
Dieser Punkt möge mit \(\overset{m}{B}\) bezeichnet werden; sodass gleichzeitig
\[\overset{(m')}{A}=\overset{(m)}{B},\quad\overset{(m')}{B}=\overset{(m)}{A}\]
ist. Ist nun \(f_{m'}(x)=x\), so ist auch \(x=f_m(x)\); beide Werthe sind also Wurzeln der quadratischen Gleichung \(f_m(x)=x\), und beide sind verschieden. Denn da das letzte Element von \(p\) zum ersten nicht entgegengesetzt ist, so fangen \(p\) und \(p'\) mit verschiedenen Elementen an. Ist \(c=0\), so gehören beide Doppelpunkte verschiedenen Grundkreisen an; andernfalls liegen beide im Kreise \(K_c\), dies ist aber der letzte Kreis, der beide zugleich enthält.

Bezeichnet man mit \(m^{h}\) denjenigen Index, der durch \(h\)-fache Wiederholung von \(m\) hervorgeht, mit \(m^{-h}\) den in gleicher Weise aus \(m'\) gebildeten, so ist
\[m^{h}=cp^{h}c',\quad m^{-h}=cp'^{h}c'.\]
Daraus folgt, wenn \(x\) kein singulärer Punkt ist:
\[\operatorname*{Lim}_{h=+\infty}f_{m^{h}}(x)=\overset{(m)}{A},\quad\operatorname*{Lim}_{h=+\infty}f_{m^{-h}}(x)=\overset{(m)}{B}.\]
Da auf diese Weise die Doppelpunkte der Substitution \(f_m\) bekannt sind, so kann man ihre Gleichung in folgender Form schreiben:
\[\frac{f_m(x)-\overset{(m)}{A}}{f_m(x)-\overset{(m)}{B}}=\overset{(m)}{q}\frac{x-\overset{(m)}{A}}{x-\overset{(m)}{B}}.\]
Hieraus folgt, wenn \(\overset{(h)}{x}\) gesetzt wird für \(f_{m^{h}}(x)\):
\[\frac{\overset{(h)}{x}-\overset{(m)}{A}}{\overset{(h)}{x}-\overset{(m)}{B}}=(\overset{m}{q})^{h}\frac{x-\overset{(m)}{A}}{x-\overset{(m)}{B}},\] \NFolio{SC87}{239}und da \(\overset{(h)}{x}\) mit wachsendem \(h\) in \(\overset{(m)}{A}\) übergeht, so muss
\[|\overset{(m)}{q}|<1\]
sein. --- Entgegengesetzten Indices entsprechen übrigens gleiche Moduln \(\overset{(m)}{q}\).

\Head{\SecKey{2-s4}§ 4.}
Bei den folgenden Entwickelungen setzen wir die Convergenz der Radien- oder Diametersumme voraus. Eine unmittelbare Folge hiervon ist die Convergenz der über sämmtliche Indices \(m\) erstreckten Summe
\[\sum_{m}(\xi_m-\eta_m),\]
wenn wir die Variabeln \(\xi\), \(\eta\) auf die Nullfläche beschränken; denn dann liegen \(\xi_m\), \(\eta_m\) innerhalb des Kreises \(K_m\), es ist also \(\xi_m-\eta_m\) absolut genommen kleiner als der Diameter des entsprechenden Kreises.

Es möge der etwas allgemeinere Ausdruck
\[S=\sum_{m}(\Phi_m),\]
wo
\[\Phi_m=\frac{(\xi_m-\eta_m)(x-y)}{(\xi_m-y)(\eta_m-x)}\]
ist, betrachtet werden. Die vier Grössen \(x\), \(y\), \(\xi\), \(\eta\) beschränken wir auf dasjenige Gebiet, welches von den Kreisen \(h^{\text{ter}}\) Stufe begrenzt ist, und das wir in \Go{or-2-s1}{§ 1} als \(G_h\) bezeichnet haben. Man kann \(h\) immer so gross annehmen, dass irgend ein beliebiges Gebiet, welches im Innern und auf seiner Begrenzung keinen Grenzpunkt enthält, ganz im Innern von \(G_h\) liegt.

Weiter möge eine ganze Zahl \(k\geqq h\) angenommen werden, und von dem Summenausdruck \(S\) alle Glieder \(\Phi_m\) abgesondert, deren Indices \(m\) weniger als \(h+k\) Elemente enthalten. Die Anzahl dieser abgesonderten Glieder ist jedenfalls eine endliche.

Schliesslich führen wir zwei Hülfsgrössen ein. Mit \(\varrho_h\) möge die kleinste Entfernung der Kreise \(h^{\text{ter}}\) Stufe von denen der folgenden Stufe, und mit \(\varepsilon_h\) die Summe der Diameter aller Kreise von höherer als der \(h^{\text{ten}}\) Stufe bezeichnet werden. Der Voraussetzung nach ist dann \(\varepsilon_h\) eine Grösse, die mit wachsendem \(h\) unendlich klein wird.

Wenn \(\xi\), \(\eta\) innerhalb \(G_h\) liegen, so ist es möglich, in dieser Fläche eine Linie von \(\xi\) nach \(\eta\) zu ziehen, die höchstens \(2h-2\) Kreise schneidet. \NFolio{SC87}{240}Die Schnittpunkte denken wir uns in der Richtung von \(\xi\) nach \(\eta\) bezeichnet durch
\[\overset{(1)}{\xi},\quad\overset{(2)}{\xi},\quad\ldots\quad\overset{(r-1)}{\xi};\]
\(\xi\) selbst durch \(\overset{(0)}{\xi}\), und \(\eta\) durch \(\overset{(r)}{\xi}\). Zwei auf einander folgende Punkte dieser Reihe liegen dann im Innern oder auf der Grenze eines und desselben Gebietes \((c)\) von niedrigerer Stufe als \(h\); \(r\) ist \(\leqq2h-1\).

\(f_m(\overset{\nu}{\xi})\) und \(f_m(\overset{\nu+1}{\xi})\) liegen im Innern oder auf der Grenze des Gebietes \((mc)\), das von \(K_{mc}\) umschlossen wird; es ist also
\[|f_m(\overset{\nu}{\xi})-f_m(\overset{\nu+1}{\xi})|<D_{mc},\]
wenn wir allgemein mit \(D_m\) den Diameter des Kreises \(K_m\) bezeichnen. Folglich ist:
\[\sum_{m}|f_m(\overset{\nu+1}{\xi})-f_m(\overset{\nu}{\xi})|<\sum_{m}(D_{mc}).\]
\(m\) enthält mindestens \(h+k\) Elemente, \(c\) höchstens \(h-1\), also \(mc\) mindestens \(k+1\); daher ist
\[\sum_{m}(D_{mc})<\varepsilon_k.\]
Da sich \(f_m(\xi)-f_m(\eta)\) in \(r\) solche Differenzen zerlegen lässt und \(r<2h\) ist, so ist
\[\sum|\xi_m-\eta_m|<2h\varepsilon_k.\]

Wir sahen so eben, dass jede Grösse \(\xi_m\), \(\eta_m\) im Innern oder auf der Grenze eines Gebietes \((mc)\) liegt, das mindestens von der \((k+1)^{\text{ten}}\) Stufe ist. Da wir \(k\geqq h\) angenommen haben, so liegen alle Grössen \(\xi_m\), \(\eta_m\) im Innern oder auf der Grenze von Kreisen \((h+1)^{\text{ter}}\) Stufe, während \(x\), \(y\) ausserhalb aller Kreise \(h^{\text{ter}}\) Stufe liegen. Es ist deswegen
\[|x-\eta_m|>\varrho_h,\quad|y-\xi_m|>\varrho_h;\]
und somit:
\[\sum_{m}|\Phi_m|<\frac{2h|x-y|}{\varrho_h^{2}}\varepsilon_k.\]
Es wird sich sehr leicht ergeben, dass die Ausdrücke, die wir betrachten, auch im unendlich fernen Punkte nicht aufhören, convergent zu sein. Vorläufig sieht man, da \(\varepsilon_k\) mit wachsendem \(k\) sich dem Werthe \(0\) nähert, Folgendes:

Ist \(G\) irgend ein endliches Gebiet der Ebene, das im Innern und auf seiner Begrenzung keinen der im vorigen Paragraphen definirten wesentlich \NFolio{SC87}{241}singulären Punkte enthält, so ist es möglich, von der Summe \(S=\sum(\Phi_m)\) eine endliche Anzahl von Gliedern in der Weise abzusondern, dass der Rest im Innern und auf der Grenze von \(G\) beständig kleiner ist als eine vorgeschriebene Zahl.

Hieraus folgt nicht nur die Convergenz von \(\sum(\Phi_m)\), sondern auch von \(\sum\log(1+\Phi_m)\) und die des Productes
\[\prod_{m}(1+\Phi_m).\]
\(1+\Phi_m\) ist nun folgender Ausdruck:
\[\frac{(x-\xi_m)(y-\eta_m)}{(x-\eta_m)(y-\xi_m)}.\]

Wir bezeichnen das über sämmtliche Indices \(m\), \(0\) eingeschlossen, ausgedehnte Product
\[\prod_{m}\left(\frac{(x-\xi_m)(y-\eta_m)}{(x-\eta_m)(y-\xi_m)}\right)\text{ mit }(x,y;\xi,\eta).\]
Dieses stellt eine eindeutige analytische Function der vier Grössen dar, die --- von den Grenzpunkten abgesehen --- beständig den Charakter einer rationalen Function besitzt. Da die Factoren Doppelverhältnisse sind, die bei gleichzeitiger linearer Transformation aller vier Grössen ungeändert bleiben, so kann der unendlich ferne Punkt kein singulärer sein.

\Head{\SecKey{2-s5}§ 5.}
Das Product \((x,y;\xi,\eta)\), als abhängig von \(x\) betrachtet, stellt eine Function dar, die nur für \(x=\xi\) und die congruenten Werthe verschwindet, und für \(x=\eta\) und die congruenten unendlich gross wird, beides von der ersten Ordnung. Vertauscht man \(x\) mit \(y\) oder \(\xi\) mit \(\eta\), so bekommt man den reciproken Werth.

Ferner bleibt \((x,y;\xi,\eta)\) ungeändert, wenn man gleichzeitig \(x\) mit \(\xi\), \(y\) mit \(\eta\) vertauscht. Denn wenn man das Glied absondert, welches zum Index \(0\) gehört, und dann zwei Factoren auffasst, die entgegengesetzten Indices \(m\), \(m'\) entsprechen, so ist das Doppelverhältniss
\[\frac{(x-\xi_{m'})(y-\eta_{m'})}{(x-\eta_{m'})(y-\xi_{m'})}=\frac{(\xi-x_m)(\eta-y_m)}{(\xi-y_m)(\eta-x_m)},\]
da durch die Substitution \(f_m\) die vier Grössen \(x\), \(y\), \(\xi_{m'}\), \(\eta_{m'}\) übergehen in \(x_m\), \(y_m\), \(\xi\), \(\eta\).

\NFolio{SC87}{242}Folglich ist:
\[(x,y;\xi,\eta)=\frac{(x-\xi)(y-\eta)}{(x-\eta)(y-\xi)}\prod_{n}\frac{(x-\xi_n)(y-\eta_n)}{(x-\eta_n)(y-\xi_n)}\prod_{n}\frac{(\xi-x_n)(\eta-y_n)}{(\xi-y_n)(\eta-x_n)}.\]
Von jedem Paare entgegengesetzter Indices ist hier immer nur einer zu nehmen. Dieser Ausdruck ist symmetrisch in Bezug auf \(x\), \(y\) einerseits, \(\xi\), \(\eta\) andererseits.

Multiplicirt man den letzten Ausdruck mit \(x-\eta\) und \(y-\xi\), und setzt dann \(\eta=x\), \(y=\xi\), so wird der erste Factor \(-(x-\xi)^{2}\) und die beiden folgenden Producte einander gleich. Dadurch kommt man zu einer von nur zwei Variabeln abhängigen Function
\[E(x,\xi)=(x-\xi)\prod_{n}\frac{(x-\xi_n)(\xi-x_n)}{(x-x_n)(\xi-\xi_n)}, \tag{I.}\]
deren Quadrat identisch ist mit dem Werthe von
\[(x-\eta)(\xi-y)(x,y;\xi,\eta)\text{ für }\eta=x,\quad y=\xi.\]
Durch diese Function lässt sich der zuerst aufgestellte Product-Ausdruck folgendermassen darstellen:
\[(x,y;\xi,\eta)=\frac{E(x,\xi)E(y,\eta)}{E(x,\eta)E(y,\xi)}. \tag{II.}\]
Es giebt offenbar unendlich viele Functionen zweier Variabeln, die dieser letzten Gleichung genügen würden. Die hier angegebene ist durch zwei Bedingungen charakterisirt:

Erstens ist \(E(x,\xi)\) eine alternirende Function von \(x\) und \(\xi\):
\[E(\xi,x)=-E(x,\xi). \tag{III.}\]

Zweitens ist:
\[\frac{E(x,\xi)}{x-\xi}=1\text{ für }x=\xi. \tag{IV.}\]
Aus beiden Gleichungen ergiebt sich noch Folgendes. Setzt man für den Augenblick
\[E(x,\xi)=(x-\xi)F(x,\xi),\]
so ist \(F(x,\xi)\) eine symmetrische Function von \(x\) und \(\xi\), die für \(x=\xi\) den Werth \(1\) annimmt. Daraus folgt, dass man setzen kann
\[F(x,\xi)=1+(x-\xi)^{2}Q(x,\xi),\]
wo \(Q(x,\xi)\) eine gleichfalls symmetrische Function von \(x\) und \(\xi\) bedeutet, \NFolio{SC87}{243}die nach ganzen Potenzen von \(x\) und \(\xi\) entwickelt werden kann. Mithin ist
\[\EqKey{or-eq-249-V}\frac{\partial\log E(x,\xi)}{\partial\xi}+\frac{1}{x-\xi}=0\text{ für }x=\xi. \tag{V.}\]

Der Ausdruck für \(E(x,\xi)\) besteht, von \(x-\xi\) abgesehen, aus quadratischen Factoren, deren jeder für zwei zu \(\xi\) congruente Werthe \(x=\xi_n\) und \(x=\xi_{n'}\) verschwindet, und in den beiden Doppelpunkten \(\overset{(n)}{A}\), \(\overset{(n)}{B}\) unendlich wird. Die letzteren sind Grenzpunkte. Ferner nimmt für \(x=\infty\) jeder Factor mit Ausnahme von \(x-\xi\) einen endlichen und von \(0\) verschiedenen Werth an. Daher ergiebt sich:

Von den Grenzpunkten abgesehen, wird \(E(x,\xi)\) unendlich gross nur im Punkte \(x=\infty\), und zwar von der ersten Ordnung. Dagegen wird \(E(x,\xi)=0\) für \(x=\xi\) und alle congruenten Werthe, ebenfalls von der ersten Ordnung; in allen anderen Punkten hat \(E(x,\xi)\) einen endlichen, von \(0\) verschiedenen Werth.

Wenn man \(\xi\) durch irgend einen congruenten Werth \(\xi_n\) ersetzt, so wird \(E(x,\xi_n)\) genau für dieselben Werthe von \(x\) Null und unendlich gross, wie \(E(x,\xi)\). Daraus folgt, dass der Quotient
\[\frac{E(x,\xi_n)}{E(x,\xi)},\]
als Function von \(x\) betrachtet, nie Null und nie unendlich werden kann. Um diese Function zu bestimmen, gehen wir von der Gleichung
\[(x,y;\xi,\eta)=\frac{E(x,\xi)E(y,\eta)}{E(x,\eta)E(y,\xi)}\]
aus und ersetzen hier \(\xi\) durch \(\xi_n\), \(\eta\) durch \(\xi\). So ergiebt sich:
\[\frac{E(x,\xi_n)E(y,\xi)}{E(x,\xi)E(y,\xi_n)}=\prod_{m}\frac{(x-\xi_{mn})(y-\xi_m)}{(x-\xi_m)(y-\xi_{mn})}.\]
Man kann die Factoren dieses Products in folgender Weise zusammenfassen. Wenn \(m\) irgend ein Index ist, so betrachten wir mit \(m\) zugleich alle diejenigen unendlich vielen Indices, die aus \(m\) durch wiederholte Hinzufügung von \(n\) oder \(n'\) entstehen; diese wollen wir modulo \(n\) congruent nennen. Auf diese Weise kann man setzen:
\[m=pn^{h},\]
und bekommt sämmtliche Indices \(m\), jeden nur einmal, wenn man für \(p\) ein vollständiges System modulo \(n\) incongruenter Indices setzt, und \(h\) alle ganzen \NFolio{SC87}{244}Zahlen von \(-\infty\) bis \(+\infty\) durchlaufen lässt. \(mn\) wird dann \(=pn^{h+1}\); also
\[\frac{E(x,\xi_n)E(y,\xi)}{E(x,\xi)E(y,\xi_n)}=\prod_{p}\prod_{h=-\infty}^{+\infty}\left(\frac{x-\xi_{pn^{h+1}}}{x-\xi_{pn^{h}}}\cdot\frac{y-\xi_{pn^{h}}}{y-\xi_{pn^{h+1}}}\right).\]

Das Product, ausgedehnt über die Factoren einer Gruppe \((p)\), lässt sich jetzt ausführen und ist
\[\operatorname*{Lim}_{h=+\infty}\left(\frac{x-\xi_{pn^{h}}}{y-\xi_{pn^{h}}}\cdot\frac{y-\xi_{pn^{-h}}}{x-\xi_{pn^{-h}}}\right)=\frac{x-f_p(\overset{n}{A})}{y-f_p(\overset{n}{A})}\cdot\frac{y-f_p(\overset{n}{B})}{x-f_p(\overset{n}{B})},\]
da
\[\operatorname{Lim}(\xi_{pn^{h}})=f_p(\overset{n}{A}),\quad\operatorname{Lim}(\xi_{pn^{-h}})=f_p(\overset{n}{B})\]
ist. Es ergiebt sich also:
\[\frac{E(x,\xi_n)}{E(x,\xi)}\cdot\frac{E(y,\xi)}{E(y,\xi_n)}=\prod_{p}\left(\frac{x-f_p(\overset{n}{A})}{x-f_p(\overset{n}{B})}\cdot\frac{y-f_p(\overset{n}{B})}{y-f_p(\overset{n}{A})}\right).\]

Der Ausdruck auf der rechten Seite, welcher sich erstreckt über ein vollständiges System modulo \(n\) incongruenter Indices \(p\), stellt eine Function von \(x\) dar, die nie \(0\) und nie \(\infty\) wird, und für \(x=y\) den Werth \(1\) annimmt.

Der Einfachheit wegen bestimmen wir die Function so, dass sie \(1\) wird für \(x=\infty\), und bezeichnen sie dann mit \(E_n(x)\):
\[\EqKey{or-eq-255-VI}E_n(x)=\prod_{p}\frac{x-f_p(\overset{n}{A})}{x-f_p(\overset{n}{B})}. \tag{VI.}\]
Wir erhalten dann die Formel:
\[\frac{E(x,\xi_n)}{E(x,\xi)E_n(x)}=\frac{E(y,\xi_n)}{E(y,\xi)E_n(y)},\]
aus der hervorgeht, dass dieser Quotient von \(x\) unabhängig ist. Er möge vorläufig mit \(\psi_n(\xi)\) bezeichnet werden:
\[E(x,\xi_n)=E_n(x)\psi_n(\xi)E(x,\xi).\]

Vertauscht man \(x\) mit \(\xi\), so folgt, da \(E(x,\xi)\) alternirend ist:
\[E(x_n,\xi)=E_n(\xi)\psi_n(x)E(x,\xi).\]
Wenn jetzt \(m\) ein zweiter beliebiger Index ist, und man ersetzt \(\xi\) durch \(\xi_m\), so ergiebt sich:
\[E(x_n,\xi_m)=E_n(\xi_m)\psi_n(x)E(x,\xi_m)=E_n(\xi_m)\psi_n(x)E_m(x)\psi_m(\xi)E(x,\xi).\] \NFolio{SC87}{245}Werden hier gleichzeitig die Variabeln \(x\), \(\xi\) und die Indices \(n\), \(m\) vertauscht, so ändern \(E(x,\xi)\) und \(E(x_n,\xi_m)\) nur ihr Vorzeichen; das Product
\[E_n(\xi_m)\psi_n(x)E_m(x)\psi_m(\xi)\]
bleibt daher ungeändert. Hieraus folgt:
\[E_n(\xi_m)E_m(x)=E_m(x_n)E_n(\xi).\]
Es muss deswegen der Quotient
\[\frac{E_m(x_n)}{E_m(x)}=E_{m,n}\]
eine Constante sein, und zwar eine solche, die von den beiden Indices \(m\), \(n\) symmetrisch abhängt; wir erhalten also:
\[\EqKey{or-eq-256-VII}E_m(x_n)=E_{m,n}E_m(x), \tag{VII.}\]
\[E_{m,n}=E_{n,m}. \tag{VIII.}\]
Nimmt man jetzt in der Gleichung für \(E(x_n,\xi_m)\) \(n=m\) an, und auch \(x=\xi\), nachdem durch \(x-\xi\) dividirt worden ist, so ergiebt sich, da für \(x=\xi\)
\[\frac{E(x,\xi)}{x-\xi}=1,\quad\frac{E(x_n,\xi_n)}{x-\xi}=\frac{x_n-\xi_n}{x-\xi}=\frac{d\xi_n}{d\xi}\]
wird:
\[\frac{d\xi_n}{d\xi}=E_n(\xi_n)E_n(\xi)\psi_n^{2}(\xi)=E_{n,n}(E_n(\xi)\psi_n(\xi))^{2}.\]
Oder, wenn man an Stelle von \(\psi_n(\xi)\) den Ausdruck
\[L_n(\xi)=\frac{1}{E_n(\xi)\psi_n(\xi)}\]
einführt:
\[(L_n(\xi))^{2}=E_{n,n}\frac{d\xi}{d\xi_n}.\]
Hieraus geht hervor, dass \(L_n(\xi)\) eine ganze lineare Function von \(\xi\) ist, nämlich der Nenner der gebrochenen Function \(f_n(\xi)\), mit einem constanten Factor multiplicirt, der, abgesehen vom Vorzeichen, durch die letzte Formel bestimmt ist. Wir können setzen:
\[L_n(\xi)=\sqrt{E_{n,n}\frac{d\xi}{d\xi_n}}. \tag{IX.}\]
Wenn das Zeichen dieser Wurzelgrösse bekannt ist für die primitiven Indices \(1\), \(2\), \(\ldots\) \(\varrho\), so lässt sich der genaue Werth von \(L_n(\xi)\) allgemein angeben; für \(L_1\), \(\ldots\) \(L_{\varrho}\) selbst aber bekommt man hier keine Zeichenbestimmung.

\NFolio{SC87}{246}Es ist jetzt:
\[\EqKey{or-eq-257-X}E(x_n,\xi)=\frac{E_n(\xi)E(x,\xi)}{E_n(x)L_n(x)}=\frac{E_n(\xi)}{E_n(x)\sqrt{E_{n,n}\frac{dx}{dx_n}}}E(x,\xi) \tag{X.}\]
und allgemeiner:
\[E(x_n,\xi_m)=\frac{E_n(\xi)E_m(x)}{E_n(x)E_m(\xi)}\frac{E_{n,m}E(x,\xi)}{\sqrt{E_{n,n}\frac{dx}{dx_n}}\sqrt{E_{m,m}\frac{d\xi}{d\xi_m}}}. \tag{XI.}\]

\Head{\SecKey{2-s6}§ 6.}
Aus der Gleichung \Go{or-eq-257-X}{(X.)} des vorigen Paragraphen folgt, wenn man \(x\) ersetzt durch einen congruenten Werth \(x_m\):
\[E(x_{nm},\xi)=\frac{E_n(\xi)}{E_n(x_m)L_n(x_m)}\cdot E(x_m,\xi)=\frac{E_n(\xi)}{E_n(x_m)L_n(x_m)}\cdot\frac{E_m(\xi)}{E_m(x)L_m(x)}\cdot E(x,\xi).\]
Daher ist:
\[\frac{E_{nm}(\xi)}{E_{nm}(x)L_{nm}(x)}=\frac{E_n(\xi)}{E_n(x_m)L_n(x_m)}\cdot\frac{E_m(\xi)}{E_m(x)L_m(x)}.\]
Hieraus ergiebt sich, dass der Quotient
\[\frac{E_{nm}(\xi)}{E_n(\xi)E_m(\xi)}\]
eine Constante sein muss. Da aber die Functionen \(E_n(\xi)\) so angenommen wurden, dass sie für \(\xi=\infty\) den Werth \(1\) erhalten, so muss der Werth dieser Constanten ebenfalls \(=1\) sein, also:
\[E_{nm}(\xi)=E_n(\xi)E_m(\xi). \tag{I.}\]
Für die linearen Functionen \(L_n(\xi)\) folgt dann, wenn man die Formel \Go{or-eq-256-VII}{(VII.)} des vorigen Paragraphen berücksichtigt:
\[L_{nm}(x)=E_{n,m}L_n(x_m)L_m(x), \tag{II.}\]
wonach das Vorzeichen von \(L_{nm}\) bestimmt wird durch das von \(L_n\) und \(L_m\).

Für die Constanten \(E_{n,m}\) müssen, da sie durch die Gleichung \Go{or-eq-256-VII}{(VII.)} bestimmt sind, entsprechende Gleichungen gelten, wie für die Functionen \(E_n(\xi)\):
\[E_{nm,p}=E_{n,p}.E_{m,p}. \tag{III.}\]
Es geht hieraus hervor, dass sich die sämmtlichen Functionen \(E_n(x)\) ausdrücken lassen als Producte von Potenzen der \(\varrho\) primitiven:
\[E_1(x),\quad E_2(x),\quad\ldots\quad E_{\varrho}(x).\] \NFolio{SC87}{247}Entgegengesetzten Indices müssen reciproke \(E\)-Functionen entsprechen; es muss also
\[E_{\varkappa'}(x)E_{\varkappa}(x)=1\]
sein. --- Dasselbe gilt für die Constanten \(E_{n,m}\); diese müssen sich ausdrücken lassen als Producte von Potenzen der primitiven Grössen \(E_{\varkappa,\lambda}\) \((\varkappa,\penalty300 \lambda=1,\penalty300 2,\penalty300 \ldots\varrho)\). Die Anzahl dieser ist \(\frac{\varrho(\varrho+1)}{2}\), da \(E_{\varkappa,\lambda}=E_{\lambda,\varkappa}\) ist. Speciell ist
\[E_{\varkappa',\lambda}=E_{\lambda,\varkappa'}=\frac{1}{E_{\varkappa,\lambda}};\quad E_{\varkappa',\lambda'}=E_{\varkappa,\lambda}.\]
Wir können uns also auf diese den einfachen Indices entsprechenden Grössen beschränken. In dem Ausdruck
\[E_{\varkappa}(x)=\prod_{p}\frac{x-f_p(\overset{\varkappa}{A})}{x-f_p(\overset{\varkappa}{B})}\]
ist für \(p\) ein vollständiges System modulo \(\varkappa\) incongruenter Indices zu setzen. Dafür kann man die Gesammtheit derjenigen Combinationen wählen, die nicht mit \(\varkappa\) oder \(\varkappa'\) endigen. Der Index \(0\) gehört auch zu diesen, und es lässt sich sogar vermuthen, dass der diesem Index entsprechende Factor
\[\frac{x-\overset{\varkappa}{A}}{x-\overset{\varkappa}{B}}\]
hauptsächlich den Werth des Products bestimmt, wenn man \(x\) auf die Nullfläche beschränkt. Denn \(\overset{\varkappa}{A}\), \(\overset{\varkappa}{B}\) gehören verschiedenen Grundkreisen an, hingegen liegen \(f_p(\overset{\varkappa}{A})\), \(f_p(\overset{\varkappa}{B})\), sobald \(p\) von \(0\) verschieden ist, in demselben Kreise \(K_p\), sodass der Werth des Factors der Einheit nahekommt.

Um einen entsprechenden Ausdruck für \(E_{\varkappa,\lambda}\) zu erhalten, gehen wir aus von der Gleichung \Go{or-eq-255-VI}{(VI.)} des vorigen Paragraphen:
\[\frac{E_{\varkappa}(x)}{E_{\varkappa}(y)}=\prod_{p}\left(\frac{x-f_p(\overset{\varkappa}{A})}{x-f_p(\overset{\varkappa}{B})}\frac{y-f_p(\overset{\varkappa}{B})}{y-f_p(\overset{\varkappa}{A})}\right).\]

Jeder Factor ist hier ein Doppelverhältniss. Es ist deswegen, wenn man mit \(q\) den zu \(p\) entgegengesetzten Index bezeichnet:
\[\frac{x-f_p(\overset{\varkappa}{A})}{x-f_p(\overset{\varkappa}{B})}\frac{y-f_p(\overset{\varkappa}{B})}{y-f_p(\overset{\varkappa}{A})}=\frac{\overset{\varkappa}{A}-x_q}{\overset{\varkappa}{B}-x_q}\cdot\frac{\overset{\varkappa}{B}-y_q}{\overset{\varkappa}{A}-y_q}.\]
Ersetzt man \(x\) durch \(x_{\lambda}\) --- wo \(\lambda\) wieder einen der Indices \(1\), \(2\), \(\ldots\) \(\varrho\) \NFolio{SC87}{248}bezeichnen möge --- und \(y\) durch \(x\), so ergiebt sich:
\[\frac{E_{\varkappa}(x_{\lambda})}{E_{\varkappa}(x)}=E_{\varkappa,\lambda}=\prod_{q}\left(\frac{\overset{\varkappa}{A}-x_{q\lambda}}{\overset{\varkappa}{B}-x_{q\lambda}}\cdot\frac{\overset{\varkappa}{B}-x_q}{\overset{\varkappa}{A}-x_q}\right).\]

Diese Indices \(q\) können in Bezug auf \(\lambda\) ebenso reducirt werden, wie früher die Indices \(m\) in Bezug auf \(n\). Ist \(\lambda\) nicht \(=\varkappa\), so wird man die Gesammtheit aller Indices \(q\) erhalten, wenn man setzt: \(q=r\lambda^{h}\), für \(r\) alle Combinationen nimmt, die weder mit \(\varkappa\) noch mit \(\varkappa'\) anfangen, und weder mit \(\lambda\) noch mit \(\lambda'\) endigen, und \(h\) alle ganzen Zahlen von \(-\infty\) bis \(+\infty\) durchlaufen lässt. Zu diesen Combinationen \(r\) gehört auch \(r=0\).

Ist dagegen \(\lambda=\varkappa\), so darf man im Falle \(r=0\) dem \(h\) nur den einzigen Werth \(h=0\) beilegen, weil sonst \(q\) mit \(\varkappa\) oder \(\varkappa'\) anfinge. Zu \(r=0\) gehört also in diesem Falle ein einziges Glied, und dieses ist:
\[\frac{\overset{\varkappa}{A}-x_{\varkappa}}{\overset{\varkappa}{B}-x_{\varkappa}}\cdot\frac{\overset{\varkappa}{B}-x}{\overset{\varkappa}{A}-x}=\overset{\varkappa}{q}.\]
Wir bekommen also im ersten Falle \((\varkappa\lessgtr\lambda)\):
\[E_{\varkappa,\lambda}=\prod_{r}\prod_{h=-\infty}^{+\infty}\left\{\frac{(\overset{\varkappa}{A}-x_{r\lambda^{h+1}})}{(\overset{\varkappa}{B}-x_{r\lambda^{h+1}})}\cdot\frac{(\overset{\varkappa}{B}-x_{r\lambda^{h}})}{(\overset{\varkappa}{A}-x_{r\lambda^{h}})}\right\}\]
oder, nach Ausführung der Multiplication in Bezug auf \(h\):
\[E_{\varkappa,\lambda}=\prod_{r}\left(\frac{\overset{\varkappa}{A}-f_r(\overset{\lambda}{A})}{\overset{\varkappa}{B}-f_r(\overset{\lambda}{A})}\cdot\frac{\overset{\varkappa}{B}-f_r(\overset{\lambda}{B})}{\overset{\varkappa}{A}-f_r(\overset{\lambda}{B})}\right),\]
im zweiten, \(\lambda=\varkappa\):
\[E_{\varkappa,\varkappa}=\overset{\varkappa}{q}\prod'_{r}\left(\frac{\overset{\varkappa}{A}-f_r(\overset{\varkappa}{A})}{\overset{\varkappa}{B}-f_r(\overset{\varkappa}{A})}\cdot\frac{\overset{\varkappa}{B}-f_r(\overset{\varkappa}{B})}{\overset{\varkappa}{A}-f_r(\overset{\varkappa}{B})}\right),\]
wobei im zweiten Falle der Index \(r=0\) auszuschliessen ist. Wenn wir auch im ersten Falle den Factor, welcher dem Index \(0\) entspricht, heraussetzen, und nun, entsprechend der Bezeichnung \(x_m\) für \(f_m(x)\), auch \(\overset{\varkappa}{A}_r\) für \(f_r(\overset{\varkappa}{A})\) setzen, so erhalten wir die Formeln:
\[E_{\varkappa}(x)=\frac{x-\overset{\varkappa}{A}}{x-\overset{\varkappa}{B}}\prod_{p}\left(\frac{x-\overset{\varkappa}{A}_p}{x-\overset{\varkappa}{B}_p}\right); \tag{IV.}\]
\NFolio{SC87}{249}\[E_{\varkappa,\lambda}=\frac{\overset{\varkappa}{A}-\overset{\lambda}{A}}{\overset{\varkappa}{A}-\overset{\lambda}{B}}\cdot\frac{\overset{\varkappa}{B}-\overset{\lambda}{B}}{\overset{\varkappa}{B}-\overset{\lambda}{A}}\prod_{r}\left(\frac{\overset{\varkappa}{A}-\overset{\lambda}{A}_r}{\overset{\varkappa}{B}-\overset{\lambda}{A}_r}\cdot\frac{\overset{\varkappa}{B}-\overset{\lambda}{B}_r}{\overset{\varkappa}{A}-\overset{\lambda}{B}_r}\right)\quad(\varkappa\lessgtr\lambda); \tag{V.}\]
\[E_{\varkappa,\varkappa}=\overset{\varkappa}{q}\prod_{s}\left(\frac{\overset{\varkappa}{A}-\overset{\varkappa}{A}_s}{\overset{\varkappa}{B}-\overset{\varkappa}{A}_s}\cdot\frac{\overset{\varkappa}{B}-\overset{\varkappa}{B}_s}{\overset{\varkappa}{A}-\overset{\varkappa}{B}_s}\right); \tag{VI.}\]
wobei zu setzen sind:

für \(p\) alle Indices, die mit einem von \(\varkappa\), \(\varkappa'\) verschiedenen Element endigen;

für \(r\) alle diejenigen, welche mit einem von \(\varkappa\), \(\varkappa'\) verschiedenen Element anfangen und mit einem von \(\lambda\), \(\lambda'\) verschiedenen endigen;

für \(s\) alle Indices, die mit einem von \(\varkappa\), \(\varkappa'\) verschiedenen Element anfangen und endigen.

Es genügt, die charakteristischen Gleichungen für die primitiven Transformationen aufzustellen. Diese sind:
\[E(x_{\varkappa},\xi)=\frac{E_{\varkappa}(\xi)}{E_{\varkappa}(x)\sqrt{E_{\varkappa,\varkappa}\frac{dx}{dx_{\varkappa}}}}E(x,\xi), \tag{VII.}\]
\[E_{\varkappa}(x_{\lambda})=E_{\varkappa,\lambda}E_{\varkappa}(x), \tag{VIII.}\]
\[E_{\varkappa,\lambda}=E_{\lambda,\varkappa}. \tag{IX.}\]
Die Richtigkeit der letzten Formel lässt sich unmittelbar aus der Darstellung von \(E_{\varkappa,\lambda}\) erkennen, wenn man den schon mehrfach benutzten Satz über die Constanz der Doppelverhältnisse anwendet. Auf dieselbe Weise erkennt man, dass von den Factoren des Products \(E_{\varkappa,\varkappa}\) je zwei einander gleich sind; sodass nicht nur \(E_{\varkappa,\varkappa}\), sondern auch
\[\sqrt{\frac{E_{\varkappa,\varkappa}}{\overset{\varkappa}{q}}}\]
eindeutig dargestellt werden kann durch ein Product von Doppelverhältnissen. Hiernach sind die sämmtlichen \(\frac{\varrho(\varrho+1)}{2}\) Grössen \(E_{\varkappa,\lambda}\) dargestellt durch unendliche Producte, deren Factoren rational sind in den Coefficienten der \(\varrho\) primitiven Substitutionen \(f_1\), \(f_2\), \(\ldots\) \(f_{\varrho}\); vorausgesetzt, dass man sich diese durch ihre Doppelpunkte \(\overset{\varkappa}{A}\), \(\overset{\varkappa}{B}\) und Moduln \(\overset{\varkappa}{q}\) gegeben denkt. Da aber nur Grössen vorkommen, die von einer linearen Transformation unabhängig sind, so enthalten die Ausdrücke nur \(3\varrho-3\) wesentliche Constanten.

\NFolio{SC87}{250}\Head{\SecKey{2-s7}§ 7.}
Wenn man von diesen unendlichen Producten übergeht zu den Summen der Logarithmen, so sind auch diese convergent und bestimmen analytische Functionen, welche unendlich gross und vieldeutig werden können nur durch die einzelnen Glieder der Ausdrücke. Daraus geht hervor, dass die Function
\[\log E(x,\xi)=\log(x-\xi)+\sum_{n}\log\frac{(x-\xi_n)(\xi-x_n)}{(x-x_n)(\xi-\xi_n)},\]
wenn man die Variabeln \(x\) und \(\xi\) auf das Innere der Nullfläche beschränkt, nur durch das Anfangsglied unendlich gross und vieldeutig werden kann. Denn fasst man eins der übrigen Glieder auf, so ist dies der Logarithmus einer quadratischen Function von \(x\), die für \(x=\xi_n\) und \(\xi_{n'}\) verschwindet, für \(x=\overset{n}{A}\) und \(\overset{n}{B}\) unendlich gross wird. Ist \(p\) die Periode des Index \(n\), also \(n=cpc'\), so liegen \(\overset{n}{A}\) und \(\xi_n\) beide im Kreise \(K_{cp}\), also auch in demselben Grundkreise. Dasselbe gilt für \(\overset{n}{B}=\overset{n'}{A}\) und \(\xi_{n'}\); es sind also
\[\log\frac{x-\xi_n}{x-\overset{n}{A}}\text{ und }\log\frac{x-\xi_{n'}}{x-\overset{n}{B}}\]
für das Nullgebiet als eindeutige Functionen zu betrachten. --- Wenn man demnach irgend einen der \(2\varrho\) Grundkreise durchläuft, so bleibt \(\log E(x,\xi)\) ungeändert; dagegen ändert sich die Function um \(2\pi i\) auf einem Wege, der den Punkt \(\xi\) umschliesst.

Bei der Function
\[\log E_{\lambda}(x)=\log\left(\frac{x-\overset{\lambda}{A}}{x-\overset{\lambda}{B}}\right)+\sum_{r}\log\left(\frac{x-\overset{\lambda}{A}_r}{x-\overset{\lambda}{B}_r}\right)\]
ist ebenfalls nur das erste Glied mehrdeutig, wenn man \(x\) auf die Nullfläche beschränkt; denn die Punkte \(\overset{\lambda}{A}_r\), \(\overset{\lambda}{B}_r\) (mit der Indicesentwickelung \((r\lambda\lambda\ldots)\), \((r\lambda'\lambda'\ldots)\)) liegen in demselben Kreise \(K_r\). Dagegen liegt \(\overset{\lambda}{A}\) im Kreise \(K_{\lambda}\), \(\overset{\lambda}{B}\) im Kreise \(K_{\lambda'}\); folglich ändert sich \(\log E_{\lambda}(x)\) um \(2\pi i\) auf einer Linie die den Kreis \(K_{\lambda}\), aber nicht \(K_{\lambda'}\), positiv umschliesst, um \(-2\pi i\), wenn \(K_{\lambda'}\) positiv umschlossen wird und nicht \(K_{\lambda}\), und es bleibt \(\log E_{\lambda}\) ungeändert, wenn entweder beide Kreise umschlossen werden oder keiner von beiden. --- Eine Folge hiervon ist, dass zwischen diesen \(\varrho\) Functionen keine Gleichung von der Form
\[\sum_{\lambda=1}^{\varrho}c_{\lambda}\log E_{\lambda}(x)=c,\] \NFolio{SC87}{251}wo die \(c\) Constanten sind, bestehen kann; denn der Ausdruck auf der linken Seite ändert sich auf dem Kreise \(K_{\lambda}\) um \(2c_{\lambda}\pi i\). Diese \(\varrho\) Functionen sind daher linear unabhängig.

Da ferner \(E_{\lambda}(x)\) sich jedesmal nur um einen constanten Factor ändert, wenn man \(x\) durch einen congruenten Werth ersetzt, so ist der logarithmische Differentialquotient von \(E_{\lambda}(x)\) eine eindeutige Function \(\Phi'(x)\), welche der Bedingung
\[\Phi'(x_{m})dx_{m} = \Phi'(x)dx\]
genügt. Dasselbe gilt, zwar nicht von \(\log E(x, \xi)\), aber von
\[\log\frac{E(x, \xi)E(y, \eta)}{E(x, \eta)E(y, \xi)};\]
denn es ist
\[(x_{m}, y; \xi, \eta) = (x, y; \xi, \eta)\frac{E_{m}(\xi)}{E_{m}(\eta)}.\]

Eine Function, welche diese Eigenschaften gemeinsam hat mit \(\log(x, y; \xi, \eta)\) und den \(\varrho\) Ausdrücken \(\log E_{\lambda}(x)\), wollen wir eine Integralfunction nennen und allgemein mit \(J(x)\) bezeichnen. Eine solche kann eindeutig oder vieldeutig sein; ihr Differentialquotient aber muss beständig (von den wesentlich singulären Punkten abgesehen, ein Zusatz, den wir von jetzt ab nicht mehr wiederholen) den Charakter einer eindeutigen rationalen Function besitzen und der Gleichung
\[J'(x_{m})dx_{m} = J'(x)dx\]
genügen. Unter diesen Integralfunctionen kann es solche geben, welche selbst eindeutig sind und ungeändert bleiben bei den Substitutionen \(f_{m}\); letztere wollen wir invariante nennen und mit \(\Phi(x)\) bezeichnen. Wenn zwei Integralfunctionen gegeben sind, so ist der Quotient ihrer Ableitungen eine Function \(\Phi(x)\).

Andere Integralfunctionen und invariante lassen sich aus \(\log(x, y; \xi, \eta)\) in folgender Weise bilden. Es sei \(a\) irgend ein nicht singulärer und zu \(\xi\), \(\eta\) nicht congruenter Werth; wir setzen dann \(x = a+t\) oder \(\frac{1}{t}\), je nachdem \(a\) endlich oder unendlich gross ist.

In jedem Falle lässt sich dann die logarithmische Function in eine Reihe nach ganzen positiven Potenzen von \(t\) entwickeln, deren Coefficienten in folgender Weise bezeichnet werden mögen:
\[F = \log(x, y; \xi, \eta) = F_{0}-F_{1}\frac{t}{1}-F_{2}\frac{t^{2}}{2}-F_{3}\frac{t^{3}}{3}- \text{ etc.}\] \NFolio{SC87}{252}\(F_{0}\) ist natürlich \(= \log(a, y; \xi, \eta)\); daher
\[F-F_{0} = \log(x, a; \xi, \eta).\]

Für einen endlichen Werth von \(a\) und \(x = a+t\) ist dies:
\[F-F_{0} = \sum_{m}\log\frac{1-\frac{t}{\xi_{m}-a}}{1-\frac{t}{\eta_{m}-a}}.\]
Für \(a = \infty\), \(x = \frac{1}{t}\) dagegen:
\[F-F_{0} = \sum\log\left(\frac{1-t\xi_{m}}{1-t\eta_{m}}\right).\]
Hieraus folgt im ersten Falle:
\[F_{\lambda} = \sum_{m}\left(\frac{1}{(\xi_{m}-a)^{\lambda}}-\frac{1}{(\eta_{m}-a)^{\lambda}}\right)\quad (\lambda > 0),\]
im zweiten:
\[F_{\lambda} = \sum_{m}(\xi_{m}^{\lambda}-\eta_{m}^{\lambda}).\]

Wenn man diese Functionen ansieht als abhängig von \(\xi\):
\[F_{\lambda} = \overset{(\lambda)}{J}(\xi)\quad (\lambda > 0),\]
so wird jede derselben nur \(\infty\) für \(\xi = a\) und die congruenten Werthe; und zwar wird, wenn man wieder \(\xi = a+t\) oder \(\frac{1}{t}\) einführt, je nachdem \(a\) endlich oder unendlich gross ist, \(\overset{(\lambda)}{J}(\xi)\) an der Stelle \(\xi = a\) unendlich gross, wie \(t^{-\lambda}\). Für \(\xi = \eta\) wird jeder der Ausdrücke 0.

Wenn man \(\xi\) durch \(\xi_{n}\), \(\eta\) durch \(\xi\) ersetzt, so wird
\[F-F_{0} = \log(x, a,\Sic{28} \xi_{n}, \xi) = \log\frac{E_{n}(x)}{E_{n}(a)}.\]
Denkt man sich diesen von \(\xi\) unabhängigen Ausdruck ebenfalls nach Potenzen von \(x-a\) oder \(\frac{1}{x}\) entwickelt:
\[\log\frac{E_{n}(x)}{E_{n}(a)} = -\overset{1}{F}_{n}\frac{t}{1}-\overset{2}{F}_{n}\frac{t^{2}}{2}-\text{etc.},\]
so ergiebt sich aus der Vergleichung der beiden Reihen:
\[\overset{\lambda}{J}(\xi_{n})-\overset{\lambda}{J}(\xi) = \overset{\lambda}{F}_{n},\]
wo \(\overset{\lambda}{F}_{n}\) eine von \(a\) abhängige, aber von \(\xi\) unabhängige Grösse ist.

Alle diese Ausdrücke sind also selbst Integralfunctionen; aber solche, welche selbst eindeutig sind und den Charakter rationaler Functionen besitzen.

\NFolio{SC87}{253}Wir unterscheiden nun die Integralfunctionen der drei Gattungen:

1) Die aus den \(\varrho\) Ausdrücken \(\log E_{\lambda}(x)\) linear zusammengesetzten.

2) Diejenigen, welche aus Ausdrücken von der Form
\[\sum_{m}\left(\frac{1}{(x_{m}-a)^{\lambda}}-\frac{1}{(c_{m}-a)^{\lambda}}\right) \text{ oder } \sum_{m}(x_{m}^{\lambda}-c_{m}^{\lambda})\]
zusammengesetzt sind.

3) Solche, welche nur aus Functionen
\[c\log(x, y; \xi, \eta)\]
gebildet sind. Die ersten werden nie \(\infty\), sind aber immer mehrdeutig; die Integralfunctionen zweiter Gattung sind eindeutig und beständig rational; die Integrale dritter Gattung sind vieldeutig, an den singulären Stellen logarithmischer Natur, ändern sich aber, wenn die Parameter \(\xi\), \(\eta\) innerhalb der Nullfläche angenommen werden, nicht, wenn \(x\) einen der Grenzkreise durchläuft.

Aus den Formeln für die Integrale zweiter Gattung geht hervor, dass sich ein Ausdruck dieser Art \(J_{2}(x)\) bilden lässt, der im Nullgebiet sich verhält wie eine vorgeschriebene rationale Function, und zwar ist seine allgemeine Form
\[\text{Const.}+\sum_{m}(R(x_{m})-R(c_{m})),\]
wo \(c\) eine Constante bedeutet, der aber ein nicht singulärer Punkt entsprechen muss.

Denkt man sich eine Reihe von mehr als \(\varrho\) Functionen der zweiten Gattung, so kann aus diesen, da jede von ihnen sich bei der Transformation des \(x\) nur um eine additive Constante ändert, ein lineares Aggregat gebildet werden, welches bei den \(\varrho\) primitiven, somit bei allen Transformationen ungeändert bleibt. Daraus folgt die Existenz einer Function \(\Phi(x)\), die nur in \(\varrho+1\) gegebenen Punkten und den congruenten von der ersten Ordnung unendlich wird, sowie auch einer solchen, die nur an einer Stelle des Nullgebiets unendlich wird von nicht höherer als der \((\varrho+1)^{\text{ten}}\) Ordnung.

Betrachtet man jetzt eine beliebige Integralfunction, so lässt sich diese durch Absonderung eines Aggregats von Ausdrücken der angegebenen Art offenbar so reduciren, dass sie an keiner endlichen Stelle der Nullfläche unendlich gross wird. Ferner kann man durch Absonderung eines Integrals erster Gattung erreichen, dass sie auf den Kreisen \(K_{\alpha}\) ihren Werth nicht ändert (\(\alpha = 1, 2, \ldots \varrho\)). Auf den conjugirten Kreisen muss sie dann ebenfalls \NFolio{SC87}{254}eindeutig sein. Daraus folgt dann, dass sie in der ganzen Nullfläche eindeutig sein muss und deswegen im unendlich fernen Punkte nicht logarithmisch singulär werden kann. Demnach kann auch jede Singularität in diesem Punkte aufgehoben werden. Wir brauchen nun nur folgenden Satz zu beweisen:

Eine eindeutige beständig endliche Integralfunction existirt nicht, ausser der Constanten;

dann ist klar, dass die aufgestellten Ausdrücke alle existirenden Integralfunctionen umfassen.

\Head{\SecKey{2-s8}§ 8.}
Es sei \(f(x)\) eine rationale oder transcendente Function, welche im Innern und auf der Grenze des Nullgebiets beständig den Charakter einer eindeutigen ganzen Function besitzt, mit Ausnahme höchstens des unendlich fernen, aber auch dort sich wenigstens wie eine rationale verhält.

Die aus \(f(x)\) durch Integration entspringende Function
\[g(x) = \int^{x}f(x)dx\]
wird im Allgemeinen eine mehrdeutige sein; wir bezeichnen mit \(2\omega_{\alpha}\) den Werth, um welchen \(g(x)\) sich ändert, wenn \(x\) den Kreis \(K_{\alpha}\) in positivem Sinne durchläuft (\(\alpha = 1\ldots\varrho\), \(1'\ldots\varrho'\)). Denkt man sich dann einen Kreis beschrieben, der alle diese \(2\varrho\) Linien umschliesst, so ist die Summe der Perioden \(2\omega_{\alpha}\) bekanntlich gleich der Aenderung, welche \(g(x)\) erfährt, wenn \(x\) diesen einen Kreis, ebenfalls positiv, durchläuft.

Setzt man nun \(x = \frac{1}{t}\), und bezeichnet den Coefficienten von \(t^{-1}\) in der Entwickelung von \(f(x)\frac{dx}{dt}\) nach aufsteigenden Potenzen von \(t\) durch
\[\left[f(x)\frac{dx}{dt}\right]_{t^{-1}},\]
so ist der Werth dieses letzten Integrals offenbar gegeben durch die Formel
\[-2\pi i\left[f(x)\frac{dx}{dt}\right]_{t^{-1}};\]
daher:
\[2\pi i\left[f(x)\frac{dx}{dt}\right]_{t^{-1}} = -\sum_{\alpha=1}^{\varrho}(2\omega_{\alpha}+2\omega_{\alpha'}).\]

Wenn der Punkt \(x\) den Kreis \(K_{\alpha}\) in positivem Sinne durchläuft, so \NFolio{SC87}{255}bewegt sich \(x_{\alpha'} = f_{\alpha'}(x)\) in negativem Sinne auf dem Kreise \(K_{\alpha}\Sic{29}\). Man kann deswegen die Summe \(2\omega_{\alpha}+2\omega_{\alpha'}\) auf\Sic{30} ein einziges Integral, ausgedehnt im positiven Sinne über den Kreis \(K_{\alpha}\), ersetzen:
\[2\omega_{\alpha}+2\omega_{\alpha'} = \int\limits_{\alpha}^{-}\left(f(x)-f(x_{\alpha'})\frac{dx_{\alpha'}}{dx}\right)dx.\]
Somit erhält man die Formel
\[2\pi i\left[f(x)\frac{dx}{dt}\right]_{t^{-1}} = \sum_{\alpha=1}^{\varrho}\int\limits_{\alpha}^{-}\left(f(x_{\alpha'})\frac{dx_{\alpha'}}{dx}-f(x)\right)dx.\]

Wir fassen jetzt auch den Fall ins Auge, wo \(f(x)\) in einzelnen Punkten innerhalb des Gebiets unendlich wird wie eine rationale Function, aber nicht auf der Grenze. Dann lässt sich eine rationale Function \(R(x)\) angeben, welche nur innerhalb der Nullfläche unendlich wird, und zwar für die endlichen Punkte genau wie \(f(x)\). Für die Differenz \(f(x)-R(x)\) gilt dann die obige Formel; da aber die singulären Punkte von \(R(x)\) sämmtlich ausserhalb der Kreise \(K_{\alpha}\) liegen, so hat die Hinzufügung von \(R(x)\) keinen Einfluss auf den Werth der Integrale \(2\omega_{\alpha}\); es ist also:
\[2\pi i\left[(f(x)-R(x))\frac{dx}{dt}\right]_{t^{-1}} = \sum_{\alpha=1}^{\varrho}\int\limits_{\alpha}^{-}\left(f(x_{\alpha'})\frac{dx_{\alpha'}}{dx}-f(x)\right)dx.\]
Dies gilt für jede Function \(f(x)\), die im Nullgebiet den Charakter einer eindeutigen rationalen besitzt und auf den Grenzlinien nicht unendlich wird.

Den Fall, dass singuläre Punkte auf der Begrenzung selbst liegen, schliessen wir aus folgendem Grunde aus. Die Functionen, welche wir betrachten, hängen ausser von den eingeführten Variabeln nur ab von den Coefficienten der primitiven Substitutionen. Man kann deswegen die Nullfläche variiren, indem man irgend einen Kreis \(K_{\alpha}\) durch einen unendlich nahen \(L_{\alpha}\) ersetzt und gleichzeitig \(K_{\alpha'}\) durch denjenigen \(L_{\alpha'}\), welcher aus \(L_{\alpha}\) durch dieselbe Transformation \(f_{\alpha'}\) hervorgeht, wie \(K_{\alpha'}\) aus \(K_{\alpha}\).

Um jetzt den im vorigen Paragraphen ausgesprochenen Satz zu beweisen, nehmen wir an, es sei \(J(x)\) eine Integralfunction, welche im Nullgebiet eindeutig ist und keine singulären Punkte besitzt. Daraus folgt, dass die \(\varrho\) Integrale
\[\int\limits_{\alpha}^{-}J'(x)dx\quad (\alpha = 1, 2, \ldots \varrho)\]
den Werth 0 haben. Für \(f(x)\) werde das Product gesetzt:
\NFolio{SC87}{256}\[f(x) = -J'(x)\frac{\partial\log(x, y; \xi, \eta)}{\partial\xi};\]
wobei \(\xi\) einen Punkt innerhalb der Nullfläche bedeuten möge. Der letzte Factor ist eine Integralfunction zweiter Gattung, die innerhalb der Nullfläche unendlich gross wird nur im Punkte \(x = \xi\), und zwar wie \(-\frac{1}{x-\xi}\); es ist also in diesem Falle
\[R(x) = \frac{J'(\xi)}{x-\xi},\]
und daher
\[\left[\frac{dJ(x)}{dt}\Sic{31}-\frac{J'(\xi)}{x-\xi}\frac{dx}{dt}\right]_{t^{-1}} = 0.\]
Hieraus folgt aber, da wir \(J(x)\) auch im unendlich fernen Punkte als regulär angenommen haben, dass \(J'(\xi) = 0\), somit \(J(\xi)\) eine Constante sein muss.

Aus den Entwickelungen des vorigen Paragraphen folgt jetzt:

Alle eindeutigen Functionen, welche beständig den Charakter rationaler besitzen und bei den Substitutionen \(x_{m}\) entweder ungeändert bleiben oder sich nur um additive Constanten ändern, lassen sich darstellen als beständig convergente Summen rationaler Functionen.

Ferner: Alle Integralfunctionen lassen sich zusammensetzen aus rationalen und Logarithmen rationaler Functionen von \(x\).

Es sei jetzt \(F(x)\) eine Function, welche beständig den Charakter einer eindeutigen rationalen besitzt und bei der Substitution \(x_{m}\) entweder ungeändert bleibt, oder sich nur um constante Factoren ändert. Der Logarithmus einer solchen ist offenbar eine Integralfunction und lässt sich wegen des rein logarithmischen Charakters aus den Functionen der ersten und dritten Gattung additiv zusammensetzen:
\[\log(F(x)) = C+\sum c\log(x, y; \xi, \eta)+\sum_{\alpha=1}^{\varrho}c_{\alpha}\log E_{\alpha}(x).\]
Da nun \((x, y; \xi, \eta)\) sich zerlegen lässt in einen Quotienten zweier \(E\)-Functionen, so kann man dieser Gleichung auch folgende Form geben:
\[\log F(x) = C+\sum\overset{\nu}{c}\log E(x, \overset{\nu}{\xi})+\sum c_{\alpha}\log E_{\alpha}(x),\]
wo
\[\sum\overset{\nu}{c} = 0\]
ist und alle Grössen \(\overset{\nu}{\xi}\) als unter einander incongruent angenommen werden dürfen.

\NFolio{SC87}{257}Die Coefficienten \(\overset{\nu}{c}\) und \(c_{\alpha}\) müssen hier sämmtlich ganze Zahlen sein; denn \(\overset{\nu}{c}\log E(x, \overset{\nu}{\xi})\) ändert sich um \(2\pi i\overset{\nu}{c}\), wenn man den Punkt \(\overset{\nu}{\xi}\) umschliesst, \(c_{\alpha}\log E_{\alpha}(x)\) um \(2\pi ic_{\alpha}\) auf dem Kreise \(K_{\alpha}\); diese Zahlen müssen Vielfache von \(2\pi i\) sein, da \(F(x)\) eindeutig ist.

Der allgemeine Ausdruck von \(F(x)\) ist daher folgender:
\[F(x) = C\prod\{E(x, \overset{\nu}{\xi})\}^{m_{\nu}}\prod(E_{\alpha}^{n_{\alpha}}(x)),\]
wo die \(m\) und \(n\) sämmtlich ganze Zahlen, und die Summe der Zahlen \(m\) gleich 0 ist.

Dieser Ausdruck kann, indem man jede Grösse \(\overset{\nu}{\xi}\) so oft aufnimmt, wie die Zahl \(\pm m_{\nu}\) angiebt, auch in dieser Form dargestellt werden:
\[F(x) = CE_{m}(x)\frac{E(x, \overset{1}{\xi})\ldots E(x, \overset{\nu}{\xi})}{E(x, \overset{1}{\eta})\ldots E(x, \overset{\nu}{\eta})},\]
wo \(E_{m}(x)\) die zu irgend einem Index \(m\) gehörige Function bedeutet. \(\overset{1}{\xi}\ldots\overset{\nu}{\xi}\), \(\overset{1}{\eta}\ldots\overset{\nu}{\eta}\) sind dann die vollständigen Systeme der incongruenten Null- und Unendlichkeitswerthe von \(F(x)\)\Fn{Diese Gleichung, verbunden mit den charakteristischen für \(E(x, \xi)\), enthält das \emph{Abel}sche Theorem für die Integralfunctionen der ersten Gattung.}. Eine solche Function muss also für ebensoviel Punktgruppen 0 wie unendlich gross werden. Wenn mindestens ein Nullpunkt \(\xi\) von \(F(x)\) existirt, so lässt sich der Factor \(E_{m}(x)\) fortschaffen, indem man \(\xi\) durch einen congruenten Werth ersetzt.

Wenn man nun berücksichtigt, dass der Quotient
\[\frac{E(x, \xi)}{E(x, \eta)}\]
auch durch \((x, y; \xi, \eta)\) ersetzt werden kann, dieser Ausdruck aber, ebenso wie \(E_{m}(x)\) ein Product von Linearfactoren ist, so folgt:

Jede invariante Function \(\Phi(x)\), sowie jede, die den eindeutig rationalen Charakter besitzt und bei den Substitutionen sich nur um constante Factoren ändert, lässt sich als beständig convergentes Product von Linearfactoren darstellen.

Wir betrachten jetzt eine Function \(G(x)\) von eindeutig rationalem Charakter, die folgende Eigenschaft besitzt: Wenn man \(x\) durch \(x_{m}\) ersetzt, so ändert sich \(G(x)\) um einen Factor
\[\frac{C_{m}}{E_{m}(x)},\] \NFolio{SC87}{258}wo \(C_{m}\) constant ist. Zu Functionen dieser Art kommen wir im letzten Paragraphen. Wenn \(G(x) = 0\) oder \(= \infty\) wird für einen Werth von \(x\), so muss, da \(E_{m}(x)\) nie 0 oder \(\infty\) wird, dies für die ganze Gruppe der zugehörigen Punkte eintreten, und wir setzen bald voraus, dass \(G(x)\) nie \(\infty\) wird, da sich dies immer erreichen lässt durch Multiplication mit Factoren der Form
\[\frac{E(x, \xi)}{E(x, \eta)}.\]
Auch kann angenommen werden, dass kein Nullpunkt auf der Grenze liegt.

Wendet man auf die logarithmische Ableitung einer solchen Function den Integralsatz an, so ergiebt sich, da
\[d\log G(x_{m}) = d\log G(x)-d\log E_{m}(x)\]
ist:
\[2\pi i\left[\frac{d\log G(x)}{dt}-R(x)\frac{dx}{dt}\right]_{t^{-1}} = \sum_{\alpha=1}^{\varrho}\int\limits_{\alpha}^{-}d\log E_{\alpha}(x),\]
also, da
\[\int\limits_{\alpha}^{-}d\log E_{\alpha}(x) = 2\pi i\]
ist:
\[\left[\frac{d\log G(x)}{dt}-R(x)\frac{dx}{dt}\right]_{t^{-1}} = \varrho.\]
Diese Gleichung sagt offenbar nichts anderes aus, als dass die Anzahl der Punkte innerhalb der Nullfläche, wofür \(G(x) = 0\) ist, \(\varrho\) beträgt; wenn, wie natürlich, der unendlich ferne Punkt mitgezählt wird.

Es würde sich offenbar nichts ändern, wenn \(G(x)\) als mehrdeutig angenommen wird, aber so beschaffen, dass \(G(x)\) auf geschlossenem Wege nur um constante Factoren zunimmt. Dieser Fall lässt sich übrigens auf den vorigen zurückführen durch Multiplication mit einem Factor, dessen Logarithmus ein Integral erster Gattung ist. Nur muss \(G(x)\) selbst beständig von rationalem Charakter sein. Im letzten Paragraphen wird eine Function dieser Art aufgestellt, welche Quadratwurzel einer eindeutigen ist.

Dividirt man \(G(x)\) durch die Function \(E(x, \xi)\), welche der Bedingung
\[E(x_{m}, \xi) = \frac{E_{m}(\xi)}{E_{m}(x)\sqrt{\frac{dx}{dx_{m}}E_{m,m}}}E(x, \xi)\]
genügt, so ergiebt sich:

\NFolio{SC87}{259}Eine Function \(H(x)\), die Gleichungen von der Form
\[H(x_{m}) = c_{m}\sqrt{\frac{dx}{dx_{m}}}H(x)\]
genügt, muss für \(\varrho-1\) Punktgruppen mehr verschwinden als unendlich gross werden und ausserdem 0 werden von der ersten Ordnung für \(x = \infty\). Man kann noch Producte von Functionen der einen und der andern Art betrachten und dadurch Sätze ableiten, die mit bekannten in offenbarem Zusammenhang stehen.

\Head{\SecKey{2-s9}§ 9.}
Dass je zwei invariante Functionen \(p = \Phi(x)\), \(q = \Phi_{1}(x)\) durch eine algebraische Gleichung \(G(p, q) = 0\) mit einander verbunden sind, geht, wohl am einfachsten, in dieser Weise hervor. Es sei \(n\) die Anzahl der incongruenten Stellen, in denen \(p\) und \(q\) unendlich werden, und \(m\) die höchste Ordnungszahl. Bildet man die \(\frac{(r+1)(r+2)}{2}-1\) Producte \(p^{\alpha}q^{\beta}\), bei denen die Summe der Exponenten \(\alpha+\beta\leqq r\) ist, so sind dies invariante Functionen, die sämmtlich nur an denselben Stellen, und an keiner von höherer Ordnung als \(rm\), unendlich werden. Alle diese müssen sich durch \(rm.n\) Integralfunctionen zweiter Gattung linear ausdrücken lassen; wenn also
\[\frac{(r+1)(r+2)}{2}-1 > rmn, \text{ d. h. } r+3 > mn\Sic{32}\]
angenommen wird, so muss zwischen ihnen eine lineare Gleichung mit constanten Coefficienten bestehen. Es muss daher auch eine irreductible Gleichung existiren, durch welche beide Functionen verbunden sind.

Auf die Beziehung zwischen diesen algebraischen Gleichungen und der Functionenklasse \(\Phi(x)\) möchte ich etwas genauer eingehen, indem ich mich hierbei der Vorstellungen und Sätze bediene, welche der \emph{Weierstrass}schen Theorie der \emph{Abel}schen Functionen zu Grunde liegen.

Es sei \(G(p, q)\) eine unzerlegbare ganze Function von \(p\) und \(q\); so wird durch \(G(p, q) = 0\) ein algebraisches Gebilde definirt: die Gesammtheit der Werthsysteme \((p, q)\), welche dieser Gleichung genügen.

Setzt man \(p = \frac{1}{r}\), so wird \(G(p, q)\) durch Multiplication mit einer bestimmten Potenz von \(r\) übergehen in eine unzerlegbare ganze Function von \(r\) und \(q\); wenn \(r = 0\), \(q = c\) ein Werthsystem ist, wofür diese verschwindet, \NFolio{SC87}{260}so wird das Werthepaar \(p = \infty\), \(q = c\) ebenfalls zum Gebilde \((p, q)\) gerechnet. Ebenso kann \(q\) einen unendlich grossen Werth haben.

Ist nun \(p = a\), \(q = b\) eins der zum Gebilde gehörigen Werthepaare, so ist es möglich, ein Functionenpaar aufzustellen: \(p = \varphi(t)\), \(q = \psi(t)\), ausgedrückt durch Reihen nach aufsteigenden ganzen Potenzen von \(t\), die innerhalb eines bestimmten Bezirks convergiren, das folgende Eigenschaften besitzt:

1) Die beiden Reihen genügen identisch der Gleichung \(G(p, q) = 0\) und reduciren sich für \(t = 0\) auf die gegebenen Werthe \(a\), \(b\).

2) Die Umkehrung der beiden Gleichungen \(p = \varphi(t)\), \(q = \psi(t)\) oder ihre Auflösung nach \(t\) liefert nur einen Werth dieser Grösse.

Damit die letzte Bedingung erfüllt ist, ist offenbar nothwendig und hinreichend, dass sich zwei ganze Zahlen \(m\), \(n\) angeben lassen von der Beschaffenheit, dass \((p-a)^{m}(q-b)^{n}\) für \(t = 0\) von der ersten Ordnung verschwindet. Wenn \(a = \infty\) ist, so tritt \(\frac{1}{p}\) für \(p-a\) ein. Man kann also die letzte Bedingung auch so ausdrücken, dass man sagt: es muss rationale Functionen von \(p\), \(q\) geben, die für \(t = 0\) von der ersten Ordnung verschwinden.

Ein solches Functionenpaar nennt Herr \emph{Weierstrass} ein Element des Gebildes. Beschränkt man \(t\) auf einen kleinen Bereich, der den Nullpunkt umgiebt, so bilden die entsprechenden Werthepaare \((p, q)\) die Umgebung der Stelle \((a, b)\) des Gebildes. Jedem Werthe von \(t\) in der Umgebung des Nullpunktes entspricht eine bestimmte Stelle \((p, q)\) des Gebildes in der Umgebung von \((a, b)\) und umgekehrt.

Die Grösse \(t\), durch welche \(p\) und \(q\) dargestellt sind in der Nähe von \((a, b)\), ist nicht vollständig bestimmt; sie kann ersetzt werden durch jede andere Grösse \(\tau\), die mit \(t\) verbunden ist durch eine Gleichung
\[\tau = \alpha t+\beta t^{2}+\gamma t^{3}+\text{etc.},\]
wo \(\alpha\) von 0 verschieden ist. Von dem so entstehenden Functionenpaar \(\overline{\varphi}(\tau)\), \(\overline{\psi}(\tau)\) sagt man, dass es dasselbe Element darstelle. Deswegen kann für \(t\) immer eine rationale Function von \(p\), \(q\) gewählt werden. Es kann aber der Fall eintreten, dass zu einem Werthepaar \((a, b)\) verschiedene Elemente gehören. Dann ist \((a, b)\) als Punkt des Gebildes so oft zu zählen, als es verschiedene Elemente giebt, die sich für \(t = 0\) auf \((a, b)\) reduciren.

Es ist nun, wenn jedem Punkt ein Element zugeordnet ist, die Möglichkeit \NFolio{SC87}{261}gegeben, sich in dem Gebilde stetig zu bewegen. Man gehe von \((a, b)\) aus zu einem andern Punkte \((a_{1}, b_{1})\) in der Umgebung von \((a, b)\), also im Convergenzbezirk des Elements. \((a_{1}, b_{1})\) besitzt selbst eine Umgebung und liegt in der Umgebung anderer Stellen; man kann daher fortschreiten zu immer neuen Punkten \((a_{2}, b_{2})\), \((a_{3}, b_{3})\) etc., und zwar lässt sich beweisen, dass man durch eine endliche Anzahl derartiger Schritte zu jedem Punkte des Gebildes gelangen kann.

Da jedem Punkte \((a, b)\) ein bestimmtes Element zugeordnet ist, so erhält eine rationale Function \(R(p, q)\) in jedem Punkte einen bestimmten Werth, und wenn sie 0 oder \(\infty\) wird, so existirt dafür eine bestimmte Ordnungszahl.

Es können jetzt aber auch allgemeinere Functionen von \(p\), \(q\) betrachtet werden. Eine solche, \(F(p, q)\), können wir uns zunächst in der Nähe eines Punktes \((a, b)\) durch eine Reihe \(\mathfrak{P}(t)\) definirt denken. Wenn man von hier aus \(F(p, q)\) fortsetzen kann auf beliebigem Wege nach jedem andern Punkte des Gebildes, und zwar so, dass in der Nähe jeder Stelle, zu der man gelangt, \(F(p, q)\) durch eine Reihe nach aufsteigenden ganzen Potenzen des zugehörigen \(t\) dargestellt werden kann, so sagt man, auch wenn die Function mehrdeutig ist, sie besitze beständig den Charakter einer rationalen. Von dieser Art sind die Integrale zweiter Gattung. Wenn die Potenzentwickelungen von \(F\) nie negative Potenzen enthalten, also \(F\) nie \(\infty\) wird, so sagt man: \(F\) besitze den Charakter einer ganzen Function von \((p, q)\). Dies ist die Eigenschaft der Integrale erster Gattung. Es gilt der Satz: Eine eindeutige Function von \((p, q)\), welche beständig den Charakter einer rationalen besitzt, ist nothwendig eine rationale.

Ausser auf diese allgemeinen Sätze der \emph{Weierstrass}schen Theorie beziehen wir uns im Folgenden noch auf einen speciellen aus der Theorie der Integrale.

Wenn die Gleichung \(G(p, q) = 0\) vom Range --- nach \emph{Riemann}scher Bezeichnung vom Geschlechte --- 0 ist, so giebt es eine rationale Function \(z\) von \(p\) und \(q\), die in einem willkürlich angenommenen Punkte \((p_{0}, q_{0})\) von der ersten Ordnung verschwindet, in einem zweiten \((p_{1}, q_{1})\), den man ebenfalls willkürlich annehmen kann, in der gleichen Weise unendlich wird, an jeder andern Stelle dagegen einen von 0 verschiedenen endlichen Werth hat.

Ist die Gleichung von höherem Range, so existirt zwar keine rationale \NFolio{SC87}{262}Function von dieser Beschaffenheit, wohl aber eine transcendente, deren Logarithmus ein Integral dritter Gattung ist. Sie ist nicht eindeutig, besitzt aber beständig den Charakter einer rationalen und ändert sich auf geschlossenen Wegen nur um constante Factoren.

Kehren wir jetzt zu unserer Untersuchung zurück. Da \(p\) und \(q\) invariante Functionen der Klasse sind, so ist jede rationale Function von \(p\), \(q\) ebenfalls eine Function \(\Phi(x)\) der Klasse; ferner jede durch Integration einer rationalen entspringende
\[J(p, q) = \int R(p, q)dp\]
eine Integralfunction \(J(x)\) in unserm Sinne. Allgemein muss jede Function von \(p\), \(q\), die beständig den Charakter einer rationalen besitzt, aufgefasst als abhängig von \(x\), dieselbe Eigenschaft haben für alle Punkte der Ebene, mit Ausnahme der wesentlich singulären. Dies muss also auch gelten von der eben erwähnten Grösse \(z\). Indem man zu \(z\) einen Factor hinzufügt, dessen Logarithmus eine Integralfunction erster Gattung ist, kann man \(z\) in eine eindeutige Function verwandeln; dann muss \(z\) zu denjenigen Functionen gehören, die im vorigen Paragraphen betrachtet und mit \(F(x)\) bezeichnet wurden. Daraus folgt aber, dass \(z\) für eben soviel incongruente Werthe von \(x\) Null wie unendlich gross werden muss, wenn jeder Werth so oft gezählt wird, als die Ordnungszahl beträgt.

Wir denken uns jetzt die Functionen \(p = \Phi(x)\), \(q = \Phi_{1}(x)\) in folgender Weise gewählt:

\(p\) werde unendlich an einer Stelle \(x = \xi\) der Nullfläche von der ersten Ordnung, ausserdem an beliebig vielen andern von irgend welcher Ordnung. \(q\) erhalte für \(x = \xi\) einen endlichen Werth \(c\), werde aber an den übrigen Unendlichkeitsstellen von \(p\) ebenfalls unendlich gross. Dem Werthepaar \(p = \infty\), \(q = c\) entspricht dann nur ein Punkt der Nullfläche, und in der Nähe desselben lassen sich \(p\) und \(q\) durch Potenzreihen von dieser Form darstellen:
\[\begin{aligned} p &= \frac{\alpha}{x-\xi}+\alpha_{0}+\alpha_{1}(x-\xi)+\text{etc.} \\ q &= c+c_{1}(x-\xi)+c_{2}(x-\xi)^{2}+\text{etc.} \end{aligned}\]

Aus dieser Form der Gleichungen geht hervor, dass sie ein Element des Gebildes darstellen, dass man also hier \(x-\xi\) für \(t\) setzen kann.

Wenn wir nun bei der Bildung der Grösse \(z\) für \(p_{1}\), \(q_{1}\) dieses \NFolio{SC87}{263}Werthepaar: \(p_{1} = \infty\), \(q_{1} = c\) nehmen, für \((p_{0}, q_{0})\) irgend einen andern Punkt des Gebildes, so wird \(z\) nur an dieser einen Stelle des Nullgebiets unendlich gross und zwar von der ersten Ordnung. Folglich muss \(z\) für einen und nur einen Punkt \(\eta\) der Nullfläche verschwinden und zwar ebenfalls von der ersten Ordnung. Es muss deshalb dort:
\[z = z_{1}(x-\eta)+z_{2}(x-\eta)^{2}+\text{etc.}\]
sein, wo \(z_{1}\) nicht 0 ist. Das heisst:

Jeder Stelle \((p_{0}, q_{0})\) des Gebildes entspricht ein und nur ein Punkt der Nullfläche, und eine Function \(t\) von \(p\) und \(q\), welche an dieser Stelle von der ersten Ordnung 0 wird, wird auch von der ersten Ordnung 0, als abhängig von \(x\) betrachtet, in dem entsprechenden Punkte der Nullfläche.

\(\eta\) kann auch der Punkt \(\infty\) sein; dann tritt \(\frac{1}{x}\) für \(x-\eta\) ein.

Denkt man sich \(p\), \(q\) in dieser Weise gewählt, so gehören zu einem Punkte \((p_{0}, q_{0})\) des Gebildes unendlich viele Werthe von \(x\); diese sind aber alle unter einander congruent. Ist \(x_{0}\) einer derselben, so kann man \(p\) und \(q\) nach Potenzen von \(x-x_{0}\) (oder \(\frac{1}{x}\), wenn \(x_{0} = \infty\)) entwickeln. Diese Reihen stellen dann, im \emph{Weierstrass}schen Sinne, das zur Stelle \((p_{0}, q_{0})\) gehörige Element des Gebildes dar. Deswegen kann man sagen, dass das Gebilde \((p, q)\) durch die Functionen \(p = \Phi(x)\), \(q = \Phi_{1}(x)\) ausnahmslos dargestellt wird.

Ist \(r = \Phi_{2}(x)\) irgend eine dritte invariante Function, so kann man diese als abhängig von \(p\), \(q\) betrachten. Zu einem Punkte \((p, q)\) gehören unendlich viele Werthe \(x\); da diese aber sämmtlich congruent sind, nur ein Werth von \(r\). \(r\) ist also eine eindeutige Function von \((p, q)\). Ferner: ist \(x_{0}\) einer der zu \((p_{0}, q_{0})\) gehörigen Werthe von \(x\), so lässt sich \(r\) nach ganzen Potenzen von \(x-x_{0}\), aber auch \(x-x_{0}\) nach ganzen Potenzen der zu \((p_{0}, q_{0})\) gehörigen Grösse \(t\) entwickeln; folglich besitzt \(r\) beständig den Charakter einer rationalen Function von \(p\), \(q\). Mithin ist \(\Phi_{2}(x)\) eine rationale Function von \(p\), \(q\).

Denkt man sich ferner irgend eine Integralfunction \(J(x)\), so ist der Quotient
\[\frac{J'(x)}{\Phi'(x)} = \frac{dJ(x)}{dp}\]
eine invariante Function von \(x\), also eine rationale von \(p\), \(q\); daher ist
\NFolio{SC87}{264}\[J(x) = \int R(p, q)dp.\]
Speciell muss jeder Integralfunction, die nie \(\infty\) wird, ein Integral erster Gattung entsprechen. Da nun genau \(\varrho\) linear unabhängige Integralfunctionen \(J(x)\) erster Gattung existiren, so muss die zwischen \(p\) und \(q\) bestehende Gleichung vom Range \(\varrho\) sein.

Wenn in dem hier angegebenen Sinne ein algebraisches Gebilde, definirt durch eine Gleichung \(G(p, q) = 0\) vom Range \(\varrho\), dargestellt sein soll durch Functionen \(p = \Phi(x)\), \(q = \Phi_{1}(x)\) einer dritten Variabeln \(x\), so ist nicht unumgänglich nothwendig, dass \(\Phi\) und \(\Phi_{1}\) eindeutige Functionen von \(x\) sind; die Grundbedingungen sind vielmehr folgende:

Erstens muss \(x\), als Function von \(p\) und \(q\) betrachtet, beständig den Charakter einer rationalen besitzen;

zweitens muss, wenn \((p_{0}, q_{0})\) irgend ein Punkt des Gebildes und \(x_{0}\) einer der zugehörigen Werthe von \(x\) ist, \(x-x_{0}\) (oder \(\frac{1}{x}\), wenn \(x_{0} = \infty\)) in der Nähe von \((p_{0}, q_{0})\) unendlich klein werden von der ersten Ordnung.

Sind diese beiden Bedingungen erfüllt, so lässt sich jedes Element des Gebildes darstellen durch Entwickelungen von \(p\) und \(q\) nach Potenzen von \(x-x_{0}\), oder \(\frac{1}{x}\), sowie umgekehrt jede derartige Entwickelung ein Element darstellt.

Ist \(\varrho > 1\), so lassen sich Functionen \(x\), die diesen beiden Bedingungen genügen, leicht definiren als Quotienten der Integrale linear-homogener Differentialgleichungen zweiter Ordnung, deren Coefficienten rationale Functionen von \(p\) und \(q\) sind. Der eine Coefficient kann willkürlich angenommen werden, da es nur auf den Quotienten der Integrale ankommt; der andere ist dann bestimmt bis auf \(3\varrho-3\) Constanten, die gleichfalls willkürlich gewählt werden können. Für \(\varrho = 2\) und 3 sind diese Differentialgleichungen von mir angegeben worden in der anfangs citirten Arbeit über das Abbildungsproblem (S. 348--351). Für andere lineare Differentialgleichungen zweiter Ordnung, als solche, die dieser besonderen Klasse angehören, sind die beiden Grundbedingungen sicher nicht erfüllt.

Kommt nun noch als dritte Bedingung hinzu, dass \(p\), \(q\) eindeutige Functionen von \(x\) sein sollen, dass also \(x\) nicht den gleichen Werth in zwei verschiedenen Punkten des Gebildes annehmen darf, so wird hierdurch über die \(3\varrho-3\) Constanten der Differentialgleichung verfügt, aber nicht eindeutig, \NFolio{SC87}{265}wie schon aus dem Falle \(\varrho = 1\) hervorgeht. Es existiren Functionen \(\Phi(x)\) von ganz verschiedenem Charakter, die den drei Bedingungen genügen; die hier behandelten sind nur eine besonders einfache Art derselben.

Man könnte, da die Coefficienten der Gleichungen \(G(p, q) = 0\) ebenfalls Grössen sind, die sich in bestimmter analytischer Form darstellen lassen, für diese Gleichungen das Problem der Darstellung als gelöst betrachten. Freilich ist die Lösung nicht eine so befriedigende wie die der Gleichungen ersten Ranges durch elliptische Functionen.

Für Gleichungen vom Range 1 gilt ebenso wie für solche vom Range 0 der Satz: Wenn man die Gesammtheit aller rationalen Functionen von \(p\), \(q\) auffasst und aller, welche beständig den Charakter rationaler besitzen, so giebt es unter diesen eine, \(x\), von der alle übrigen eindeutige Functionen sind; und die allgemeinste Grösse, welche dieser Bedingung genügt, ist eine linear gebrochene Function \(f(x)\).

Von dieser Beschaffenheit ist bei unserer Untersuchung die Grösse \(x\) nicht. Es werden zwar Integrale zweiter Gattung als eindeutige Functionen von \(x\) dargestellt. Dagegen sind die Integrale erster Gattung vieldeutig und nur als Logarithmen eindeutiger dargestellt\Fn{Die Arbeiten von den Herren \emph{Poincaré} und \emph{Klein} über diesen Gegenstand sind bekannt. Ich erhielt vor dem Abschluss dieser Untersuchung eine Schrift von Herrn \emph{H. Weber:} Ein Beitrag zu Herrn \emph{Poincaré}s Theorie der \emph{Fuchs}schen Functionen. Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, Jahrgang 1886 No. 10, S. 359--370, deren Inhalt sich theilweise mit dieser deckt. Namentlich werden dort auch die Product-Ausdrücke eingeführt, aber unter anderen Voraussetzungen.}.

\Head{\SecKey{2-s10}§ 10.}
Es handelt sich jetzt darum, die Function \(E(x, \xi)\), als abhängig von \(p\), \(q\), durch Differentialgleichungen zu bestimmen. An Stelle von \(\Phi(x)\) und \(\Phi_{1}(x)\) mögen hier die Bezeichnungen \(p(x)\) und \(q(x)\) gewählt und zur Abkürzung
\[p(x) = p,\quad q(x) = q;\quad p(\xi) = p_{0},\quad q(\xi) = q_{0}\]
gesetzt werden. --- Wenn man die Gleichung:
\[\log\frac{E(x, \xi)E(y, \eta)}{E(x, \eta)E(y, \xi)} = \sum_{m}\log\frac{(\xi-x_{m})(\eta-y_{m})}{(\eta-x_{m})(\xi-y_{m})}\]
nach \(\xi\) differentiirt und den Differentialquotienten:
\NFolio{SC87}{266}\[\frac{\partial}{\partial\xi}\log E(x, \xi) \text{ mit } L_{2}(x, \xi) \tag{I.}\]
bezeichnet, so ergiebt sich:
\[L_{2}(x, \xi)-L_{2}(y, \xi) = \sum_{m}\left(\frac{1}{\xi-x_{m}}-\frac{1}{\xi-y_{m}}\right).\]
Sondert man hier dasjenige Glied ab, welches dem Index \(m = 0\) entspricht, so kann man in dem Rest \(y\) mit \(\xi\) zusammenfallen lassen. Da nun nach \Go{or-2-s5}{§ 5}, Gleichung \Go{or-eq-249-V}{(V.)}:
\[L_{2}(y, \xi)+\frac{1}{y-\xi} = 0 \text{ ist für } y = \xi,\]
so ergiebt sich:
\[\EqKey{or-eq-348-II}L_{2}(x, \xi) = \frac{1}{\xi-x}+\sum'_{m}\left(\frac{1}{\xi-x_{m}}-\frac{1}{\xi-\xi_{m}}\right), \tag{II.}\]
wo zu summiren ist über alle von 0 verschiedenen Indices \(m\). Nun folgt aus den charakteristischen Gleichungen für \(E(x, \xi)\) (\Go{or-2-s5}{§ 5}, Gleichung \Go{or-eq-257-X}{(X.)}):
\[L_{2}(x_{n}, \xi) = L_{2}(x, \xi)+\frac{\partial}{\partial\xi}\log E_{n}(\xi).\]
Als abhängig von \(x\) betrachtet ist daher \(L_{2}(x, \xi)\) eine Integralfunction zweiter Gattung und zwar eine solche, die für \(x = \xi\) unendlich wird wie \(\frac{-1}{x-\xi}\), ausserdem nur für die congruenten Werthe.

Bildet man die Ableitung von \(\log E(x, \xi)\) nach \(x\) und \(\xi\) und dividirt diese durch \(p'(x)\) und \(p'(\xi)\), so folgt hieraus, dass dieser Ausdruck eine invariante Function von \(x\), und da er symmetrisch ist, auch von \(\xi\) sein muss. Er kann also ausgedrückt werden durch eine rationale und symmetrische Function der beiden Werthsysteme \((p, q)\) und \((p_{0}, q_{0})\):
\[\frac{\partial^{2}\log E(x, \xi)}{p'(x)p'(\xi)\partial x\partial\xi} = R(p, q; p_{0}, q_{0}). \tag{III.}\]
Die Bestimmung dieser rationalen Function ist eine Aufgabe, die ganz der Theorie der Integrale angehört. Nimmt man \(p_{0} = p(\xi)\), \(q_{0} = q(\xi)\) als constante Grössen an und \(p'(\xi)\) als von 0 verschieden, so ist
\[\frac{\partial\log E(x, \xi)}{p'(\xi)\partial\xi} = \int^{p,q}R(p, q; p_{0}, q_{0})dp+\text{Const.}\]
Da die Entwickelung von
\NFolio{SC87}{267}\[\frac{1}{p-p_{0}} = \frac{1}{p(x)-p(\xi)}\]
nach aufsteigenden Potenzen von \(x-\xi\) anfängt mit
\[\frac{1}{p'(\xi)(x-\xi)},\]
so ist das Integral der rationalen Function ein solches von der zweiten Gattung, das nur an der einen Stelle \((p_{0}, q_{0})\) unendlich wird und zwar wie \(\frac{-1}{p-p_{0}}\). Da es ausserdem einer eindeutigen Function von \(x\) gleich ist, so muss es ungeändert bleiben auf denjenigen \(\varrho\) geschlossenen Linien des Gebildes, welche den Kreisen \(K_{1}\), \(\ldots\) \(K_{\varrho}\) entsprechen. Durch diese Bedingungen ist die Integralfunction bestimmt bis auf eine additive Constante, \(R\) selbst also vollständig, und zwar erkennt man, dass die Coefficienten von \(R\) rational sind in den Coefficienten der Gleichung und in \(\varrho\) Systemen von Perioden der Normalintegrale erster und zweiter Gattung. Wir nehmen deshalb diese Function als gegeben an.

Wir setzen jetzt \(x\) nahe an \(\xi\) voraus, beschränken also \((p, q)\) auf die Umgebung von \((p_{0}, q_{0})\). Unter dieser Voraussetzung definiren wir die Integralfunction
\[J(p, q; p_{0}, q_{0}) = \int^{p, q}R(p, q; p_{0}, q_{0})dp \tag{IV.}\]
so, dass
\[J(p, q; p_{0}, q_{0})+\frac{1}{p-p_{0}} = 0 \text{ ist für } (p, q) = (p_{0}, q_{0}). \tag{V.}\]
Wir können dann setzen:
\[\EqKey{or-eq-350-VI}L_{2}(x, \xi) = J(p, q; p_{0}, q_{0})p'(\xi)+\chi(\xi), \tag{VI.}\]
wo \(\chi(\xi)\) eine noch zu bestimmende Function von \(\xi\) bedeutet. Ausser diesen Ausdrücken führen wir noch eine rationale Function \(R(p_{0}, q_{0})\) ein, den Werth von
\[R(p, q; p_{0}, q_{0})-\frac{1}{(p-p_{0})^{2}} = R(p_{0}, q_{0}) \text{ für } (p, q) = (p_{0}, q_{0}). \tag{VII.}\]

Nach diesen Vorbereitungen entwickeln wir beide Seiten der Gleichung \Go{or-eq-350-VI}{(VI.)} nach Potenzen von \(x-\xi\). Man kann setzen:
\[R(p, q; p_{0}, q_{0}) = \frac{1}{(p-p_{0})^{2}}+R(p_{0}, q_{0})+c_{1}(p-p_{0})+\text{etc.},\] \NFolio{SC87}{268}also:
\[J(p, q; p_{0}, q_{0}) = -\frac{1}{p-p_{0}}+R(p_{0}, q_{0})(p-p_{0})+\text{etc.}\]
Wenn man nun \(\frac{1}{p-p_{0}}\) und \(p-p_{0}\) durch Potenzreihen von \(x-\xi\) ersetzt, so ergiebt sich aus \Go{or-eq-350-VI}{(VI.)}:
\[L_{2}(x, \xi) = \frac{-1}{x-\xi}+A+B(x-\xi)+\text{etc.},\]
wo
\[\begin{aligned} A &= \frac{1}{2}\frac{p''(\xi)}{p'(\xi)}+\chi(\xi), \\ B &= \frac{1}{6}\frac{p'''(\xi)}{p'(\xi)}-\frac{1}{4}\left(\frac{p''(\xi)}{p'(\xi)}\right)^{2}+R(p_{0}, q_{0})p'^{2}(\xi) \end{aligned}\]
ist. --- Andererseits können wir aber auch den Reihen-Ausdruck \Go{or-eq-348-II}{(II.)} nach Potenzen von \(x-\xi\) entwickeln. Auf diese Weise ergiebt sich:
\[L_{2}(x, \xi) = \frac{1}{\xi-x}+(x-\xi)\sum'_{m}\left(\frac{\frac{d\xi_{m}}{d\xi}}{(\xi-\xi_{m})^{2}}\right)+\text{etc.}\]
Wenn wir beide Ausdrücke vergleichen und die Function
\[\sum'_{m}\left(\frac{\frac{dx_{m}}{dx}}{(x-x_{m})^{2}}\right) \text{ mit } \psi(x) \tag{VIII.}\]
bezeichnen\Fn{Setzt man: \[E(x, \xi) = e_{1}(x-\xi)+e_{2}(x-\xi)^{2}+e_{3}(x-\xi)^{3}+\text{etc.},\] so ist \(e_{1} = 1\), \(e_{2} = 0\), wie aus \Go{or-2-s5}{§ 5}, \Go{or-eq-249-V}{(V.)} hervorgeht. Es ist dann \[\frac{\partial\log E(x, \xi)}{\partial\xi} = \frac{1}{\xi-x}-2e_{3}(x-\xi)-\text{etc.},\] also \(-\frac{1}{2}\psi(\xi)\) zugleich der Coefficient von \((x-\xi)^{3}\) in der Entwickelung von \(E(x, \xi)\) nach Potenzen von \(x-\xi\): \[E(x, \xi) = (x-\xi)-\frac{1}{2}\psi(\xi)(x-\xi)^{3}-\text{etc.}\]}, so ergiebt sich:
\[A = 0,\quad B = \psi(\xi);\]
oder:
\[\EqKey{or-eq-351-IX}\chi(x) = -\frac{1}{2}\frac{d\log p'(x)}{dx}, \tag{IX.}\]
\[\EqKey{or-eq-351-X}\frac{1}{6}\frac{p'''(x)}{p'(x)}-\frac{1}{4}\left(\frac{p''(x)}{p'(x)}\right)^{2} = \psi(x)-R(p, q)\left(\frac{dp}{dx}\right)^{2}. \tag{X.}\] \NFolio{SC87}{269}\(\psi(x)\) wird für keinen Werth von \(x\) unendlich gross, dagegen 0 von der vierten Ordnung für \(x = \infty\). Die charakteristische Eigenschaft von \(\psi(x)\) ergiebt sich hier wie bei den früher eingeführten Functionen direct aus der Darstellung. Setzt man \(x_{n}\) für \(x\), so wird
\[\psi(x_{n}) = \sum'_{m}\frac{\frac{dx_{mn}}{dx_{n}}}{(x_{n}-x_{mn})^{2}}.\]
Man kann aber hier \(mn\) ersetzen durch \(nm\); denn zu jedem Index \(m\) existirt ein zweiter, \(p\), so dass \(mn = np\) ist; ist \(m = 0\), so ist auch \(p = 0\). Wenn man nun die identische Gleichung anwendet:
\[(f(x)-f(y))^{2} = f'(x)f'(y)(x-y)^{2},\]
welche für jede lineare Function gilt, indem man \(f_{n}\) für \(f\) und \(x_{m}\) für \(y\) nimmt, so ergiebt sich:
\[(x_{n}-x_{nm})^{2} = \frac{dx_{n}}{dx}\cdot\frac{dx_{nm}}{dx_{m}}(x-x_{m})^{2},\]
und hieraus folgt:
\[\frac{\frac{dx_{nm}}{dx_{n}}}{(x_{n}-x_{nm})^{2}} = \left(\frac{dx}{dx_{n}}\right)^{2}\frac{\frac{dx_{m}}{dx}}{(x-x_{m})^{2}};\]
mithin:
\[\psi(x_{n})\left(\frac{dx_{n}}{dx}\right)^{2} = \psi(x). \tag{XI.}\]

Hieraus folgt, dass der Quotient:
\[\EqKey{or-eq-352-XII}\frac{\psi(x)}{\left(\frac{dp}{dx}\right)^{2}} = R_{1}(p, q) \tag{XII.}\]
eine rationale Function ist. Die Bestimmung dieser rationalen Function ist das bekannte, noch zu lösende Problem. Es hatte sich am Schluss von \Go{or-2-s8}{§ 8} ergeben, dass eine Function \(H(x)\), die charakteristischen Gleichungen von der Form
\[H(x_{m}) = C_{m}\sqrt{\frac{dx}{dx_{m}}}H(x)\]
genügt, für \(\varrho-1\) Punktgruppen mehr verschwinden als unendlich gross werden muss. \(\psi(x)\) ist das Product der vierten Potenz einer solchen Function mit einer invarianten; folglich wird \(\psi(x) = 0\) für \(4\varrho-4\) Punktgruppen; \NFolio{SC87}{270}ausserdem für \(x = \infty\) von der vierten Ordnung. Hieraus folgt, dass nicht mehr als \(3\varrho-3\) linear unabhängige Functionen existiren können, welche nie unendlich werden und denselben charakteristischen Gleichungen genügen wie \(\psi(x)\).

Wenn wir den Ausdruck für \(\psi(x)\) in die Gleichung \Go{or-eq-351-X}{(X.)} einsetzen, so erhalten wir die Differentialgleichung für \(p(x)\).

Wir denken uns jetzt eine Integralfunction erster Gattung:
\[\EqKey{or-eq-354-XIII}J(x) = \int H(p, q)dp, \tag{XIII.}\]
so gewählt, dass die \(2\varrho-2\) wesentlichen Nullpunkte von \(J'(x)\) paarweise zusammenfallen und demnach nicht nur \(J'(x)\), sondern auch \(\sqrt{J'(x)}\) eine Function ist, die beständig den Charakter einer ganzen rationalen besitzt. Sie ist zwar nicht eindeutig, sondern kann auf geschlossenen Wegen ihr Zeichen ändern, könnte aber durch Multiplication mit Quadratwurzeln der Grössen \(E_{\alpha}(x)\) in eine eindeutige verwandelt werden. --- Betrachtet man an Stelle von \(E(x, \xi)\) das Product
\[E(x, \xi)\sqrt{J'(x)}\sqrt{J'(\xi)} = G(x, \xi), \tag{XIV.}\]
so wird diese Function im Punkte \(x = \infty\) nicht mehr singulär, da zwar \(E(x, \xi)\) für \(x = \infty\) von der ersten Ordnung unendlich gross wird, dafür aber \(J'(x)\) von der zweiten Ordnung 0. --- Diese Function \(G(x, \xi)\) genügt den charakteristischen Gleichungen
\[G(x_{n}, \xi) = \pm\frac{E_{n}(\xi)}{E_{n}(x)\sqrt{E_{n,n}}}G(x, \xi), \tag{XV.}\]
wie unmittelbar aus denen für \(E(x, \xi)\) hervorgeht; sie wird 0 für \(\varrho\) Punktgruppen: nämlich \(x = \xi\) und die Nullwerthe von \(\sqrt{J'(x)}\). Von dem Logarithmus dieser Function \(G\) lassen sich die Ableitungen nach \(p\) und \(p_{0}\) vollständig angeben. Es ist
\[\frac{\partial\log G(x, \xi)}{\partial p_{0}} = \frac{\partial\log E(x, \xi)}{p'(\xi)\partial\xi}+\frac{1}{2}\frac{\partial\log J'(\xi)}{\partial p_{0}}.\]
Aber, nach \Go{or-eq-350-VI}{(VI.)} und \Go{or-eq-351-IX}{(IX.)}:
\[\frac{\partial\log E(x, \xi)}{p'(\xi)\partial\xi} = J(p, q; p_{0}, q_{0})-\frac{1}{2}\frac{\partial\log p'(\xi)}{\partial p_{0}};\]
folglich, da
\NFolio{SC87}{271}\[J'(\xi) = H(p_{0}, q_{0})p'(\xi):\]
\[\frac{\partial\log G(x, \xi)}{\partial p_{0}} = J(p, q; p_{0}, q_{0})+\frac{1}{2}\frac{\partial\log H(p_{0}, q_{0})}{\partial p_{0}}.\]
Die Ableitung derselben Function \(\log G\) nach \(p\) ergiebt sich hieraus, indem man \((p, q)\) mit \((p_{0}, q_{0})\) vertauscht:
\[\EqKey{or-eq-354-XVI}\frac{\partial\log G}{\partial p} = J(p_{0}, q_{0}; p, q)+\frac{1}{2}\frac{\partial\log H(p, q)}{\partial p}. \tag{XVI.}\]

Wenn man das Zeichen von \(\sqrt{J'(x)}\) so fixirt, dass diese Grösse für \(x = \xi\) in \(\sqrt{J'(\xi)}\) übergeht, so ist, da
\[\frac{E(x, \xi)}{x-\xi} = 1 \text{ ist für } x = \xi,\]
auch:
\[\frac{G(x, \xi)}{x-\xi} = J'(\xi) \text{ für } x = \xi.\]
Gleichzeitig ist
\[\frac{p(x)-p(\xi)}{x-\xi} = p'(\xi) \text{ für } x = \xi,\]
also:
\[\frac{G(x, \xi)}{p-p_{0}} = H(p_{0}, q_{0}) \text{ für } x = \xi.\]
Es wird also, wenn wir \(G\) als Function von \(p\) und \(q\) betrachten, definirt zunächst für die Umgebung der Stelle \((p_{0}, q_{0})\), in diesem Punkte selbst \(G = 0\) und
\[\frac{dG}{dp} = H(p_{0}, q_{0}). \tag{XVII.}\]

Fügt man diese Bedingung noch hinzu zu der Differentialgleichung \Go{or-eq-354-XVI}{(XVI.)}, so ist hierdurch \(G\) als Function von \(p\) und \(q\) vollständig bestimmt.

Diese Function \(G\) ist bekannt; abgesehen von einem constanten Factor, lässt sie sich darstellen durch eine ungerade Thetafunction, deren Variabeln und Moduln die Grössen
\[v_{\alpha} = \frac{1}{2\pi i}\log\frac{E_{\alpha}(x)}{E_{\alpha}(\xi)}, \tag{XVIII.}\]
\[\tau_{\alpha\beta} = \frac{1}{2\pi i}\log E_{\alpha,\beta} \tag{XIX.}\]
sind:
\[G(x, \xi) = \vartheta(v_{1}, \ldots v_{\varrho}). \tag{XX.}\]

\NFolio{SC87}{272}Es ist also
\[E(x, \xi) = \frac{\vartheta(v_{1}, \ldots v_{\varrho})}{\sqrt{J'(x)}\sqrt{J'(\xi)}}. \tag{XXI.}\]
Setzt man jetzt:
\[\sqrt{J'(x)}\sqrt{J'(\xi)} = z,\]
so folgt aus den Gleichungen \Go{or-eq-351-X}{(X.)}, \Go{or-eq-352-XII}{(XII.)} und \Go{or-eq-354-XIII}{(XIII.)}, dass \(z\) der Differentialgleichung genügt:
\[\frac{d^{2}z}{dp^{2}}-\frac{1}{H}\frac{dH}{dp}\frac{dz}{dp}+\left(\frac{1}{4}\Sic{33}\left(\frac{1}{H}\frac{dH}{dp}\right)^{2}-\frac{1}{2H}\frac{d^{2}H}{dp^{2}}-3R_{1}+3R\right)z = 0. \tag{XXII.}\]
Derselben Gleichung genügt, wie leicht zu sehen, auch das Product \(x.z\); es sind also \(x\) und \(E(x, \xi)\) bestimmt als Quotienten von Functionen, welche Differentialgleichungen von bekannter Form erfüllen.

\Right{Zürich, den 24. Juli 1886.}
\selectlanguage{german}\frenchspacing
\UnitStart{3}{No. 3}{3. Abelsche Functionen von vier Variabeln (1888)}
\Source{\emph{J.\ reine angew.\ Math.} 102 (1888), pp.~304--352}
\PaperTitle{\NFolio{SC88a}{304}Zur Theorie der \emph{Abel}schen Functionen von vier Variabeln.}
\Center{(Von Herrn \emph{F. Schottky} in Zürich.)}
\Head{\SecKey{3-s1}\HeadMark{3-h361}{Erster Abschnitt. Allgemeine Grundlagen der Untersuchung. § 1}Erster Abschnitt.\NL Allgemeine Grundlagen der Untersuchung.\NL § 1.}
Für die vorliegenden Betrachtungen ist es von Vortheil, Bezeichnungen einzuführen, welche gestatten, an Stelle einzelner Gleichungen ganze Gruppen solcher gemeinsam aufzufassen, sodass jede beliebige unter ihnen zugleich das ganze System repräsentirt. Die Möglichkeit hierzu ist durch die Theorie der Charakteristiken gegeben, namentlich durch einen von Herrn \emph{Frobenius} bewiesenen Satz, den wir wegen seiner grossen Bedeutung für die hier behandelten Fragen noch besonders erörtern wollen. Die Angabe der Charakteristik werden wir indes zur Bezeichnung der Functionen und der halben Perioden nicht verwenden, sondern in möglichst allgemeiner Weise Indices einführen. Diese können beliebig combinirt werden; die Reihenfolge der Elemente ist gleichgültig, und zwei gleiche Elemente heben sich gegenseitig auf. Es ist ferner nöthig, für Functionen und Perioden verschiedene Indices zu wählen, wenn man nicht eine der betrachteten Functionen vor den übrigen bevorzugen will. Aber es besteht doch eine Beziehung zwischen dem System der Functionen und dem der halben Perioden, die sich auch in der Bezeichnung aussprechen muss. Wir werden, wenn wir die Indices verschiedener Functionen combiniren, diese Combination nur dann zur Bezeichnung einer neuen Function anwenden, wenn ihre Ordnung, d. h. die Anzahl der Elemente, eine ungerade Zahl ist; im anderen Fall ist sie der Index einer halben Periode.~---

Wir verstehen, indem wir der \emph{Weierstrass}schen Definition folgen, \NFolio{SC88a}{305}unter
\[\Theta(u_{1}, \ldots u_{\varrho}; \mu, \nu)\]
die von \(\varrho\) Argumenten \(u_{1}\), \(\ldots\) \(u_{\varrho}\) und \(2\varrho\) Parametern \((\mu_{1},\penalty300  \ldots \mu_{\varrho},\penalty300  \nu_{1},\penalty300  \ldots \nu_{\varrho}) = (\mu,\penalty300  \nu)\) abhängige Function
\[\sum_{-\infty}^{+\infty}{}_{(n)}\left\{e^{G(u_{1}, \ldots u_{\varrho}; n_{1}+\nu_{1}, \ldots n_{\varrho}+\nu_{\varrho})+2\pi i\sum_{\alpha=1}^{\varrho}\mu_{\alpha}(n_{\alpha}+\nu_{\alpha})}\right\},\]
wo \(G\) einen homogenen quadratischen Ausdruck der \(2\varrho\) Grössen \(u\) und \(n+\nu\) bedeutet. Man bekommt alle geraden und ungeraden Functionen des Systems, indem man den \(2\varrho\) Parametern \(\mu\), \(\nu\), welche die Charakteristik einer jeden Function bilden, solche Werthe beilegt, welche die Hälften ganzer Zahlen sind:
\[\mu_{\alpha} = \frac{1}{2}\delta_{\alpha},\quad \nu_{\alpha} = \frac{1}{2}\varepsilon_{\alpha}\quad (\alpha = 1, 2, \ldots \varrho);\]
und zwar genügt es, für jedes \(\varepsilon\) die Werthe 0 oder 1, für jedes \(\delta\) die Werthe 0 oder \(-1\) anzunehmen. Man könnte auch jedes \(\delta\) als 0 oder \(+1\) wählen; die Bezeichnung bliebe aber dann nicht ganz in Uebereinstimmung mit der für elliptische Theta geltenden.

Dadurch ist ein System von \(4^{\varrho}\) Functionen definirt, die zum Theil gerade, zum Theil ungerade sind, und die bei der Vermehrung der Argumente um bestimmte Grössensysteme, die Perioden, sich nur um Exponentialfactoren ändern. Der Quotient zweier Theta ändert dabei nur sein Zeichen. Das Quadrat desselben bleibt also ungeändert, und ist demnach eine \emph{Abel}sche Function. Wir denken uns die \(4^{\varrho}\) Theta durch Indices, wie \(k\), \(l\), \(m\) etc. unterschieden. Wenn \(\Theta_{k}\), \(\Theta_{l}\), \(\Theta_{m}\) irgend drei Functionen des Systems sind, so existirt in demselben auch eine ganz bestimmte, \(\Theta_{n}\), sodass der Quotient
\[\frac{\Theta_{k}\Theta_{l}}{\Theta_{m}\Theta_{n}} = \Phi(u_{1}, \ldots u_{\varrho})\]
eine \emph{Abel}sche Function ist. Wir setzen dann \(n = klm\), bezeichnen also diese vierte Function als \(\Theta_{klm}\), wobei offenbar in der Combination \(klm\) die Elemente vertauscht werden dürfen. Ist \(k = l\), so ist \(klm = m\).

Die eben definirte \emph{Abel}sche Function \(\Phi\) kann entweder eine gerade oder eine ungerade sein. Im ersten Falle nennen wir die drei Functionen \(\Theta_{k}\), \(\Theta_{l}\), \(\Theta_{m}\), einer von Herrn \emph{Frobenius} eingeführten Bezeichnung entsprechend, syzygetisch, im andern azygetisch.

Ebenso kann man, wenn fünf Functionen
\[\Theta_{k},\quad \Theta_{l},\quad \Theta_{m},\quad \Theta_{n},\quad \Theta_{p}\] \NFolio{SC88a}{306}gegeben sind, unter \(\Theta_{klmnp}\) dasjenige \(\Theta_{r}\) verstehen, wofür
\[\frac{\Theta_{k}\Theta_{l}\Theta_{m}}{\Theta_{n}\Theta_{p}\Theta_{r}}\]
eine \emph{Abel}sche Function ist, u. s. f. Jeder Combination ungerader Ordnung von Thetaindices entspricht auf diese Weise immer wieder ein bestimmtes \(\Theta\).

Wir denken uns zweitens ein vollständiges System von \(4^{\varrho}\) unter einander incongruenten halben Perioden aufgestellt und diese ebenfalls durch Indices \(K\), \(L\), \(M\) etc. unterschieden. Zu diesen gehört auch das Werthsystem \((0, 0, \ldots 0)\), das als halbe Periode 0 bezeichnet werden mag.

Sind \(K\), \(L\) die Indices zweier halben Perioden, so bezeichnen wir mit \(KL\) diejenige halbe Periode, welche der Summe beider congruent ist. Ferner: ist \(m\) der Index einer Thetafunction, \(K\) der einer halben Periode, so bezeichnen wir mit \(mK\) oder \(Km\) diejenige unter den \(4^{\varrho}\) Thetafunctionen, welche aus \(\Theta_{m}\) hervorgeht durch Vermehrung der Argumente um die halbe Periode \(K\). Endlich, wenn \(k\), \(l\) zwei Thetaindices sind, so bezeichnet \(kl\) diejenige halbe Periode \(K\), welche \(\Theta_{k}\) in \(\Theta_{l}\) und gleichzeitig \(\Theta_{l}\) in \(\Theta_{k}\) überführt. --- Es können hiernach die Indices der Perioden und Functionen beliebig combinirt werden, jede solche Combination bezeichnet immer entweder eine Function oder eine halbe Periode. Eine Vertauschung der Elemente und die Fortlassung zweier gleichen ist immer erlaubt. --- Sehr häufig werden wir die Perioden durch Combinationen von Thetaindices bestimmen. Diese sind dann immer von gerader Ordnung, während eine Thetafunction nie in dieser Weise bezeichnet werden kann, wenn man nicht ein besonderes Element fortlässt.

Führt man in der \emph{Abel}schen Function
\[\frac{\Theta_{l}\Theta_{m}}{\Theta_{n}\Theta_{lmn}} = \Phi(u_{1}, \ldots u_{\varrho})\]
an Stelle von \(l\) und \(m\) die Periodenindices \(ln = L\), \(mn = M\) ein, so kann man sie jetzt auch in dieser Form schreiben:
\[\frac{\Theta_{nL}\Theta_{nM}}{\Theta_{n}\Theta_{nLM}} = \Phi.\]

Nimmt man anstatt \(\Theta_{n}\) irgend eine andere Function \(\Theta_{r}\) und bezeichnet den entsprechenden Ausdruck
\[\frac{\Theta_{rL}\Theta_{rM}}{\Theta_{r}\Theta_{rLM}} \text{ mit } \Psi,\] \NFolio{SC88a}{307}so geht \(\Psi\) aus \(\Phi\) hervor, indem man die Argumente um die halbe Periode \(nr\) vermehrt:
\[\Phi(u_{1}+\overset{nr}{\omega}_{1}, \ldots u_{\varrho}+\overset{nr}{\omega}_{\varrho}) = c\Psi(u_{1}, \ldots u_{\varrho}),\]
wo \(c\) eine Constante bedeutet. Hieraus folgt, dass entweder beide Functionen \(\Phi\) und \(\Psi\) gerade oder beide ungerade sind. Denn ist
\[\Phi(-u_{1}, \ldots -u_{\varrho}) = \varepsilon\Phi(u_{1}, \ldots u_{\varrho}),\]
so ist
\[\begin{aligned} c\Psi(-u_{1}, \ldots -u_{\varrho}) &= \varepsilon\Phi(u_{1}-\overset{nr}{\omega}_{1}, \ldots u_{\varrho}-\overset{nr}{\omega}_{\varrho}) \\ &= \varepsilon\Phi(u_{1}+\overset{nr}{\omega}_{1}, \ldots u_{\varrho}+\overset{nr}{\omega}_{\varrho}), \end{aligned}\]
und daher auch:
\[\Psi(-u_{1}, \ldots -u_{\varrho}) = \varepsilon\Psi(u_{1}, \ldots u_{\varrho}).\]
Es hängt daher nur von den beiden Perioden \(L\), \(M\) und nicht von \(n\) ab, ob die drei Functionen \(\Theta_{n}\), \(\Theta_{nL}\), \(\Theta_{nM}\) syzygetisch sind oder nicht. Wenn wir demnach den Begriff auf die halben Perioden übertragen, so müssen wir im ersten Fall \emph{die zwei} halben Perioden \(L\), \(M\) syzygetisch, im andern azygetisch nennen.

Der Hauptsatz, bekannt aus der Theorie der Charakteristiken, ist nun: Verhalten sich \(K\), \(L\) gleichartig zu einer dritten halben Periode \(M\), d. h. sind beide syzygetisch oder beide azygetisch zu \(M\), so ist \(KL\) syzygetisch zu \(M\), im andern Falle azygetisch. --- Der Satz ergiebt sich übrigens leicht aus den gegebenen Definitionen, wenn man die \emph{Abel}schen Functionen
\[\frac{\Theta_{nK}\Theta_{nM}}{\Theta_{n}\Theta_{nKM}} = \Phi,\quad \frac{\Theta_{nL}\Theta_{nM}}{\Theta_{n}\Theta_{nLM}} = \Psi\]
bildet und in dem Quotienten beider \(nK\) durch \(r\) ersetzt:
\[\frac{\Psi}{\Phi} = \frac{\Theta_{rKL}\Theta_{rM}}{\Theta_{r}\Theta_{rKLM}}.\]

Ist \(K\) eine von 0 verschiedene halbe Periode, so bilden \((0, K)\) eine Gruppe erster Stufe. Ist \(L\) verschieden von 0 und \(K\), so ist \((0,\penalty300  K,\penalty300  L,\penalty300  KL)\) eine Gruppe zweiter Stufe. Ebenso wird, wenn \(M\) von diesen vier halben Perioden verschieden ist, durch die acht: \((0,\penalty300  K,\penalty300  L,\penalty300  M,\penalty300  KL,\penalty300  KM,\penalty300  LM,\penalty300  KLM)\) eine Gruppe dritter Stufe gebildet, u. s. f. Jede Gruppe \(\nu\)ter Stufe besteht aus \(2^{\nu}\) halben Perioden und kann durch \(\nu\) derselben repräsentirt werden, aus denen sich die übrigen zusammensetzen lassen. Wir nennen eine solche Gruppe syzygetisch, wenn je zwei derselben angehörige Perioden syzygetisch \NFolio{SC88a}{308}sind. Dazu genügt es nach dem Vorangehenden schon, wenn die Repräsentanten zu einander syzygetisch sind. Eine Gruppe erster Stufe muss nothwendig immer als syzygetische betrachtet werden. Es lassen sich auch solche syzygetischen Gruppen aufstellen von der zweiten, dritten etc. bis zur \(\varrho\)ten, aber nicht von höherer Stufe.

\Head{\SecKey{3-s2}§ 2.}
Die folgende Untersuchung hat den Zweck, ein Symbol einzuführen, vermöge dessen bei der Aufstellung der algebraischen Gleichungen der Begriff der Charakteristik entbehrlich wird. Wenn man ein Fundamentalsystem von \(2\varrho\) Perioden in der bekannten Art so definirt, wie es der analytischen Darstellung der Functionen unmittelbar entspricht, so gehört nicht nur zu jeder Function, sondern auch zu jeder halben Periode eine bestimmte Charakteristik \((\frac{1}{2}\delta, \frac{1}{2}\varepsilon)\), und es bestehen die Congruenzen
\[\EqKey{or-eq-374-1}\overset{rs}{\delta}_{\alpha}\equiv\overset{r}{\delta}_{\alpha}+\overset{s}{\delta}_{\alpha},\quad \overset{rs}{\varepsilon}_{\alpha}\equiv\overset{r}{\varepsilon}_{\alpha}+\overset{s}{\varepsilon}_{\alpha} \Mod{2}\quad (\alpha = 1, 2, \ldots \varrho), \tag{1.}\]
gleichviel ob \(r\), \(s\) Indices von Functionen oder halben Perioden bedeuten. Man kann über die Charakteristiken der halben Perioden dieselbe Voraussetzung machen, wie über die der Functionen: dass jedes \(\varepsilon = 0\) oder 1, jedes \(\delta = 0\) oder \(-1\) ist. Dann lassen sich die Congruenzen \Go{or-eq-374-1}{(1.)} durch Gleichheiten ersetzen. Wenn nämlich \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\) drei Grössen bedeuten, deren jede 0 oder 1 ist, und zugleich \(\varepsilon+\varepsilon'\equiv\varepsilon'' \Mod{2}\) ist, so kann \(\varepsilon+\varepsilon'-\varepsilon''\) nur 0 oder 2 sein, und zwar letzteres nur dann, wenn \(\varepsilon\) und \(\varepsilon'\), also auch \(\varepsilon\varepsilon' = 1\) ist. Deswegen ist in jedem Falle \(\varepsilon+\varepsilon'-\varepsilon'' = 2\varepsilon\varepsilon'\). Daraus folgt:
\[\EqKey{or-eq-374-2}\overset{rs}{\varepsilon}_{\alpha} = \overset{r}{\varepsilon}_{\alpha}+\overset{s}{\varepsilon}_{\alpha}-2\overset{r}{\varepsilon}_{\alpha}\overset{s}{\varepsilon}_{\alpha},\quad \overset{rs}{\delta}_{\alpha} = \overset{r}{\delta}_{\alpha}+\overset{s}{\delta}_{\alpha}+2\overset{r}{\delta}_{\alpha}\overset{s}{\delta}_{\alpha}. \tag{2.}\]

Wenn nun in der Function \(\Theta_{m}\) die Argumente vermehrt werden um die Periode \(K\), so geht \(\Theta_{m}\) über in \(\Theta_{mK}\), multiplicirt mit zwei Factoren. Der eine, \(E_{K}\), ist eine Exponentialgrösse, die ausser von den Argumenten nur abhängt von der Periode \(K\) und deshalb bei der Division fortfällt. Der andere ist eine Potenz von \(i\), deren Exponent von \(K\) und \(m\) abhängt und durch folgenden Ausdruck gegeben ist:
\[\EqKey{or-eq-375-3}(K; m) = \sum_{\alpha=1}^{\varrho}\{-\overset{K}{\varepsilon}_{\alpha}\overset{m}{\delta}_{\alpha}+\overset{mK}{\varepsilon}_{\alpha}(\overset{m}{\delta}_{\alpha}+\overset{K}{\delta}_{\alpha}-\overset{mK}{\delta}_{\alpha})\}. \tag{3.}\]
Deswegen geht durch Vermehrung der Argumente um die halbe Periode \(K\)
\[\frac{\Theta_{nL}\Theta_{nM}}{\Theta_{n}\Theta_{nLM}} \text{ in } i^{H}\frac{\Theta_{nKL}\Theta_{nKM}}{\Theta_{nK}\Theta_{nKLM}} \tag{4.}\] \NFolio{SC88a}{309}über, wo \(H\) den Ausdruck bedeutet:
\[H = (K; nL)+(K; nM)-(K; n)-(K; nLM). \tag{5.}\]
Diesen haben wir zu vereinfachen; wir können aber, den Gleichungen \Go{or-eq-374-2}{(2.)} zufolge, schon in der definirenden Formel \Go{or-eq-375-3}{(3.)}:
\[\overset{m}{\delta}_{\alpha}+\overset{K}{\delta}_{\alpha}-\overset{mK}{\delta}_{\alpha} \text{ durch } -2\overset{m}{\delta}_{\alpha}\overset{K}{\delta}_{\alpha}\]
ersetzen. Dadurch erhalten wir für \(H\) einen Summenausdruck, dessen Glieder theilweise mit \(\overset{K}{\varepsilon}_{\alpha}\), theilweise mit \(2\overset{K}{\delta}_{\alpha}\) multiplicirt sind:
\[H = \sum_{\alpha=1}^{\varrho}\{\overset{K}{\varepsilon}_{\alpha}F_{\alpha}+2\overset{K}{\delta}_{\alpha}G_{\alpha}\}, \tag{6.}\]
und zwar ist
\[F_{\alpha} = -\overset{nL}{\delta}_{\alpha}-\overset{nM}{\delta}_{\alpha}+\overset{n}{\delta}_{\alpha}+\overset{nLM}{\delta}_{\alpha}, \tag{7.}\]
\[G_{\alpha} = -\overset{nL}{\delta}_{\alpha}\overset{nLK}{\varepsilon}_{\alpha}-\overset{nM}{\delta}_{\alpha}\overset{nMK}{\varepsilon}_{\alpha}+\overset{n}{\delta}_{\alpha}\overset{nK}{\varepsilon}_{\alpha}+\overset{nLM}{\delta}_{\alpha}\overset{nKLM}{\varepsilon}_{\alpha}. \tag{8.}\]
Nun ist nach \Go{or-eq-375-3}{(3\Sic{34}.)}:
\[\begin{aligned} \overset{nL}{\delta}_{\alpha} &= \overset{n}{\delta}_{\alpha}+\overset{L}{\delta}_{\alpha}+2\overset{n}{\delta}_{\alpha}\overset{L}{\delta}_{\alpha}, \\ \overset{nM}{\delta}_{\alpha} &= \overset{n}{\delta}_{\alpha}+\overset{M}{\delta}_{\alpha}+2\overset{n}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha}, \\ \overset{nLM}{\delta}_{\alpha} &= \overset{n}{\delta}_{\alpha}+\overset{LM}{\delta}_{\alpha}+2\overset{n}{\delta}_{\alpha}\overset{LM}{\delta}_{\alpha}. \end{aligned}\]
Folglich:
\[F_{\alpha} = (-\overset{L}{\delta}_{\alpha}-\overset{M}{\delta}_{\alpha}+\overset{LM}{\delta}_{\alpha})(1+2\overset{n}{\delta}_{\alpha}).\]
Da aber auch
\[\overset{LM}{\delta}_{\alpha} = \overset{L}{\delta}_{\alpha}+\overset{M}{\delta}_{\alpha}+2\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha}\]
ist, so ist
\[F_{\alpha} = -2\Sic{35}\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha}(1+2\overset{n}{\delta}_{\alpha})\equiv 2\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha} \Mod{4}. \tag{9.}\]
In dem zweiten Ausdrucke \(G_{\alpha}\), der mit 2 multiplicirt ist und deshalb nur modulo 2 zu betrachten ist, können wir die Grössen
\[\overset{nL}{\delta}_{\alpha},\quad \overset{nLK}{\varepsilon}_{\alpha} \text{ etc.}\]
durch die ihnen modulo 2 congruenten Werthe
\[\overset{n}{\delta}_{\alpha}+\overset{L}{\delta}_{\alpha},\quad \overset{n}{\varepsilon}_{\alpha}+\overset{L}{\varepsilon}_{\alpha}+\overset{K}{\varepsilon}_{\alpha} \text{ etc.}\]
ersetzen. So ergiebt sich nach leichter Rechnung:
\[G_{\alpha}\equiv\overset{L}{\varepsilon}_{\alpha}\overset{M}{\delta}_{\alpha}+\overset{M}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha}; \tag{10.}\] \NFolio{SC88a}{310}daher:
\[H\equiv 2\sum_{\alpha=1}^{\varrho}\{\overset{K}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha}+\overset{L}{\varepsilon}_{\alpha}\overset{M}{\delta}_{\alpha}\overset{K}{\delta}_{\alpha}+\overset{M}{\varepsilon}_{\alpha}\overset{K}{\delta}_{\alpha}\overset{L}{\delta}_{\alpha}\} \Mod{4}. \tag{11.}\]
Wir setzen nun
\[i^{H} = (-1)^{\frac{1}{2}H} = (K, L, M). \tag{12.}\]
Aus dieser Definition geht hervor: Das Zeichen \((K, L, M)\) ist erstens symmetrisch in Bezug auf alle drei Perioden:
\[(K, L, M) = (L, K, M) = (K, M, L) \text{ etc.} \tag{13.}\]
(Wo es nur auf die Symbole ankommt und deswegen kein Missverständniss entstehen kann, sagen wir hier und im Folgenden kurz „Periode“ anstatt „halber Periode“.) Zweitens ist \(\frac{1}{2}H\) linear homogen in Bezug auf jede der drei Charakteristiken. Aus den Congruenzen \Go{or-eq-374-1}{(1.)} folgt deshalb:
\[(K, L, M)(K, L, N) = (K, L, MN). \tag{14.}\]

Ausserdem ist noch eine dritte Eigenschaft von Wichtigkeit. Nehmen wir \(L = M\) an, so wird
\[\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha} = (\overset{L}{\delta}_{\alpha})^{2}\equiv\overset{L}{\delta}_{\alpha} \Mod{2};\]
deswegen reducirt sich in dem Ausdruck
\[\overset{K}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha}+\overset{L}{\varepsilon}_{\alpha}\overset{M}{\delta}_{\alpha}\overset{K}{\delta}_{\alpha}+\overset{M}{\varepsilon}_{\alpha}\overset{K}{\delta}_{\alpha}\overset{L}{\delta}_{\alpha}\]
das erste Glied auf \(\overset{K}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha}\), und die beiden folgenden werden einander gleich. Somit erhalten wir in diesem Falle einfacher:
\[(K, L, L) = (-1)^{\sum(\overset{K}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha})}.\]
Daher:
\[(K, L, L)(L, K, K) = (K, L, KL) = (-1)^{\sum(\overset{K}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha}+\overset{L}{\varepsilon}_{\alpha}\overset{K}{\delta}_{\alpha})}.\]
Nun sind aber bekanntlich zwei Perioden \(K\), \(L\) syzygetisch oder azygetisch, je nachdem die Summe
\[\sum_{\alpha=1}^{\varrho}(\overset{K}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha}-\overset{L}{\varepsilon}_{\alpha}\overset{K}{\delta}_{\alpha})\]
eine gerade oder ungerade Zahl ist. Daher ist
\[(K, L, KL)\]
im ersteren Falle \(+1\), im zweiten \(-1\). Für die Anwendung des Zeichens können wir hiernach folgenden Satz zu Grunde legen:

\NFolio{SC88a}{311}\emph{Durch Hinzufügung der halben Periode \(K\) zu den Argumenten geht}
\[\frac{\Theta_{nL}\Theta_{nM}}{\Theta_{n}\Theta_{nLM}} \text{ \emph{in} } (K, L, M)\frac{\Theta_{nKL}\Theta_{nKM}}{\Theta_{nK}\Theta_{nKLM}}\]
\emph{über. \((K, L, M)\) bedeutet ein Vorzeichen, das nicht von \(n\), sondern nur von den drei Periodenindices \(K\), \(L\), \(M\) abhängt, und dessen Eigenschaften folgende sind:}

\emph{Erstens ist es symmetrisch in Bezug auf alle drei Perioden; zweitens, wenn \(N\) irgend eine vierte Periode bezeichnet, so ist:}
\[(K, L, M)(K, L, N) = (K, L, MN);\]
\emph{drittens ist}
\[(L, M, LM) = +1 \text{ \emph{oder} } -1,\]
\emph{je nachdem \(L\), \(M\) syzygetische oder azygetische Perioden sind.}

\Head{\SecKey{3-s3}§ 3.}
Wir werden hier wenig mit diesem allgemeinen Zeichen zu operiren haben, sondern dafür speciellere, nur von zwei oder einer Periode abhängige einführen, deren Eigenschaften einfacher sind. Wir wollen nämlich weniger die Beziehungen zwischen den Thetafunctionen selbst, als zwischen gewissen Producten derselben ins Auge fassen, die freilich auch als Thetarelationen betrachtet werden können.

Wir nehmen eine von 0 verschiedene halbe Periode \(K\) willkürlich, aber fest an und bilden die Producte:
\[\Theta_{a}\Theta_{aK} = P_{a}.\]
Diese nennen wir Functionen erster Stufe mit der Periodengruppe \((0, K)\) als Basis. Ist
\[(0, K, L, KL) \text{ oder } \{K, L\}\]
eine Gruppe zweiter Stufe, so bezeichnen wir die Producte von vier Thetafunctionen:
\[Q_{a} = P_{a}P_{aL} = \Theta_{a}\Theta_{aK}\Theta_{aL}\Theta_{aKL}\]
als Functionen zweiter Stufe mit der Basis \(\{K, L\}\). Functionen dritter Stufe endlich sind Producte von acht Thetafunctionen:
\[\Theta_{a}\Theta_{aK}\Theta_{aL}\Theta_{aM}\Theta_{aKL}\ldots\Theta_{aKLM} = R_{a},\]
denen eine Gruppe dritter Stufe \(\{K, L, M\}\) zu Grunde liegt. Die Basis, also eine bestimmte Periodengruppe, wird bei jeder Betrachtung als fest \NFolio{SC88a}{312}angenommen. Die Theta selbst können als Functionen der Stufe 0 angesehen werden.

Die Werthe, welche die Functionen
\[P_{a},\quad Q_{a},\quad R_{a} \text{ etc. und } \Theta_{a}\]
annehmen, wenn die Argumente \(= 0\) gesetzt werden, bezeichnen wir mit
\[p_{a},\quad q_{a},\quad r_{a} \text{ etc. und } c_{a}\]
und nennen sie Constanten der ersten, zweiten, dritten Stufe etc. oder der Stufe 0. Sie können offenbar nur dann von 0 verschiedene Werthe haben, wenn sämmtliche Thetafunctionen, die als Factoren auftreten, gerade sind. Damit hängt eine Beschränkung zusammen. Wir betrachten nur solche Producte, deren Factoren sämmtlich ungerade oder sämmtlich gerade Functionen sind, und nennen die Producte ungerader \(\Theta\): Functionen erster Art, die aus geraden gebildeten: Functionen zweiter Art. Damit wird zugleich die Periodengruppe, welche als Basis dient, einer Beschränkung unterworfen, im Falle sie von höherer als der ersten Stufe ist; denn sind \(\Theta_{a}\), \(\Theta_{aK}\), \(\Theta_{aL}\), \(\Theta_{aKL}\) vier gleichartige Functionen, so lässt sich aus ihnen eine gerade \emph{Abel}sche bilden; die Perioden \(K\), \(L\) müssen also syzygetisch sein. Folglich muss in jedem Falle die Gruppe, welche die Basis bildet, eine \emph{Göpel}sche oder syzygetische sein. --- Die nächsten Sätze sind übrigens von dieser Voraussetzung unabhängig.

Der Quotient zweier Functionen erster Stufe
\[\frac{P_{a}}{P_{b}} = \frac{\Theta_{a}\Theta_{aK}}{\Theta_{b}\Theta_{bK}}\]
ist eine \emph{Abel}sche Function, welche bei der Vermehrung der Argumente um eine beliebige halbe Periode \(L\) in
\[\pm\frac{P_{aL}}{P_{bL}} = \pm\frac{\Theta_{aL}\Theta_{aLK}}{\Theta_{bL}\Theta_{bLK}}\]
übergeht. Das Vorzeichen ist hier, wenn wir \(ab = M\), oder, was dasselbe ist, \(a = bM\) setzen:
\[(L, M, MK);\]
und da wir die Periode \(K\) als fest betrachten, so können wir dafür ein besonderes Zeichen:
\[(L, M, MK) = (L|M) \tag{1.}\]
einführen. Aus dieser Definition und den Eigenschaften des allgemeinen \NFolio{SC88a}{313}Zeichens ergeben sich folgende Eigenschaften dieses specielleren:
\[(L|N)(M|N) = (LM|N), \tag{2.}\]
\[(L|M)(L|N) = (L|MN), \tag{3.}\]
\[(L|M)(M|L) = (L, M, LM). \tag{4.}\]
Die erste Eigenschaft folgt unmittelbar aus der zweiten des allgemeinen Zeichens; die zweite und dritte bedürfen eines kurzen Beweises. Es ist
\[(L|MN) = (L, MN, MNK).\]
Dies lässt sich zerlegen in die sechs Factoren:
\[(L, M, M)(L, M, N)(L, M, K)(L, N, M)(L, N, N)(L, N, K).\]
Der zweite und vierte Factor sind einander gleich, wegen der Symmetrie des Zeichens, sie ergänzen sich also zu \(+1\); der erste und dritte ergänzen sich zu:
\[(L, M, MK) = (L|M),\]
der fünfte und sechste zu:
\[(L, N, NK) = (L|N);\]
also ist:
\[(L|MN) = (L|M)(L|N).\]
Ferner ist
\[\begin{aligned} (L|M) &= (L, M, M)(L, M, K), \\ (M|L) &= (M, L, L)(M, L, K), \end{aligned}\]
folglich:
\[(L|M)(M|L) = (L, M, M)(L, M, L) = (L, M, LM);\]
d. h. es ist:
\[(L|M)(M|L) = +1 \text{ oder } -1,\]
je nachdem die Perioden \(L\), \(M\) syzygetisch oder azygetisch sind. Damit sind die wesentlichen Eigenschaften dieses Zeichens festgestellt; es tritt auf als \((L|ab)\) bei dem Uebergange von
\[\frac{P_{a}}{P_{b}} \text{ in } (L|ab)\frac{P_{aL}}{P_{bL}}.\]

Für die Beziehungen zwischen den Functionen \(Q\) ist es noch vortheilhaft, ein Zeichen
\[(M, MK, ML) = (M)\]
einzuführen, bei welchem \(K\) und \(L\) als feste Perioden angesehen werden. \NFolio{SC88a}{314}Man kann dieses Zeichen auf das vorige zurückführen, indem man
\[(M) = (LM|M)\]
setzt. Daraus folgt dann:
\[(MN)(M)(N) = (LMN|MN)(LM|M)(LN|N),\]
oder, nach leichter Reduction:
\[(MN)(M)(N) = (M|N)(N|M).\]
Demnach ist
\[(MN)(M)(N) = +1 \text{ oder } -1,\]
je nachdem die Perioden \(M\), \(N\) syzygetisch sind oder nicht.

\Head{\SecKey{3-s4}§ 4.}
Bekanntlich existiren in dem System der \(4^{\varrho}\) Functionen \(\frac{4^{\varrho}+2^{\varrho}}{2}\) gerade und \(\frac{4^{\varrho}-2^{\varrho}}{2}\) ungerade, und es lassen sich diese nach folgendem Princip in \(\varrho+1\) Gruppen zusammenfassen, deren jede nur Thetafunctionen der gleichen Art enthält. Man kann, und zwar auf mannichfache Art, eine Reihe von \(2\varrho+1\) Functionen bilden
\[\Theta_{1},\quad \Theta_{2},\quad \ldots\quad \Theta_{2\varrho+1},\]
welche gleichartig, d. h. sämmtlich gerade oder sämmtlich ungerade und zu je dreien azygetisch sind. Eine solche Reihe wollen wir eine Hauptreihe nennen. Die Grössen einer solchen Hauptreihe sind insofern unabhängig, als keine durch eine Combination der übrigen Indices bezeichnet werden kann; oder, was dasselbe ist, es lässt sich aus ihnen keine \emph{Abel}sche Function bilden, die nicht ein Quadrat ist. Daraus folgt aber, dass alle übrigen Functionen durch die ungeraden Combinationen der Indices \(1\), \(2\), \(\ldots\) \(2\varrho+1\) bezeichnet werden können, und ebenso sind zugleich alle halben Perioden eindeutig bestimmt durch die Combinationen gerader Ordnung derselben Elemente. Aus der Definition der Hauptreihe folgt sofort, dass alle durch drei primitive Indices bezeichneten Functionen ebenfalls unter einander gleichartig, aber von entgegengesetzter Art sind zu denen der Hauptreihe. Den Combinationen fünfter Ordnung entsprechen dann wieder Functionen derselben Art, wie \(\Theta_{1}\), \(\Theta_{2}\) etc. Nimmt man hinzu, dass die Anzahl der geraden Functionen grösser ist, als die der ungeraden, so \NFolio{SC88a}{315}ergiebt sich: eine Function \(\Theta_{a}\) ist gerade, wenn die Ordnung der Combination \(a\equiv\varrho\) oder \(\varrho+1 \Mod{4}\) ist, ungerade im entgegengesetzten Falle.

Von diesem Satz hat Herr \emph{Frobenius} in der Abhandlung: „Ueber Gruppen von Thetacharakteristiken“\Fn{Dieses Journal, Bd. 96.} eine Verallgemeinerung aufgestellt, die in Folgendem besteht.

Es sei gegeben eine syzygetische Periodengruppe \(\nu\)ter Stufe
\[0,\quad K,\quad L \text{ etc.};\]
ferner sei \(\Theta_{a}\) irgend eine Thetafunction. Man bilde alsdann die Reihe der \(2^{\nu}\) Functionen
\[\Theta_{a},\quad \Theta_{aK},\quad \Theta_{aL} \text{ etc.}\]
Ist \(\Theta_{b}\) in dieser Reihe nicht enthalten, so werde ebenso die neue Reihe
\[\Theta_{b},\quad \Theta_{bK},\quad \Theta_{bL} \text{ etc.}\]
gebildet, u. s. f.; auf diese Weise werden schliesslich alle \(4^{\varrho}\) Theta eingetheilt in \(2^{2\varrho-\nu}\) Gruppen von je \(2^{\nu}\) Functionen. \(\nu\) ist nothwendig \(\leqq\varrho\), da die Gruppe als syzygetische vorausgesetzt ist; wir setzen demnach \(\varrho-\nu = \sigma\).

Die \(2^{2\varrho-\nu}\) oder \(2^{2\sigma+\nu}\) Gruppen enthalten im Allgemeinen gerade und ungerade Functionen; es giebt aber genau \(4^{\sigma}\) solche Gruppen, die nur gleichartige Functionen enthalten, und zwar \(\frac{4^{\sigma}+2^{\sigma}}{2}\) Gruppen gerader, \(\frac{4^{\sigma}-2^{\sigma}}{2}\) ungerader Functionen.

Auf dieses System von \(4^{\sigma}\) Gruppen beschränken wir uns. Sind
\[\begin{aligned} &\Theta_{a},\quad \Theta_{aK},\quad \text{etc.}, \\ &\Theta_{b},\quad \Theta_{bK},\quad \text{etc.}, \\ &\Theta_{c},\quad \Theta_{cK},\quad \text{etc.} \end{aligned}\]
drei Gruppen des Systems, so ist
\[\Theta_{abc},\quad \Theta_{abcK},\quad \text{etc.}\]
eine vierte in demselben System; und ist
\[\frac{\Theta_{a}\Theta_{b}}{\Theta_{c}\Theta_{abc}}\]
eine gerade oder eine ungerade Function, so findet dasselbe statt, wenn man \(\Theta_{a}\), \(\Theta_{b}\), \(\Theta_{c}\) oder \(\Theta_{abc}\) durch eine andere derselben Gruppe angehörige Function ersetzt, weil ja alle Functionen derselben Gruppe gleichartig sind. \NFolio{SC88a}{316}Die Begriffe „azygetisch“ und „syzygetisch“ übertragen sich also auf die Gruppen. Es ist nun möglich, \(2\sigma+1\) gleichartige und zu je dreien azygetische Gruppen aufzustellen. Nennt man
\[\Theta_{1},\quad \Theta_{2},\quad \ldots\quad \Theta_{2\sigma+1}\]
die Anfangsglieder derselben, so erhält man das ganze System der \(4^{\sigma}\) Gruppen gleichartiger \(\Theta\):
\[\Theta_{a},\quad \Theta_{aK},\quad \text{etc.},\]
indem man für \(a\) alle Combinationen ungerader Ordnung der Elemente \(1\), \(2\), \(\ldots\) \(2\sigma+1\) setzt. Und zwar enthält eine solche Gruppe wieder lauter gerade Functionen, wenn die Ordnung der Combination \(a\equiv\sigma\) oder \(\sigma+1 \Mod{4}\) ist, im andern Fall ungerade\Fn{S. § 3 der citirten \emph{Frobenius}schen Abhandlung.}.

Von diesem sehr allgemeinen Satze machen wir nun Anwendung, indem wir die Functionen jeder einzelnen Gruppe zu einem Product \(\nu\)ter Stufe vereinigen:
\[\Pi_{a} = \Theta_{a}\Theta_{aK}\Theta_{aL}\Theta_{aKL}\ldots.\]
Die Bezeichnungen „syzygetisch“ und „azygetisch“ können wir auch hier von den Factoren auf die Producte übertragen, und ebenso die Begriffe gleichartig und ungleichartig. Wenn wir nun auch hier eine Hauptreihe gleichartiger azygetischer Producte bilden:
\[\Pi_{1},\quad \Pi_{2},\quad \ldots\quad \Pi_{2\sigma+1},\]
so ist die Anordnung aller \(4^{\sigma}\) existirenden Functionen \(\Pi_{a}\) der ersten und zweiten Art genau dieselbe wie die der Thetafunctionen von \(\sigma\) Variabeln, wenn dort eine Hauptreihe der \(\Theta\) zu Grunde gelegt wird. Für \(\sigma = 1\), also \(\nu = \varrho-1\), existiren drei Functionen zweiter Art \(\Pi_{1}\), \(\Pi_{2}\), \(\Pi_{3}\) und eine von der ersten Art \(\Pi_{123}\); für \(\sigma = 2\), \(\nu = \varrho-2\) sind
\[\Pi_{1},\quad \Pi_{2},\quad \Pi_{3},\quad \Pi_{4},\quad \Pi_{5} \text{ und } \Pi_{12345}\]
von der ersten Art, also Producte ungerader Functionen,
\[\Pi_{123},\quad \Pi_{124},\quad \ldots\quad \Pi_{345}\]
die zehn Functionen der zweiten Art, welche nicht gleichzeitig mit den Argumenten Null werden müssen. U. s. f. Für \(\varrho = 4\) ist also die Anzahl der Constanten dritter Stufe, denen eine bestimmte Periodengruppe zu Grunde \NFolio{SC88a}{317}liegt, drei; die der Constanten zweiter Stufe 10, die der Constanten erster Stufe 36, endlich die der Theta-Nullwerthe 136.

Für \(\varrho = 3\) existiren zu einer syzygetischen Periodengruppe zweiter Stufe \((0,\penalty300  K,\penalty300  L,\penalty300  KL)\) drei Constanten \(\alpha\), \(\beta\), \(\gamma\). Wir wollen hier, freilich ohne Beweis, der sich aber leicht führen liesse, die Relation angeben, welche zwischen diesen besteht. Es ist dieselbe, welche besteht zwischen den Quadraten der drei Constanten erster Stufe für \(\varrho = 2\), und den vierten Potenzen der drei Constanten 0ter Stufe \(\Theta_{1}(0)\), \(\Theta_{2}(0)\), \(\Theta_{3}(0)\) für \(\varrho = 1\); nämlich:
\[\alpha\pm\beta\pm\gamma = 0.\]
Für \(\varrho = 4\) bleibt die Analogie bestehen in einem speciellen Falle, während im allgemeinen Falle eine wesentliche Modification der Formel eintritt.

\Head{\SecKey{3-s5}§ 5.}
Bei den \emph{Abel}schen Functionen von drei Variabeln giebt es zu einer beliebigen Periodengruppe erster Stufe \((0, K)\) 16 Producte
\[P_{a} = \Theta_{a}\Theta_{aK}\]
gleichartiger Factoren; sechs von diesen sind Producte ungerader, die übrigen gerader \(\Theta\).

Bezeichnet man fünf von den sechs Functionen der ersten Art durch die Indices 1, 2, 3, 4, 5, so bilden diese eine Hauptreihe;
\[P_{123},\quad P_{124},\quad \ldots\quad P_{345}\]
sind die zehn Functionen der zweiten Art, während \(P_{12345}\) die sechste Function erster Art ist. Bezeichnen wir die letztere Function auch als \(P_{6}\), so sind die Voraussetzungen hier ganz symmetrisch in Bezug auf die Indices \(1\), \(2\), \(\ldots\) \(6\); denn alle Functionen \(P_{1}\), \(P_{2}\), \(\ldots\) \(P_{6}\) sind von der ersten Art, und sie sind zu je dreien azygetisch; nur kann jede der Grössen \(P\) durch zwei Indices bezeichnet werden, z. B. \(P_{123}\) auch als \(P_{456}\).

Nach einem sehr bekannten Satze über Thetafunctionen von \(\varrho\) Argumenten existiren unter den Functionen \(P_{a} = \Theta_{a}\Theta_{aK}\), wenn beide Factoren als gerade oder beide als ungerade angenommen werden, nur \(2^{\varrho-1}\) linear unabhängige. Diese Anzahl verringert sich noch um eine Einheit, wenn wir uns auf die Functionen erster Art beschränken, da diese sämmtlich zugleich mit den Argumenten Null werden. In unserem Falle ist \(2^{\varrho-1} = 4\). \NFolio{SC88a}{318}Also müssen je vier von den Functionen \(P_{1}\), \(\ldots\) \(P_{6}\) durch eine lineare homogene Gleichung mit constanten Coefficienten verbunden sein. Es ist leicht, diese Coefficienten zu bestimmen. Sei:
\[\EqKey{or-eq-396-1}aP_{4} = a_{1}P_{1}+a_{2}P_{2}+a_{3}P_{3}. \tag{1.}\]
Dividirt man die Gleichung durch \(P_{4}\) und vermehrt die Argumente um eine beliebige halbe Periode \(L\), so geht nach \Go{or-3-s3}{§ 3}:
\[\frac{P_{1}}{P_{4}} \text{ in } (L|14)\frac{P_{1L}}{P_{4L}},\]
also die Gleichung \Go{or-eq-396-1}{(1.)} in
\[aP_{4L} = (L|14)a_{1}P_{1L}+\cdots+(L|34)a_{3}P_{3L} \tag{2.}\]
über; daraus folgt, wenn wir die Argumente gleich Null setzen:
\[ap_{4L} = (L|14)a_{1}p_{1L}+\cdots+(L|34)a_{3}p_{3L}.\]
Nehmen wir nun \(L = 23\), so wird
\[p_{2L} = p_{3} = 0,\quad p_{3L} = p_{2} = 0,\]
weil \(P_{2}\) und \(P_{3}\) Functionen erster Art sind, dagegen:
\[p_{4L} = p_{234},\quad p_{1L} = p_{123};\]
sodass wir erhalten:
\[ap_{234} = (23|14)a_{1}p_{123}.\]
Wir können deswegen setzen:
\[a = p_{123},\quad a_{1} = (23|14)p_{234},\quad a_{2} = (31|24)p_{314},\quad a_{3} = (12|34)p_{124}.\]
Es ergiebt sich demnach:
\[\EqKey{or-eq-396-3}p_{123}P_{4} = (23|14)p_{234}P_{1}+\cdots+(12|34)p_{124}P_{3}. \tag{3.}\]

Genau dieselbe Gleichung besteht für die Quadrate der ungeraden Thetafunctionen von zwei Variabeln, weil in beiden Fällen die Voraussetzungen ganz die gleichen sind.

Dies gilt für willkürlich veränderliche Argumente. Beschränkt man sie aber auf solche Werthe, für welche eine gewisse \emph{Abel}sche Function verschwindet, so zerfällt der Quotient je zweier ungeraden Theta in zwei von einander unabhängige variable Factoren, und zwar wird
\[\frac{\Theta_{m}}{\Theta_{n}} = \frac{\sqrt{u_{m}}}{\sqrt{u_{n}}}\cdot\frac{\sqrt{\overline{u}_{m}}}{\sqrt{\overline{u}_{n}}}. \tag{4.}\]
Hier bedeuten \(u_{m}\) und \(\overline{u}_{m}\) lineare homogene Ausdrücke
\[u_{m} = A_{m}\xi+B_{m}\eta+C_{m}\zeta;\quad \overline{u}_{m} = A_{m}\overline{\xi}+B_{m}\overline{\eta}+C_{m}\overline{\zeta};\] \NFolio{SC88a}{319}die beiden Systeme von Veränderlichen \(\xi\), \(\eta\), \(\zeta\) und \(\overline{\xi}\), \(\overline{\eta}\), \(\overline{\zeta}\) sind von einander unabhängig, genügen aber einer und derselben Gleichung vierter Ordnung; die Coefficienten \(A_{m}\), \(B_{m}\), \(C_{m}\) sind zugleich die des Anfangsgliedes in der Entwickelung von \(\Theta_{m}\).

Da \(P_{\alpha}\) das Product zweier ungeraden Theta ist, so wird zugleich
\[\frac{P_{\alpha}}{P_{\beta}} = \frac{w_{\alpha}}{w_{\beta}}\cdot\frac{\overline{w}_{\alpha}}{\overline{w}_{\beta}}\quad (\alpha, \beta = 1, 2, \ldots 6),\]
wenn man unter \(w_{\alpha}\), \(\overline{w}_{\alpha}\) die Producte
\[w_{\alpha} = \sqrt{u_{\alpha}}\sqrt{u_{\alpha K}},\quad \overline{w}_{\alpha} = \sqrt{\overline{u}_{\alpha}}\sqrt{\overline{u}_{\alpha K}}\quad (\alpha = 1, 2, \ldots 6) \tag{5.}\]
versteht. Die Gleichung \Go{or-eq-396-3}{(3.)} giebt dann eine lineare Beziehung zwischen den Grössen
\[w_{1}\overline{w}_{1},\quad w_{2}\overline{w}_{2},\quad w_{3}\overline{w}_{3},\quad w_{4}\overline{w}_{4},\]
die auch als lineare Gleichung zwischen \(w_{1}\), \(w_{2}\), \(w_{3}\), \(w_{4}\) aufgefasst werden kann. Da aber dann die Coefficienten noch von dem willkürlichen Werthsystem \(\overline{\xi}\overline{\eta}\overline{\zeta}\) abhängen, so muss schon zwischen \(w_{1}\), \(w_{2}\), \(w_{3}\) eine lineare Gleichung bestehen:
\[\EqKey{or-eq-399-6}F_{1}w_{1}+F_{2}w_{2}+F_{3}w_{3} = 0. \tag{6.}\]
Um diese Gleichung rein darzustellen, denken wir uns alle sechs Grössen \(w_{\alpha}\) --- die zur Periode \(K\) gehörigen Wurzelfunctionen zweiten Grades --- dargestellt als lineare Functionen zweier unabhängigen Grössen \(x\), \(y\):
\[w_{\alpha} = A_{\alpha}x+B_{\alpha}y\]
und bezeichnen die Determinanten der Coefficienten
\[A_{\alpha}B_{\beta}-A_{\beta}B_{\alpha} \text{ durch } [\alpha, \beta].\]
Da wir gleichzeitig
\[\overline{w}_{\alpha} = A_{\alpha}\overline{x}+B_{\alpha}\overline{y}\]
setzen können, so erhalten wir eine bilineare Gleichung
\[\begin{gathered} (A_{4}x+B_{4}y)(A_{4}\overline{x}+B_{4}\overline{y})p_{123} \\ = (23|14)(A_{1}x+B_{1}y)(A_{1}\overline{x}+B_{1}\overline{y})p_{234}+\cdots+(12|34)(A_{3}x+B_{3}y)(A_{3}\overline{x}+B_{3}\overline{y})p_{124}, \end{gathered}\]
welche identisch bestehen muss für willkürliche Werthe von \(x\), \(y\), \(\overline{x}\), \(\overline{y}\). Setzen wir in dieser Identität
\[x = B\Sic{36},\quad y = -A_{3};\quad \overline{x} = B_{2},\quad \overline{y} = -A_{2},\] \NFolio{SC88a}{320}so reducirt sich dieselbe auf folgende Gleichung:
\[\EqKey{or-eq-399-7}[4, 2][4, 3]p_{123} = (23|14)[1, 2][1, 3]p_{234}, \tag{7.}\]
welche wegen der Symmetrie der Voraussetzungen gelten muss bei jeder Vertauschung der Indices 1, 2, 3, 4 unter einander und mit 5 und 6. Dies giebt ein Mittel, um die Determinanten \([1, 2]\), \([1, 3]\) etc. zu berechnen und damit zugleich die Coefficienten der Gleichung \Go{or-eq-399-6}{(6.)}; denn wir können in dieser setzen:
\[F_{1} = [2, 3],\quad F_{2} = [3, 1],\quad F_{3} = [1, 2].\]
Fügt man zur Gleichung \Go{or-eq-399-7}{(7.)} noch diejenige hinzu, welche durch Vertauschung von 2 mit 5 entsteht, und bildet den Quotienten beider, so ergiebt sich:
\[\frac{p_{123}}{p_{153}}\frac{[4, 2]}{[4, 5]} = (25|14)\frac{p_{234}}{p_{534}}\frac{[1, 2]}{[1, 5]}, \tag{8.}\]
da
\[(23|14)(53|14) = (25|14)\]
ist. Hier setzen wir wieder 3 statt 5\Sic{37} und multipliciren sie dann mit der ursprünglichen Gleichung \Go{or-eq-399-7}{(7.)}. Auf diese Weise folgt:
\[\frac{p_{123}p_{125}}{p_{135}}[4, 2]^{2} = \frac{p_{234}p_{254}}{p_{354}}[1, 2]^{2}. \tag{9.}\]
Der letzteren Gleichung können wir aber folgende Form geben:
\[\EqKey{or-eq-399-10}\frac{[4, 2]^{2}}{p_{421}p_{423}p_{425}p_{426}} = \frac{[1, 2]^{2}}{p_{123}p_{124}p_{125}p_{126}}, \tag{10.}\]
da
\[p_{135} = p_{246},\quad p_{354} = p_{126}\]
ist. Dies zeigt deutlich, dass der Ausdruck auf der rechten Seite der Gleichung \Go{or-eq-399-10}{(10.)} unabhängig ist von jeder Vertauschung der Indices. Wenn wir also die Gleichung aufstellen:
\[\EqKey{or-eq-399-11}[1, 2]^{2} = Fp_{123}p_{124}p_{125}p_{126}, \tag{11.}\]
so können wir in derselben die Indices 1 bis 6 beliebig vertauschen, ohne den Factor \(F\) zu ändern. Die Formel \Go{or-eq-399-11}{(11.)} bestimmt also --- abgesehen von den Vorzeichen --- alle Determinanten \([\alpha, \beta]\).

Der Gleichung \Go{or-eq-399-6}{(6.)} können wir die Form geben:
\[[2, 3]w_{1}+[3, 1]w_{2}+[1, 2]w_{3} = 0,\]
und, bei der Einsetzung der entsprechenden Werthe für die Determinanten, \NFolio{SC88a}{321}die Grösse
\[\sqrt{Fp_{123}}\]
als gemeinsamen Factor fortlassen. So ergiebt sich:
\[w_{1}\sqrt{p_{234}p_{235}p_{236}}\pm w_{2}\sqrt{p_{314}p_{315}p_{316}}\pm w_{3}\sqrt{p_{124}p_{125}p_{126}} = 0. \tag{12.}\]

Da \(K\) eine beliebige Periode, und ebenso \(w_{1}\), \(w_{2}\), \(w_{3}\) drei beliebige unter den sechs zugehörigen Wurzelfunctionen zweiten Grades sind, so umfasst diese Gleichung alle Doppeltangenten-Relationen der Curve vierter Ordnung.

\ShortRule
\Head{\SecKey{3-i403}\HeadMark{3-h403}{Zweiter Abschnitt. Aufsuchung der nicht identischen Gleichung, welche zwischen den Nullwerthen der geraden Θ bestehen muss, damit eine algebraische Gleichung vom Range 4 als Grundlage der Theorie angenommen werden darf. § 1}Zweiter Abschnitt.\NL Aufsuchung der nicht identischen Gleichung, welche zwischen den Nullwerthen der geraden \(\Theta\) bestehen muss, damit eine algebraische Gleichung vom Range 4 als Grundlage der Theorie angenommen werden darf.\NL § 1.}
Die Gleichung vierten Ranges, welche zur Definition einer Klasse \emph{Abel}scher Functionen von vier Variabeln führt, enthält bekanntlich höchstens neun wesentliche Parameter, während die Anzahl der Periodicitäts-Moduln \(\tau_{11}\), \(\tau_{12}\), \(\ldots\) \(\tau_{44}\) gleich 10 ist. Da die letzteren als Functionen der wesentlichen Parameter allein definirt werden können, so muss zwischen ihnen eine Beziehung stattfinden; sie sind also nicht unabhängig von einander.

Wenn man andrerseits von den Theta-Functionen ausgeht und durch diese die \emph{Abel}schen Functionen von vier Argumenten definirt, so dürfen die Grössen \(\tau\), abgesehen von einigen Ungleichheitsbedingungen, als willkürliche angesehen werden. Die letztere Klasse ist dann allgemeiner als die vorige; sie enthält einen Parameter mehr. Man hat deshalb schon längst die erwähnten beiden Fälle unterschieden.

Die Beziehung zwischen den Periodicitäts-Moduln, welche im ersten Falle besteht, kann nicht unmittelbar aus den allgemeinen Eigenschaften der Theta-Reihen allein gefolgert werden. Um sie zu finden, müssen wir deshalb eine Annahme zu Hülfe nehmen, die der algebraischen Theorie entlehnt ist. In dieser werden die Argumente zunächst als Summen von \NFolio{SC88a}{322}Integralen eingeführt:
\[u_{\alpha}=\int\limits_{c}^{x}f_{\alpha}(x)dx+\int\limits_{c'}^{x'}f_{\alpha}(x)dx+\text{ etc.}\quad (\alpha=1, 2, 3, 4).\]

Die \emph{Abel}schen Functionen sind algebraische, die \(\Theta\) dagegen transcendente Functionen von den Grenzen dieser Integrale. Nimmt man in dem ersten Integral \(x\) und \(c\) als variabel an, lässt aber in allen folgenden die obere mit der unteren Grenze zusammenfallen, so wird der Quotient zweier ungeraden \(\Theta\), was unmittelbar klar ist, eine symmetrische Function von \(x\) und \(c\). Ausserdem aber zerfällt er auch in zwei Factoren, von denen der eine nur von \(x\), der andere nur von \(c\) abhängt. Da dies für je zwei ungerade Functionen \(\Theta_m\), \(\Theta_n\) stattfindet, so können wir setzen:
\[\frac{\Theta_m}{\Theta_n}=\frac{\Phi_m(x)}{\Phi_n(x)}\cdot\frac{\Phi_m(c)}{\Phi_n(c)}\cdot\]
Die Form der Ausdrücke \(\Phi_m(x)\) wird bestimmt, indem man \(x-c\) unendlich klein werden lässt; es sind dies die sogenannten Wurzelfunctionen ersten Grades. --- Man kann dies so ausdrücken:

I. \emph{In der speciellen Theorie ist es für beschränkte Werthe der Argumente \(u\) möglich, sämmtliche Quotienten ungerader Theta als symmetrische und zerfallende Functionen zweier unabhängigen Variabeln \(x\) und \(c\) darzustellen.}

Nun tritt in der Theorie der Thetafunctionen ein System homogener quadratischer Gleichungen auf, welches nur die ungeraden \(\Theta\) enthält. Es muss möglich sein, diesem zu genügen, indem man für jedes \(\Theta_m\) einen solchen Ausdruck \(\Phi_m(x)\Phi_m(c)\) substituirt. Hierin liegt jedenfalls eine sehr wesentliche Eigenthümlichkeit des Systems. Die folgende Untersuchung zeigt, dass diese Eigenschaft keine solche ist, welche dem Gleichungssystem an sich zukommt, sondern dass sie nur dann besteht, wenn zwischen den Nullwerthen der geraden Theta eine nicht identische Gleichung angenommen wird. Daraus folgt:

II. \emph{Der Satz} I. \emph{gilt nicht für die allgemeinen Abelschen Functionen.}

\Head{\SecKey{3-i411}§ 2.}
Die quadratischen Gleichungen, welche zwischen den ungeraden Thetafunctionen bestehen, sind theils lineare Beziehungen zwischen den Quadraten der Theta, theils ebensolche zwischen den Grössen, die wir \NFolio{SC88a}{323}Functionen erster Stufe genannt und mit \(P\) bezeichnet haben. Nur die letzteren wollen wir hier betrachten; und zwar genügt es, eine einzige solche lineare Gleichung aufzustellen, die freilich wegen der Möglichkeit, die Indices zu vertauschen, ein System von \(21\) Gleichungen repräsentirt.

Es sei \(K\) das Zeichen irgend einer von \(0\) verschiedenen halben Periode; dann giebt es nach dem \emph{Frobenius}schen Satz \(64\) Functionen
\[P_a=\Theta_a\Theta_{aK},\]
welche Producte gleichartiger Factoren sind, und zwar \(28\) Producte ungerader, \(36\) Producte gerader \(\Theta\).

Wir denken uns hier eine Hauptreihe aufgestellt:
\[P_1,\quad P_2,\quad \ldots\quad P_7.\]
Diese, ebenso wie die durch fünf primitive Indices bezeichneten
\[P_{12345},\quad \ldots\quad P_{34567}\]
sind von der ersten Art; dagegen sind die durch drei oder alle sieben Indices bezeichneten
\[P_{123},\quad P_{124},\quad \ldots\quad P_{567}\text{ und }P_{1234567}\]
die \(36\) Functionen der zweiten Art.

Der bequemeren Schreibweise wegen wollen wir für die Combination aller primitiven Indices noch ein besonderes Zeichen einführen:
\[1234567=\varepsilon;\]
es sind dann
\[P_1,\quad P_2,\quad \ldots\quad P_7,\quad P_{12\varepsilon},\quad P_{13\varepsilon},\quad \ldots\quad P_{67\varepsilon}\]
die \(28\) Producte ungerader,
\[P_{123},\quad \ldots\quad P_{567}\text{ und }P_{\varepsilon}\]
die \(36\) Producte gerader Functionen. Der Werth, den eine Function \(P_m\) annimmt, wenn die Argumente gleich Null gesetzt werden, möge mit \(p_m\) bezeichnet werden, wie früher festgesetzt wurde. Es sind dann \(p_1\), \(p_2\), \(\ldots\) \(p_7\) und \(p_{12\varepsilon}\), \(\ldots\) \(p_{67\varepsilon}\) gleich Null, die übrigen \(36\) Grössen \(p_{123}\) etc. und \(p_{\varepsilon}\) dagegen von Null verschieden.

Zwischen je neun der \(64\) Functionen \(P\) besteht eine lineare homogene Gleichung mit constanten Coefficienten. Beschränken wir uns dagegen auf die \(28\) Functionen der ersten Art, so muss schon zwischen je acht derselben eine solche Gleichung stattfinden, weil alle diese gleichzeitig mit \NFolio{SC88a}{324}den Argumenten Null werden. Es muss also eine lineare Gleichung bestehen zwischen den sieben Functionen der Hauptreihe und irgend einer der \(21\) übrigen Functionen erster Art, z. B. \(P_{67\varepsilon}\), diese sei:
\[\EqKey{or-eq-416-1}FP_{67\varepsilon}=\sum_{\alpha=1}^{7}(F_{\alpha}P_{\alpha}).\tag{1.}\]
Um hier die Coefficienten zu bestimmen, vermehren wir die Argumente um eine zunächst beliebige halbe Periode \(L\). Der Quotient
\[\frac{P_{\alpha}}{P_{67\varepsilon}}\]
geht hierdurch, zufolge \Go{or-3-s3}{§ 3} des ersten Abschnitts, über in
\[(L|\alpha 67\varepsilon)\frac{P_{\alpha L}}{P_{67\varepsilon L}},\]
die Gleichung \Go{or-eq-416-1}{(1.)} selbst also in:
\[FP_{67\varepsilon L}=\sum_{\alpha=1}^{7}\{(L|\alpha 67\varepsilon)F_{\alpha}P_{\alpha L}\}.\tag{2.}\]
Daraus folgt, wenn wir die Argumente gleich Null setzen:
\[\EqKey{or-eq-416-3}Fp_{67\varepsilon L}=\sum_{\alpha=1}^{7}\{(L|\alpha 67\varepsilon)F_{\alpha}p_{\alpha L}\}.\tag{3.}\]
Nun sei \(\beta\) irgend eine der Zahlen \(1\), \(2\), \(\ldots\) \(7\); wir können dann \(L=\beta\varepsilon\) setzen. Alsdann ist:
\[\left\{\begin{aligned}p_{\alpha L}&=p_{\alpha\beta\varepsilon}=0\quad\text{ für }\quad\alpha\lessgtr\beta,\\ &=p_{\varepsilon}\quad\text{ für }\quad\alpha=\beta,\\ p_{67\varepsilon L}&=p_{\beta 67}.\end{aligned}\right.\tag{4.}\]
Somit ergiebt sich aus \Go{or-eq-416-3}{(3.)}:
\[Fp_{\beta 67}=(\beta\varepsilon|\beta 67\varepsilon)F_{\beta}p_{\varepsilon};\]
man kann deswegen
\[\EqKey{or-eq-416-5}F=p_{\varepsilon};\quad F_{\alpha}=(\alpha\varepsilon|\alpha 67\varepsilon)p_{\alpha 67}\quad (\alpha=1, 2, \ldots 7)\tag{5.}\]
setzen. Da für \(\alpha=6\)
\[p_{\alpha 67}=p_7=0\]
und ebenso für \(\alpha=7\): \(p_{\alpha 67}=p_6=0\) wird, so sind die Coefficienten \(F_6\) und \(F_7\) Null, die übrigen von Null verschieden. Wir erhalten demnach:
\[\EqKey{or-eq-416-6}p_{\varepsilon}P_{67\varepsilon}=\sum_{\alpha=1}^{5}\{(\alpha\varepsilon|\alpha 67\varepsilon)p_{\alpha 67}P_{\alpha}\}.\tag{6.}\]

Aus der Gleichung \Go{or-eq-416-3}{(3.)} können wir eine grosse Anzahl von Beziehungen \NFolio{SC88a}{325}zwischen den Grössen \(p\) erhalten, die hier als Coefficienten auftreten, indem wir für \(L\) verschiedene Periodenindices setzen. Es wird für uns genügen, auch von diesen Relationen nur eine aufzustellen. Wir setzen \(L=57\). Dann wird:
\[p_{67\varepsilon L}=p_{56\varepsilon}=0;\]
ebenso:
\[p_{5L}=p_7=0;\]
und da ausserdem \(F_6\) und \(F_7\) gleich Null sind, so erhalten wir die viergliedrige Gleichung:
\[\sum_{\alpha=1}^{4}\{(57|\alpha 67\varepsilon)F_{\alpha}p_{\alpha 57}\}=0.\]
Wir können die Gleichung mit \((57|67)\) multipliciren. Dann bekommen wir das Vorzeichen \((57|\alpha\varepsilon)\) anstatt \((57|\alpha 67\varepsilon)\). Dieses können wir aber ersetzen durch \((\alpha\varepsilon|57)\); denn da
\[\frac{\Theta_{\alpha}\Theta_{\varepsilon 57}}{\Theta_{\varepsilon}\Theta_{\alpha 57}}\quad (\alpha=1, 2, 3, 4)\]
eine gerade \emph{Abel}sche Function ist (\(\Theta_{\varepsilon}\) und \(\Theta_{\alpha 57}\) sind gerade, \(\Theta_{\alpha}\) und \(\Theta_{\varepsilon 57}\) ungerade \(\Theta\)), so sind \(\Theta_{\varepsilon}\), \(\Theta_{\alpha}\) und \(\Theta_{\varepsilon 57}\) syzygetische Functionen, also \(\alpha\varepsilon\) und \(57\) syzygetische Perioden. Wir bekommen also:
\[\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|57)F_{\alpha}p_{\alpha 57}\}=0,\]
und wenn wir aus \Go{or-eq-416-5}{(5.)} den Werth von \(F_{\alpha}\) einsetzen:
\[\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha 56\varepsilon)p_{\alpha 57}p_{\alpha 67}\}=0.\]
Wir wollen in dieser Formel, was gestattet ist wegen der vollständigen Symmetrie der Voraussetzungen, \(5\) mit \(7\) vertauschen, sodass wir
\[\EqKey{or-eq-417-7}\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 56}p_{\alpha 57}\}=0\tag{7.}\]
als Endgleichung betrachten. Dies ist eine quadratische Gleichung --- oder vielmehr ein System solcher --- zwischen den \(36\) Constanten erster Stufe, eine biquadratische zwischen den Nullwerthen der \(\Theta\). Wir können sie aber auch, was bei einer späteren Untersuchung vortheilhaft sein wird, auffassen als eine lineare Gleichung zwischen Constanten zweiter Stufe.

Wir fügen noch eine Bemerkung hinzu über die Umkehrung der Vorzeichen. \(\Theta_1\), \(\Theta_2\) und \(\Theta_{12\varepsilon}\) sind, als Factoren von \(P_1\), \(P_2\), \(P_{12\varepsilon}\), ungerade \NFolio{SC88a}{326}Functionen, \(\Theta_{\varepsilon}\) dagegen gerade. Da aus diesen vier Theta sich eine \emph{Abel}sche Function bilden lässt, und diese ungerade ist, so sind \(\Theta_1\), \(\Theta_2\) und \(\Theta_{\varepsilon}\) azygetisch, folglich auch die Perioden \(1\varepsilon\) und \(2\varepsilon\). Daher ist
\[\EqKey{or-eq-418-8}(1\varepsilon|2\varepsilon)=-(2\varepsilon|1\varepsilon).\tag{8.}\]
Diese Vorzeichen sind also alternirende. Nun kann man aber aus den einfachen alternirenden Vorzeichen die übrigen: \((12|3\varepsilon)\), \((12|34)\) etc. zusammensetzen; z. B. ist
\[\begin{aligned}(12|3\varepsilon)&=(1\varepsilon|3\varepsilon)(2\varepsilon|3\varepsilon),\\ (12|34)&=(1\varepsilon|3\varepsilon)(2\varepsilon|4\varepsilon)\Sic{38}(2\varepsilon|3\varepsilon)(2\varepsilon|4\varepsilon).\end{aligned}\]
Daraus ergeben sich nach \Go{or-eq-418-8}{(8.)} die Zeichenrelationen:
\[\begin{aligned}(12|3\varepsilon)&=(3\varepsilon|12),\\ (12|34)&=(34|12)\end{aligned}\]
und ähnliche, die nun nicht mehr eines besonderen Beweises bedürfen.

Hier und im Folgenden muss jede der aufgestellten Gleichungen aus dem bereits angegebenen Grunde auch gelten bei beliebiger Vertauschung der sieben Indices, sodass jede zugleich ein ganzes System repräsentirt.

\Head{§ 3.}
Die im vorigen Paragraphen entwickelten Gleichungen \Go{or-eq-416-6}{(6.)} und \Go{or-eq-417-7}{(7.)} sind allgemeine, d. h. sie gelten ohne jede Beschränkung für die Argumente \(u\) und die Periodicitätsmoduln \(\tau\). Wir machen aber jetzt diejenige Voraussetzung, welche in \Go{or-3-i403}{§ 1} dieses Abschnitts angegeben wurde; wir nehmen an, dass die Quotienten ungerader Theta in Wurzelfunctionen zerfallen:
\[\frac{\Theta_m}{\Theta_n}=\frac{\Phi_m(x)}{\Phi_n(x)}\cdot\frac{\Phi_m(x')}{\Phi_n(x')},\tag{1.}\]
wo \(x\) und \(x'\) Variable sind. Die Argumente \(u\) sind also dann sicher nicht mehr unabhängige veränderliche Grössen.

Wenn wir dann die Wurzelfunctionen zweiten Grades bilden:
\[\left\{\begin{aligned}\Phi_m(x)\Phi_{mK}(x)&=w_m,\\ \Phi_m(x')\Phi_{mK}(x')&=w_m',\end{aligned}\right.\tag{2.}\]
unter der Voraussetzung, dass \(m\) und \(mK\) Indices ungerader Theta sind, so wird der Quotient zweier Functionen erster Art
\[\frac{P_m}{P_n}=\frac{w_m}{w_n}\cdot\frac{w_m'}{w_n'}\cdot\tag{3.}\] \NFolio{SC88a}{327}Es giebt also hier \(28\) Wurzelfunctionen zweiten Grades
\[\EqKey{or-eq-422-4}w_1,\quad w_2,\quad \ldots\quad w_7;\quad w_{12\varepsilon},\quad \ldots\quad w_{67\varepsilon},\tag{4.}\]
die zur Periode \(K\) gehören. Da die Gleichung \Go{or-eq-416-6}{(6.)} homogen ist, so können wir direct jedes \(P\) durch das Product der entsprechenden Wurzelfunctionen ersetzen:
\[\EqKey{or-eq-422-5}p_{\varepsilon}w_{67\varepsilon}w_{67\varepsilon}'=\sum_{\alpha=1}^{5}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 67}w_{\alpha}w_{\alpha}'\}.\tag{5.}\]
Diese Gleichung kann, da \(x'\) von \(x\) unabhängig ist, aufgefasst werden als eine lineare Beziehung zwischen den Grössen \(w\). Wir nehmen an, dass nicht schon zwischen drei dieser Grössen eine lineare homogene Gleichung mit constanten Coefficienten besteht; dann müssen je vier derselben sicher durch eine solche Gleichung verbunden sein. Man kann sich deswegen die \(28\) Functionen der Reihe \Go{or-eq-422-4}{(4.)} dargestellt denken als lineare Functionen mit constanten Coefficienten dreier Grössen \(\xi\), \(\eta\), \(\zeta\):
\[w_m=A_m\xi+B_m\eta+C_m\zeta,\tag{6.}\]
sodass zwischen \(\xi\), \(\eta\), \(\zeta\) selbst eine lineare Gleichung nicht besteht, und die aus den Coefficienten dreier Ausdrücke gebildeten Determinanten
\[\begin{vmatrix}A_m&B_m&C_m\\ A_n&B_n&C_n\\ A_r&B_r&C_r\end{vmatrix}=[m, n, r]\tag{7.}\]
von Null verschieden sind.

Da die Grössen \(w_m'\) dieselben Functionen von \(x'\) sind, wie die \(w_m\) von \(x\), so setzen wir ebenso:
\[w_m'=A_m\xi'+B_m\eta'+C_m\zeta',\tag{8.}\]
und die Gleichung \Go{or-eq-422-5}{(5.)} muss, wenn diese Ausdrücke eingesetzt werden, in eine identische übergehen, da sie linear ist in Bezug auf beide Systeme linear unabhängiger Veränderlicher. Wir fassen sie von jetzt ab als solche auf und können demnach für \(\xi\), \(\eta\), \(\zeta\), \(\xi'\), \(\eta'\), \(\zeta'\) willkürliche Werthe einsetzen.

Die Determinanten \([m, n, r]\) sind zugleich die Coefficienten der Gleichungen, durch welche irgend vier der \(28\) linearen Ausdrücke \(w_m\) verbunden sind. Es ist identisch:
\[[m, n, r]w_p=[p, n, r]w_m+[p, r, m]w_n+[p, m, n]w_r.\tag{9.}\] \NFolio{SC88a}{328}Wenn wir \(w_n\) und \(w_r\) gleich Null setzen, so können wir zugleich für alle übrigen Indices, dieser Formel zufolge
\[w_p=[p, n, r]\]
annehmen.

\Head{§ 4.}
Wir leiten jetzt aus der identischen Gleichung \Go{or-eq-422-5}{(5.)} drei verschiedene Beziehungen ab, die zwischen den Determinanten \([m, n, r]\) und den \(36\) Grössen \(p\) bestehen.

I. Wir setzen erstens:
\[w_2=0,\quad w_3=0,\quad w_4'=0,\quad w_5'=0,\]
und dem entsprechend:
\[w_{67\varepsilon}=[67\varepsilon, 2, 3],\quad w_{67\varepsilon}'=[67\varepsilon, 4, 5],\quad w_1=[1, 2, 3],\quad w_1'=[1, 4, 5].\]
So erhalten wir die Gleichung:
\[\EqKey{or-eq-427-1}p_{\varepsilon}[67\varepsilon, 2, 3][67\varepsilon, 4, 5]=(1\varepsilon|1\varepsilon 67)p_{167}[1, 2, 3][1, 4, 5].\tag{1.}\]
Um hieraus eine Folgerung zu ziehen, betrachten wir für den Augenblick \(6\) und \(7\) als fest, sodass nur \(1\), \(2\), \(3\), \(4\), \(5\) vertauscht werden dürfen, und setzen unter dieser Annahme zur Abkürzung:
\[\EqKey{or-eq-427-2}[67\Sic{39}, 2, 3]=[2, 3],\quad p_{167}=\pi_1,\quad (1\varepsilon|1\varepsilon 67)=\delta_1.\tag{2.}\]
So ergiebt sich:
\[\EqKey{or-eq-427-3}p_{\varepsilon}[2, 3][4, 5]=\delta_1\pi_1[1, 2, 3][1, 4, 5].\tag{3.}\]
Wir vertauschen hier \(5\) mit \(1\) und bilden den Quotienten beider Gleichungen:
\[\frac{[4, 5]}{[4, 1]}=-\delta_1\delta_5\frac{\pi_1}{\pi_5}\frac{[1, 2, 3]}{[5, 2, 3]}\cdot\]
Ebenso ist:
\[\EqKey{or-eq-427-4}\frac{[4, 5]}{[4, 2]}=-\delta_2\delta_5\frac{\pi_2}{\pi_5}\frac{[2, 1, 3]}{[5, 1, 3]},\tag{4.}\]
\[\EqKey{or-eq-427-5}\frac{[2, 4]}{[2, 3]}=-\delta_3\delta_4\frac{\pi_3}{\pi_4}\frac{[3, 5, 1]}{[4, 5, 1]};\tag{5.}\]
folglich, wenn wir \Go{or-eq-427-3}{(3.)}, \Go{or-eq-427-4}{(4.)}, \Go{or-eq-427-5}{(5.)} multipliciren:
\[\EqKey{or-eq-427-6}p_{\varepsilon}[4, 5]^2=\delta_1\delta_2\delta_3\delta_4\delta_5\frac{\pi_1\pi_2\pi_3}{\pi_4\pi_5}[1, 2, 3]^2.\tag{6.}\]
Das Product der Vorzeichen
\[\delta_1\delta_2\delta_3\delta_4\delta_5=\Delta\] \NFolio{SC88a}{329}hat den Werth \(+1\). Denn es ist
\[\delta_1=(1\varepsilon|1\varepsilon 67)=(1\varepsilon|2345)=(1\varepsilon|2\varepsilon)(1\varepsilon|3\varepsilon)(1\varepsilon|4\varepsilon)(1\varepsilon|5\varepsilon).\]
Da die einzelnen Zeichen alternirende sind, so zerfällt auf diese Weise \(\Delta\) in ein Product von \(20\) Factoren, von denen je zwei sich zu \(-1\) ergänzen. Es ist also \(\Delta=+1\).

Kehren wir jetzt wieder zu den ursprünglichen Bezeichnungen zurück, so haben wir die Formel:
\[\EqKey{or-eq-428-7}\frac{[\varepsilon 67, 4, 5]^2}{[1, 2, 3]^2}=\frac{p_{167}p_{267}p_{367}}{p_{\varepsilon}p_{467}p_{567}}\cdot\tag{7.}\]

II. Wir setzen jetzt die Grössen
\[w_3,\quad w_4,\quad w_3',\quad w_5'\]
gleich Null, und entsprechend:
\[w_m=[m, 3, 4],\quad w_m'=[m, 3, 5],\]
sodass also drei Glieder der Gleichung \Go{or-eq-422-5}{(5.)} im vorigen Paragraphen fortfallen. Dann erhalten wir zunächst:
\[p_{\varepsilon}[\varepsilon 67, 3, 4][\varepsilon 67, 3, 5]=\sum_{\alpha=1}^{2}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 67}[\alpha, 3, 4][\alpha, 3, 5]\}.\tag{8.}\]
Um diese Gleichung zu vereinfachen, bedienen wir uns derselben abkürzenden Bezeichnungen wie vorhin. Wir schreiben also:
\[\EqKey{or-eq-429-9}p_{\varepsilon}[3, 4][3, 5]=\sum_{\alpha=1}^{2}\{\delta_{\alpha}\pi_{\alpha}[\alpha, 3, 4][\alpha, 3, 5]\}.\tag{9.}\]
Nun ist zufolge \Go{or-eq-427-4}{(4.)}:
\[\frac{[3, 4]}{[3, 5]}=-\delta_4\delta_5\frac{\pi_5}{\pi_4}\frac{[5, 1, 2]}{[4, 1, 2]};\]
zufolge \Go{or-eq-427-6}{(6.)}:
\[p_{\varepsilon}[3, 5]^2=\delta_1\delta_2\delta_3\delta_4\delta_5\frac{\pi_1\pi_2\pi_4}{\pi_3\pi_5}[4, 1, 2]^2;\]
mithin:
\[p_{\varepsilon}[3, 4][3, 5]=-\delta_1\delta_2\delta_3\frac{\pi_1\pi_2}{\pi_3}[1, 2, 4][1, 2, 5].\]
Setzt man dies ein für den Ausdruck auf der linken Seite von Gleichung \Go{or-eq-429-9}{(9.)} und dividirt dieselbe durch \(\delta_1\delta_2\pi_1\pi_2\), so wird sie symmetrisch in Bezug auf die Indices \(1\), \(2\), \(3\); man erhält:
\[\frac{\delta_2}{\pi_2}[1, 3, 4][1, 3, 5]+\frac{\delta_1}{\pi_1}[2, 3, 4][2, 3, 5]+\frac{\delta_3}{\pi_3}[1, 2, 4][1, 2, 5]=0,\] \NFolio{SC88a}{330}oder:
\[\EqKey{or-eq-429-10}\sum_{\alpha=1}^{3}\left\{(\alpha\varepsilon|\alpha\varepsilon 67)\frac{[\beta, \gamma, 4][\beta, \gamma, 5]}{p_{\alpha 67}}\right\}=0,\tag{10.}\]
wo, in jedem Gliede der Summe, \(\beta\), \(\gamma\) die beiden von \(\alpha\) verschiedenen Zahlen der Reihe \(1\), \(2\), \(3\) bedeuten.

III. Endlich setzen wir:
\[w_{67\varepsilon},\quad w_5,\quad \overline{w}_{67\varepsilon},\quad \overline{w}_5\]
gleich Null, und dem entsprechend:
\[w_{\alpha}=\overline{w}_{\alpha}=[\alpha, 5, 67\varepsilon].\]
Bei dieser Annahme werden nur zwei Terme gleich Null, die übrigen Quadrate; wir erhalten:
\[\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 67}[\alpha, 5, 67\varepsilon]^2\}=0.\tag{11.}\]

Bezeichnet man jetzt, ähnlich wie vorhin, durch \(\beta\), \(\gamma\), \(\delta\) die drei von \(\alpha\) verschiedenen Zahlen der Reihe \(1\), \(2\), \(3\), \(4\), so ist nach \Go{or-eq-428-7}{(7.)}:
\[[\alpha, 5, 67\varepsilon]^2=\frac{p_{\beta 67}p_{\gamma 67}p_{\delta 67}}{p_{\varepsilon}p_{\alpha 67}p_{567}}[\beta, \gamma, \delta]^2.\]
Setzt man dies ein und dividirt die Gleichung durch
\[\frac{p_{167}p_{267}p_{367}p_{467}}{p_{\varepsilon}p_{567}},\]
so folgt:
\[\EqKey{or-eq-431-12}\sum_{\alpha=1}^{4}\left\{(\alpha\varepsilon|\alpha\varepsilon 67)\frac{[\beta, \gamma, \delta]^2}{p_{\alpha 67}}\right\}=0.\tag{12.}\]
Da auf diesen Beziehungen zwischen den Determinanten und den Coefficienten \(p\) die weiteren Schlüsse beruhen, so stellen wir diejenigen Gleichungen, welche wir bei der folgenden Untersuchung anwenden werden, nämlich \Go{or-eq-427-1}{(1.)}, \Go{or-eq-428-7}{(7.)}, \Go{or-eq-429-10}{(10.)} und \Go{or-eq-431-12}{(12.)} dieses Paragraphen und die Relation \Go{or-eq-417-7}{(7.)} in \Go{or-3-i411}{§ 2} zu einem Gleichungssystem zusammen, indem wir die zuletzt erhaltene Formel als die wichtigste voranstellen:
\[\EqKey{or-eq-431-A}\left\{\begin{aligned}\text{I.}\quad &\sum_{\alpha=1}^{4}\left\{(\alpha\varepsilon|\alpha\varepsilon 67)\frac{[\beta, \gamma, \delta]^2}{p_{\alpha 67}}\right\}=0,\\ \text{II.}\quad &\sum_{\alpha=1}^{4}\left\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 56}p_{\alpha 57}\right\}=0,\\ \text{III.}\quad &\frac{[67\varepsilon, 4, 5]^2}{[1, 2, 3]^2}=\frac{p_{167}p_{267}p_{367}}{p_{\varepsilon}p_{467}p_{567}},\\ \text{IV.}\quad &\sum_{\alpha=1}^{3}\left\{(\alpha\varepsilon|\alpha\varepsilon 67)\frac{[\beta, \gamma, 4][\beta, \gamma, 5]}{p_{\alpha 67}}\right\}=0,\\ \text{V.}\quad &p_{\varepsilon}[67\varepsilon, 2, 3][67\varepsilon, 4, 5]=(1\varepsilon|1\varepsilon 67)p_{167}[1, 2, 3][1, 4, 5].\end{aligned}\right.\tag{\(A\).}\]

\NFolio{SC88a}{331}\Head{\SecKey{3-i432}§ 5.}
Wir führen jetzt \(35\) Grössen
\[\Phi_{123},\quad \Phi_{124},\quad \Phi_{234},\quad \ldots\quad \Phi_{567}\]
ein durch die Gleichung
\[\frac{[1, 2, 3]^2}{p_{\varepsilon}p_{456}p_{457}p_{467}p_{567}}=\Phi_{123},\tag{1.}\]
welche bei jeder Vertauschung der Indices \(1\) bis \(7\) gelten soll. Dieser Definition zufolge können wir in der ersten Gleichung des Systems \Go{or-eq-431-A}{(\(A\).)}:
\[[\beta, \gamma, \delta]^2\text{ durch }p_{\varepsilon}p_{\alpha 56}p_{\alpha 57}p_{\alpha 67}p_{567}\Phi_{\beta\gamma\delta}\]
ersetzen. Indem wir in der Gleichung, welche so entsteht, noch \(5\) mit \(6\) und \(7\) vertauschen, erhalten wir das folgende System:
\[\left\{\begin{aligned}&\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 56}p_{\alpha 57}\Phi_{\beta\gamma\delta}\}=0,\\ &\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 75)p_{\alpha 67}p_{\alpha 65}\Phi_{\beta\gamma\delta}\}=0,\\ &\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 56)p_{\alpha 75}p_{\alpha 76}\Phi_{\beta\gamma\delta}\}=0.\end{aligned}\right.\tag{2.}\]
Dies sind drei homogene lineare Gleichungen zwischen den vier Grössen \(\Phi_{234}\), \(\Phi_{341}\), \(\Phi_{412}\), \(\Phi_{123}\); in jeder derselben ist die Summe der Coefficienten \(0\), wie aus der Formel (II.) desselben Systems hervorgeht. Es seien
\[a_1,\quad a_2,\quad a_3,\quad a_4;\quad b_1,\quad \ldots\quad b_4;\quad c_1,\quad \ldots\quad c_4\]
die Coefficienten dieser Gleichungen, und \(x_1\), \(x_2\), \(x_3\), \(x_4\) die vier Grössen \(\Phi_{234}\), \(\ldots\) \(\Phi_{123}\). Aus
\[\begin{aligned}a_1x_1+a_2x_2+a_3x_3+a_4x_4&=0,\\ a_1+a_2+a_3+a_4&=0\end{aligned}\]
folgt dann:
\[a_1(x_1-x_4)+a_2(x_2-x_4)+a_3(x_3-x_4)=0;\]
ebenso:
\[\begin{aligned}b_1(x_1-x_4)+b_2(x_2-x_4)+b_3(x_3-x_4)&=0,\\ c_1(x_1-x_4)+c_2(x_2-x_4)+c_3(x_3-x_4)&=0.\end{aligned}\]
Mithin ist
\[x_1=x_2=x_3=x_4,\tag{3.}\]
wenn nicht die Determinante
\NFolio{SC88a}{332}\[\begin{vmatrix}a_1&a_2&a_3\\ b_1&b_2&b_3\\ c_1&c_2&c_3\end{vmatrix}=D\tag{4.}\]
den Werth \(0\) hat. Die Annahme aber, dass eine solche Determinante verschwindet, ist wenigstens in dem Falle auszuschliessen, wo die Definition der \emph{Abel}schen Functionen auf einer Gleichung vierten Ranges beruht, welche neun wesentliche Constanten enthält. Um dies zu zeigen, nehmen wir mit dem Ausdruck \(D\) eine Umformung vor.

\(b_1\) und \(c_1\) enthalten den Factor \(p_{167}\); es ist also
\[D=a_1\begin{vmatrix}b_2&b_3\\ c_2&c_3\end{vmatrix}+p_{167}.G,\]
wo \(G\) eine ganze Function von Theta-Nullwerthen bedeutet. Ferner enthalten \(b_2\), \(c_2\) den gemeinsamen Factor \(p_{267}\), \(b_3\) und \(c_3\) enthalten \(p_{367}\), und es ist \(a_1=\pm p_{156}p_{157}\). Folglich ergiebt sich:
\[D=\pm p_{156}p_{157}p_{267}p_{367}\Delta+p_{167}G,\tag{5.}\]
wo
\[\Delta=\begin{vmatrix}(2\varepsilon|2\varepsilon 75)p_{256}&(3\varepsilon|3\varepsilon 75)p_{356}\\ (2\varepsilon|2\varepsilon 56)p_{257}&(3\varepsilon|3\varepsilon 56)p_{357}\end{vmatrix},\]
also:
\[\Delta=\pm(p_{256}p_{357}-(23|67)p_{356}p_{257})\tag{6.}\]
ist. --- Nun beruhte die Gleichung
\[(1\varepsilon|1\varepsilon 67)p_{156}p_{157}+\cdots+(4\varepsilon|4\varepsilon 67)p_{456}p_{457}=0\]
nur auf der Voraussetzung, dass die Functionen \(P_1\), \(P_2\), \(\ldots\) \(P_7\) eine Hauptreihe bilden; indem wir andere Grundfunctionen wählen, die denselben Bedingungen genügen:
\[P_{\alpha},\quad P_{\beta},\quad P_{\gamma},\quad P_{\delta},\quad P_{\varkappa},\quad P_{\lambda},\quad P_{\mu},\]
können alle \(64\) Functionen \(P\) auch durch die Combinationen dieser Indices bezeichnet werden; und es muss dann ebenfalls
\[\EqKey{or-eq-434-7}\left\{\begin{aligned}&(\alpha\varepsilon'|\alpha\varepsilon'\lambda\mu)p_{\alpha\varkappa\lambda}p_{\alpha\varkappa\mu}+(\beta\varepsilon'|\beta\varepsilon'\lambda\mu)p_{\beta\varkappa\lambda}p_{\beta\varkappa\mu}\\ &+(\gamma\varepsilon'|\gamma\varepsilon'\lambda\mu)p_{\gamma\varkappa\lambda}p_{\gamma\varkappa\mu}+(\delta\varepsilon'|\delta\varepsilon'\lambda\mu)p_{\delta\varkappa\lambda}p_{\delta\varkappa\mu}=0\end{aligned}\right.\tag{7.}\]
sein, wenn wir unter \(\varepsilon'\) die Combination der sieben Indices \(\alpha\) bis \(\mu\) verstehen.

Nun bekommen wir eine zweite solche Hauptreihe, wenn wir den \NFolio{SC88a}{333}Indices \(\alpha\) bis \(\mu\) folgende Werthe beilegen:
\[\EqKey{or-eq-435-8}\alpha=3,\quad \beta=2,\quad \gamma=46\varepsilon,\quad \delta=16\varepsilon,\quad \varkappa=56\varepsilon,\quad \lambda=23\varepsilon,\quad \mu=76\varepsilon.\tag{8.}\]
Dann wird
\[\EqKey{or-eq-435-9}\varepsilon'=1457\varepsilon=236.\tag{9.}\]
Alle diese Indices bezeichnen nämlich Functionen erster Art. Durch die Combination dreier aber erhält man immer entweder eine dreigliedrige Combination oder den Index \(\varepsilon\), also immer einen Index, der eine Function zweiter Art bezeichnet. Wir bekommen also wieder eine Hauptreihe. Somit muss unter den Annahmen \Go{or-eq-435-8}{(8.)} die Gleichung \Go{or-eq-434-7}{(7.)} bestehen. --- Nun folgt aus \Go{or-eq-435-8}{(8.)} und \Go{or-eq-435-9}{(9.)}:
\[\alpha\varepsilon'=26,\quad \alpha\varepsilon'\lambda\mu=37,\quad \alpha\varkappa\lambda=256,\quad \alpha\varkappa\mu=357;\]
folglich:
\[(\alpha\varepsilon'|\alpha\varepsilon'\lambda\mu)p_{\alpha\varkappa\lambda}p_{\alpha\varkappa\mu}=(26|37)p_{256}p_{357}.\]
Wenn wir in derselben Weise die übrigen Glieder der Gleichung \Go{or-eq-434-7}{(7.)} umformen, so ergiebt sich:
\[\EqKey{or-eq-435-10}\left\{\begin{aligned}&(26|37)p_{256}p_{357}+(36|27)p_{356}p_{267}\Sic{40}\\ &+(1567|1523)p_{167}p_{123}+(4567|4523)p_{467}p_{423}=0;\end{aligned}\right.\tag{10.}\]
oder:
\[\pm\Delta=p_{256}p_{357}-(23|67)p_{356}p_{267}\Sic{41}=\pm p_{167}p_{123}\pm p_{467}p_{423}.\]
Das eine Glied des Ausdrucks auf der rechten Seite, welches den Factor \(p_{167}\) enthält, können wir mit \(p_{167}G\) vereinigen und erhalten so:
\[D=\pm p_{234}p_{267}p_{367}p_{467}p_{156}p_{157}+\overline{G}.p_{167},\tag{11.}\]
wo \(\overline{G}\) ebenfalls eine ganze Function der Grössen \(p\) bedeutet.

Diese Darstellung zeigt nun zunächst, dass \(D\) nicht identisch Null ist. Denn andernfalls würde aus der Annahme, dass ein Factor von \(p_{167}\), also der Nullwerth \emph{eines} geraden Theta, verschwindet, folgen, dass mindestens noch eine zweite gerade Thetafunction gleichzeitig mit den Argumenten verschwindet.

Dies ist unrichtig in der allgemeinen Theorie; es ist nicht einmal richtig in der speciellen, der eine Gleichung vierten Ranges zu Grunde liegt. Denn Herr \emph{Weber} hat in der Abhandlung: „Ueber einige besondere Ausnahmefälle der \emph{Abel}schen Functionen“\Fn{Math. Annalen Bd. 13.} gezeigt, dass man über eine beliebige \NFolio{SC88a}{334}von den geraden Thetafunctionen die Voraussetzung machen darf, sie werde Null gleichzeitig mit den Argumenten, ohne dass hieraus das Verschwinden des Nullwerths einer zweiten folgt. Von den beiden Gleichungen zweiten und dritten Grades, welche zwischen den Ableitungen der Integrale erster Gattung bestehen, reducirt sich die erstere in diesem Falle auf die eines Kegels.

Es kann also weder in dem allgemeinen Falle, wo die Periodicitätsmoduln \(\tau\) als unabhängige Grössen aufgefasst werden, noch in dem speciellen, wo sie Functionen der neun wesentlichen Parameter einer Gleichung vierten Ranges sind, eine solche Determinante, wie wir sie mit \(D\) bezeichnet haben, verschwinden, und daraus folgt, dass die vier Grössen \(\Phi_{234}\), \(\ldots\) \(\Phi_{123}\) einander gleich sein müssen.

Da dies auch bei jeder Vertauschung der Indices gilt, so müssen die \(35\) Grössen \(\Phi_{\alpha\beta\gamma}\) sämmtlich denselben Werth haben, den wir jetzt mit \(\Phi\) bezeichnen.

\Head{\SecKey{3-s6}§ 6.}
Zu den Formeln des Systems \Go{or-eq-431-A}{(\(A\).)} tritt nun eine neue Fundamentalgleichung hinzu:
\[[1, 2, 3]^2=\Phi p_{\varepsilon}p_{456}p_{457}p_{467}p_{567}.\tag{1.}\]
Diese ersetzt die Gleichung I. des Systems. Auch die Gleichung III. kann durch Einführung dieses Ausdrucks in anderer Form geschrieben werden. Zugleich ändern wir die übrigen Gleichungen durch eine neue Bezeichnung der Determinanten. Wir machen den Ausdruck \([1, 2, 3]\) symmetrisch in Bezug auf die Indices \(1\), \(2\), \(3\), indem wir ihn mit den drei alternirenden Zeichen
\[(1\varepsilon|2\varepsilon),\quad (1\varepsilon|3\varepsilon),\quad (2\varepsilon|3\varepsilon)\]
multipliciren. Mit diesem Vorzeichen genommen möge die Determinante als \(F_{123}\) bezeichnet werden:
\[F_{123}=(1\varepsilon|2\varepsilon)(1\varepsilon|3\varepsilon)(2\varepsilon|3\varepsilon)[1, 2, 3].\tag{2.}\]
In ähnlicher Weise setzen wir
\[[67\varepsilon, 4, 5]=(4\varepsilon|5\varepsilon)[67\varepsilon; 45].\tag{3.}\]
Dann erhalten wir folgendes abgeänderte System:
\NFolio{SC88a}{335}\[\EqKey{or-eq-441-B}\left\{\begin{aligned}\text{I.}\quad &F_{123}^{2}=\Phi p_{\varepsilon}p_{456}p_{457}p_{467}p_{567},\\ \text{II.}\quad &[67\varepsilon,\Sic{42} 45]^2=\Phi p_{167}p_{267}p_{367}p_{456}p_{457},\\ \text{III.}\quad &p_{\varepsilon}[67\varepsilon; 23][67\varepsilon; 45]=p_{167}F_{123}F_{145},\\ \text{IV.}\quad &\sum_{\alpha=1}^{3}\left\{(\alpha\varepsilon|\beta\gamma)\frac{F_{\beta\gamma 4}F_{\beta\gamma 5}}{p_{\alpha 67}}\right\}=0,\\ \text{V.}\quad &\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 56}p_{\alpha 57}\}=0.\end{aligned}\right.\tag{\(B\).}\]
Wenn man vom Vorzeichen absieht, ist die Gleichung III. schon eine Folge von I. und II.

Die Gleichungen III. und IV. haben andere Vorzeichen erhalten, als die ursprünglichen V. und IV. in dem System \Go{or-eq-431-A}{(\(A\).)}. Dass sie richtig sind, ist leicht zu erkennen. --- Zunächst ist in der Gleichung III.:
\[F_{123}F_{145}=(1\varepsilon|2345)(2\varepsilon|3\varepsilon)(4\varepsilon|5\varepsilon)[1, 2, 3][1, 4, 5],\]
\(2345\) aber gleich \(1\varepsilon 67\).

Ferner in Gleichung IV.:
\[\begin{aligned}F_{\beta\gamma 4}F_{\beta\gamma 5}&=(\beta\gamma|45)[\beta, \gamma, 4][\beta, \gamma, 5],\\ (\beta\gamma|45)&=(\alpha\varepsilon|45)(\alpha\beta\gamma\varepsilon|45),\end{aligned}\]
also:
\[\begin{aligned}(\alpha\varepsilon|\beta\gamma)(\beta\gamma|45)&=(\alpha\beta\gamma\varepsilon|45)(\alpha\varepsilon|\beta\gamma 45)\\ &=(\alpha\beta\gamma\varepsilon|45)(\alpha\varepsilon|\alpha\varepsilon 67);\end{aligned}\]
und da \((\alpha\beta\gamma\varepsilon|45)\) als gemeinsamer Factor fortgelassen werden kann, so stimmen beide Formeln überein.

Es tritt bei dieser Zusammenstellung schon die vollständige Uebereinstimmung mit der Theorie der \emph{Abel}schen Functionen von drei Argumenten hervor; alle Gleichungen des Systems \Go{or-eq-441-B}{(\(B\).)} gelten auch dann, wenn man unter \(p_m\) das Quadrat des Nullwerths einer geraden Thetafunction von drei Argumenten, unter \(A_m\), \(B_m\), \(C_m\) die Coefficienten des ersten Gliedes in der Entwickelung einer der \(28\) ungeraden nach homogenen Functionen der Veränderlichen versteht. Es ist deshalb natürlich, dass auch die Folgerungen, welche wir in diesem Paragraphen aus dem System \Go{or-eq-441-B}{(\(B\).)} ziehen, bekannten Sätzen genau entsprechen.

Zunächst sind durch I. und II. die Coefficienten der Gleichungen, welche zwischen den Wurzelfunctionen zweiten Grades
\[w_1=\Phi_1(x)\Phi_{1K}(x),\quad \ldots\quad w_{67\varepsilon}=\Phi_{67\varepsilon}(x)\Phi_{67\varepsilon K}(x)\] \NFolio{SC88a}{336}bestehen, abgesehen vom Vorzeichen, bestimmt. Nach der Definition der Ausdrücke \([m, n, r]\) ist
\[\sum_{\alpha=1}^{4}\{\pm[\beta, \gamma, \delta]w_{\alpha}\}=0\]
oder:
\[\sum_{\alpha=1}^{4}\{\pm F_{\beta\gamma\delta}w_{\alpha}\}=0\]
und ebenso:
\[F_{123}w_{67\varepsilon}=\sum_{\alpha=1}^{3}\{\pm[67\Sic{43}; \beta\gamma]w_{\alpha}\}.\]

Wenn man für die Determinanten-Ausdrücke ihre Werthe einsetzt, so erhält man:
\[\sum_{\alpha=1}^{4}\{\pm\sqrt{p_{\alpha 56}p_{\alpha 57}p_{\alpha 67}}w_{\alpha}\}=0\tag{4.}\]
und
\[\sqrt{p_{\varepsilon}p_{456}p_{457}}w_{67\varepsilon}=\sum_{\alpha=1}^{3}\{\pm\sqrt{p_{\alpha 67}p_{\beta\gamma 6}p_{\beta\gamma 7}}w_{\alpha}\}.\tag{5.}\]

Man kann die Grössen \(p_{\alpha\beta\gamma}\) und demnach auch die Coefficienten dieser letzten Gleichung ersetzen durch Ausdrücke, welche rational aus den sieben Werthsystemen \(A_{\alpha}\), \(B_{\alpha}\), \(C_{\alpha}\) \((\alpha=1, 2, \ldots 7)\) gebildet sind. Die Formel I. in \Go{or-eq-441-B}{(\(B\).)} definirt ein System von \(35\) Gleichungen, mit dessen Hülfe man die \(35\) Grössen \(p_{\alpha\beta\gamma}\) bestimmen kann. Es besteht folgende Umkehrung dieser Formel:

Bezeichnet man mit \(\Pi\) das Product aller \(35\) Grössen \(p_{\alpha\beta\gamma}\), mit \(\Pi_{\varkappa}\) dagegen das Product derjenigen \(15\) Grössen \(p_m=p_{\varkappa\alpha\beta}\), bei denen die Combination \(m\) das Element \(\varkappa\) enthält, so ist:
\[p_{123}^{2}=\frac{\Pi}{\Phi^3p_{\varepsilon}^{3}}\frac{F_{456}^{2}F_{457}^{2}F_{467}^{2}F_{567}^{2}}{\Pi_1\Pi_2\Pi_3F_{123}^{2}}\cdot\tag{6.}\]
Man hat, um diese Gleichung zu beweisen, nur für die fünf Grössen \(F^2\) ihre durch I. gegebenen Werthe einzusetzen.

Hieraus ergiebt sich:
\[\EqKey{or-eq-449-7}p_{123}=R\cdot\frac{F_{456}F_{457}F_{467}F_{567}}{\sqrt{\Pi_1\Pi_2\Pi_3}F_{123}},\tag{7.}\]
wo \(R\) einen von den Indices unabhängigen Factor bedeutet, dessen Vorzeichen beliebig gewählt werden kann; das Vorzeichen von \(\sqrt{\Pi_1\Pi_2\Pi_3}\) dagegen ist durch diese Formel bestimmt.

\NFolio{SC88a}{337}In der Gleichung (IV.) des Systems können wir jetzt \(p_{\alpha 67}\) durch
\[R\frac{F_{\beta\gamma 4}F_{\beta\gamma 5}F_{\beta 45}F_{\gamma 45}}{\sqrt{\Pi_{\alpha}\Pi_6\Pi_7}F_{\alpha 67}}\]
ersetzen; dadurch geht sie über in:
\[\sum_{\alpha=1}^{3}\{(\alpha\varepsilon|\beta\gamma)\sqrt{\Pi_{\alpha}\Pi_6\Pi_7}F_{\alpha 67}F_{\alpha 45}\}=0.\tag{8.}\]
Offenbar muss die Gleichung, welche wir aus dieser durch Vertauschung von \(45\) mit \(67\) erhalten, mit ihr geradezu identisch sein, d. h. die Vorzeichen der Wurzelausdrücke müssen so beschaffen sein, dass immer:
\[\frac{\sqrt{\Pi_1\Pi_6\Pi_7}}{\sqrt{\Pi_2\Pi_6\Pi_7}}=\frac{\sqrt{\Pi_1\Pi_4\Pi_5}}{\sqrt{\Pi_2\Pi_4\Pi_5}}\]
ist. Dies sagt aber nichts anderes aus, als dass es möglich sein muss, \(\sqrt{\Pi_1}\), \(\sqrt{\Pi_2}\), \(\ldots\) \(\sqrt{\Pi_7}\) mit solchem Zeichen zu wählen, dass allgemein:
\[\sqrt{\Pi_{\alpha}\Pi_{\beta}\Pi_{\gamma}}=\sqrt{\Pi_{\alpha}}\sqrt{\Pi_{\beta}}\sqrt{\Pi_{\gamma}}\tag{9.}\]
ist. Demnach wird:
\[\EqKey{or-eq-450-10}\sum_{\alpha=1}^{3}\{(\alpha\varepsilon|\beta\gamma)\sqrt{\Pi_{\alpha}}F_{\alpha 45}F_{\alpha 67}\}=0.\tag{10.}\]
Wenn wir hier \(4\) mit \(6\) vertauschen, so bekommen wir eine zweite Gleichung, die mit der ersten zusammen das Verhältniss von \(\sqrt{\Pi_1}\) zu \(\sqrt{\Pi_2}\) rational durch die Grössen \(A_{\alpha}B_{\alpha}C_{\alpha}\) bestimmt. Wir können setzen:
\[(\alpha\varepsilon|\gamma\varepsilon)(4\varepsilon|6\varepsilon)(5\varepsilon|7\varepsilon)\{F_{\alpha 45}F_{\alpha 67}F_{\gamma 65}F_{\gamma 47}-F_{\gamma 45}F_{\gamma 67}F_{\alpha 65}F_{\alpha 47}\}=G_{\beta}.\tag{11.}\]
\(G_{\beta}\) ist dann die quadratische Determinante, deren Verschwinden ausdrückt, dass die von \(A_{\beta}B_{\beta}C_{\beta}\) verschiedenen Punkte der Reihe \(A_1B_1C_1\ldots A_7B_7C_7\) auf einem Kegelschnitt liegen; mit einem solchen Product alternirender Zeichen multiplicirt, dass sie symmetrisch wird in Bezug auf alle sechs von \(\beta\) verschiedenen Indices und deshalb durch \(\beta\) allein bezeichnet werden kann.

Aus \Go{or-eq-450-10}{(10.)} folgt dann:
\[\sqrt{\Pi_1}G_2-\sqrt{\Pi_2}G_1=0\]
oder:
\[\sqrt{\Pi_1}=cG_1,\tag{12.}\]
wo wieder \(c\) einen von den Indices unabhängigen Factor bedeutet.

Den Ausdruck auf der rechten Seite der Gleichung \Go{or-eq-449-7}{(7.)} können wir jetzt durch den rationalen ersetzen:
\NFolio{SC88a}{338}\[\frac{R}{c^3}\frac{F_{456}F_{457}F_{467}F_{567}}{G_1G_2G_3F_{123}};\]
daher, wenn wir
\[\frac{R}{c^3}=p_{\varepsilon}G_1G_2G_3G_4G_5G_6G_7.s\]
setzen:
\[\frac{p_{123}}{p_{\varepsilon}}=\frac{sG_4G_5G_6G_7F_{456}F_{457}F_{467}F_{567}}{F_{123}}\cdot\tag{13.}\]
Demnach ist auch
\[\frac{p_{167}}{p_{\varepsilon}}=s\cdot\frac{G_2G_3F_{234}F_{235}G_4G_5F_{452}F_{453}}{F_{167}},\]
und man kann deshalb der Gleichung (III.) im System \Go{or-eq-441-B}{(\(B\).)} folgende Gestalt geben:
\[\left\{\begin{aligned}&\frac{(67\varepsilon; 23)}{G_2G_3F_{231}F_{234}F_{235}F_{267}F_{367}}\Sic{44}\cdot\frac{(67\varepsilon; 45)}{G_4G_5F_{451}F_{452}F_{453}F_{467}F_{567}}\Sic{45}\\ &\quad=\frac{s}{F_{167}F_{267}F_{367}F_{467}F_{567}}=\frac{s}{F_{67}},\end{aligned}\right.\tag{14.}\]
wo zur Abkürzung mit \(F_{67}\) das Product der fünf Factoren \(F_{\alpha 67}\) bezeichnet ist.

Bei dieser Form der Gleichung lässt sich unmittelbar erkennen, dass die beiden Factoren, aus denen der Ausdruck auf der linken Seite sich zusammensetzt, Werthe besitzen müssen, welche von der Vertauschung der Indices \(1\), \(2\), \(3\), \(4\), \(5\) unabhängig sind; die beiden Factoren müssen deshalb auch einander gleich sein. Daher ist
\[[67\varepsilon; 23]=\sqrt{\frac{s}{F_{67}}}G_2G_3F_{231}F_{234}F_{235}F_{267}F_{367}.\tag{15.}\]
Es ist aber identisch:
\[F_{123}w_{67\varepsilon}=\sum_{\alpha=1}^{3}\{(\alpha\varepsilon|\beta\gamma)[67\varepsilon; \beta\gamma]w_{\alpha}\},\]
folglich:
\[w_{67\varepsilon}=\sqrt{\frac{s}{F_{67}}}\sum_{\alpha=1}^{3}\{(\alpha\varepsilon|\beta\gamma)G_{\beta}G_{\gamma}F_{\beta\gamma 4}F_{\beta\gamma 5}F_{\beta 67}F_{\gamma 67}w_{\alpha}\}.\tag{16.}\]
Dies stimmt überein mit der Darstellung der \(28\) Doppeltangenten einer Curve vierter Ordnung durch \(7\) unter ihnen, welche einer Hauptreihe entsprechen. Die letzte Formel bringt also den Satz zur Evidenz:

Es existirt eine ebene Curve vierter Ordnung, deren \(28\) Doppeltangenten durch die Gleichungen \(w_m=0\) gegeben sind.

\NFolio{SC88a}{339}\Head{\SecKey{3-s7}§ 7.}
In \Go{or-3-i432}{§ 5} hatten wir zwei Annahmen aufgestellt, von denen wir die zweite ausschlossen. Aber auch die erste führt zu einer Gleichung oder vielmehr zu einem System von Gleichungen zwischen den Nullwerthen der geraden Thetafunctionen, das wir aufstellen und ausführlich untersuchen wollen. Wir werden sehen, dass dieses System von Gleichungen zwar nicht für willkürliche Werthe der Periodicitätsmoduln \(\tau_{11}\) etc. erfüllt ist, aber auch nur eine einzige Beziehung zwischen ihnen darstellt.

Wir gehen aus von der identischen Determinantenrelation:
\[[2, 3, 5][1, 4, 5]+[3, 1, 5][2, 4, 5]+[1, 2, 5][3, 4, 5]=0,\]
der wir die Form geben:
\[\EqKey{or-eq-457-1}\sum\{\pm F_{\alpha\delta 5}F_{\beta\gamma 5}\}=0,\tag{1.}\]
indem wir die Vorzeichen unberücksichtigt lassen. Die einzelnen Glieder entsprechen den drei möglichen Zerlegungen von \(\alpha\beta\gamma\delta=1234\) in \((12, 34)\), \((13, 24)\), \((23, 14)\). Der Gleichung (I.) im System \Go{or-eq-441-B}{(\(B\).)} zufolge ist:
\[\begin{aligned}F_{\alpha\delta 5}&=\sqrt{\Phi p_{\varepsilon}p_{\beta 67}p_{\gamma 67}p_{\beta\gamma 6}p_{\beta\gamma 7}},\\ F_{\beta\gamma 5}&=\sqrt{\Phi p_{\varepsilon}p_{\alpha 67}p_{\delta 67}p_{\alpha\delta 6}p_{\alpha\delta 7}}.\end{aligned}\]
Folglich erhält man aus \Go{or-eq-457-1}{(1.)}, indem man
\[\Phi p_{\varepsilon}\sqrt{p_{\alpha 67}p_{\beta 67}p_{\gamma 67}p_{\delta 67}}\]
als gemeinsamen Factor fortlässt:
\[\EqKey{or-eq-457-2}\sum\{\pm\sqrt{p_{\alpha\delta 6}p_{\alpha\delta 7}p_{\beta\gamma 6}p_{\beta\gamma 7}}\}=0.\tag{2.}\]
Wir wollen dies auffassen als eine Gleichung zwischen den Nullwerthen der geraden \(\Theta\), indem wir für diese eine Hauptreihe von neun Functionen aufstellen. Natürlich kann die Gleichung selbst hierdurch nicht vereinfacht werden, da ja jedes \(p\) jetzt durch ein Product zweier Factoren zu ersetzen ist. --- Die Functionen der Hauptreihe bezeichnen wir auch wieder durch die ersten ganzen Zahlen:
\[\Theta_1,\quad \Theta_2,\quad \Theta_3,\quad \ldots\quad \Theta_9\]
und setzen
\[K=89;\]
natürlich ist diese Bezeichnung nicht mit der bisherigen in Uebereinstimmung; aber wir werden sofort die geringe Abänderung erkennen, welche mit den \NFolio{SC88a}{340}bisher aufgestellten Formeln vorgenommen werden muss, damit sie auch bei der neuen Bezeichnungsweise gelten.

Hier sind die durch einen, fünf und neun Indices bezeichneten Functionen gerade, die durch drei und sieben Indices bezeichneten ungerade. Wenn wir aber für die Combination aller neun Indices wieder ein besonderes Zeichen \(\varkappa\) einführen, so sind
\[\Theta_{\varkappa},\quad \Theta_{\alpha}\text{ und }\Theta_{\alpha\beta\gamma\delta\varepsilon}\]
die geraden,
\[\Theta_{\alpha\beta\varkappa}\text{ und }\Theta_{\alpha\beta\gamma}\]
die ungeraden Functionen; wobei \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) irgend welche verschiedene unter den Zahlen \(1\) bis \(9\) bedeuten. Es sind daher
\[\begin{aligned}&\Theta_{\alpha 8\varkappa}\Theta_{\alpha 9\varkappa}\quad (\alpha=1, 2, \ldots 7),\\ &\Theta_{\alpha\beta 8}\Theta_{\alpha\beta 9}\quad (\alpha, \beta=1, \ldots 7, \alpha\gtrless\beta)\end{aligned}\]
die \(28\) Producte ungerader Functionen, welche zur Periode \(K=89\) gehören, und zwar bilden die ersten sieben eine Hauptreihe, da die Functionen \(\Theta_{\alpha 8\varkappa}\) zu je dreien azygetisch sind. Die bisher aufgestellten Formeln müssen deshalb gelten auch bei dieser Bezeichnung, der eine Hauptreihe von neun Thetafunctionen zu Grunde liegt, wenn die Indices
\[1,\quad 2,\quad 3,\quad \ldots\quad 7\]
ersetzt werden durch
\[18\varkappa,\quad 28\varkappa,\quad 38\varkappa,\quad \ldots\quad 78\varkappa,\]
und \(K=89\) angenommen wird. An Stelle von \(p_{\alpha\beta\gamma}\) erhalten wir dann \(p_{\alpha\beta\gamma 8\varkappa}\) oder, wenn der Nullwerth eines geraden \(\Theta_m\) mit \(c_m\) bezeichnet wird:
\[c_{\alpha\beta\gamma 8\varkappa}c_{\alpha\beta\gamma 9\varkappa};\]
die Gleichung \Go{or-eq-457-2}{(2.)} geht dadurch über in folgende:
\[\EqKey{or-eq-458-3}\sum\{\pm\sqrt{c_{\alpha\delta 68\varkappa}c_{\alpha\delta 69\varkappa}c_{\alpha\delta 78\varkappa}c_{\alpha\delta 79\varkappa}c_{\beta\gamma 68\varkappa}c_{\beta\gamma 69\varkappa}c_{\beta\gamma 78\varkappa}c_{\beta\gamma 79\varkappa}}\}=0.\tag{3.}\]
Zu bemerken ist hierbei, dass \(c_{\alpha\delta 68\varkappa}\) identisch ist mit \(c_{\beta\gamma 579}\), etc.; eine geringfügige Vereinfachung könnte übrigens dadurch herbeigeführt werden, dass man überall den Index \(\varkappa\) fortlässt; dies würde keine Zweideutigkeit verursachen.

Die Gleichung \Go{or-eq-458-3}{(3.)} muss bestehen bei jeder Vertauschung der Indices \(1\) bis \(9\), und noch mehr: bei jeder Wahl der Hauptreihe, solange die Voraussetzungen gelten, die der bisherigen Untersuchung zu Grunde \NFolio{SC88a}{341}liegen. Man kann durch eine veränderte Wahl der Functionen, welche die Hauptreihe bilden, analoge Formeln erhalten, in denen auch die Grössen \(c_1\), \(c_2\), \(\ldots\) \(c_9\) und \(c_{\varkappa}\) auftreten. Da aber unsere Voraussetzung nur eine einzige Bedingung zwischen den wesentlichen Constanten \(\tau\) herbeiführen darf, so müssen aus einer einzigen Gleichung dieses Systems alle übrigen hervorgehen, wenn man diejenigen Relationen zu Hülfe nimmt, welche bei willkürlichen Werthen der \(\tau\) bestehen und aus den allgemeinen Eigenschaften der Thetafunctionen entspringen. Dies ist ein Satz, den wir auch direct beweisen wollen.

\Head{\SecKey{3-s8}§ 8.}
Wenn wir den Index einer der Grössen, die unter dem Wurzelzeichen in der Gleichung \Go{or-eq-458-3}{(3.)} vorkommen, gleich \(a\) setzen, z. B. \(\alpha\delta 68\varkappa=a\), und diesen mit den sieben übrigen combiniren, so erhalten wir die Periodenindices:
\[89,\quad 67,\quad 6789,\quad 1234,\quad 123489,\quad 123467,\quad 12346789.\]
Fügen wir die Periode \(0\) hinzu, so haben wir eine Periodengruppe dritter Stufe:
\[\{89, 67, 1234\}.\]
Diese Periodengruppe ist syzygetisch, da \(\Theta_a\), \(\Theta_{aK}\), \(\Theta_{aL}\), \(\Theta_{aKL}\) gerade Functionen sind, wenn \(K\), \(L\) zwei von den drei Perioden bedeuten. Es giebt aber überhaupt nach dem \emph{Frobenius}schen Satz nur drei Functionen dritter Stufe, die zu einer bestimmten solchen Periodengruppe gehören und die aus lauter geraden Factoren bestehen, also auch nur drei Constanten, die wir als \(r_1\), \(r_2\), \(r_3\) bezeichnen wollen. Diese drei Constanten müssen demnach identisch sein mit den drei Producten, deren Wurzeln in Gleichung \Go{or-eq-458-3}{(3.)} vorkommen. Wir werden deshalb den zu beweisenden Satz in dieser Form aussprechen können:

Zu jeder syzygetischen Periodengruppe dritter Stufe gehören drei Constanten \(r_1\), \(r_2\), \(r_3\); wenn für eine bestimmte Gruppe die Gleichung besteht
\[\sqrt{r_1}\pm\sqrt{r_2}\pm\sqrt{r_3}=0,\]
so besteht eine ebensolche Gleichung für jede derartige Gruppe.

Wir können aber jetzt den Satz so aufstellen, dass er für die allgemeine Theorie gilt:

\NFolio{SC88a}{342}\emph{Zwischen den drei Constanten dritter Stufe, die einer bestimmten \Sp{Göpel}schen oder syzygetischen Periodengruppe entsprechen, besteht die Gleichung:}
\[r_1^2+r_2^2+r_3^2-2r_1r_2-2r_1r_3-2r_2r_3=J,\]
\emph{wo \(J\) eine Grösse bedeutet, die für alle diese Periodengruppen denselben Werth hat, also unabhängig ist von der Gruppirung der Perioden.}

Dies lässt sich ohne Mühe beweisen, wenn man vorher die Beziehungen zwischen den zehn Constanten der zweiten Stufe, die einer bestimmten syzygetischen Periodengruppe \(\{K, L\}\) entsprechen, in ihrer allgemeinen Form dargestellt hat.

Es giebt im Ganzen \(16\) Functionen mit der Gruppe \(\{K, L\}\) als Basis. Wenn wir eine Hauptreihe aufstellen und die Functionen dieser Reihe durch die Indices \(1\), \(2\), \(\ldots\) \(5\) bezeichnen, so ist dadurch die Bezeichnung der übrigen von selbst festgesetzt; \(Q_{123}\), \(Q_{124}\), \(\ldots\) \(Q_{345}\) sind die zehn Functionen der zweiten Art, \(q_{123}\), \(\ldots\) \(q_{345}\) also die zehn zur Gruppe gehörigen Constanten, während die Functionen der Hauptreihe: \(Q_1\), \(Q_2\), \(\ldots\) \(Q_5\) und ausserdem \(Q_{12345}\) von der ersten Art sind.

Für die Aufstellung der Beziehungen zwischen diesen Grössen hatten wir am Schluss von \Go{or-3-s3}{§ 3} des ersten Abschnittes ein Vorzeichen
\[(M)=(M, MK, ML)=(ML|M)\]
eingeführt, von dem wir jetzt Gebrauch machen.

\Head{\SecKey{3-s9}§ 9.}
\Sp{Satz.} Zwischen den zehn Constanten zweiter Stufe, die zu einer bestimmten Periodengruppe \(\{K, L\}\) gehören, bestehen fünf unabhängige Gleichungen:
\[\EqKey{or-eq-469-1}(2345)q_{234}+(3415)q_{341}+(4125)q_{412}+(1235)q_{123}=0,\quad\text{ etc.}\tag{1.}\]
Der Bezeichnung liegt die Annahme einer Hauptreihe \(Q_1\), \(Q_2\), \(\ldots\) \(Q_5\) zu Grunde; \((2345)\) ist das erwähnte Vorzeichen.

Die zehn Grössen \(q\) sind Producte der Nullwerthe von je vier Thetafunctionen
\[q_a=c_ac_{aK}c_{aL}c_{aKL};\]
die Gleichungen selbst sind bekannt, nur wegen der Form, in der das Gleichungssystem aufgestellt ist, ist ein Beweis nothwendig.

\NFolio{SC88a}{343}Wir hatten eine solche Gleichung in \Go{or-3-i411}{§ 2} als quadratische Relation zwischen den Grössen \(p\) der ersten Stufe aufgestellt. Diese vertritt zugleich alle analog gebildeten. Wir haben nur Folgendes zu beweisen:

Wenn \(L\) eine zu \(K\) syzygetische Periode ist, so lässt sich die Hauptreihe der sieben Functionen erster Stufe
\[P_1,\quad P_2,\quad \ldots\quad P_7\]
immer so wählen, dass \(P_6\) durch die Periode \(L\) in \(P_7\) übergeführt wird, und demnach \(L\) als \(67\) bezeichnet werden kann.

Dies lässt sich aber so zeigen. Wir wissen, dass \(16\) Functionen
\[\Theta_a\Theta_{aK}\Theta_{aL}\Theta_{aKL}\]
existiren, welche Producte gleichartiger \(\Theta\) sind. Dann sind auch
\[\Theta_a\Theta_{aK}=P_a,\quad \Theta_{aL}\Theta_{aKL}=P_{aL}\]
Functionen erster Stufe, die aus gleichartigen Factoren bestehen. Wenn wir nun irgend eine Hauptreihe der \(P\) zu Grunde legen, so müssen beide zu den \(64\) Functionen
\[P_{\alpha},\quad P_{\alpha\beta\varepsilon},\quad P_{\alpha\beta\gamma}\text{ und }P_{\varepsilon}\quad (\alpha, \beta, \gamma=1, 2, \ldots 7)\]
gehören. Es muss also der Index \(L\) durch Combination der Indices zweier solcher Functionen hervorgehen. Das heisst: \(L\) (oder, was auf dasselbe hinauskommt, \(LK\)) muss sich als Combination gerader Ordnung der Indices \(1\), \(2\), \(\ldots\) \(7\) darstellen lassen.

Ist diese Combination von der zweiten Ordnung: \(L=\alpha\beta\), so können wir durch einfache Umstellung der Functionen \(P_1\), \(\ldots\) \(P_7\) bewirken, dass \(L=67\) wird.

Ist \(L\) von der vierten Ordnung: \(L=\alpha\beta\gamma\delta\), und sind \(\varkappa\), \(\lambda\), \(\mu\) die drei von \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) verschiedenen Zahlen der Reihe \(1\) bis \(7\), so stellen wir die folgende Reihe auf:
\[P_{\alpha\mu\varepsilon},\quad P_{\beta\mu\varepsilon},\quad P_{\gamma\mu\varepsilon},\quad P_{\delta\varkappa\varepsilon},\quad P_{\delta},\quad P_{\varkappa},\quad P_{\lambda\mu\varepsilon}.\]
Dies ist ebenfalls eine Hauptreihe, da durch die Combination dreier Indices immer ein dreigliedriger oder der Index \(\varepsilon\) hervorgeht. Hier geht die letzte Function aus der vorletzten hervor durch Vermehrung der Argumente um die halbe Periode \(\varkappa\lambda\mu\varepsilon=\alpha\beta\gamma\delta=L\).

Ist endlich \(L\) eine Combination von sechs Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\lambda\), \(\mu\) der Reihe \(1\) bis \(7\), \(\varkappa\) die siebente, so können wir
\[P_{\alpha\mu\varepsilon},\quad P_{\beta\mu\varepsilon},\quad P_{\gamma\mu\varepsilon},\quad P_{\lambda\mu\varepsilon},\quad P_{\varkappa},\quad P_{\delta},\quad P_{\delta\varkappa\varepsilon}\]
als Hauptreihe wählen; dann wird ebenfalls dasselbe erreicht wie vorhin.

\NFolio{SC88a}{344}Es ist also keine Beschränkung der Periode \(L\), sondern nur eine Voraussetzung über die Wahl der Hauptreihe \(P_1\), \(\ldots\) \(P_7\), wenn wir \(L=67\) setzen.

Nun ist nach Gleichung V. des Systems \Go{or-eq-441-B}{(\(B\).)}, welche in \Go{or-3-i411}{§ 2} aus den allgemeinen Eigenschaften der Thetafunctionen bewiesen wurde:
\[\EqKey{or-eq-478-2}\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 56}p_{\alpha 57}\}=0.\tag{2.}\]
Da \(L=67\) ist, so ist
\[p_{\alpha 56}p_{\alpha 57}=p_{\alpha 57}p_{\alpha 57L}=q_{\alpha 57};\]
ferner:
\[(\alpha\varepsilon|\alpha\varepsilon 67)=(\alpha\varepsilon|\alpha\varepsilon L)=(\alpha\varepsilon L)=(\alpha\varepsilon 67).\]
Somit geht die Gleichung \Go{or-eq-478-2}{(2.)} über in folgende:
\[\sum_{\alpha=1}^{4}\{(\alpha\varepsilon 67)q_{\alpha 57}\}=0,\tag{3.}\]
oder, da \((1\varepsilon 67)=(2345)\) ist, etc.
\[\EqKey{or-eq-478-4}(2345)q_{157}+(3415)q_{257}+(4125)q_{357}+(1235)q_{457}=0.\tag{4.}\]
Bei dieser Bezeichnung ist aber nicht eine Hauptreihe der \(Q\), sondern eine solche der \(P\) zu Grunde gelegt. Dies lässt sich leicht ändern. Offenbar sind
\[P_6P_7,\quad P_{16\varepsilon}P_{17\varepsilon},\quad P_{26\varepsilon}P_{27\varepsilon},\quad \ldots\quad P_{56\varepsilon}P_{57\varepsilon}\]
oder:
\[Q_6,\quad Q_{16\varepsilon},\quad Q_{26\varepsilon},\quad \ldots\quad Q_{56\varepsilon}\]
die sechs von den \(16\) Functionen \(Q\), welche aus ungeraden Factoren bestehen. Es bilden also:
\[Q_{16\varepsilon},\quad Q_{26\varepsilon},\quad \ldots\quad Q_{56\varepsilon}\]
eine Hauptreihe für die Functionen \(Q\). Setzen wir nun:
\[16\varepsilon=a,\quad 26\varepsilon=b,\quad 36\varepsilon=c,\quad 46\varepsilon=d,\quad 56\varepsilon=e,\]
so sind:
\[Q_a,\quad Q_b,\quad Q_c,\quad Q_d,\quad Q_e\]
die Functionen der Hauptreihe, und gleichzeitig ist
\[\begin{gathered}bcd=2346\varepsilon=157,\\ cda=257,\quad dab=357,\quad abc=457;\end{gathered}\]
endlich
\[2345=bcde,\quad 3415=cdae\quad\text{ etc.}\] \NFolio{SC88a}{345}Folglich geht die Gleichung \Go{or-eq-478-4}{(4.)} über in:
\[(bcde)q_{bcd}+(cdae)q_{cda}+\cdots+(abce)q_{abc}=0;\]
und wenn wir jetzt an Stelle von \(a\), \(b\), \(c\), \(d\), \(e\) wieder die Zahlen \(1\), \(2\), \(3\), \(4\), \(5\) einführen, so erhalten wir die zu beweisende Gleichung. Da man die Indices \(1\) bis \(5\) vertauschen kann, so repräsentirt sie ein System von fünf Gleichungen.

Diesen lässt sich eine noch einfachere Form geben. Wir setzen
\[12345=\lambda.\]
Dann wird
\[\begin{gathered}(2345)=(1\lambda)\quad\text{ etc.,}\\ q_{234}=q_{15\lambda}.\end{gathered}\]
Die Gleichung \Go{or-eq-469-1}{(1.)} geht also über in:
\[(1\lambda)q_{15\lambda}+(2\lambda)q_{25\lambda}+(3\lambda)q_{35\lambda}+(4\lambda)q_{45\lambda}=0.\]
Wenn wir nun zur Abkürzung setzen:
\[(\alpha\lambda)(\beta\lambda)q_{\alpha\beta\lambda}=k_{\alpha\beta}\quad \left(\begin{gathered}\alpha, \beta=1, 2, \ldots 5\\ \alpha\gtrless\beta\end{gathered}\right),\tag{5.}\]
so bekommen wir zwischen den zehn Grössen \(k\), welche das System der zehn Constanten zweiter Stufe vertreten können, die Gleichungen:
\[\EqKey{or-eq-479-6}\left\{\begin{aligned}k_{21}+k_{31}+k_{41}+k_{51}&=0,\\ k_{12}+k_{32}+k_{42}+k_{52}&=0,\\ k_{13}+k_{23}+k_{43}+k_{53}&=0,\\ k_{14}+k_{24}+k_{34}+k_{54}&=0,\\ k_{15}+k_{25}+k_{35}+k_{45}&=0.\end{aligned}\right.\tag{6.}\]
Hierbei ist zu bemerken, dass \(k_{\alpha\beta}=k_{\beta\alpha}\) ist. --- Man bekommt noch ein zweites System ähnlicher Art:
\[k_{12}+k_{23}+k_{31}=k_{45}\quad\text{ etc.,}\tag{7.}\]
wenn man drei dieser Gleichungen addirt und die beiden übrigen subtrahirt.

\Head{\SecKey{3-s10}§ 10.}
Wir gehen jetzt zum Beweise des Hauptsatzes über. Jedenfalls ist der Werth des Ausdruckes
\[F(r_1, r_2, r_3)=r_1^2+r_2^2+r_3^2-2r_1r_2-2r_1r_3-2r_2r_3,\tag{1.}\]
in welchem \(r_1\), \(r_2\), \(r_3\) drei zusammengehörige Constanten dritter Stufe bedeuten, durch die Angabe der drei syzygetischen Perioden \(K\), \(L\), \(M\), welche die zugehörige Gruppe repräsentiren, völlig bestimmt, da ja zu jeder solchen Gruppe nur drei Constanten dritter Stufe gehören und \(F\) eine rationale symmetrische Function ist. Man kann also
\NFolio{SC88a}{346}\[F(r_1, r_2, r_3)=\Phi(K, L, M)\tag{2.}\]
setzen; und da \(\Phi\) nur von der Gruppe abhängt, so können \(K\), \(L\), \(M\) unter einander vertauscht, ferner \(K\) durch \(KL\), \(KM\) oder \(KLM\) ersetzt werden, u. s. f., ohne dass der Werth von \(\Phi\) sich ändert.

Wir denken uns zunächst \(K\) und \(L\) als fest, und, wie im vorigen Paragraphen, eine Hauptreihe
\[Q_1,\quad Q_2,\quad Q_3,\quad Q_4,\quad Q_5\tag{3.}\]
für die \(16\) zur Gruppe \(\{K, L\}\) gehörigen Functionen \(Q\) aufgestellt. Da die Perioden \(K\), \(L\), \(M\) syzygetisch sein sollen, so giebt es \emph{eine} Function \(R_a\) mit der Basis \(\{K, L, M\}\), welche aus lauter ungeraden Factoren besteht. Diese kann aber als Product zweier Functionen der zweiten Stufe mit der gemeinsamen Basis \(\{K, L\}\) aufgefasst werden:
\[R_a=Q_aQ_{aM}.\]
Es existirt aber ausser den Functionen \(Q\) der Hauptreihe nur noch die eine, \(Q_{12345}\), welche ein Product ungerader Theta ist. Folglich muss sowohl \(Q_a\) als \(Q_{aM}\) eine der sechs Functionen
\[Q_1,\quad Q_2,\quad Q_3,\quad Q_4,\quad Q_5,\quad Q_{12345}\]
sein, d. h. es müssen in der Reihe zwei Functionen sein, welche durch die Periode \(M\) in einander übergeführt werden. Deswegen muss entweder \(M\) oder \(MK\) oder \(ML\) oder \(MKL\) darstellbar sein als Combination gerader Ordnung der Indices \(1\), \(2\), \(\ldots\) \(5\). Wir können aber \(M\) selbst in dieser Form dargestellt denken, da ja \(M\) durch \(MK\), \(ML\) und \(MKL\) ersetzt werden darf, ohne dass der Werth von \(\Phi\) eine Aenderung erleidet.

Es sind deshalb nur \(15\) verschiedene Werthe für \(M\) zu setzen, wenn man \(K\), \(L\) als fest annimmt, nämlich die zehn Combinationen zweiter und die fünf Combinationen vierter Ordnung der Zahlen \(1\) bis \(5\).

Nehmen wir zunächst \(M=45\), so sind
\[\left\{\begin{aligned}q_{234}q_{235}&=r_1,\\ q_{314}q_{315}&=r_2,\\ q_{124}q_{125}&=r_3\end{aligned}\right.\tag{4.}\]
die drei Constanten dritter Stufe, welche zur Gruppe \(\{K, L, M\}\) gehören. Nehmen wir aber \(M=1245\), so sind
\[\left\{\begin{aligned}q_{234}q_{135}&=s_1,\\ q_{314}q_{235}&=s_2,\\ q_{312}q_{345}&=s_3\end{aligned}\right.\tag{5.}\]
die zugehörigen drei Constanten.

\NFolio{SC88a}{347}Führen wir an Stelle der Grössen \(q\) die mit \(k\) bezeichneten Werthe ein, so erhalten wir:
\[\left\{\begin{aligned}\alpha k_{14}k_{15}&=r_1,\quad &\beta k_{15}k_{24}&=s_1,\\ \alpha k_{24}k_{25}&=r_2,\quad &\beta k_{25}k_{14}&=s_2,\\ \alpha k_{34}k_{35}&=r_3,\quad &\beta k_{12}k_{45}&=s_3;\end{aligned}\right.\tag{6.}\]
wo
\[\alpha=(4\lambda)(5\lambda),\quad \beta=(1\lambda)(2\lambda)(4\lambda)(5\lambda).\tag{7.}\]
Hieraus folgt zunächst
\[r_1r_2=s_1s_2.\tag{8.}\]
Ferner:
\[\EqKey{or-eq-485-9}\alpha(r_1+r_2-r_3)+\beta(s_1+s_2-s_3)=(k_{14}+k_{24})(k_{15}+k_{25})-k_{34}k_{35}-k_{12}k_{45}.\tag{9.}\]
Nun ist aber dem Gleichungssystem \Go{or-eq-479-6}{(6.)} des vorigen Paragraphen zufolge:
\[\begin{aligned}k_{14}+k_{24}&=-k_{34}-k_{54},\\ k_{15}+k_{25}&=-k_{35}-k_{45}.\end{aligned}\]
Dadurch geht in der Formel \Go{or-eq-485-9}{(9.)} der Ausdruck auf der rechten Seite über in:
\[(k_{34}+k_{54})(k_{35}+k_{45})-k_{34}k_{35}-k_{12}k_{45}=k_{45}(k_{34}+k_{35}+k_{45}-k_{12}).\tag{10.}\]
Dies ist aber gleich Null nach dem zweiten Gleichungssystem, das sich als Folge des ersten ergab. Mithin folgt aus \Go{or-eq-485-9}{(9.)}:
\[(r_1+r_2-r_3)^2=(s_1+s_2-s_3)^2.\tag{11.}\]
Da ausserdem \(r_1r_2=s_1s_2\) ist, so ist
\[F(r_1, r_2, r_3)=F(s_1, s_2, s_3)\tag{12.}\]
oder:
\[\Phi(45, K, L)=\Phi(1245, K, L).\tag{13.}\]
Durch successive Vertauschungen der Indices \(1\), \(2\), \(3\), \(4\), \(5\) folgt aus dieser letzten Gleichung, dass der Ausdruck \(\Phi(K, L, M)\) denselben Werth hat für alle \(15\) Perioden, die für \(M\) gesetzt werden können, wenn man \(K\) und \(L\) festhält. Der Werth desselben ist also schon bestimmt durch \(K\) und \(L\) allein:
\[\Phi(K, L, M)=\Psi(K, L).\tag{14.}\]
Da man \(L\) mit \(M\) vertauschen, und auch \(L\) durch \(LM\) ersetzen kann, so folgt:
\[\EqKey{or-eq-485-15}\Psi(K, L)=\Psi(K, M)=\Psi(K, LM).\tag{15.}\] \NFolio{SC88a}{348}Bei dieser Gleichung ist vorausgesetzt, dass nicht nur \(L\) und \(M\) zu \(K\), sondern auch \(M\) zu \(L\) syzygetisch ist. Aber diese letzte Bedingung kann man fortlassen. Denn setzt man von einer vierten Periode \(N\) nur voraus, dass sie zu \(K\) syzygetisch ist, so ist sie auch wenigstens zu einer der drei Perioden \(L\), \(M\), \(LM\) syzygetisch, folglich auch \(\Psi(K, N)\) einem der Werthe \Go{or-eq-485-15}{(15.)} gleich; mithin
\[\Psi(K, L)=\Psi(K, N),\]
gleichviel ob \(L\) und \(N\) syzygetische Perioden sind oder nicht. Setzt man demnach
\[\Psi(K, L)=X(K),\]
so wiederholt sich derselbe Schluss; es ist
\[X(K)=X(L)=X(KL),\]
wenn \(L\) und \(K\) syzygetische Perioden sind; jede dritte Periode ist entweder zu \(K\) oder \(L\) oder \(KL\) syzygetisch; folglich hat \(X(K)\) für alle Perioden denselben Werth.

Der Ausdruck \(\Phi(K, L, M)\) ist daher vollständig invariant.

Der in \Go{or-3-s8}{§ 8} aufgestellte Satz ist hiermit bewiesen. Die verschiedenen Gleichungen
\[\sqrt{r_1}+\sqrt{r_2}+\sqrt{r_3}=0,\]
deren jede einer syzygetischen Gruppe dritter Stufe entspricht, stellen also nicht mehr als eine Bedingung zwischen den Periodicitätsmoduln dar. Zu zeigen bleibt jetzt nur, dass sie überhaupt eine Bedingung darstellen, d. h. dass die Grösse \(J\) nicht identisch \(0\) ist. Es folgt dies zwar schon aus dem Umstande, dass im allgemeinen Falle aus dem Verschwinden zweier Grössen \(c_m\), \(c_n\) nicht folgen darf, dass noch eine dritte, \(c_p\), Null wird. Dennoch lohnt es sich, auch hier einen directen Beweis zu führen, der auf der Entwickelung von \(J\) nach Potenzen eines der auftretenden Parameter beruht.

\Head{\SecKey{3-s11}§ 11.}
Wir denken uns die Thetafunctionen auf die specielle Form reducirt, in der ausser den \(\varrho\) Argumenten nur die wesentlichen Constanten, nämlich die Periodicitätsmoduln \(\tau\) auftreten. An Stelle der allgemeinen quadratischen Function von \(2\varrho\) Grössen
\[G(u_1, u_2, \ldots u_{\varrho}; n_1+\nu_1, \ldots n_{\varrho}+\nu_{\varrho})\] \NFolio{SC88a}{349}(s. \Go{or-3-s1}{§ 1} des ersten Abschnitts) tritt alsdann der reducirte Ausdruck
\[\begin{aligned}g(v_1, \ldots v_{\varrho}; n_1+\nu_1, \ldots n_{\varrho}+\nu_{\varrho})&=\pi i\sum_{\alpha,\beta}^{\varrho}{}_{1}\{\tau_{\alpha\beta}(n_{\alpha}+\nu_{\alpha})(n_{\beta}+\nu_{\beta})\}\\ &\quad+2\pi i\sum_{\alpha=1}^{\varrho}(n_{\alpha}+\nu_{\alpha})v_{\alpha},\end{aligned}\]
wo \(\tau_{\alpha\beta}=\tau_{\beta\alpha}\) ist. In dieser Form wird die Thetafunction als
\[\vartheta(v_1, \ldots v_{\varrho}; \mu, \nu)\]
bezeichnet; im Uebrigen bleiben die Bezeichnungen unverändert. Jede der Grössen \(c_m\) ist demnach dargestellt durch eine Reihe:
\[\EqKey{or-eq-489-1}c_m=\sum_{(n)}\left\{e^{\pi i\chi(n_1+\frac{1}{2}\varepsilon_1, \ldots n_{\varrho}+\frac{1}{2}\varepsilon_{\varrho})+\pi i\sum\delta_{\alpha}(n_{\alpha}+\frac{1}{2}\varepsilon_{\alpha})}\right\},\tag{1.}\]
in welcher \(\chi\) die quadratische Function
\[\chi(x_1, \ldots x_{\varrho})=\sum_{\alpha,\beta}^{\varrho}{}_{1}(\tau_{\alpha\beta}x_{\alpha}x_{\beta})\tag{2.}\]
bedeutet, und
\[\EqKey{or-eq-489-3}\sum_{\alpha=1}^{\varrho}(\delta_{\alpha}\varepsilon_{\alpha})\equiv 0\quad\Mod{2}\tag{3.}\]
ist. Zu jedem \(c\) gehört eine bestimmte Charakteristik. Eine Constante dritter Stufe ist ein Product von acht Grössen der Form \Go{or-eq-489-1}{(1.)}; die acht Charakteristiken sind sämmtlich verschieden, genügen der Bedingung \Go{or-eq-489-3}{(3.)}, und ausserdem gilt für dieselben Folgendes: Wenn man durch Zusammensetzung einer geraden Anzahl aus diesen acht Systemen Perioden-Charakteristiken bildet, so erhält man eine Gruppe \(\{K, L, M\}\) dritter Stufe. Dass diese syzygetisch sein muss, ist selbstverständlich. Endlich wissen wir: es giebt immer drei solche Systeme von je acht Charakteristiken, bei denen die Periodengruppe dieselbe ist.

Für \(\varrho=3\) lassen sich ebenfalls Systeme von \(2^{\varrho}=8\) Charakteristiken bilden, die diesen Bedingungen genügen, z. B. diejenigen acht, welche man erhält, wenn man jedes \(\varepsilon\) gleich Null setzt, jedem \(\delta\) aber seine zwei verschiedenen Werthe beilegt. Es sei
\[\EqKey{or-eq-490-4}\begin{pmatrix}\overset{\alpha}{\delta}_1&\overset{\alpha}{\delta}_2&\overset{\alpha}{\delta}_3\\ \overset{\alpha}{\varepsilon}_1&\overset{\alpha}{\varepsilon}_2&\overset{\alpha}{\varepsilon}_3\end{pmatrix}\quad (\alpha=1, 2, \ldots 8)\tag{4.}\]
ein derartiges \emph{vollständiges Göpel}sches System von acht Charakteristiken für \(\varrho=3\). Fügt man nun noch ein Zahlenpaar
\[\overset{\alpha}{\delta}_4=\delta_4,\quad \overset{\alpha}{\varepsilon}_4=\varepsilon_4\tag{5.}\]
hinzu, das für alle acht Charakteristiken \Go{or-eq-490-4}{(4.)} dieselben Werthe hat und der Bedingung
\[\delta_4\varepsilon_4=0\tag{6.}\] \NFolio{SC88a}{350}genügt, so bekommt man für \(\varrho=4\) ein System von acht Charakteristiken für eine Constante dritter Stufe; und man bekommt drei Systeme, welche drei zusammengehörigen Constanten dritter Stufe entsprechen, wenn man die drei verschiedenen Annahmen
\[\delta_4=0,\quad \varepsilon_4=0;\quad \delta_4=-1,\quad \varepsilon_4=0;\quad \delta_4=0,\quad \varepsilon_4=1\tag{7.}\]
macht.

Ein solches System von \(3.8\) Charakteristiken denken wir uns der Entwickelung zu Grunde gelegt; es ist gleichgültig, welches, da die invariante Grösse \(J\) von der besonderen Wahl der Periodengruppe unabhängig ist.

Wir zerlegen die Function \(\chi\) in
\[\overline{\chi}(x_1, x_2, x_3)+2\sum_{\alpha=1}^{3}\tau_{\alpha 4}x_{\alpha}x_4+\tau_{44}x_4^2,\tag{8.}\]
wo
\[\overline{\chi}(x_1, x_2, x_3)=\sum_{\alpha,\beta}^{3}{}_{1}\{\tau_{\alpha\beta}x_{\alpha}x_{\beta}\}\tag{9.}\]
ist, und setzen:
\[\tau_{\alpha 4}=w_{\alpha}\quad (\alpha=1, 2, 3);\quad \tau_{44}=\tau;\tag{10.}\]
ferner:
\[e^{\pi i\tau}=h.\tag{11.}\]
An Stelle des Exponenten in der Gleichung \Go{or-eq-489-1}{(1.)} tritt dann folgender:
\[\left\{\begin{aligned}&\pi i\overline{\chi}(n_1+\frac{1}{2}\varepsilon_1, n_2+\frac{1}{2}\varepsilon_2, n_3+\frac{1}{2}\varepsilon_3)\\ &+2\pi i(n_4+\frac{1}{2}\varepsilon_4)\sum_{\alpha=1}^{3}\{(n_{\alpha}+\frac{1}{2}\varepsilon_{\alpha})w_{\alpha}\}+\pi i\tau(n_4+\frac{1}{2}\varepsilon_4)^2\\ &+\pi i\sum_{\alpha=1}^{3}\delta_{\alpha}(n_{\alpha}+\frac{1}{2}\varepsilon_{\alpha})+\pi i\delta_4(n_4+\frac{1}{2}\varepsilon_4).\end{aligned}\right.\tag{12.}\]
Hieraus folgt, wenn wir die Reihenentwickelung von \(c_m\) nach Potenzen von \(e^{\pi i\tau}=h\) ordnen:
\[c_m=\sum_{n=-\infty}^{+\infty}\{e^{\pi i\delta_4(n+\frac{1}{2}\varepsilon_4)}h^{(n+\frac{1}{2}\varepsilon_4)^2}\vartheta((n+\frac{1}{2}\varepsilon_4)w_1, \ldots (n+\frac{1}{2}\varepsilon_4)w_3)\};\tag{13.}\]
sodass also hier die Coefficienten durch Thetafunctionen dreier Veränderlichen mit derselben Charakteristik
\[\begin{pmatrix}\frac{1}{2}\delta_1&\frac{1}{2}\delta_2&\frac{1}{2}\delta_3\\[7pt] \frac{1}{2}\varepsilon_1&\frac{1}{2}\varepsilon_2&\frac{1}{2}\varepsilon_3\end{pmatrix}\]
gebildet sind. Wegen der Congruenzen \Go{or-eq-489-3}{(3.)} sind diese Thetafunctionen gerade, wenn \(\delta_4\varepsilon_4=0\) ist, ungerade im anderen Falle.

\NFolio{SC88a}{351}Nehmen wir zunächst \(\varepsilon_4=0\) an, so erhalten wir:
\[c_m=\vartheta(0, 0, 0)+2(-1)^{\delta_4}h\vartheta(w_1, w_2, w_3)+\text{etc.}\tag{14.}\]
Ist aber \(\varepsilon_4=1\), so fängt die Entwickelung an mit:
\[c_m=2i^{\delta_4}h^{\frac{1}{4}}\vartheta(\frac{1}{2}w_1, \frac{1}{2}w_2, \frac{1}{2}w_3)+\text{etc.}\tag{15.}\]
Wir haben drei Producte \(r_1\), \(r_2\), \(r_3\) von je acht solchen Ausdrücken zu bilden. Die drei Producte unterscheiden sich von einander nur in den Annahmen über \(\delta_4\), \(\varepsilon_4\); die Charakteristiken der Functionen dreier Argumente, welche als Coefficienten auftreten, sind dieselben (vgl. \Go{or-eq-490-4}{(4.)}). Es treten also nur acht Thetafunctionen dreier Argumente auf, die sämmtlich gerade sind und eine vollständige \emph{Göpel}sche Gruppe bilden. Nennen wir diese
\[\vartheta_1,\quad \vartheta_2,\quad \ldots\quad \vartheta_8,\tag{16.}\]
so erhalten wir:
\[\left\{\begin{aligned}r_1&=\prod_{\alpha=1}^{8}\{\vartheta(0, 0, 0)_{\alpha}+2h\vartheta(w_1, w_2, w_3)_{\alpha}+\text{ etc.}\},\\ r_2&=\prod_{\alpha=1}^{8}\{\vartheta(0, 0, 0)_{\alpha}-2h\vartheta(w_1, w_2, w_3)_{\alpha}+\text{ etc.}\},\\ r_3&=\prod_{\alpha=1}^{8}\{2h^{\frac{1}{4}}\vartheta(\frac{1}{2}w_1, \frac{1}{2}w_2, \frac{1}{2}w_3)_{\alpha}+\text{ etc.}\}.\end{aligned}\right.\tag{17.}\]
Wir bezeichnen nun mit \(f\) das Product der sämmtlichen Grössen
\[\vartheta(0, 0, 0)_1,\quad \ldots\quad \vartheta(0, 0, 0)_8,\]
mit \(f_{\alpha}\) das Product aller mit Ausschluss von \(\vartheta(0, 0, 0)_{\alpha}\); sodass
\[\prod_{\alpha=1}^{8}\{\vartheta(0, 0, 0)_{\alpha}\}=f=f_{\alpha}\vartheta(0, 0, 0)_{\alpha}\tag{18.}\]
ist; ferner mit \(S\) die Summe
\[\sum_{\alpha=1}^{8}\{f_{\alpha}\vartheta(w_1, w_2, w_3)_{\alpha}\}=S;\tag{19.}\]
mit \(P\) das Product
\[\prod_{\alpha=1}^{8}\{\vartheta(0, 0, 0)_{\alpha}\vartheta(\frac{1}{2}w_1, \frac{1}{2}w_2, \frac{1}{2}w_3)_{\alpha}\}=P.\tag{20.}\]
Dann sind die Anfangsglieder in den Entwickelungen von \(r_1\), \(r_2\) und \(fr_3\) nach Potenzen von \(h\):
\[\begin{aligned}r_1&=f+2Sh+\text{ etc.,}\\ r_2&=f-2Sh+\text{ etc.,}\\ fr_3&=2^8Ph^2+\text{ etc.}\end{aligned}\]
Hieraus folgt, da
\[J=(r_1-r_2)^2-2r_3(r_1+r_2)+r_3^2\] \NFolio{SC88a}{352}ist:
\[J=16(S^2-64P)h^2+\text{ etc.}\tag{21.}\]
Diese Entwickelung giebt noch einen eigenthümlichen Satz für die Thetafunctionen dreier Variabeln. \(w_1\), \(w_2\), \(w_3\) können als vollständig willkürliche Grössen aufgefasst werden. Der Werth des ersten Coefficienten in dieser Potenzreihe, oder
\[S^2-64P=H\tag{22.}\]
kann nicht davon ahhängen\Sic{46}, welches \emph{Göpel}sche System man gewählt hat; somit ist auch dieser Ausdruck als eine Perioden-Invariante zu betrachten, die aber noch die Variabeln selbst enthält.

Um mit völliger Deutlichkeit zu erkennen, dass \(H\) nicht identisch Null ist, denken wir uns die Parameter \(\tau_{11}\), \(\tau_{22}\), \(\tau_{33}\), \(\tau_{12}\), \(\tau_{13}\), \(\tau_{23}\) durch die Gleichung
\[\vartheta(0, 0, 0)_1=0\]
beschränkt, wodurch wir statt der allgemeinen Functionen dreier Variabeln hyperelliptische erhalten; und \(w_1\), \(w_2\), \(w_3\) so gewählt, dass
\[\vartheta(w_1, w_2, w_3)_1\]
von \(0\) verschieden ist. Da in diesem Fall nur der Nullwerth eines einzigen geraden \(\vartheta\) verschwindet, so sind zwar \(f\), \(f_2\), \(f_3\), \(\ldots\) \(f_8\) gleich Null, \(f_1\) aber von Null verschieden. Demnach reducirt sich
\[P\text{ auf }0,\quad S\text{ auf }f_1\vartheta(w_1, w_2, w_3)\Sic{47};\]
daher wird
\[H=f_1^2\vartheta^2(w_1, w_2, w_3)_1.\]

Es zeigt sich also:

Man kann zwar \(\tau_{44}\) als Function der übrigen Parameter so definiren, dass die Gleichung \(J=0\) erfüllt wird; aber es ist \(J\) nicht identisch \(0\).

\Right{Zürich, den 24. November 1886.}
\ShortRule
\Center{Druckfehler.}
Seite 326, Zeile 9 lese man \((12|34)=(1\varepsilon|3\varepsilon)(1\varepsilon|4\varepsilon)(2\varepsilon|3\varepsilon)(2\varepsilon|4\varepsilon)\).

„ 328, Formel \Go{or-eq-427-2}{(2.)} lese man \([67\varepsilon, 2, 3]\) statt \([67, 2, 3]\).

„ 333, „ \Go{or-eq-435-10}{(10.)} „ „ \((36|27)p_{356}p_{257}\) statt \((36|27)p_{356}p_{267}\).

\selectlanguage{german}\frenchspacing
\UnitStart{4}{No. 4}{4. Functionen vierten Ranges (1888)}
\Source{\emph{J.\ reine angew.\ Math.} 103 (1888), pp.~185--203}
\PaperTitle{\NFolio{SC88b}{185}Ueber specielle Abelsche Functionen vierten Ranges.}
\Center{(Von Herrn F. Schottky in Zürich.)}
Es ist bekannt, dass zwischen den Ableitungen der vier Integrale erster Gattung, die zu irgend einer nicht hyperelliptischen Gleichung vom Range \(4\) gehören, zwei homogene Relationen bestehen, von denen die eine zweiten, die andere dritten Grades ist. Diese sind in ihren Coefficienten keinen Beschränkungen unterworfen. Wenn man aber über die quadratische Relation die besondere Annahme macht, dass die Determinante ihrer Coefficienten Null ist --- geometrisch gesprochen, dass die entsprechende Fläche in einen Kegel ausartet ---, so entspricht dieser Voraussetzung auch eine besondere Eigenthümlichkeit in dem zugehörigen System von Thetafunctionen. Wie Herr \emph{Weber}\Fn{Ueber einige Ausnahmefälle in der Theorie der \emph{Abel}schen Functionen. Math. Annalen, Bd. 13.} gezeigt hat, giebt es dann ein --- und zwar nur ein --- gerades \(\Theta\), welches gleichzeitig mit den Argumenten verschwindet. Dieser Umstand erscheint bemerkenswerth genug, um eine nähere algebraische Untersuchung des Falles zu rechtfertigen.

In einem vorangehenden Aufsatz: „Zur Theorie der \emph{Abel}schen Functionen von vier Variabeln\Fn{Dieses Journal, Bd. 102.} wurden Beziehungen zwischen den Wurzelfunctionen aufgestellt, die jedenfalls gültig sind, soweit solche Grössen im gewöhnlichen Sinne existiren. Wir betrachten dieses Gleichungssystem hier genauer unter der schon erwähnten Voraussetzung, dass eine gerade Thetafunction \(\Theta_{\pi}\) existirt, welche selbst Null wird, wenn die Argumente gleich Null gesetzt werden. Eine solche Annahme trägt wesentlich dazu bei, die Untersuchung einfach zu gestalten. Das Problem, welches ich zu lösen gesucht habe, lässt sich so fassen: Unter den Ausdrücken
\[\sqrt{\frac{u_au_b}{u_cu_{abc}}},\] \NFolio{SC88b}{186}die aus den \(120\) Grössen \(\sqrt{u_m}\) gebildet werden können, zwei auszuwählen, durch die alle übrigen rational und in übersichtlicher Form dargestellt werden. Ausserdem ist die Gleichung anzugeben, welche zwischen den beiden ausgewählten Grössen \(x\), \(y\) besteht. Es ist offenbar, dass diese Gleichung nicht von niedrigerem Range als dem vierten sein kann; denn je zwei Quotienten \(\frac{u_m}{u_p}\), \(\frac{u_n}{u_p}\) gehören zu denjenigen Grössen, die sich rational durch \(x\), \(y\) ausdrücken lassen sollen und sind, wie bekannt, durch eine Gleichung vierten Ranges verbunden.

\Head{\SecKey{4-s1}§ 1.}
Ist \(K\) das Zeichen irgend einer halben Periode, so giebt es \(36\) zugehörige Functionen zweiter Art oder Producte gerader Thetafunctionen \(P_a=\Theta_a\Theta_{aK}\), deren Nullwerthe \(c_ac_{aK}\) wir mit \(p_a\) bezeichnet haben. Ferner existiren \(28\) Producte ungerader Theta, also ebenso viele Wurzelfunctionen zweiten Grades \(w_a=\sqrt{u_au_{aK}}\). Zwischen je vier der letzteren besteht eine lineare homogene Gleichung mit constanten Coefficienten. Wählt man drei beliebige azygetische Functionen erster Art aus und bezeichnet sie als \(P_1\), \(P_2\), \(P_3\), so lassen sich diese durch Hinzufügung von vier andern: \(P_4\), \(P_5\), \(P_6\), \(P_7\) immer zu einer Hauptreihe ergänzen. Dann sind zugleich alle \(64\) Functionen in bestimmter Weise durch Indices bezeichnet, nämlich durch die sieben primitiven und deren ungerade Combinationen. Ist \(\varepsilon\) die höchste Combination, so sind
\[P_{\varepsilon},\quad P_{456},\quad P_{457},\quad P_{467},\quad P_{567}\text{ und }P_{123}\]
die einzigen Functionen zweiter Art, welche zu je zweien der gegebenen \(P_1\), \(P_2\), \(P_3\) azygetisch sind. --- Nun besteht zwischen den entsprechenden Wurzelfunctionen
\[w_1,\quad w_2,\quad w_3\text{ und }w_{12345}=w_{\varepsilon 67}\]
die folgende Gleichung:
\[\EqKey{or-eq-507-1}w_1\sqrt{p_{167}p_{236}p_{237}}+w_2\sqrt{p_{267}p_{316}p_{317}}+w_3\sqrt{p_{367}p_{126}p_{127}}=w_{\varepsilon 67}\sqrt{p_{\varepsilon}p_{456}p_{457}}\FnM{or1}.\tag{1.}\]\FnT{or1}{S. § 6 der citirten Arbeit.}
Wenn eine der drei Functionen \(P_{\varepsilon}\), \(P_{456}\), \(P_{457}\) identisch ist mit \(P_{\pi}=\Theta_{\pi}\Theta_{\pi K}\), so verschwindet die rechte Seite dieser Gleichung, weil dann das entsprechende \NFolio{SC88b}{187}\(p\) den Werth Null hat. Es besteht also dann zwischen \(w_1\), \(w_2\), \(w_3\) allein eine lineare Relation. Dasselbe findet statt, wenn \(P_{\pi}=P_{467}\) oder \(P_{567}\) ist, weil man ja in der Gleichung \Go{or-eq-507-1}{(1.)} die Indices \(4\) und \(5\) mit \(6\) und \(7\) vertauschen kann. Wenn also erstens \(P_1\), \(P_2\), \(P_3\) drei azygetische Functionen erster Art sind, und \(\Theta_{\pi}\Theta_{\pi K}\) eine von \(P_{123}\) verschiedene Function zweiter Art, die zu je zweien der drei gegebenen: \(P_1\), \(P_2\), \(P_3\) azygetisch ist, so sind die entsprechenden Wurzelfunctionen \(w_1\), \(w_2\), \(w_3\) durch eine lineare Gleichung verbunden.

Damit also eine solche dreigliedrige Gleichung:
\[A\sqrt{u_au_{aK}}+B\sqrt{u_bu_{bK}}+C\sqrt{u_cu_{cK}}=0\]
angenommen werden darf, ist hiernach Folgendes nothwendig. Erstens muss die Periode \(K\) von solcher Beschaffenheit sein, dass \(\Theta_{\pi K}\) ebenso wie \(\Theta_{\pi}\) selbst gerade ist. Zweitens müssen die vier Grössen
\[\Theta_a,\quad \Theta_b,\quad \Theta_c,\quad \Theta_{\pi}\]
azygetisch sein und \(\Theta_{abc}\) von \(\Theta_{\pi}\) und \(\Theta_{\pi K}\) verschieden. Da \(\Theta_a\), \(\Theta_b\) ungerade, \(\Theta_{\pi}\) dagegen eine gerade Function ist, so werden \(\Theta_a\), \(\Theta_b\), \(\Theta_{\pi}\) azygetisch sein, wenn \(\Theta_{ab\pi}\) eine ungerade Function ist. \(\Theta_{abc}\) dagegen muss gerade sein, damit \(\Theta_a\), \(\Theta_b\), \(\Theta_c\) azygetisch sind. Wir können demnach den Satz aussprechen, den wir der folgenden Untersuchung zu Grunde legen:

\emph{Zwischen den Wurzelfunctionen}
\[\sqrt{u_au_{aK}},\quad \sqrt{u_bu_{bK}},\quad \sqrt{u_cu_{cK}}\]
\emph{besteht eine lineare homogene Gleichung mit constanten Coefficienten, wenn}
\[\begin{gathered}\pi K\text{ und }abc\text{ \emph{Indices gerader,}}\\ \pi ab,\quad \pi ac,\quad \pi bc\text{ \emph{Indices ungerader Functionen,} und}\\ abc\text{ von }\pi\text{ und }\pi K\text{ \emph{verschieden ist.}}\end{gathered}\]

Dies sind die einfachsten Relationen; bei den viergliedrigen fällt natürlich jede derartige Beschränkung fort.

\Head{\SecKey{4-s2}§ 2.}
Wir denken uns nun für das ganze System der \(256\) Thetafunctionen eine Hauptreihe
\[\Theta_1,\quad \Theta_2,\quad \ldots\quad \Theta_9\]
zu Grunde gelegt; und zwar denken wir uns, was in jedem Falle möglich \NFolio{SC88b}{188}ist, die neun Grössen so gewählt, dass \(\Theta_{\pi}\) gerade diejenige Function wird, welche auch durch die Combination aller neun primitiven Indices bezeichnet werden kann. Es sind dann
\[\Theta_{12\pi}, \ldots \Theta_{89\pi};\quad \Theta_{123}, \ldots \Theta_{789}\]
die \(120\) ungeraden Theta,
\[\sqrt{u_{12\pi}}, \ldots \sqrt{u_{89\pi}};\quad \sqrt{u_{123}}, \ldots \sqrt{u_{789}}\]
die entsprechenden Wurzelgrössen, und
\[\Theta_{\pi};\quad \Theta_1, \ldots \Theta_9;\quad \Theta_{1234\pi}, \ldots \Theta_{6789\pi}\]
die geraden Functionen, von denen die erste mit den Argumenten zugleich Null wird. Diejenigen halben Perioden, welche \(\Theta_{\pi}\) in gleichfalls gerade Functionen überführen, sind
\[1\pi, 2\pi, \ldots 9\pi;\quad 1234, \ldots 6789.\]
Es ist leicht, Systeme anzugeben, die den Bedingungen des vorigen Paragraphen entsprechen. Auf die Coefficienten der aufzustellenden Gleichungen kommt es uns hier weniger an; die Grössen \(u_m\) können wir uns deswegen auch ersetzt denken durch andere, \(v_m\), die sich von ihnen um beliebig gewählte constante Factoren unterscheiden.

Aus dem Satz des \Go{or-4-s1}{§ 1} folgt, dass von den drei zur Periode \(1\pi\) gehörigen Wurzelfunctionen
\[\EqKey{or-eq-513-I}\sqrt{v_{129}v_{29\pi}},\quad \sqrt{v_{139}v_{39\pi}},\quad \sqrt{v_{149}v_{49\pi}}\tag{I.}\]
die dritte linear-homogen durch die beiden ersten ausdrückbar sein muss. Denn schreiben wir die drei Ausdrücke in der Form:
\[\sqrt{v_av_{aK}},\quad \sqrt{v_bv_{bK}},\quad \sqrt{v_cv_{cK}}\]
wo:
\[a=129,\quad b=139,\quad c=149,\quad K=1\pi\]
ist, so folgt:
\[\pi K=1;\quad abc=12349=5678\pi;\quad ab\pi=23\pi,\quad bc\pi=24\pi,\quad ca\pi=43\pi\Sic{48}.\]
Es sind also \(\pi K\) und \(abc\) Indices gerader Functionen, \(abc\) von \(\pi\) und \(\pi K\) verschieden; \(\Theta_{ab\pi}\), \(\Theta_{bc\pi}\), \(\Theta_{ca\pi}\) sind ungerade. Somit sind alle Voraussetzungen des Satzes erfüllt.

Wir bevorzugen jetzt den Index \(9\) vor den übrigen und setzen zur Abkürzung:
\[v_{\alpha 9\pi}=s_{\alpha}\quad (\alpha=1, 2, \ldots 8),\tag{1.}\]
\[\EqKey{or-eq-514-2}\sqrt{s_{\alpha}}\sqrt{s_{\beta}}\sqrt{v_{\alpha\beta 9}}=F_{\alpha\beta}\quad \left(\begin{gathered}\alpha, \beta=1, 2, \ldots 8\\ \alpha\gtrless\beta\end{gathered}\right).\tag{2.}\]

\NFolio{SC88b}{189}Die Vorzeichen der einzelnen Wurzelgrössen können willkürlich gewählt sein. Es lässt sich dann, dem System \Go{or-eq-513-I}{(I.)} zufolge, \(F_{14}\) linear und homogen durch \(F_{12}\), \(F_{13}\) ausdrücken.

Nimmt man aber hinzu, dass man die Indices \(1\) bis \(8\) beliebig vertauschen kann, so folgt, dass alle \(28\) Grössen \(F_{\alpha\beta}\) durch drei unter ihnen, z. B. \(F_{12}\), \(F_{13}\), \(F_{23}\), linear-homogen ausdrückbar sind. Da es nur auf die Quotienten der \(u\) ankommt, können wir \(F_{23}=1\) setzen; \(F_{12}\) und \(F_{13}\) sind dann Hülfsgrössen \(x\), \(y\) von der Anfangs angegebenen Art. Um aber die Symmetrie nicht zu stören, verstehen wir unter \(x\), \(y\), \(z\) irgend drei lineare homogene Functionen von \(F_{12}\), \(F_{13}\), \(F_{23}\) mit nicht verschwindender Determinante; wir können dann allgemein ansetzen:
\[F_{\alpha\beta}=a_{\alpha\beta}x+b_{\alpha\beta}y+c_{\alpha\beta}z\quad (\alpha, \beta=1, 2, \ldots 8; \alpha\gtrless\beta),\tag{3.}\]
wo die Coefficienten constant sind.

Diese Constanten müssen so beschaffen sein, dass die linearen Gleichungen zwischen den \(F_{\alpha\beta}\) identisch erfüllt sind. Da nun zwischen \(F_{12}\), \(F_{13}\) und irgend einem andern \(F_{1\alpha}\) eine lineare Gleichung besteht, so muss ein Werthsystem
\[a_1,\quad b_1,\quad c_1\]
existiren, wofür alle sieben linearen Ausdrücke \(F_{1\alpha}\) gleichzeitig verschwinden. Dasselbe gilt für jeden andern Index: \(2\), \(3\), \(\ldots\) \(8\). Es sind also im Ganzen acht Systeme von je drei Constanten:
\[(a_1, b_1, c_1),\quad \ldots\quad (a_8, b_8, c_8)\]
definirt, von der Beschaffenheit, dass allgemein \(F_{\alpha\beta}=0\) wird für
\[(x, y, z)=(a_{\alpha}, b_{\alpha}, c_{\alpha})\]
und
\[(x, y, z)=(a_{\beta}, b_{\beta}, c_{\beta}).\]

Wir können uns diese, um eine bequeme Ausdrucksweise zu gewinnen, als homogene Coordinaten von Punkten einer Ebene vorstellen. \((x, y, z)\) ist dann ein veränderlicher Punkt; \(F_{\alpha\beta}=0\) die Gleichung einer Geraden, welche durch die festen Punkte \(\alpha\), \(\beta\) hindurchgeht. Hierdurch ist die Function \(F_{\alpha\beta}\) bis auf einen constanten Factor bestimmt.

Alle neun Werthsysteme \((x, y, z)\) und \((a_{\alpha}, b_{\alpha}, c_{\alpha})\) können einer gemeinsamen linearen Transformation unterworfen werden. Ferner können \(z\) und alle Grössen \(c\) als \(1\) angenommen werden, da es nur auf die Verhältnisse \NFolio{SC88b}{190}der Coordinaten ankommt. Somit sind von den 24 Constanten \(a_{\alpha}\), \(b_{\alpha}\), \(c_{\alpha}\) nur acht als wesentliche zu betrachten.

Im Verlauf der Untersuchung wird sich deutlich ergeben, dass alle Grössen
\[\sqrt{\frac{v_a v_b}{v_c v_{abc}}}\]
rational durch \(x\), \(y\), \(z\) dargestellt werden können, und dass hierbei auch keine anderen Constanten auftreten, als die Grössen \(a\), \(b\), \(c\). Nun müssen aber acht unabhängige wesentliche Constanten wirklich in der algebraischen Untersuchung vorkommen. Deswegen können wir von vornherein die Annahme ausschliessen, dass zwischen diesen acht Werthsystemen \(a\), \(b\), \(c\) irgend eine Gleichung besteht. Zwischen \(x\), \(y\), \(z\) dagegen muss sich eine Gleichung ergeben, deren Coefficienten von den Grössen \(a\), \(b\), \(c\) abhängen. Diese kann aber, einer anfänglich gemachten Bemerkung zufolge, nicht von niedrigerem als dem vierten Range sein; ihr Grad muss deswegen jedenfalls höher als 4 sein.

\Head{\SecKey{4-s3}§ 3.}
Wir stellen nun eine Reihe ähnlicher Systeme von je drei Wurzelfunctionen
\[\sqrt{v_a v_{aK}},\quad \sqrt{v_b v_{bK}},\quad \sqrt{v_c v_{cK}}\]
auf, die denselben Bedingungen genügen, wie das erste (was in jedem Falle leicht zu sehen ist), und die zur Definition von Functionen oder Curven höherer Grade führen. Zunächst das folgende:
\[\sqrt{v_{678}v_{59\pi}},\quad \sqrt{v_{139}v_{249}},\quad \sqrt{v_{239}v_{149}}, \tag{II.}\]
dessen Periode
\[K = 1234 = 56789\pi\]
ist. Wenn wir alle drei Grössen mit demselben Factor
\[\sqrt{s_1}\sqrt{s_2}\sqrt{s_3}\sqrt{s_4}\]
multipliciren, und
\[\sqrt{s_1}\sqrt{s_2}\sqrt{s_3}\sqrt{s_4}\sqrt{s_5}\sqrt{v_{678}} = G_{678} \tag{1.}\]
setzen, so erhalten wir statt dessen:
\[G_{678},\quad F_{13}F_{24},\quad F_{23}F_{14}.\]

\NFolio{SC88b}{191}Da nun die \(F\) lineare Ausdrücke sind, so muss \(G\) eine quadratische Function von \(x\), \(y\), \(z\) sein. Die Zusammenstellung zeigt, dass diese quadratische Function in den Punkten 1, 2, 3, 4 verschwindet. Da man aber in der Gleichung 4 mit 5 vertauschen kann, so kann man auch einen zweiten Ausdruck für dieselbe Grösse \(G_{678}\) aufstellen, der im Punkte 5 verschwindet. Beide Ausdrücke müssen identisch sein, da keine quadratische Gleichung zwischen \(x\), \(y\), \(z\) besteht. Es ist daher, wenn \(\alpha\), \(\beta\), \(\gamma\) irgend drei der Indices 1 bis 8 bedeuten und
\[\prod_{\alpha=1}^{8}(\sqrt{s_{\alpha}}) = P, \tag{2.}\]
\[\EqKey{or-eq-523-3}P\frac{\sqrt{v_{\alpha\beta\gamma}}}{\sqrt{s_{\alpha}}\sqrt{s_{\beta}}\sqrt{s_{\gamma}}} = G_{\alpha\beta\gamma} \tag{3.}\]
gesetzt wird, \(G_{\alpha\beta\gamma}\) eine quadratische Function von \(x\), \(y\), \(z\), welche für alle Punkte der Reihe 1 bis 8 verschwindet, die von \(\alpha\), \(\beta\), \(\gamma\) verschieden sind; oder, was dasselbe ist, \(G_{\alpha\beta\gamma} = 0\) ist die Gleichung des Kegelschnitts, welcher durch die fünf von \(\alpha\), \(\beta\), \(\gamma\) verschiedenen Hauptpunkte hindurchgeht. Hierdurch sind, bis auf constante Factoren, 56 Functionen zweiten Grades bestimmt.

Jetzt nehmen wir die Gruppe
\[\sqrt{v_{12\pi}v_{89\pi}},\quad \sqrt{v_{419}v_{428}},\quad \sqrt{v_{519}v_{528}} \tag{III.}\]
mit der Periode 1289. Nun ist nach Formel \Go{or-eq-514-2}{(2.)} in \Go{or-4-s2}{§ 2} und \Go{or-eq-523-3}{(3.)} in diesem Paragraphen:
\[\begin{aligned}\sqrt{v_{419}} &= \frac{F_{14}}{\sqrt{s_1}\sqrt{s_4}}, \\ \sqrt{v_{428}} &= \frac{\sqrt{s_4}\sqrt{s_2}\sqrt{s_8}G_{428}}{P},\end{aligned}\]
folglich
\[\sqrt{v_{419}v_{428}} = \frac{\sqrt{s_2}\sqrt{s_8}}{P\sqrt{s_1}}F_{14}G_{428}.\]
Multiplicirt man also die drei Grössen des Systems mit dem gemeinsamen Factor
\[\frac{P\sqrt{s_1}}{\sqrt{s_2}\sqrt{s_8}}\]
und setzt:
\[\EqKey{or-eq-524-4}\frac{P\sqrt{s_1}}{\sqrt{s_2}}\sqrt{v_{12\pi}} = H_{1,2}, \tag{4.}\] \NFolio{SC88b}{192}so erhält man eine Gleichung von der Form:
\[H_{1,2} = AF_{14}G_{428}+BF_{15}G_{528},\]
wo \(A\) und \(B\) Constanten bedeuten. Beide Terme, aus denen \(H_{1,2}\) gebildet ist, sind kubische Functionen, die im Punkte 1 von der zweiten und ausserdem in 3, 4, 5, 6 und 7 von der ersten Ordnung verschwinden.

\(H_{1,2}\) kann wieder nur auf eine Art als kubische Function von \(x\), \(y\), \(z\) dargestellt werden. Eine Vertauschung des Index 8 mit 7 in der aufgestellten Gleichung zeigt aber, dass dieser Ausdruck auch im Punkte 8 den Werth 0 annehmen muss. \(H_{1,2}\) wird also 0 im Punkte 1 von der zweiten, in 3 bis 8 von der ersten Ordnung und ist hierdurch wiederum, abgesehen von dem constanten Factor, bestimmt. Allgemein ist \(H_{\alpha,\beta} = 0\) diejenige Curve dritter Ordnung, welche durch alle Hauptpunkte mit Ausnahme von \(\beta\) hindurchgeht und in \(\alpha\) einen Doppelpunkt besitzt. Auf diese Weise sind 2.28 specielle Curven dritter Ordnung definirt.

Hier ergiebt sich schon die Gleichung, welche zwischen \(x\), \(y\), \(z\) besteht, und zwar in einer grossen Anzahl verschiedener Formen; alle aber müssen dieselbe ebene Curve darstellen: \(\Phi = 0\) --- wenn der Ausgangspunkt dieser Untersuchung richtig ist. Aus der Gleichung \Go{or-eq-524-4}{(4.)} folgt nämlich:
\[\frac{H_{1,2}}{H_{2,1}} = \frac{s_1}{s_2}; \tag{5.}\]
daher:
\[\EqKey{or-eq-526-6}H_{1,2}H_{2,3}H_{3,1}-H_{2,1}H_{3,2}H_{1,3} = 0. \tag{6.}\]

Diese Gleichung ist vom neunten Grade und kann unmöglich eine identische sein, da \(H_{1,2}\), \(H_{2,3}\) etc. sechs ganz verschiedene und nicht zerfallende Functionen dritten Grades sind. Wenn man \(x\), \(y\), \(z\) als unabhängige Grössen ansieht, so wird das Product
\[H_{1,2}H_{2,3}H_{3,1}\]
in allen acht Hauptpunkten 0 von der dritten Ordnung. Im Punkte 1 z. B. wird \(H_{1,2}\) von der zweiten, \(H_{2,3}\) von der ersten Ordnung 0; in 4 verschwinden alle drei Factoren. Dasselbe gilt von dem andern Product; es ist also \(\Phi = 0\) die Gleichung einer Curve neunter Ordnung mit acht dreifachen Punkten.

Hierdurch allein ist die Curve noch nicht definirt, obgleich der Rang bestimmt ist und nicht grösser als 4 sein kann. Wir wissen: der Rang \NFolio{SC88b}{193}darf auch nicht kleiner als 4 sein. Folglich kann die Curve andere Singularitäten nicht besitzen und speciell \(\Phi\) nicht in Factoren niedrigeren Grades zerfallen. --- Indessen gehen doch aus der Form der Gleichung schon Eigenschaften hervor, welche die Curve besonders charakterisiren.

\(H_{1,2}\) und \(H_{2,1}\) schneiden sich zwar einfach in den Punkten 3 bis 8, aber nicht in 1 und 2. Folglich schneiden sie sich ausser in den Hauptpunkten noch in drei andern Punkten, die ebenfalls auf der Curve neunten Grades liegen müssen. Dies gilt für jedes Functionenpaar \(H_{\alpha,\beta}\), \(H_{\beta,\alpha}\). Es werden also durch niedrigere Gleichungen eine grosse Anzahl von Punkten definirt, die auf der Curve \(\Phi\) liegen.

\Head{\SecKey{4-s4}§ 4.}
Wir betrachten noch die beiden Systeme von gleicher Art, wie die vorigen:
\[\sqrt{v_{123}v_{49\pi}},\quad \sqrt{v_{14\pi}v_{239}},\quad \sqrt{v_{24\pi}v_{139}}; \tag{IV.}\]
\[\sqrt{v_{129}v_{19\pi}},\quad \sqrt{v_{123}v_{13\pi}},\quad \sqrt{v_{124}v_{14\pi}}. \tag{V.}\]
Hier ist nun (Formel \Go{or-eq-524-4}{(4.)} in \Go{or-4-s3}{§ 3} und \Go{or-eq-514-2}{(2.)} in \Go{or-4-s2}{§ 2}):
\[\begin{aligned}\sqrt{v_{14\pi}} &= \frac{\sqrt{s_4}\cdot H_{1,4}}{\sqrt{s_1}\cdot P}, \\ \sqrt{v_{239}} &= \frac{F_{23}}{\sqrt{s_2}\cdot\sqrt{s_3}}.\end{aligned}\]
Folglich führt das erste System, wenn
\[P\sqrt{s_1}\sqrt{s_2}\sqrt{s_3}\sqrt{v_{123}} = J_{123} \tag{1.}\]
gesetzt wird, zu einer Gleichung:
\[J_{123} = AH_{1,4}F_{23}+BH_{2,4}F_{13}. \tag{2.}\]
Ferner ist:
\[\begin{aligned}\sqrt{v_{123}} &= \frac{\sqrt{s_1}\sqrt{s_2}\sqrt{s_3}}{P}G_{123}, \\ \sqrt{v_{13\pi}} &= \frac{\sqrt{s_1}H_{3,1}}{\sqrt{s_3}\cdot P};\end{aligned}\]
folglich:
\[\sqrt{v_{123}}\sqrt{v_{13\pi}} = \frac{s_1\sqrt{s_2}}{P^2}H_{3,1}G_{123}.\] \NFolio{SC88b}{194}Hier ist nun:
\[\frac{P^2\sqrt{v_{129}}}{\sqrt{s_1}\sqrt{s_2}} = K_{12} \tag{3.}\]
zu setzen; dann führt das zweite System zu der Gleichung:
\[K_{12} = CG_{123}H_{3,1}+DG_{124}H_{4,1}. \tag{4.}\]
Auf diese Weise zeigt sich, dass \(J_{123}\) und \(K_{12}\) Functionen vierten und fünften Grades werden. Und zwar sind die Terme, aus denen \(J_{123}\) besteht, 0 von der zweiten Ordnung in 1, 2 und 3, ausserdem von der ersten in 5, 6, 7, 8; diejenigen der Function fünften Grades \(K_{12}\) sind 0 von der zweiten Ordnung in 3, 4, 5, 6, 7, 8, von der ersten in 2. Aus denselben Gründen, wie in den früheren Fällen, folgt, dass \(J_{123}\) auch im Punkte 4, \(K_{12}\) auch in 1 verschwindet. Die Curve vierten Grades \(J_{\alpha\beta\gamma} = 0\) geht also durch alle acht Hauptpunkte hindurch, und zwar sind \(\alpha\), \(\beta\), \(\gamma\) Doppelpunkte; die vom fünften Grade \(K_{\alpha\beta}\) hat alle von \(\alpha\), \(\beta\) verschiedenen Hauptpunkte zu Doppelpunkten, geht aber auch durch \(\alpha\), \(\beta\) selbst hindurch. Beide Curven sind hierdurch bestimmt.

Um das System zu vervollständigen, ist noch die Einführung von acht Functionen sechster Ordnung nothwendig. \(P^2s_{\alpha}\) wird eine Function sechsten Grades, die im Punkte \(\alpha\) von der dritten, in den übrigen von der zweiten Ordnung verschwindet. Man sieht dies aus folgendem System:
\[\sqrt{v_{19\pi}v_{59\pi}},\quad \sqrt{v_{192}v_{592}},\quad \sqrt{v_{193}v_{593}},\quad \sqrt{v_{194}v_{594}}, \tag{VI.}\]
das nicht zu denen der bisher betrachteten Art gehört, aber doch die gemeinsame Periode 15 hat und deshalb durch eine lineare Gleichung verbunden sein muss. Es ist
\[\begin{aligned}\sqrt{v_{19\pi}v_{59\pi}} &= \sqrt{s_1 s_5}, \\ \sqrt{v_{192}} &= \frac{F_{12}}{\sqrt{s_1}\sqrt{s_2}}, \\ \sqrt{v_{592}} &= \frac{\sqrt{s_5}\sqrt{s_2}}{P^2}K_{52};\end{aligned}\]
deswegen kann diese Gleichung auf die Form gebracht werden:
\[P^2s_1 = AF_{12}K_{52}+BF_{13}K_{53}+CF_{14}K_{54}.\]
Hier werden alle Glieder des Aggregats 0 von der dritten Ordnung im Punkte 1 und von der zweiten an allen übrigen Stellen mit Ausnahme von 2\Sic{49}; das ganze Aggregat muss aber natürlich auch an dieser Stelle \NFolio{SC88b}{195}von der zweiten Ordnung verschwinden. Diese ebenfalls bestimmte und nicht zerfallende Function sechsten Grades werden wir mit \(L_{19\pi}\) bezeichnen.

Wenn man nun die ganze Reihe der Functionen ersten bis fünften Grades \(F\), \(G\), \(H\), \(J\), \(K\) betrachtet, so sieht man, dass diese sich paarweise zu Producten ergänzen, Functionen sechsten Grades, die gleichmässig in allen acht Hauptpunkten von der zweiten Ordnung verschwinden. Diese Producte bezeichnen wir gleichfalls mit \(L\). Dem linearen Ausdruck \(F_{\alpha\beta}\) steht auf diese Weise gegenüber die Function fünften Grades \(K_{\alpha\beta}\); in derselben Beziehung stehen \(G_{\alpha\beta\gamma}\) und \(J_{\alpha\beta\gamma}\), endlich die beiden kubischen Functionen \(H_{\alpha,\beta}\) und \(H_{\beta,\alpha}\). Wir setzen
\[\begin{aligned}F_{\alpha\beta}K_{\alpha\beta} &= L_{\alpha\beta 9}, \\ G_{\alpha\beta\gamma}J_{\alpha\beta\gamma} &= L_{\alpha\beta\gamma}, \\ H_{\alpha,\beta}H_{\beta,\alpha} &= L_{\alpha\beta\pi}.\end{aligned}\]
Hierzu kommen noch die acht Functionen \(L_{\alpha 9\pi}\), welche nicht zerfallen, dafür in einem der Hauptpunkte von der dritten anstatt von der zweiten Ordnung verschwinden.

Es giebt aber nur vier linear unabhängige Functionen sechsten Grades, die in acht gegebenen Punkten von der zweiten Ordnung verschwinden; ist
\[X,\quad Y,\quad Z,\quad U\]
ein solches System von vier Functionen sechsten Grades, so können alle 120 Grössen \(L_m\) als lineare Functionen derselben:
\[L_m = A_mX+B_mY+C_mZ+D_mU \tag{5.}\]
dargestellt werden. Dies führt zu der auf dem Kegel liegenden Raumcurve.

Wir fassen jetzt alle Gleichungen zusammen, durch welche die Grössen \(L\) und ihre Factoren ursprünglich definirt sind:
\[\left\{\begin{aligned} &F_{\alpha\beta} = \sqrt{s_{\alpha}}\sqrt{s_{\beta}}\sqrt{v_{\alpha\beta 9}},\quad K_{\alpha\beta} = \frac{P^2\sqrt{v_{\alpha\beta 9}}}{\sqrt{s_{\alpha}}\sqrt{s_{\beta}}},\quad L_{\alpha\beta 9} = F_{\alpha\beta}K_{\alpha\beta}; \\ &G_{\alpha\beta\gamma} = \frac{P\sqrt{v_{\alpha\beta\gamma}}}{\sqrt{s_{\alpha}}\sqrt{s_{\beta}}\sqrt{s_{\gamma}}},\quad J_{\alpha\beta\gamma} = P\sqrt{s_{\alpha}}\sqrt{s_{\beta}}\sqrt{s_{\gamma}}\sqrt{v_{\alpha\beta\gamma}},\quad L_{\alpha\beta\gamma} = G_{\alpha\beta\gamma}J_{\alpha\beta\gamma}; \\ &H_{\alpha,\beta} = \frac{P\sqrt{s_{\alpha}}\sqrt{v_{\alpha\beta\pi}}}{\sqrt{s_{\beta}}},\quad H_{\beta,\alpha} = \frac{P\sqrt{s_{\beta}}\sqrt{v_{\alpha\beta\pi}}}{\sqrt{s_{\alpha}}},\quad L_{\alpha\beta\pi} = H_{\alpha,\beta}H_{\beta,\alpha};\end{aligned}\right. \tag{6.}\]
\[s_{\alpha} = v_{\alpha 9\pi};\quad P^2s_{\alpha} = L_{\alpha 9\pi};\quad P = \prod_{\alpha=1}^{8}(\sqrt{s_{\alpha}}). \tag{7.}\]

\NFolio{SC88b}{196}Die Combination dieser Gleichungen ergiebt zunächst
\[P^2v_m = L_m \tag{8.}\]
für jeden der 120 Indices \(m\); ausserdem verschiedene Formen der Gleichung neunten Grades \(\Phi = 0\). Eine Gruppe derselben haben wir schon betrachtet. Ausserdem ist:
\[L_{\alpha 9\pi}H_{\beta,\alpha} = L_{\beta 9\pi}H_{\alpha,\beta}, \tag{9.}\]
\[J_{\alpha\beta\gamma}K_{\alpha\beta} = F_{\alpha\beta}G_{\alpha\beta\gamma}L_{\gamma 9\pi}, \tag{10.}\]
\[\frac{K_{12}K_{34}K_{56}K_{78}}{F_{12}F_{34}F_{56}F_{78}} = \sqrt[3]{L_{19\pi}L_{29\pi}\ldots L_{89\pi}}. \tag{11.}\]
Die mittlere von diesen Gleichungen zeigt, dass auch die drei Punkte, in denen \(F_{\alpha\beta} = 0\) und \(K_{\alpha\beta} = 0\) sich treffen ausser den Hauptpunkten, auf der Curve neunter Ordnung liegen; ebenso diejenigen drei, welche \(G_{\alpha\beta\gamma} = 0\) und \(J_{\alpha\beta\gamma} = 0\) gemeinsam sind. Endlich kann vermöge der Determinantenausdrücke \(F\), \(G\), \(H\), etc. jeder Quotient
\[\sqrt{\frac{v_a v_b}{v_c v_{abc}}}\]
rational durch die Verhältnisse der Grössen \(x\), \(y\), \(z\) ausgedrückt werden.

Aber es ist bei dieser Darstellung auch evident, dass die Grössen
\[\sqrt{\frac{v_m}{v_n}} = \sqrt{\frac{L_m}{L_n}}\]
Functionen sind, die im Gebilde beständig den Charakter rationaler besitzen und nur an drei Stellen 0, an ebenso vielen unendlich werden; besonders leicht ist dies zu erkennen, wenn \(L_m\) und \(L_n\) zu den zerfallenden Functionen gehören:
\[L_m = QR,\quad L_n = ST.\]
Die Hauptpunkte können dann nicht mitgerechnet werden, weil Zähler und Nenner in diesen von der gleichen Ordnung unendlich\Sic{50} werden; die übrigen Nullpunkte von \(Q\) sind zugleich Nullpunkte von \(R\), weil die Gleichung der Curve immer in der Form
\[QR_1-RQ_1 = 0\]
geschrieben werden kann. Da die Anzahl der Nullpunkte immer drei beträgt, so sind
\[A_mX+B_mY+C_mZ+D_mU = 0\]
die Gleichungen der dreifach berührenden Ebenen derjenigen Raumcurve, deren Coordinaten \(X\), \(Y\), \(Z\), \(U\) sind. Schon hieraus ist zu sehen, dass diese von der sechsten Ordnung sein muss.

\NFolio{SC88b}{197}\Head{\SecKey{4-s5}§ 5.}
In dem Vorhergehenden wurde absichtlich auf die constanten Factoren, mit denen die Functionen \(F\), \(G\), \(H\) etc. als behaftet gedacht werden müssen, keine Rücksicht genommen, weil sich diese Frage einfacher algebraisch oder mit Hülfe elliptischer Functionen erledigen lässt. Auf diese Weise gelangen wir auch zu einer Verification der erhaltenen Resultate, namentlich des wichtigsten Punktes, dass die in verschiedenen Formen auftretenden Beziehungen zwischen \(x\), \(y\), \(z\) doch nur einer einzigen Gleichung äquivalent sind. Die Curve, deren Gleichung \(\Phi = 0\) ist, ist eine den Geometern bekannte; es ist dieselbe, auf welche Herr \emph{Bertini} in seinen Untersuchungen über eindeutige involutorische Transformationen in der Ebene geführt wurde\Fn{\emph{Bertini}, Ricerche sulle trasformazioni univoche involutorie nel piano. Annali di matematica 1877. In einer Anmerkung erwähnt Herr \emph{Bertini}, dass Eigenschaften der Curve schon vorher Herrn \emph{Cremona} bekannt gewesen.}.

Es seien acht Punkte in einer Ebene gegeben, in der Art, dass nicht drei auf einer Geraden, nicht sechs auf einem Kegelschnitt liegen und auch nicht eine Curve dritten Grades gezogen werden kann, welche durch alle acht Punkte hindurchgeht und einen derselben zum Doppelpunkt hat\Fn{Diesen Bedingungen entsprechen diejenigen Determinanten, durch welche sich die Nullwerthe der Theta im vorliegenden Falle am einfachsten ausdrücken lassen.}. Die gewöhnlichen rechtwinkligen Coordinaten dieser acht festen Punkte seien
\[a_1, b_1;\quad a_2, b_2;\quad \ldots\quad a_8, b_8;\]
und \(x\), \(y\) die eines variabeln Punktes.

Wenn man alsdann zunächst die ganzen Functionen dritten Grades von \(x\), \(y\) betrachtet, welche in diesen acht Punkten verschwinden, so lassen sich alle linear-homogen durch zwei unter ihnen, \(A\) und \(B\), ausdrücken. Die Curven \(A = 0\), \(B = 0\), ebenso wie alle des Büschels \(A-\lambda B = 0\) haben dann noch einen neunten Punkt \(a_9\), \(b_9\) gemeinsam, dessen Coordinaten, wie bekannt, rational durch \(a_1\), \(b_1\); \(\ldots\) \(a_9\), \(b_9\)\Sic{51} dargestellt werden können.

Gehen wir nun über zu den Functionen sechsten Grades von \(x\), \(y\), die in den acht gegebenen Punkten von der zweiten Ordnung verschwinden, so sind unter diesen vier linear unabhängige: \(X\), \(Y\), \(Z\), \(U\). Da aber offenbar \(A^2\), \(B^2\) und \(AB\) zu ihnen gehören, so kann man direct
\[X = A^2,\quad Y = AB,\quad Z = B^2\] \NFolio{SC88b}{198}setzen, woraus folgt:
\[Y^2-ZX = 0,\]
d. h.: Wenn man \(X\), \(Y\), \(Z\), \(U\) als homogene Coordinaten eines Raumpunktes betrachtet, so liegt dieser auf einem Kegel zweiten Grades.

Wenn man eine Function dritten Grades bildet, welche im Punkte 1 von der zweiten Ordnung, und ausserdem in den Punkten 3 bis 8 verschwindet, so ist diese unter den angenommenen Voraussetzungen in den Punkten 2 und 9 von 0 verschieden, und sie wird jetzt genau bestimmt sein, wenn wir noch die Bedingung hinzufügen, dass sie in dem Restpunkte 9 den Werth 1 erhalten soll. Diese unzweideutig definirte Function nennen wir jetzt \(H_{1,2}\). In gleicher Weise denken wir uns die ganze Gruppe
\[H_{1,2},\quad H_{1,3},\quad H_{2,1}\quad \text{ etc.}\]
bestimmt. Das Product
\[H_{1,2}H_{2,1} = L_{12\pi}\]
besitzt dann im Punkte 9 ebenfalls den Werth 1. Da es linear durch \(U\), \(A^2\), \(AB\), \(B^2\) darstellbar sein muss, \(A\) und \(B\) aber im Punkte 9 verschwinden, so muss auch \(U\) im Punkte 9 einen von 0 verschiedenen Werth besitzen, den wir \(= 1\) annehmen können.

Wir setzen jetzt
\[\frac{A}{B} = \lambda.\]
Indem wir dem \(\lambda\) einen festen Werth beilegen, wird der Punkt \(x\), \(y\) auf eine Curve dritten Grades
\[G = A-\lambda B = 0\]
beschränkt, die --- specielle Werthe von \(\lambda\) ausgeschlossen --- ohne Singularität und deshalb vom Range 1 ist. Führt man eine neue Variable \(u\) ein durch die Differentialgleichung
\[du = \frac{dx}{\frac{\partial G}{\partial y}},\]
so werden \(x\) und \(y\) elliptische Functionen dritten Grades von \(u\), welche in denselben drei Punkten unendlich sind. Die Summe dieser drei Werthe des \(u\), für welche \(x\) und \(y\) unendlich werden, sei \(c\); ferner seien
\[u_1,\quad u_2,\quad \ldots\quad u_9\]
diejenigen Werthe, welche \(u\) in den auf der Curve liegenden Punkten \NFolio{SC88b}{199}\(a_1\), \(b_1\); \(\ldots\) \(a_9\), \(b_9\) erhält. \(A\) und \(B\) sind dann proportional einer elliptischen Function neunten Grades \(f(u)\), welche für \(u = u_1\), \(u_2\), \(\ldots\) \(u_9\) verschwindet und für diejenigen Werthe, für welche \(x\), \(y\) unendlich werden, von der dritten Ordnung unendlich gross wird. Es muss daher
\[u_1+u_2+u_3+\cdots+u_9 = 3c\]
sein. Um diese elliptische Function vollständig zu bestimmen, nehmen wir an, dass ihre Ableitung für \(u = u_9\) den Werth 1 erhält:
\[f'(u_9) = 1.\]

\Head{\SecKey{4-s6}§ 6.}
\(H_{1,2}\) wird nun ebenfalls eine elliptische Function neunten Grades, die für dieselben Werthe unendlich wird wie \(f(u)\) und von derselben Ordnung. Von den Nullwerthen sind acht unmittelbar gegeben; es wird nämlich \(H_{1,2} = 0\) für \(u = u_1\) von der zweiten Ordnung; ausserdem von der ersten für \(u = u_3\), \(u_4\), \(\ldots\) \(u_8\). Der Quotient
\[\frac{H_{1,2}}{f(u)} = \psi_{1,2}(u) \tag{1.}\]
ist daher eine elliptische Function zweiten Grades, welche unendlich wird für \(u = u_9\) und \(u = u_2\), 0 für \(u = u_1\); sie muss deswegen ausserdem noch 0 werden für \(u = u_2+u_9-u_1\). Da für \(u = u_9\)
\[H_{1,2} = 1,\quad f(u) = 0,\quad f'(u) = 1\]
wird, so ist
\[(u-u_9)\psi_{1,2}(u) = 1 \text{ für } u = u_9.\]
Wenn wir jetzt das Product bilden:
\[\psi_{1,2}(u)\psi_{2,1}(u) = \chi_{12}(u), \tag{2.}\]
so heben sich die Null- und Unendlichkeitswerthe \(u_1\) und \(u_2\) gegenseitig auf; wir erhalten wieder eine Function zweiten Grades, deren Entwickelung in der Nähe der Stelle \(u_9\) anfängt mit
\[\frac{1}{(u-u_9)^2}\]
und welche 0 wird für
\[u-u_9 = u_2-u_1 \text{ und } u-u_9 = u_1-u_2.\]
Diese lässt sich also durch die \emph{Weierstrass}sche Grundfunction \(\wp(u)\) in folgender \NFolio{SC88b}{200}Weise darstellen:
\[\chi_{12}(u) = \wp(u-u_9)-\wp(u_1-u_2). \tag{3.}\]
Somit ergiebt sich:
\[\EqKey{or-eq-546-4}L_{12\pi} = H_{1,2}H_{2,1} = f^2\{\wp(u-u_9)-\wp(u_1-u_2)\}. \tag{4.}\]
In ähnlicher Weise lassen sich die übrigen Grössen \(L_m\) darstellen.

Bilden wir jetzt das Product
\[\psi_{1,2}(u)\psi_{2,3}(u)\psi_{3,1}(u) = \psi_{1,2,3}(u), \tag{5.}\]
so wird dieses für \(u = u_1\), \(u_2\), \(u_3\) ebenfalls weder 0 noch \(\infty\); denn es wird zwar \(\psi_{3,1} = \infty\) für \(u = u_1\), für denselben Werth aber der erste Factor \(\psi_{1,2} = 0\). Somit ist dies eine Function dritten Grades, welche \(\infty\) wird für \(u = u_9\) wie
\[\frac{1}{(u-u_9)^3},\]
und 0 für \(u-u_9 = u_2-u_1\), \(u_3-u_2\), \(u_1-u_3\). Diese muss sich deshalb darstellen lassen in der Form
\[\psi_{1,2,3}(u) = -\frac{1}{2}\wp'(u-u_9)+a\wp(u-u_9)+b,\]
wo \(a\), \(b\) von \(u\) unabhängig sind.

Vertauschen wir zwei Indices, z. B. 1, 2, so erhalten wir eine Function, die sich in der gleichen Form darstellen lassen muss, die aber für die entgegengesetzten Werthe von \(u-u_9\):
\[u_1-u_2,\quad u_3-u_1,\quad u_2-u_3\]
verschwindet. Somit müssen für diese die Coefficienten \(a\), \(b\) entgegengesetzte Werthe erhalten. Daraus folgt:
\[\psi_{1,2,3}(u)+\psi_{2,1,3}(u) = -\wp'(u-u_9) \tag{6.}\]
oder:
\[\EqKey{or-eq-548-7}H_{1,2}H_{2,3}H_{3,1}+H_{2,1}H_{3,2}H_{1,3} = -f^3\wp'(u-u_9). \tag{7.}\]
Aus dieser Gleichung geht hervor, dass der Ausdruck auf der linken Seite, den wir jetzt als rationale Function der unabhängigen Grössen \(x\), \(y\) mit \(\Phi(x,y)\) bezeichnen können, ungeändert bleibt, wenn wir die Indices oder Punkte 1, 2, 3 durch irgend welche anderen der Reihe 1 bis 8 ersetzen. Die Identität ist für einen willkürlichen Werth von \(\lambda\), somit für jeden Punkt der Ebene erwiesen. Wenn in Bezug auf das Vorzeichen die Gleichung nicht in Uebereinstimmung ist mit der Formel \Go{or-eq-526-6}{(6.)} in \Go{or-4-s3}{§ 3}, so ist der Grund hierfür natürlich in dem Umstande zu suchen, dass wir hier besondere --- \NFolio{SC88b}{201}und zwar genauere --- Festsetzungen über die constanten Factoren der Functionen \(H\) getroffen haben.

Wir nehmen als Anfangspunkt des Integrals \(u\) den Punkt 9, sodass \(u_9 = 0\) ist.

Den Gleichungen \Go{or-eq-546-4}{(4.)} und \Go{or-eq-548-7}{(7.)} können wir dann folgende Form geben:
\[\EqKey{or-eq-550-8}\frac{L_{12\pi}}{B^2} = m\wp(u)+m', \tag{8.}\]
\[\EqKey{or-eq-550-9}\frac{\Phi(x,y)}{B^3} = n\wp'(u), \tag{9.}\]
wo \(m\), \(m'\) und \(n\) von \(u\) unabhängig sind, und zwar \(m\), \(n\) von 0 verschieden. In der Gleichung \Go{or-eq-550-8}{(8.)} können wir \(L_{12\pi}\) ersetzen durch irgend eine Function \(U\) sechsten Grades, die in den acht festen Punkten von der zweiten Ordnung verschwindet, aber nicht im Punkte 9, denn es ist dann \(L_{12\pi}\) identisch mit einer linearen Function von \(U\), \(A^2\), \(B^2\), \(AB\); das Verhältniss \(A : B\) aber constant für die Punkte der Curve \(G\). Es ist also auch:
\[\EqKey{or-eq-550-10}\frac{U}{B^2} = c\wp(u)+c', \tag{10.}\]
wo \(c\) und \(c'\) als Constanten zu betrachten sind, unter der Voraussetzung, dass der Quotient
\[\frac{A}{B} = \lambda\]
nicht variirt wird.

Diejenigen Punkte der Curve \(G\), in denen diese zusammentrifft mit der Curve neunter Ordnung, abgesehen von den Hauptpunkten, sind durch die Gleichung \(\wp'(u) = 0\) definirt. Diese Gleichung kann, zufolge \Go{or-eq-550-10}{(10.)}, ersetzt werden durch:
\[\EqKey{or-eq-551-11}d\left(\frac{U}{B^2}\right) = 0, \tag{11.}\]
welche gilt, wenn \(\frac{A}{B}\) nicht variirt, d. h.
\[\EqKey{or-eq-551-12}d\left(\frac{A}{B}\right) = 0 \tag{12.}\]
angenommen wird. Nun sind \(\frac{A}{B}\) und \(\frac{U}{B^2}\) rationale Functionen von \(x\) und \(y\); die Gleichung der Curve neunten Grades wird also erhalten, indem man \(dx\), \(dy\) aus \Go{or-eq-551-11}{(11.)} und \Go{or-eq-551-12}{(12.)} eliminirt:
\NFolio{SC88b}{202}\[\begin{vmatrix} A & B & 2U \\ \frac{\partial A}{\partial x} & \frac{\partial B}{\partial x} & \frac{\partial U}{\partial x} \\[7pt] \frac{\partial A}{\partial y} & \frac{\partial B}{\partial y} & \frac{\partial U}{\partial y} \end{vmatrix} = 0. \tag{13.}\]
Noch symmetrischer wird diese Gleichung, wenn man wieder homogene Coordinaten \(x\), \(y\), \(z\) einführt:
\[\begin{vmatrix} \frac{\partial A}{\partial x} & \frac{\partial B}{\partial x} & \frac{\partial U}{\partial x} \\[7pt] \frac{\partial A}{\partial y} & \frac{\partial B}{\partial y} & \frac{\partial U}{\partial y} \\[7pt] \frac{\partial A}{\partial z} & \frac{\partial B}{\partial z} & \frac{\partial U}{\partial z} \end{vmatrix} = 0. \tag{14.}\]

Zu der Gleichung der auf dem Kegel
\[XZ = Y^2\]
gelegenen Raumcurve sechster Ordnung, deren 120 dreifach berührende Ebenen durch die linearen Ausdrücke \(L_m\) bestimmt werden, kann man auf folgende Weise gelangen.

Es giebt im Ganzen 22 linear unabhängige Functionen achtzehnten Grades von \(x\), \(y\), welche in den acht Hauptpunkten von der sechsten Ordnung verschwinden. Davon lassen sich 16 bilden als kubische Functionen von \(U\), \(A^2\), \(B^2\), \(AB\); sieben andere sind:
\[\Phi^2;\quad \Phi UA,\quad \Phi UB,\quad \Phi A^3,\quad \Phi A^2B,\quad \Phi AB^2,\quad \Phi B^3.\]
Zwischen diesen 23 Ausdrücken muss also identisch eine lineare homogene Gleichung mit constanten Coefficienten bestehen. Indem wir denjenigen Theil des Aggregats, welcher eine kubische Form von \(U\), \(A^2\), \(AB\), \(B^2\) ist, als \(M(U; A, B)\) bezeichnen, können wir dieser Gleichung die Form geben:
\[\EqKey{or-eq-553-15}M(U; A, B) = c\Phi^2+\Phi N(U; A, B), \tag{15.}\]
wo \(N\) ebenfalls einen ganzen rationalen Ausdruck bedeutet.

Beschränkt man jetzt \(x\), \(y\) auf eine willkürliche Curve des Büschels --- also den Raumpunkt auf eine Gerade des Kegels ---, so geht durch die Formeln \Go{or-eq-550-9}{(9.)} und \Go{or-eq-550-10}{(10.)} die Gleichung \Go{or-eq-553-15}{(15.)} über in eine Relation zwischen \(\wp(u)\), \(\wp'(u)\), welche in Bezug auf \(\wp'(u)\) quadratisch, in Bezug auf \(\wp(u)\) vom dritten Grade ist. Dies kann keine andere sein, als die Differentialgleichung für \(\wp'(u)\). Hieraus folgt, dass der Term \(\Phi N\), welcher linear in \(\wp'(u)\) wird, \NFolio{SC88b}{203}identisch verschwinden muss für jeden Werth von \(\lambda\). Man kann deswegen direct
\[\Phi^2 = M(U; A, B)\]
setzen. --- Es giebt, wenn wir von constanten Factoren absehen, keine andere ganze rationale Function von \(x\), \(y\), für welche eine solche Identität sich aufstellen liesse. Denn, wäre auch
\[\Phi_1^2 = M_1(U; A, B),\]
wo \(M_1\) gleichfalls eine kubische Form von \(U\), \(A^2\), \(B^2\), \(AB\) bedeutet, so müsste auch \(\Phi_1\) in den acht Hauptpunkten von der dritten Ordnung verschwinden. Daraus würde folgen, dass sich \(\Phi_1\) in der Form
\[\Phi_1 = c\Phi+N_1(U; A, B)\]
darstellen liesse, wo \(N_1\) einen Ausdruck bedeutet von derselben Art wie der oben mit \(N\) bezeichnete. Wir hätten dann für \(\Phi\) eine Gleichung
\[2c\Phi N_1 = M_1-c^2M-N_1^2,\]
die unmöglich ist, ausser für \(N_1 = 0\). --- Dies giebt eine Methode, algebraisch zugleich die ebene und die entsprechende Raumcurve zu definiren:

\emph{Wenn man vier linear unabhängige homogene Functionen sechsten Grades von \(x\), \(y\), \(z\) aufstellt:}
\[X,\quad Y,\quad Z,\quad U,\]
\emph{die in acht festen Punkten unabhängiger Lage von der zweiten Ordnung verschwinden, so besteht zwischen ihnen zunächst identisch eine quadratische Gleichung mit verschwindender Determinante (also die eines Kegels):}
\[K = 0.\]
\emph{Unter den rationalen Functionen von \(x\), \(y\), \(z\) giebt es dann eine --- durch diese Bedingung bis auf einen constanten Factor bestimmte --- deren Quadrat sich als ganze kubische Function von \(X\), \(Y\), \(Z\), \(U\) darstellen lässt:}
\[\{\Phi(x, y, z)\}^2 = M(X, Y, Z, U).\]
\emph{Dieselbe ist der gemeinsame Theiler der vier Functional-Determinanten von \(X\), \(Y\), \(Z\), \(U\). Diejenigen speciellen linearen Ausdrücke in \(X\), \(Y\), \(Z\), \(U\), welche, als abhängig von \(x\), \(y\), \(z\) betrachtet, zerfallen in die Factoren \(F_{\alpha\beta}\), \(K_{\alpha\beta}\); \(G_{\alpha\beta\gamma}\), \(J_{\alpha\beta\gamma}\); \(H_{\alpha,\beta}\), \(H_{\beta,\alpha}\) oder endlich in einem der acht Punkte von der dritten Ordnung Null werden, definiren die 120 dreifach berührenden Ebenen der auf dem Kegel \(K = 0\) gelegenen Raumcurve sechster Ordnung \(M = 0\).}

\Right{Zürich, den 5. Februar 1887.}
\selectlanguage{german}\frenchspacing
\UnitStart{5}{No. 5}{5. Der Picard’sche Satz (1904)}
\Source{\emph{Sitzungsber.\ Preuss.\ Akad.\ Wiss.} (1904), pp.~1244--1262}
\PaperTitle{\NFolio{SC04}{1244}Über den Picard'schen Satz und die Borel'schen Ungleichungen.}
\Center{Von F. \Name{Schottky}.}
\noindent Für den bekannten \Name{Picard}'schen Satz über die Werte einer Function in der Nähe einer wesentlich singulären Stelle enthalten die folgenden Betrachtungen einen Beweis, der nur auf dem \Name{Cauchy}'schen Theorem beruht. Man wird sofort sehen, dass dieser Beweis bis zum Schluss von \Go{or-5-s2}{§ 2} nichts Anderes ist, als eine genauere in manchen Punkten abgeänderte Fassung desjenigen, den Hr. \Name{Borel} in den Comptes rendus von 1896 gegeben hat. Aber die genauere Formulirung der \Name{Borel}schen Ungleichungen ist nöthig, um die Untersuchung bis zum Ende zu führen.

\Head{\SecKey{5-s1}§ 1.}
In der Ebene der complexen Grösse \(x\) seien um den Punkt \(x_0\) zwei concentrische Kreise mit den Radien \(r\) und \(r'\) beschrieben. Die Fläche des grösseren Kreises mit dem Radius \(r\) werde mit \(K\), die des kleineren mit \(K'\) bezeichnet; dabei sollen die Punkte der begrenzenden Kreislinien zu diesen Flächen mit hinzugerechnet werden. Ferner bezeichnen wir mit \(q\) den aus den Radien gebildeten Quotienten:
\[\frac{r+r'}{r-r'} = q.\]

Ist \(F(x) = X+Yi\) eine Function, die sich in der Fläche \(K\) überall regulär verhält, \(X_0+Y_0i\) ihr Werth im Mittelpunkt, und \(x'\) irgend ein Punkt im Innern von \(K\), so ist nach dem \Name{Cauchy}'schen Satze:
\[\int(X+Yi)d\log\left(\frac{(x-x')^2}{x-x_0}\right) = 2\pi i\left(2F(x')-X_0-Y_0i\right),\]
wenn die Integration im positiven Sinne über die Grenze von \(K\) erstreckt wird. Ist dagegen \(x''\) ein Punkt ausserhalb \(K\), so ist:
\[\int(X+Yi)d\log\left(\frac{(x-x'')^2}{x-x_0}\right) = -2\pi i(X_0+Y_0i).\]

\NFolio{SC04}{1245}Nehmen wir in dieser zweiten Gleichung \(x''\) an als den Bildpunkt des vorigen Punktes \(x'\) in Bezug auf den Kreis, der die Fläche \(K\) begrenzt. Vertauschen wir dann in ihr alle vorkommenden complexen Grössen durch die conjugirten --- also speciell \(x-x_0\) und \(x''-x_0\) durch:
\[\frac{r^2}{x-x_0} \text{ und } \frac{r^2}{x'-x_0},\]
so geht
\[\frac{(x-x'')^2}{x-x_0} \text{ in Const. } \frac{(x-x')^2}{x-x_0}\]
über. Also erhalten wir:
\[\int(X-Yi)d\log\left(\frac{(x-x')^2}{x-x_0}\right) = 2\pi i(X_0-Y_0i).\]
Addirt man diese Gleichung zur ersten, so folgt:
\[\int Xd\log\left(\frac{(x-x')^2}{x-x_0}\right) = 2\pi i\left(F(x')-Y_0i\right),\]
oder, wenn wir \(x-x_0 = re^{i\phi}\) einführen:
\[2\pi F(x') = 2\pi iY_0+\int\limits_{0}^{2\pi}\left(\frac{x+x'-2x_0}{x-x'}\right)Xd\phi.\]
Lässt man speciell \(x'\) mit \(x_0\) zusammenfallen, so ergiebt sich hieraus die bekannte Formel:
\[\int\limits_{0}^{2\pi}Xd\phi = 2\pi X_0.\]
Die aufgestellte Gleichung löst die Aufgabe, den Werth einer Function für das Innere eines Kreises zu bestimmen, wenn der ihres reellen Theiles auf der Grenze und ihres imaginären Theiles im Mittelpunkte gegeben ist. Sie liesse sich leicht erweitern; statt des Mittelpunktes könnte man einen beliebigen Punkt, statt des Kreises irgend ein Gebiet nehmen, dessen Abbildung auf die Kreisfläche bekannt ist. --- Wir benutzen die Formel, um eine Ungleichung aufzustellen. Zunächst ergiebt sich:
\[2\pi|F(x')|<2\pi|Y_0|+\int\limits_{0}^{2\pi}\left|\frac{x+x'-2x_0}{x-x'}\right||X|d\phi.\]

Nehmen wir jetzt an, dass der Punkt \(x'\) der kleineren Fläche \(K'\) angehört. Da alsdann \(|x-x_0| = r\), \(|x'-x_0| \leqq r'\) ist, so haben wir:
\[\left|\frac{x+x'-2x_0}{x-x'}\right| \leqq \frac{r+r'}{r-r'}.\] \NFolio{SC04}{1246}Folglich ist:
\[2\pi|F(x')|<2\pi|Y_0|+q\int\limits_{0}^{2\pi}|X|d\phi.\]
Es zeigt sich also, dass in der ganzen Fläche \(K'\) der absolute Werth der Function \(F(x)\) kleiner ist als \(A+Bq\), wo \(A\) und \(B\) zwei von \(r'\) unabhängige Grössen bedeuten:
\[A = |Y_0|,\quad 2\pi B = \int\limits_{0}^{2\pi}|X|d\phi.\]

Wir nehmen jetzt eine Function \(u\) von \(x\) an, die in der Fläche \(K\) regulär ist, die ausserdem in keinem Punkte von \(K\) verschwindet, und setzen \(F(x) = \log(u)\).

Der Ausdruck \(\log(u)\) hat, wenn \(u\) eine beliebig gegebene Grösse bedeutet, unendlich viele Werthe, die sich unter einander um Vielfache von \(2\pi i\) unterscheiden. Unter diesen ist einer, \(\xi+\eta i\), dessen zweite Coordinate der Bedingung \(-\pi<\eta \leqq \pi\) genügt; einen solchen Werth \(\xi+\eta i\) nennen wir einen reducirten. Da bei allen nicht reducirten Werthen von \(\log(u)\) die zweite Coordinate absolut genommen grösser oder gleich \(\pi\) ist, so ist der reducirte Werth, absolut genommen, der kleinste.

Für reducirte Werthe der Logarithmen besteht immer die Gleichung
\[\left|\log\left(\frac{1}{u}\right)\right| = |\log(u)|.\]
Denn es sei \(\xi+\eta i\) der reducirte Werth von \(\log(u)\); ist \(\eta\) von \(\pi\) verschieden, so ist zugleich \(-\xi-\eta i\) der reducirte Werth von \(\log\left(\frac{1}{u}\right)\); ist aber \(\eta = \pi\), so ist
\[\log(u) = \xi+\pi i,\quad \log\left(\frac{1}{u}\right) = -\xi+\pi i.\]

Wenn \(u\) eine Function von \(x\) ist, so stellt der Ausdruck \(\log(u)\) unendlich viele Functionen von \(x\) dar; es kann z. B. \(\log(e^x)\) ebenso gut \(x\), wie \(x+2\pi i\) sein. Nehmen wir speciell an, dass \(u\) eine in der Fläche \(K\) reguläre und an keiner Stelle von \(K\) verschwindende Function ist. Dann giebt der Ausdruck \(\log(u)\) unendlich viele in \(K\) reguläre Functionen, die sich von einander um Vielfache von \(2\pi i\) unterscheiden.

Wir wählen aus ihnen diejenige ganz bestimmte, \(F(x) = \log(u)\), aus, deren Werth im Mittelpunkte, \(X_0+Y_0i\), ein reducirter ist. Dann haben wir:
\NFolio{SC04}{1247}\[\begin{gathered}A = |Y_0| \leqq \pi \\ 2\pi B = \int\limits_{0}^{2\pi}|X|d\phi,\quad X = \log|u|.\end{gathered}\]

Setzen wir voraus, dass in der Fläche \(K\) weder \(|u|\) noch \(\left|\frac{1}{u}\right|\) den Werth \(M\) übersteigt, dann ist in dieser ganzen Fläche, also auch auf der Peripherie, \(|X| \leqq \log(M)\), somit auch:
\[B \leqq \log(M).\]

Setzen wir aber statt dessen nur voraus, dass \(|u|\) in der Fläche \(K\) den Werth \(M\) nicht übersteigt, ferner, dass \(M \geqq 1\) ist, und dass im Mittelpunkte \(|u| \geqq m\) ist, so können wir ebenfalls einen Werth angeben, der grösser als \(B\) ist. Da \(\int\limits_{0}^{2\pi}Xd\phi = 2\pi X_0\) ist, so können wir schreiben:
\[2\pi(B+X_0) = \int\limits_{0}^{2\pi}(|X|+X)d\phi.\]
Nun ist \(|X|+X = 0\) oder \(2\log|u|\), je nachdem \(X = \log|u|\) negativ oder positiv ist, in jedem Falle also kleiner oder gleich \(2\log M\); wir erhalten daher:
\[B+X_0<2\log(M),\]
und da \(X_0 \geqq \log(m)\) ist:
\[B<2\log\left(\frac{M}{\sqrt{m}}\right).\]

Wir können demnach, je nachdem wir die eine oder die andere Voraussetzung machen, zwei verschiedene Sätze aufstellen.

\Sp{\(u\) möge eine in der Fläche \(K\) nirgends verschwindende reguläre Function sein, und \(\log(u)\) so definirt, dass es im Mittelpunkte einen reducirten Werth hat. Dann gilt Folgendes:}

\SecKey{5-tI}\Sp{I. Wenn in der Fläche \(K\) weder \(|u|\) noch \(\left|\frac{1}{u}\right|\) den Werth \(M\) übersteigt, so ist in der Fläche \(K'\):}
\[|\log(u)|<\pi+q\log(M).\]

\SecKey{5-tII}\Sp{II. Wenn \(|u|\) in der Fläche \(K\) einen Werth \(M\) nicht übersteigt, der grösser oder gleich 1 ist, und wenn im Mittelpunkte \(|u| \geqq m\) ist, so ist in der Fläche \(K'\):}
\[|\log(u)|<\pi+2q\log\left(\frac{M}{\sqrt{m}}\right).\]

\NFolio{SC04}{1248}Die Logarithmen, die auf der rechten Seite dieser Ungleichungen vorkommen, sind natürlich reelle, und zwar positive Werthe.

Wir fügen noch einen dritten Hülfssatz hinzu:

\SecKey{5-tIII}\Sp{III. Sind \(z\), \(a\), \(b\), \(c\) irgend vier verschiedene reelle oder complexe Grössen, und ist}
\[w = \log\left(\frac{z-a}{z-c}\cdot\frac{b-c}{b-a}\right)\]
\Sp{der reducirte Werth dieses Logarithmus, so ist}
\[\log\left|\frac{z-a}{z-b}\cdot\frac{c-b}{c-a}\right|\begin{aligned} &<1, \text{ wenn } |w| \geqq 1, \\ &<2+|\log(w)|, \text{ wenn } |w|<1 \text{ ist.}\end{aligned}\]
\Sp{Dies gilt, auch wenn für \(\log(w)\) ein ganz beliebiger von den unendlich vielen Werthen dieses Ausdrucks genommen wird.}

Denn man kann setzen:
\[\frac{z-a}{z-b}\cdot\frac{c-b}{c-a} = t,\quad \frac{z-a}{z-c}\cdot\frac{b-c}{b-a} = \frac{t}{t-1}.\]
Daraus folgt:
\[w = \log\left(\frac{t}{t-1}\right),\quad t = \frac{1}{1-e^{-w}}.\]
Ist \(|t|>1\), so wird der reducirte Logarithmus \(w\) dargestellt durch eine Potenzreihe von \(\frac{1}{t}\), ohne constantes Glied und mit lauter positiven Coefficienten. Es ist daher:
\[|w| \leqq \log\left(\frac{e}{e-1}\right) \text{ für } |t| \geqq e.\]
Dieser Werth ist aber kleiner als 1. Soll demnach \(|w| \geqq 1\) sein, so muss nothwendig \(|t|<e\), \(\log|t|<1\) sein.

Setzen wir ferner:
\[e^w = 1+w+wf(w),\]
so ist wieder \(f(w)\) eine Potenzreihe von \(w\) mit positiven Coefficienten; daher:
\[|f(w)|<f(1) \text{ für } |w|<1.\]
Nun ist aber \(f(1) = e-2\); folglich:
\[|f(w)|<e-2,\quad |1+f(w)|>3-e.\]
Da die Zahl \(e\) zwischen \(2\frac{1}{2}\) und \(2\frac{3}{4}\) liegt, so ist \(3-e>e^{-2}\). Somit ergiebt sich:
\[|e^w-1|>\left|\frac{w}{e^2}\right|\] \NFolio{SC04}{1249}und durch Vertauschung von \(w\) mit \(-w\):
\[|1-e^{-w}|>\left|\frac{w}{e^2}\right| \text{ für } |w|<1.\]
Es ist daher, wenn \(|w|<1\) ist:
\[\begin{gathered}|t|<\left|\frac{e^2}{w}\right|, \\ \log|t|<2-\log|w|;\end{gathered}\]
und da \(\log|w|\) der reelle Theil von \(\log(w)\) ist, a fortiori:
\[\log|t|<2+|\log(w)|,\]
gleichviel, wie der imaginäre Theil dieses Logarithmus gewählt ist. --- Damit ist \Go{or-5-tIII}{Satz III} vollständig bewiesen.

\Head{\SecKey{5-s2}§ 2.}
Jetzt möge eine Function \(z\) angenommen werden, die sich in der Fläche \(K\) wie eine rationale verhält und drei gegebene Werthe \(a\), \(b\), \(c\) in keinem Punkte der Fläche annimmt. Über das Verhalten von \(z\) ausserhalb des Kreises setzen wir nichts voraus.

Wir bilden zunächst die sechs linearen Functionen von \(z\), die für \(z = a\), \(b\), \(c\) in irgend einer Reihenfolge die Werthe 0, 1, \(\infty\) annehmen:
\[\frac{z-a}{z-b}\cdot\frac{c-b}{c-a} = (z, a, b, c), \text{ u. s. f.} \tag*{I.}\]
und hiervon die Logarithmen:
\[\log(z, a, b, c),\quad \log(z, b, a, c), \text{ u. s. f.} \tag*{II.}\]
Die erste Reihe besteht aus sechs Functionen von \(x\), die in der Fläche \(K\) regulär sind und ebensowenig die Werthe 0, 1 wie den Werth \(\infty\) annehmen. Die zweite Reihe enthält wegen der Vieldeutigkeit des Logarithmus unendlich viele Functionen. Alle sind regulär und verschwinden an keiner Stelle von \(K\); denn aus einer Gleichung \(\log(u) = 0\) würde \(u = 1\) folgen. Aber die reducirten Werthe dieser sechs Logarithmen sind in jedem Punkte von \(K\) völlig bestimmte von 0 verschiedene Grössen, und die absoluten Beträge davon sind paarweise einander gleich, weil
\[(z, a, b, c)(z, b, a, c) = 1\]
ist. Wir denken uns für den Mittelpunkt \(x_0\) diese absoluten Beträge der reducirten Werthe aufgestellt und bezeichnen den kleinsten der drei positiven Werthe, die man so erhält, mit \(n\). Wir können dann sagen, dass im Punkte \(x_0\) jede der unendlich vielen Functionen der zweiten Reihe absolut genommen grösser oder gleich \(n\) ist.

\NFolio{SC04}{1250}Ferner führen wir folgende Bezeichnungen ein. \(M\) sei der grösste Werth, den die absoluten Beträge der sechs Functionen \((z,\penalty300  a,\penalty300  b,\penalty300  c)\) u. s. w. in der Fläche \(K\) annehmen, \(M'\) die entsprechende Zahl für die Fläche \(K'\). \(N\) sei der grösste Werth, den die absoluten Beträge der sechs Functionen \(\log(z,\penalty300  a,\penalty300  b,\penalty300  c)\) u. s. w. in der Fläche \(K\) annehmen, wenn wir sie so definiren, dass sie im Punkte \(x_0\) einen reducirten Werth erhalten, und wiederum \(N'\) die entsprechende Zahl für die Fläche \(K'\).

Eine erste Beziehung zwischen den so definirten Grössen erhalten wir unmittelbar aus dem \Go{or-5-tI}{Hülfssatz I}. Es sei \(u\) eine der Functionen \((z,\penalty300  a,\penalty300  b,\penalty300  c)\) u. s. w. Da \(\frac{1}{u}\) derselben Reihe angehört, so ist \(\left|\frac{1}{u}\right|\) ebenso wie \(|u|\) in der ganzen Fläche \(K\) kleiner oder gleich \(M\). Daher ist in der Fläche \(K'\) jede der Grössen \(|\log(z,\penalty300  a,\penalty300  b,\penalty300  c)|\) und auch ihr Maximalwerth \(N'\), kleiner als \(\pi+q\log(M)\):
\[N'<\pi+q\log(M).\]

Eine zweite Beziehung ergiebt sich durch ein eigenthümliches Verfahren, das in \Go{or-5-s3}{§ 3} wiederkehrt. Wir nehmen in einem Gebiet einen beliebigen Punkt \(x'\) an und beweisen mit Hülfe von Functionen der Variabeln \(x\), die von der Lage des Punktes \(x'\) abhängig sind, für diesen Punkt eine Relation, in der die Hülfsfunctionen nicht vorkommen; dann muss natürlich diese Relation nicht nur für den Punkt \(x'\), sondern für das ganze Gebiet bestehen.

Sei demnach \(x'\) irgend ein Punkt der Fläche \(K'\). Wir bilden \(\log(z,\penalty300  a,\penalty300  c,\penalty300  b)\). Wird diese Function so definirt, dass sie im Punkte \(x_0\) einen reducirten Werth hat, so nennen wir sie \(v\); definiren wir sie aber so, dass sie in \(x'\) einen reducirten Werth hat, so wollen wir sie mit \(w\) bezeichnen. \(w\) ist möglicherweise mit \(v\) identisch, aber nicht nothwendig; sicher ist nur, dass die Differenz beider eine Constante von der Form \(2k\pi i\) ist, wo \(k\) eine ganze Zahl bedeutet. \(v\) und \(w\) sind in der Fläche \(K\) reguläre nicht verschwindende Functionen; im Punkte \(x_0\) sind beide absolut genommen grösser oder gleich \(n\); in der ganzen Fläche \(K\) ist \(|v| \leqq N\), während dies für \(|w|\) nicht feststeht. Ausserdem führen wir \(\log(w)\) ein, und zwar so, dass \(\log(w)\) im Punkte \(x_0\) einen reducirten Werth erhält.

Der Werth von \(w\) im Punkte \(x'\) ist identisch mit dem reducirten Werthe von
\[\log\left(\frac{z-a}{z-c}\frac{b-c}{b-a}\right)\]
in diesem Punkte. Machen wir zunächst die Voraussetzung, dass dieser Werth, absolut genommen, kleiner als 1 ist.

\NFolio{SC04}{1251}Dann folgt aus dem dritten Hülfssatz:
\[\log\left|\frac{z-a}{z-b}\cdot\frac{c-a}{c-b}\Sic{52}\right|<2+|\log(w)| \text{ im Punkte } x'.\]

Da ferner \(|v-w\Sic{53} \leqq |v|+|w|\), und \(|v|\) in der ganzen Fläche \(K\) kleiner oder gleich \(N\), \(|w|\) aber im Punkte \(x'\) kleiner als 1 ist, so ist der Betrag dieser constanten Differenz \(v-w\) kleiner als \(N+1\). Andrerseits ist \(|w| \leqq |v-w|+|v|\); folglich in der ganzen Fläche \(K\):
\[|w|<2N+1.\]

Da ausserdem im Mittelpunkte \(|w| \geqq n\) ist, so folgt aus dem zweiten Hülfssatz:
\[|\log(w)|<\pi+2q\log\left(\frac{2N+1}{\sqrt{n}}\right) \text{ in der Fläche } K'.\]

Zur Fläche \(K'\) gehört aber auch der Punkt \(x'\). Wir können also die beiden Ungleichungen verbinden und erhalten so:
\[\log\left|\frac{z-a}{z-b}\cdot\frac{c-b}{c-a}\right|<\pi+2+2q\log\left(\frac{2N+1}{\sqrt{n}}\right) \text{ im Punkte } x'.\]

Diese Ungleichung ist abgeleitet unter der Voraussetzung, dass im Punkte \(x'\): \(|w|<1\) ist. Ist aber \(|w| \geqq 1\) im Punkte \(x'\), so besteht sie a fortiori, denn da \(N>n\), und
\[\frac{2n+1}{\sqrt{n}} \geqq \sqrt{8}\]
ist, auch wenn man unter \(n\) eine ganz beliebige positive Grösse versteht, so ist der auf der rechten Seite auftretende Logarithmus jedenfalls positiv und der ganze Ausdruck grösser als 1. Der Ausdruck auf der linken Seite ist aber nach dem dritten Hülfssatze kleiner als 1, wenn \(|w| \geqq 1\) ist.

Somit besteht die aufgestellte Ungleichung für jeden Punkt der Fläche \(K'\). Sie besteht ausserdem für jede der sechs Grössen
\[\left|\frac{z-a}{z-b}\cdot\frac{c-b}{c-a}\right| \text{ u. s. f.},\]
also auch für ihr Maximum \(M'\). Demnach haben wir jetzt die beiden Ungleichungen:
\[\begin{gathered}N'<\pi+q\log(M), \\ \log(M')<\pi+2+2q\log\left(\frac{2N+1}{\sqrt{n}}\right).\end{gathered}\]

\NFolio{SC04}{1252}Wir wollen hieraus eine Ungleichung herleiten, die die Grössen \(M\) und \(M'\) gar nicht enthält. Zu diesem Zweck stellen wir uns einen dritten Kreis um \(x_0\) vor, dessen Radius \(r''\) das geometrische Mittel zwischen \(r\) und \(r'\) ist, und bezeichnen mit \(M''\) das Maximum der Grössen \(|(z,\penalty300  a,\penalty300  b,\penalty300  c)|\) u. s. f. in der von diesem mittleren Kreise umschlossenen Fläche. Wendet man die erste Ungleichung an auf den kleineren und mittleren, die zweite auf den mittleren und grösseren Kreis, so ergiebt sich:
\[\begin{gathered}N'<\pi+q_1\log(M''), \\ \log(M'')<\pi+2+2q_2\log\left(\frac{2N+1}{\sqrt{n}}\right),\end{gathered}\]
wo
\[q_1 = \frac{r''+r'}{r''-r'},\quad q_2 = \frac{r+r''}{r-r''}\]
ist. Da \(r''\) das geometrische Mittel zwischen \(r\) und \(r'\) ist, so sind beide Quotienten einander gleich; der gemeinsame Werth ist:
\[\frac{\sqrt{r}+\sqrt{r'}}{\sqrt{r}-\sqrt{r'}} = \frac{r+r'+2\sqrt{rr'}}{r-r'}.\]

Dieser Werth ist kleiner els\Sic{54} \(2q\), da \(2\sqrt{rr'}<r+r'\) ist. Wir erhalten demnach:
\[\begin{gathered}N'<\pi+2q\log(M''), \\ \log(M'')<\pi+2+4q\log\left(\frac{2N+1}{\sqrt{n}}\right).\end{gathered}\]

Die erste dieser Ungleichungen schreiben wir so:
\[2N'+1<2\pi+1+4q\log(M'').\]

Sie wird verstärkt, wenn wir zu dem constanten Gliede \(2\pi+1\) den Factor \(q\) hinzufügen:
\[2N'+1<q\left(2\pi+1+4\log(M'')\right).\]

Der zweiten geben wir dann die Form:
\[2\pi+1+4\log(M'')<6\pi+9+16q\log\left(\frac{2N+1}{\sqrt{n}}\right).\]
oder, wiederum verstärkt:
\[<q\left(6\pi+9+16\log\left(\frac{2N+1}{\sqrt{n}}\right)\right).\] \NFolio{SC04}{1253}So ergiebt sich aus beiden:
\[2N'+1<q^2\left(6\pi+9+16\log\frac{2N+1}{\sqrt{n}}\right).\]

Statt \(6\pi+9\) schreiben wir den grösseren Werth \(16\log(8)\). Es ist nämlich \(8>e^2\), daher \(\log(8)>2\), \(16\log(8)>32\), während \(6\pi+9<32\) ist. Dadurch erhalten wir einfacher:
\[2N'+1<16q^2\log\left(\frac{8(2N+1)}{\sqrt{n}}\right).\]

Auch dies ist noch zu vereinfachen. Da allgemein \(\log(u)<2\sqrt{u}\) ist, so folgt:
\[2N'+1<32q^2\sqrt{\frac{8(2N+1)}{\sqrt{n}}},\]
oder:
\[2N'+1<q^2\sqrt{\frac{2^{13}(2N+1)}{\sqrt{n}}}.\]

Nun werde zwischen \(r'\) und \(r\) eine Reihe steigender Werthe: \(r_0\), \(r_1\), \(r_2\) u. s. f. in inf. in der Weise angenommen, dass \(r_0 = r'\), und allgemein \(r_{\lambda+1}\) das geometrische Mittel zwischen \(r_{\lambda}\) und \(r\) ist. Wir denken uns die Kreise um \(x_0\) mit diesen Radien, und für die Flächen dieser Kreise die Maximalwerthe:
\[N_0, N_1, N_2 \text{ u. s. f. in inf.}\]
aufgestellt, die den Werthen \(N\) und \(N'\) für die Kreise \(K\) und \(K'\) entsprechen. In dieser Reihe ist \(N_0\) mit \(N'\) identisch, alle Glieder aber sind kleiner als \(N\). --- Wenden wir die letzte Formel an auf zwei aufeinanderfolgende Kreise, so erhalten wir:
\[2N_{\lambda}+1<q_{\lambda}^2\sqrt{\frac{2^{13}(2N_{\lambda+1}+1)}{\sqrt{n}}},\quad (\lambda = 0, 1, 2 \text{ u. s. w.})\]
wo
\[q_{\lambda} = \frac{r_{\lambda+1}+r_{\lambda}}{r_{\lambda+1}-r_{\lambda}}\]
ist. Nun ist
\[q_0 = \frac{r_1+r_0}{r_1-r_0} = \frac{\sqrt{r}+\sqrt{r'}}{\sqrt{r}-\sqrt{r'}}.\]

Dies ist kleiner als \(2q\), wie wir schon vorhin bemerkt haben. Desgleichen, da \(r_{\lambda+1} = \sqrt{rr_{\lambda}}\), \(r_{\lambda+2} = \sqrt{rr_{\lambda+1}}\):
\[q_{\lambda+1} = \frac{\sqrt{r_{\lambda+1}}+\sqrt{r_{\lambda}}}{\sqrt{r_{\lambda+1}}-\sqrt{r_{\lambda}}}<2q_{\lambda}.\] \NFolio{SC04}{1254}Da hiernach \(q_0<2q\), \(q_1<2q_0\) ist, u. s. f., so ist allgemein
\[q_{\lambda}<2^{\lambda+1}q.\quad (\lambda = 0, 1, 2 \text{ u. s. f.})\]

Diesen grösseren Werth setzen wir für \(q_{\lambda}\) in die letzte Ungleichung ein. Dann können wir ihr folgende Gestalt geben:
\[\frac{(2N_{\lambda}+1)\sqrt{n}}{2^{4\lambda+21}q^4}<\sqrt{\frac{(2N_{\lambda+1}+1)\sqrt{n}}{2^{4(\lambda+1)+21}q^4}},\]
oder:
\[c_{\lambda}<\sqrt{c_{\lambda+1}},\quad (\lambda = 0, 1, 2 \text{ u. s. w.})\]
wenn wir mit \(c_{\lambda}\) für den Augenblick den Quotienten
\[c_{\lambda} = \frac{(2N_{\lambda}+1)\sqrt{n}}{2^{4\lambda+21}q^4}\]
bezeichnen. Da \(N_{\lambda}<N\) ist, so ist:
\[c_{\lambda}<\frac{(2N+1)\sqrt{n}}{2^{4\lambda+21}q^4},\]
und daraus folgt, dass jedenfalls von einem bestimmten Gliede ab alle Grössen \(c_{\lambda}\) kleiner als 1 sind. Aus der Ungleichung \(c_{\lambda}<\sqrt{c_{\lambda+1}}\) geht aber hervor, dass, wenn irgend ein \(c_{\lambda}\) kleiner als 1 ist, auch das vorhergehende kleiner als 1 ist. Mithin sind sämmtliche Glieder der Reihe, auch das Anfangsglied \(c_0\), kleiner als 1. Nun ist:
\[c_0 = \frac{(2N'+1)\sqrt{n}}{2^{21}q^4},\quad q = \frac{r+r'}{r-r'}.\]
Also ergiebt sich:
\[2N'+1<\frac{2^{21}}{\sqrt{n}}\left(\frac{r+r'}{r-r'}\right)^4.\]

Ehe wir weiter gehen, wollen wir uns von einer Voraussetzung befreien, die bisher festgehalten wurde.

\(N'\) hängt von \(r\) gar nicht ab. Aber der Ausdruck auf der rechten Seite ist eine Function von \(r\), die wir für den Augenblick mit \(f(r)\) bezeichnen wollen. Wir haben dann:
\[2N'+1<f(r);\]
dabei kann \(r\) jeder beliebige Werth sein, der grösser ist als \(r'\), wenn nur die Function \(z\) im Innern und auf der Grenze des Kreises mit dem Radius \(r\) die von uns vorausgesetzten Eigenschaften hat.

Nehmen wir jetzt an, dass diese Eigenschaften bestehen für das Innere des Kreises, aber nicht für die Grenzen, so ist jedenfalls:
\[2N'+1<f(\rho) \text{ für } r'<\rho<r.\] \NFolio{SC04}{1255}Daraus folgt aber, dass auch in diesem Falle
\[2N'+1 \leqq f(r)\]
ist. Denn \(f(\rho)\) ist eine Function, die sich stetig dem Werth \(f(r)\) nähert, wenn \(\rho\) in \(r\) übergeht. Wäre \(2N'+1>f(r)\), so wäre auch \(2N'+1>f(\rho)\) für \(\rho<r\), wenn nur die Differenz \(r-\rho\) genügend klein angenommen wird. Dies widerspricht aber der aufgestellten Ungleichung.

Wir brauchen deshalb über das Verhalten und die Werthe von \(z\) an der Grenze von \(K\) nichts mehr vorauszusetzen; nur für das Innere müssen die bisherigen Voraussetzungen bestehen bleiben.

Aus der Formel
\[2N'+1<\frac{2^{21}}{\sqrt{n}}\left(\frac{r+r'}{r-r'}\right)^4\]
folgt, da \(r+r'<2r\) ist:
\[N'<\frac{2^{24}}{\sqrt{n}}\left(\frac{r}{r-r'}\right)^4.\]
Hiermit ist ein Werth gefunden, unterhalb dessen die absoluten Beträge der sechs Functionen \(\log(z,\penalty300  a,\penalty300  b,\penalty300  c)\) bleiben, wenn die Veränderliche \(x\) durch die Ungleichung
\[|x-x_0| \leqq r',\quad r'<r\]
beschränkt wird. Nehmen wir \(x\) auf der Grenze dieses Gebiets, also \(|x-x_0| = r'\) an. Dann haben wir:
\[|\log(z, a, b, c)|<\frac{2^{24}}{\sqrt{n}}\left(\frac{r}{r-|x-x_0|}\right)^4,\]
und diese Formel besteht für die ganze Fläche des Kreises mit dem Radius \(r\). Wir können demnach folgenden Satz aussprechen:

\SecKey{5-tIV}\Sp{IV. Es sei \(z\) eine Function von \(x\), die im Innern des Kreises \(|x-x_0|<r\) sich wie eine rationale verhält und keinen der drei Werthe \(a\), \(b\), \(c\) annimmt. Wir bilden die Functionen}
\[\lambda = \log(z, a, b, c),\quad \lambda' = \log(z, a, c, b) \text{ u. s. f.},\]
\Sp{und zwar definiren wir sie derartig, dass im Punkte \(x_0\) alle sechs Functionen reducirte Werthe annehmen. Die absoluten Werthe der \(\lambda\) im Punkte \(x_0\) sind paarweise einander gleich; mit \(n\) möge der kleinste dieser drei Werthe --- oder eine noch kleinere Zahl --- bezeichnet werden. Alsdann \NFolio{SC04}{1256}gilt für das Innere des Kreises und für jede der Functionen \(\lambda\) die Ungleichung:}
\[|\lambda|<\frac{\omega}{\sqrt{n}}\left(\frac{r}{r-|x-x_0|}\right)^4,\]
\Sp{wobei \(\omega\) den numerischen Factor bedeutet:}
\[\omega = 2^{24} = 8^8.\]
Der Factor \(\omega\) könnte natürlich durch eine kleinere Zahl, und auch die Potenz \(q^4\) durch eine niedrigere, z. B. \(q^3\), ersetzt werden. Indessen, es ist nicht nöthig, dass wir die Formel modificiren.

\Head{\SecKey{5-s3}§ 3.}
Aus dem zuletzt aufgestellten Satz, der durchaus nichts Hypothetisches hat, sondern auf alle Functionen angewendet werden kann, folgt fast unmittelbar der \Name{Picard}'sche Satz. Allerdings zunächst nur der specielle \Name{Picard}'sche Satz, welcher sich bezieht auf Functionen, die in der ganzen Ebene sich wie rationale verhalten und nur im Unendlichen diesen Charakter verlieren.

Beschränken wir \(x\) auf den Kreis um \(x_0\) mit dem Radius \(\frac{r}{2}\), so liefert der letzte Satz die Formel:
\[|\lambda|<\frac{16\omega}{\sqrt{n}}.\]
Hier ist der Ausdruck auf der rechten Seite ganz unabhängig von \(r\) und \(x\). Wenn \(z\) in der ganzen Ebene sich wie eine rationale Function verhielte und nirgends einen der Werthe \(a\), \(b\), \(c\) annähme, so wäre jedes \(\lambda\) eine transcendente ganze Function, und diese dürfte den aufgestellten Werth in keinem Punkte der Ebene überschreiten; was unmöglich ist.

Man bekommt auch, wie Hr. \Name{Landau} zuerst bemerkt hat\Fn{Über eine Verallgemeinerung des \Name{Picard}'schen Satzes. Sitzungsberichte vom 21. Juli 1904. Vergl. auch: A. \Name{Hurwitz}, Über die Anwendung der elliptischen Modulfunctionen auf einen Satz der allgemeinen Functionentheorie. Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich, Jahrgang 1904, S. 242.}, eine Grenze für den Radius \(r\). Nehmen wir der Einfachheit wegen an, dass \(\lambda'(x_0)\) von 0 verschieden ist, so ist nach einem bekannten Satze \(|\lambda'(x_0)|\frac{r}{2}\) kleiner als der grösste Werth, den \(|\lambda|\) auf dem Kreise um \(x_0\) mit dem Radius \(\frac{r}{2}\) annimmt; daher:
\NFolio{SC04}{1257}\[|\lambda'(x_0)|r<\frac{32\omega}{\sqrt{n}}\]
oder:
\[r<\frac{2^{29}}{\sqrt{n}|\lambda'(x_0)|}.\]

Dass eine solche Function \(z\), die zwei Werthe \(a\), \(b\) in der Ebene nirgends annimmt, jeden dritten Werth \(c\) in unendlich vielen Punkten annimmt, folgt zwar nicht direct aus dieser Betrachtung, lässt sich aber leicht zeigen. Denn nehmen wir an, es existire eine Function \(z\), die sich in der ganzen Ebene wie eine rationale verhält (abgesehen von dem unendlich fernen Punkte), und die zwei Werthe \(a\), \(b\) gar nicht, einen dritten \(c\) nur in einer endlichen Anzahl von Punkten annimmt. Bilden wir dann
\[\lambda(x) = \log\frac{z-a}{z-b}\cdot\frac{c-b}{c-a},\]
indem wir den Logarithmus irgendwie fixiren, so wäre dies eine transcendente ganze Function, die einen der unendlich vielen Werthe \(2k\pi i\) nur annehmen könnte in denjenigen Punkten, wo \(z = c\) ist. Es würde also unendlich viele Werthe geben, die die Function \(\lambda\) niemals annimmt.

Von einer Function \(z\), die nicht rational ist, sich aber in der Nähe jeder endlichen Stelle \(x = a\) wie eine rationale verhält, kann man sagen, dass für sie der Punkt \(x = \infty\) ein wesentlich singulärer ist. Durch eine lineare Transformation der Variabeln wird bewirkt, dass an die Stelle des Werthes \(x = \infty\) ein endlicher tritt. Der \Name{Picard}sche Satz lässt sich demnach auch so aussprechen: Für eine Function \(z\), die nur eine wesentlich singuläre Stelle besitzt, giebt es höchstens zwei Werthe, die \(z\) niemals annimmt.

Functionen mit nur einer wesentlich singulären Stelle sind nothwendig eindeutig. Dagegen können Functionen mit zwei wesentlich singulären Stellen, \(x_0\) und \(x_1\), unendlich-vieldeutig sein. Trotzdem gilt auch für sie der \Name{Picard}'sche Satz. Denn durch Einführung der neuen Variabeln
\[z = \log\left(\frac{x-x_0}{x-x_1}\right)\]
gehen sie über in eindeutige Functionen von \(z\), die nur die eine wesentlich singuläre Stelle \(z = \infty\) besitzen.

Indessen, der \Name{Picard}'sche Satz reicht weiter. Es kommt gar nicht an auf das Verhalten der Function \(z\) in der ganzen Ebene, sondern \NFolio{SC04}{1258}nur auf ihr Verhalten in der Umgebung eines Punktes. Ich will den Satz so citiren, wie ihn Hr. \Name{Picard} ausgesprochen und bewiesen hat in seinem Traité d'Analyse, Bd. III, S. 354:

\SecKey{5-tV}\Sp{V. Wenn \(F(z)\) eine Function von \(z\) bezeichnet, eindeutig in der Umgebung eines Punktes \(z = a\), der für sie ein isolirter wesentlich singulärer Punkt ist, so kann es nicht eintreten, dass die drei Gleichungen}
\[F(z) = A_1, F(z) = A_2, F(z) = A_3\]
\Sp{nicht zusammen eine unendlich grosse Anzahl von Wurzeln in der Umgebung von \(a\) haben, wenn man mit \(A_1\), \(A_2\), \(A_3\) drei verschiedene Constanten bezeichnet.}

Wir können dem Satz auch folgende Form geben:

Wenn eine Function \(z\) von \(x\) eindeutig definirt ist für ein Gebiet \(G\), mit Ausschluss eines oder mehrerer innen liegender Punkte, wenn ferner, abgesehen von diesen Punkten, \(z\) in diesem Gebiet sich überall wie eine rationale Function verhält und drei Werthe \(a\), \(b\), \(c\) nirgends annimmt, so verhält sich \(z\) nothwendig auch an den ausgeschlossenen Punkten wie eine rationale Function.

Dies wollen wir jetzt mit Hülfe des vierten Satzes beweisen. Nehmen wir der Einfachheit wegen an, dass einer der ausgeschlossenen Punkte der Punkt \(x = 0\) sei. Wir beschreiben um ihn eine Kreislinie \(L\) mit dem Radius \(r\), und zwar nehmen wir \(r\) so klein an, dass auch ein concentrischer Kreis mit doppelt so grossem Radius ganz in das Gebiet \(G\) fallen, und keinen der übrigen ausgeschlossenen Punkte umschliessen würde. Das Gebiet innerhalb \(L\), mit Ausschluss des Nullpunktes, nennen wir \(K\); es wird durch die Ungleichung
\[0<|x| \leqq r\]
definirt. In diesem Gebiete \(K\), und auch in der grösseren Kreisfläche mit doppeltem Radius, den Mittelpunkt ausgeschlossen, hat nach unseren Voraussetzungen \(z\) den Charakter einer eindeutigen rationalen Function und nimmt keinen der drei Werthe \(a\), \(b\), \(c\) an.

Wenn wir wie früher die Logarithmen der Doppelverhältnisse \((z,\penalty300  a,\penalty300  b,\penalty300  c)\) bilden und allgemein mit \(\lambda\) bezeichnen, so sind dies im ganzen Gebiete \(G\) (die ausgeschlossenen Punkte rechnen wir nicht zu \(G\)) reguläre Functionen, die nirgends den Werth 0 annehmen; aber es sind nicht nothwendig eindeutige Functionen, auch nicht in dem kleinen mit \(K\) bezeichneten Gebiete. Jede Function \(\lambda(x)\) kann sich auf einer geschlossenen Linie, die den Nullpunkt umgiebt, um ein Vielfaches von \(\pm 2\pi i\) ändern. Aber der reducirte Werth einer Function \(\lambda(x)\) ist in jedem Punkte von \(G\) ein völlig bestimmter und von 0 verschiedener.

\NFolio{SC04}{1259}Verfolgen wir diese reducirten Werthe der Functionen \(\lambda\) längs der Linie \(L\), in der positiven Richtung dieses Kreises, so können Discontinuitätsstellen auftreten, in denen, bei einer oder mehreren der Functionen \(\lambda\), der imaginäre Theil des reducirten Werths plötzlich von \(+\pi i\) zu \(-\pi i\) übergeht, oder umgekehrt. Die Anzahl dieser Punkte nennen wir \(h\); sie ist nothwendig eine endliche, wegen des regulären Charakters der Functionen \(\lambda\). Diese \(h\) Punkte, von denen wir einen als den ersten ansehen und mit \(c_0\) bezeichnen, theilen die Peripherie in \(h\) Intervalle. Wir denken uns durch \(c_0\) vom Nullpunkt aus eine gerade Linie \(L'\) gezogen. Solange diese Linie nicht überschritten wird, sind die Functionen \(\lambda\) in der Fläche \(K\), und auch in der Kreisfläche mit dem doppelten Radius, eindeutige Functionen.

In den einzelnen Intervallen der Kreislinie \(L\) ändern sich die reducirten Werthe der \(\lambda\) stetig; die absoluten Beträge dieser reducirten Werthe ändern sich aber auch stetig beim Übergang von einem Intervall zu dem nächsten. Denn der reelle Theil bleibt stetig, der imaginäre Theil geht, wenn er unstetig ist, von einem Werthe \(\pm\pi i\) zu dem entgegengesetzten über, so dass sein Quadrat ebenfalls stetig ist. Wir können demnach sprechen von dem Minimalwerth, den die absoluten Beträge der reducirten Werthe der Functionen \(\lambda\) auf der ganzen Kreislinie \(L\) haben, und diesen Minimalwerth bezeichnen wir jetzt mit \(n\).

Damit ist eine sicher positive Grösse definirt, von der Folgendes gilt: Wenn wir irgend einen Punkt \(x_0\) der Linie \(L\) in's Auge fassen, und irgend eine der Functionen \(\lambda(x)\), so ist der absolute Betrag von \(\lambda(x_0)\), und auch der des zugehörigen reducirten Werthes, grösser oder gleich \(n\).

Wir denken uns jetzt die Functionen \(\lambda(x) = \log(z,\penalty300  a,\penalty300  b,\penalty300  c)\) genauer definirt, indem wir festsetzen, dass ihre Werthe im ersten Intervall der Kreislinie \(L\) reducirte sein sollen. Wir haben dann nur sechs verschiedene Functionen \(\lambda\). Nehmen wir eine davon. Im ersten Intervall von \(L\) hat \(\lambda\) einen reducirten Werth. Im zweiten kann sich \(\lambda\) von dem reducirten offenbar nur unterscheiden um \(2\varepsilon_1\pi i\), wo \(\varepsilon_1 = -1\), 0 oder 1 ist, im dritten um \(2\varepsilon_1\pi i+2\varepsilon_2\pi i\), wo von \(\varepsilon_2\) dasselbe gilt, u. s. f. In jedem der \(h\) Intervalle kann sich demnach \(\lambda(x)\) von dem zugehörigen reducirten Werth nur unterscheiden um eine Grösse \(2h'\pi i\), wo die ganze Zahl \(h'\) absolut genommen kleiner als \(h\) ist. Kehren wir vom letzten Intervall durch den Punkt \(c_0\) in das erste zurück, so kann sich die Function \(\lambda(x)\) um \(2k\pi i\) geändert haben; aber es muss auch \(k\) absolut genommen kleiner oder gleich \(h\) sein.

Bilden wir die Differenz
\[\lambda(x)-k\log\left(\frac{x}{c_0}\right) = \phi(x),\] \NFolio{SC04}{1260}so ist diese analytische Function regulär und eindeutig in der Fläche \(K\) sowie in dem grösseren Kreise mit dem Radius \(2r\), auch wenn \(x\) die Linie \(L'\) überschreitet. Bei der Betrachtung der Werthe, die diese eindeutige Function im Kreise \(K\) annimmt, genügt es offenbar, wenn wir uns auf diejenigen Werthe von \(\lambda(x)\) und \(\log\left(\frac{x}{c_0}\right)\) beschränken, die diese Functionen annehmen, solange die Linie \(L'\) nicht durchkreuzt wird. Wir setzen demnach voraus, dass der imaginäre Theil von \(\log\left(\frac{x}{c_0}\right)\) zwischen 0 und \(2\pi i\) liegt.

Nun sei \(x'\) ein beliebiger Punkt der Fläche \(K\). Wir ziehen vom Nullpunkt aus durch \(x'\) eine Gerade, die die Linie \(L\) in \(x_0\) trifft, und beschreiben um \(x_0\) einen Kreis mit dem Radius \(r\).

Die Function \(\lambda(x)\) hat im Punkte \(x_0\) nicht nothwendig einen reducirten Werth, sondern kann sich davon um \(2h'\pi i\) unterscheiden. Es ist aber \(|h'|<h\), und wenn wir
\[\lambda(x) = 2h'\pi i+\lambda_1(x)\]
einführen, so ist \(\lambda_1(x)\) eine der Functionen
\[\log(z, a, b, c),\]
und zwar so definirt, dass sie im Punkte \(x_0\) einen reducirten Werth annimmt.

Im Punkte \(x_0\) sind alle diese Functionen, und auch ihre reducirten Werthe, absolut genommen, grösser oder gleich \(n\).

Im Innern des ganzen Kreises, der mit dem Radius \(r\) um \(x_0\) beschrieben ist, verhält sich \(z\) wie eine rationale Function, und nimmt keinen der drei Werthe \(a\), \(b\), \(c\) an.

Wir können also auf die Function \(\lambda_1(x)\) den \Go{or-5-tIV}{Satz IV} anwenden, und erhalten so:
\[|\lambda(x)|<2h\pi+\frac{\omega}{\sqrt{n}}\left(\frac{r}{r-|x-x_0|}\right)^4.\]

Dies gilt für die ganze Kreisfläche um \(x_0\), also auch für den Punkt \(x'\). Da aber \(x'\) in der geraden Linie zwischen 0 und \(x_0\) liegt, und \(|x_0| = r\) ist, so ist:
\[r-|x'-x_0| = |x'|.\]
Es ergiebt sich daher speciell für den Punkt \(x'\):
\[|\lambda(x)|<2h\pi+\frac{\omega}{\sqrt{n}}\left|\frac{r}{x}\right|^4\] \NFolio{SC04}{1261}und a fortiori, da \(|x'| \leqq r\) ist:
\[|\lambda(x)|<\left(2h\pi+\frac{\omega}{\sqrt{n}}\right)\left|\frac{r}{x}\right|^4.\]
Von der Function \(\log\left(\frac{x}{c_0}\right)\) ist im Punkte \(x'\) der imaginäre Theil absolut genommen kleiner oder gleich \(2\pi\). Der reelle Theil ist negativ; sein absoluter Werth:
\[\log\left|\frac{r}{x}\right|<\left|\frac{r}{x}\right|;\]
also erhalten wir:
\[\left|\log\left(\frac{x}{c_0}\right)\right|<2\pi+\left|\frac{r}{x}\right|,\]
und a fortiori:
\[\left|\log\left(\frac{x}{c_0}\right)\right|<(2\pi+1)\left|\frac{r}{x}\right|^4.\]
Da ferner \(|k| \leqq h\) ist, so folgt:
\[\left|k\log\left(\frac{x}{c_0}\right)\right|<h(2\pi+1)\left|\frac{r}{x}\right|^4.\]

Für den Werth der Function
\[\phi(x) = \lambda(x)-k\log\left(\frac{x}{c_0}\right)\]
im Punkte \(x'\) bekommen wir demnach:
\[|\phi(x)|<\frac{T}{|x|^4},\]
wo \(T\) den constanten Werth
\[T = \left((4\pi+1)h+\frac{\omega}{\sqrt{n}}\right)r^4\]
bedeutet. Die Ungleichung ist abgeleitet für einen speciellen Punkt \(x'\); \(x'\) kann aber jeder beliebige Punkt der Fläche \(K\) sein; folglich gilt die aufgestellte Ungleichung für die ganze Fläche \(K\). Der absolute Betrag der Function \(x^4\phi(x)\) bleibt demnach, auch bei beliebiger Annäherung von \(x\) an den Nullpunkt, unterhalb einer bestimmten von \(x\) unabhängigen Grösse.

Hieraus folgt, nach einem sehr bekannten functionentheoretischen Satze, der leicht aus dem \Name{Cauchy}'schen Theorem abzuleiten ist, dass für die Function \(x^4\phi(x)\) der Punkt \(x = 0\) kein singulärer ist; im Punkte \(x = 0\) muss sich \(x^4\phi(x)\) wie eine ganze, \(\phi(x)\) selbst wie eine rationale Function verhalten. Wir haben aber:
\NFolio{SC04}{1262}\[\log\frac{z-a}{z-b}\cdot\frac{c-b}{c-a} = \phi(x)+k\log\left(\frac{x}{c_0}\right);\]
folglich muss auch der Differentialquotient dieses Logarithmus sich an der Stelle \(x = 0\) wie eine rationale Function verhalten. Dasselbe gilt von dem Differentialquotienten von:
\[\log\frac{z-a}{z-c}\cdot\frac{b-c}{b-a},\]
also auch von dem Quotienten beider. Dieser Quotient ist eine lineare Function von \(z\):
\[\frac{z-b}{z-c}\cdot\frac{a-c}{a-b}.\]
Es muss daher \(z\) selbst an der Stelle \(x = 0\) den Charakter einer rationalen Function besitzen.

Was vom Punkte \(x = 0\) gilt, gilt auch von den übrigen ausgeschlossenen Punkten.

Wir können übrigens die Voraussetzung fallen lassen, dass \(z\) an keiner Stelle des Gebiets \(G\) einen der Werthe \(a\), \(b\), \(c\) annimmt. Nehmen wir statt dessen an, dass \(z\) an einigen Punkten gleich \(a\), \(b\) oder \(c\) wird, dass diese Punkte aber nur in endlicher Zahl vorhanden sind, so fügen wir diese Punkte zu den ausgeschlossenen hinzu; es bleibt dann der Schluss bestehen, dass an allen ausgesonderten Stellen \(z\) sich wie eine rationale Function verhalten muss. Umgekehrt können wir sagen: Wenn einer dieser Punkte ein wesentlich singulärer ist, so haben im Gebiete \(G\) die Gleichungen \(z = a\), \(b\), \(c\) unendlich viele Wurzeln.

\selectlanguage{german}\frenchspacing
\UnitStart{5a}{No. 5a}{5a. Bemerkung zum Picard’schen Satz (1906)}
\Source{\emph{Sitzungsber.\ Preuss.\ Akad.\ Wiss.} (1906), pp.~32--36. Supplement to no.~5.}
\PaperTitle{\NFolio{SC06}{32}Bemerkung zu meiner Mittheilung: Über den Picardschen Satz und die Borel'schen Ungleichungen.}
\Center{(Sitzungsberichte 1904, XLII.)}
\Center{Von F. \Name{Schottky}.}
\noindent In einem der Sätze, die in dieser Arbeit aufgestellt waren, tritt der Factor \(n\) auf, definirt als der kleinste unter den drei absoluten Werthen der Ausdrücke:
\[\log\left(\frac{z_0-b}{z_0-c}\cdot\frac{a-c}{a-b}\right), \quad \log\left(\frac{z_0-c}{z_0-a}\cdot\frac{b-a}{b-c}\right), \quad \log\left(\frac{z_0-a}{z_0-b}\cdot\frac{c-b}{c-a}\right).\]

Das Zeichen »\(\log\)« bedeutet hierbei den reducirten Logarithmus, dessen zweite Coordinate kleiner oder gleich \(\pi\), aber größer als \(-\pi\) ist; \(a\), \(b\), \(c\) sind drei verschiedene Constanten, \(z_0\) der Werth der Function \(z\) im Mittelpunkte \(x_0\).

Der Werth von \(n\) ist hiermit zwar bestimmt durch den von \(z_0\). Um aber sagen zu können, dass \(n\) analytisch definirt sei als Function der beiden Coordinaten von \(z_0\), muss man \(z_0\) als Veränderliche auffassen und für jeden der drei aufgestellten Ausdrücke angeben, in welchem Theile der \(z_0\)-Ebene er unter allen dreien den kleinsten absoluten Werth hat. Man könnte zunächst vermuthen, dass die Curven, in denen die drei Gebiete sich gegenseitig abgrenzen, transcendente seien. Dies ist jedoch nicht der Fall. Von den drei Ausdrücken hat der erste, zweite oder dritte den kleinsten absoluten Werth, je nachdem in der Identität
\[(z_0-a)(b-c)+(z_0-b)(c-a)+(z_0-c)(a-b)=0\]
das erste, zweite oder dritte Glied absolut genommen das kleinste ist. Es sind demnach drei Kreisbogen, die die Begrenzung der drei Gebiete bilden; sie treffen in den Endpunkten unter einem Winkel von \(120^{\circ}\) zusammen.

So einfach dies ist, ist doch ein Beweis nöthig, dass hiermit die Grenzen der Gebiete richtig angegeben sind. Statt \(a\), \(b\), \(c\) können wir die speciellen Werthe \(1\), \(0\) und \(\infty\) nehmen; die Veränderliche \(z_0\) \NFolio{SC06}{33}bezeichnen wir mit \(u\). Zu zeigen ist demnach, dass \(|\log(u)|\) dann und nur dann der kleinste unter den drei Werthen
\[|\log(u)|, \quad \left|\log\left(\frac{1}{1-u}\right)\right|, \quad \left|\log\left(1-\frac{1}{u}\right)\right|\]
ist, wenn \(|1-u|\) der kleinste unter den drei Werthen \(|1-u|\), \(|u|\) und \(1\) ist.

Vorauszuschicken ist, dass zwar \(\log(u)\) eine unstetige Function ist, der absolute Betrag davon aber eine stetige, auch beim Durchgang durch die negative Abscissenlinie. Für \(u=0\) und \(u=\infty\) wird allerdings \(|\log(u)|\) unendlich gross; aber der reciproke Werth nähert sich stetig dem Werthe \(0\) bei der Annäherung an diese Punkte. Es ist ferner ausnahmslos:
\[\left|\log\left(\frac{1}{u}\right)\right|=|\log(u)|,\]
und auch, wenn \(u\) und \(u'\) conjugirte complexe Grössen bedeuten, \(|\log(u')|=|\log(u)|\). In allen diesen Beziehungen verhält sich \(|\log(u)|\) so, wie z. B. \(\left|u+\frac{1}{u}\right|\).

Das Gebiet \(G\), in welchem
\[|1-u|\leqq|u| \text{ und } \leqq 1\]
ist, wird begrenzt durch einen Kreisbogen und die zugehörige Sehne. Der Bogen ist ein Theil des Kreises, der um den Punkt \(1\) mit dem Radius \(1\) beschrieben ist; seine Länge ist \(\frac{4\pi}{3}\); seine Endpunkte sind die Wurzeln der Gleichung \(u^{2}-u+1=0\), und die Mitte des Bogens ist der Punkt \(u=2\). Längs der Sehne ist der reelle Theil von \(u\) gleich \(\frac{1}{2}\), so dass hier \(u\) und \(1-u\) conjugirte complexe Grössen sind.

Um zunächst zu zeigen, dass in dem Gebiete \(G\) durchweg \(|\log(u)|\leqq\left|\log\left(\frac{1}{1-u}\right)\right|\) ist, betrachten wir den Quotienten
\[\frac{\log(u)}{\log\left(\frac{1}{1-u}\right)}=F(u).\]

Diese Function ist unstetig längs der beiden Abschnitte der Abscissenlinie von \(0\) bis \(-\infty\) und von \(1\) bis \(\infty\), von denen die letztere Strecke, von \(u=1\) bis \(u=2\), in das Gebiet \(G\) hineinragt. An jeder anderen Stelle hat \(F(u)\) regulären Charakter. Der absolute Betrag von \(F(u)\) dagegen ist endlich und stetig in jedem endlichen Gebiete, das den Nullpunkt nicht enthält --- also jedenfalls im Gebiete \(G\) und \NFolio{SC06}{34}darüber hinaus. Folglich muss \(|F(u)|\) im Gebiete \(G\) einen Maximalwerth haben, der entweder an der Grenze oder auf der Strecke von \(1\) bis \(2\) erreicht wird.

Auf der Strecke \(1\) bis \(2\) ist \(\log(u)\) reell, positiv und \(\leqq\log(2)\), \(\log\left(\frac{1}{1-u}\right)\) dagegen imaginär und absolut genommen grösser als \(\pi\), da der imaginäre Theil gleich \(\pi i\) ist. Folglich ist längs dieser Strecke \(|F(u)|\) kleiner als \(1\).

Längs der Sehne sind \(u\) und \(1-u\) conjugirte Werthe und daher
\[|\log(u)|=|\log(1-u)|=\left|\log\left(\frac{1}{1-u}\right)\right|;\]
längs der Sehne ist also \(|F(u)|\) gleich \(1\).

Für die Punkte des Bogens kann man setzen:
\[\log\left(\frac{1}{1-u}\right)=i\phi;\]
dabei variirt \(\phi\) zwischen \(\pi\) und \(\frac{\pi}{3}\) auf der einen, zwischen \(-\pi\) und \(\frac{-\pi}{3}\) auf der andern Hälfte.

Beschränken wir uns auf die eine Hälfte, so haben wir:
\[\begin{gathered} \phi=\pi-2\omega, \quad 0\leqq\omega\leqq\frac{\pi}{3}; \\ \log\left(\frac{1}{1-u}\right)=i(\pi-2\omega), \quad 1-u=-e^{2i\omega}, \\ u=e^{i\omega}\cdot 2\cos(\omega), \quad \log(u)=i\omega+\log(2\cos(\omega)). \end{gathered}\]

Es ist daher, wenn wir zur Abkürzung die positive Grösse \(\log(2\cos(\omega))\) mit \(f(\omega)\) bezeichnen:
\[\begin{gathered} |F(u)|^{2}=\frac{\omega^{2}+(f(\omega))^{2}}{(\pi-2\omega)^{2}}, \\ 1-|F(u)|^{2}=\frac{(\pi-\omega)(\pi-3\omega)-(f(\omega))^{2}}{(\pi-2\omega)^{2}} \end{gathered}\]
und mithin hat \(1-|F(u)|\) dasselbe Vorzeichen wie:
\[g(\omega)=\sqrt{(\pi-\omega)(\pi-3\omega)}-f(\omega).\]

Es ist aber:
\[g'(\omega)=tg(\omega)-\frac{2\pi-3\omega}{\sqrt{(\pi-\omega)(\pi-3\omega)}},\] \NFolio{SC06}{35}und, für \(0\leqq\omega<\frac{\pi}{3}\):
\[tg(\omega)<\sqrt{3}, \quad \frac{2\pi-3\omega}{\sqrt{(\pi-\omega)(\pi-3\omega)}}>\sqrt{3}.\]

Denn es ist:
\[(2\pi-3\omega)^{2}=3(\pi-\omega)(\pi-3\omega)+\pi^{2}.\]
Hiernach ist \(g'(\omega)\) negativ und \(g(\omega)\) wächst mit abnehmendem Argument. Da \(g(\omega)=0\) ist für \(\omega=\frac{\pi}{3}\), so ist \(g(\omega)\) positiv für die kleineren Werthe. Es ergiebt sich wieder: \(|F(u)|\leqq 1\).

Dasselbe gilt für die andere Hälfte des Bogens, da zu conjugirten Werthen von \(u\) derselbe Werth von \(|F(u)|\) gehört.

Da demnach weder auf der Grenze von \(G\), noch auf der Strecke von \(1\) bis \(2\) \(|F(u)|\) den Werth \(1\) übersteigt, so ist im Innern überall: \(|F(u)|<1\). Das heisst, es ist:
\[|\log(u)|\leqq\left|\log\left(\frac{1}{1-u}\right)\right| \text{ für } |u-1|\leqq 1, \quad |u-1|\leqq|u|.\]
Ersetzt man \(u\) durch \(\frac{1}{u}\), so folgt, dass genau unter denselben Bedingungen für \(u\):
\[|\log(u)|\leqq\left|\log\left(1-\frac{1}{u}\right)\right|\]
ist. Im Gebiete \(G\) ist demnach \(|\log(u)|\) der kleinste von den drei Werthen \(|\log(u)|\), \(\left|\log\left(\frac{1}{1-u}\right)\right|\) und \(\left|\log\left(1-\frac{1}{u}\right)\right|\).

Ersetzen wir \(u\) durch \(\frac{1}{1-u}\) oder \(1-\frac{1}{u}\), so erhalten wir ein zweites Gebiet
\[|u|\leqq 1, \quad |u|\leqq|1-u|,\]
in dem der zweite Werth, und ein drittes:
\[|u|\geqq 1, \quad |u-1|\geqq 1,\]
in dem der letzte der kleinste ist. Alle drei Gebiete erfüllen zusammen die ganze Ebene. Dadurch ist der Satz, um den es sich handelte, bewiesen.

Hr. \Name{Vivanti} erwähnt meine Arbeit über den \Name{Picard}'schen Satz in seinem Buche: »Theorie der eindeutigen analytischen Funktionen« (S. 293, Anm.) und fügt hinzu: »Nach Aussage des Verfassers ist sein Beweis grösstentheils nur eine Umformung des \Name{Borel}'schen«. Dem gegenüber habe ich zu bemerken, dass durch die Äusserung, auf die \NFolio{SC06}{36}Hr. \Name{Vivanti} hinweist, der Inhalt meiner Arbeit keineswegs erschöpfend charakterisirt wird. Das Thema meiner Arbeit ist der Beweis des \Sp{allgemeinen} \Name{Picard}'schen Satzes (vergl. die Inhaltsangabe auf S. 1243 und den Wortlaut des Satzes auf S. 1258 der Sitzungsberichte von 1904). Bekanntlich hat Hr. \Name{Borel} nicht \Sp{dieses} für die ganze Analysis fundamentale Theorem bewiesen; sein Beweis bezieht sich nur auf den speciellen Fall der ganzen transcendenten Functionen. Das Problem, den allgemeinen Satz direct zu beweisen, ist vor zehn Jahren von Hrn. \Name{Picard} gestellt in unmittelbarem Anschluss an die \Name{Borel}'sche Mittheilung\Fn{Remarques sur la communication précédente de M. \Name{Borel}. Par M. \Name{Émile Picard}. Comptes rendus 1896, p. 1048.}, und die Vermuthung, die Hr. \Name{Picard} ausspricht: »dass in diesem Falle eine Analyse von der Art derjenigen des Hrn. \Name{Borel} nicht ausreichen werde, um zum Beweise zu gelangen«, wird durch meine Arbeit bestätigt. Denn zu den grundlegenden \Name{Borel}'schen Gedanken, deren Wichtigkeit sich auch durch meine Untersuchung auf's Neue ergiebt, muss in \Go{or-5-s3}{§ 3} zum Beweise des allgemeinen Satzes eine zweite Kette von Schlüssen hinzutreten.

\ShortRule
\Center{Ausgegeben am 25. Januar.}

\clearpage\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Schottky-en-1,level=0]{English AI translation}
% Five papers by Friedrich Schottky (1877–1904) and his remark of 1906 on paper 5. AI-translated English.
% OpenAI GPT-6.2 Sol at reasoning effort max in Codex translated the German. OpenAI GPT-6.3 Astra in Codex at reasoning effort max checked and assembled the drafts.
% Claude Opus 5.6 at effort medium compared the English with the German for the five papers. This check did not include no. 5a.
% CC0 1.0 applies only to the project’s own contributions.
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Conformal mapping (1877)}
\Source{\emph{J.\ reine angew.\ Math.} 83 (1877), pp.~300--351. See \href{https://www.numdam.org/item/AFST_1902_2_4__45_0.pdf}{R.~Le Vavasseur (1902)}, French exposition in part, through \S\,8, examples I and II.}
\PaperTitle{\NFolio{SC77}{300}On the Conformal Mapping of Multiply Connected Plane Surfaces.}
\Center{(By Mr. \emph{F. Schottky}.)}
In a plane whose points are determined by the values of a complex variable \(x=\xi+i\eta\), draw a closed curve \(L\) without self-intersections. We denote the simply connected region enclosed by this curve by \(A\). By a transformation of the variable, \(x'=f(x)\), we can map this surface conformally into another plane \(x'\) in such a way that the boundary of the image \(A'\) is any prescribed simple closed curve in the plane \(x'\). The mapping is completely determined once we specify a pair of corresponding interior points and a pair of corresponding boundary points, one point of each pair on each surface. But we can choose these points as we please.

For \(A'\) we take a particular region of the plane \(x'\), namely the positive half-plane; the boundary of \(A'\) is then the real line. In this case the theorem just stated takes the following form: We can determine a function \(x'=f(x)\) that in the interior of the region \(A\) takes on all the complex values of the positive half-plane, each exactly once. This function is completely determined if we specify one point in the interior of \(A\) at which we are to have \(f(x)=i\), and a second on the boundary at which we are to have \(f(x)=0\). Let us indicate briefly here how to arrive at this function by means of a general theorem proved by Mr. \emph{Schwarz}\Fn{Ueber die Integration der partiellen Differentialgleichung \(\frac{\partial^{2}u}{\partial x^{2}}+\frac{\partial^{2}u}{\partial y^{2}}=0\) unter vorgeschriebenen Grenz- und Unstetigkeitsbedingungen. By Mr. \emph{H. A. Schwarz}. From the Monatsberichte der Königl. Akademie der Wissenschaften zu Berlin for October 1870.}. The theorem reads as follows:

If \(A\) is a simply or multiply connected region of finite extent, and a finite, continuously varying quantity \(z\) is uniquely defined at all points of its boundary, then there is one and only one function \(u\) which, together with all its derivatives, \NFolio{SC77}{301}is finite, continuous and single-valued in the interior of \(A\), satisfies the differential equation \(\frac{\partial^{2}u}{\partial\xi^{2}}+\frac{\partial^{2}u}{\partial\eta^{2}}=0\) and agrees in value on the boundary of \(A\) with \(z\)\Fn{Mr. \emph{Schwarz} has given two proofs of this theorem. The first applies to a surface that may be simply or multiply connected but whose boundary consists of a finite number of arcs of analytic curves. The second applies to a simply connected domain whose boundary need not meet this condition but is everywhere convex. With the help of this last result we can prove the general theorem in the form given above by the alternating method used by Mr. \emph{Schwarz}.}.

We can make the following application of this theorem, first to the simply connected domain \(A\):

Let \(p(x)\) be a rational function of \(x\) with arbitrary real or complex coefficients, subject only to the condition that none of the points at which it becomes infinite lies on the curve \(L\). It follows from the theorem just cited that there is a function \(F(x)\) whose imaginary part agrees on the boundary of \(A\) with the imaginary part of \(p(x)\) and which has the character of a polynomial everywhere in the interior of this region. This gives us a function \(K(x)=p(x)-F(x)\) which behaves in the interior of \(A\) like the rational function \(p(x)\) and takes real values on the curve \(L\).

These two conditions also determine \(K(x)\) completely up to an additive real constant. If \(p(x)\) is nowhere infinite in the region, \(K(x)\) is a real constant. Further, any rational expression with real coefficients formed from several functions of this kind again represents a function of the same kind.

We now form two particular functions \(K(x)\) by setting first \(p(x)=\frac{1}{x-a}\) (where \(x=a\) is to be a point in the interior of the region) and then \(p(x)=\frac{i}{x-a}\). Near the point \(x=a\) these two functions have the following expansions:
\[\begin{aligned} u&=\frac{1}{x-a}+u_{0}+u_{1}(x-a)+\text{etc.}, \\ v&=\frac{i}{x-a}+v_{0}+v_{1}(x-a)+\text{etc.} \end{aligned}\]

We can first prove that all the functions \(K(x)\) can be expressed rationally in terms of \(u\) and \(v\) with real coefficients. But \(u\) and \(v\) themselves \NFolio{SC77}{302}are connected by a quadratic equation. If we set \(u_{0}+v_{0}i=g+hi\), where \(g\) and \(h\) are real quantities, it follows from the two expansions of \(u\) and \(v\) that the expression
\[(u-g)^{2}+(v-h)^{2}\]
does not become infinite at the point \(x=a\). It is therefore finite everywhere in the interior and on the boundary, and real on the boundary; it must consequently be equal to a constant which, since it is certainly positive, we denote by \(R^{2}\). Thus
\[(u-g)^{2}+(v-h)^{2}=R^{2}.\]

If we now set \(t=\frac{v-h+R}{u-g}\), we can express \(u\) and \(v\), and hence all the other functions \(K(x)\) as well, rationally in terms of \(t\) with real coefficients. We can prove further that the only complex values \(t\) takes in the interior of \(A\) are those whose second coordinate is positive (at the point \(x=a\) we have \(t=i\)), and that it takes each of them exactly once. All this still holds if we replace \(t\) by a linear function with real coefficients, \(\tau=\frac{\alpha+\beta t}{\gamma+\delta t}\). The coefficients must, however, satisfy the inequality \(\beta\gamma-\alpha\delta>0\) so that when \(t=i\) the second coordinate of \(\tau\) is positive too. We can choose \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) so that at the point \(x=a\) we again have \(\tau=i\), in which case \(\tau=\frac{t-\varkappa}{1+\varkappa t}\), and we can in turn choose \(\varkappa\) so that \(\tau\) vanishes at a prescribed point of the boundary. --- Thus in this case, by studying the relations between the functions \(K(x)\), we learn under what conditions the region can be mapped conformally onto the half-plane.

\Head{\SecKey{1-s1}§. 1.}
To begin with, let a simple closed curve \(L_{0}\) once again cut off a finite region from the infinite plane of the complex quantity \(x=\xi+\eta i\). Within this region let \(n-1\) other curves \(L_{1}\), \(L_{2}\), \(\ldots\) \(L_{n-1}\) of the same kind be drawn, each enclosing a separate domain. We then have an \(n\)-fold connected part of the plane, bounded on the outside by \(L_{0}\) and on the inside by \(L_{1}L_{2}\ldots L_{n-1}\). We denote it by \(A\).

We now form the following expression:
\[p(x)=R(x)+iC_{1}\log R_{1}(x)+iC_{2}\log R_{2}(x)+\text{ etc.}\]
\NFolio{SC77}{303}Let \(C_{1}\), \(C_{2}\) etc. be real constants and \(R(x)\), \(R_{1}(x)\) etc. rational functions of \(x\) with arbitrary real or complex coefficients, subject only to the restriction that \(p(x)\) must nowhere become infinite on the boundary of \(A\). If we now separate \(p(x)\) into its real and imaginary parts,
\[p(\xi+i\eta)=p_{1}(\xi,\eta)+ip_{2}(\xi,\eta)\]
then \(p_{2}(\xi,\eta)\) is a single-valued function with a definite finite value at each point of the boundary. We also take a system of \(n\) arbitrary real constants
\[c_{0}, \quad c_{1}, \quad \ldots, \quad c_{n-1}\]
and determine a quantity \(z\) at all points of the boundary by the following conditions: we are to have \(z=c_{0}+p_{2}(\xi,\eta)\) on the curve \(L_{0}\), \(=c_{1}+p_{2}(\xi,\eta)\) on \(L_{1}\), etc., and finally \(z=c_{n-1}+p_{2}(\xi,\eta)\) on the curve \(L_{n-1}\). Then \(z\) satisfies all the conditions of the general theorem stated in the introduction. There is therefore a function \(\varphi(\xi,\eta)\) which satisfies the differential equation \(\frac{\partial^{2}\varphi}{\partial\xi^{2}}+\frac{\partial^{2}\varphi}{\partial\eta^{2}}=0\), is everywhere finite and regular in the interior of the surface \(A\) and is equal on its boundary to the quantity \(z\) just defined.

The differential equation implies that
\[\frac{\partial\varphi}{\partial\eta}d\xi-\frac{\partial\varphi}{\partial\xi}d\eta\]
is the total differential of a new function \(\psi(\xi,\eta)\). This function need not be single-valued, but since its derivatives are, it can increase along a closed path in the interior of the domain \(A\) only by a period. Such a period is given by the integral
\[\int\left(\frac{\partial\varphi}{\partial\eta}d\xi-\frac{\partial\varphi}{\partial\xi}d\eta\right)=2\omega\]
taken along this path. We choose \(n-1\) particular period paths \(L_{1}'\), \(L_{2}'\), \(\ldots\), \(L_{n-1}'\). We draw the curve \(L_{\nu}'\) so that of the boundary curves \(L_{1}\), \(L_{2}\), \(\ldots\), \(L_{n-1}\) it encloses only \(L_{\nu}\) and leaves all the others outside. The period \(2\omega_{\nu}\) found along this path of integration is then independent of the particular shape of the path. For let \(L_{\nu}''\) be a second curve enclosing \(L_{\nu}'\) just as \(L_{\nu}\) is enclosed by \(L_{\nu}'\). Then the double integral
\[\int\left(\frac{\partial^{2}\varphi}{\partial\xi^{2}}+\frac{\partial^{2}\varphi}{\partial\eta^{2}}\right)d\xi d\eta\]
\NFolio{SC77}{304}taken over the region bounded by \(L_{\nu}'\) and \(L_{\nu}''\), is equal to
\[\int\left(\frac{\partial\varphi}{\partial\eta}d\xi-\frac{\partial\varphi}{\partial\xi}d\eta\right)\]
if we take this integral along the two boundary curves \(L_{\nu}'\) and \(L_{\nu}''\). Now the first integral is obviously zero. We thus have
\[2\omega_{\nu}-2\overline{\omega}_{\nu}=0.\]
The periods of \(\psi(\xi,\eta)\) are therefore \(2\omega_{1}\), \(2\omega_{2}\), \(\ldots\) \(2\omega_{n-1}\), and since every path of integration can be made up of paths of the kind described, we can write every period of \(\psi\) in the form
\[2\omega=2m_{1}\omega_{1}+2m_{2}\omega_{2}+\cdots+2m_{n-1}\omega_{n-1}\]
where \(m_{1}\), \(m_{2}\), \(\ldots\), \(m_{n-1}\) are positive or negative integers.

From \(\varphi\) and \(\psi\) we now form the complex function
\[f=\psi+i\varphi.\]
The differential of this function is
\[\begin{aligned} df&=\frac{\partial\varphi}{\partial\eta}d\xi-\frac{\partial\varphi}{\partial\xi}d\eta+i\left(\frac{\partial\varphi}{\partial\xi}d\xi+\frac{\partial\varphi}{\partial\eta}d\eta\right) \\ &=\left(\frac{\partial\varphi}{\partial\eta}+i\frac{\partial\varphi}{\partial\xi}\right)(d\xi+id\eta). \end{aligned}\]
This shows that \(f\) is a function of \emph{one} complex variable \(x=\xi+i\eta\):
\[\psi(\xi,\eta)+i\varphi(\xi,\eta)=f(x).\]

All the derivatives of \(f\) are finite, continuous, single-valued functions in the interior of the domain. Hence if \(x=x_{0}\) is a point in the interior of \(A\), we can expand \(f\) in a convergent series in positive integral powers of \(x-x_{0}\).

If we now form the difference
\[p(x)-f(x)=F(x)\]
we get a function with the following properties. In the interior of \(A\), \(F(x)\) behaves like the arbitrarily prescribed logarithmic-rational function \(p(x)\) (that is, the difference between the two has everywhere the character of an entire function). Second, on each of the \(n\) boundary curves its imaginary part has a constant value which we may choose at will. Third, the periods of \(F(x)\) are all real and are integral linear combinations of those of \(p(x)\) and the \(n-1\) periods of \(f(x)\). We still have to consider how to represent \(F(x)\) near a point \NFolio{SC77}{305}\(x=x_{0}\) of the boundary. Let \(\lambda\) be an arc of the boundary \(L_{\nu}\) containing the point \(x_{0}\). We join its endpoints by a curve \(\mu\). This gives us a simply connected region \(\alpha\) which coincides near the point \(x_{0}\) with \(A\). By a transformation \(t=\varphi(x)\) we map this region onto the positive half-plane in such a way that the point \(x_{0}\) corresponds to the origin. This transformation turns \(F(x)+c_{\nu}i\) into a function \(f(t)\) which is real for all real values of \(t\) within a certain distance of the origin and has the character of an entire function at all points near the origin on the positive side of the real line. Now in the negative half-plane we can define a second function \(g(t)\) whose value at each point is the conjugate of the value of \(f(t)\) at the corresponding point of the positive half-plane. Then \(f(t)\) and \(g(t)\) agree in value on the real line, so that \(g(t)\) is the analytic continuation of \(f(t)\). But this shows that we can expand \(f(t)\) in positive integral powers of \(t\), and since this function is itself real for real values of \(t\), the coefficients of the expansion must themselves be real. Thus near the point \(x_{0}\) we can express \(F(x)\) in terms of the quantity \(t\) as follows:
\[F(x)=-c_{\nu}i+F_{0}+F_{1}t+F_{2}t^{2}+\text{ etc.}\]
where \(F_{0}\), \(F_{1}\), \(F_{2}\) etc. are real coefficients.

\Head{\SecKey{1-s2}§. 2.}
We begin with a more special class of the functions defined in the preceding section. First we stipulate that the constants \(c_{0}\), \(c_{1}\), \(c_{2}\), \(\ldots\) \(c_{n-1}\) are all to be zero, and second we take for \(p(x)\) a rational function \(R(x)\). The functions we then get, which we denote by \(H(x)\), have the character of rational functions everywhere in the interior of \(A\) and take real values on its boundary.

A combination of several \(H\)-functions,
\[H=c_{1}H_{1}+c_{2}H_{2}+c_{3}H_{3}+\text{etc.}\]
where \(c_{1}\), \(c_{2}\), \(c_{3}\) etc. are real constants, is of course again a function of the same kind, and if along a period path the individual functions \NFolio{SC77}{306}\(H_{1}\), \(H_{2}\), \(H_{3}\) etc. change by \(2\omega_{1}\), \(2\omega_{2}\), \(2\omega_{3}\), then
\[2c_{1}\omega_{1}+2c_{2}\omega_{2}+2c_{3}\omega_{3}+\cdots\]
is the period of \(H\) for this path. We can choose the coefficients \(c_{1}\), \(c_{2}\) etc. so that all \(n-1\) periods vanish. This shows that among the functions \(H(x)\) there are some that have the character of \emph{single-valued} rational functions in the interior of the domain. We denote these by \(K(x)\). Any polynomial in several of these functions with real coefficients again represents a function of the class \(K(x)\).

Further, every function \(H(x)\) or \(K(x)\) that is nowhere infinite is necessarily a real constant.

Now let \(x=a\) be a point in the interior of \(A\) and \(p(x)\) a rational function that becomes infinite only at the point \(x=a\). We suppose it written in the form
\[p(x)=C+\frac{C_{1}}{x-a}+\frac{C_{2}}{(x-a)^{2}}+\cdots+\frac{C_{m}}{(x-a)^{m}}.\]
We now want to combine two \(H\)-functions into a complex function \(\mathfrak{H}(x)=H(x)+iH'(x)\) which behaves like \(p(x)\) in the interior of the domain \(A\), while its conjugate \(\overline{\mathfrak{H}}(x)=H(x)-iH'(x)\) remains finite at every point of this region. The necessary and sufficient condition for this is that in the domain \(A\), \(H(x)\) behave like \(\frac{1}{2}p(x)\) and \(H'(x)\) like \(\frac{-i}{2}p(x)\). Thus \(\mathfrak{H}(x)\) is completely determined up to an additive constant.

If we set \(p(x)=\frac{1}{(x-a)^{\mu}}\), we get a particular \(\mathfrak{H}\)-function \(\mathfrak{H}_{\mu}(x)\), and it is clear that the general function can be expressed in terms of these as follows:
\[\mathfrak{H}(x)=\text{const.}+C_{1}\mathfrak{H}_{1}(x)+C_{2}\mathfrak{H}_{2}(x)+\cdots+C_{m}\mathfrak{H}_{m}(x).\]

But we make one more change in this system of functions. Take any one of them, \(\mathfrak{H}_{\mu}(x)\). It may be possible to add to \(\mathfrak{H}_{\mu}(x)\) a combination of lower order
\[c_{1}\mathfrak{H}_{\mu-1}(x)+c_{2}\mathfrak{H}_{\mu-2}(x)+\cdots+c_{\mu-1}\mathfrak{H}_{1}(x)\]
so that the sum is a single-valued function \(\mathfrak{K}_{\mu}(x)\). If we denote the periods of \(\mathfrak{H}_{\mu}(x)\) by \(2\omega_{1}^{(\mu)}\), \(2\omega_{2}^{(\mu)}\), \(\ldots\) \(2\omega_{n-1}^{(\mu)}\), all we need for this is that the system of linear equations
\[2\omega_{h}^{(\mu)}+2c_{1}\omega_{h}^{(\mu-1)}+2c_{2}\omega_{h}^{(\mu-2)}+\cdots+2c_{\mu-1}\omega_{h}^{(1)}=0, \quad (h=1,2,3,\ldots n-1)\]
\NFolio{SC77}{307}have a solution. In this case we replace \(\mathfrak{H}_{\mu}(x)\) by \(\mathfrak{K}_{\mu}(x)\). The other possibility is that no single-valued function expressible linearly in terms of \(\mathfrak{H}_{1}\), \(\mathfrak{H}_{2}\), \(\ldots\) \(\mathfrak{H}_{\mu}\) becomes infinite to order \(\mu\). In that case we keep \(\mathfrak{H}_{\mu}(x)\).

The sequence of indices \(\mu\) thus splits into two groups. Let \(\alpha\), \(\beta\), \(\gamma\ldots\) be, in increasing order, the indices of those \(\mathfrak{H}_{\mu}\) which we could replace by the single-valued \(\mathfrak{K}_{\mu}\), and let \(k_{1}\), \(k_{2}\), \(k_{3}\ldots\) be the rest. The number \(\varrho\) of members of this second group is finite and at most \(n-1\). For suppose there were \(n\) numbers \(k_{1}\), \(k_{2}\), \(\ldots\) \(k_{n}\). Then it would be impossible to choose a system of nonzero coefficients \(c\) so that
\[c_{1}\mathfrak{H}_{k_{1}}+c_{2}\mathfrak{H}_{k_{2}}+\cdots+c_{n}\mathfrak{H}_{k_{n}}\]
would be single-valued. It would follow that the system of equations
\[2c_{1}\omega_{h}^{(k_{1})}+2c_{2}\omega_{h}^{(k_{2})}+\cdots+2c_{n}\omega_{h}^{(k_{n})}=0, \quad (h=1,2,\ldots n-1)\]
had no solution. But such a system always has a solution, so we see that the assumption is false. Thus \(\varrho\leqq n-1\). (We will prove later that only the lower sign holds.)

We can now represent every function \(\mathfrak{H}(x)\) as follows:
\[\mathfrak{H}(x)=C_{1}\mathfrak{H}_{k_{1}}(x)+C_{2}\mathfrak{H}_{k_{2}}(x)+\cdots+C_{\varrho}\mathfrak{H}_{k_{\varrho}}(x)+A\mathfrak{K}_{\alpha}(x)+B\mathfrak{K}_{\beta}(x)+\text{etc.}+\text{const.}\]

The combination
\[C_{1}\mathfrak{H}_{k_{1}}(x)+C_{2}\mathfrak{H}_{k_{2}}(x)+\cdots+C_{\varrho}\mathfrak{H}_{k_{\varrho}}(x)\]
can never by itself represent a single-valued function. Hence if \(\mathfrak{H}(x)\) is single-valued, all \(\varrho\) coefficients \(C_{1}\), \(C_{2}\), \(\ldots\) \(C_{\varrho}\) must vanish. In this case the two functions \(H(x)\) and \(H'(x)\) that make up \(\mathfrak{H}(x)\) must themselves belong to the class \((K)\). For suppose that along a period path, \(H(x)\) changes by \(2\omega\) and \(H'(x)\) by \(2\omega'\). Then \(\mathfrak{H}(x)\) changes by the period \(2\omega+2\omega'i\). For this period to vanish, \(\omega\) must vanish and we must have \(\omega'=0\) as well. We have therefore proved the theorem:

All functions \(\mathfrak{K}(x)=K(x)+iK'(x)\) that become infinite only at the point \(x=a\), while their conjugates \(\overline{\mathfrak{K}}(x)=K(x)-iK'(x)\) remain finite even at this point, can be written in the form
\[\mathfrak{K}(x)=\text{const.}+A\mathfrak{K}_{\alpha}(x)+B\mathfrak{K}_{\beta}(x)+C\mathfrak{K}_{\gamma}(x)+\text{etc.}\]

\Head{\SecKey{1-s3}§. 3.}
We denote by \(u\) the function \(\mathfrak{K}_{\alpha}(x)\), that is, the function \(\mathfrak{K}(x)\) which becomes infinite to the lowest order at the point \(x=a\). Further, let \NFolio{SC77}{308}\(\mu\) be any number in the sequence \(\alpha\), \(\beta\), \(\gamma\ldots\). Then we can write
\[\mu=m\alpha+\mu'\]
where either \(\mu'\) \(=0\) or it is the smallest member of the sequence that is \(\equiv\mu \mon{\alpha}\). Then \(u^{m}\mathfrak{K}_{\mu'}(x)\) is one of the functions \(\mathfrak{K}(x)\), and since it becomes infinite to order \(\mu\) at the point \(x=a\), we can write it in the form
\[u^{m}\mathfrak{K}_{\mu'}(x)=\mathfrak{K}_{\mu}(x)+\cdots+B\mathfrak{K}_{\beta}(x)+A\mathfrak{K}_{\alpha}+\text{const.}\]
This shows that in the sequence \(\mathfrak{K}_{\alpha}(x)\), \(\mathfrak{K}_{\beta}(x)\), \(\mathfrak{K}_{\gamma}(x)\) etc. we can replace \(\mathfrak{K}_{\mu}(x)\) by \(u^{m}\mathfrak{K}_{\mu'}(x)\). If we do this for all the numbers in the sequence \(\alpha\), \(\beta\), \(\gamma\ldots\), we get \(\alpha-1\) distinct values of \(\mu'\) besides \(\mu'=0\). We denote the functions \(\mathfrak{K}_{\mu'}\) belonging to these indices in turn by \(u_{1}\), \(u_{2}\), \(\ldots\) \(u_{\alpha-1}\) and set \(u_{0}=1\). Each function \(\mathfrak{K}_{\mu}(x)\) then has the form \(u^{m}u_{h}(h=0,\penalty300 1,\penalty300 2,\penalty300 \ldots\alpha-1)\). It follows that we can represent the general function \(\mathfrak{K}(x)\) as follows:
\[\mathfrak{K}(x)=\sum_{h=0}^{\alpha-1}G_{h}(u)u_{h}\]
where \(G_{0}\), \(G_{1}\), \(\ldots\) \(G_{\alpha-1}\) are polynomials in \(u\). But every power of a \(\mathfrak{K}\)-function is again a function of the same class. Let \(\alpha'\) be the smallest of the numbers \(\alpha\), \(\beta\), \(\gamma\) etc. relatively prime to \(\alpha\), and let \(v=\mathfrak{K}_{\alpha'}(x)\). Then \(v\) and every power of this quantity are linear functions of \(u_{0}\), \(u_{1}\), \(\ldots\) \(u_{\alpha-1}\):
\[\begin{aligned} v&=\sum G_{h}^{(1)}(u)u_{h}, \\ v^{2}&=\sum G_{h}^{(2)}(u)u_{h}, \\ \hdotsfor{2} \\ v^{\alpha-1}&=\sum G_{h}^{(\alpha-1)}(u)u_{h}. \end{aligned}\]
We can solve these equations for \(u_{1}\), \(u_{2}\), \(\ldots\) \(u_{\alpha-1}\) (\(u_{0}\) is equal to one). For if we could not, there would already be a linear equation between the quantities \(v\), \(v^{2}\), \(\ldots\) \(v^{\alpha-1}\) with coefficients that are rational functions of \(u\). This is impossible. For near the point \(x=a\) the functions \(u\) and \(v\) have the following expansions:
\[\begin{aligned} u&=\frac{1}{(x-a)^{\alpha}}+\frac{u_{\alpha-1}}{(x-a)^{\alpha-1}}+\frac{u_{\alpha-2}}{(x-a)^{\alpha-2}}+\text{etc.} \\ v&=\frac{1}{(x-a)^{\alpha'}}+\frac{v_{\alpha'-1}}{(x-a)^{\alpha'-1}}+\text{etc.} \end{aligned}.\]
These series, when substituted in the equation \(G(u,v)=0\), must satisfy it identically. But now the two expansions \NFolio{SC77}{309}of \(u\) and \(v\) give, for one infinitely large value of \(u\), \(\alpha\) distinct infinitely large values of \(v\). Hence the equation \(G(u,v)=0\) must be of degree at least \(\alpha\) in \(v\). This shows that we can express the quantities \(u_{1}\), \(u_{2}\), \(\ldots\) \(u_{\alpha-1}\) in terms of \(u\) and \(v\) as follows:
\[u_{h}=R_{h}+R_{h}'\cdot v+R_{h}^{(2)}\cdot v^{2}+\cdots+R_{h}^{(\alpha-1)}\cdot v^{\alpha-1}\]
where \(R_{h}\), \(R_{h}'\) etc. are rational functions of \(u\). Since we had already put the general function \(\mathfrak{K}\) in the form \(\sum G_{h}(u)u_{h}\), we now find: \emph{Every function \(\mathfrak{K}(x)\) can be expressed rationally in terms of \(u\) and \(v\), and in fact in the form}
\[\mathfrak{K}(x)=R(u)+R'(u)v+\cdots+R^{(\alpha-1)}(u)v^{\alpha-1}.\]
But \(v^{\alpha}\) is itself such a function. It follows that \emph{\(u\) and \(v\) are connected by an algebraic equation \(G(u,v)=0\) of degree \(\alpha\) in \(v\).}

\Head{\SecKey{1-s4}§. 4.}
We now prove that every single-valued function \(K(x)\) which behaves like a rational function in the interior of \(A\) and has finite real values on the boundary can be expressed rationally in terms of \(u\) and \(v\).

Let
\[x_{1}, \quad x_{2}, \quad x_{3}, \quad \ldots \quad x_{m}\]
be the points at which \(K(x)\) becomes infinite and
\[\alpha_{1}, \quad \alpha_{2}, \quad \alpha_{3}, \quad \ldots \quad \alpha_{m}\]
the corresponding orders.

The function \(u'=K_{\alpha}(x)-iK_{\alpha}'(x)\), conjugate to our \(u=K_{\alpha}(x)+iK_{\alpha}'(x)\), is finite at every point of the domain. Let \(g_{1}'\), \(g_{2}'\), \(\ldots\) \(g_{m}'\) denote the values of \(u'\) at the points \(x_{1}\), \(x_{2}\), \(\ldots\) \(x_{m}\). If we now form the expression
\[P'=(u'-g_{1}')^{\alpha_{1}}(u'-g_{2}')^{\alpha_{2}}\ldots(u'-g_{m}')^{\alpha_{m}}\]
the product \(K(x)\cdot P'\) no longer becomes infinite anywhere in the domain \(A\). But this product is formed rationally from \(K(x)\), \(K_{\alpha}(x)\) and \(K_{\alpha}'(x)\), so that we can resolve it into two \(K\)-functions
\[K(x)P'=K_{1}(x)-iK_{2}(x).\]
We get the conjugate expression by changing \(u'\) to \(u\) \NFolio{SC77}{310}and replacing the quantities \(g_{1}'\), \(g_{2}'\), \(\ldots\) \(g_{m}'\) by their conjugates \(g_{1}\), \(g_{2}\), \(\ldots\) \(g_{m}\). Thus if we denote by \(P\) the product
\[P=(u-g_{1})^{\alpha_{1}}(u-g_{2})^{\alpha_{2}}\ldots(u-g_{m})^{\alpha_{m}}\]
then \(K(x)P\) is a function \(K_{1}(x)+iK_{2}(x)\) whose conjugate is nowhere infinite in the domain \(A\).

Further, let \(h_{1}\), \(h_{2}\), \(\ldots\) \(h_{m}\) be the values of the function \(u\) at the points \(x_{1}\), \(x_{2}\), \(\ldots\) \(x_{m}\). We then form the product
\[Q=(u-h_{1})^{\alpha_{1}}(u-h_{2})^{\alpha_{2}}\ldots(u-h_{m})^{\alpha_{m}}.\]
(If the point \(a\) is among the singular points, the factor referring to this point drops out of the expression \(Q\).) Then \(K(x)\cdot P\cdot Q\) is a function that becomes infinite only at the point \(x=a\) and has the further property that its conjugate is finite at every point of the domain \(A\). But such a function can be expressed rationally in terms of \(u\) and \(v\), as we proved in the preceding section. Thus \(K(x)\cdot P\cdot Q\), and consequently \(K(x)\) itself, is a rational function of \(u\) and \(v\), and this proves the theorem.

But \(u\) and \(v\) are quantities which take nonreal values on the boundary and so do not belong to the class of quantities \(K\), although they are formed rationally from such quantities. We therefore propose to replace them by two \(K\)-functions \(p\) and \(q\). For every function of this class to be expressible rationally in terms of \(p\) and \(q\), we need only choose \(p\) and \(q\) so that \(u\) and \(v\) become rational functions of \(p\) and \(q\). We set \(u=u_{1}+iu_{2}\), \(v=v_{1}+iv_{2}\), where \(u_{1}\), \(v_{1}\), \(u_{2}\), \(v_{2}\) are \(K\)-functions. We can therefore look on \(u_{2}\), \(v_{1}\), \(v_{2}\) as algebraic functions of \(u_{1}\). If we now set \(u_{1}=p\), \(\lambda u_{2}+\mu v_{1}+\nu v_{2}=q\), where \(\lambda\), \(\mu\), \(\nu\) are real constants, we know from algebra that \(u_{2}\), \(v_{1}\), \(v_{2}\) can be expressed rationally in terms of \(p\) and \(q\), provided we do not give \(\lambda\), \(\mu\), \(\nu\) certain exceptional values. Thus we can choose \(p\) and \(q\) so that \(u_{1}+iu_{2}\), \(v_{1}+iv_{2}\) become rational functions of these quantities, \(u=R(p,q)\), \(v=R'(p,q)\). Then \(p\) and \(q\) are likewise connected by an equation \(\mathfrak{G}(p,q)=0\) which we get from \(G(u,v)=0\) by substituting these expressions in the latter equation. But the equation \(\mathfrak{G}(p,q)=0\) must have real coefficients, since the functions \(p\) and \(q\) are real at every point of the boundary and so there are infinitely many real pairs of values \((p,q)\). After this transformation we can state the theorem above as follows:

\NFolio{SC77}{311}All functions of the class \(K\) are connected with one another by algebraic equations with real coefficients. We can select two particular ones \(p\) and \(q\) from among them so that every function \(K(x)\) is a rational function of \(p\) and \(q\), and indeed one with real coefficients. The last point is immediately clear. For if \(K(x)=R_{1}(p,q)+iR_{2}(p,q)\), then \(R_{2}(p,q)\), considered as a function of \(x\), would have to vanish at every point of the boundary. Thus \(R_{2}(p,q)\) would have to be zero for infinitely many pairs of values \((p,q)\). It follows that \(R_{2}(p,q)\) must be identically zero.

The question now is how to represent the most general functions \(F(x)\) defined at the outset in terms of \(p\) and \(q\).

Let \(F(x)\) be any one of them. By definition \(F(x)\) has everywhere in the interior of \(A\) the character of a logarithm or of a rational function, and can be many-valued only through its periods. Its derivative \(\frac{dF(x)}{dx}\) therefore has everywhere the character of a single-valued rational function. The same holds for \(\frac{dp}{dx}=\frac{dK(x)}{dx}\) and so also for the quotient \(\frac{F'(x)}{K'(x)}=\frac{dF}{dp}\).

Let us now see how this quotient behaves at a point \(x_{0}\) on the boundary. If, as in \Go{en-1-s1}{§ 1}, we substitute the quantity \(t\) for \(x\), then \(\frac{F'(x)}{K'(x)}\) becomes
\[\frac{dF}{dp}=\frac{\frac{dF}{dt}}{\frac{dp}{dt}}.\]
Here we can expand both numerator and denominator in series in positive integral powers of \(t\) with real coefficients. Carrying out the division gives
\[\frac{dF}{dp}=C_{\mu}t^{\mu}+C_{\mu+1}t^{\mu+1}+C_{\mu+2}t^{\mu+2}+\text{etc.}\ldots\]
where \(\mu\) may be a positive or negative integer or zero, and \(C_{\mu}\), \(C_{\mu+1}\) etc. are real coefficients. We can easily form a polynomial \(G(p)\) with real coefficients such that the product \(G(p)\frac{dF}{dp}\) is nowhere infinite on the boundary. It then has all the properties of a function \(K(x)\) and can therefore be expressed rationally in terms of \(p\) and \(q\). Thus \(\frac{dF}{dp}\) too is a rational function of \(p\) and \(q\), and so \(F\) is an integral function of these quantities. This gives us the theorem:

\NFolio{SC77}{312}\emph{All functions of the classes \(F(x)\) and \(H(x)\) are real integral functions of the quantities \(p\) and \(q\).}

\Head{\SecKey{1-s5}§. 5.}
I. Let \(x=x_{0}\) be any point in the interior of \(A\). As we have shown, we can then form two functions \(K_{1}(x)\), \(K_{2}(x)\) with the following expansions near this point:
\[\begin{aligned} K_{1}(x)&=i(x-x_{0})^{-\mu}+C_{1}(x-x_{0})^{-\mu+1}+\cdots \\ K_{2}(x)&=(x-x_{0})^{-\mu}+C_{1}'(x-x_{0})^{-\mu+1}+\cdots \end{aligned}.\]
Both are rational functions of \(p\) and \(q\) with real coefficients, and so is their quotient
\[\frac{K_{1}(x)}{K_{2}(x)}=R(p,q).\]
This rational expression must take a real value if we substitute a real pair of values for \((p,q)\). But if we denote by \((p_{0},q_{0})\) the values of \(p\) and \(q\) at the point \(x_{0}\), we have
\[R(p_{0},q_{0})=i\]
hence \((p_{0},q_{0})\) cannot be a real pair of values. The following theorem therefore holds:

At every point in the interior of \(A\) at least one of the quantities \((p,q)\) must have an imaginary value.

II. My highly esteemed teacher, Professor \emph{Weierstrass}, presented the theory of algebraic functions and their integrals as an introduction to \emph{Abel}ian functions (winter semester 1873|74). The whole method of this investigation is drawn from that theory. According to it, if two quantities \(p\), \(q\) are connected by an irreducible equation \(\mathfrak{G}(p,q)=0\), we can always form rational functions of them that become infinite only at one arbitrarily chosen place of the configuration defined by this equation.

Let \((p_{0},q_{0})\) be a real pair of values satisfying the equation \(\mathfrak{G}(p,q)=0\). Then there is certainly a rational function \(R(p,q)\) with real coefficients that becomes infinite only at this place of the algebraic configuration. If we now think of \(p\) and \(q\) as functions of \(x\), \(R(p,q)\) becomes a function of \(x\) that takes real values on the boundary of the domain \(A\) and becomes infinite only for those values of \(x\) for which \(p\) has the value \(p_{0}\) and \(q\) the value \(q_{0}\). Hence by the preceding theorem \(f(x)\) cannot become infinite in the interior of \(A\). But the only single-valued \NFolio{SC77}{313}function that is real on the boundaries and becomes infinite neither in the interior nor on the boundary is a constant. It follows that there must be at least one point of the boundary at which \(f(x)\) becomes infinite. There must therefore be at least one point on the curves \(L\) at which \(p=p_{0}\), \(q=q_{0}\). Thus we see:

To every real place of the configuration \((p,q)\) there corresponds at least one point on the boundary of \(A\).

III. Now let \(p_{0}=a+bi\), \(q_{0}=c+di\) be an imaginary place of the configuration. If we form a function \(R(p,q)\) that becomes infinite only at this place, its coefficients are necessarily complex. Let us therefore write it in the form
\[R(p,q)=R_{1}(p,q)+iR_{2}(p,q)\]
where \(R_{1}\) and \(R_{2}\) are then real expressions that become infinite only at the place \((p_{0},q_{0})\) and at its conjugate \(p_{0}'=a-bi\), \(q_{0}'=c-di\). If we now set \(R_{1}(p,q)=f(x)\), \(R_{2}(p,q)=g(x)\), these are functions of the class \(K(x)\). For since \(R_{1}\) and \(R_{2}\) are finite for every real pair of values \(p\), \(q\), neither \(f(x)\) nor \(g(x)\) can become infinite anywhere on the boundary. Consequently there must be at least one point in the interior of \(A\) at which \(f(x)\) and \(g(x)\) take infinitely large values. But this is possible only if at that point we have either \(p=p_{0}\), \(q=q_{0}\) or \(p=p_{0}'\), \(q=q_{0}'\). This gives us the following result:

\emph{If \((p_{0},q_{0})\) and \((p_{0}',q_{0}')\) are two conjugate imaginary places of the configuration, a point in the interior of the domain must correspond to one of these pairs of values.}

IV. \emph{But there is also only one point at which \(p\) and \(q\) take the values of one pair, and then no point at all in the interior of \(A\) corresponds to the other pair.} For suppose that at the point \(x_{0}\) we have \(p=p_{0}\), \(q=q_{0}\). We then form a function \(K(x)\) that becomes infinite only at this point. If we express it in terms of \(p\) and \(q\), \(K(x)=R(p,q)\), then \(R(p,q)\) becomes infinite when we set \(p=p_{0}\), \(q=q_{0}\) or \(p=p_{0}'\), \(q=q_{0}'\). Hence there can be no point in the interior of the surface at which \(p=p_{0}'\), \(q=q_{0}'\). Nor can there be a point other than \(x=x_{0}\) at which \(p=p_{0}\), \(q=q_{0}\), for otherwise \(R(p,q)\) would become infinite at this point too.

If we now take for each point \(x_{0}\) of the domain \(A\) the corresponding place \((p_{0},q_{0})\) of the algebraic configuration \((p,q)\), we get a continuous part of it, which we denote by \(B\). It follows first \NFolio{SC77}{314}from the theorem just proved that we get each place of \(B\) only once. Let \(B'\) be the locus of the points conjugate to the places of \(B\). It follows in the second place that \(B\) and \(B'\) have no point in common, and the third theorem shows that every imaginary place of the configuration must lie in one of these parts.

Thus the configuration \((p,q)\) splits into two conjugate halves \(B\) and \(B'\) in such a way that from any point of one half we can reach any point of that same half without crossing the real line, but no point of the other half.

V. Take a point \(x_{0}\) on one of the curves \(L\) and suppose that there \(p=p_{0}\), \(q=q_{0}\). We now denote by \(\alpha\) the part of the domain \(A\) in which \(|p-p_{0}|<\delta\), \(|q-q_{0}|<\varepsilon\), where \(\delta\) and \(\varepsilon\) are positive quantities to be taken as small as we please. In this way we can make the region as small as we please, and thus ensure that all its points lie as close as we please to the point \(x_{0}\). Now any second point \(x_{0}'\) at which we also had \(p=p_{0}\), \(q=q_{0}\) would have to lie on the boundary of \(\alpha\), and we see from this that it must coincide with \(x_{0}\).

We proved that to every real pair of values \((p_{0},q_{0})\) there corresponds at least one point \(x_{0}\) on the boundary. Here we see that there is only one. Thus to every place in the interior or on the boundary of \(B\) there corresponds a definite point in the interior or on the boundary of \(A\), and conversely. The boundary of \(B\) is the real curve \(\mathfrak{G}(p,q)=0\). To every closed branch of this curve there must now correspond a closed curve of the boundary of the domain \(A\), and conversely. We see from this that the curve \(\mathfrak{G}(p,q)=0\) must consist of \(n\) closed parts separated from one another.

\Head{\SecKey{1-s6}§. 6.}
We defined the function \(\mathfrak{K}_{\mu}(x)\) to become infinite only at the point \(x=a\), while its conjugate remained finite everywhere. Let \(\mathfrak{K}_{\mu}(x)=R(p,q;i)\). Then \(\overline{\mathfrak{K}}_{\mu}(x)=R(p,q;-i)\).

If \((g,h)\) is the place corresponding to the point \(x=a\), then \(R(p,q;i)\) is finite everywhere in the part \(B\) of the algebraic configuration except at the place \((g,h)\). Now let \((p_{0}',q_{0}')\) be any pair of values in the interior of \(B'\) and \((p_{0},q_{0})\) the conjugate pair in \(B\). Since \(\overline{\mathfrak{K}}_{\mu}(x)\) is to be finite everywhere in the interior of \(A\), \(R(p_{0},q_{0};-i)\) has a \NFolio{SC77}{315}finite value, which we denote by \(P+Qi\). But then \(R(p_{0}',q_{0}';i)=P-Qi\), so that \(R(p,q;i)\) is finite at every place of \(B'\). Thus the only place of the whole configuration at which \(R(p,q;i)\) becomes infinite is \((g,h)\), and, as is easy to see, it becomes infinite to order \(\mu\).

Now as we have seen, functions of this kind that become infinite only at the one place \((g,h)\) exist whenever \(\mu\) is one of the numbers \(\alpha\), \(\beta\), \(\gamma\ldots\). On the other hand, there is no such function if \(\mu\) is a number in the sequence \(k_{1}\), \(k_{2}\), \(\ldots\) \(k_{\varrho}\). Mr. \emph{Weierstrass} calls the number \(\varrho\) of terms missing from the sequence \(\alpha\), \(\beta\), \(\gamma\ldots\), which is independent of the choice of the place \((g,h)\), the rank of the equation \(\mathfrak{G}(p,q)=0\)\Fn{\(\varrho\) is the very number \emph{Riemann} denotes by \(p\).}.

We saw earlier that \(\varrho\leqq n-1\). We will now show that only the lower sign holds.

For this purpose we consider those functions \(F(x)\) which have the character of entire functions everywhere in the interior of the domain \(A\), and denote them by \(J(x)\). Let \(J_{\mu}(x)\) be the function \(J(x)\) whose imaginary part has the value \(i\) on the curve \(L_{\mu}\) and the value zero on all the other boundary curves. We then get the most general \(J\)-function whose imaginary part has the arbitrarily chosen values \(c_{0}i\), \(c_{1}i\), \(\ldots\) \(c_{n-1}i\) on the curves \(L_{0}\), \(L_{1}\), \(\ldots\) \(L_{n-1}\) by setting
\[J(x)=c_{0}i+\sum_{\mu=1}^{n-1}(c_{\mu}-c_{0})J_{\mu}(x).\]

If there were a linear relation between \(J_{1}(x)\), \(J_{2}(x)\), \(\ldots\) \(J_{n-1}(x)\),
\[\sum_{\mu=1}^{n-1}(A_{\mu}+B_{\mu}i)J_{\mu}(x)=A+Bi\]
then, since
\[J_{\mu}(x)=\int R_{\mu}(p,q)dp\]
is a real integral function of the quantities \(p\) and \(q\), differentiation would give
\[\sum(A_{\mu}+B_{\mu}i)R_{\mu}(p,q)=0\]
and this equation can hold only if we have simultaneously
\[\sum A_{\mu}R_{\mu}=0, \quad \sum B_{\mu}R_{\mu}=0.\]
Thus we need only show that there can be no relation of the \NFolio{SC77}{316}form
\[\sum A_{\mu}J_{\mu}(x)=A+Bi.\]

On the curve \(L_{0}\) all the quantities \(J_{\mu}\) are real. It follows that we must have \(B=0\). But on another curve \(L_{\mu}\) the imaginary part of \(J_{\mu}(x)\) is equal to \(i\), while all the other quantities are real. It follows that \(A_{\mu}=0\). Hence there can be no linear equation between \(J_{1}\), \(J_{2}\), \(\ldots\) \(J_{n-1}\).

Now it is easy to see that the integral \(\int R_{\mu}(p,q)dp\) is of the first kind. For it does not become infinite in the interior of \(B\) or on the boundary of this region, nor, since \(R_{\mu}\) is a real function of \(p\) and \(q\), at the corresponding places of \(B'\). Thus this integral has the character of an entire function at every place of the configuration \((p,q)\).

We know that the number \(\varrho\), which gives the rank of the equation \(\mathfrak{G}(p,q)=0\), is less than or equal to \(n-1\). Now since there are \(n-1\) linearly independent integrals of the first kind, \(\varrho\) cannot be less than \(n-1\). This proves the following theorem:

VI. \emph{The equation \(\mathfrak{G}(p,q)=0\) is of rank \(\varrho=n-1\).}

So far we have used \(H(x)\) and \(K(x)\) only for functions that do not become infinite on the boundary of \(A\). We could represent them by rational functions of \(p\) and \(q\) with real coefficients or by integrals of such expressions. But these rational functions and integral functions could become infinite only at imaginary places of the configuration. We now drop this restriction and take \(K(x)\) to mean any rational function of \(p\) and \(q\) with real coefficients, and \(H(x)\) a real integral function of the second kind. Then it is clear, first, that \(H(x)\) and \(K(x)\) behave like rational functions in the interior of \(A\), second, that their imaginary parts have constant values on the boundary curves (the value zero for the functions \(K(x)\)), and third, that \(H(x)\) can have only \(n-1\) periods, all of them real, while \(K(x)\) is single-valued. So far, then, they agree with the functions defined earlier. But if the function of \(p\) and \(q\) that represents \(H(x)\) or \(K(x)\) becomes infinite at a real place \((p_{0},q_{0})\) of the configuration, then \(H(x)\) too becomes infinite at the corresponding point \(x_{0}\) of the boundary of \(A\). For this point let \(t\) again be the corresponding \NFolio{SC77}{317}mapping function. Then only one place \((p,q)\) near \((p_{0},q_{0})\) corresponds to a small value of \(t\), and conversely. It follows that \(H(x)\), considered as a function of \(t\), becomes infinite for \(t=0\) to the same order as the corresponding integral at the place \((p_{0},q_{0})\).

Let \((g,h)\) now be any pair of values satisfying the equation \(\mathfrak{G}(p,q)=0\). Let \(\xi_{\alpha}\) be the rational function that becomes infinite only at this place and to the lowest order \(\alpha\), \(\xi_{\beta}\) such a function of the next higher order, and so on. If \((g,h)\) lies in the interior of \(B\), this sequence agrees with the functions we denoted earlier by \(\mathfrak{K}_{\alpha}\), \(\mathfrak{K}_{\beta}\), \(\mathfrak{K}_{\gamma}\). If \((g,h)\) lies in the interior of \(B'\), these functions correspond to the sequence \(\overline{\mathfrak{K}}_{\alpha}\), \(\overline{\mathfrak{K}}_{\beta}\), \(\overline{\mathfrak{K}}_{\gamma}\) etc. If, on the other hand, \((g,h)\) is a point of the real curve, \(\xi_{\alpha}\), \(\xi_{\beta}\), \(\xi_{\gamma}\) etc. are real functions of \(p\) and \(q\), and as functions of \(x\) they are \(K\)-functions which become infinite nowhere in the interior of the domain and only at one point of the boundary.

Mr. \emph{Weierstrass} has shown that there are always only finitely many places \((g,h)\) at which there exists a function \(\xi_{\alpha}\) of order less than \((\varrho+1)\).

We suppose that \((g,h)\) is one of these special places. Then \(\lambda\xi_{\alpha}+\mu\) is the most general function that becomes infinite here to order \(\alpha\), \(\lambda'\xi_{\beta}+\mu'\xi_{\alpha}+\nu'\) the most general function that becomes infinite to order \(\beta\), and so on. By choosing these constants in a particular way we get a system of quantities defined independently of any transformation of the equation \(\mathfrak{G}(p,q)=0\). This has the advantage that we get an equation \(G(u,v)=0\) between \(u=\xi_{\alpha}'\) and \(v=\xi_{\alpha'}'\) whose coefficients contain only the essential constants required by the configuration. Mr. \emph{Weierstrass} has given the various forms of such a normal equation for the cases \(\varrho=1\), \(2\) and \(3\).

Let us consider first the case \(\varrho=1\), which corresponds to the doubly connected surface. Let \((g,h)\) be any place of the configuration \((p,q)\). Then there is no \(\xi_{1}\), for otherwise no number could be missing from the sequence \(\alpha\), \(\beta\), \(\gamma\ldots\). But since only one number is missing from it, all the other functions \(\xi_{2}\), \(\xi_{3}\) etc. must be there. By what we proved in \Go{en-1-s3}{§ 3}, every rational function that becomes infinite only at the place \((g,h)\) must now be expressible in the form
\[\xi=G(\xi_{2})+\xi_{3}G'(\xi_{2})\]
\NFolio{SC77}{318}where \(G\) and \(G'\) are polynomials in \(\xi_{2}\), and their degrees are determined by the condition that the order of each of the two terms \(G\) and \(\xi_{3}G'\) is less than or equal to the order of \(\xi\). It follows that
\[\xi_{3}^{2}=G_{3}(\xi_{2})+G_{1}'(\xi_{2})\xi_{3}\]
where \(G_{3}\) is of degree three and \(G_{1}'\) of degree one. We set \(v=\xi_{3}-\frac{1}{2}G_{1}'(\xi_{2})\). We then have the equation
\[v^{2}=R(\xi_{2})\]
where \(R\) denotes a polynomial of degree three. By introducing \(u=c\xi_{2}+c'\) we can put this equation in the form
\[v^{2}=4u^{3}-g_{2}u-g_{3}\]
and by multiplying \(u\) and \(v\) by constant factors we can even give one of the two remaining constants \(g_{2}\) and \(g_{3}\) a prescribed value.

If \(\varrho=2\), we can choose \((g,h)\) so that a function \(\xi_{2}\) exists. Then \(k_{1}=1\), and we must have \(k_{2}\) \(=3\). For every other index \(\mu\) there is a function \(\xi_{\mu}\). Here too we can write every function that becomes infinite only at the point \((g,h)\) in the form
\[\xi=G(\xi_{2})+\xi_{5}G'(\xi_{2})\]
hence we also have
\[\xi_{5}^{2}=G(\xi_{2})+\xi_{5}G'(\xi_{2})\]
where \(G\) must be of degree five and \(G'\) of degree two. Just as before we can put this equation in the form
\[v^{2}=R(\xi_{2})\]
where \(R\) is a polynomial of degree five in which three coefficients can still be given arbitrary values.

If \(\varrho=3\), three cases can arise.

First, we may have \(k_{1}=1\), \(k_{2}=3\), \(k_{3}=5\).

Then \(v=\xi_{7}\) and \(u=\xi_{2}\) are connected by an equation \(v^{2}=R(u)\) which is quadratic in \(v\) and of degree seven in \(\xi_{2}\), and which we get in the same way as the preceding one.

Second, we may have \(k_{1}=1\), \(k_{2}=2\), \(k_{3}=5\). Then every function that becomes infinite only at the place \((g,h)\) can be written in the form
\[\xi=G(\xi_{3})+\xi_{4}G'(\xi_{3})+\xi_{4}^{2}G''(\xi_{3})\]
and this applies in particular to \(\xi_{4}^{3}\). We thus get the following equation between \(\xi_{3}\) and \(\xi_{4}\):
\[\xi_{4}^{3}+G_{1}\xi_{4}^{2}+G_{2}\xi_{4}+G_{3}=0.\]
\NFolio{SC77}{319}The coefficient \(G_{1}\) is of degree one in \(\xi_{3}\), \(G_{2}\) of degree two and \(G_{3}\) of degree four. We are free to choose five of the ten constants in this equation, since we can replace \(\xi_{3}\) by \(\xi_{3}'=c\xi_{3}+c'\) and \(\xi_{4}\) by \(\xi_{4}'=c_{1}\xi_{4}+c_{1}'\xi_{3}+c_{1}''\).

There is still a third possibility. We may have \(k_{1}=1\), \(k_{2}=2\), \(k_{3}=4\). Here we can represent every \(\xi\) by the form
\[G(\xi_{3})+\xi_{5}G'(\xi_{3})+\xi_{7}G''(\xi_{3}).\]

We can accordingly write down the following equations:
\[\EqKey{en-eq-76-1}\xi_{5}^{2}=\alpha\xi_{5}+\beta\xi_{7}+\gamma \tag{1.}\]
\[\EqKey{en-eq-76-2}\xi_{5}\xi_{7}=\alpha_{1}\xi_{5}+\beta_{1}\xi_{7}+\gamma_{1} \tag{2.}\]
\[\xi_{7}^{2}=\alpha_{2}\xi_{5}+\beta_{2}\xi_{7}+\gamma_{2}, \tag{3.}\]
where the quantities \(\alpha\), \(\beta\), \(\gamma\); \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\); \(\alpha_{2}\), \(\beta_{2}\), \(\gamma_{2}\) are polynomials in \(\xi_{3}\), and their degrees are given by the following numbers: 1, 1, 3; 2, 1, 4; 3, 2, 4. We can therefore replace \(\xi_{5}\) by \(\xi_{5}'=\xi_{5}-\beta_{1}\) and \(\xi_{7}\) by \(\xi_{7}-\alpha_{1}\). We see from this that we can take \(\alpha_{1}\) and \(\beta_{1}\) equal to zero.

If we then multiply \Go{en-eq-76-1}{(1.)} by \(\xi_{7}\) and \Go{en-eq-76-2}{(2.)} by \(\xi_{5}\), we find
\[\alpha\gamma_{1}+\beta(\alpha_{2}\xi_{5}+\beta_{2}\xi_{7}+\gamma_{2})+\gamma\xi_{7}=\gamma_{1}\xi_{5}.\]
It follows that
\[\alpha\gamma_{1}+\beta\gamma_{2}=0; \quad \beta\alpha_{2}-\gamma_{1}=0; \quad \beta\beta_{2}+\gamma=0\]
or
\[\gamma=-\beta\beta_{2}, \quad \gamma_{1}=\beta\alpha_{2}, \quad \gamma_{2}=-\alpha\alpha_{2}.\]

The equations thus have the following form:
\[\begin{aligned} \xi_{5}^{2}&=\alpha\xi_{5}+\beta\xi_{7}-\beta\beta_{2}, \\ \xi_{5}\xi_{7}&=\beta\alpha_{2}, \\ \xi_{7}^{2}&=\alpha_{2}\xi_{5}+\beta_{2}\xi_{7}-\alpha\alpha_{2}. \end{aligned}\]
This gives us the equation between \(\xi_{3}\) and \(\xi_{5}\):
\[\xi_{5}^{3}-\alpha\xi_{5}^{2}+\beta\beta_{2}\xi_{5}-\beta^{2}\alpha_{2}=0.\]

\Head{\SecKey{1-s7}§. 7.}
I. We showed in \Go{en-1-s4}{§ 4} that from among the functions \(K(x)\) belonging to the domain \(A\) we can select two particular ones
\[p=K_{1}(x), \quad q=K_{2}(x)\]
in terms of which we can express all the other functions of the class \(K\) rationally \NFolio{SC77}{320}with real coefficients. We found that \(p\) and \(q\) are then connected by an equation \(\mathfrak{G}(p,q)=0\) with real coefficients, of rank \(n-1\), and that the curve \(\mathfrak{G}(p,q)=0\) consists of \(n\) closed parts.

We can choose \(p\) and \(q\) in infinitely many ways. Let \((p_{1},q_{1})\) be a second pair of functions of the same kind and \(\mathfrak{G}_{1}(p_{1},q_{1})=0\) the equation which \(p_{1}\) and \(q_{1}\) satisfy. Then we can express \(p_{1}\) and \(q_{1}\) rationally in terms of \((p,q)\), and just as well \(p\) and \(q\) rationally in terms of \((p_{1},q_{1})\), and these transformations have real coefficients. In this way we get infinitely many equations of rank \((n-1)\),
\[\mathfrak{G}(s,t)=0, \quad \mathfrak{G}_{1}(s,t)=0, \quad \text{etc.}\]
characteristic of the domain \(A\). From any one of these equations all the others follow by invertible rational transformations with real coefficients.

Let \(\varphi(x)\) be any one of the functions \(H(x)\) or \(K(x)\). We can decompose it into \(\varphi_{1}(\xi,\eta)+i\varphi_{2}(\xi,\eta)\). If we interchange \(i\) and \(-i\), we get a function \(\varphi'(y)=\varphi_{1}(\xi,\eta)-i\varphi_{2}(\xi,\eta)\) of the variable \(y=\xi-i\eta\), and it is clear that in the plane of the complex quantity \(y\) the domain \(A\) has a congruent, symmetric counterpart \(A'\) on whose boundaries \(\varphi'(y)\) takes real values. If in the expressions \(K_{1}(x)\) and \(K_{2}(x)\) for \(p\) and \(q\) we replace \(i\) by \(-i\) in this way, then since the coefficients of the equation \(\mathfrak{G}(p,q)=0\) are real, the new functions \(p'\) and \(q'\) are connected by the same equations. It follows that

two domains \(A\) and \(A'\) symmetric to one another in shape have the same characteristic equations.

There is just this difference. One half \(B\) of the algebraic configuration \((s,t)\) corresponds to the domain \(A\), while the conjugate half \(B'\) corresponds to \(A'\). Together \(A\) and \(A'\) form the two sides of a closed surface \(\mathfrak{A}\). We can then say that to every point of the surface \(\mathfrak{A}\) there corresponds one and only one point of the algebraic configuration \((s,t)\). One half of the configuration corresponds to the one side \(A\), the other half to the other side \(A'\), and the real curve \(\mathfrak{G}(s,t)=0\) to the curves \(L\) common to both.

II. It is now easy to show that the same characteristic equations also belong to every other domain \(A_{1}\) onto which \(A\) can be mapped conformally.

\NFolio{SC77}{321}For let \(x=f(x')\) be the mapping function. It is single-valued and rational in the interior of the domain \(A_{1}\). Thus if in \(p=K_{1}(x)\), \(q=K_{2}(x)\) we replace the variable \(x\) by \(f(x')\), then \(p\) becomes \(K_{1}(f(x'))=k_{1}(x')\) and \(q\) becomes \(K_{2}(f(x'))=k_{2}(x')\). Then \(p\) and \(q\) have the character of single-valued rational functions in the domain \(A_{1}\) and take real values on the boundary. In the same way every function \(K(x)\) changes into another \(k(x')\). Since the converse also holds, we see at once:

All the functions \(k(x')\) of the second domain can be expressed rationally in terms of two particular ones \(k_{1}(x')\), \(k_{2}(x')\) connected by the equation \(\mathfrak{G}(p,q)=0\).

Thus every characteristic equation of the domain \(A\) is also one for the transformed domain \(A_{1}\). From this and the theorem just proved it follows at once that

if two domains can be mapped conformally onto one another or if one can be mapped onto the symmetric complement of the other, their characteristic equations belong to the same class and can be transformed into one another by real substitutions.

Thus if we consider two \emph{closed} plane surfaces \(\mathfrak{A}\) and \(\mathfrak{A}_{1}\) that can be mapped onto one another so that either the sides \(A\) and \(A_{1}\), \(A'\) and \(A_{1}'\), or the sides \(A\) and \(A_{1}'\), \(A'\) and \(A_{1}\) correspond to one another, both surfaces have the same characteristic equations.

III. Let \(\mathfrak{G}(s,t)=0\) and \(\mathfrak{G}_{1}(s',t')=0\) be two characteristic equations of the closed plane surfaces \(\mathfrak{A}\) and \(\mathfrak{A}_{1}\). The following conditions are then necessary and sufficient for there to be a conformal mapping of one surface onto the other. First, \(\mathfrak{G}=0\) and \(\mathfrak{G}_{1}=0\) must belong to the same class of algebraic equations. Second, it must be possible to transform the equation \(\mathfrak{G}=0\) into \(\mathfrak{G}_{1}=0\) by a real substitution.

For let \(p=K_{1}(x)\), \(q=K_{2}(x)\) be the functions belonging to the domain \(A\) that are connected by the equation \(\mathfrak{G}(p,q)=0\), and likewise \(p'=K_{3}(x')\), \(q'=K_{4}(x')\) the functions of the domain \(A_{1}\) that satisfy the equation \(\mathfrak{G}_{1}(p',q')=0\). By hypothesis we can then give at least one pair of rational functions of \(p'\) and \(q'\) with real coefficients
\[p_{1}=R_{1}(p',q'), \quad q_{1}=R_{2}(p',q')\]
in terms of which, conversely, we can express \((p',q')\) rationally and which \NFolio{SC77}{322}satisfy the same equation \(\mathfrak{G}=0\) as the quantities \(p\) and \(q\). We denote these new functions of \(x'\) by \(K_{5}(x')\) and \(K_{6}(x')\).

Now by setting
\[s=K_{1}(x), \quad t=K_{2}(x)\]
we put the domain \(A\) in one-to-one correspondence with one half \(B\) of the configuration defined by the equation \(\mathfrak{G}(s,t)=0\). Likewise by setting
\[s=K_{5}(x'), \quad t=K_{6}(x')\]
we bring the domain \(A_{1}\) into correspondence with one half of this configuration. This may be either \(B\) or \(B'\). In the first case we can set
\[K_{1}(x)=K_{5}(x'), \quad K_{2}(x)=K_{6}(x')\]
and these equations establish a relation between \(x\) and \(x'\) such that to every point in the interior or on the boundary of one domain there corresponds just one point in the interior or on the boundary of the other. But if the region \(A_{1}\) corresponds to the other half \(B'\) of the configuration, we form the functions conjugate to \(K_{5}(x')\) and \(K_{6}(x')\) and set them equal to \(s\) and \(t\). This puts the symmetric complement of \(A_{1}\) in one-to-one correspondence with \(B\):
\[\overline{K}_{5}(y')=s, \quad \overline{K}_{6}(y')=t.\]
If we now set \(s=K_{1}(x)\), \(t=K_{2}(x)\), to each point of the surface \(A_{1}'\) there corresponds one and only one pair of values belonging to the part \(B\) of the configuration \((s,t)\), and to each such pair of values one and only one point of the surface \(A\). Thus in this case \(A\) and \(A_{1}'\) correspond, and so do \(A'\) and \(A_{1}\), and to transform the surface \(\mathfrak{A}\) into \(\mathfrak{A}_{1}\) we need, in addition to the transformation \(x=f(x')\), a rotation of one of the surfaces in space.

Since the most general algebraic equation of rank \(\varrho\) contains \(3\varrho-3\) essential constants, the requirement that the characteristic equations be the same for both surfaces amounts to \(3\varrho-3\) relations between the parameters of the two surfaces. But the further requirement that \(A_{1}\) correspond to \(A\) and not to the complementary region \(A'\) cannot be put in the form of an equation.

We can state it as follows. Let \(\mathfrak{G}(s,t)=0\) be any characteristic equation common to the surfaces \(A\) and \(A_{1}\), let \((s_{1},t_{1})\) be a pair of values corresponding to any point \(x_{0}\) in the interior of \(A\), and \((s_{2},t_{2})\) a pair of values corresponding to a point \(x_{0}'\) in the interior of \(A_{1}\). \NFolio{SC77}{323}Then \(A\) and \(A_{1}\), \(A'\) and \(A_{1}'\) correspond if we can get from \((s_{1},t_{1})\) to \((s_{2},t_{2})\) without crossing the real line, whereas \(A\) and \(A_{1}'\), \(A_{1}\) and \(A'\) correspond if we cannot.

If there are several invertible rational transformations of the equation \(\mathfrak{G}(s,t)=0\) into \(\mathfrak{G}_{1}(s',t')=0\), we can form several pairs of functions \(K_{5}(x')\), \(K_{6}(x')\) connected by the same equation as \(K_{1}(x)\) and \(K_{2}(x)\). Thus there are as many distinct ways of mapping the surface \(\mathfrak{A}\) onto \(\mathfrak{A}_{1}\) as there are distinct real transformations of one equation into the other.

Further, if there is more than one real transformation of \(\mathfrak{G}=0\) into \(\mathfrak{G}_{1}=0\), the equation \(\mathfrak{G}=0\) must admit a real transformation into itself. The surface \(\mathfrak{A}\) can then be mapped onto itself.

IV. If \(\mathfrak{A}\) is a simply connected surface, all its characteristic equations are of rank 0. Hence if \(\mathfrak{G}(s,t)=0\) is one of them, we can give a rational function of \(s\) and \(t\) with real coefficients, \(z=R(s,t)\), in terms of which we can express both \(s\) and \(t\) rationally:
\[s=f(z), \quad t=g(z).\]
If we now set
\[s'=f\left(\frac{\alpha+\beta z}{\gamma+\delta z}\right), \quad t'=g\left(\frac{\alpha+\beta z}{\gamma+\delta z}\right)\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are real coefficients, then we can express \(s'\) and \(t'\) rationally in terms of \(s\) and \(t\) with real coefficients, and conversely. Further, \(s'\) and \(t'\) are connected by the same equation \(\mathfrak{G}(s',t')=0\). At the same time we see that this gives us the most general real transformation of the equation \(\mathfrak{G}=0\) into itself. More precisely, \(B\) goes back into \(B\) and \(B'\) into \(B'\) if \(\beta\gamma-\alpha\delta>0\), but \(B\) goes into \(B'\) and \(B'\) into \(B\) if \(\beta\gamma-\alpha\delta<0\). The equations of rank 0 all belong to the same class. Hence in this case we can always solve the mapping problem, and the solution contains three undetermined real constants.

If \(n=2\), every characteristic equation \(\mathfrak{G}(s,t)=0\) is of rank 1, so that we can consider \(s\) and \(t\) as elliptic functions of a quantity \(u\):
\[s=\varphi(u), \quad t=\psi(u).\]
But the same equation also holds between
\[s'=\varphi(\alpha u+\beta), \quad t'=\psi(\alpha u+\beta).\]

\NFolio{SC77}{324}If we are to express \(s'\) and \(t'\) rationally in terms of \(s\) and \(t\) and, conversely, \(s\), \(t\) rationally in terms of \((s',t')\), we must have \(\alpha=\pm1\). For the transformation to be real, either \(\beta\) must be real or \(\beta\) must be equal to a real quantity \(+\omega'\), where \(\omega'\) denotes half the imaginary period. We thus get the following transformations of the equation \(\mathfrak{G}(s,t)=0\) into itself:
\[\begin{gathered} s=\varphi(u), \quad t=\psi(u) \\ s'=\varphi(\pm u+c), \quad t'=\psi(\pm u+c) \end{gathered}\]
or
\[s'=\varphi(\pm u+\omega'+c), \quad t'=\psi(\pm u+\omega'+c).\]
If the transformation is to take \(B\) into \(B\) and \(B'\) into \(B'\), we must take the positive sign in the first case and the negative sign in the second. Thus we see that the doubly connected surface \(A\) can be transformed both into itself and into its symmetric complement, and we can determine this mapping completely by making a given boundary point correspond to another chosen at will. Hence the theorem:

Two doubly connected domains \(A\) and \(A'\) can be mapped conformally onto one another if the invariant of the characteristic equations has the same value in both cases, and in fact in infinitely many ways. The mapping is completely determined once we put two arbitrarily chosen points, one on the boundary of \(A\) and one on that of \(A'\), in correspondence.

If \(\varrho>1\), there is in general no transformation of the equation \(\mathfrak{G}(s,t)=0\) into itself. This occurs only in special cases, and the number of such transformations is then finite. If \(\varrho=2\), the equation \(\mathfrak{G}(s,t)=0\) still admits one real transformation. If we take the normal form
\[t^{2}=4s^{5}-g_{2}s^{3}-g_{3}s^{2}-g_{4}s-g_{5}\]
it is the transformation \(s'=s\), \(t'=-t\). But this takes \(B\) into \(B'\) and \(B'\) into \(B\). Thus although the whole surface \(\mathfrak{A}\) admits a conformal mapping onto itself, it is still impossible to map \(A\) onto itself. We can only map \(A\) onto its symmetric complement \(A'\).

\Head{\SecKey{1-s8}§. 8.}
Let us now examine, for a few special domains, what functions \(F(x)\), \(H(x)\), \(K(x)\) belong to them and how we can map these surfaces onto others.

\NFolio{SC77}{325}I. We begin with a doubly connected domain bounded by two circles, one, \(L_{0}\), enclosing the domain, the other, \(L_{1}\), enclosed by it. As we know, there are then two points \(P\) and \(Q\) in the plane so situated with respect to the two circles that the ratio \(\frac{RP}{RQ}\) of the lengths is constant as the point \(R\) describes either circle. Let \(g\) and \(h\) be the two values of this ratio, and let \(x=a\) at the point \(P\) and \(x=b\) at the point \(Q\). Then, in absolute value, \(\frac{x-a}{x-b}=g\) on the curve \(L_{0}\) and \(=h\) on the curve \(L_{1}\). Thus we get all the points of the first curve if we put \(\frac{x-a}{x-b}=ge^{i\varphi}\) and give \(\varphi\) all real values from 0 to \(2\pi\), and likewise all the points of the second if we put \(\frac{x-a}{x-b}=he^{i\varphi}\) and again let \(\varphi\) increase from 0 to \(2\pi\).

If we put \(\log\frac{x-a}{x-b}=iF(x)\), then \(F(x)=\varphi-i\log g\) on the curve \(L_{0}\) and \(F(x)=\varphi-i\log h\) on the curve \(L_{1}\). Thus the imaginary part of \(F(x)\) has constant values on the two curves, namely \(-i\log g\) on \(L_{0}\) and \(-i\log h\) on \(L_{1}\). Moreover, since the two points \(x=a\) and \(x=b\) lie outside the ring enclosed by these curves, \(F(x)\) has the character of an entire function at every point of the domain and on its boundaries. It follows that \(F(x)\) is a function of the kind we denoted by \(J(x)\) in \Go{en-1-s6}{§ 6}.

Let us now put \(-i\log\frac{x-a}{x-b}+i\log g=u\) and denote the purely imaginary quantity \(i(\log(g)-\log(h))\) by \(\omega'\). Then on the curve \(L_{0}\), \(u\) is real, and on \(L_{1}\), \(u-\omega'\) is real. Let us now consider the functions \(K(x)\). Since \(x\) is a single-valued function of \(u\) and does not change in the interior of \(A\) when \(u\) increases by \(2\pi\) along a closed curve, it is clear in the first place that \(K(x)\), considered as a function of \(u\), must have the character of a rational function for all values of this variable whose imaginary part lies between zero and \(\omega'\), and that \(K(x)=f(u)\) must not change when \(u\) increases by \(2\pi\). Further, for real values of \(u\) both \(f(u)\) and \(f(u-\omega')\) must be real. Now \(\omega'\) is purely imaginary. It follows that
\[f(u-\omega')=f(u+\omega') \text{ or } f(u+2\omega')=f(u)\]
\NFolio{SC77}{326}and thus \(f(u)\) is a doubly periodic function which has the character of a rational function in the interior of a period parallelogram. Strictly speaking, the points \(u=0\), \(u=2\pi\), \(u=\omega'\), \(u=\omega'+2\pi\) determine only half a period parallelogram. But since \(f(u)\) is to be a real function of \(u\), it extends symmetrically across the real axis, and it follows that it has a rational character in the other half as well.

We can therefore define the functions \(K(x)\) as real elliptic functions of \(u\) with the periods \(2\pi\) and \(2\omega'\). We know from the theory of elliptic functions that they can be expressed rationally in terms of two particular ones, \(\wp(u)\) and \(\wp'(u)=\sqrt{4\wp^{3}-g_{2}\wp-g_{3}}\).

If we put \(x'=\frac{1}{g}\left(\frac{x-a}{x-b}\right)\), we transform the surface \(A\) into one bounded by two concentric circles drawn about the origin. One of these circles, \(L_{0}\), has radius one and the other, \(L_{1}\), radius \(\frac{h}{g}=e^{i\omega'}\). But this radius is fixed, for it depends on the parameter \(\frac{\omega'}{\pi}\) of the elliptic functions. We can therefore transform any doubly connected surface into one bounded by two concentric circles, and we can also prescribe that the larger have radius one. But the radius of the smaller then has a definite value which we cannot choose at will.

Let us now examine what transformations of this ring into itself are possible, for of all doubly connected surfaces it certainly has the simplest shape. The following transformations of \(u\) are admissible
\[\begin{aligned} u'&=u+\alpha, \\ u'&=\omega'-u+\alpha, \end{aligned}\]
where \(\alpha\) denotes an arbitrary real quantity. The corresponding transformations of \(x'\) are
\[x''=x'e^{i\alpha} \text{ and } x''=\frac{h}{g}\cdot\frac{e^{i\alpha}}{x'}.\]
The first is a pure rotation. The second takes \(L_{0}\) into \(L_{1}\) and \(L_{1}\) into \(L_{0}\).

II. We now set ourselves the problem of transforming a region bounded by two confocal ellipses into one bounded by two concentric \NFolio{SC77}{327}circles. Let the equations of the ellipses be
\[\frac{\xi^{2}}{a^{2}}+\frac{\eta^{2}}{b^{2}}=1, \quad \frac{\xi^{2}}{a_{1}^{2}}+\frac{\eta^{2}}{b_{1}^{2}}=1.\]
For them to be confocal, the following condition must hold
\[a^{2}-b^{2}=a_{1}^{2}-b_{1}^{2}.\]
For the points of the first ellipse we can put
\[\xi=a\cos\varphi, \quad \eta=b\sin\varphi.\]
It follows that
\[x=\xi+i\eta=a\cos\varphi+ib\sin\varphi.\]

Let \(a\) be the larger semiaxis and \(\varrho\) be equal to the positive quantity \(\sqrt{a^{2}-b^{2}}\). Then we can put
\[a=\varrho\cos i\alpha, \quad b=\varrho\frac{\sin i\alpha}{i}.\]

We then have
\[e^{\alpha}=\frac{a+b}{\varrho}=\sqrt{\frac{a+b}{a-b}}\]
so that \(\alpha\) is positive. We now get
\[x=\varrho\cos(\varphi-i\alpha).\]
We see from this that \(\operatorname{arc\,cos}\left(\frac{x}{\varrho}\right)+i\alpha\) is a function which is real on the curve \(L_{0}\).

Since \(\sqrt{a_{1}^{2}-b_{1}^{2}}=\sqrt{a^{2}-b^{2}}=\varrho\), we can likewise put, for all points of the second curve,
\[x=\xi+i\eta=\varrho\cos(\varphi-i\alpha_{1})\]
where
\[e^{\alpha_{1}}=\frac{a_{1}+b_{1}}{\varrho}=\sqrt{\frac{a_{1}+b_{1}}{a_{1}-b_{1}}}.\]
Hence \(\operatorname{arc\,cos}\left(\frac{x}{\varrho}\right)+i\alpha_{1}\) takes real values on the curve \(L_{1}\). Consequently
\[u=\operatorname{arc\,cos}\left(\frac{x}{\varrho}\right)+i\alpha\]
is a function which is real on the curve \(L_{0}\), while on the boundary \(L_{1}\) it differs from a real function only by the quantity \(i(\alpha_{1}-\alpha)\). It becomes discontinuous only for \(x=\pm\varrho\), that is, at the foci of the two \NFolio{SC77}{328}ellipses, which lie inside the curve \(L_{1}\). It therefore has the character of an entire function at all points of the region and changes by the period \(2\pi\) along a closed path encircling the curve \(L_{1}\). Thus \(u\) is again a function \(J(x)\).

To map the region onto one bounded by two concentric circles, we therefore need only equate \(J(x)\) to the corresponding function for this second figure. Let the equation of the larger circle \(L_{0}'\) be \(\xi'^{2}+\eta'^{2}=r^{2}\) and that of the smaller \(L_{1}'\) be \(\xi'^{2}+\eta'^{2}=r_{1}^{2}\). Then \(u'=-i\log(x')+i\log r\) is real on the larger circle and differs from a real function by the quantity \(i\log(r_{1})-i\log r\) on the smaller. In going once around \(L_{1}'\) it changes by \(2\pi\). Thus for the mapping to be possible we must have
\[i(\alpha_{1}-\alpha)=i\log r_{1}-i\log r\]
and the following formula then tells us how to make the mapping
\[\operatorname{arc\,cos}\left(\frac{x}{\varrho}\right)+i\alpha=-i\log(x')+i\log r\]
where \(\alpha\) is equal to \(\log\left(\frac{a+b}{\varrho}\right)\), \(\alpha_{1}\) to \(\log\left(\frac{a_{1}+b_{1}}{\varrho}\right)\) and \(\operatorname{arc\,cos}\left(\frac{x}{\varrho}\right)\) to \(-i\log\left(\frac{x+\sqrt{x^{2}-\varrho^{2}}}{\varrho}\right)\). We thus get the following formulas
\[\begin{aligned} -i\log\left(\frac{x+\sqrt{x^{2}+b^{2}-a^{2}}}{\varrho}\right)+i\log\left(\frac{a+b}{\varrho}\right)&=-i\log(x')+i\log(r), \\ i\log\left(\frac{a+b}{\varrho}\right)-i\log\left(\frac{a_{1}+b_{1}}{\varrho}\right)&=i\log(r)-i\log(r_{1}), \end{aligned}\]
or, passing from the logarithms to the numbers themselves,
\[\begin{aligned} \frac{x+\sqrt{x^{2}+b^{2}-a^{2}}}{a+b}&=\frac{x'}{r}, \\ \frac{a_{1}+b_{1}}{a+b}&=\frac{r_{1}}{r}. \end{aligned}\]

We must choose the sign of the square root so that \(\sqrt{x^{2}+b^{2}-a^{2}}\) becomes \(b\) for \(x=a\). The points \(x=a\) and \(x'=r\) then correspond. --- Thus we have the following theorem.

For a region bounded by two confocal ellipses to admit a mapping onto one bounded by two concentric circles, it is necessary and sufficient that the radii of these circles be in the same ratio as the sums of the axes of the two ellipses. \NFolio{SC77}{329}Conversely, if we wish to express \(x\) in terms of \(x'\), we get
\[x=\frac{a+b}{2}\frac{x'}{r}+\frac{a-b}{2}\frac{r}{x'}.\]

III. In deriving the general theorems we did assume that the domain \(A\) had finite area and that a curve \(L_{0}\) of finite length enclosed it. But the theorems we found hold even when the domain extends to infinity. We can always reduce such a case to the earlier one by a simple transformation. If one of the curves \(L\) extends to infinity, we say that the point at infinity of the plane lies on the boundary of \(A\). If the domain extends to infinity but the curves \(L\) all lie in the finite part of the plane, we say that the point at infinity lies in the interior of the domain. To expand the functions \(F(x)\) in the neighborhood of the point at infinity, we then put \(\frac{1}{x}=t\). We say that \(F(x)\) has the character of an entire function at the point at infinity if it can be expanded in positive integral powers of \(t\), and that it becomes infinite of order \(\mu\) if the expansion contains negative powers of \(t\) down to the power of order \(\mu\). We are also free to take portions of curves instead of whole curves for the boundary, for such a portion, having two sides, is itself a closed curve.

We now take as our domain \(A\) the whole plane with the exception of a number of finite straight line segments \(L_{0}\), \(L_{1}\), \(\ldots\) \(L_{n-1}\), which we take parallel to the real axis. Let the distance of this axis from \(L_{0}\) be \(a_{0}\), from \(L_{1}\), \(a_{1}\), and so on, and finally from \(L_{n-1}\), \(a_{n-1}\).

Now let \(p\), \(q\) be any two \(K\)-functions which are connected by an equation \(\mathfrak{G}(p,q)=0\) of rank \((n-1)\) and in terms of which all the others can be expressed rationally. Let \((p_{0},q_{0})\) be the values these functions take for \(x=\infty\). If we now consider the functions \(F(x)\) belonging to this domain, it is easy to see that \(x\) itself must be one of them. For the imaginary part of \(x\) takes a constant value on each of the lines \(L\). Besides, \(x\) of course has the character of an entire function at every point of the domain except \(x=\infty\), where \(x\) becomes infinite of the first order. If, then, we consider \(x\) as a function of \(p\) and \(q\), it is an integral of the second kind whose imaginary periods are \(2(a_{1}-a_{0})\), \NFolio{SC77}{330}\(2(a_{2}-a_{0})\), \(\ldots\) \(2(a_{n-1}-a_{0})\) and whose real periods are all zero. It is finite at every place of \(B\) except \((p_{0},q_{0})\), where \(x\) becomes infinite of the first order. Since, moreover, \(x-a_{0}i\) is a real function of \(p\) and \(q\), the only other place where \(x\) becomes infinite is the place \((p_{0}',q_{0}')\) in \(B'\) conjugate to \((p_{0},q_{0})\). We must therefore form from \(p\) and \(q\) an integral of the second kind which admits the following expansion near the place \((p_{0},q_{0})\)
\[H(p,q)=\frac{A+Bi}{p-p_{0}}+\mathfrak{P}(p-p_{0})\]
and the corresponding expansion near the point \((p_{0}',q_{0}')\)
\[H(p,q)=\frac{A-Bi}{p-p_{0}'}+\mathfrak{P}'(p-p_{0}').\]
Further, we must determine \(H(p,q)\) so that all \(n-1\) real periods vanish. But this completely determines \(H(p,q)\) up to a constant factor and an additive constant.

There is one more point to consider. The shape of the surface \(A\) depends on \(3n\) constants. By a linear transformation \(x'=ax+b+ci\) we can choose three of these at will, leaving \(3n-3=3\varrho\) essential parameters. Now \(H(p,q)\) contains, first, the pair of imaginary values \((p_{0},q_{0})\), which counts for two constants, and then the two quantities \(A\) and \(B\), one of which, however, we can take equal to one. The equation \(\mathfrak{G}(p,q)=0\) itself must therefore contain \(3n-6=3\varrho-3\) essential constants, that is, the greatest number an equation of rank \(\varrho\) can have. It follows that we can map every surface onto one bounded entirely by parallel straight line segments.

If we suppose that the segments \(L_{0}\), \(L_{1}\), \(\ldots\) \(L_{n-1}\) all lie on the real axis, then \(a_{0}=a_{1}=a_{2}=\cdots=a_{n-1}=0\), and hence \(H(p,q)\) is a single-valued function of \((p,q)\). It follows that in this case we must be able to express \(x\) rationally in terms of \(p\) and \(q\). But rational functions of degree two exist only when the equation \(\mathfrak{G}(p,q)=0\) can be reduced to the hyperelliptic equation. We may therefore put
\[p=x, \quad q^{2}=c(x-c_{1})(x-c_{2})\ldots(x-c_{2n}).\]
It is easy to see that the constants \(c_{1}\), \(c_{2}\), \(\ldots\) \(c_{2n}\) can have no other values than those of \(x\) at the ends of the segments \(L\).

\NFolio{SC77}{331}\Head{\SecKey{1-s9}§. 9.}
Let \(\mathfrak{G}(p,q)=0\) be an equation of rank \(\varrho\) with real coefficients, such that the real curve \(\mathfrak{G}(p,q)=0\) consists of \(\varrho+1\) closed curves. This curve then divides the algebraic configuration \((p,q)\) into two conjugate halves \(B\) and \(B'\). Further, let \(A\) be an \((\varrho+1)\)-fold connected domain in the plane of a complex variable \(x\), and let \(\mathfrak{G}(p,q)=0\) be one of its characteristic equations. We can then form two functions
\[\EqKey{en-eq-124-1}p=K_{1}(x), \quad q=K_{2}(x) \tag{1.}\]
connected by the equation \(\mathfrak{G}(p,q)=0\), which put the domain \(A\) and the half \(B\) of the configuration in correspondence in such a way that to each point \(x_{0}\) in the interior or on the boundary of \(A\) there corresponds one and only one place \((p_{0},q_{0})\) in the interior or on the boundary of \(B\), and conversely.

By inverting equations \Go{en-eq-124-1}{(1.)} we can express \(x\), for all points of the configuration in the interior or on the boundary of \(B\), as a single-valued function of \(p\) and \(q\), \(x=f(p,q)\). This quantity takes no value more than once in the interior of \(B\). Thus when \(x=a\) or \(x=\infty\), \(x-a\) or \(\frac{1}{x}\) vanishes only to the first order. We now set ourselves the problem of determining this quantity by differential equations in the case where the closed curves that form the boundary of the surface consist entirely of arcs of circles and parts of straight lines. We will see that \(x\) is then the quotient of two particular integrals of a differential equation of the form
\[\frac{d^{2}y}{dp^{2}}+R_{1}(p,q)\frac{dy}{dp}+R_{2}(p,q)y=0.\]
Since we have made only a very general assumption about the shape of the surface \(A\), the class of linear differential equations we get in this way will be very extensive too.

We assume, then, that the curves bounding \(A\) are circular polygons. We call the vertices of these polygons the singular points of the boundary.

First let \(x_{0}\) be a nonsingular point of the boundary. We then put
\[\frac{x-x_{0}}{ax+b}=t\]
and determine the two constants \(a\) and \(b\) so that \(t\) takes real values at the point \NFolio{SC77}{332}\(x_{0}\) and at two other points of the same circle on which \(x_{0}\) lies. This equation maps the surface \(A\) conformally onto the \(t\)-plane in such a way that the real axis corresponds to the circle on which \(x_{0}\) lies, and the origin to the point \(x_{0}\) itself. It follows that we can take \(t\) as the transforming function belonging to this point of the boundary.

Next let \(x_{0}\) be one of the singular points. Here two adjacent portions of the boundary meet at an angle which we will denote by \(\lambda\pi\) (then \(\lambda\) is a positive quantity between the limits 0 and 2). If we put
\[\frac{ax+b}{x-x_{0}}=x'\]
the point at infinity in the \(x'\)-plane corresponds to the point \(x_{0}\). The two circles which meet here must therefore become straight lines. If \(\lambda\) is neither \(=0\) nor \(=1\) nor \(=2\), these two straight lines intersect at the angle \(\lambda\pi\), and we can determine \(a\) and \(b\) so that the point of intersection becomes the origin in the \(x'\)-plane and one of the two straight lines becomes the real axis. The other then makes the angle \(\lambda\pi\) with it. If we now put \(x'=t^{-\lambda}\), the origin \(t=0\) corresponds to the point \(x'=\infty\), and the two straight lines become the positive and negative parts of the real axis. Thus the formula
\[x'=\frac{ax+b}{x-x_{0}}=t^{-\lambda}\]
gives the transforming function \(t\) belonging to \(x_{0}\). If, on the other hand, \(\lambda=0\), \(1\) or \(2\), the two portions of the boundary become two parallel straight lines, and the point at infinity where they touch corresponds to the point \(x_{0}\). Since all that matters in finding the transforming function is the shape of the surface near the point in question, we can take a surface bounded by these two lines alone to find \(t\). If \(\lambda=0\), we can suppose that it extends to infinity in both directions. We then find
\[x'=\frac{ax+b}{x-x_{0}}=c\log(t)\]
where \(c\) denotes a real constant. If \(\lambda=1\), one of the straight lines must end at some point. We then get
\[x'=\frac{ax+b}{x-x_{0}}=c\log(t)+t^{-1}.\]
\NFolio{SC77}{333}If \(\lambda=2\), each of the two straight lines may extend to infinity in only one direction. If we suppose the endpoints to lie one above the other on a perpendicular to the parallels, we get in this case
\[x'=\frac{ax+b}{x-x_{0}}=c\log(t)+t^{-2}.\]
In all three cases we can take the constant \(c\) \(=1\) unless it is zero, which happens when the distance between the two parallels is zero.

But there is still another way of finding a transforming function for every point \(x_{0}\) of the boundary. Let \((p_{0},q_{0})\) be the place on the real curve of the configuration corresponding to the point \(x_{0}\). We form a rational function \(\tau\) of \(p\) and \(q\) with real coefficients which vanishes to the first order at the place \((p_{0},q_{0})\). To each infinitesimal value of \(\tau\) there then corresponds a definite pair of values \((p,q)\) near \((p_{0},q_{0})\), real when \(\tau\) is real, and conversely.

It follows that the function \(\tau\) maps the part of the surface \(A\) near the point \(x_{0}\) conformally, in such a way that \(\tau=0\) corresponds to the point \(x_{0}\) and the real axis to the portion of the boundary on which \(x_{0}\) lies. --- Now to each infinitesimal value of \(\tau\) there corresponds one and only one infinitesimal value of \(t\), and conversely. It follows that we can expand \(t\) as follows
\[t=\alpha\tau+\beta\tau^{2}+\gamma\tau^{3}+\text{etc.}\]
where \(\alpha\) differs from zero. Since a real \(\tau\) also gives a real value of \(t\), the coefficients \(\alpha\), \(\beta\), \(\gamma\) etc. must be real.

\Head{\SecKey{1-s10}§. 10.}
We can now determine the analytic character of the function \(x=f(p,q)\) completely, first for one half \(B\) of the configuration and then for the whole configuration as well. To represent a function \(F\) of \(p\) and \(q\) near any point \((p_{0},q_{0})\), we must first form a rational function \(\tau\) of \(p\) and \(q\) which vanishes to the first order at this point. In general \(p-p_{0}\) is such a function. But there are places where \(p-p_{0}\) vanishes to a higher order, and for these and for the points at infinity of the configuration we must choose another rational function for \(\tau\). We can then \NFolio{SC77}{334}expand \(p\) and \(q\) in ascending integral powers of \(\tau\). By substituting these series in the expression \(F(p,q)\) we get a representation valid for all points of the configuration in the neighborhood of \((p_{0},q_{0})\). We assume further that when the place \((p_{0},q_{0})\) lies on the real curve of the configuration, \(\tau\) is a real function of \(p\) and \(q\).

Suppose first that \((p_{0},q_{0})\) is a point in the interior of \(B\). There is then a linear function \(x'\) of \(x\) which vanishes to the first order at this place. We must therefore be able to represent it in the form
\[x'=c_{1}\tau+c_{2}\tau^{2}+c_{3}\tau^{3}+\text{etc.}\]
where \(c_{1}\) differs from zero.

The same holds if \((p_{0},q_{0})\) is a place on the boundary of \(B\), that is, on the real curve, to which a nonsingular point on the boundary of \(A\) corresponds. We then take \(x'=t\), and as we have seen, the coefficients \(c_{1}\), \(c_{2}\), \(c_{3}\) etc. are then all real.

If a singular point of the boundary corresponds to the place \((p_{0},q_{0})\), substitution of \(\tau\) changes the formula
\[x'=c\log(t)+t^{-\lambda}\]
into
\[x'=c\log(\tau)+c_{1}\tau^{-\lambda}+c_{2}\tau^{-\lambda+1}+c_{3}\tau^{-\lambda+2}+\text{etc.}\]
where again \(c_{1}\) differs from zero and \(c\), \(c_{1}\), \(c_{2}\) etc. are real quantities. Now \(c\) must differ from zero if \(\lambda=0\). It may have a value different from zero if \(\lambda=2\). But in all other cases \(c=0\).

This formula becomes the one for nonsingular points if we put \(c=0\) and \(\lambda=-1\).

Consider any portion \(s\) of the real curve of the configuration on which there is no singular point. There is then a linear function \(t=\frac{x-x_{0}}{ax+b}\) which has a real value at every point of it. This makes it clear how we must continue the function \(x\) across this portion into the second half \(B'\) of the configuration. At every point \(p_{0}'\), \(q_{0}'\) of \(B'\) we must give \(t\) the value conjugate to the one \(t\) has at the corresponding point \((p_{0},q_{0})\) of \(B\).

\NFolio{SC77}{335}Now let \(s_{1}\), \(s_{2}\) be two portions which either lie on two separate branches of the real curve or belong to one branch but are separated by one or more singular points. The corresponding curves on the surface are then two circular arcs which in general belong to different circles. Thus we have two linear functions of \(x\), \(t_{1}=\frac{x-x_{0}}{ax+b}\), \(t_{2}=\frac{x-x_{0}'}{a'x+b'}\). The first takes real values on \(s_{1}\), the second on \(s_{2}\), and if we express \(t_{1}\) in terms of \(t_{2}\) by writing \(t_{1}=\frac{\alpha t_{2}+\beta}{\gamma t_{2}+\delta}\), the quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are in general complex. As we move in the interior of \(B\) from \(s_{1}\) to \(s_{2}\), \(t_{1}\) changes into \(\frac{\alpha t_{2}+\beta}{\gamma t_{2}+\delta}\), where \(t_{2}\) is real. Along the corresponding path in \(B'\), therefore, \(t_{1}\) changes into \(\frac{\alpha't_{2}+\beta'}{\gamma't_{2}+\delta'}\), where \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\) are the complex conjugates of \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). It follows that along the closed path made up of the two, \(t_{2}\) becomes a linear function of itself. And since \(t_{1}\) and \(x\) are themselves linear functions of \(t_{2}\), the same holds for these quantities.

Thus if we consider \(x\) as a function of \(p\) and \(q\) over the whole configuration, it is many-valued. More precisely, we can represent all the values \(x\) can take at any point of the configuration in the form \(\frac{\alpha x+\beta}{\gamma x+\delta}\), where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are independent of \(p\) and \(q\). We call a point nonsingular if we can form a linear function of \(x\) which becomes infinitesimal of the first order there. As for the singular points, all of which lie on the real curve, we know that for each of them there is a linear function \(x'\) of \(x\) which we can represent in the form
\[x'=c\log(\tau)+\tau^{-\lambda}\mathfrak{P}(\tau)\]
in the neighborhood of the place\Fn{Here and in what follows \(\mathfrak{P}(\tau)\) always denotes a series in positive integral powers of \(\tau\) whose first term, the constant term, differs from zero.}.

\Head{\SecKey{1-s11}§. 11.}
We now proceed to write \(x\) as the quotient of two functions \(z_{1}\) and \(z_{2}\) such that we can represent all pairs of values \NFolio{SC77}{336}\((z_{1}',z_{2}')\) that can be derived from a single pair in the form
\[\begin{aligned} z_{1}'&=\alpha z_{1}+\beta z_{2}, \\ z_{2}'&=\gamma z_{1}+\delta z_{2} \end{aligned}.\]

We form any rational function or integral function \(w\) of \(p\) and \(q\) and differentiate it with respect to \(x\). If we now let \(p\) and \(q\) describe any closed curve on the configuration, \(w\) may increase by a period and \(x\) may become a linear function \(\frac{\alpha x+\beta}{\gamma x+\delta}\) of itself. For simplicity we assume \(\alpha\delta-\beta\gamma=1\). Then along this path
\[\begin{aligned} \frac{dw}{dx}&\text{ changes into }(\gamma x+\delta)^{2}\frac{dw}{dx}, \\ x^{2}\frac{dw}{dx}&\text{ changes into }(\alpha x+\beta)^{2}\frac{dw}{dx}. \end{aligned}\]
If we put
\[z_{1}=x\sqrt{\frac{dw}{dx}}, \quad z_{2}=\sqrt{\frac{dw}{dx}},\]
then along the path on which \(x\) changes into \(\frac{\alpha x+\beta}{\gamma x+\delta}\),
\[\begin{aligned} z_{1}&\text{ changes into }\alpha z_{1}+\beta z_{2}, \\ z_{2}&\text{ changes into }\gamma z_{1}+\delta z_{2} \end{aligned}.\]
We have thus found two functions which have the required property. Let us now examine how we can express these functions in terms of \(\tau\) near any place \((p_{0},q_{0})\) of the configuration. In the first place, we can expand \(\frac{dw}{d\tau}\) in the form
\[\frac{dw}{d\tau}=\tau^{\mu}\mathfrak{P}(\tau)\]
where \(\mu\) is in general zero and can differ from zero only for a special choice of the place \((p_{0},q_{0})\), in which case it is a positive or negative integer.

We know further that whether \((p_{0},q_{0})\) is a singular pair of values or not, there is a linear function \(x'\) of \(x\) which we can expand as follows
\[x'=c\log(\tau)+\tau^{-\lambda}\mathfrak{P}(\tau).\]
\NFolio{SC77}{337}It follows that
\[\frac{dx'}{d\tau}=\tau^{-\lambda-1}\mathfrak{P}(\tau).\]
For if \(\lambda=0\), then \(c\) differs from zero, so that \(\frac{dx'}{d\tau}\) becomes infinite of the first order for \(\tau=0\). For \(\lambda=1\) and \(\lambda=2\) the term \(c\tau^{-1}\) has no effect on the order of \(\frac{dx'}{d\tau}\), and for all other values of \(\lambda\) we have \(c=0\). It follows that
\[\begin{gathered} \frac{dw}{dx'}=\tau^{\mu+\lambda+1}\mathfrak{P}(\tau), \\ z_{2}'=\sqrt{\frac{dw}{dx'}}=\tau^{\frac{\mu+\lambda+1}{2}}\mathfrak{P}_{2}(\tau), \\ z_{1}'=x'\sqrt{\frac{dw}{dx'}}=cz_{2}'\log(\tau)+\tau^{\frac{\mu-\lambda+1}{2}}\mathfrak{P}_{1}(\tau). \end{gathered}\]

Since \(x'\) is a linear function of \(x\), we can express \(z_{1}\) and \(z_{2}\) linearly in terms of these two expressions
\[z_{1}=fz_{1}'+gz_{2}', \quad z_{2}=hz_{1}'+kz_{2}'.\]

We call the places where \(\lambda\) differs from \(-1\) --- those, then, which correspond to the vertices of the surface \(A\) --- essential singular points. If \((p_{0},q_{0})\) does not coincide with one of these, then \(\lambda=-1\), \(c=0\), and so
\[z_{2}'=\tau^{\frac{\mu}{2}}\mathfrak{P}_{2}(\tau), \quad z_{1}'=\tau^{\frac{\mu}{2}+1}\mathfrak{P}_{1}(\tau).\]
If \(\mu\) differs from zero, we call \((p_{0},q_{0})\) a nonessential singular point. Thus at the nonsingular points we can express \(z_{1}\) and \(z_{2}\) linearly in terms of two power series, one of which has a value different from zero for \(\tau=0\), while the other becomes infinitesimal of the first order.

Let
\[(g_{0},h_{0}), \quad (g_{1},h_{1}), \quad \ldots \quad (g_{n},h_{n})\]
be the singular points of the configuration, and
\[(\lambda_{0},\mu_{0}), \quad (\lambda_{1},\mu_{1}), \quad \ldots \quad (\lambda_{n},\mu_{n})\]
the corresponding values of \(\lambda\) and \(\mu\). For each of the places \((g_{1},h_{1})\), \((g_{2},h_{2})\), \(\ldots\) \((g_{n},h_{n})\) we then form the normal integral of the third kind \(J(pq,g_{\nu}h_{\nu})\) which becomes infinite only at this place and at \((g_{0},h_{0})\). From \NFolio{SC77}{338}these integrals we form the following sum
\[\vartheta=\sum_{\nu=1}^{n}\left\{\frac{\mu_{\nu}+\lambda_{\nu}+1}{2}J(pq,g_{\nu}h_{\nu})\right\}.\]
Leaving aside the special place \((g_{0},h_{0})\), we can then expand this expression in the neighborhood of every other place \((p_{0},q_{0})\) of the configuration as follows
\[\vartheta=\frac{\mu+\lambda+1}{2}\log(\tau)+\vartheta_{0}+\vartheta_{1}\tau+\vartheta_{2}\tau^{2}+\cdots\]
(for \(\mu+\lambda+1=0\) when the place \((p_{0},q_{0})\) is nonsingular). If we denote by \(\sigma\) the sum \(\sum\left(\frac{\mu+\lambda+1}{2}\right)\) taken over all singular points, including the distinguished place \((g_{0},h_{0})\), we have at this last place
\[\vartheta=\left(\frac{\mu_{0}+\lambda_{0}+1}{2}-\sigma\right)\log(\tau)+\vartheta_{0}'+\vartheta_{1}'\tau+\text{etc.}\]
The constant \(\sigma\) is independent of the choice of the function \(w\). For by a theorem in the theory of integrals \(\sum(\mu)\) is equal to \(2\varrho-2\), and hence
\[\sigma=\varrho-1+\frac{1}{2}\sum_{\nu=0}^{n}(\lambda_{\nu}+1).\]
If we now form the exponential \(e^{\vartheta}\), we can expand it near a place \((p_{0},q_{0})\) in the form
\[\EqKey{en-eq-146-1}e^{\vartheta}=\tau^{\frac{\mu+\lambda+1}{2}}\mathfrak{P}(\tau) \tag{1.}\]
when \((p_{0},q_{0})\) differs from \((g_{0},h_{0})\), and when \((p_{0},q_{0})\) coincides with this last place, in the form
\[e^{\vartheta}=\tau^{\frac{\mu_{0}+\lambda_{0}+1}{2}-\sigma}\mathfrak{P}(\tau). \tag{1.\('\)}\]
In either case we can express \(z_{1}\) and \(z_{2}\) linearly in terms of two expressions of the form
\[\EqKey{en-eq-146-2}z_{2}'=\tau^{\frac{\mu+\lambda+1}{2}}\mathfrak{P}_{2}(\tau), \quad z_{1}'=cz_{2}'\log(\tau)+\tau^{\frac{\mu-\lambda+1}{2}}\mathfrak{P}_{1}(\tau). \tag{2.}\]

If we now put
\[y_{1}=z_{1}e^{-\vartheta}, \quad y_{2}=z_{2}e^{-\vartheta}\]
these quantities have the same essential properties as \(z_{1}\) and \(z_{2}\). For in the first place \(\frac{y_{1}}{y_{2}}=x\). Secondly, since on a closed \NFolio{SC77}{339}path \(e^{\vartheta}\) can only be multiplied by a constant factor, we can express all the values \(y_{1}\) and \(y_{2}\) can take in terms of two particular ones in the form
\[y=fy_{1}+gy_{2}\]
where \(f\) and \(g\) denote constants. But at the singular points these functions behave more simply than the earlier ones. For if \((p_{0},q_{0})\) differs from \((g_{0},h_{0})\), it follows from equations \Go{en-eq-146-1}{(1.)} and \Go{en-eq-146-2}{(2.)} that near \((p_{0},q_{0})\) we can express \(y_{1}\) and \(y_{2}\) linearly and homogeneously in terms of two expressions of the form
\[y_{2}'=\mathfrak{P}_{2}(\tau), \quad y_{1}'=c\mathfrak{P}_{2}(\tau)\log(\tau)+\tau^{-\lambda}\mathfrak{P}_{1}(\tau). \tag{3.}\]
Thus there is in any case a function \(fy_{1}+gy_{2}\) which for \(\tau=0\) becomes neither zero nor infinite. At the distinguished place, on the other hand, we have
\[y_{2}'=\tau^{\sigma}\mathfrak{P}_{2}(\tau), \quad y_{1}'=c\tau^{\sigma}\mathfrak{P}_{2}(\tau)\log(\tau)+\tau^{\sigma-\lambda_{0}}\mathfrak{P}_{1}(\tau). \tag{3.\('\)}\]

Thus here the nonessential singular points of the functions \(z_{1}\) and \(z_{2}\) have all been brought together in a single point.

\Head{\SecKey{1-s12}§. 12.}
We will now prove that \(fz_{1}+gz_{2}\), \(fy_{1}+gy_{2}\) are the complete integrals of two linear homogeneous differential equations, as one might have expected from the properties of the functions \(z_{1}\), \(z_{2}\) and \(y_{1}\), \(y_{2}\). From the equations
\[z_{1}=x\sqrt{\frac{dw}{dx}}, \quad z_{2}=\sqrt{\frac{dw}{dx}}\]
it follows that
\[z_{2}^{2}\frac{dx}{dw}=1, \quad x=\frac{z_{1}}{z_{2}}\]
and hence
\[z_{2}\frac{dz_{1}}{dw}-z_{1}\frac{dz_{2}}{dw}=1.\]

Differentiating this equation once more with respect to \(w\) gives
\[z_{2}\frac{d^{2}z_{1}}{dw^{2}}-z_{1}\frac{d^{2}z_{2}}{dw^{2}}=0\]
or, if we denote the quotient \(\frac{1}{z_{1}}\frac{d^{2}z_{1}}{dw^{2}}\) by \(F(p,q)\),
\[\frac{d^{2}z_{1}}{dw^{2}}=z_{1}F(p,q), \quad \frac{d^{2}z_{2}}{dw^{2}}=z_{2}F(p,q).\]

\NFolio{SC77}{340}It follows, if we put \(z=\alpha z_1+\beta z_2\), where \(\alpha\) and \(\beta\) are arbitrary constants, that
\[\EqKey{en-eq-152-1}\frac{d^{2}z}{dw^{2}}=zF(p,q). \tag{1.}\]

Thus we see that \(F(p,q)\) does not change its value when, along a closed path, \(z_1\) and \(z_2\) change into linear functions of themselves. Hence \(F(p,q)\) is a single-valued function of \(p\) and \(q\).

Let \((p_0,q_0)\) be any place of the configuration. There is then at least one quantity \(z=\alpha z_1+\beta z_2\) which we can represent in its neighborhood by a series of the following form
\[z=\tau^{\nu}+c_1\tau^{\nu+1}+c_2\tau^{\nu+2}+\text{etc.}\]
where \(\nu\) need not be an integer. Now \(dw\) is a rational differential. Consequently we can expand the quotients \(\frac{1}{z}\frac{dz}{dw}\) and \(\frac{1}{z}\frac{d^{2}z}{dw^{2}}\) in ascending integral powers of \(\tau\). But we have the following theorem. A single-valued function of \(p\) and \(q\) which has the character of a rational function at every place of the configuration is a rational function. Consequently \(F(p,q)\) is a rational function of \(p\) and \(q\).

If we put \(z=ye^{\vartheta}\), we get
\[\begin{aligned}\frac{dz}{dw}&=e^{\vartheta}\left(\frac{dy}{dw}+y\frac{d\vartheta}{dw}\right),\\ \frac{d^{2}z}{dw^{2}}&=e^{\vartheta}\left(\frac{d^{2}y}{dw^{2}}+2\frac{dy}{dw}\frac{d\vartheta}{dw}+y\left[\frac{d^{2}\vartheta}{dw^{2}}+\left(\frac{d\vartheta}{dw}\right)^{2}\right]\right).\end{aligned}\]
Thus equation \Go{en-eq-152-1}{(1.)} becomes
\[\frac{d^{2}y}{dw^{2}}+2\frac{d\vartheta}{dw}\frac{dy}{dw}+\left(\frac{d^{2}\vartheta}{dw^{2}}+\left(\frac{d\vartheta}{dw}\right)^{2}-F(p,q)\right)y=0\]
or, if we denote the coefficients
\[\begin{gathered}2\frac{d\vartheta}{dw}\text{ by }\varphi(p,q),\\ \frac{d^{2}\vartheta}{dw^{2}}+\left(\frac{d\vartheta}{dw}\right)^{2}-F(p,q)\text{ by }\psi(p,q)\end{gathered}\]
it becomes
\[\frac{d^{2}y}{dw^{2}}+\varphi(p,q)\frac{dy}{dw}+\psi(p,q)y=0. \tag{2.}\]

Since \(d\vartheta\) and \(dw\) are rational differentials, \(\varphi(p,q)\) and \(\psi(p,q)\) are rational functions of \(p\) and \(q\).

\NFolio{SC77}{341}\Head{\SecKey{1-s13}§. 13.}
We must now examine how to determine the coefficients \(\varphi\) and \(\psi\) of such a differential equation so that at every place of the configuration we can expand its particular integrals in the form given in the section before last. We should find that \(\frac{1}{2}\int\varphi(p,q)dw\) must be an integral of the third kind which can differ from the one we gave, \(\vartheta\), only by an integral of the first kind. We can therefore put at once \(\varphi(p,q)=2\frac{d\vartheta}{dw}\), where
\[\vartheta=\sum_{\nu=1}^{n}\frac{\mu_{\nu}+\lambda_{\nu}+1}{2}J(pq,g_{\nu}h_{\nu}).\]
--- To determine how \(\psi(p,q)\) behaves at an arbitrary place \((p_0,q_0)\), we replace the differential \(dw\) by the differential \(d\tau\). The equation \(\frac{d^{2}y}{dw^{2}}+\varphi\frac{dy}{dw}+\psi y=0\) then becomes
\[\frac{d^{2}y}{d\tau^{2}}+A\frac{dy}{d\tau}+By=0\]
where
\[\begin{aligned}A&=\frac{d}{d\tau}\left(2\vartheta-\log\frac{dw}{d\tau}\right),\\ B&=\psi\left(\frac{dw}{d\tau}\right)^{2}\end{aligned}.\]
Suppose first that \((p_0,q_0)\) differs from \((g_0,h_0)\). There must then be a particular integral \(y\) expressed by an ordinary power series \(\mathfrak{P}(\tau)\) which does not vanish for \(\tau=0\). In this case
\[\begin{aligned}\vartheta&=\frac{\mu+\lambda+1}{2}\log(\tau)+\vartheta_0+\vartheta_1\tau+\text{etc.},\\ \log\left(\frac{dw}{d\tau}\right)&=\mu\log\tau+\eta_0+\eta_1\tau+\text{etc.};\end{aligned}\]
and hence
\[A=(\lambda+1)\tau^{-1}+A_0+A_1\tau+\text{etc.}\]
Thus for \(\tau=0\) the quantity \(\frac{1}{y}\left(\frac{d^{2}y}{d\tau^{2}}+A\frac{dy}{d\tau}\right)\) can become infinite only of the first order, and even this only if \((p_0,q_0)\) is one of the essential singular points, for otherwise \(\lambda+1=0\). Hence we see that

\(\psi\left(\frac{dw}{d\tau}\right)^{2}\) remains finite for \(\tau=0\) if \((p_0,q_0)\) does not coincide with one of the \NFolio{SC77}{342}essential singular points. If, on the other hand, \((p_0,q_0)\) is one of the essential singular points, \(\psi\left(\frac{dw}{d\tau}\right)^{2}\) may become infinite of the first order for \(\tau=0\).

Now let \((p_0,q_0)\) be the distinguished place \((g_0,h_0)\). We can then put
\[\begin{aligned}y&=\tau^{\sigma}+c_1\tau^{\sigma+1}+c_2\tau^{\sigma+2}+\text{etc.},\\ \vartheta&=\left(\frac{\lambda_0+\mu_0+1}{2}-\sigma\right)\log(\tau)+\vartheta_0'+\vartheta_1'\tau+\cdots,\\ \log\left(\frac{dw}{d\tau}\right)&=\mu_0\log(\tau)+\eta_0'+\eta_1'\tau+\cdots,\end{aligned}\]
and hence
\[A=(\lambda_0+1-2\sigma)\tau^{-1}+A_0+A_1\tau+\text{etc.}\]
From this we get
\[B=-\frac{1}{y}\left(\frac{d^{2}y}{d\tau^{2}}+A\frac{dy}{d\tau}\right)=\sigma(\sigma-\lambda_0)\tau^{-2}+(\sigma A_0+(\lambda_0+1)c_1)\tau^{-1}+\text{etc.}\]

Here, then, \(B=\psi\left(\frac{dw}{d\tau}\right)^{2}\) becomes infinite of the second order. But we know the coefficient of the first term, and if \((g_0,h_0)\) is not one of the essential singular points, we even know the coefficients of the first two terms.

We can now write down the coefficients \(\varphi\) and \(\psi\). But once we have done so it turns out that the functions \(y_1\) and \(y_2\) defined by the differential equation depend on more essential parameters than the functions defined directly by the mapping problem. The reason is as follows. Along a closed path in the interior of \(B\) encircling a branch of the real curve, \(y_1\) generally changes into \(\alpha y_1+\beta y_2\), and \(y_2\) into \(\gamma y_1+\delta y_2\). Now if \(\frac{y_1}{y_2}\) is to be a single-valued function in the interior of \(B\), as the mapping problem requires, we must have \(\beta=\gamma=0\), \(\alpha=\delta\). Thus if \(\varrho>0\), a number of transcendental equations must be added to determine the coefficients \(\varphi\) and \(\psi\) completely.

\Head{\SecKey{1-s14}§. 14.}
Let us now determine, as far as the preceding discussion allows, the form of the differential equation in a few special cases.

\NFolio{SC77}{343}First take the case where \(A\) is a simply connected domain. Then \(\varrho=0\). For \(\mathfrak{G}(p,q)=0\) we can take the simplest equation of rank zero, namely \(q=\text{Const.}\). The configuration then becomes the plane of the complex variable \(p\), and \(B\) and \(B'\) become the positive and negative half-planes. We also put \(w=p\). For a finite point \(p_0\) of the \(p\)-plane we can put \(\tau=p-p_0\), so that \(\frac{dw}{d\tau}=1\) and \(\mu=0\). For the point at infinity we put \(\tau=\frac{1}{p}\). We then have \(\frac{dw}{d\tau}=-\tau^{-2}\) and hence \(\mu=-2\). We make this last point coincide with one of the essential singular points, which is always possible.

Accordingly let the values of \(p\) corresponding to the vertices of the circular polygon \(A\) be
\[\infty,\quad p_1,\quad p_2,\quad\ldots\quad p_n\]
then \(\log(p-p_{\nu})\) replaces the integral \(J(pq,g_{\nu}h_{\nu})\), so that
\[\vartheta=\frac{1}{2}\sum_{\nu=1}^{n}(\lambda_{\nu}+1)\log(p-p_{\nu})\]
and hence
\[\varphi=\sum_{\nu=1}^{n}\frac{\lambda_{\nu}+1}{p-p_{\nu}}.\]
In the finite part of the plane the other coefficient \(\psi\) can become infinite only at the places \(p_1\), \(p_2\), \(\ldots\) \(p_n\) and at each of these only to the first order. It therefore has the form
\[\psi=\frac{G(p)}{(p-p_1)(p-p_2)\ldots(p-p_n)}\]
where \(G(p)\) denotes a polynomial in \(p\). At the distinguished place \(p=\infty\) we have
\[B=\psi\tau^{-4}=\sigma(\sigma-\lambda_0)\tau^{-2}+\text{etc.}\]
Consequently \(G(p)\) must be of degree \(n-2\) and the coefficient of the highest power \(p^{n-2}\) must be equal to \(\sigma(\sigma-\lambda_0)\). Thus
\[G(p)=\sigma(\sigma-\lambda_0)p^{n-2}+G_{n-3}p^{n-3}+G_{n-4}p^{n-4}+\cdots+G_0.\]
This completely determines the form of the differential equation in this case.

\Head{\SecKey{1-s15}§. 15.}
If the surface is doubly connected, so that \(\varrho=1\), we can take for \(\mathfrak{G}(p,q)=0\) the normal equation of rank one
\[q^{2}=4p^{3}-g_2p-g_3\]
\NFolio{SC77}{344}and for \(w\) the integral of the first kind
\[u=\int\frac{dp}{q}.\]
We assume that \(u\) vanishes at one of the singular points, the one we have denoted by \((g_0,h_0)\), and that \(p\) and \(q\) become infinite there. With this choice of \(w\), \(\mu\) is zero everywhere. The integral of the third kind is
\[J(pq,p'q')=\frac{1}{2}\int\frac{q+q'}{p-p'}du\]
so that if we denote the singular points other than \(p=\infty\), \(q=\infty\) by
\[(p_1,q_1),\quad(p_2,q_2),\quad\ldots\quad(p_n,q_n)\]
we have
\[\varphi(p,q)=2\frac{d\vartheta}{du}=\sum_{\nu=1}^{n}\left(\frac{\lambda_{\nu}+1}{2}\frac{q+q_{\nu}}{p-p_{\nu}}\right).\]
At finite points the other coefficient \(\psi(p,q)\) likewise becomes infinite only at these \(n\) places. It must therefore have the form
\[\psi(p,q)=\sum_{\nu=1}^{n}c_{\nu}\left(\frac{q+q_{\nu}}{p-p_{\nu}}\right)+\psi_0(p,q)\]
where \(\psi_0(p,q)\) denotes a polynomial in \(p\) and \(q\).

At the place at infinity we can replace \(\tau\) by \(u\), which vanishes to the first order for \(p=\infty\), \(q=\infty\). We then have
\[\begin{aligned}p&=\frac{1}{u^{2}}+c_0+c_1u^{2}+\cdots,\\ q&=\frac{-2}{u^{3}}+2c_1u+\cdots\end{aligned}\]
and by the formula we have proved,
\[\psi=\sigma(\sigma-\lambda_0)u^{-2}+\text{etc.}\]
Thus \(\psi(p,q)\) becomes infinite of the second order. But \(\sum c_{\nu}\left(\frac{q+q_{\nu}}{p-p_{\nu}}\right)\) becomes infinite only of the first order. Hence \(\psi_0(p,q)\) must become infinite of the second order and have the form
\[\psi_0(p,q)=\sigma(\sigma-\lambda_0)p+c_0.\]
In the equation
\[\frac{d^{2}y}{du^{2}}+\varphi\frac{dy}{du}+\psi y=0\]
\NFolio{SC77}{345}we must therefore put
\[\begin{aligned}\varphi&=\frac{1}{2}\sum_{\nu=1}^{n}(\lambda_{\nu}+1)\frac{q+q_{\nu}}{p-p_{\nu}},\\ \psi&=\sigma(\sigma-\lambda_0)p+c_0+\sum_{\nu=1}^{n}c_{\nu}\frac{q+q_{\nu}}{p-p_{\nu}}.\end{aligned}\]

It is sometimes advantageous to move the distinguished place \(p=\infty\), \(q=\infty\) to a nonsingular point. We then need only put \(\lambda_0=-1\), but must now determine \(\psi\) so that for small values of \(u\)
\[\psi=\sigma(\sigma+1)u^{-2}+\sigma A_0u^{-1}+\text{etc.}\]
where \(A_0\) denotes the coefficient of \(u^{0}\) in the expansion of \(A=2\frac{d\vartheta}{du}\) in powers of \(u\). Here \(A\) is equal to \(\varphi(p,q)\). Take, for example, the simple case of a surface bounded by two straight lines intersecting at an angle \(\lambda\pi\) and a circle lying between the arms of this angle. There are then only two singular points, and \(\lambda\) has the same value for both, so that \(\sigma=\lambda+1\). Let us suppose \(u\) so chosen that \(u=u'\) at one of these points and \(u=-u'\) at the other. The two pairs of values \((p',q')\) and \((p',-q')\) then belong to these points. Thus
\[\varphi(p,q)=\frac{\lambda+1}{2}\left(\frac{q+q'}{p-p'}+\frac{q-q'}{p-p'}\right)=\frac{(\lambda+1)q}{p-p'}.\]
This is an odd function of \(u\), and so \(A_0=0\).

Further we get
\[\psi(p,q)=(\lambda+1)(\lambda+2)p+c_0+c_1\frac{q+q'}{p-p'}+c_2\frac{q-q'}{p-p'}.\]
Now since \(A_0=0\), the expression
\[\psi(p,q)-(\lambda+1)(\lambda+2)p\]
must no longer become infinite for infinite values of \(p\) and \(q\). It follows that we must have \(c_1+c_2=0\), so that
\[\psi(p,q)=(\lambda+1)(\lambda+2)p+c+\frac{c'}{p-p'}\]
and the differential equation in this case therefore reads
\[\frac{d^{2}y}{du^{2}}+\frac{(\lambda+1)q}{p-p'}\frac{dy}{du}+\left((\lambda+1)(\lambda+2)p+c+\frac{c'}{p-p'}\right)y=0.\]

\NFolio{SC77}{346}If we replace the differential \(du\) by \(dp\), \(q\) disappears altogether from this equation and the coefficients become rational functions of \(p\) alone
\[\frac{d^{2}y}{dp^{2}}+\left(\frac{\lambda+1}{p-p'}+\frac{\frac{1}{2}R'(p)}{R(p)}\right)\frac{dy}{dp}+\frac{(\lambda+1)(\lambda+2)p^{2}+G_1p+G_0}{(p-p')R(p)}y=0.\]

\Head{\SecKey{1-s16}§. 16.}
If each of the curves forming the boundary of the surface \(A\) is a complete circle, there is no singular point at all on the configuration \((p,q)\). For every place of the configuration there is then a linear function \(x'\) of \(x\) which becomes infinitesimal of the first order there, so that near every point we can represent the configuration by power series in such a quantity \(x'\).

Considered as functions of \(x\), \(p\) and \(q\) have the character of single-valued rational functions in the interior and on the boundary of the domain \(A\). If we continue these functions across one of the boundary curves \(L\), we first have \(p\) and \(q\) defined for a second domain \(A'\), the image of the first under the transformation by reciprocal radii. It has only the curve \(L\) in common with \(A\). Hence in the domain made up of \(A\) and \(A'\), \(p\) and \(q\) are single-valued rational functions of \(x\). This domain is bounded by \(2\varrho\) circles, and we can again extend it across one of the circles, and so on. But since a closed curve separates each new domain from the earlier one, \(p\) and \(q\) are single-valued functions however far we may extend their domain. Their characteristic property is that they remain unchanged under certain linear transformations which can be reduced to \(\varrho\) primitive ones.

The functions \(y_1\) and \(y_2\), whose quotient represents \(x\), now have only one singular point, the distinguished place \((g_0,h_0)\), yet even here they retain the character of entire functions. For here, since \(\sigma=\varrho-1\),
\[y_1'=\tau^{\varrho}\mathfrak{P}_1(\tau),\quad y_2'=\tau^{\varrho-1}\mathfrak{P}_2(\tau).\]
At every other place, on the other hand,
\[y_1'=\tau\mathfrak{P}_1(\tau),\quad y_2'=\mathfrak{P}_2(\tau).\]
For \(\varrho=1\) the differential equation takes the form
\[\frac{d^{2}y}{du^{2}}+cy=0\]
\NFolio{SC77}{347}where \(u\) denotes the integral of the first kind and \(c\) a constant. For if we put \(w=u\), then at every place of the configuration \(\mu=0\) and therefore also \(\varphi(p,q)=0\). But \(\psi(p,q)\) can become infinite only at the distinguished place \((g_0,h_0)\). There the expansion of \(\psi(p,q)\) must begin with the following terms
\[\psi(p,q)=\sigma(\sigma+1)u^{-2}+\sigma A_0u^{-1}+\text{etc.}\]
Now, however, \(\sigma=\varrho-1=0\). Consequently \(\psi\) cannot become infinite anywhere and must therefore be a constant. Two particular integrals of this equation are
\[y'=e^{u\sqrt{-c}}\text{ and }y''=e^{-u\sqrt{-c}}.\]
Their quotient must be a linear function of \(x\). We thus get
\[\begin{gathered}\sqrt{-c}u=\frac{1}{2}\log\frac{\alpha x+\beta}{\gamma x+\delta},\\ u=\int\frac{dp}{\sqrt{R(p)}},\quad q^{2}=R(p).\end{gathered}\]

If we denote the real period of the integral \(u\) by \(2\omega\) and its imaginary period by \(2\omega'\), then \(\log\frac{\alpha x+\beta}{\gamma x+\delta}\) must increase by \(\pm2\pi i\) when \(u\) changes to \(u+2\omega\). It follows that
\[\begin{gathered}\sqrt{-c}2\omega=\pi i,\\ \text{or: }c=\frac{\pi^{2}}{4\omega^{2}}.\end{gathered}\]
Thus the differential equation for \(y_1\) and \(y_2\) reads in full
\[\frac{d^{2}y}{du^{2}}+\frac{\pi^{2}}{4\omega^{2}}y=0.\]

In the case \(\varrho=2\), where three circles bound the domain \(A\), we can put for \(\mathfrak{G}(p,q)=0\) the normal equation of rank 2
\[q^{2}=4p^{5}-g_2p^{3}-g_3p^{2}-g_4p-g_5=R(p)\]
and take for \(w\) the integral of the first kind
\[w=\int\frac{dp}{\sqrt{R(p)}}.\]

Here \(\mu\) differs from zero only at the place at infinity, where in fact \(\mu=2\). Thus if we take this as the distinguished place, \NFolio{SC77}{348}we have \(\varphi=0\), and \(\psi(p,q)\) is a polynomial in \(p\) and \(q\) since it becomes infinite only for infinite values of \(p\) and \(q\).

To find the expansion of \(\psi\) near this place we put \(p=\tau^{-2}\). Introducing the differential \(d\tau\) then changes the equation for \(y\) into
\[\frac{d^{2}y}{d\tau^{2}}+A\frac{dy}{d\tau}+By=0\]
where
\[\begin{aligned}A&=-\frac{d}{d\tau}\log\left(\frac{dw}{d\tau}\right)=-2\tau^{-1}+A_0+A_1\tau+\text{etc.},\\ B&=\psi\left(\frac{dw}{d\tau}\right)^{2}=2\tau^{-2}+A_0\tau^{-1}+\text{etc.}\end{aligned}\]
Now clearly \(q\) is an odd and \(\frac{dw}{d\tau}\) an even function of \(\tau\). It follows that \(A\) too is odd and hence \(A_0=0\). The expansion of \(\frac{dw}{d\tau}\) begins with the term \(-\tau^{2}\), so that
\[\psi=2\tau^{-6}+c_1\tau^{-4}+c_2\tau^{-3}+\text{etc.}\]
It follows that \(\psi\) must have the form
\[\psi=2p^{3}+h_1p^{2}+h_2p+h_3.\]
Thus the differential equation becomes
\[\frac{d^{2}y}{dw^{2}}+(2p^{3}+h_1p^{2}+h_2p+h_3)y=0.\]

Let us carry out the same investigation once more for the case \(\varrho=3\). Here the normal equation, which has only one element at infinity, can take three different forms
\[\mathfrak{G}(p,q)=q^{2}-R(p)=0 \tag{I.}\]
where
\[R(p)=p^{7}+g_2p^{5}+\cdots+g_7.\]
\[\mathfrak{G}(p,q)=q^{3}+G_2(p)q-G_3(p)=0 \tag{II.}\]
where
\[\begin{aligned}G_2(p)&=g_1p^{2}+g_2p+g_3,\\ G_3(p)&=p^{4}+g_2'p^{2}+g_3'p+g_4'.\end{aligned}\]
\[\mathfrak{G}(p,q)=q^{3}-gq^{2}+pF(p)q-p^{2}G(p)=0 \tag{III.}\]
where \(g\) is a constant and
\[\begin{aligned}F(p)&=g_1p^{2}+g_2p+g_3,\\ G(p)&=p^{3}+g_1'p^{2}+g_2'p+g_3'\end{aligned}.\]

\NFolio{SC77}{349}In both of the first two cases the equation has no double point. It follows that every rational function of \(p\) and \(q\) which becomes infinite only at the place at infinity of the configuration must be expressible as a polynomial in these quantities. In these two cases we can put
\[dw=\frac{dp}{\frac{\partial}{\partial q}\mathfrak{G}(p,q)}.\]
If we then take \(p=\infty\), \(q=\infty\) as the distinguished place, we have \(\mu_0=4\), and at every other place \(\mu=0\). It follows that the equation for \(y\) has the form
\[\frac{d^{2}y}{dw^{2}}+\psi(p,q)y=0\]
where \(\psi(p,q)\) denotes a polynomial in \(p\) and \(q\), and indeed one of the tenth degree, since \(\frac{dw}{d\tau}\) becomes infinitesimal of the fourth order while \(\psi\left(\frac{dw}{d\tau}\right)^{2}\) becomes infinite of the second order. Consequently we must have in the first case
\[\psi(p,q)=h_0p^{5}+h_1p^{4}+\cdots+h_5+(h_0'p+h_1')q\]
and in the second
\[\psi(p,q)=hq^{2}+(h_0p^{2}+h_1p+h_2)q+h_0'p^{3}+\cdots+h_3'.\]
Of the eight coefficients \(h\) we can determine two by the formula
\[\psi\left(\frac{dw}{d\tau}\right)^{2}=\sigma(\sigma-\lambda_0)\tau^{-2}+(\sigma A_0+(\lambda_0+1)c_1)\tau^{-1}+\text{etc.}\]
Here, since \(\sigma=\varrho-1=2\), \(\lambda_0=-1\), this takes the form
\[\psi\left(\frac{dw}{d\tau}\right)^{2}=6\tau^{-2}+2A_0\tau^{-1}+\text{etc.}\]
For the first configuration, where \(p\) becomes infinite of the second order at the place at infinity, we can put \(p=\tau^{-2}\), and likewise for the second \(p=\tau^{-3}\). We then have \(A_0=0\),
\[\begin{aligned}\frac{dw}{d\tau}&=-\tau^{4}+\alpha\tau^{6}+\beta\tau^{7}+\text{etc.},\\ \psi(p,q)&=6\tau^{-10}+c_1\tau^{-8}+c_2\tau^{-7}+\text{etc.}\end{aligned}\]
From this we get in both cases
\[h_0=6,\quad h_0'=0.\]

\NFolio{SC77}{350}There remains the third case. This is more general than the two preceding ones, for in this case alone does the equation \(\mathfrak{G}(p,q)=0\) contain the full number of essential constants, namely 6. Here we put
\[dw=\frac{pdp}{\frac{\partial}{\partial q}\mathfrak{G}(p,q)}.\]
This is an integral of the first kind. If we put \(p=\tau^{-3}\) at the place at infinity, the expansion of \(\frac{dw}{d\tau}\) there begins with \(-\tau^{3}\). Now since \(\sum\mu=4\), there must be one more place \(g_1h_1\) for which \(\mu=1\). This is the place \(p=0\), \(q=g\).

We must therefore form an integral of the third kind \(\vartheta\) which at this place admits the expansion
\[\vartheta=\frac{1}{2}\log\tau+\vartheta_0+\vartheta_1\tau+\text{etc.}\]
and at the place at infinity the expansion
\[\vartheta=-\frac{1}{2}\log\tau+\vartheta_0'+\vartheta_1'\tau+\text{etc.}\]
but which everywhere else has the character of an entire function. Such an integral is
\[\vartheta=\frac{1}{2}\int\frac{q^{2}dp}{p\frac{\partial}{\partial q}\mathfrak{G}(p,q)}=\frac{1}{2}\int\frac{q^{2}dw}{p^{2}}.\]
Thus
\[\varphi(p,q)=\frac{q^{2}}{p^{2}}.\]
Apart from the place at infinity, \(\psi(p,q)\) can become infinite only for \(p=0\), \(q=g\), and there at most of the second order, since at this latter place \(\psi\left(\frac{dw}{d\tau}\right)^{2}\) can contain only positive integral powers of \(\tau\). At the distinguished place \(p=\infty\), \(q=\infty\), on the other hand, \(\psi\) becomes infinite of the eighth order, since the first term of \(\frac{dw}{d\tau}\) is \(-\tau^{3}\).

Thus \(p^{2}\psi(p,q)=F(p,q)\) is a function which becomes infinite only at the place at infinity and which at the double point \(p=0\), \(q=0\) of the configuration becomes infinitesimal of the second order. We must be able to represent such a function in the form
\[F(p,q)=p^{2}L(p)+pqM(p)+q^{2}N(p)\]
where \(L\), \(M\), \(N\) denote polynomials in \(p\). Further, since for infinite values of \(p\) and \(q\), \(F(p,q)\) becomes infinite \NFolio{SC77}{351}of the fourteenth order, \(L(p)\) and \(M(p)\) must be of the second degree and \(N(p)\) of the first. We thus get
\[F(p,q)=(h_0p+h_1)q^{2}+(h_0'p^{3}+h_1'p^{2}+h_2'p)q+h_0''p^{4}+h_1''p^{3}+h_2''p^{2}.\]

Again we can determine two of these eight coefficients by the formula
\[\psi\left(\frac{dw}{d\tau}\right)^{2}=6\tau^{-2}+2A_0\tau^{-1}+\text{etc.}\]
which holds for infinite values of \(p\) and \(q\). In fact the expansion gives
\[h_0'=6,\quad h_0=-2g_1.\]
We thus get the following differential equation
\[p^{2}\frac{d^{2}y}{dw^{2}}+q^{2}\frac{dy}{dw}+F(p,q)y=0\]
where the equation
\[\mathfrak{G}(p,q)=q^{3}-gq^{2}+(g_1p^{3}+g_2p^{2}+g_3p)q-(p^{5}+g_1'p^{4}+g_2'p^{3}+g_3'p^{2})=0\]
connects \(p\) and \(q\),
\[F(p,q)=(-2g_1p+h_1)q^{2}+(6p^{3}+h_1'p^{2}+h_2'p)q+h_0''p^{4}+h_1''p^{3}+h_2''p^{2}\]
and
\[dw=\frac{pdp}{\mathfrak{G}_2}\]
if \(\mathfrak{G}_2\) denotes the derivative of \(\mathfrak{G}(p,q)\) with respect to \(q\).

\Right{Berlin, 1877.}
\selectlanguage{english}\frenchspacing
\UnitStart{2}{No. 2}{2. A special function (1887)}
\Source{\emph{J.\ reine angew.\ Math.} 101 (1887), pp.~227--272. See \href{https://archive.org/details/abelstheoremalli00bake/page/343/mode/1up}{H.~F.~Baker (1897), ch.~XII}, English account.}
\PaperTitle{\NFolio{SC87}{227}On a Special Function That Remains Unchanged under a Particular Linear Transformation of Its Argument.}
\Center{(By Mr. \emph{F. Schottky} in Zurich.)}
At the close of my paper ``Ueber conforme Abbildung mehrfach zusammenhängender ebener Flächen''\Qm{1}\Qt{1}{``On Conformal Mapping of Multiply Connected Plane Surfaces''}\Fn{This journal, vol. 83, pp. 300--351.} I had dealt with the problem of determining the functions of one variable \(x\) which take real values on \(\varrho+1\) given circles and have the character of single-valued rational functions in the domain bounded by these circles. Algebraic equations connect all these functions with one another, and we can choose two of them \(p\), \(q\) in such a way that we can express all the others rationally in terms of \(p\) and \(q\). The variable \(x\) itself, a transcendental function of \(p\) and \(q\) with infinitely many values, satisfies a differential equation of the third order.

Let the circles be \(K_0\), \(K_1\), \(\ldots\) \(K_{\varrho}\). It follows from the condition that \(F(x)\) takes real values along \(K_0\) that \(F(x)\) has conjugate values at two points \(x\), \(x'\) which correspond to one another under the transformation by reciprocal radii with respect to the circle \(K_0\). If we now restrict \(x'\) to one of the circles \(K_{\alpha}\) \((\alpha=1,2,\ldots\varrho)\), we restrict \(x\) to a circle \(K_{\alpha'}\) lying inside \(K_0\). Now \(F(x')\) is real, and \(F(x)\) and \(F(x')\) have conjugate values. Hence \(F(x')=F(x)\). Further, a bilinear equation connects \(x\) with the value \(y'\) conjugate to \(x'\) --- the equation for the transformation by reciprocal radii. But on the other hand just such an equation connects \(x'\) with \(y'\), since \(x'\) is restricted to the circle \(K_{\alpha}\). This defines a linear fractional function \(x'=f_{\alpha}(x)\) which takes the circle \(K_{\alpha'}\) into \(K_{\alpha}\), and the function \(F(x)\) has the property of remaining unchanged under the \(\varrho\) different substitutions of \(x'=f_{\alpha}(x)\) for \(x\).

\NFolio{SC87}{228}In his investigations on single-valued functions with linear substitutions, Mr. \emph{Poincaré} has replaced the mapping problem by a more general one. This allows us here to consider functions which have essentially the same properties as those just mentioned, but differ from them in one respect. Constant parameters which the mapping problem requires us to take as real quantities can here also have complex values. Here we will develop some of the properties of these functions. In particular we will construct a function \(E(x,\xi)\). For \(\varrho=1\), if we take \(0\) and \(\infty\) as the double points of the substitution, the familiar product corresponding to it is
\[(x-\xi)\prod_{n=1}^{\infty}\frac{(x-\xi q^{n})(\xi-xq^{n})}{(x-xq^{n})(\xi-\xi q^{n})}.\]
For \(\varrho>1\) there is, however, an essential difference between this function and the theta functions. For although \(E(x,\xi)=0\) holds only for one value \(x=\xi\) and the values congruent to it, the function becomes infinite at one place (but not at the congruent places). The effect this has on the properties of the function persists even if we make this place coincide with an essential singular point. Alongside these functions the theta functions also appear, as functions which vanish for \(\varrho\) groups of points. For these, admittedly, we have found no product expression here. --- We can regard the function which satisfies the linear differential equation connected with the problem as the quotient of a theta function by \(E(x,\xi)\).

\Head{\SecKey{2-s1}§ 1.}
We take\Fn{Cf. \emph{H. Poincaré}, Mémoire sur les groupes kleinéens\Qm{2}, § 7, Acta math. vol. 3, pp. 75--76.}\Qt{2}{``Memoir on Kleinian Groups''} \(2\varrho\) circles in the \(x\)-plane whose disks neither overlap nor touch. We pair off these curves as follows
\[K_1,\ K_{1'};\quad K_2,\ K_{2'},\ \ldots\ K_{\varrho},\ K_{\varrho'}.\]

We call the infinite domain of the plane left after we exclude the \(2\varrho\) disks the zero domain or zero region. Of each of the \(\varrho\) pairs of circles forming the boundary of the zero region we include one circle, either one, in this domain and exclude the other. In connection with this \NFolio{SC87}{229}figure let us further introduce \(2\varrho\) linear fractional functions
\[f_1(x),\ f_{1'}(x);\quad f_2(x),\ f_{2'}(x),\ \ldots\ f_{\varrho}(x),\ f_{\varrho'}(x)\]
satisfying the following conditions. Let us choose \(f_1(x)\) so that each point \(x\) of the curve \(K_{1'}\) corresponds to a point \(f_1(x)\) of the curve \(K_1\), while each \(x\) outside \(K_{1'}\) corresponds to an \(f_1(x)\) inside \(K_1\). --- We call this way of transforming one circle into another negative. In a positive transformation the interior of one circle would correspond in turn to the interior of the other. --- This determines \(f_1(x)\) only up to three real constants which we can choose at will.

By \(f_{1'}(x)\) we then mean the inverse function of \(f_1(x)\), so that
\[y=f_1(x)\text{ and }x=f_{1'}(y)\]
hold simultaneously. Thus \(f_{1'}\) takes the circle \(K_1\) into \(K_{1'}\), again negatively.

We imagine the remaining \(2\varrho-2\) functions chosen in the same way. If, then, \(\alpha\) is one of the \(2\varrho\) indices \(1\), \(2\), \(\ldots\) \(\varrho\), \(1'\), \(2'\), \(\ldots\) \(\varrho'\), there is in the same list an opposite index \(\alpha'\) such that \(f_{\alpha}\), \(f_{\alpha'}\) are inverse functions. If we take \(x\) on the circle \(K_{\alpha'}\), then \(f_{\alpha}(x)\) is a point of the circle \(K_{\alpha}\). If, on the other hand, \(x\) is a point outside \(K_{\alpha'}\), then \(f_{\alpha}(x)\) lies in the interior of the circle \(K_{\alpha}\). --- If \(\alpha=1'\), then of course \(\alpha'=1\).

We will call all the values we get from a given \(x\) by these \(2\varrho\) substitutions and their repetition congruent, and denote them as follows. We write \(x_{\mu}\) for the value \(f_{\mu}(x)\), \(x_{\lambda\mu}\) for \(f_{\lambda}(x_{\mu})\), \(x_{\varkappa\lambda\mu}\) for \(f_{\varkappa}(x_{\lambda\mu})\), and so on. Thus we denote every value congruent to \(x\) by a combination \(m\) of the \(2\varrho\) elements
\[1,\quad2,\quad\ldots\quad\varrho,\quad1',\quad2',\quad\ldots\quad\varrho'.\]

We must exclude here those combinations in which two consecutive elements are opposite, that is, denote inverse substitutions. For clearly we can replace \(x_{\lambda\lambda'}\) by \(x\), \(x_{\varkappa\lambda\lambda'}\) by \(x_{\varkappa}\), and so on. Let \(f_0(x)\) denote \(x\) itself.

Every index \(m\) has an opposite index \(m'\) such that both equations
\[f_m(x)=y,\quad f_{m'}(y)=x\]
hold at once, and for any two \(m\), \(n\) there is a third, \(p\), such that if
\[f_n(x)=y,\quad f_m(y)=z\]
\NFolio{SC87}{230}then at the same time
\[f_p(x)=z.\]
Let us denote this index by \(mn\), so that in general \(f_m(x_n)=x_{mn}\).

We call an index \(m\) consisting of \(h\) elements an index of grade \(h\). To get the index opposite to an index \(m\), replace each element by its opposite and reverse the order. Opposite indices are thus of the same grade. Further, if \(m\) is of grade \(h\) and \(n\) of grade \(k\), then \(mn\) will be of grade \((h+k)\) provided the last element of \(m\) and the first of \(n\) are not opposite. But if they are, the grade of \(mn\) drops by an even number.

If we append to an index \(m\) of grade \(h\) each of the \(2\varrho\) elements in turn, we get \(2\varrho\) new indices \(m\varkappa\), one of grade \((h-1)\) and the rest of grade \((h+1)\). We will call these the indices neighboring \(m\), and in particular call the one of lower grade the index preceding \(m\) and the remaining \(2\varrho-1\) the indices following \(m\). It is easy to see in this way, first of all, that the number of indices of grade \(h\) \(=2\varrho(2\varrho-1)^{h-1}\).

If we restrict \(x\) to the zero region, \(x_m=f_m(x)\) is restricted to a region conformally equivalent to the zero region and likewise bounded by \(2\varrho\) circles. We call this the region \((m)\). Let us first take for \(m\) an index \(\alpha\) from the list \(1\), \(1'\), \(\ldots\) \(\varrho\), \(\varrho'\). If \(x\) lies in the interior of the zero domain, hence outside \(K_{\alpha'}\), then \(x_{\alpha}\) lies inside \(K_{\alpha}\), and if \(x\) lies on the boundary curve \(K_{\alpha'}\), then \(x_{\alpha}\) lies on the circle \(K_{\alpha}\). It follows that the circle \(K_{\alpha}\) encloses the domain \((\alpha)\). This circle is the common boundary of the domains \((0)\) and \((\alpha)\). The circle itself belongs to one domain or the other, never to both at once. For if \(K_{\alpha}\) is included in the zero domain, the circle \(K_{\alpha'}\) is excluded, and so \(K_{\alpha}\) is excluded from the domain \((\alpha)\) as well. But if \(K_{\alpha}\) is excluded from the zero domain, \(K_{\alpha'}\) is included, and consequently \(K_{\alpha}\) belongs to the domain \((\alpha)\).

Now if \(m\) is any index, the same transformation \(f_m\) takes the domains \((0)\) and \((\alpha)\) into \((m)\) and \((m\alpha)\). Thus neighboring domains correspond to neighboring indices as well. Suppose the domain corresponding to the preceding index encloses \((m)\). Then, since there can be only one enclosing domain, the remaining \(2\varrho-1\) domains \((m\varkappa)\) must themselves be enclosed \NFolio{SC87}{231}by \((m)\). Thus if regions of grade \((h-1)\) enclose all regions \((m)\) of grade \(h\), then regions of grade \(h\) enclose all regions of grade \((h+1)\). The zero domain encloses all \(2\varrho\) regions of the first grade. Consequently the region corresponding to the preceding index encloses each region of grade \(h\). For example, \((\alpha\beta)\) encloses \((\alpha\beta\gamma)\), \((\alpha)\) encloses \((\alpha\beta)\), and the zero region encloses this last domain.

In general we denote the circle enclosing the domain \((m)\) by \(K_m\). From the domain \((\alpha\beta\gamma)\) we pass through the circle \(K_{\alpha\beta\gamma}\) to \((\alpha\beta)\), from here through \(K_{\alpha\beta}\) to \((\alpha)\), and from \((\alpha)\) through \(K_{\alpha}\) into the zero region. In general we can get from a region of grade \(h\) to the zero region along a curve meeting no more than \(h\) circles. The first element of an index \(m\) denotes the fundamental circle inside which \(K_m\) lies.

Every circle encloses only circles of higher grade. Thus if we consider the totality of the circles of grade \(h\), each lies outside every other. These circles therefore bound a connected domain \(G_h\) which contains all the regions \((m)\) of grade lower than \(h\) and only these. From every point of \(G_h\) we can reach the zero region by crossing at most \(h-1\) circles \(K_m\). It is therefore always possible to join any two points \(\xi\), \(\eta\) of \(G_h\) by a curve meeting no more than \(2h-2\) circles.

\Head{\SecKey{2-s2}§ 2.}
We can prove the following theorem:

\noindent If it is possible, by drawing a number of new circles \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\) \(\mathfrak{K}_n\) that intersect neither one another nor the \(2\varrho\) given circles, to decompose the zero region into a series of domains each only triply connected, then the sum of the radii of all the circles \(K_m\) is finite\Fn{Mr. \emph{Poincaré}'s considerations on convergence, which hold quite generally, are free of any such restriction. But they prove only that the areas of the circles, and hence the squares of the radii, have a finite sum. Cf. \emph{H. Poincaré}, Mémoire sur les fonctions \emph{Fuchs}iennes, § 1, Acta math. vol. 2, p. 193.}.

To bring out the nature of this assumption, let us consider two special cases.

I. Take a series of at least four circles whose disks neither overlap nor touch and whose centers \NFolio{SC87}{232}lie on a straight line. Let us label them \(K_1\), \(K_2\), \(\ldots\) \(K_r\) in the order of their centers along the line. We can certainly construct a circle \(\overline{K}_1\) with its center on the same line that encloses \(K_1\), \(K_2\) and excludes \(K_3\) and all that follow. In just the same way we can construct a second circle \(\overline{K}_2\) that encloses \(\overline{K}_1\) and \(K_3\) and excludes those that follow \(K_3\), and so on. We can go on like this up to a last auxiliary circle \(\overline{K}_{r-3}\), outside which only \(K_{r-1}\) and \(K_r\) are left. In this way we get a series of auxiliary circles, each enclosed by the next. Between any two consecutive ones there is always just one of the \(r\) given circles, whereas the innermost encloses two circles \(K_1\), \(K_2\) and the outermost excludes two, \(K_{r-1}\) and \(K_r\). Thus the auxiliary circles \(\overline{K}\) decompose the domain bounded by \(K_1\), \(\ldots\) \(K_r\) into \(r-2\) subdomains, each bounded by only three circles. One of them, the last, is of course infinitely large.

II. We take a finite number of points, again at least four, anywhere we please in the plane. We can then certainly construct a circle \(\overline{K}_1\) that passes through none of the given points, encloses two of them and excludes all the others. We can then just as well draw a second circle \(\overline{K}_2\) that encloses \(\overline{K}_1\) and a third point and excludes the others, and so on. So we can again construct a sequence of circles such that each is enclosed by the next, just one point lies between any two consecutive circles, the innermost circle encloses two points and the outermost excludes two. If we now replace the given points by circles with sufficiently small radii, we get a sequence of triply connected domains exactly as before, but this time we have chosen the centers of \(K_1\), \(K_2\), \(\ldots\) \(K_r\) arbitrarily.

We see, then, that the assumption can be met if the centers of the circles \(K_1\), \(K_{1'}\), \(\ldots\) \(K_{\varrho}\), \(K_{\varrho'}\) lie on a straight line. If the centers do not lie on a straight line, it may in some circumstances take a further inequality restricting the size of the radii to make the construction possible. There are, to be sure, cases in which the auxiliary circles cannot be constructed. For these I must leave open the question whether the theorem holds.

We now turn to the proof. If we suppose the assumption \NFolio{SC87}{233}fulfilled and now imagine the corresponding circles drawn in each of the domains \((m)\) as well, the whole plane, to the extent that the regions \((m)\) covered it before, is decomposed into a family of triply connected regions, each of which a linear substitution maps conformally onto a subdomain of the zero region. With one exception, an infinitely large region, each is enclosed by a circle and itself encloses two other circles. --- Now the following theorem holds:

If \(R\), \(r\) are the radii of two circles in the \(x\)-plane and \(e\) the distance between their centers, then
\[\frac{(R^{2}+r^{2}-e^{2})^{2}}{4R^{2}r^{2}}-1=K\]
is an expression whose value is unchanged by a linear transformation of \(x\)\Fn{This is obviously true if the circles intersect, for then \(K=-\sin^{2}\varphi\), where \(\varphi\) is the angle at which the two circles meet. As we know, a linear mapping leaves this angle unchanged. In the general case, if we write down the equations of the two circles in rectangular coordinates, \(K\) is certainly a rational function of the coefficients of these equations:
\[K=R(c,c',\ldots).\]
A linear substitution gives two other circles whose coefficients are rational in \(c\), \(c'\), etc., and in the coordinates \(\gamma\), \(\gamma'\), etc., of the coefficients of the substitution. Thus the expression \(K\) formed for these two new circles, which we will denote by \(\overline{K}\), can depend only rationally on the quantities \(c\), \(c'\), etc., \(\gamma\), \(\gamma'\), etc. If the circles intersect, that is, if a certain inequality holds among the \(c\), then \(\overline{K}\) is independent of the quantities \(\gamma\). But then \(\overline{K}\) must be independent of the coefficients of the substitution even when the inequality does not hold.}.

\(K\) is \(0\) if the circles touch, negative if they intersect, positive in every other case, whether one circle lies inside the other or each lies outside the other.

Let us form this expression \(K\) for each pair of the three circles bounding any one of the \(n\) subdomains of the zero region. This gives us \(3n\) characteristic constants, each of which has a positive value. Let \(\varkappa\) be the smallest of them. If we now take any one of the infinitely many triply connected domains and form the expression \(K\) for two of its bounding circles, it must equal one of the \(3n\) characteristic constants and so must in any case be \(\geqq\varkappa\).

Let \(R\) be the radius of the enclosing circle, \(r\) that of one of the \NFolio{SC87}{234}two circles it encloses, \(e\) the distance between the centers. Then \(R^{2}+r^{2}-e^{2}\) is positive as well, so
\[R^{2}+r^{2}-e^{2}\geqq2Rr\sqrt{1+\varkappa}.\]
Further, \(R-e>r\), hence
\[R^{2}-2Re+e^{2}>r^{2}\]
and thus
\[\begin{gathered}2R^{2}-2Re>2Rr\sqrt{1+\varkappa},\\ e<R-r\sqrt{1+\varkappa}.\end{gathered}\]
The same must hold for the enclosing circle and the other circle it encloses. We have, then,
\[e+e'<2R-(r+r')\sqrt{1+\varkappa}\]
if \(r\), \(r'\) are the radii of the two enclosed circles and \(e\), \(e'\) the distances of their centers from the center of the enclosing circle.

But since each of the two inner circles lies outside the other, the sum of their radii \(r+r'\) is less than the distance between their centers and hence also less than \(e+e'\). We have, then,
\[r+r'<e+e'<2R-(r+r')\sqrt{1+\varkappa}\]
or, if we put
\[\frac{2}{1+\sqrt{1+\varkappa}}=\varepsilon\]
we have
\[r+r'<R\varepsilon\]
where \(\varepsilon\) denotes a positive quantity \(<1\).

Now consider the radii of all the infinitely many circles enclosed by one of radius \(R\). The sum of the two radii immediately following \(R\) satisfies \(r+r'<R\varepsilon\). If we go inside these two smaller circles we come to two domains for which the same holds. Here \(r\) and \(r'\) are the radii of the enclosing circles. The radii of the four circles they enclose thus add up to less than \(r\varepsilon+r'\varepsilon\) and hence to less than \(R\varepsilon^{2}\). Then, as we go inside these four circles, we come to eight whose radii \NFolio{SC87}{235}add up to less than \(R\varepsilon^{3}\), and so on. The sum of the radii of all the infinitely many circles inside the one of radius \(R\) is therefore less than
\[R\varepsilon+R\varepsilon^{2}+R\varepsilon^{3}+\text{etc.}\quad\text{to infinity}\quad=\frac{R\varepsilon}{1-\varepsilon}.\]
Since this holds for every fundamental circle, the theorem is proved.

Even without the assumption on which this proof rests, we can at least show in the same way that the radii of the circles \(K_m\) decrease without limit. If we form the expression \(K\) for every pair of fundamental circles and denote the minimum of these \(\frac{2\varrho(2\varrho-1)}{2}\) values by \(\varkappa\), then the radius \(r\) of a circle of grade \((h+1)^{\text{ter}}\) and the radius \(R\) of the enclosing circle of grade \(h\) satisfy the inequality
\[R^{2}+r^{2}-e^{2}\geqq2Rr\sqrt{1+\varkappa}\]
and hence also
\[\begin{gathered}2R^{2}>2Rr\sqrt{1+\varkappa},\\ \frac{r}{R}<\frac{1}{\sqrt{1+\varkappa}}.\end{gathered}\]

If we go on in this way until we reach the zero domain and denote by \(G\) the radius of the largest of the \(2\varrho\) given circles, it follows that the radius of every circle of grade \(h\) is less than
\[\frac{G}{(\sqrt{1+\varkappa})^{h-1}}.\]
Thus if we determine a real number \(M\) by the equation
\[(\sqrt{1+\varkappa})^{M-1}\delta=G\]
where \(\delta\) denotes an arbitrary positive number, the radius of a circle \(K_m\) can be \(\geqq\delta\) only if the number of elements of \(m\) is less than \(M\). But the number of these circles is finite.

In the case \(\varrho=1\), where only two fundamental circles are given, the first proof does not apply, but here the last result alone suffices. For since in this case there are only two circles of grade \(h\), the sum of all the radii must be less than
\[2G\left(1+\frac{1}{\sqrt{1+\varkappa}}+\frac{1}{(\sqrt{1+\varkappa})^{2}}+\text{etc.}\right)\]
\NFolio{SC87}{236}that is, less than
\[\frac{2G\sqrt{1+\varkappa}}{\sqrt{1+\varkappa}-1}.\]

\Head{\SecKey{2-s3}§ 3.}
Every point \(X\) of the plane that belongs to none of the regions \((m)\) must at least lie inside a particular fundamental circle \(K_{\alpha}\). But since by hypothesis it does not belong to the domain \((\alpha)\), it must lie inside one of the \(2\varrho-1\) circles \(K_{\alpha\beta}\) that follow \(K_{\alpha}\). We can repeat this argument without end. Thus such a point \(X\) determines an infinite sequence of elements
\[\alpha\ \beta\ \gamma\ldots\quad\text{to infinity}\]
which, like the finite combinations, has the further property that no two opposite elements come immediately one after the other.

Conversely, to every such sequence formed at will there always corresponds one and only one point \(X\) that lies inside all the circles
\[K_{\alpha},\quad K_{\alpha\beta},\quad K_{\alpha\beta\gamma},\quad\text{etc.}\quad\text{to infinity}\]
and so belongs to none of the domains \((m)\). For each circle lies inside the preceding one and the radii decrease without limit.

We may call these points essentially singular points or limit points for the following reason. If \(x\) is a point belonging to a domain \((m)\) of grade \(h\) and we form the sequence of quantities
\[f_{\alpha}(x)=\overset{(1)}{u},\quad f_{\alpha\beta}(x)=\overset{(2)}{u},\quad f_{\alpha\beta\gamma}(x)=\overset{(3)}{u},\quad\text{etc.}\]
it converges to the value \(X\), which is independent of \(x\). For the points
\[\overset{(1)}{u},\quad\overset{(2)}{u},\quad\overset{(3)}{u},\quad\text{etc.}\]
lie in turn in the domains
\[(\alpha m),\quad(\alpha\beta m),\quad(\alpha\beta\gamma m),\quad\text{etc.}\]
In composing another index with \(m\) to form \(nm\) we can cancel at most \(h\) elements of \(n\). Thus \(\overset{(h+1)}{u}\) lies inside \(K_{\alpha}\), \(\overset{(h+2)}{u}\) inside \(K_{\alpha\beta}\), and so on. Consequently
\[\overset{(h+k)}{u}-X\]
\NFolio{SC87}{237}is less than the diameter of a circle of grade \(k\), and hence
\[\operatorname*{Lim}_{k=\infty}(\overset{k}{u})=X.\]

We can compose any finite index \(m\) with the infinite one:
\[(m\alpha\beta\gamma\ldots).\]
Here we must make a reduction if the last element of \(m\) is opposite to \(\alpha\). Denoting this new limit point by \(Y\), we have
\[Y=f_m(X)\]
for
\[Y=\operatorname{Lim}f_m(\overset{k}{u})=f_m(\operatorname{Lim}(\overset{k}{u}))=f_m(X).\]

Imagine all the circles of grade \(h\) drawn. By increasing \(h\) we can make the radii of these circles arbitrarily small, and, if the theorem of the preceding section holds, we can even make the sum of their areas and circumferences arbitrarily small. But each such circle encloses infinitely many domains \((m)\) and infinitely many singular points. It follows that a single-valued analytic function \(F(x)\), if it has the property \(F(x_m)=F(x)\), must necessarily become indeterminate as we approach a limit point.

Of particular importance to us are those singular points whose expansion in indices is periodic from some term on. To each finite index \(m\) we can assign such a limit point \(\overset{m}{A}\) as follows:

If the first and last elements of \(m\) are opposite, drop them both. Do the same with the index so reduced, and so on. In the end there must remain a combination \(p\) whose last element is not opposite to the first. We call this the period of \(m\). We can then write \(m\) itself in the form \(m=cpc'\), where \(c\) and \(c'\) are opposite indices, which may also be \(0\). By \(\overset{(m)}{A}\) we then mean the singular point whose expansion is given by the sequence
\[(cppp\text{ etc. to infinity})\]
--- Since \(c\), \(c'\) cancel each other upon composition, \NFolio{SC87}{238}it follows at once that
\[f_m(\overset{(m)}{A})=(cpc'cpp\ldots)=\overset{(m)}{A}.\]
--- If \(m'\) is the index opposite to \(m\), then \(m'=cp'c'\), where \(p'\) denotes the period opposite to \(p\). The expansion
\[(cp'p'p'\ldots)\]
then defines \(\overset{(m')}{A}\), which satisfies the equation
\[f_{m'}(\overset{m'}{A})=\overset{(m')}{A}.\]
Let us denote this point by \(\overset{m}{B}\), so that we have at the same time
\[\overset{(m')}{A}=\overset{(m)}{B},\quad\overset{(m')}{B}=\overset{(m)}{A}.\]
Now if \(f_{m'}(x)=x\), then also \(x=f_m(x)\). Both values are therefore roots of the quadratic equation \(f_m(x)=x\), and the two are distinct. For since the last element of \(p\) is not opposite to the first, \(p\) and \(p'\) begin with different elements. If \(c=0\), the two fixed points belong to different fundamental circles. Otherwise both lie in the circle \(K_c\), but this is the last circle that contains them both.

If we denote by \(m^{h}\) the index we get by repeating \(m\) a total of \(h\) times and by \(m^{-h}\) the one we form in the same way from \(m'\), then
\[m^{h}=cp^{h}c',\quad m^{-h}=cp'^{h}c'.\]
It follows, if \(x\) is not a singular point, that
\[\operatorname*{Lim}_{h=+\infty}f_{m^{h}}(x)=\overset{(m)}{A},\quad\operatorname*{Lim}_{h=+\infty}f_{m^{-h}}(x)=\overset{(m)}{B}.\]
Now that we know the fixed points of the substitution \(f_m\), we can write its equation in the following form:
\[\frac{f_m(x)-\overset{(m)}{A}}{f_m(x)-\overset{(m)}{B}}=\overset{(m)}{q}\frac{x-\overset{(m)}{A}}{x-\overset{(m)}{B}}.\]
Writing \(\overset{(h)}{x}\) for \(f_{m^{h}}(x)\) gives
\[\frac{\overset{(h)}{x}-\overset{(m)}{A}}{\overset{(h)}{x}-\overset{(m)}{B}}=(\overset{m}{q})^{h}\frac{x-\overset{(m)}{A}}{x-\overset{(m)}{B}}\]
\NFolio{SC87}{239}and since \(\overset{(h)}{x}\) tends to \(\overset{(m)}{A}\) as \(h\) increases, we must have
\[|\overset{(m)}{q}|<1.\]
--- Incidentally, opposite indices have equal moduli \(\overset{(m)}{q}\).

\Head{\SecKey{2-s4}§ 4.}
In what follows we assume that the sum of the radii or diameters converges. An immediate consequence is the convergence of the sum
\[\sum_{m}(\xi_m-\eta_m)\]
taken over all indices \(m\), if we restrict the variables \(\xi\), \(\eta\) to the zero region. For then \(\xi_m\), \(\eta_m\) lie inside the circle \(K_m\), so that the absolute value of \(\xi_m-\eta_m\) is less than the diameter of the corresponding circle.

Let us consider the somewhat more general expression
\[S=\sum_{m}(\Phi_m)\]
where
\[\Phi_m=\frac{(\xi_m-\eta_m)(x-y)}{(\xi_m-y)(\eta_m-x)}.\]
We restrict the four quantities \(x\), \(y\), \(\xi\), \(\eta\) to the domain bounded by the circles of grade \(h\), which we denoted by \(G_h\) in \Go{en-2-s1}{§ 1}. We can always take \(h\) so large that any given domain containing no limit point either in its interior or on its boundary lies entirely inside \(G_h\).

Next take an integer \(k\geqq h\) and set aside all those terms \(\Phi_m\) of the sum \(S\) whose indices \(m\) contain fewer than \(h+k\) elements. In any case the number of terms set aside is finite.

Finally we introduce two auxiliary quantities. Let \(\varrho_h\) denote the least distance from a circle of grade \(h\) to one of the next grade, and \(\varepsilon_h\) the sum of the diameters of all circles of grade higher than \(h\). By assumption \(\varepsilon_h\) is then a quantity that becomes infinitely small as \(h\) increases.

If \(\xi\), \(\eta\) lie inside \(G_h\), we can draw a path in this region from \(\xi\) to \(\eta\) that crosses at most \(2h-2\) circles. \NFolio{SC87}{240}Let us denote the points of intersection, in order from \(\xi\) to \(\eta\), by
\[\overset{(1)}{\xi},\quad\overset{(2)}{\xi},\quad\ldots\quad\overset{(r-1)}{\xi}\]
\(\xi\) itself by \(\overset{(0)}{\xi}\), and \(\eta\) by \(\overset{(r)}{\xi}\). Two consecutive points of this sequence then lie in the interior or on the boundary of one and the same domain \((c)\) of grade lower than \(h\). We have \(r\) \(\leqq2h-1\).

\(f_m(\overset{\nu}{\xi})\) and \(f_m(\overset{\nu+1}{\xi})\) lie in the interior or on the boundary of the domain \((mc)\) enclosed by \(K_{mc}\). Thus
\[|f_m(\overset{\nu}{\xi})-f_m(\overset{\nu+1}{\xi})|<D_{mc}\]
if in general we denote the diameter of the circle \(K_m\) by \(D_m\). Consequently
\[\sum_{m}|f_m(\overset{\nu+1}{\xi})-f_m(\overset{\nu}{\xi})|<\sum_{m}(D_{mc}).\]
Now \(m\) contains at least \(h+k\) elements, \(c\) at most \(h-1\), and hence \(mc\) at least \(k+1\), so that
\[\sum_{m}(D_{mc})<\varepsilon_k.\]
Since we can break up \(f_m(\xi)-f_m(\eta)\) into \(r\) such differences and since \(r<2h\), we have
\[\sum|\xi_m-\eta_m|<2h\varepsilon_k.\]

We have just seen that each of the quantities \(\xi_m\), \(\eta_m\) lies in the interior or on the boundary of a domain \((mc)\) of grade at least \((k+1)\). Since we have assumed \(k\geqq h\), all the quantities \(\xi_m\), \(\eta_m\) lie inside or on circles of grade \((h+1)\), while \(x\), \(y\) lie outside all circles of grade \(h\). Thus
\[|x-\eta_m|>\varrho_h,\quad|y-\xi_m|>\varrho_h\]
and hence
\[\sum_{m}|\Phi_m|<\frac{2h|x-y|}{\varrho_h^{2}}\varepsilon_k.\]
It will be very easy to see that the expressions we are considering continue to converge even at the point at infinity. For the present, since \(\varepsilon_k\) approaches the value \(0\) as \(k\) increases, we see the following:

If \(G\) is any finite domain in the plane containing neither in its interior nor on its boundary any of the essentially \NFolio{SC87}{241}singular points defined in the preceding section, we can set aside a finite number of terms of the sum \(S=\sum(\Phi_m)\) in such a way that the remainder is always less than a prescribed number in the interior and on the boundary of \(G\).

It follows that \(\sum(\Phi_m)\) converges and so do \(\sum\log(1+\Phi_m)\) and the product
\[\prod_{m}(1+\Phi_m).\]
Now \(1+\Phi_m\) is the following expression:
\[\frac{(x-\xi_m)(y-\eta_m)}{(x-\eta_m)(y-\xi_m)}.\]

We denote the product, taken over all indices \(m\) including \(0\),
\[\prod_{m}\left(\frac{(x-\xi_m)(y-\eta_m)}{(x-\eta_m)(y-\xi_m)}\right)\text{ by }(x,y;\xi,\eta).\]
It represents a single-valued analytic function of the four quantities, a function which --- apart from the limit points --- everywhere has the character of a rational function. Since the factors are cross-ratios, which remain unchanged under a simultaneous linear transformation of all four quantities, the point at infinity cannot be a singular point.

\Head{\SecKey{2-s5}§ 5.}
The product \((x,y;\xi,\eta)\), regarded as a function of \(x\), vanishes only for \(x=\xi\) and the congruent values and becomes infinite for \(x=\eta\) and the congruent values, in both cases to the first order. If we interchange \(x\) and \(y\) or \(\xi\) and \(\eta\), we get the reciprocal.

Further, \((x,y;\xi,\eta)\) remains unchanged if we simultaneously interchange \(x\) and \(\xi\), \(y\) and \(\eta\). For if we set aside the term belonging to the index \(0\) and then take two factors corresponding to opposite indices \(m\), \(m'\), the cross-ratio satisfies the identity
\[\frac{(x-\xi_{m'})(y-\eta_{m'})}{(x-\eta_{m'})(y-\xi_{m'})}=\frac{(\xi-x_m)(\eta-y_m)}{(\xi-y_m)(\eta-x_m)}\]
since the substitution \(f_m\) takes the four quantities \(x\), \(y\), \(\xi_{m'}\), \(\eta_{m'}\) into \(x_m\), \(y_m\), \(\xi\), \(\eta\).

\NFolio{SC87}{242}Consequently
\[(x,y;\xi,\eta)=\frac{(x-\xi)(y-\eta)}{(x-\eta)(y-\xi)}\prod_{n}\frac{(x-\xi_n)(y-\eta_n)}{(x-\eta_n)(y-\xi_n)}\prod_{n}\frac{(\xi-x_n)(\eta-y_n)}{(\xi-y_n)(\eta-x_n)}.\]
Here we are to take just one index from each pair of opposite indices. This expression is symmetric in the two pairs \(x\), \(y\) and \(\xi\), \(\eta\).

If we multiply the last expression by \(x-\eta\) and \(y-\xi\) and then put \(\eta=x\), \(y=\xi\), the first factor becomes \(-(x-\xi)^{2}\) and the two products that follow become equal. In this way we come to a function of only two variables
\[E(x,\xi)=(x-\xi)\prod_{n}\frac{(x-\xi_n)(\xi-x_n)}{(x-x_n)(\xi-\xi_n)} \tag{I.}\]
whose square is identically equal to the value of
\[(x-\eta)(\xi-y)(x,y;\xi,\eta)\text{ for }\eta=x,\quad y=\xi.\]
In terms of this function we can write the product we first set up as follows:
\[(x,y;\xi,\eta)=\frac{E(x,\xi)E(y,\eta)}{E(x,\eta)E(y,\xi)}. \tag{II.}\]
There are obviously infinitely many functions of two variables that would satisfy this last equation. Two conditions characterize the one given here:

First, \(E(x,\xi)\) is an alternating function of \(x\) and \(\xi\):
\[E(\xi,x)=-E(x,\xi). \tag{III.}\]

Second,
\[\frac{E(x,\xi)}{x-\xi}=1\text{ for }x=\xi. \tag{IV.}\]
The two equations give us something more. If for the moment we put
\[E(x,\xi)=(x-\xi)F(x,\xi)\]
then \(F(x,\xi)\) is a symmetric function of \(x\) and \(\xi\) which takes the value \(1\) for \(x=\xi\). It follows that we can put
\[F(x,\xi)=1+(x-\xi)^{2}Q(x,\xi)\]
where \(Q(x,\xi)\) denotes a function likewise symmetric in \(x\) and \(\xi\), \NFolio{SC87}{243}which can be expanded in integral powers of \(x\) and \(\xi\). Hence
\[\EqKey{en-eq-249-V}\frac{\partial\log E(x,\xi)}{\partial\xi}+\frac{1}{x-\xi}=0\text{ for }x=\xi. \tag{V.}\]

Apart from \(x-\xi\), the expression for \(E(x,\xi)\) consists of quadratic factors, each of which vanishes for two values congruent to \(\xi\), namely \(x=\xi_n\) and \(x=\xi_{n'}\), and becomes infinite at the two fixed points \(\overset{(n)}{A}\), \(\overset{(n)}{B}\). The latter are limit points. Further, for \(x=\infty\) every factor except \(x-\xi\) takes a finite value different from \(0\). Hence we have the following:

Apart from the limit points, \(E(x,\xi)\) becomes infinite only at the point \(x=\infty\), and there to the first order. On the other hand \(E(x,\xi)=0\) for \(x=\xi\) and all congruent values, again to the first order. At every other point \(E(x,\xi)\) has a finite value different from \(0\).

If we replace \(\xi\) by any congruent value \(\xi_n\), then \(E(x,\xi_n)\) becomes zero and infinite for exactly the same values of \(x\) as \(E(x,\xi)\) does. It follows that the quotient
\[\frac{E(x,\xi_n)}{E(x,\xi)}\]
regarded as a function of \(x\), can never become zero or infinite. To determine this function we start from the equation
\[(x,y;\xi,\eta)=\frac{E(x,\xi)E(y,\eta)}{E(x,\eta)E(y,\xi)}\]
and replace \(\xi\) by \(\xi_n\), \(\eta\) by \(\xi\). This gives
\[\frac{E(x,\xi_n)E(y,\xi)}{E(x,\xi)E(y,\xi_n)}=\prod_{m}\frac{(x-\xi_{mn})(y-\xi_m)}{(x-\xi_m)(y-\xi_{mn})}.\]
We can group the factors of this product as follows. If \(m\) is any index, let us take along with \(m\) all the infinitely many indices that arise from \(m\) by repeatedly appending \(n\) or \(n'\). We will call these congruent modulo \(n\). In this way we can put
\[m=pn^{h}\]
and get all the indices \(m\), each just once, if we let \(p\) run through a complete system of incongruent indices modulo \(n\) and \(h\) through all the integers \NFolio{SC87}{244}from \(-\infty\) to \(+\infty\). Then \(mn\) \(=pn^{h+1}\), so
\[\frac{E(x,\xi_n)E(y,\xi)}{E(x,\xi)E(y,\xi_n)}=\prod_{p}\prod_{h=-\infty}^{+\infty}\left(\frac{x-\xi_{pn^{h+1}}}{x-\xi_{pn^{h}}}\cdot\frac{y-\xi_{pn^{h}}}{y-\xi_{pn^{h+1}}}\right).\]

We can now carry out the multiplication over the factors of one group \((p)\). The product is
\[\operatorname*{Lim}_{h=+\infty}\left(\frac{x-\xi_{pn^{h}}}{y-\xi_{pn^{h}}}\cdot\frac{y-\xi_{pn^{-h}}}{x-\xi_{pn^{-h}}}\right)=\frac{x-f_p(\overset{n}{A})}{y-f_p(\overset{n}{A})}\cdot\frac{y-f_p(\overset{n}{B})}{x-f_p(\overset{n}{B})}\]
since
\[\operatorname{Lim}(\xi_{pn^{h}})=f_p(\overset{n}{A}),\quad\operatorname{Lim}(\xi_{pn^{-h}})=f_p(\overset{n}{B}).\]
Thus we get
\[\frac{E(x,\xi_n)}{E(x,\xi)}\cdot\frac{E(y,\xi)}{E(y,\xi_n)}=\prod_{p}\left(\frac{x-f_p(\overset{n}{A})}{x-f_p(\overset{n}{B})}\cdot\frac{y-f_p(\overset{n}{B})}{y-f_p(\overset{n}{A})}\right).\]

The expression on the right, which extends over a complete system of indices \(p\) incongruent modulo \(n\), represents a function of \(x\) that is never \(0\) and never \(\infty\) and takes the value \(1\) for \(x=y\).

For simplicity we determine the function so that it becomes \(1\) for \(x=\infty\) and then denote it by \(E_n(x)\):
\[\EqKey{en-eq-255-VI}E_n(x)=\prod_{p}\frac{x-f_p(\overset{n}{A})}{x-f_p(\overset{n}{B})}. \tag{VI.}\]
We then have the formula
\[\frac{E(x,\xi_n)}{E(x,\xi)E_n(x)}=\frac{E(y,\xi_n)}{E(y,\xi)E_n(y)}\]
which shows that this quotient is independent of \(x\). For the present let us denote it by \(\psi_n(\xi)\):
\[E(x,\xi_n)=E_n(x)\psi_n(\xi)E(x,\xi).\]

Interchanging \(x\) and \(\xi\) gives, since \(E(x,\xi)\) is alternating,
\[E(x_n,\xi)=E_n(\xi)\psi_n(x)E(x,\xi).\]
If now \(m\) is any second index and we replace \(\xi\) by \(\xi_m\), we get
\[E(x_n,\xi_m)=E_n(\xi_m)\psi_n(x)E(x,\xi_m)=E_n(\xi_m)\psi_n(x)E_m(x)\psi_m(\xi)E(x,\xi).\]
\NFolio{SC87}{245}If here we interchange the variables \(x\), \(\xi\) and at the same time the indices \(n\), \(m\), then \(E(x,\xi)\) and \(E(x_n,\xi_m)\) merely change sign. The product
\[E_n(\xi_m)\psi_n(x)E_m(x)\psi_m(\xi)\]
therefore remains unchanged. It follows that
\[E_n(\xi_m)E_m(x)=E_m(x_n)E_n(\xi).\]
Thus the quotient
\[\frac{E_m(x_n)}{E_m(x)}=E_{m,n}\]
must be a constant, and one that depends symmetrically on the two indices \(m\), \(n\). We have, then,
\[\EqKey{en-eq-256-VII}E_m(x_n)=E_{m,n}E_m(x) \tag{VII.}\]
\[E_{m,n}=E_{n,m}. \tag{VIII.}\]
Now in the equation for \(E(x_n,\xi_m)\) put \(n=m\) and, after dividing by \(x-\xi\), put \(x=\xi\) as well. Since for \(x=\xi\) we have
\[\frac{E(x,\xi)}{x-\xi}=1,\quad\frac{E(x_n,\xi_n)}{x-\xi}=\frac{x_n-\xi_n}{x-\xi}=\frac{d\xi_n}{d\xi}\]
this gives
\[\frac{d\xi_n}{d\xi}=E_n(\xi_n)E_n(\xi)\psi_n^{2}(\xi)=E_{n,n}(E_n(\xi)\psi_n(\xi))^{2}.\]
Or, if in place of \(\psi_n(\xi)\) we introduce the expression
\[L_n(\xi)=\frac{1}{E_n(\xi)\psi_n(\xi)}\]
we have
\[(L_n(\xi))^{2}=E_{n,n}\frac{d\xi}{d\xi_n}.\]
We see from this that \(L_n(\xi)\) is a linear polynomial in \(\xi\), namely the denominator of the fractional function \(f_n(\xi)\) multiplied by a constant factor which the last formula determines apart from its sign. We can put
\[L_n(\xi)=\sqrt{E_{n,n}\frac{d\xi}{d\xi_n}}. \tag{IX.}\]
If we know the sign of this square root for the primitive indices \(1\), \(2\), \(\ldots\) \(\varrho\), we can give the exact value of \(L_n(\xi)\) in general. But for \(L_1\), \(\ldots\) \(L_{\varrho}\) themselves we get no determination of the sign here.

\NFolio{SC87}{246}We now have
\[\EqKey{en-eq-257-X}E(x_n,\xi)=\frac{E_n(\xi)E(x,\xi)}{E_n(x)L_n(x)}=\frac{E_n(\xi)}{E_n(x)\sqrt{E_{n,n}\frac{dx}{dx_n}}}E(x,\xi) \tag{X.}\]
and more generally
\[E(x_n,\xi_m)=\frac{E_n(\xi)E_m(x)}{E_n(x)E_m(\xi)}\frac{E_{n,m}E(x,\xi)}{\sqrt{E_{n,n}\frac{dx}{dx_n}}\sqrt{E_{m,m}\frac{d\xi}{d\xi_m}}}. \tag{XI.}\]

\Head{\SecKey{2-s6}§ 6.}
If we replace \(x\) by a congruent value \(x_m\), equation \Go{en-eq-257-X}{(X.)} of the preceding section gives
\[E(x_{nm},\xi)=\frac{E_n(\xi)}{E_n(x_m)L_n(x_m)}\cdot E(x_m,\xi)=\frac{E_n(\xi)}{E_n(x_m)L_n(x_m)}\cdot\frac{E_m(\xi)}{E_m(x)L_m(x)}\cdot E(x,\xi).\]
Hence
\[\frac{E_{nm}(\xi)}{E_{nm}(x)L_{nm}(x)}=\frac{E_n(\xi)}{E_n(x_m)L_n(x_m)}\cdot\frac{E_m(\xi)}{E_m(x)L_m(x)}.\]
It follows that the quotient
\[\frac{E_{nm}(\xi)}{E_n(\xi)E_m(\xi)}\]
must be a constant. But we chose the functions \(E_n(\xi)\) to take the value \(1\) for \(\xi=\infty\), so that this constant must likewise have the value \(=1\). Thus
\[E_{nm}(\xi)=E_n(\xi)E_m(\xi). \tag{I.}\]
For the linear functions \(L_n(\xi)\) we then find, by formula \Go{en-eq-256-VII}{(VII.)} of the preceding section,
\[L_{nm}(x)=E_{n,m}L_n(x_m)L_m(x) \tag{II.}\]
so that the signs of \(L_n\) and \(L_m\) determine the sign of \(L_{nm}\).

Since equation \Go{en-eq-256-VII}{(VII.)} determines the constants \(E_{n,m}\), they must satisfy equations like those for the functions \(E_n(\xi)\):
\[E_{nm,p}=E_{n,p}\cdot E_{m,p}. \tag{III.}\]
We see from this that we can express all the functions \(E_n(x)\) as products of powers of the \(\varrho\) primitive ones:
\[E_1(x),\quad E_2(x),\quad\ldots\quad E_{\varrho}(x).\]
\NFolio{SC87}{247}Opposite indices must correspond to reciprocal \(E\)-functions. Thus we must have
\[E_{\varkappa'}(x)E_{\varkappa}(x)=1.\]
--- The same holds for the constants \(E_{n,m}\). We must be able to express them as products of powers of the primitive quantities \(E_{\varkappa,\lambda}\) \((\varkappa,\penalty300 \lambda=1,\penalty300 2,\penalty300 \ldots\varrho)\). There are \(\frac{\varrho(\varrho+1)}{2}\) of these, since \(E_{\varkappa,\lambda}=E_{\lambda,\varkappa}\). In particular
\[E_{\varkappa',\lambda}=E_{\lambda,\varkappa'}=\frac{1}{E_{\varkappa,\lambda}};\quad E_{\varkappa',\lambda'}=E_{\varkappa,\lambda}.\]
We can therefore confine ourselves to these quantities corresponding to the simple indices. In the expression
\[E_{\varkappa}(x)=\prod_{p}\frac{x-f_p(\overset{\varkappa}{A})}{x-f_p(\overset{\varkappa}{B})}\]
we must take for \(p\) a complete system of incongruent indices modulo \(\varkappa\). For this we can take all the combinations that end in neither \(\varkappa\) nor \(\varkappa'\). The index \(0\) is among them, and we may even conjecture that when we restrict \(x\) to the zero region, the factor
\[\frac{x-\overset{\varkappa}{A}}{x-\overset{\varkappa}{B}}\]
corresponding to this index largely determines the value of the product. For \(\overset{\varkappa}{A}\), \(\overset{\varkappa}{B}\) belong to different fundamental circles, whereas \(f_p(\overset{\varkappa}{A})\), \(f_p(\overset{\varkappa}{B})\), as soon as \(p\) differs from \(0\), lie in the same circle \(K_p\), so that the value of the factor comes close to unity.

To get a corresponding expression for \(E_{\varkappa,\lambda}\) we start from equation \Go{en-eq-255-VI}{(VI.)} of the preceding section:
\[\frac{E_{\varkappa}(x)}{E_{\varkappa}(y)}=\prod_{p}\left(\frac{x-f_p(\overset{\varkappa}{A})}{x-f_p(\overset{\varkappa}{B})}\frac{y-f_p(\overset{\varkappa}{B})}{y-f_p(\overset{\varkappa}{A})}\right).\]

Each factor here is a cross-ratio. Thus if \(q\) denotes the index opposite to \(p\), we have
\[\frac{x-f_p(\overset{\varkappa}{A})}{x-f_p(\overset{\varkappa}{B})}\frac{y-f_p(\overset{\varkappa}{B})}{y-f_p(\overset{\varkappa}{A})}=\frac{\overset{\varkappa}{A}-x_q}{\overset{\varkappa}{B}-x_q}\cdot\frac{\overset{\varkappa}{B}-y_q}{\overset{\varkappa}{A}-y_q}.\]
Replacing \(x\) by \(x_{\lambda}\) --- where \(\lambda\) is again to denote one of the indices \(1\), \(2\), \(\ldots\) \(\varrho\) \NFolio{SC87}{248}--- and \(y\) by \(x\) gives
\[\frac{E_{\varkappa}(x_{\lambda})}{E_{\varkappa}(x)}=E_{\varkappa,\lambda}=\prod_{q}\left(\frac{\overset{\varkappa}{A}-x_{q\lambda}}{\overset{\varkappa}{B}-x_{q\lambda}}\cdot\frac{\overset{\varkappa}{B}-x_q}{\overset{\varkappa}{A}-x_q}\right).\]

We can reduce these indices \(q\) with respect to \(\lambda\) just as we reduced the indices \(m\) with respect to \(n\) before. If \(\lambda\) is not \(=\varkappa\), we get all the indices \(q\) by putting \(q=r\lambda^{h}\), taking for \(r\) all combinations that begin with neither \(\varkappa\) nor \(\varkappa'\) and end with neither \(\lambda\) nor \(\lambda'\), and letting \(h\) run through all the integers from \(-\infty\) to \(+\infty\). These combinations \(r\) include \(r=0\).

If, on the other hand, \(\lambda=\varkappa\), then in the case \(r=0\) we can give \(h\) only the one value \(h=0\), since otherwise \(q\) would begin with \(\varkappa\) or \(\varkappa'\). Thus in this case just one term belongs to \(r=0\), and it is
\[\frac{\overset{\varkappa}{A}-x_{\varkappa}}{\overset{\varkappa}{B}-x_{\varkappa}}\cdot\frac{\overset{\varkappa}{B}-x}{\overset{\varkappa}{A}-x}=\overset{\varkappa}{q}.\]
So in the first case \((\varkappa\lessgtr\lambda)\) we get
\[E_{\varkappa,\lambda}=\prod_{r}\prod_{h=-\infty}^{+\infty}\left\{\frac{(\overset{\varkappa}{A}-x_{r\lambda^{h+1}})}{(\overset{\varkappa}{B}-x_{r\lambda^{h+1}})}\cdot\frac{(\overset{\varkappa}{B}-x_{r\lambda^{h}})}{(\overset{\varkappa}{A}-x_{r\lambda^{h}})}\right\}\]
or, on carrying out the multiplication over \(h\),
\[E_{\varkappa,\lambda}=\prod_{r}\left(\frac{\overset{\varkappa}{A}-f_r(\overset{\lambda}{A})}{\overset{\varkappa}{B}-f_r(\overset{\lambda}{A})}\cdot\frac{\overset{\varkappa}{B}-f_r(\overset{\lambda}{B})}{\overset{\varkappa}{A}-f_r(\overset{\lambda}{B})}\right)\]
and in the second, \(\lambda=\varkappa\),
\[E_{\varkappa,\varkappa}=\overset{\varkappa}{q}\prod'_{r}\left(\frac{\overset{\varkappa}{A}-f_r(\overset{\varkappa}{A})}{\overset{\varkappa}{B}-f_r(\overset{\varkappa}{A})}\cdot\frac{\overset{\varkappa}{B}-f_r(\overset{\varkappa}{B})}{\overset{\varkappa}{A}-f_r(\overset{\varkappa}{B})}\right)\]
where in the second case we must exclude the index \(r=0\). If in the first case too we take out the factor corresponding to the index \(0\) and if now, just as we write \(x_m\) for \(f_m(x)\), we also write \(\overset{\varkappa}{A}_r\) for \(f_r(\overset{\varkappa}{A})\), we get the formulas
\[E_{\varkappa}(x)=\frac{x-\overset{\varkappa}{A}}{x-\overset{\varkappa}{B}}\prod_{p}\left(\frac{x-\overset{\varkappa}{A}_p}{x-\overset{\varkappa}{B}_p}\right) \tag{IV.}\]
\NFolio{SC87}{249}\[E_{\varkappa,\lambda}=\frac{\overset{\varkappa}{A}-\overset{\lambda}{A}}{\overset{\varkappa}{A}-\overset{\lambda}{B}}\cdot\frac{\overset{\varkappa}{B}-\overset{\lambda}{B}}{\overset{\varkappa}{B}-\overset{\lambda}{A}}\prod_{r}\left(\frac{\overset{\varkappa}{A}-\overset{\lambda}{A}_r}{\overset{\varkappa}{B}-\overset{\lambda}{A}_r}\cdot\frac{\overset{\varkappa}{B}-\overset{\lambda}{B}_r}{\overset{\varkappa}{A}-\overset{\lambda}{B}_r}\right)\quad(\varkappa\lessgtr\lambda) \tag{V.}\]
\[E_{\varkappa,\varkappa}=\overset{\varkappa}{q}\prod_{s}\left(\frac{\overset{\varkappa}{A}-\overset{\varkappa}{A}_s}{\overset{\varkappa}{B}-\overset{\varkappa}{A}_s}\cdot\frac{\overset{\varkappa}{B}-\overset{\varkappa}{B}_s}{\overset{\varkappa}{A}-\overset{\varkappa}{B}_s}\right) \tag{VI.}\]
where we are to take:

for \(p\) all indices whose last element differs from both \(\varkappa\) and \(\varkappa'\);

for \(r\) all those whose first element differs from both \(\varkappa\) and \(\varkappa'\) and whose last differs from both \(\lambda\) and \(\lambda'\);

for \(s\) all indices whose first and last elements both differ from \(\varkappa\) and \(\varkappa'\).

It suffices to set up the characteristic equations for the primitive transformations. They are
\[E(x_{\varkappa},\xi)=\frac{E_{\varkappa}(\xi)}{E_{\varkappa}(x)\sqrt{E_{\varkappa,\varkappa}\frac{dx}{dx_{\varkappa}}}}E(x,\xi) \tag{VII.}\]
\[E_{\varkappa}(x_{\lambda})=E_{\varkappa,\lambda}E_{\varkappa}(x) \tag{VIII.}\]
\[E_{\varkappa,\lambda}=E_{\lambda,\varkappa}. \tag{IX.}\]
We can see at once from the expression for \(E_{\varkappa,\lambda}\) that the last formula is correct if we apply the theorem on the invariance of cross-ratios that we have used several times already. In just the same way we see that the factors of the product \(E_{\varkappa,\varkappa}\) are equal in pairs, so that we can give an unambiguous representation of both \(E_{\varkappa,\varkappa}\) and
\[\sqrt{\frac{E_{\varkappa,\varkappa}}{\overset{\varkappa}{q}}}\]
as products of cross-ratios. Thus we have expressed all \(\frac{\varrho(\varrho+1)}{2}\) quantities \(E_{\varkappa,\lambda}\) as infinite products whose factors are rational in the coefficients of the \(\varrho\) primitive substitutions \(f_1\), \(f_2\), \(\ldots\) \(f_{\varrho}\), provided we think of these as given by their fixed points \(\overset{\varkappa}{A}\), \(\overset{\varkappa}{B}\) and moduli \(\overset{\varkappa}{q}\). But since all the quantities that occur are independent of a linear transformation, the expressions contain only \(3\varrho-3\) essential constants.

\NFolio{SC87}{250}\Head{\SecKey{2-s7}§ 7.}
If we pass from these infinite products to the sums of the logarithms, these too converge and determine analytic functions that can become infinite and many-valued only through the individual terms of the expressions. We see from this that if we restrict the variables \(x\) and \(\xi\) to the interior of the zero region, the function
\[\log E(x,\xi)=\log(x-\xi)+\sum_{n}\log\frac{(x-\xi_n)(\xi-x_n)}{(x-x_n)(\xi-\xi_n)}\]
can become infinite and many-valued only through the initial term. For if we take any one of the remaining terms, it is the logarithm of a quadratic function of \(x\) that vanishes for \(x=\xi_n\) and \(\xi_{n'}\) and becomes infinite for \(x=\overset{n}{A}\) and \(\overset{n}{B}\). If \(p\) is the period of the index \(n\), so that \(n=cpc'\), then \(\overset{n}{A}\) and \(\xi_n\) both lie in the circle \(K_{cp}\), hence also in the same fundamental circle. The same holds for \(\overset{n}{B}=\overset{n'}{A}\) and \(\xi_{n'}\). Thus we are to regard
\[\log\frac{x-\xi_n}{x-\overset{n}{A}}\text{ and }\log\frac{x-\xi_{n'}}{x-\overset{n}{B}}\]
as single-valued functions in the zero domain. --- Accordingly, if we go around any one of the \(2\varrho\) fundamental circles, \(\log E(x,\xi)\) remains unchanged. On the other hand, the function changes by \(2\pi i\) along a path enclosing the point \(\xi\).

In the function
\[\log E_{\lambda}(x)=\log\left(\frac{x-\overset{\lambda}{A}}{x-\overset{\lambda}{B}}\right)+\sum_{r}\log\left(\frac{x-\overset{\lambda}{A}_r}{x-\overset{\lambda}{B}_r}\right)\]
too, only the first term is many-valued if we restrict \(x\) to the zero region. For the points \(\overset{\lambda}{A}_r\), \(\overset{\lambda}{B}_r\) (with the expansions in indices \((r\lambda\lambda\ldots)\), \((r\lambda'\lambda'\ldots)\)) lie in the same circle \(K_r\). But \(\overset{\lambda}{A}\) lies in the circle \(K_{\lambda}\), \(\overset{\lambda}{B}\) in the circle \(K_{\lambda'}\). Consequently \(\log E_{\lambda}(x)\) changes by \(2\pi i\) along a path that goes in the positive sense around the circle \(K_{\lambda}\) but not \(K_{\lambda'}\), by \(-2\pi i\) if it goes in the positive sense around \(K_{\lambda'}\) and not \(K_{\lambda}\), and \(\log E_{\lambda}\) remains unchanged if the path encloses both circles or neither. --- One consequence is that these \(\varrho\) functions can satisfy no equation of the form
\[\sum_{\lambda=1}^{\varrho}c_{\lambda}\log E_{\lambda}(x)=c\]
\NFolio{SC87}{251}where the \(c\) are constants. For the expression on the left changes by \(2c_{\lambda}\pi i\) as we go around the circle \(K_{\lambda}\). These \(\varrho\) functions are therefore linearly independent.

Further, since \(E_{\lambda}(x)\) changes only by a constant factor each time we replace \(x\) by a congruent value, the logarithmic derivative of \(E_{\lambda}(x)\) is a single-valued function \(\Phi'(x)\) satisfying the condition
\[\Phi'(x_{m})dx_{m} = \Phi'(x)dx.\]
The same holds, to be sure, not for \(\log E(x, \xi)\) but for
\[\log\frac{E(x, \xi)E(y, \eta)}{E(x, \eta)E(y, \xi)}\]
for we have
\[(x_{m}, y; \xi, \eta) = (x, y; \xi, \eta)\frac{E_{m}(\xi)}{E_{m}(\eta)}.\]

We will call a function that shares these properties with \(\log(x, y; \xi, \eta)\) and the \(\varrho\) expressions \(\log E_{\lambda}(x)\) an integral function and in general denote it by \(J(x)\). Such a function can be single-valued or many-valued. Its derivative, however, must always (apart from the essentially singular points, a qualification we will omit from now on) have the character of a single-valued rational function and satisfy the equation
\[J'(x_{m})dx_{m} = J'(x)dx.\]
Among these integral functions there may be some that are themselves single-valued and remain unchanged under the substitutions \(f_{m}\). We will call these invariant and denote them by \(\Phi(x)\). Given two integral functions, the quotient of their derivatives is a function \(\Phi(x)\).

We can form further integral functions and invariant functions from \(\log(x, y; \xi, \eta)\) as follows. Let \(a\) be any nonsingular value congruent to neither \(\xi\) nor \(\eta\). We then put \(x = a+t\) or \(\frac{1}{t}\) according as \(a\) is finite or infinite.

In either case we can then expand the logarithmic function in a series of positive integral powers of \(t\). Let us denote the coefficients as follows:
\[F = \log(x, y; \xi, \eta) = F_{0}-F_{1}\frac{t}{1}-F_{2}\frac{t^{2}}{2}-F_{3}\frac{t^{3}}{3}- \text{ etc.}\]
\NFolio{SC87}{252}Of course \(F_{0}\) \(= \log(a, y; \xi, \eta)\), hence
\[F-F_{0} = \log(x, a; \xi, \eta).\]

For a finite value of \(a\) and \(x = a+t\) this is
\[F-F_{0} = \sum_{m}\log\frac{1-\frac{t}{\xi_{m}-a}}{1-\frac{t}{\eta_{m}-a}}.\]
For \(a = \infty\), \(x = \frac{1}{t}\), on the other hand, we have
\[F-F_{0} = \sum\log\left(\frac{1-t\xi_{m}}{1-t\eta_{m}}\right).\]
It follows in the first case that
\[F_{\lambda} = \sum_{m}\left(\frac{1}{(\xi_{m}-a)^{\lambda}}-\frac{1}{(\eta_{m}-a)^{\lambda}}\right)\quad (\lambda > 0)\]
in the second that
\[F_{\lambda} = \sum_{m}(\xi_{m}^{\lambda}-\eta_{m}^{\lambda}).\]

If we regard these functions as depending on \(\xi\),
\[F_{\lambda} = \overset{(\lambda)}{J}(\xi)\quad (\lambda > 0)\]
each becomes \(\infty\) only for \(\xi = a\) and the congruent values. More precisely, if we again introduce \(\xi = a+t\) or \(\frac{1}{t}\) according as \(a\) is finite or infinite, \(\overset{(\lambda)}{J}(\xi)\) becomes infinite at \(\xi = a\) like \(t^{-\lambda}\). For \(\xi = \eta\) each of the expressions becomes 0.

If we replace \(\xi\) by \(\xi_{n}\), \(\eta\) by \(\xi\), we get
\[F-F_{0} = \log(x, a; \xi_{n}, \xi) = \log\frac{E_{n}(x)}{E_{n}(a)}.\]
If we expand this expression, which is independent of \(\xi\), likewise in powers of \(x-a\) or \(\frac{1}{x}\),
\[\log\frac{E_{n}(x)}{E_{n}(a)} = -\overset{1}{F}_{n}\frac{t}{1}-\overset{2}{F}_{n}\frac{t^{2}}{2}-\text{etc.}\]
comparison of the two series gives
\[\overset{\lambda}{J}(\xi_{n})-\overset{\lambda}{J}(\xi) = \overset{\lambda}{F}_{n}\]
where \(\overset{\lambda}{F}_{n}\) is a quantity that depends on \(a\) but is independent of \(\xi\).

Thus all these expressions are themselves integral functions, but ones that are themselves single-valued and have the character of rational functions.

\NFolio{SC87}{253}We now distinguish three kinds of integral functions:

1) Those formed by linear combination of the \(\varrho\) expressions \(\log E_{\lambda}(x)\).

2) Those composed of expressions of the form
\[\sum_{m}\left(\frac{1}{(x_{m}-a)^{\lambda}}-\frac{1}{(c_{m}-a)^{\lambda}}\right) \text{ or } \sum_{m}(x_{m}^{\lambda}-c_{m}^{\lambda})\]

3) Those formed solely from functions
\[c\log(x, y; \xi, \eta).\]
The first never become \(\infty\) but are always many-valued. The integral functions of the second kind are single-valued and everywhere rational. The integrals of the third kind are many-valued, logarithmic in nature at the singular points, but if we take the parameters \(\xi\), \(\eta\) in the interior of the zero region, they do not change as \(x\) goes around any one of the boundary circles.

We see from the formulas for the integrals of the second kind that we can form an expression \(J_{2}(x)\) of this kind which behaves in the zero domain like a prescribed rational function. Its general form is
\[\text{Const.}+\sum_{m}(R(x_{m})-R(c_{m}))\]
where \(c\) denotes a constant, but one to which a nonsingular point must correspond.

Suppose we have a list of more than \(\varrho\) functions of the second kind. Since each of them changes only by an additive constant under a transformation of \(x\), we can form a linear combination of them that remains unchanged under the \(\varrho\) primitive transformations and hence under all transformations. It follows that there exists a function \(\Phi(x)\) that becomes infinite to the first order only at \(\varrho+1\) given points and the congruent points, and also one that becomes infinite at only one point of the zero domain and there to an order no higher than \((\varrho+1)\).

If we now consider any integral function, we can obviously reduce it, by separating off a combination of expressions of the kind indicated, so that it becomes infinite at no finite point of the zero region. Further, by separating off an integral of the first kind we can arrange that its value does not change as we go around the circles \(K_{\alpha}\) (\(\alpha = 1, 2, \ldots \varrho\)). It must then also be \NFolio{SC87}{254}single-valued on the conjugate circles. It follows in turn that it must be single-valued throughout the zero region and hence can have no logarithmic singularity at the point at infinity. Accordingly we can remove any singularity at this point too. We need now prove only the following theorem:

There is no single-valued integral function that is everywhere finite except a constant.

It is then clear that the expressions we have set up comprise all the integral functions that exist.

\Head{\SecKey{2-s8}§ 8.}
Let \(f(x)\) be a rational or transcendental function that everywhere in the interior and on the boundary of the zero domain has the character of a single-valued entire function, except possibly at the point at infinity, but even there behaves at least like a rational function.

The function
\[g(x) = \int^{x}f(x)dx\]
that arises from \(f(x)\) by integration will in general be many-valued. Let us denote by \(2\omega_{\alpha}\) the amount by which \(g(x)\) changes when \(x\) goes around the circle \(K_{\alpha}\) in the positive sense (\(\alpha = 1\ldots\varrho\), \(1'\ldots\varrho'\)). If we now imagine a circle drawn that encloses all these \(2\varrho\) curves, the sum of the periods \(2\omega_{\alpha}\) is, as we know, equal to the change in \(g(x)\) when \(x\) goes around this one circle, again in the positive sense.

If we now put \(x = \frac{1}{t}\) and denote the coefficient of \(t^{-1}\) in the expansion of \(f(x)\frac{dx}{dt}\) in ascending powers of \(t\) by
\[\left[f(x)\frac{dx}{dt}\right]_{t^{-1}}\]
the value of this last integral is obviously given by the formula
\[-2\pi i\left[f(x)\frac{dx}{dt}\right]_{t^{-1}}\]
hence
\[2\pi i\left[f(x)\frac{dx}{dt}\right]_{t^{-1}} = -\sum_{\alpha=1}^{\varrho}(2\omega_{\alpha}+2\omega_{\alpha'}).\]

When the point \(x\) goes around the circle \(K_{\alpha}\) in the positive sense, \NFolio{SC87}{255}\(x_{\alpha'} = f_{\alpha'}(x)\) moves in the negative sense on the circle \(K_{\alpha'}\). We can therefore replace the sum \(2\omega_{\alpha}+2\omega_{\alpha'}\) by a single integral taken in the positive sense around the circle \(K_{\alpha}\):
\[2\omega_{\alpha}+2\omega_{\alpha'} = \int\limits_{\alpha}^{-}\left(f(x)-f(x_{\alpha'})\frac{dx_{\alpha'}}{dx}\right)dx.\]
This gives the formula
\[2\pi i\left[f(x)\frac{dx}{dt}\right]_{t^{-1}} = \sum_{\alpha=1}^{\varrho}\int\limits_{\alpha}^{-}\left(f(x_{\alpha'})\frac{dx_{\alpha'}}{dx}-f(x)\right)dx.\]

Let us now also consider the case where \(f(x)\) becomes infinite like a rational function at isolated points in the interior of the domain, but not on the boundary. We can then give a rational function \(R(x)\) that becomes infinite only in the interior of the zero region and at the finite points in exactly the same way as \(f(x)\). The above formula then holds for the difference \(f(x)-R(x)\). But since the singular points of \(R(x)\) all lie outside the circles \(K_{\alpha}\), adding \(R(x)\) has no effect on the values of the integrals \(2\omega_{\alpha}\). Thus
\[2\pi i\left[(f(x)-R(x))\frac{dx}{dt}\right]_{t^{-1}} = \sum_{\alpha=1}^{\varrho}\int\limits_{\alpha}^{-}\left(f(x_{\alpha'})\frac{dx_{\alpha'}}{dx}-f(x)\right)dx.\]
This holds for every function \(f(x)\) that has the character of a single-valued rational function in the zero domain and does not become infinite on the boundary curves.

We exclude the case of singular points on the boundary itself for the following reason. Apart from the variables we have introduced, the functions we are considering depend only on the coefficients of the primitive substitutions. We can therefore vary the zero region by replacing any circle \(K_{\alpha}\) by an infinitely near one \(L_{\alpha}\) and at the same time \(K_{\alpha'}\) by the circle \(L_{\alpha'}\) that we get from \(L_{\alpha}\) by the same transformation \(f_{\alpha'}\) that takes \(K_{\alpha}\) into \(K_{\alpha'}\).

To prove the theorem stated in the preceding section, let us now suppose that \(J(x)\) is an integral function that is single-valued and has no singular points in the zero domain. It follows that the \(\varrho\) integrals
\[\int\limits_{\alpha}^{-}J'(x)dx\quad (\alpha = 1, 2, \ldots \varrho)\]
have the value 0. For \(f(x)\) let us take the product \NFolio{SC87}{256}\[f(x) = -J'(x)\frac{\partial\log(x, y; \xi, \eta)}{\partial\xi}\]
where \(\xi\) is to denote a point in the interior of the zero region. The last factor is an integral function of the second kind that becomes infinite in the interior of the zero region only at the point \(x = \xi\), and there like \(-\frac{1}{x-\xi}\). Thus in this case
\[R(x) = \frac{J'(\xi)}{x-\xi}\]
and hence
\[\left[-\frac{dJ(x)}{dt}\frac{\partial\log(x, y; \xi, \eta)}{\partial\xi}-\frac{J'(\xi)}{x-\xi}\frac{dx}{dt}\right]_{t^{-1}} = 0.\]
But since we have assumed \(J(x)\) regular at the point at infinity as well, it follows that \(J'(\xi) = 0\) and hence that \(J(\xi)\) must be a constant.

We can now draw the following conclusion from the preceding section:

All single-valued functions that everywhere have the character of rational functions and under the substitutions \(x_{m}\) either remain unchanged or change only by additive constants can be represented as everywhere convergent sums of rational functions.

Further, we can form all integral functions from rational functions and logarithms of rational functions of \(x\).

Let \(F(x)\) now be a function that everywhere has the character of a single-valued rational function and under the substitution \(x_{m}\) either remains unchanged or changes only by constant factors. The logarithm of such a function is obviously an integral function and, being purely logarithmic in character, can be formed by adding functions of the first and third kinds:
\[\log(F(x)) = C+\sum c\log(x, y; \xi, \eta)+\sum_{\alpha=1}^{\varrho}c_{\alpha}\log E_{\alpha}(x).\]
Now we can decompose \((x, y; \xi, \eta)\) into a quotient of two \(E\)-functions, so we can also give this equation the following form:
\[\log F(x) = C+\sum\overset{\nu}{c}\log E(x, \overset{\nu}{\xi})+\sum c_{\alpha}\log E_{\alpha}(x)\]
where
\[\sum\overset{\nu}{c} = 0\]
and we may assume all the quantities \(\overset{\nu}{\xi}\) incongruent in pairs.

\NFolio{SC87}{257}Here the coefficients \(\overset{\nu}{c}\) and \(c_{\alpha}\) must all be integers. For \(\overset{\nu}{c}\log E(x, \overset{\nu}{\xi})\) changes by \(2\pi i\overset{\nu}{c}\) as we go around the point \(\overset{\nu}{\xi}\), \(c_{\alpha}\log E_{\alpha}(x)\) by \(2\pi ic_{\alpha}\) as we go around the circle \(K_{\alpha}\). These numbers must be multiples of \(2\pi i\) since \(F(x)\) is single-valued.

The general expression for \(F(x)\) is therefore as follows:
\[F(x) = C\prod\{E(x, \overset{\nu}{\xi})\}^{m_{\nu}}\prod(E_{\alpha}^{n_{\alpha}}(x))\]
where the \(m\) and \(n\) are all integers and the sum of the numbers \(m\) is 0.

By taking each quantity \(\overset{\nu}{\xi}\) as many times as the number \(\pm m_{\nu}\) indicates we can also write this expression in the form
\[F(x) = CE_{m}(x)\frac{E(x, \overset{1}{\xi})\ldots E(x, \overset{\nu}{\xi})}{E(x, \overset{1}{\eta})\ldots E(x, \overset{\nu}{\eta})}\]
where \(E_{m}(x)\) denotes the function belonging to some index \(m\). Then \(\overset{1}{\xi}\ldots\overset{\nu}{\xi}\), \(\overset{1}{\eta}\ldots\overset{\nu}{\eta}\) are the complete systems of incongruent values for which \(F(x)\) is zero and infinite\Fn{This equation, together with the characteristic equations for \(E(x, \xi)\), contains \emph{Abel}'s theorem for the integral functions of the first kind.}. Thus the number of groups of points where such a function becomes 0 must equal the number where it becomes infinite. If \(F(x)\) has at least one zero \(\xi\), we can eliminate the factor \(E_{m}(x)\) by replacing \(\xi\) by a congruent value.

If we now recall that we can also replace the quotient
\[\frac{E(x, \xi)}{E(x, \eta)}\]
by \((x, y; \xi, \eta)\) and that this expression, like \(E_{m}(x)\), is a product of linear factors, we have the following result:

Every invariant function \(\Phi(x)\), and likewise every function that has the character of a single-valued rational function and changes only by constant factors under the substitutions, can be represented as an everywhere convergent product of linear factors.

Let us now consider a function \(G(x)\) of single-valued rational character with the following property. When we replace \(x\) by \(x_{m}\), \(G(x)\) changes by a factor
\[\frac{C_{m}}{E_{m}(x)}\]
\NFolio{SC87}{258}where \(C_{m}\) is constant. We will come to functions of this kind in the last section. If \(G(x) = 0\) or \(= \infty\) for one value of \(x\), the same must hold for the whole group of corresponding points, since \(E_{m}(x)\) never becomes 0 or \(\infty\). We will presently assume that \(G(x)\) never becomes \(\infty\), since we can always bring this about by multiplying by factors of the form
\[\frac{E(x, \xi)}{E(x, \eta)}.\]
We may also assume that no zero lies on the boundary.

If we apply the integral theorem to the logarithmic derivative of such a function, then, since
\[d\log G(x_{m}) = d\log G(x)-d\log E_{m}(x)\]
we get
\[2\pi i\left[\frac{d\log G(x)}{dt}-R(x)\frac{dx}{dt}\right]_{t^{-1}} = \sum_{\alpha=1}^{\varrho}\int\limits_{\alpha}^{-}d\log E_{\alpha}(x)\]
and so, since
\[\int\limits_{\alpha}^{-}d\log E_{\alpha}(x) = 2\pi i\]
we have
\[\left[\frac{d\log G(x)}{dt}-R(x)\frac{dx}{dt}\right]_{t^{-1}} = \varrho.\]
This equation obviously says just that the number of points in the interior of the zero region for which \(G(x) = 0\) is \(\varrho\), provided we count the point at infinity, as of course we do.

Clearly nothing would change if we took \(G(x)\) to be many-valued, but such that on a closed path \(G(x)\) gains only constant factors. Incidentally we can reduce this case to the preceding one by multiplying by a factor whose logarithm is an integral of the first kind. The one thing we must require is that \(G(x)\) itself be everywhere of rational character. In the last section we will give a function of this kind that is the square root of a single-valued one.

If we divide \(G(x)\) by the function \(E(x, \xi)\), which satisfies the condition
\[E(x_{m}, \xi) = \frac{E_{m}(\xi)}{E_{m}(x)\sqrt{\frac{dx}{dx_{m}}E_{m,m}}}E(x, \xi)\]
we find:

\NFolio{SC87}{259}If a function \(H(x)\) satisfies equations of the form
\[H(x_{m}) = c_{m}\sqrt{\frac{dx}{dx_{m}}}H(x)\]
the number of groups of points at which it vanishes must exceed by \(\varrho-1\) the number at which it becomes infinite. In addition it must become 0 to the first order for \(x = \infty\). One can go on to consider products of functions of the two kinds and so derive theorems whose connection with known theorems is obvious.

\Head{\SecKey{2-s9}§ 9.}
Perhaps the simplest way to see that any two invariant functions \(p = \Phi(x)\), \(q = \Phi_{1}(x)\) are connected by an algebraic equation \(G(p, q) = 0\) is the following. Let \(n\) be the number of incongruent points at which \(p\) and \(q\) become infinite and \(m\) the highest order. If we form the \(\frac{(r+1)(r+2)}{2}-1\) products \(p^{\alpha}q^{\beta}\) for which the sum of the exponents is subject to the condition \(\alpha+\beta\leqq r\), these are invariant functions, all of which become infinite only at the same points and at none of them to an order higher than \(rm\). We must be able to express all of them linearly in terms of \(rm\cdot n\) integral functions of the second kind. Thus if we assume
\[\frac{(r+1)(r+2)}{2}-1 > rmn, \text{ i.e. } r+3 > mn\]
there must be a linear equation with constant coefficients among them. There must therefore also be an irreducible equation connecting the two functions.

I should like to go a little more closely into the relation between these algebraic equations and the class of functions \(\Phi(x)\), making use here of the ideas and theorems on which \emph{Weierstrass}'s theory of \emph{Abel}ian functions rests.

Let \(G(p, q)\) be an irreducible polynomial in \(p\) and \(q\). Then \(G(p, q) = 0\) defines an algebraic configuration, the totality of systems of values \((p, q)\) that satisfy this equation.

If we put \(p = \frac{1}{r}\) and multiply \(G(p, q)\) by a certain power of \(r\), it becomes an irreducible polynomial in \(r\) and \(q\). If \(r = 0\), \(q = c\) is a system of values for which this polynomial vanishes, \NFolio{SC87}{260}we count the pair of values \(p = \infty\), \(q = c\) as belonging to the configuration \((p, q)\) as well. In the same way \(q\) can have an infinite value.

If \(p = a\), \(q = b\) is now one of the pairs of values belonging to the configuration, we can give a pair of functions \(p = \varphi(t)\), \(q = \psi(t)\) in the form of series in ascending integral powers of \(t\). The series converge in a certain region, and the pair has the following properties:

1) The two series satisfy the equation \(G(p, q) = 0\) identically and reduce for \(t = 0\) to the given values \(a\), \(b\).

2) Inverting the two equations \(p = \varphi(t)\), \(q = \psi(t)\), or solving them for \(t\), gives only one value of this quantity.

For the last condition to hold it is obviously necessary and sufficient that we can find two integers \(m\), \(n\) such that \((p-a)^{m}(q-b)^{n}\) vanishes to the first order for \(t = 0\). If \(a = \infty\), then \(\frac{1}{p}\) takes the place of \(p-a\). We can therefore also express the last condition by saying that there must be rational functions of \(p\), \(q\) that vanish to the first order for \(t = 0\).

Mr. \emph{Weierstrass} calls such a pair of functions an element of the configuration. If we restrict \(t\) to a small region surrounding the origin, the corresponding pairs of values \((p, q)\) form the neighborhood of the place \((a, b)\) of the configuration. To each value of \(t\) in the neighborhood of the origin corresponds a definite place \((p, q)\) of the configuration in the neighborhood of \((a, b)\), and conversely.

The quantity \(t\) in terms of which we have represented \(p\) and \(q\) near \((a, b)\) is not completely determined. We can replace it by any other quantity \(\tau\) connected with \(t\) by an equation
\[\tau = \alpha t+\beta t^{2}+\gamma t^{3}+\text{etc.}\]
where \(\alpha\) differs from 0. We say that the resulting pair of functions \(\overline{\varphi}(\tau)\), \(\overline{\psi}(\tau)\) represents the same element. Hence we can always choose a rational function of \(p\), \(q\) for \(t\). But it can happen that different elements belong to one pair of values \((a, b)\). We must then count \((a, b)\) as a point of the configuration as many times as there are distinct elements that reduce to \((a, b)\) for \(t = 0\).

Now that we have assigned an element to each point, it is possible \NFolio{SC87}{261}to move continuously in the configuration. Start from \((a, b)\) and go to another point \((a_{1}, b_{1})\) in the neighborhood of \((a, b)\), that is, in the region of convergence of the element. Now \((a_{1}, b_{1})\) itself has a neighborhood and lies in the neighborhood of other places. So we can go on to ever new points \((a_{2}, b_{2})\), \((a_{3}, b_{3})\) etc., and in fact we can prove that a finite number of such steps will take us to any point of the configuration.

Since a definite element is assigned to each point \((a, b)\), a rational function \(R(p, q)\) takes a definite value at each point, and if it becomes 0 or \(\infty\), it does so to a definite order.

But now we can also consider more general functions of \(p\), \(q\). To begin with, we can think of such a function \(F(p, q)\) as defined near a point \((a, b)\) by a series \(\mathfrak{P}(t)\). Suppose that from here we can continue \(F(p, q)\) along any path to any other point of the configuration, and in such a way that near every place we reach we can represent \(F(p, q)\) by a series in ascending integral powers of the corresponding \(t\). We then say, even if the function is many-valued, that it everywhere has the character of a rational function. This is the case with integrals of the second kind. If the power series expansions of \(F\) never contain negative powers, so that \(F\) never becomes \(\infty\), we say that \(F\) has the character of an entire function of \((p, q)\). This is the property of the integrals of the first kind. The following theorem holds. A single-valued function of \((p, q)\) that everywhere has the character of a rational function is necessarily rational.

Besides these general theorems of \emph{Weierstrass}'s theory we will also appeal in what follows to one particular theorem from the theory of integrals.

If the equation \(G(p, q) = 0\) is of rank --- in \emph{Riemann}'s terminology, of genus --- 0, there is a rational function \(z\) of \(p\) and \(q\) that vanishes to the first order at an arbitrarily chosen point \((p_{0}, q_{0})\), becomes infinite in the same way at a second point \((p_{1}, q_{1})\), which we can also choose arbitrarily, and at every other place has a finite value different from 0.

If the equation is of higher rank there is, to be sure, no rational \NFolio{SC87}{262}function of this description, but there is a transcendental one whose logarithm is an integral of the third kind. It is not single-valued, but it everywhere has the character of a rational function and changes only by constant factors along closed paths.

Let us now return to our investigation. Since \(p\) and \(q\) are invariant functions of the class, every rational function of \(p\), \(q\) is likewise a function \(\Phi(x)\) of the class. Further, every function
\[J(p, q) = \int R(p, q)dp\]
that arises by integrating a rational function is an integral function \(J(x)\) in our sense. In general, every function of \(p\), \(q\) that everywhere has the character of a rational function must, when regarded as depending on \(x\), have the same property at all points of the plane except the essentially singular points. This must therefore hold too for the quantity \(z\) just mentioned. By multiplying \(z\) by a factor whose logarithm is an integral function of the first kind, we can turn \(z\) into a single-valued function. Then \(z\) must be one of the functions we considered in the preceding section and denoted by \(F(x)\). But it follows that among incongruent values of \(x\) just as many must make \(z\) zero as make it infinite, if we count each value as many times as its order indicates.

Let us now imagine the functions \(p = \Phi(x)\), \(q = \Phi_{1}(x)\) chosen as follows:

Let \(p\) become infinite to the first order at a point \(x = \xi\) of the zero region and also to any order at as many other points as we please. Let \(q\) take a finite value \(c\) for \(x = \xi\) but become infinite at all the other points where \(p\) becomes infinite. Then only one point of the zero region corresponds to the pair of values \(p = \infty\), \(q = c\), and near this point we can represent \(p\) and \(q\) by power series of the following form:
\[\begin{aligned} p &= \frac{\alpha}{x-\xi}+\alpha_{0}+\alpha_{1}(x-\xi)+\text{etc.} \\ q &= c+c_{1}(x-\xi)+c_{2}(x-\xi)^{2}+\text{etc.} \end{aligned}\]

The form of these equations shows that they represent an element of the configuration, so that we can put \(x-\xi\) for \(t\) here.

If now, in forming the quantity \(z\), we take for \(p_{1}\), \(q_{1}\) this \NFolio{SC87}{263}pair of values \(p_{1} = \infty\), \(q_{1} = c\) and for \((p_{0}, q_{0})\) any other point of the configuration, then \(z\) becomes infinite only at this one place of the zero domain, and there to the first order. Consequently \(z\) must vanish at one and only one point \(\eta\) of the zero region, and again to the first order. We must therefore have at this point
\[z = z_{1}(x-\eta)+z_{2}(x-\eta)^{2}+\text{etc.}\]
where \(z_{1}\) is not 0. That is:

To each place \((p_{0}, q_{0})\) of the configuration corresponds one and only one point of the zero region, and a function \(t\) of \(p\) and \(q\) that becomes 0 to the first order at this place also becomes 0 to the first order at the corresponding point of the zero region when regarded as depending on \(x\).

\(\eta\) may also be the point \(\infty\). Then \(\frac{1}{x}\) takes the place of \(x-\eta\).

If we think of \(p\), \(q\) as chosen in this way, infinitely many values of \(x\) belong to a point \((p_{0}, q_{0})\) of the configuration, but all these values are congruent to one another. If \(x_{0}\) is one of them, we can expand \(p\) and \(q\) in powers of \(x-x_{0}\) (or of \(\frac{1}{x}\) if \(x_{0} = \infty\)). In \emph{Weierstrass}'s sense these series then represent the element of the configuration belonging to the place \((p_{0}, q_{0})\). Thus we can say that the functions \(p = \Phi(x)\), \(q = \Phi_{1}(x)\) represent the configuration \((p, q)\) without exception.

If \(r = \Phi_{2}(x)\) is any third invariant function, we can regard it as depending on \(p\), \(q\). To a point \((p, q)\) belong infinitely many values \(x\), but since these are all congruent, only one value of \(r\). Thus \(r\) is a single-valued function of \((p, q)\). Further, if \(x_{0}\) is one of the values of \(x\) belonging to \((p_{0}, q_{0})\), we can expand \(r\) in integral powers of \(x-x_{0}\), but we can also expand \(x-x_{0}\) in integral powers of the quantity \(t\) belonging to \((p_{0}, q_{0})\). Consequently \(r\) everywhere has the character of a rational function of \(p\), \(q\). Hence \(\Phi_{2}(x)\) is a rational function of \(p\), \(q\).

Further, if we take any integral function \(J(x)\), the quotient
\[\frac{J'(x)}{\Phi'(x)} = \frac{dJ(x)}{dp}\]
is an invariant function of \(x\) and so a rational function of \(p\), \(q\). Hence \NFolio{SC87}{264}\[J(x) = \int R(p, q)dp.\]
In particular, to every integral function that never becomes \(\infty\) there must correspond an integral of the first kind. Now there are exactly \(\varrho\) linearly independent integral functions \(J(x)\) of the first kind, so the equation connecting \(p\) and \(q\) must be of rank \(\varrho\).

If an algebraic configuration defined by an equation \(G(p, q) = 0\) of rank \(\varrho\) is to be represented, in the sense indicated here, by functions \(p = \Phi(x)\), \(q = \Phi_{1}(x)\) of a third variable \(x\), it is not absolutely necessary that \(\Phi\) and \(\Phi_{1}\) be single-valued functions of \(x\). The fundamental conditions are these:

First, \(x\), regarded as a function of \(p\) and \(q\), must everywhere have the character of a rational function.

Second, if \((p_{0}, q_{0})\) is any point of the configuration and \(x_{0}\) one of the corresponding values of \(x\), then \(x-x_{0}\) (or \(\frac{1}{x}\) if \(x_{0} = \infty\)) must become infinitely small to the first order in the neighborhood of \((p_{0}, q_{0})\).

If these two conditions hold, we can represent every element of the configuration by expansions of \(p\) and \(q\) in powers of \(x-x_{0}\) or \(\frac{1}{x}\), and conversely every such expansion represents an element.

If \(\varrho > 1\), we can easily define functions \(x\) satisfying these two conditions as quotients of integrals of homogeneous linear differential equations of the second order whose coefficients are rational functions of \(p\) and \(q\). We can choose one coefficient arbitrarily, since only the quotient of the integrals matters. The other is then determined up to \(3\varrho-3\) constants, which we can likewise choose arbitrarily. For \(\varrho = 2\) and 3 I gave these differential equations in the paper on the mapping problem cited at the beginning (pp. 348--351). For linear differential equations of the second order other than those belonging to this special class the two fundamental conditions certainly do not hold.

Suppose we now add as a third condition that \(p\), \(q\) are to be single-valued functions of \(x\), so that \(x\) must not take the same value at two different points of the configuration. This fixes the \(3\varrho-3\) constants of the differential equation, though not uniquely, \NFolio{SC87}{265}as we see already from the case \(\varrho = 1\). There are functions \(\Phi(x)\) of quite different character satisfying the three conditions. Those we have treated here are only one particularly simple kind.

Since the coefficients of the equations \(G(p, q) = 0\) are themselves quantities that we can represent in a definite analytic form, one might consider the problem of representation solved for these equations. Admittedly the solution is not as satisfactory as that of equations of rank one by elliptic functions.

For equations of rank 1, just as for those of rank 0, the following theorem holds. If we take the totality of all rational functions of \(p\), \(q\) and all those that everywhere have the character of rational functions, there is among them one, \(x\), of which all the others are single-valued functions, and the most general quantity satisfying this condition is a linear fractional function \(f(x)\).

In the case we have been investigating, \(x\) has no such property. We do indeed represent integrals of the second kind as single-valued functions of \(x\). The integrals of the first kind, on the other hand, are many-valued, and we represent them only as logarithms of single-valued functions\Fn{The papers of Messrs. \emph{Poincaré} and \emph{Klein} on this subject are well known. Before I finished this investigation I received a paper by Mr. \emph{H. Weber:} Ein Beitrag zu Herrn \emph{Poincaré}s Theorie der \emph{Fuchs}schen Functionen. Nachrichten der Königlichen Gesellschaft der Wissenschaften zu Göttingen, 1886, No. 10, pp. 359--370, whose contents overlap in part with those of the present investigation. In particular the product expressions are introduced there too, but under different assumptions.}.

\Head{\SecKey{2-s10}§ 10.}
We now have to determine by means of differential equations how the function \(E(x, \xi)\) depends on \(p\) and \(q\). In place of \(\Phi(x)\) and \(\Phi_{1}(x)\) let us use the notation \(p(x)\) and \(q(x)\) here and write, for short,
\[p(x) = p,\quad q(x) = q;\quad p(\xi) = p_{0},\quad q(\xi) = q_{0}\]
--- If we differentiate the equation
\[\log\frac{E(x, \xi)E(y, \eta)}{E(x, \eta)E(y, \xi)} = \sum_{m}\log\frac{(\xi-x_{m})(\eta-y_{m})}{(\eta-x_{m})(\xi-y_{m})}\]
with respect to \(\xi\) and denote the derivative \NFolio{SC87}{266}\[\frac{\partial}{\partial\xi}\log E(x, \xi) \text{ by } L_{2}(x, \xi), \tag{I.}\]
we find
\[L_{2}(x, \xi)-L_{2}(y, \xi) = \sum_{m}\left(\frac{1}{\xi-x_{m}}-\frac{1}{\xi-y_{m}}\right).\]
If we separate out the term corresponding to the index \(m = 0\), we can let \(y\) coincide with \(\xi\) in the remainder. Now since, by \Go{en-2-s5}{§ 5}, equation \Go{en-eq-249-V}{(V.)},
\[L_{2}(y, \xi)+\frac{1}{y-\xi} = 0 \text{ when } y = \xi\]
we find
\[\EqKey{en-eq-348-II}L_{2}(x, \xi) = \frac{1}{\xi-x}+\sum'_{m}\left(\frac{1}{\xi-x_{m}}-\frac{1}{\xi-\xi_{m}}\right) \tag{II.}\]
where the sum extends over all indices \(m\) other than 0. Now the characteristic equations for \(E(x, \xi)\) (\Go{en-2-s5}{§ 5}, equation \Go{en-eq-257-X}{(X.)}) give
\[L_{2}(x_{n}, \xi) = L_{2}(x, \xi)+\frac{\partial}{\partial\xi}\log E_{n}(\xi).\]
As a function of \(x\), then, \(L_{2}(x, \xi)\) is an integral function of the second kind, and one that becomes infinite at \(x = \xi\) like \(\frac{-1}{x-\xi}\) and elsewhere only at the congruent values.

If we take the mixed derivative of \(\log E(x, \xi)\) with respect to \(x\) and \(\xi\) and divide it by \(p'(x)\) and \(p'(\xi)\), it follows that this expression must be an invariant function of \(x\) and, by symmetry, of \(\xi\) as well. We can therefore express it as a rational and symmetric function of the two systems of values \((p, q)\) and \((p_{0}, q_{0})\):
\[\frac{\partial^{2}\log E(x, \xi)}{p'(x)p'(\xi)\partial x\partial\xi} = R(p, q; p_{0}, q_{0}). \tag{III.}\]
To determine this rational function is a problem that belongs entirely to the theory of integrals. If we take \(p_{0} = p(\xi)\), \(q_{0} = q(\xi)\) to be constant and \(p'(\xi)\) to be different from 0, we have
\[\frac{\partial\log E(x, \xi)}{p'(\xi)\partial\xi} = \int^{p,q}R(p, q; p_{0}, q_{0})dp+\text{const.}\]
Since the expansion of \NFolio{SC87}{267}\[\frac{1}{p-p_{0}} = \frac{1}{p(x)-p(\xi)}\]
in ascending powers of \(x-\xi\) begins with
\[\frac{1}{p'(\xi)(x-\xi)}\]
the integral of the rational function is one of the second kind that becomes infinite only at the one place \((p_{0}, q_{0})\), and there like \(\frac{-1}{p-p_{0}}\). Moreover, since it is equal to a single-valued function of \(x\), it must remain unchanged along the \(\varrho\) closed curves of the configuration that correspond to the circles \(K_{1}\), \(\ldots\) \(K_{\varrho}\). These conditions determine the integral function up to an additive constant and so determine \(R\) completely. We see, in fact, that the coefficients of \(R\) are rational in the coefficients of the equation and in \(\varrho\) systems of periods of the normal integrals of the first and second kinds. We therefore take this function as given.

We now suppose \(x\) close to \(\xi\), thus restricting \((p, q)\) to a neighborhood of \((p_{0}, q_{0})\). On this assumption we define the integral function
\[J(p, q; p_{0}, q_{0}) = \int^{p, q}R(p, q; p_{0}, q_{0})dp \tag{IV.}\]
so that
\[J(p, q; p_{0}, q_{0})+\frac{1}{p-p_{0}} = 0 \text{ when } (p, q) = (p_{0}, q_{0}). \tag{V.}\]
We can then write
\[\EqKey{en-eq-350-VI}L_{2}(x, \xi) = J(p, q; p_{0}, q_{0})p'(\xi)+\chi(\xi) \tag{VI.}\]
where \(\chi(\xi)\) denotes a function of \(\xi\) still to be determined. Besides these expressions we introduce one more rational function \(R(p_{0}, q_{0})\), the value of
\[R(p, q; p_{0}, q_{0})-\frac{1}{(p-p_{0})^{2}} = R(p_{0}, q_{0}) \text{ for } (p, q) = (p_{0}, q_{0}). \tag{VII.}\]

With these preliminaries we expand both sides of equation \Go{en-eq-350-VI}{(VI.)} in powers of \(x-\xi\). We can write
\[R(p, q; p_{0}, q_{0}) = \frac{1}{(p-p_{0})^{2}}+R(p_{0}, q_{0})+c_{1}(p-p_{0})+\text{etc.}\]
\NFolio{SC87}{268}hence
\[J(p, q; p_{0}, q_{0}) = -\frac{1}{p-p_{0}}+R(p_{0}, q_{0})(p-p_{0})+\text{etc.}\]
If we now replace \(\frac{1}{p-p_{0}}\) and \(p-p_{0}\) by power series in \(x-\xi\), we find from \Go{en-eq-350-VI}{(VI.)}
\[L_{2}(x, \xi) = \frac{-1}{x-\xi}+A+B(x-\xi)+\text{etc.}\]
where
\[\begin{aligned} A &= \frac{1}{2}\frac{p''(\xi)}{p'(\xi)}+\chi(\xi), \\ B &= \frac{1}{6}\frac{p'''(\xi)}{p'(\xi)}-\frac{1}{4}\left(\frac{p''(\xi)}{p'(\xi)}\right)^{2}+R(p_{0}, q_{0})p'^{2}(\xi) \end{aligned}.\]
--- But we can also expand the series \Go{en-eq-348-II}{(II.)} in powers of \(x-\xi\). This gives
\[L_{2}(x, \xi) = \frac{1}{\xi-x}+(x-\xi)\sum'_{m}\left(\frac{\frac{d\xi_{m}}{d\xi}}{(\xi-\xi_{m})^{2}}\right)+\text{etc.}\]
If we compare the two expressions and denote the function
\[\sum'_{m}\left(\frac{\frac{dx_{m}}{dx}}{(x-x_{m})^{2}}\right) \text{ by } \psi(x)\FnM{en2}, \tag{VIII.}\]\FnT{en2}{If we put
\[E(x, \xi) = e_{1}(x-\xi)+e_{2}(x-\xi)^{2}+e_{3}(x-\xi)^{3}+\text{etc.}\]
then \(e_{1} = 1\), \(e_{2} = 0\), as we see from \Go{en-2-s5}{§ 5}, \Go{en-eq-249-V}{(V.)}. We then have
\[\frac{\partial\log E(x, \xi)}{\partial\xi} = \frac{1}{\xi-x}-2e_{3}(x-\xi)-\text{etc.}\]
so that \(-\frac{1}{2}\psi(\xi)\) is also the coefficient of \((x-\xi)^{3}\) in the expansion of \(E(x, \xi)\) in powers of \(x-\xi\):
\[E(x, \xi) = (x-\xi)-\frac{1}{2}\psi(\xi)(x-\xi)^{3}-\text{etc.}\]
}we find
\[A = 0,\quad B = \psi(\xi)\]
or
\[\EqKey{en-eq-351-IX}\chi(x) = -\frac{1}{2}\frac{d\log p'(x)}{dx} \tag{IX.}\]
\[\EqKey{en-eq-351-X}\frac{1}{6}\frac{p'''(x)}{p'(x)}-\frac{1}{4}\left(\frac{p''(x)}{p'(x)}\right)^{2} = \psi(x)-R(p, q)\left(\frac{dp}{dx}\right)^{2}. \tag{X.}\]
\NFolio{SC87}{269}\(\psi(x)\) never becomes infinite, whatever the value of \(x\), but has a zero of the fourth order at \(x = \infty\). Here, as with the functions introduced earlier, the characteristic property of \(\psi(x)\) follows directly from its representation. Substituting \(x_{n}\) for \(x\) gives
\[\psi(x_{n}) = \sum'_{m}\frac{\frac{dx_{mn}}{dx_{n}}}{(x_{n}-x_{mn})^{2}}.\]
But here we can replace \(mn\) by \(nm\), for to every index \(m\) there corresponds a second index \(p\) such that \(mn = np\), and if \(m = 0\), then \(p = 0\) as well. If we now apply the identity
\[(f(x)-f(y))^{2} = f'(x)f'(y)(x-y)^{2}\]
which holds for every linear function, taking \(f_{n}\) for \(f\) and \(x_{m}\) for \(y\), we find
\[(x_{n}-x_{nm})^{2} = \frac{dx_{n}}{dx}\cdot\frac{dx_{nm}}{dx_{m}}(x-x_{m})^{2}\]
and from this it follows that
\[\frac{\frac{dx_{nm}}{dx_{n}}}{(x_{n}-x_{nm})^{2}} = \left(\frac{dx}{dx_{n}}\right)^{2}\frac{\frac{dx_{m}}{dx}}{(x-x_{m})^{2}}\]
hence
\[\psi(x_{n})\left(\frac{dx_{n}}{dx}\right)^{2} = \psi(x). \tag{XI.}\]

It follows that the quotient
\[\EqKey{en-eq-352-XII}\frac{\psi(x)}{\left(\frac{dp}{dx}\right)^{2}} = R_{1}(p, q) \tag{XII.}\]
is a rational function. To determine this rational function is the familiar problem that still awaits solution. We found at the end of \Go{en-2-s8}{§ 8} that a function \(H(x)\) satisfying characteristic equations of the form
\[H(x_{m}) = C_{m}\sqrt{\frac{dx}{dx_{m}}}H(x)\]
must have \(\varrho-1\) more groups of points where it vanishes than groups where it becomes infinite. Now \(\psi(x)\) is the product of the fourth power of such a function and an invariant function. Hence \(\psi(x) = 0\) for \(4\varrho-4\) groups of points, \NFolio{SC87}{270}and in addition it has a zero of the fourth order at \(x = \infty\). It follows that there can be at most \(3\varrho-3\) linearly independent functions that never become infinite and satisfy the same characteristic equations as \(\psi(x)\).

If we substitute the expression for \(\psi(x)\) in equation \Go{en-eq-351-X}{(X.)}, we get the differential equation for \(p(x)\).

Let us now imagine an integral function of the first kind
\[\EqKey{en-eq-354-XIII}J(x) = \int H(p, q)dp \tag{XIII.}\]
so chosen that the \(2\varrho-2\) essential zeros of \(J'(x)\) coincide in pairs and consequently not only \(J'(x)\) but also \(\sqrt{J'(x)}\) always has the character of a polynomial. It is true that the latter function is not single-valued, for it can change sign along closed paths, but we could make it single-valued by multiplying it by square roots of the quantities \(E_{\alpha}(x)\). --- If in place of \(E(x, \xi)\) we consider the product
\[E(x, \xi)\sqrt{J'(x)}\sqrt{J'(\xi)} = G(x, \xi) \tag{XIV.}\]
this function is no longer singular at the point \(x = \infty\), for although \(E(x, \xi)\) has a pole of the first order at \(x = \infty\), \(J'(x)\) has a zero of the second order there. --- This function \(G(x, \xi)\) satisfies the characteristic equations
\[G(x_{n}, \xi) = \pm\frac{E_{n}(\xi)}{E_{n}(x)\sqrt{E_{n,n}}}G(x, \xi) \tag{XV.}\]
as we see at once from those for \(E(x, \xi)\). It vanishes at \(\varrho\) groups of points, namely \(x = \xi\) and the zeros of \(\sqrt{J'(x)}\). We can give the derivatives of the logarithm of this function \(G\) with respect to \(p\) and \(p_{0}\) in full. We have
\[\frac{\partial\log G(x, \xi)}{\partial p_{0}} = \frac{\partial\log E(x, \xi)}{p'(\xi)\partial\xi}+\frac{1}{2}\frac{\partial\log J'(\xi)}{\partial p_{0}}.\]
But by \Go{en-eq-350-VI}{(VI.)} and \Go{en-eq-351-IX}{(IX.)},
\[\frac{\partial\log E(x, \xi)}{p'(\xi)\partial\xi} = J(p, q; p_{0}, q_{0})-\frac{1}{2}\frac{\partial\log p'(\xi)}{\partial p_{0}}\]
and consequently, since \NFolio{SC87}{271}\[J'(\xi) = H(p_{0}, q_{0})p'(\xi)\]
\[\frac{\partial\log G(x, \xi)}{\partial p_{0}} = J(p, q; p_{0}, q_{0})+\frac{1}{2}\frac{\partial\log H(p_{0}, q_{0})}{\partial p_{0}}.\]
From this we get the derivative of the same function \(\log G\) with respect to \(p\) by interchanging \((p, q)\) and \((p_{0}, q_{0})\):
\[\EqKey{en-eq-354-XVI}\frac{\partial\log G}{\partial p} = J(p_{0}, q_{0}; p, q)+\frac{1}{2}\frac{\partial\log H(p, q)}{\partial p}. \tag{XVI.}\]

If we fix the sign of \(\sqrt{J'(x)}\) so that for \(x = \xi\) this quantity becomes \(\sqrt{J'(\xi)}\), then, since
\[\frac{E(x, \xi)}{x-\xi} = 1 \text{ when } x = \xi\]
we also have
\[\frac{G(x, \xi)}{x-\xi} = J'(\xi) \text{ for } x = \xi.\]
At the same time
\[\frac{p(x)-p(\xi)}{x-\xi} = p'(\xi) \text{ for } x = \xi\]
hence
\[\frac{G(x, \xi)}{p-p_{0}} = H(p_{0}, q_{0}) \text{ for } x = \xi.\]
Thus if we take \(G\) as a function of \(p\) and \(q\), defined for the present in a neighborhood of the place \((p_{0}, q_{0})\), we have at the point itself \(G = 0\) and
\[\frac{dG}{dp} = H(p_{0}, q_{0}). \tag{XVII.}\]

If we add this condition to the differential equation \Go{en-eq-354-XVI}{(XVI.)}, the two together determine \(G\) completely as a function of \(p\) and \(q\).

This function \(G\) is known. Apart from a constant factor we can represent it by an odd theta function whose variables and moduli are the quantities
\[v_{\alpha} = \frac{1}{2\pi i}\log\frac{E_{\alpha}(x)}{E_{\alpha}(\xi)} \tag{XVIII.}\]
\[\tau_{\alpha\beta} = \frac{1}{2\pi i}\log E_{\alpha,\beta}: \tag{XIX.}\]
\[G(x, \xi) = \vartheta(v_{1}, \ldots v_{\varrho}). \tag{XX.}\]

\NFolio{SC87}{272}Thus
\[E(x, \xi) = \frac{\vartheta(v_{1}, \ldots v_{\varrho})}{\sqrt{J'(x)}\sqrt{J'(\xi)}}. \tag{XXI.}\]
If we now put
\[\sqrt{J'(x)}\sqrt{J'(\xi)} = z\]
it follows from equations \Go{en-eq-351-X}{(X.)}, \Go{en-eq-352-XII}{(XII.)} and \Go{en-eq-354-XIII}{(XIII.)} that \(z\) satisfies the differential equation
\[\frac{d^{2}z}{dp^{2}}-\frac{1}{H}\frac{dH}{dp}\frac{dz}{dp}+\left(\frac{3}{4}\left(\frac{1}{H}\frac{dH}{dp}\right)^{2}-\frac{1}{2H}\frac{d^{2}H}{dp^{2}}-3R_{1}+3R\right)z = 0. \tag{XXII.}\]
It is easy to see that the product \(x\cdot z\) satisfies the same equation. Thus we have determined \(x\) and \(E(x, \xi)\) as quotients of functions satisfying differential equations of known form.

\Right{Zürich, July 24, 1886.}
\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. Abelian functions of four variables (1888)}
\Source{\emph{J.\ reine angew.\ Math.} 102 (1888), pp.~304--352}
\PaperTitle{\NFolio{SC88a}{304}On the Theory of \emph{Abel}ian Functions of Four Variables.}
\Center{(By Mr. \emph{F. Schottky} in Zürich.)}
\Head{\SecKey{3-s1}\HeadMark{3-h361}{First Section. General Foundations of the Investigation. § 1}First Section.\NL General Foundations of the Investigation.\NL § 1.}
For our present purposes it is convenient to introduce a notation that lets us deal with whole groups of equations at once in place of single equations, so that any one of them also represents the entire system. The theory of characteristics makes this possible, in particular a theorem proved by Mr. \emph{Frobenius} which we will discuss separately because of its great importance for the questions we are treating here. We will, however, use indices of as general a kind as possible to denote the functions and half-periods, dispensing with the explicit characteristic. We can combine these indices as we please. The order of the elements makes no difference, and two equal elements cancel each other. Further, we must choose different indices for functions and periods if we are to avoid giving preference to any one of the functions under consideration. Yet there is a relation between the system of functions and that of half-periods which must find expression in the notation too. When we combine the indices of different functions, we will use the combination to denote a new function only if its order, that is, the number of its elements, is odd. Otherwise it is the index of a half-period.~---

Following \emph{Weierstrass}'s definition, \NFolio{SC88a}{305}we understand by
\[\Theta(u_{1}, \ldots u_{\varrho}; \mu, \nu)\]
the following function of \(\varrho\) arguments \(u_{1}\), \(\ldots\) \(u_{\varrho}\) and \(2\varrho\) parameters \((\mu_{1},\penalty300  \ldots \mu_{\varrho},\penalty300  \nu_{1},\penalty300  \ldots \nu_{\varrho}) = (\mu,\penalty300  \nu)\):
\[\sum_{-\infty}^{+\infty}{}_{(n)}\left\{e^{G(u_{1}, \ldots u_{\varrho}; n_{1}+\nu_{1}, \ldots n_{\varrho}+\nu_{\varrho})+2\pi i\sum_{\alpha=1}^{\varrho}\mu_{\alpha}(n_{\alpha}+\nu_{\alpha})}\right\}\]
where \(G\) denotes a homogeneous quadratic expression in the \(2\varrho\) quantities \(u\) and \(n+\nu\). We get all the even and odd functions of the system by assigning to the \(2\varrho\) parameters \(\mu\), \(\nu\), which form the characteristic of each function, values that are halves of integers:
\[\mu_{\alpha} = \frac{1}{2}\delta_{\alpha},\quad \nu_{\alpha} = \frac{1}{2}\varepsilon_{\alpha}\quad (\alpha = 1, 2, \ldots \varrho).\]
In fact it is enough to take each \(\varepsilon\) to be 0 or 1, each \(\delta\) to be 0 or \(-1\). We could also take each \(\delta\) to be 0 or \(+1\), but then the notation would no longer agree entirely with that for elliptic theta functions.

This defines a system of \(4^{\varrho}\) functions, some even, some odd, which change only by exponential factors when we increase the arguments by certain systems of quantities, the periods. The quotient of two theta functions then changes only in sign. Its square is therefore unchanged and is consequently an \emph{Abel}ian function. Let us distinguish the \(4^{\varrho}\) theta functions by indices such as \(k\), \(l\), \(m\) etc. If \(\Theta_{k}\), \(\Theta_{l}\), \(\Theta_{m}\) are any three functions of the system, there is also a perfectly definite one, \(\Theta_{n}\), in the same system such that the quotient
\[\frac{\Theta_{k}\Theta_{l}}{\Theta_{m}\Theta_{n}} = \Phi(u_{1}, \ldots u_{\varrho})\]
is an \emph{Abel}ian function. We then put \(n = klm\), thus denoting this fourth function by \(\Theta_{klm}\). Clearly we may interchange the elements in the combination \(klm\). If \(k = l\), then \(klm = m\).

The \emph{Abel}ian function \(\Phi\) just defined may be even or odd. In the first case, following a usage introduced by Mr. \emph{Frobenius}, we call the three functions \(\Theta_{k}\), \(\Theta_{l}\), \(\Theta_{m}\) syzygetic, in the second azygetic.

Similarly, given five functions
\[\Theta_{k},\quad \Theta_{l},\quad \Theta_{m},\quad \Theta_{n},\quad \Theta_{p}\]
\NFolio{SC88a}{306}we may take \(\Theta_{klmnp}\) to mean the \(\Theta_{r}\) for which
\[\frac{\Theta_{k}\Theta_{l}\Theta_{m}}{\Theta_{n}\Theta_{p}\Theta_{r}}\]
is an \emph{Abel}ian function, and so on. In this way every combination of theta indices of odd order again gives a definite \(\Theta\).

In the second place, let us suppose we have formed a complete system of \(4^{\varrho}\) mutually incongruent half-periods and distinguished these too by indices \(K\), \(L\), \(M\) etc. Among them is the system of values \((0, 0, \ldots 0)\), which we may call the half-period 0.

If \(K\), \(L\) are the indices of two half-periods, we denote by \(KL\) the half-period congruent to their sum. Further, if \(m\) is the index of a theta function and \(K\) that of a half-period, we denote by \(mK\) or \(Km\) the one among the \(4^{\varrho}\) theta functions that we get from \(\Theta_{m}\) by adding the half-period \(K\) to the arguments. Finally, if \(k\), \(l\) are two theta indices, \(kl\) denotes the half-period \(K\) that carries \(\Theta_{k}\) into \(\Theta_{l}\) and at the same time \(\Theta_{l}\) into \(\Theta_{k}\). --- We may now combine the indices of periods and functions as we please. Every such combination always denotes either a function or a half-period. We may always interchange the elements and drop two equal ones. --- We will very often specify the periods by combinations of theta indices. These are then always of even order, whereas we can never denote a theta function in this way unless we leave out a particular element.

If in the \emph{Abel}ian function
\[\frac{\Theta_{l}\Theta_{m}}{\Theta_{n}\Theta_{lmn}} = \Phi(u_{1}, \ldots u_{\varrho})\]
we replace \(l\) and \(m\) by the period indices \(ln = L\), \(mn = M\), we can now write it in this form as well:
\[\frac{\Theta_{nL}\Theta_{nM}}{\Theta_{n}\Theta_{nLM}} = \Phi.\]

If instead of \(\Theta_{n}\) we take any other function \(\Theta_{r}\) and denote the corresponding expression
\[\frac{\Theta_{rL}\Theta_{rM}}{\Theta_{r}\Theta_{rLM}} \text{ by } \Psi\]
\NFolio{SC88a}{307}we get \(\Psi\) from \(\Phi\) by adding the half-period \(nr\) to the arguments:
\[\Phi(u_{1}+\overset{nr}{\omega}_{1}, \ldots u_{\varrho}+\overset{nr}{\omega}_{\varrho}) = c\Psi(u_{1}, \ldots u_{\varrho})\]
where \(c\) is a constant. It follows that the functions \(\Phi\) and \(\Psi\) are either both even or both odd. For if
\[\Phi(-u_{1}, \ldots -u_{\varrho}) = \varepsilon\Phi(u_{1}, \ldots u_{\varrho})\]
then
\[\begin{aligned} c\Psi(-u_{1}, \ldots -u_{\varrho}) &= \varepsilon\Phi(u_{1}-\overset{nr}{\omega}_{1}, \ldots u_{\varrho}-\overset{nr}{\omega}_{\varrho}) \\ &= \varepsilon\Phi(u_{1}+\overset{nr}{\omega}_{1}, \ldots u_{\varrho}+\overset{nr}{\omega}_{\varrho}), \end{aligned}\]
and hence also
\[\Psi(-u_{1}, \ldots -u_{\varrho}) = \varepsilon\Psi(u_{1}, \ldots u_{\varrho}).\]
It therefore depends only on the two periods \(L\), \(M\) and not on \(n\) whether the three functions \(\Theta_{n}\), \(\Theta_{nL}\), \(\Theta_{nM}\) are syzygetic or not. If, then, we transfer the notion to the half-periods, we must call \emph{the two} half-periods \(L\), \(M\) syzygetic in the first case, azygetic in the other.

The main theorem, familiar from the theory of characteristics, is now this. If \(K\), \(L\) behave alike toward a third half-period \(M\), that is, if both are syzygetic or both azygetic with \(M\), then \(KL\) is syzygetic with \(M\), otherwise azygetic. --- The theorem follows easily enough, incidentally, from the definitions we have given. We need only form the \emph{Abel}ian functions
\[\frac{\Theta_{nK}\Theta_{nM}}{\Theta_{n}\Theta_{nKM}} = \Phi,\quad \frac{\Theta_{nL}\Theta_{nM}}{\Theta_{n}\Theta_{nLM}} = \Psi\]
and replace \(nK\) by \(r\) in their quotient:
\[\frac{\Psi}{\Phi} = \frac{\Theta_{rKL}\Theta_{rM}}{\Theta_{r}\Theta_{rKLM}}.\]

If \(K\) is a half-period other than 0, then \((0, K)\) form a group of grade one. If \(L\) differs from 0 and \(K\), then \((0,\penalty300  K,\penalty300  L,\penalty300  KL)\) is a group of grade two. Likewise, if \(M\) differs from these four half-periods, the eight \((0,\penalty300  K,\penalty300  L,\penalty300  M,\penalty300  KL,\penalty300  KM,\penalty300  LM,\penalty300  KLM)\) form a group of grade three, and so on. Every group of grade \(\nu\) consists of \(2^{\nu}\) half-periods and can be represented by \(\nu\) of them, from which we can form the rest. We call such a group syzygetic if every two periods belonging to it are \NFolio{SC88a}{308}syzygetic. From what precedes, it is enough for the representatives to be syzygetic with one another. We must necessarily count every group of grade one as syzygetic. We can also form such syzygetic groups of grade two, three, etc., up to grade \(\varrho\), but of no higher grade.

\Head{\SecKey{3-s2}§ 2.}
The purpose of the following investigation is to introduce a symbol with which we can dispense with the notion of a characteristic in setting up the algebraic equations. If we define a fundamental system of \(2\varrho\) periods in the familiar way that corresponds directly to the analytic representation of the functions, then each function and each half-period has a definite characteristic \((\frac{1}{2}\delta, \frac{1}{2}\varepsilon)\), and the congruences
\[\EqKey{en-eq-374-1}\overset{rs}{\delta}_{\alpha}\equiv\overset{r}{\delta}_{\alpha}+\overset{s}{\delta}_{\alpha},\quad \overset{rs}{\varepsilon}_{\alpha}\equiv\overset{r}{\varepsilon}_{\alpha}+\overset{s}{\varepsilon}_{\alpha} \Mod{2}\quad (\alpha = 1, 2, \ldots \varrho) \tag{1.}\]
hold whether \(r\), \(s\) are indices of functions or of half-periods. We can make the same assumption about the characteristics of the half-periods as about those of the functions, namely that each \(\varepsilon = 0\) or 1 and each \(\delta = 0\) or \(-1\). We can then replace the congruences \Go{en-eq-374-1}{(1.)} by equalities. For if \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\) are three quantities each of which is 0 or 1, and if at the same time \(\varepsilon+\varepsilon'\equiv\varepsilon'' \Mod{2}\), then \(\varepsilon+\varepsilon'-\varepsilon''\) can only be 0 or 2, and it can be 2 only if \(\varepsilon\) and \(\varepsilon'\) both equal one, so that \(\varepsilon\varepsilon' = 1\) as well. Hence in every case \(\varepsilon+\varepsilon'-\varepsilon'' = 2\varepsilon\varepsilon'\). It follows that
\[\EqKey{en-eq-374-2}\overset{rs}{\varepsilon}_{\alpha} = \overset{r}{\varepsilon}_{\alpha}+\overset{s}{\varepsilon}_{\alpha}-2\overset{r}{\varepsilon}_{\alpha}\overset{s}{\varepsilon}_{\alpha},\quad \overset{rs}{\delta}_{\alpha} = \overset{r}{\delta}_{\alpha}+\overset{s}{\delta}_{\alpha}+2\overset{r}{\delta}_{\alpha}\overset{s}{\delta}_{\alpha}. \tag{2.}\]

Now if in the function \(\Theta_{m}\) we increase the arguments by the period \(K\), \(\Theta_{m}\) becomes \(\Theta_{mK}\) multiplied by two factors. One of them, \(E_{K}\), is an exponential quantity which, apart from the arguments, depends only on the period \(K\) and so drops out on division. The other is a power of \(i\) whose exponent depends on \(K\) and \(m\) and is given by the following expression:
\[\EqKey{en-eq-375-3}(K; m) = \sum_{\alpha=1}^{\varrho}\{-\overset{K}{\varepsilon}_{\alpha}\overset{m}{\delta}_{\alpha}+\overset{mK}{\varepsilon}_{\alpha}(\overset{m}{\delta}_{\alpha}+\overset{K}{\delta}_{\alpha}-\overset{mK}{\delta}_{\alpha})\}. \tag{3.}\]
Thus adding the half-period \(K\) to the arguments carries
\[\frac{\Theta_{nL}\Theta_{nM}}{\Theta_{n}\Theta_{nLM}} \text{ into } i^{H}\frac{\Theta_{nKL}\Theta_{nKM}}{\Theta_{nK}\Theta_{nKLM}}, \tag{4.}\]
\NFolio{SC88a}{309}where \(H\) denotes the expression
\[H = (K; nL)+(K; nM)-(K; n)-(K; nLM). \tag{5.}\]
We have to simplify this expression. But equations \Go{en-eq-374-2}{(2.)} already allow us, in the defining formula \Go{en-eq-375-3}{(3.)} itself, to replace
\[\overset{m}{\delta}_{\alpha}+\overset{K}{\delta}_{\alpha}-\overset{mK}{\delta}_{\alpha} \text{ by } -2\overset{m}{\delta}_{\alpha}\overset{K}{\delta}_{\alpha}.\]
This gives us \(H\) as a sum, some of whose terms have the multiplier \(\overset{K}{\varepsilon}_{\alpha}\), the others \(2\overset{K}{\delta}_{\alpha}\):
\[H = \sum_{\alpha=1}^{\varrho}\{\overset{K}{\varepsilon}_{\alpha}F_{\alpha}+2\overset{K}{\delta}_{\alpha}G_{\alpha}\}. \tag{6.}\]
Here
\[F_{\alpha} = -\overset{nL}{\delta}_{\alpha}-\overset{nM}{\delta}_{\alpha}+\overset{n}{\delta}_{\alpha}+\overset{nLM}{\delta}_{\alpha} \tag{7.}\]
\[G_{\alpha} = -\overset{nL}{\delta}_{\alpha}\overset{nLK}{\varepsilon}_{\alpha}-\overset{nM}{\delta}_{\alpha}\overset{nMK}{\varepsilon}_{\alpha}+\overset{n}{\delta}_{\alpha}\overset{nK}{\varepsilon}_{\alpha}+\overset{nLM}{\delta}_{\alpha}\overset{nKLM}{\varepsilon}_{\alpha}. \tag{8.}\]
Now by \Go{en-eq-374-2}{(2.)} we have
\[\begin{aligned} \overset{nL}{\delta}_{\alpha} &= \overset{n}{\delta}_{\alpha}+\overset{L}{\delta}_{\alpha}+2\overset{n}{\delta}_{\alpha}\overset{L}{\delta}_{\alpha}, \\ \overset{nM}{\delta}_{\alpha} &= \overset{n}{\delta}_{\alpha}+\overset{M}{\delta}_{\alpha}+2\overset{n}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha}, \\ \overset{nLM}{\delta}_{\alpha} &= \overset{n}{\delta}_{\alpha}+\overset{LM}{\delta}_{\alpha}+2\overset{n}{\delta}_{\alpha}\overset{LM}{\delta}_{\alpha}. \end{aligned}\]
Hence
\[F_{\alpha} = (-\overset{L}{\delta}_{\alpha}-\overset{M}{\delta}_{\alpha}+\overset{LM}{\delta}_{\alpha})(1+2\overset{n}{\delta}_{\alpha}).\]
But we also have
\[\overset{LM}{\delta}_{\alpha} = \overset{L}{\delta}_{\alpha}+\overset{M}{\delta}_{\alpha}+2\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha}\]
so that
\[F_{\alpha} = 2\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha}(1+2\overset{n}{\delta}_{\alpha})\equiv 2\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha} \Mod{4}. \tag{9.}\]
In the second expression \(G_{\alpha}\), which has the multiplier 2 and so need only be considered modulo 2, we can replace the quantities
\[\overset{nL}{\delta}_{\alpha},\quad \overset{nLK}{\varepsilon}_{\alpha} \text{ etc.}\]
by the values congruent to them modulo 2,
\[\overset{n}{\delta}_{\alpha}+\overset{L}{\delta}_{\alpha},\quad \overset{n}{\varepsilon}_{\alpha}+\overset{L}{\varepsilon}_{\alpha}+\overset{K}{\varepsilon}_{\alpha} \text{ etc.}\]
A short calculation then gives
\[G_{\alpha}\equiv\overset{L}{\varepsilon}_{\alpha}\overset{M}{\delta}_{\alpha}+\overset{M}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha} \tag{10.}\]
\NFolio{SC88a}{310}hence
\[H\equiv 2\sum_{\alpha=1}^{\varrho}\{\overset{K}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha}+\overset{L}{\varepsilon}_{\alpha}\overset{M}{\delta}_{\alpha}\overset{K}{\delta}_{\alpha}+\overset{M}{\varepsilon}_{\alpha}\overset{K}{\delta}_{\alpha}\overset{L}{\delta}_{\alpha}\} \Mod{4}. \tag{11.}\]
We now put
\[i^{H} = (-1)^{\frac{1}{2}H} = (K, L, M). \tag{12.}\]
From this definition we see, first, that the symbol \((K, L, M)\) is symmetric in all three periods:
\[(K, L, M) = (L, K, M) = (K, M, L) \text{ etc.} \tag{13.}\]
(Where only the symbols matter and there can therefore be no misunderstanding, we say ``period'' for short here and in what follows in place of ``half-period.'') Second, \(\frac{1}{2}H\) is homogeneous and linear in each of the three characteristics. It follows from the congruences \Go{en-eq-374-1}{(1.)} that
\[(K, L, M)(K, L, N) = (K, L, MN). \tag{14.}\]

A third property is also important. If we take \(L = M\), we have
\[\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha} = (\overset{L}{\delta}_{\alpha})^{2}\equiv\overset{L}{\delta}_{\alpha} \Mod{2}\]
hence in the expression
\[\overset{K}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha}+\overset{L}{\varepsilon}_{\alpha}\overset{M}{\delta}_{\alpha}\overset{K}{\delta}_{\alpha}+\overset{M}{\varepsilon}_{\alpha}\overset{K}{\delta}_{\alpha}\overset{L}{\delta}_{\alpha}\]
the first term reduces to \(\overset{K}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha}\) and the next two become equal. Thus in this case we get the simpler expression
\[(K, L, L) = (-1)^{\sum(\overset{K}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha})}.\]
Hence
\[(K, L, L)(L, K, K) = (K, L, KL) = (-1)^{\sum(\overset{K}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha}+\overset{L}{\varepsilon}_{\alpha}\overset{K}{\delta}_{\alpha})}.\]
Now as we know, two periods \(K\), \(L\) are syzygetic or azygetic according as the sum
\[\sum_{\alpha=1}^{\varrho}(\overset{K}{\varepsilon}_{\alpha}\overset{L}{\delta}_{\alpha}-\overset{L}{\varepsilon}_{\alpha}\overset{K}{\delta}_{\alpha})\]
is even or odd. Hence
\[(K, L, KL)\]
is \(+1\) in the first case, \(-1\) in the second. In using the symbol we can therefore take the following theorem as our starting point.

\NFolio{SC88a}{311}\emph{Adding the half-period \(K\) to the arguments carries}
\[\frac{\Theta_{nL}\Theta_{nM}}{\Theta_{n}\Theta_{nLM}} \text{ \emph{into} } (K, L, M)\frac{\Theta_{nKL}\Theta_{nKM}}{\Theta_{nK}\Theta_{nKLM}}.\]
\emph{\((K, L, M)\) denotes a sign independent of \(n\) and depending only on the three period indices \(K\), \(L\), \(M\). Its properties are as follows:}

\emph{First, it is symmetric in all three periods. Second, if \(N\) denotes any fourth period, then}
\[(K, L, M)(K, L, N) = (K, L, MN)\]
\emph{third,}
\[(L, M, LM) = +1 \text{ \emph{or} } -1\]
\emph{according as the periods \(L\), \(M\) are syzygetic or azygetic.}

\Head{\SecKey{3-s3}§ 3.}
We will have little occasion here to work with this general symbol. In its place we will introduce more special ones, depending on only two periods or even on one, whose properties are simpler. For we have in view less the relations between the theta functions themselves than those between certain products of them, though of course we can look upon these too as theta relations.

We take an arbitrary but fixed half-period \(K\) other than 0 and form the products
\[\Theta_{a}\Theta_{aK} = P_{a}.\]
We call these functions of grade one with the group of periods \((0, K)\) as basis. If
\[(0, K, L, KL) \text{ or } \{K, L\}\]
is a group of grade two, we call the products of four theta functions
\[Q_{a} = P_{a}P_{aL} = \Theta_{a}\Theta_{aK}\Theta_{aL}\Theta_{aKL}\]
functions of grade two with basis \(\{K, L\}\). Finally, functions of grade three are products of eight theta functions
\[\Theta_{a}\Theta_{aK}\Theta_{aL}\Theta_{aM}\Theta_{aKL}\ldots\Theta_{aKLM} = R_{a}\]
based on a group \(\{K, L, M\}\) of grade three. In each investigation we take the basis, that is, a definite group of periods, to be \NFolio{SC88a}{312}fixed. We can count the theta functions themselves as functions of grade 0.

We denote the values that the functions
\[P_{a},\quad Q_{a},\quad R_{a} \text{ etc. and } \Theta_{a}\]
take when we set the arguments \(= 0\) by
\[p_{a},\quad q_{a},\quad r_{a} \text{ etc. and } c_{a}\]
and call them constants of grade one, two, three, etc., or of grade 0. Clearly they can have values different from 0 only if all the theta functions that occur as factors are even. With this goes a restriction. We consider only products whose factors are all odd or all even functions. We give the name functions of the first kind to the products of odd \(\Theta\) and functions of the second kind to those formed from even ones. This at once restricts the group of periods serving as basis if its grade is higher than one. For if \(\Theta_{a}\), \(\Theta_{aK}\), \(\Theta_{aL}\), \(\Theta_{aKL}\) are four functions of the same parity, we can form an even \emph{Abel}ian function from them. The periods \(K\), \(L\) must therefore be syzygetic. Thus in every case the group that forms the basis must be a \emph{Göpel} or syzygetic group. --- The next theorems, incidentally, are independent of this assumption.

The quotient of two functions of grade one
\[\frac{P_{a}}{P_{b}} = \frac{\Theta_{a}\Theta_{aK}}{\Theta_{b}\Theta_{bK}}\]
is an \emph{Abel}ian function which, when we add any half-period \(L\) to the arguments, becomes
\[\pm\frac{P_{aL}}{P_{bL}} = \pm\frac{\Theta_{aL}\Theta_{aLK}}{\Theta_{bL}\Theta_{bLK}}.\]
If we put \(ab = M\) or, what comes to the same thing, \(a = bM\), the sign here is
\[(L, M, MK)\]
and since we take the period \(K\) to be fixed, we can introduce a special symbol for it:
\[(L, M, MK) = (L|M). \tag{1.}\]
From this definition and the properties of the general \NFolio{SC88a}{313}symbol we get the following properties of the more special one:
\[(L|N)(M|N) = (LM|N) \tag{2.}\]
\[(L|M)(L|N) = (L|MN) \tag{3.}\]
\[(L|M)(M|L) = (L, M, LM). \tag{4.}\]
The first property follows directly from the second property of the general symbol. The second and third call for a short proof. We have
\[(L|MN) = (L, MN, MNK).\]
We can break this up into the six factors
\[(L, M, M)(L, M, N)(L, M, K)(L, N, M)(L, N, N)(L, N, K).\]
The second and fourth factors are equal by the symmetry of the symbol and so have product \(+1\). The first and third have product
\[(L, M, MK) = (L|M)\]
the fifth and sixth
\[(L, N, NK) = (L|N)\]
hence
\[(L|MN) = (L|M)(L|N).\]
Further,
\[\begin{aligned} (L|M) &= (L, M, M)(L, M, K), \\ (M|L) &= (M, L, L)(M, L, K), \end{aligned}\]
hence
\[(L|M)(M|L) = (L, M, M)(L, M, L) = (L, M, LM)\]
that is,
\[(L|M)(M|L) = +1 \text{ or } -1\]
according as the periods \(L\), \(M\) are syzygetic or azygetic. This establishes the essential properties of the symbol. It occurs as \((L|ab)\) in the passage from
\[\frac{P_{a}}{P_{b}} \text{ to } (L|ab)\frac{P_{aL}}{P_{bL}}.\]

For the relations between the functions \(Q\) it is also convenient to introduce a symbol
\[(M, MK, ML) = (M)\]
in which we take \(K\) and \(L\) as fixed periods. \NFolio{SC88a}{314}We can reduce this symbol to the preceding one by putting
\[(M) = (LM|M).\]
It then follows that
\[(MN)(M)(N) = (LMN|MN)(LM|M)(LN|N)\]
or, after a simple reduction,
\[(MN)(M)(N) = (M|N)(N|M).\]
Hence
\[(MN)(M)(N) = +1 \text{ or } -1\]
according as the periods \(M\), \(N\) are syzygetic or not.

\Head{\SecKey{3-s4}§ 4.}
As we know, of the \(4^{\varrho}\) functions of the system \(\frac{4^{\varrho}+2^{\varrho}}{2}\) are even and \(\frac{4^{\varrho}-2^{\varrho}}{2}\) odd. We can collect them into \(\varrho+1\) groups, each containing only theta functions of the same parity, on the following principle. We can form, and in many different ways, a series of \(2\varrho+1\) functions
\[\Theta_{1},\quad \Theta_{2},\quad \ldots\quad \Theta_{2\varrho+1}\]
of the same parity, that is, all even or all odd, and such that any three of them are azygetic. We will call such a series a principal series. The members of a principal series are independent in the sense that we cannot denote any one of them by a combination of the remaining indices, or, what comes to the same thing, we cannot form from them an \emph{Abel}ian function that is not a square. But it follows that we can denote all the remaining functions by the odd combinations of the indices \(1\), \(2\), \(\ldots\) \(2\varrho+1\), and that at the same time the combinations of even order of these same elements likewise determine all the half-periods uniquely. It follows at once from the definition of the principal series that all the functions denoted by three primitive indices are again of the same parity as one another, but of the opposite parity to those of the principal series. Combinations of order five again give functions of the same parity as \(\Theta_{1}\), \(\Theta_{2}\) etc. If we add to this that there are more even functions than odd ones, we \NFolio{SC88a}{315}find that a function \(\Theta_{a}\) is even if the order of the combination \(a\equiv\varrho\) or \(\varrho+1 \Mod{4}\), odd otherwise.

In his paper ``Ueber Gruppen von Thetacharakteristiken''\Fn{This Journal, vol. 96.} Mr. \emph{Frobenius} gave the following generalization of this theorem.

Let a syzygetic group of periods of grade \(\nu\) be given
\[0,\quad K,\quad L \text{ etc.}\]
and let \(\Theta_{a}\) be any theta function. Form the series of \(2^{\nu}\) functions
\[\Theta_{a},\quad \Theta_{aK},\quad \Theta_{aL} \text{ etc.}\]
If \(\Theta_{b}\) does not occur in this series, form in the same way the new series
\[\Theta_{b},\quad \Theta_{bK},\quad \Theta_{bL} \text{ etc.}\]
and so on. In this way we finally divide all \(4^{\varrho}\) theta functions into \(2^{2\varrho-\nu}\) groups of \(2^{\nu}\) functions each. Since we have assumed the group to be syzygetic, \(\nu\) is necessarily \(\leqq\varrho\). We therefore put \(\varrho-\nu = \sigma\).

The \(2^{2\varrho-\nu}\) or \(2^{2\sigma+\nu}\) groups in general contain both even and odd functions. But exactly \(4^{\sigma}\) of these groups contain only functions of the same parity, namely \(\frac{4^{\sigma}+2^{\sigma}}{2}\) groups of even functions and \(\frac{4^{\sigma}-2^{\sigma}}{2}\) of odd ones.

We confine ourselves to this system of \(4^{\sigma}\) groups. If
\[\begin{aligned} &\Theta_{a},\quad \Theta_{aK},\quad \text{etc.}, \\ &\Theta_{b},\quad \Theta_{bK},\quad \text{etc.}, \\ &\Theta_{c},\quad \Theta_{cK},\quad \text{etc.} \end{aligned}\]
are three groups of the system, then
\[\Theta_{abc},\quad \Theta_{abcK},\quad \text{etc.}\]
is a fourth in the same system. And if
\[\frac{\Theta_{a}\Theta_{b}}{\Theta_{c}\Theta_{abc}}\]
is an even or an odd function, it remains so when we replace \(\Theta_{a}\), \(\Theta_{b}\), \(\Theta_{c}\) or \(\Theta_{abc}\) by another function belonging to the same group, since, after all, the functions of any one group have the same parity. \NFolio{SC88a}{316}Thus the notions ``azygetic'' and ``syzygetic'' carry over to the groups. We can now form \(2\sigma+1\) groups of the same parity such that any three of them are azygetic. If we denote their first members by
\[\Theta_{1},\quad \Theta_{2},\quad \ldots\quad \Theta_{2\sigma+1}\]
we get the entire system of \(4^{\sigma}\) groups of \(\Theta\) of like parity
\[\Theta_{a},\quad \Theta_{aK},\quad \text{etc.}\]
by taking for \(a\) all combinations of odd order of the elements \(1\), \(2\), \(\ldots\) \(2\sigma+1\). And again such a group contains only even functions if the order of the combination \(a\equiv\sigma\) or \(\sigma+1 \Mod{4}\), and odd functions otherwise\Fn{See § 3 of the paper of \emph{Frobenius} cited above.}.

We will now apply this very general theorem by combining the functions of each group into a product of grade \(\nu\):
\[\Pi_{a} = \Theta_{a}\Theta_{aK}\Theta_{aL}\Theta_{aKL}\ldots.\]
Here too we can transfer the terms ``syzygetic'' and ``azygetic'' from the factors to the products, and likewise the notions of like and unlike parity. If here too we form a principal series of azygetic products of like parity
\[\Pi_{1},\quad \Pi_{2},\quad \ldots\quad \Pi_{2\sigma+1}\]
the arrangement of all \(4^{\sigma}\) functions \(\Pi_{a}\) of the first and second kinds is exactly the same as that of the theta functions of \(\sigma\) variables when we start there from a principal series of the \(\Theta\). For \(\sigma = 1\), hence \(\nu = \varrho-1\), there are three functions of the second kind \(\Pi_{1}\), \(\Pi_{2}\), \(\Pi_{3}\) and one of the first kind \(\Pi_{123}\). For \(\sigma = 2\), \(\nu = \varrho-2\),
\[\Pi_{1},\quad \Pi_{2},\quad \Pi_{3},\quad \Pi_{4},\quad \Pi_{5} \text{ and } \Pi_{12345}\]
are of the first kind, thus products of odd functions, and
\[\Pi_{123},\quad \Pi_{124},\quad \ldots\quad \Pi_{345}\]
are the ten functions of the second kind, which need not vanish when the arguments vanish. And so on. Thus for \(\varrho = 4\) the number of constants of grade three based on a given group of \NFolio{SC88a}{317}periods is three, that of the constants of grade two 10, that of the constants of grade one 36, and finally that of the zero values of the theta functions 136.

For \(\varrho = 3\) a syzygetic group of periods of grade two \((0,\penalty300  K,\penalty300  L,\penalty300  KL)\) has three constants \(\alpha\), \(\beta\), \(\gamma\). We will give the relation between them here, admittedly without proof, though it would be easy enough to give one. It is the same relation that holds between the squares of the three constants of grade one for \(\varrho = 2\), and between the fourth powers of the three constants of grade 0 \(\Theta_{1}(0)\), \(\Theta_{2}(0)\), \(\Theta_{3}(0)\) for \(\varrho = 1\), namely
\[\alpha\pm\beta\pm\gamma = 0.\]
For \(\varrho = 4\) the analogy holds in one special case, whereas in the general case the formula undergoes an essential change.

\Head{\SecKey{3-s5}§ 5.}
In the theory of \emph{Abel}ian functions of three variables, to any group of periods \((0, K)\) of grade one there belong 16 products
\[P_{a} = \Theta_{a}\Theta_{aK}\]
of factors of like parity. Six of these are products of odd \(\Theta\), the rest of even ones.

If we denote five of the six functions of the first kind by the indices 1, 2, 3, 4, 5, they form a principal series.
\[P_{123},\quad P_{124},\quad \ldots\quad P_{345}\]
are the ten functions of the second kind, while \(P_{12345}\) is the sixth function of the first kind. If we also denote this last function by \(P_{6}\), our assumptions are perfectly symmetric in the indices \(1\), \(2\), \(\ldots\) \(6\). For all the functions \(P_{1}\), \(P_{2}\), \(\ldots\) \(P_{6}\) are of the first kind and any three of them are azygetic. The only difference is that we can denote each of the quantities \(P\) by two indices, for example \(P_{123}\) also by \(P_{456}\).

By a very familiar theorem on theta functions of \(\varrho\) arguments, of the functions \(P_{a} = \Theta_{a}\Theta_{aK}\), if we take the two factors to be both even or both odd, only \(2^{\varrho-1}\) are linearly independent. This number drops by one more if we confine ourselves to functions of the first kind, since all of these vanish when the arguments vanish. In our case \(2^{\varrho-1} = 4\). \NFolio{SC88a}{318}Any four of the functions \(P_{1}\), \(\ldots\) \(P_{6}\) must therefore satisfy a homogeneous linear equation with constant coefficients. It is easy to determine these coefficients. Let
\[\EqKey{en-eq-396-1}aP_{4} = a_{1}P_{1}+a_{2}P_{2}+a_{3}P_{3}. \tag{1.}\]
If we divide the equation by \(P_{4}\) and add any half-period \(L\) to the arguments, then by \Go{en-3-s3}{§ 3} this operation takes
\[\frac{P_{1}}{P_{4}} \text{ into } (L|14)\frac{P_{1L}}{P_{4L}},\]
so that equation \Go{en-eq-396-1}{(1.)} passes into
\[aP_{4L} = (L|14)a_{1}P_{1L}+\cdots+(L|34)a_{3}P_{3L} \tag{2.}\]
and setting the arguments equal to zero gives
\[ap_{4L} = (L|14)a_{1}p_{1L}+\cdots+(L|34)a_{3}p_{3L}.\]
If we now take \(L = 23\), we have
\[p_{2L} = p_{3} = 0,\quad p_{3L} = p_{2} = 0\]
since \(P_{2}\) and \(P_{3}\) are functions of the first kind, but
\[p_{4L} = p_{234},\quad p_{1L} = p_{123}\]
so that we get
\[ap_{234} = (23|14)a_{1}p_{123}.\]
We can therefore put
\[a = p_{123},\quad a_{1} = (23|14)p_{234},\quad a_{2} = (31|24)p_{314},\quad a_{3} = (12|34)p_{124}.\]
We thus find
\[\EqKey{en-eq-396-3}p_{123}P_{4} = (23|14)p_{234}P_{1}+\cdots+(12|34)p_{124}P_{3}. \tag{3.}\]

Exactly the same equation holds for the squares of the odd theta functions of two variables, since the assumptions are precisely the same in both cases.

This holds when the arguments vary at will. But if we restrict them to values for which a certain \emph{Abel}ian function vanishes, the quotient of any two odd theta functions splits into two independently varying factors, and we have
\[\frac{\Theta_{m}}{\Theta_{n}} = \frac{\sqrt{u_{m}}}{\sqrt{u_{n}}}\cdot\frac{\sqrt{\overline{u}_{m}}}{\sqrt{\overline{u}_{n}}}. \tag{4.}\]
Here \(u_{m}\) and \(\overline{u}_{m}\) denote homogeneous linear expressions
\[u_{m} = A_{m}\xi+B_{m}\eta+C_{m}\zeta;\quad \overline{u}_{m} = A_{m}\overline{\xi}+B_{m}\overline{\eta}+C_{m}\overline{\zeta}.\]
\NFolio{SC88a}{319}The two systems of variables \(\xi\), \(\eta\), \(\zeta\) and \(\overline{\xi}\), \(\overline{\eta}\), \(\overline{\zeta}\) are independent of one another but satisfy one and the same equation of the fourth order. The coefficients \(A_{m}\), \(B_{m}\), \(C_{m}\) are also those of the initial term in the expansion of \(\Theta_{m}\).

Since \(P_{\alpha}\) is the product of two odd theta functions, we have at the same time
\[\frac{P_{\alpha}}{P_{\beta}} = \frac{w_{\alpha}}{w_{\beta}}\cdot\frac{\overline{w}_{\alpha}}{\overline{w}_{\beta}}\quad (\alpha, \beta = 1, 2, \ldots 6)\]
if by \(w_{\alpha}\), \(\overline{w}_{\alpha}\) we mean the products
\[w_{\alpha} = \sqrt{u_{\alpha}}\sqrt{u_{\alpha K}},\quad \overline{w}_{\alpha} = \sqrt{\overline{u}_{\alpha}}\sqrt{\overline{u}_{\alpha K}}\quad (\alpha = 1, 2, \ldots 6). \tag{5.}\]
Equation \Go{en-eq-396-3}{(3.)} then gives a linear relation between the quantities
\[w_{1}\overline{w}_{1},\quad w_{2}\overline{w}_{2},\quad w_{3}\overline{w}_{3},\quad w_{4}\overline{w}_{4}\]
which we can also read as a linear equation in \(w_{1}\), \(w_{2}\), \(w_{3}\), \(w_{4}\). But as the coefficients then still depend on the arbitrary system of values \(\overline{\xi}\overline{\eta}\overline{\zeta}\), there must already be a linear equation between \(w_{1}\), \(w_{2}\), \(w_{3}\):
\[\EqKey{en-eq-399-6}F_{1}w_{1}+F_{2}w_{2}+F_{3}w_{3} = 0. \tag{6.}\]
To exhibit this equation by itself, let us suppose all six quantities \(w_{\alpha}\) --- the root functions of the second degree belonging to the period \(K\) --- expressed as linear functions of two independent quantities \(x\), \(y\):
\[w_{\alpha} = A_{\alpha}x+B_{\alpha}y\]
and denote the determinants of the coefficients
\[A_{\alpha}B_{\beta}-A_{\beta}B_{\alpha} \text{ by } [\alpha, \beta].\]
Since we can at the same time put
\[\overline{w}_{\alpha} = A_{\alpha}\overline{x}+B_{\alpha}\overline{y}\]
we get a bilinear equation
\[\begin{gathered} (A_{4}x+B_{4}y)(A_{4}\overline{x}+B_{4}\overline{y})p_{123} \\ = (23|14)(A_{1}x+B_{1}y)(A_{1}\overline{x}+B_{1}\overline{y})p_{234}+\cdots+(12|34)(A_{3}x+B_{3}y)(A_{3}\overline{x}+B_{3}\overline{y})p_{124}, \end{gathered}\]
which must hold identically for arbitrary values of \(x\), \(y\), \(\overline{x}\), \(\overline{y}\). If in this identity we put
\[x = B_{3},\quad y = -A_{3};\quad \overline{x} = B_{2},\quad \overline{y} = -A_{2}\]
\NFolio{SC88a}{320}it reduces to the following equation:
\[\EqKey{en-eq-399-7}[4, 2][4, 3]p_{123} = (23|14)[1, 2][1, 3]p_{234} \tag{7.}\]
which, by the symmetry of the assumptions, must hold for every interchange of the indices 1, 2, 3, 4 among themselves and with 5 and 6. This gives us a way to calculate the determinants \([1, 2]\), \([1, 3]\) etc., and with them the coefficients of equation \Go{en-eq-399-6}{(6.)}, for in that equation we can put
\[F_{1} = [2, 3],\quad F_{2} = [3, 1],\quad F_{3} = [1, 2].\]
If we put alongside equation \Go{en-eq-399-7}{(7.)} the one we get by interchanging 2 and 5, and divide the first by the second, we find
\[\frac{p_{123}}{p_{153}}\frac{[4, 2]}{[4, 5]} = (25|14)\frac{p_{234}}{p_{534}}\frac{[1, 2]}{[1, 5]} \tag{8.}\]
since
\[(23|14)(53|14) = (25|14).\]
Here again we interchange 3 and 5 and then multiply by the original equation \Go{en-eq-399-7}{(7.)}. In this way we find
\[\frac{p_{123}p_{125}}{p_{135}}[4, 2]^{2} = \frac{p_{234}p_{254}}{p_{354}}[1, 2]^{2}. \tag{9.}\]
But we can give this last equation the form
\[\EqKey{en-eq-399-10}\frac{[4, 2]^{2}}{p_{421}p_{423}p_{425}p_{426}} = \frac{[1, 2]^{2}}{p_{123}p_{124}p_{125}p_{126}} \tag{10.}\]
since
\[p_{135} = p_{246},\quad p_{354} = p_{126}.\]
This shows clearly that the expression on the right of equation \Go{en-eq-399-10}{(10.)} is independent of every permutation of the indices. Thus if we write down the equation
\[\EqKey{en-eq-399-11}[1, 2]^{2} = Fp_{123}p_{124}p_{125}p_{126} \tag{11.}\]
we can permute the indices 1 to 6 in it as we please without changing the factor \(F\). Formula \Go{en-eq-399-11}{(11.)} thus determines all the determinants \([\alpha, \beta]\) apart from their signs.

We can give equation \Go{en-eq-399-6}{(6.)} the form
\[[2, 3]w_{1}+[3, 1]w_{2}+[1, 2]w_{3} = 0\]
and when we substitute the corresponding values for the determinants we \NFolio{SC88a}{321}can drop the quantity
\[\sqrt{Fp_{123}}\]
as a common factor. This gives
\[w_{1}\sqrt{p_{234}p_{235}p_{236}}\pm w_{2}\sqrt{p_{314}p_{315}p_{316}}\pm w_{3}\sqrt{p_{124}p_{125}p_{126}} = 0. \tag{12.}\]

Since \(K\) is any period and \(w_{1}\), \(w_{2}\), \(w_{3}\) are likewise any three of the six corresponding root functions of the second degree, this equation comprises all the bitangent relations of the curve of the fourth order.

\ShortRule
\Head{\SecKey{3-i403}\HeadMark{3-h403}{Second Section. Search for the Equation That Must Hold Between the Zero Values of the Even Θ, Without Being an Identity, If We Are to Take an Algebraic Equation of Rank 4 as the Basis of the Theory. § 1}Second Section.\NL Search for the Equation That Must Hold Between the Zero Values of the Even \(\Theta\), Without Being an Identity, If We Are to Take an Algebraic Equation of Rank 4 as the Basis of the Theory.\NL § 1.}
As we know, the equation of rank four that leads to the definition of a class of \emph{Abel}ian functions of four variables contains at most nine essential parameters, whereas the number of moduli of periodicity \(\tau_{11}\), \(\tau_{12}\), \(\ldots\) \(\tau_{44}\) is 10. Since we can define the latter as functions of the essential parameters alone, there must be a relation between them. They are therefore not independent of one another.

If, on the other hand, we start from the theta functions and use these to define the \emph{Abel}ian functions of four arguments, we can take the quantities \(\tau\) to be arbitrary apart from a few inequalities. This last class is then more general than the preceding one. It contains one more parameter. For this reason the two cases in question have long been distinguished.

The relation between the moduli of periodicity that holds in the first case cannot be deduced directly from the general properties of the theta series alone. To find it, then, we must call in an assumption borrowed from the algebraic theory. There the arguments first come in as sums of \NFolio{SC88a}{322}integrals:
\[u_{\alpha}=\int\limits_{c}^{x}f_{\alpha}(x)dx+\int\limits_{c'}^{x'}f_{\alpha}(x)dx+\text{ etc.}\quad (\alpha=1, 2, 3, 4).\]

The \emph{Abel}ian functions are algebraic functions of the limits of these integrals, the \(\Theta\) transcendental functions of the same limits. If we let \(x\) and \(c\) vary in the first integral but make the upper and lower limits coincide in all the others, the quotient of two odd \(\Theta\) becomes, as is immediately clear, a symmetric function of \(x\) and \(c\). But besides this it splits into two factors, one depending only on \(x\), the other only on \(c\). Since this holds for any two odd functions \(\Theta_m\), \(\Theta_n\), we can put
\[\frac{\Theta_m}{\Theta_n}=\frac{\Phi_m(x)}{\Phi_n(x)}\cdot\frac{\Phi_m(c)}{\Phi_n(c)}\cdot\]
We determine the form of the expressions \(\Phi_m(x)\) by letting \(x-c\) become infinitely small. These are the so-called root functions of the first degree. --- We can put it this way.

I. \emph{In the special theory, for restricted values of the arguments \(u\), we can represent all quotients of odd theta functions as functions of two independent variables \(x\) and \(c\), symmetric in these variables and splitting into factors.}

Now in the theory of theta functions we meet with a system of homogeneous quadratic equations containing only the odd \(\Theta\). It must be possible to satisfy this system by substituting for each \(\Theta_m\) an expression \(\Phi_m(x)\Phi_m(c)\) of this sort. At any rate this is a very important peculiarity of the system. The investigation that follows shows that this property is not inherent in the system of equations, but holds only if we assume an equation between the zero values of the even theta functions that is not an identity. It follows that

II. \emph{Theorem} I. \emph{does not hold for the general Abelian functions.}

\Head{\SecKey{3-i411}§ 2.}
Of the quadratic equations that hold between the odd theta functions, some are linear relations between the squares of the theta functions, others like relations between the quantities we \NFolio{SC88a}{323}called functions of grade one and denoted by \(P\). We will consider only the latter here. Indeed it is enough to write down a single such linear equation, which of course represents a system of \(21\) equations since we may permute the indices.

Let \(K\) denote any half-period other than \(0\). Then by the theorem of \emph{Frobenius} there are \(64\) functions
\[P_a=\Theta_a\Theta_{aK}\]
that are products of factors of like parity, namely \(28\) products of odd and \(36\) products of even \(\Theta\).

Let us suppose we have formed a principal series
\[P_1,\quad P_2,\quad \ldots\quad P_7.\]
These functions, like those denoted by five primitive indices
\[P_{12345},\quad \ldots\quad P_{34567}\]
are of the first kind. On the other hand, those denoted by three or by all seven indices
\[P_{123},\quad P_{124},\quad \ldots\quad P_{567}\text{ and }P_{1234567}\]
are the \(36\) functions of the second kind.

For convenience in writing, let us introduce one more special symbol for the combination of all the primitive indices:
\[1234567=\varepsilon.\]
Then
\[P_1,\quad P_2,\quad \ldots\quad P_7,\quad P_{12\varepsilon},\quad P_{13\varepsilon},\quad \ldots\quad P_{67\varepsilon}\]
are the \(28\) products of odd functions and
\[P_{123},\quad \ldots\quad P_{567}\text{ and }P_{\varepsilon}\]
the \(36\) products of even functions. As agreed earlier, let us denote the value of a function \(P_m\) when we set the arguments equal to zero by \(p_m\). Then \(p_1\), \(p_2\), \(\ldots\) \(p_7\) and \(p_{12\varepsilon}\), \(\ldots\) \(p_{67\varepsilon}\) are zero, while the remaining \(36\) quantities \(p_{123}\) etc. and \(p_{\varepsilon}\) are different from zero.

Any nine of the \(64\) functions \(P\) satisfy a homogeneous linear equation with constant coefficients. But if we confine ourselves to the \(28\) functions of the first kind, there must be such an equation between any eight of them, since they all vanish when \NFolio{SC88a}{324}the arguments vanish. Thus there must be a linear equation between the seven functions of the principal series and any one of the \(21\) remaining functions of the first kind, say \(P_{67\varepsilon}\). Let it be
\[\EqKey{en-eq-416-1}FP_{67\varepsilon}=\sum_{\alpha=1}^{7}(F_{\alpha}P_{\alpha}).\tag{1.}\]
To determine the coefficients here we add to the arguments a half-period \(L\) which for the present we leave arbitrary. By \Go{en-3-s3}{§ 3} of the first section this changes the quotient
\[\frac{P_{\alpha}}{P_{67\varepsilon}}\]
into
\[(L|\alpha 67\varepsilon)\frac{P_{\alpha L}}{P_{67\varepsilon L}}\]
and hence equation \Go{en-eq-416-1}{(1.)} itself into
\[FP_{67\varepsilon L}=\sum_{\alpha=1}^{7}\{(L|\alpha 67\varepsilon)F_{\alpha}P_{\alpha L}\}.\tag{2.}\]
If we put the arguments equal to zero, it follows that
\[\EqKey{en-eq-416-3}Fp_{67\varepsilon L}=\sum_{\alpha=1}^{7}\{(L|\alpha 67\varepsilon)F_{\alpha}p_{\alpha L}\}.\tag{3.}\]
Now let \(\beta\) be any one of the numbers \(1\), \(2\), \(\ldots\) \(7\). We can then put \(L=\beta\varepsilon\). We have in that case
\[\left\{\begin{aligned}p_{\alpha L}&=p_{\alpha\beta\varepsilon}=0\quad\text{ for }\quad\alpha\lessgtr\beta,\\ &=p_{\varepsilon}\quad\text{ for }\quad\alpha=\beta,\\ p_{67\varepsilon L}&=p_{\beta 67}.\end{aligned}\right.\tag{4.}\]
Thus \Go{en-eq-416-3}{(3.)} gives
\[Fp_{\beta 67}=(\beta\varepsilon|\beta 67\varepsilon)F_{\beta}p_{\varepsilon}\]
and we can therefore put
\[\EqKey{en-eq-416-5}F=p_{\varepsilon};\quad F_{\alpha}=(\alpha\varepsilon|\alpha 67\varepsilon)p_{\alpha 67}\quad (\alpha=1, 2, \ldots 7).\tag{5.}\]
Since for \(\alpha=6\) we have
\[p_{\alpha 67}=p_7=0\]
and likewise for \(\alpha=7\) we have \(p_{\alpha 67}=p_6=0\), the coefficients \(F_6\) and \(F_7\) are zero, the others different from zero. We thus get
\[\EqKey{en-eq-416-6}p_{\varepsilon}P_{67\varepsilon}=\sum_{\alpha=1}^{5}\{(\alpha\varepsilon|\alpha 67\varepsilon)p_{\alpha 67}P_{\alpha}\}.\tag{6.}\]

From equation \Go{en-eq-416-3}{(3.)} we can get a great many relations \NFolio{SC88a}{325}between the quantities \(p\) that occur here as coefficients by taking different period indices for \(L\). Here again it will be enough for us to write down just one of these relations. We put \(L=57\). Then
\[p_{67\varepsilon L}=p_{56\varepsilon}=0\]
and likewise
\[p_{5L}=p_7=0\]
and since \(F_6\) and \(F_7\) are also zero, we get the four-term equation
\[\sum_{\alpha=1}^{4}\{(57|\alpha 67\varepsilon)F_{\alpha}p_{\alpha 57}\}=0.\]
We can multiply the equation by \((57|67)\). We then get the sign \((57|\alpha\varepsilon)\) in place of \((57|\alpha 67\varepsilon)\). But we can replace this by \((\alpha\varepsilon|57)\). For since
\[\frac{\Theta_{\alpha}\Theta_{\varepsilon 57}}{\Theta_{\varepsilon}\Theta_{\alpha 57}}\quad (\alpha=1, 2, 3, 4)\]
is an even \emph{Abel}ian function (\(\Theta_{\varepsilon}\) and \(\Theta_{\alpha 57}\) are even, \(\Theta_{\alpha}\) and \(\Theta_{\varepsilon 57}\) odd \(\Theta\)), \(\Theta_{\varepsilon}\), \(\Theta_{\alpha}\) and \(\Theta_{\varepsilon 57}\) are syzygetic functions and hence \(\alpha\varepsilon\) and \(57\) syzygetic periods. We thus get
\[\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|57)F_{\alpha}p_{\alpha 57}\}=0\]
and on substituting the value of \(F_{\alpha}\) from \Go{en-eq-416-5}{(5.)},
\[\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha 56\varepsilon)p_{\alpha 57}p_{\alpha 67}\}=0.\]
Let us interchange \(5\) and \(7\) in this formula, as we may by the complete symmetry of the assumptions, so that we take
\[\EqKey{en-eq-417-7}\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 56}p_{\alpha 57}\}=0\tag{7.}\]
as our final equation. This is a quadratic equation --- or rather a system of such equations --- between the \(36\) constants of grade one, an equation of the fourth degree between the zero values of the \(\Theta\). But we can also take it as a linear equation between constants of grade two, which will be an advantage in a later investigation.

We add one more remark on the reversal of signs. \(\Theta_1\), \(\Theta_2\) and \(\Theta_{12\varepsilon}\), as factors of \(P_1\), \(P_2\), \(P_{12\varepsilon}\), are odd \NFolio{SC88a}{326}functions, whereas \(\Theta_{\varepsilon}\) is even. Since we can form an \emph{Abel}ian function out of these four theta functions, and this function is odd, \(\Theta_1\), \(\Theta_2\) and \(\Theta_{\varepsilon}\) are azygetic and so are the periods \(1\varepsilon\) and \(2\varepsilon\). Hence
\[\EqKey{en-eq-418-8}(1\varepsilon|2\varepsilon)=-(2\varepsilon|1\varepsilon).\tag{8.}\]
These signs are therefore alternating. Now from the simple alternating signs we can make up the others, \((12|3\varepsilon)\), \((12|34)\) etc. For example,
\[\begin{aligned}(12|3\varepsilon)&=(1\varepsilon|3\varepsilon)(2\varepsilon|3\varepsilon),\\ (12|34)&=(1\varepsilon|3\varepsilon)(1\varepsilon|4\varepsilon)(2\varepsilon|3\varepsilon)(2\varepsilon|4\varepsilon).\end{aligned}\]
From these we get by \Go{en-eq-418-8}{(8.)} the relations between the signs
\[\begin{aligned}(12|3\varepsilon)&=(3\varepsilon|12),\\ (12|34)&=(34|12)\end{aligned}\]
and others like them, which now need no separate proof.

Here and in what follows, for the reason already given, each of the equations we have written down must also hold under any permutation of the seven indices, so that each represents a whole system at once.

\Head{§ 3.}
Equations \Go{en-eq-416-6}{(6.)} and \Go{en-eq-417-7}{(7.)} of the preceding section are general, that is, they hold without any restriction on the arguments \(u\) or the moduli of periodicity \(\tau\). But we now make the assumption we stated in \Go{en-3-i403}{§ 1} of this section. We assume that the quotients of odd theta functions split into root functions:
\[\frac{\Theta_m}{\Theta_n}=\frac{\Phi_m(x)}{\Phi_n(x)}\cdot\frac{\Phi_m(x')}{\Phi_n(x')}\tag{1.}\]
where \(x\) and \(x'\) are variables. The arguments \(u\) are then certainly no longer independent variables.

If we then form the root functions of the second degree
\[\left\{\begin{aligned}\Phi_m(x)\Phi_{mK}(x)&=w_m,\\ \Phi_m(x')\Phi_{mK}(x')&=w_m',\end{aligned}\right.\tag{2.}\]
on the assumption that \(m\) and \(mK\) are indices of odd theta functions, the quotient of two functions of the first kind becomes
\[\frac{P_m}{P_n}=\frac{w_m}{w_n}\cdot\frac{w_m'}{w_n'}\cdot\tag{3.}\]
\NFolio{SC88a}{327}Thus we have here \(28\) root functions of the second degree
\[\EqKey{en-eq-422-4}w_1,\quad w_2,\quad \ldots\quad w_7;\quad w_{12\varepsilon},\quad \ldots\quad w_{67\varepsilon}\tag{4.}\]
belonging to the period \(K\). Since equation \Go{en-eq-416-6}{(6.)} is homogeneous, we can replace each \(P\) directly by the product of the corresponding root functions:
\[\EqKey{en-eq-422-5}p_{\varepsilon}w_{67\varepsilon}w_{67\varepsilon}'=\sum_{\alpha=1}^{5}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 67}w_{\alpha}w_{\alpha}'\}.\tag{5.}\]
Since \(x'\) is independent of \(x\), we can read this equation as a linear relation between the quantities \(w\). We assume that no three of these quantities already satisfy a homogeneous linear equation with constant coefficients. Then any four of them must certainly satisfy such an equation. We can therefore think of the \(28\) functions of the series \Go{en-eq-422-4}{(4.)} as expressed in terms of three quantities \(\xi\), \(\eta\), \(\zeta\) by linear functions with constant coefficients
\[w_m=A_m\xi+B_m\eta+C_m\zeta\tag{6.}\]
where \(\xi\), \(\eta\), \(\zeta\) themselves satisfy no linear equation and the determinants
\[\begin{vmatrix}A_m&B_m&C_m\\ A_n&B_n&C_n\\ A_r&B_r&C_r\end{vmatrix}=[m, n, r]\tag{7.}\]
formed from the coefficients of any three expressions are different from zero.

Since the quantities \(w_m'\) are the same functions of \(x'\) as the \(w_m\) are of \(x\), we likewise put
\[w_m'=A_m\xi'+B_m\eta'+C_m\zeta'\tag{8.}\]
and on substituting these expressions equation \Go{en-eq-422-5}{(5.)} must become an identity, since it is linear in each of the two systems of linearly independent variables. From now on we take it as an identity and can accordingly give \(\xi\), \(\eta\), \(\zeta\), \(\xi'\), \(\eta'\), \(\zeta'\) arbitrary values.

The determinants \([m, n, r]\) are at the same time the coefficients of the equations connecting any four of the \(28\) linear expressions \(w_m\). We have identically
\[[m, n, r]w_p=[p, n, r]w_m+[p, r, m]w_n+[p, m, n]w_r.\tag{9.}\]
\NFolio{SC88a}{328}If we set \(w_n\) and \(w_r\) equal to zero, we can at the same time, by this formula, take
\[w_p=[p, n, r]\]
for all the remaining indices.

\Head{§ 4.}
We now deduce from the identity \Go{en-eq-422-5}{(5.)} three different relations between the determinants \([m, n, r]\) and the \(36\) quantities \(p\).

I. First we put
\[w_2=0,\quad w_3=0,\quad w_4'=0,\quad w_5'=0\]
and accordingly
\[w_{67\varepsilon}=[67\varepsilon, 2, 3],\quad w_{67\varepsilon}'=[67\varepsilon, 4, 5],\quad w_1=[1, 2, 3],\quad w_1'=[1, 4, 5].\]
We thus get the equation
\[\EqKey{en-eq-427-1}p_{\varepsilon}[67\varepsilon, 2, 3][67\varepsilon, 4, 5]=(1\varepsilon|1\varepsilon 67)p_{167}[1, 2, 3][1, 4, 5].\tag{1.}\]
To draw a conclusion from this, let us for the moment keep \(6\) and \(7\) fixed, so that only \(1\), \(2\), \(3\), \(4\), \(5\) may be interchanged, and on this assumption write for short
\[\EqKey{en-eq-427-2}[67\varepsilon, 2, 3]=[2, 3],\quad p_{167}=\pi_1,\quad (1\varepsilon|1\varepsilon 67)=\delta_1.\tag{2.}\]
We then have
\[\EqKey{en-eq-427-3}p_{\varepsilon}[2, 3][4, 5]=\delta_1\pi_1[1, 2, 3][1, 4, 5].\tag{3.}\]
Here we interchange \(5\) and \(1\) and take the quotient of the two equations:
\[\frac{[4, 5]}{[4, 1]}=-\delta_1\delta_5\frac{\pi_1}{\pi_5}\frac{[1, 2, 3]}{[5, 2, 3]}\cdot\]
Similarly,
\[\EqKey{en-eq-427-4}\frac{[4, 5]}{[4, 2]}=-\delta_2\delta_5\frac{\pi_2}{\pi_5}\frac{[2, 1, 3]}{[5, 1, 3]}\tag{4.}\]
\[\EqKey{en-eq-427-5}\frac{[2, 4]}{[2, 3]}=-\delta_3\delta_4\frac{\pi_3}{\pi_4}\frac{[3, 5, 1]}{[4, 5, 1]}\tag{5.}\]
hence, on multiplying \Go{en-eq-427-3}{(3.)}, \Go{en-eq-427-4}{(4.)}, \Go{en-eq-427-5}{(5.)},
\[\EqKey{en-eq-427-6}p_{\varepsilon}[4, 5]^2=\delta_1\delta_2\delta_3\delta_4\delta_5\frac{\pi_1\pi_2\pi_3}{\pi_4\pi_5}[1, 2, 3]^2.\tag{6.}\]
The product of the signs
\[\delta_1\delta_2\delta_3\delta_4\delta_5=\Delta\]
\NFolio{SC88a}{329}has the value \(+1\). For we have
\[\delta_1=(1\varepsilon|1\varepsilon 67)=(1\varepsilon|2345)=(1\varepsilon|2\varepsilon)(1\varepsilon|3\varepsilon)(1\varepsilon|4\varepsilon)(1\varepsilon|5\varepsilon).\]
Since the individual signs are alternating, \(\Delta\) splits up in this way into a product of \(20\) factors which in pairs give \(-1\). Thus \(\Delta=+1\).

Returning now to the original notation, we have the formula
\[\EqKey{en-eq-428-7}\frac{[\varepsilon 67, 4, 5]^2}{[1, 2, 3]^2}=\frac{p_{167}p_{267}p_{367}}{p_{\varepsilon}p_{467}p_{567}}\cdot\tag{7.}\]

II. We now set the quantities
\[w_3,\quad w_4,\quad w_3',\quad w_5'\]
equal to zero and accordingly put
\[w_m=[m, 3, 4],\quad w_m'=[m, 3, 5]\]
so that three terms of equation \Go{en-eq-422-5}{(5.)} of the preceding section drop out. This gives us first
\[p_{\varepsilon}[\varepsilon 67, 3, 4][\varepsilon 67, 3, 5]=\sum_{\alpha=1}^{2}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 67}[\alpha, 3, 4][\alpha, 3, 5]\}.\tag{8.}\]
To simplify this equation we use the same abbreviations as before. Thus we write
\[\EqKey{en-eq-429-9}p_{\varepsilon}[3, 4][3, 5]=\sum_{\alpha=1}^{2}\{\delta_{\alpha}\pi_{\alpha}[\alpha, 3, 4][\alpha, 3, 5]\}.\tag{9.}\]
Now by \Go{en-eq-427-4}{(4.)},
\[\frac{[3, 4]}{[3, 5]}=-\delta_4\delta_5\frac{\pi_5}{\pi_4}\frac{[5, 1, 2]}{[4, 1, 2]}\]
and by \Go{en-eq-427-6}{(6.)},
\[p_{\varepsilon}[3, 5]^2=\delta_1\delta_2\delta_3\delta_4\delta_5\frac{\pi_1\pi_2\pi_4}{\pi_3\pi_5}[4, 1, 2]^2\]
hence
\[p_{\varepsilon}[3, 4][3, 5]=-\delta_1\delta_2\delta_3\frac{\pi_1\pi_2}{\pi_3}[1, 2, 4][1, 2, 5].\]
If we substitute this for the expression on the left of equation \Go{en-eq-429-9}{(9.)} and divide the equation by \(\delta_1\delta_2\pi_1\pi_2\), it becomes symmetric in the indices \(1\), \(2\), \(3\). We get
\[\frac{\delta_2}{\pi_2}[1, 3, 4][1, 3, 5]+\frac{\delta_1}{\pi_1}[2, 3, 4][2, 3, 5]+\frac{\delta_3}{\pi_3}[1, 2, 4][1, 2, 5]=0\]
\NFolio{SC88a}{330}or
\[\EqKey{en-eq-429-10}\sum_{\alpha=1}^{3}\left\{(\alpha\varepsilon|\alpha\varepsilon 67)\frac{[\beta, \gamma, 4][\beta, \gamma, 5]}{p_{\alpha 67}}\right\}=0\tag{10.}\]
where in each term of the sum \(\beta\), \(\gamma\) denote the two numbers other than \(\alpha\) in the series \(1\), \(2\), \(3\).

III. Finally we set
\[w_{67\varepsilon},\quad w_5,\quad \overline{w}_{67\varepsilon},\quad \overline{w}_5\]
equal to zero and accordingly put
\[w_{\alpha}=\overline{w}_{\alpha}=[\alpha, 5, 67\varepsilon].\]
On this assumption only two terms vanish and the rest become squares. We get
\[\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 67}[\alpha, 5, 67\varepsilon]^2\}=0.\tag{11.}\]

If now, much as before, we denote by \(\beta\), \(\gamma\), \(\delta\) the three numbers other than \(\alpha\) in the series \(1\), \(2\), \(3\), \(4\), then by \Go{en-eq-428-7}{(7.)} we have
\[[\alpha, 5, 67\varepsilon]^2=\frac{p_{\beta 67}p_{\gamma 67}p_{\delta 67}}{p_{\varepsilon}p_{\alpha 67}p_{567}}[\beta, \gamma, \delta]^2.\]
Substituting this and dividing the equation by
\[\frac{p_{167}p_{267}p_{367}p_{467}}{p_{\varepsilon}p_{567}}\]
gives
\[\EqKey{en-eq-431-12}\sum_{\alpha=1}^{4}\left\{(\alpha\varepsilon|\alpha\varepsilon 67)\frac{[\beta, \gamma, \delta]^2}{p_{\alpha 67}}\right\}=0.\tag{12.}\]
Since our further conclusions rest on these relations between the determinants and the coefficients \(p\), we collect in a single system the equations we will use in the investigation that follows, namely \Go{en-eq-427-1}{(1.)}, \Go{en-eq-428-7}{(7.)}, \Go{en-eq-429-10}{(10.)} and \Go{en-eq-431-12}{(12.)} of this section and relation \Go{en-eq-417-7}{(7.)} of \Go{en-3-i411}{§ 2}, and we put the formula we found last at the head, as the most important:
\[\EqKey{en-eq-431-A}\left\{\begin{aligned}\text{I.}\quad &\sum_{\alpha=1}^{4}\left\{(\alpha\varepsilon|\alpha\varepsilon 67)\frac{[\beta, \gamma, \delta]^2}{p_{\alpha 67}}\right\}=0,\\ \text{II.}\quad &\sum_{\alpha=1}^{4}\left\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 56}p_{\alpha 57}\right\}=0,\\ \text{III.}\quad &\frac{[67\varepsilon, 4, 5]^2}{[1, 2, 3]^2}=\frac{p_{167}p_{267}p_{367}}{p_{\varepsilon}p_{467}p_{567}},\\ \text{IV.}\quad &\sum_{\alpha=1}^{3}\left\{(\alpha\varepsilon|\alpha\varepsilon 67)\frac{[\beta, \gamma, 4][\beta, \gamma, 5]}{p_{\alpha 67}}\right\}=0,\\ \text{V.}\quad &p_{\varepsilon}[67\varepsilon, 2, 3][67\varepsilon, 4, 5]=(1\varepsilon|1\varepsilon 67)p_{167}[1, 2, 3][1, 4, 5].\end{aligned}\right.\tag{\(A\).}\]

\NFolio{SC88a}{331}\Head{\SecKey{3-i432}§ 5.}
We now introduce \(35\) quantities
\[\Phi_{123},\quad \Phi_{124},\quad \Phi_{234},\quad \ldots\quad \Phi_{567}\]
by the equation
\[\frac{[1, 2, 3]^2}{p_{\varepsilon}p_{456}p_{457}p_{467}p_{567}}=\Phi_{123}\tag{1.}\]
which is to hold for every permutation of the indices \(1\) to \(7\). By this definition we can replace, in the first equation of the system \Go{en-eq-431-A}{(\(A\).)},
\[[\beta, \gamma, \delta]^2\text{ by }p_{\varepsilon}p_{\alpha 56}p_{\alpha 57}p_{\alpha 67}p_{567}\Phi_{\beta\gamma\delta}.\]
If in the resulting equation we further interchange \(5\) with \(6\) and with \(7\), we get the following system:
\[\left\{\begin{aligned}&\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 56}p_{\alpha 57}\Phi_{\beta\gamma\delta}\}=0,\\ &\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 75)p_{\alpha 67}p_{\alpha 65}\Phi_{\beta\gamma\delta}\}=0,\\ &\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 56)p_{\alpha 75}p_{\alpha 76}\Phi_{\beta\gamma\delta}\}=0.\end{aligned}\right.\tag{2.}\]
Here we have three homogeneous linear equations between the four quantities \(\Phi_{234}\), \(\Phi_{341}\), \(\Phi_{412}\), \(\Phi_{123}\). In each the sum of the coefficients is \(0\), as we see from formula (II.) of the same system. Let
\[a_1,\quad a_2,\quad a_3,\quad a_4;\quad b_1,\quad \ldots\quad b_4;\quad c_1,\quad \ldots\quad c_4\]
be the coefficients of these equations and \(x_1\), \(x_2\), \(x_3\), \(x_4\) the four quantities \(\Phi_{234}\), \(\ldots\) \(\Phi_{123}\). Then from
\[\begin{aligned}a_1x_1+a_2x_2+a_3x_3+a_4x_4&=0,\\ a_1+a_2+a_3+a_4&=0\end{aligned}\]
it follows that
\[a_1(x_1-x_4)+a_2(x_2-x_4)+a_3(x_3-x_4)=0\]
and likewise
\[\begin{aligned}b_1(x_1-x_4)+b_2(x_2-x_4)+b_3(x_3-x_4)&=0,\\ c_1(x_1-x_4)+c_2(x_2-x_4)+c_3(x_3-x_4)&=0.\end{aligned}\]
Hence
\[x_1=x_2=x_3=x_4\tag{3.}\]
unless the determinant \NFolio{SC88a}{332}\[\begin{vmatrix}a_1&a_2&a_3\\ b_1&b_2&b_3\\ c_1&c_2&c_3\end{vmatrix}=D\tag{4.}\]
has the value \(0\). But we can rule out the assumption that such a determinant vanishes, at least in the case where we base the definition of the \emph{Abel}ian functions on an equation of rank four containing nine essential constants. To show this we transform the expression \(D\).

Both \(b_1\) and \(c_1\) contain the factor \(p_{167}\). Thus
\[D=a_1\begin{vmatrix}b_2&b_3\\ c_2&c_3\end{vmatrix}+p_{167}\cdot G\]
where \(G\) denotes a polynomial in the zero values of the theta functions. Further, \(b_2\), \(c_2\) have the common factor \(p_{267}\), \(b_3\) and \(c_3\) contain \(p_{367}\), and \(a_1=\pm p_{156}p_{157}\). Hence
\[D=\pm p_{156}p_{157}p_{267}p_{367}\Delta+p_{167}G\tag{5.}\]
where
\[\Delta=\begin{vmatrix}(2\varepsilon|2\varepsilon 75)p_{256}&(3\varepsilon|3\varepsilon 75)p_{356}\\ (2\varepsilon|2\varepsilon 56)p_{257}&(3\varepsilon|3\varepsilon 56)p_{357}\end{vmatrix}\]
so that
\[\Delta=\pm(p_{256}p_{357}-(23|67)p_{356}p_{257}).\tag{6.}\]
--- Now the equation
\[(1\varepsilon|1\varepsilon 67)p_{156}p_{157}+\cdots+(4\varepsilon|4\varepsilon 67)p_{456}p_{457}=0\]
rested solely on the assumption that the functions \(P_1\), \(P_2\), \(\ldots\) \(P_7\) form a principal series. If we choose other fundamental functions satisfying the same conditions
\[P_{\alpha},\quad P_{\beta},\quad P_{\gamma},\quad P_{\delta},\quad P_{\varkappa},\quad P_{\lambda},\quad P_{\mu}\]
we can equally well denote all \(64\) functions \(P\) by combinations of these indices. And then we must likewise have
\[\EqKey{en-eq-434-7}\left\{\begin{aligned}&(\alpha\varepsilon'|\alpha\varepsilon'\lambda\mu)p_{\alpha\varkappa\lambda}p_{\alpha\varkappa\mu}+(\beta\varepsilon'|\beta\varepsilon'\lambda\mu)p_{\beta\varkappa\lambda}p_{\beta\varkappa\mu}\\ &+(\gamma\varepsilon'|\gamma\varepsilon'\lambda\mu)p_{\gamma\varkappa\lambda}p_{\gamma\varkappa\mu}+(\delta\varepsilon'|\delta\varepsilon'\lambda\mu)p_{\delta\varkappa\lambda}p_{\delta\varkappa\mu}=0\end{aligned}\right.\tag{7.}\]
if by \(\varepsilon'\) we understand the combination of the seven indices \(\alpha\) to \(\mu\).

Now we get a second such principal series if we give the \NFolio{SC88a}{333}indices \(\alpha\) to \(\mu\) the following values:
\[\EqKey{en-eq-435-8}\alpha=3,\quad \beta=2,\quad \gamma=46\varepsilon,\quad \delta=16\varepsilon,\quad \varkappa=56\varepsilon,\quad \lambda=23\varepsilon,\quad \mu=76\varepsilon.\tag{8.}\]
Then
\[\EqKey{en-eq-435-9}\varepsilon'=1457\varepsilon=236.\tag{9.}\]
For all these indices denote functions of the first kind. But combining three of them always gives either a three-element combination or the index \(\varepsilon\), thus always an index denoting a function of the second kind. So again we get a principal series. Hence under the assumptions \Go{en-eq-435-8}{(8.)} equation \Go{en-eq-434-7}{(7.)} must hold. --- Now from \Go{en-eq-435-8}{(8.)} and \Go{en-eq-435-9}{(9.)} it follows that
\[\alpha\varepsilon'=26,\quad \alpha\varepsilon'\lambda\mu=37,\quad \alpha\varkappa\lambda=256,\quad \alpha\varkappa\mu=357\]
hence
\[(\alpha\varepsilon'|\alpha\varepsilon'\lambda\mu)p_{\alpha\varkappa\lambda}p_{\alpha\varkappa\mu}=(26|37)p_{256}p_{357}.\]
If we transform the remaining terms of equation \Go{en-eq-434-7}{(7.)} in the same way, we get
\[\EqKey{en-eq-435-10}\left\{\begin{aligned}&(26|37)p_{256}p_{357}+(36|27)p_{356}p_{257}\\ &+(1567|1523)p_{167}p_{123}+(4567|4523)p_{467}p_{423}=0;\end{aligned}\right.\tag{10.}\]
or
\[\pm\Delta=p_{256}p_{357}-(23|67)p_{356}p_{257}=\pm p_{167}p_{123}\pm p_{467}p_{423}.\]
We can combine the one term of the expression on the right that contains the factor \(p_{167}\) with \(p_{167}G\) and so get
\[D=\pm p_{234}p_{267}p_{367}p_{467}p_{156}p_{157}+\overline{G}\cdot p_{167}\tag{11.}\]
where \(\overline{G}\) too denotes a polynomial in the quantities \(p\).

This representation shows in the first place that \(D\) is not identically zero. For otherwise, if we assumed that a factor of \(p_{167}\), that is, the zero value of \emph{one} even theta function, vanishes, it would follow that at least one other even theta function vanishes when the arguments vanish.

This is incorrect in the general theory. It is not even true in the special theory based on an equation of rank four. For in his paper ``Ueber einige besondere Ausnahmefälle der \emph{Abel}schen Functionen''\Fn{Math. Annalen, vol. 13.} Mr. \emph{Weber} has shown that we may assume that any \NFolio{SC88a}{334}one of the even theta functions vanishes when the arguments vanish, without having to conclude that the zero value of a second one vanishes. Of the two equations of the second and third degrees that hold between the derivatives of the integrals of the first kind, the former reduces in this case to the equation of a cone.

Thus neither in the general case, where we take the moduli of periodicity \(\tau\) to be independent quantities, nor in the special case, where they are functions of the nine essential parameters of an equation of rank four, can a determinant such as the one we have denoted by \(D\) vanish. It follows that the four quantities \(\Phi_{234}\), \(\ldots\) \(\Phi_{123}\) must be equal to one another.

Since this holds also for every permutation of the indices, all \(35\) quantities \(\Phi_{\alpha\beta\gamma}\) must have the same value, which we now denote by \(\Phi\).

\Head{\SecKey{3-s6}§ 6.}
To the formulas of the system \Go{en-eq-431-A}{(\(A\).)} we now add a new fundamental equation:
\[[1, 2, 3]^2=\Phi p_{\varepsilon}p_{456}p_{457}p_{467}p_{567}.\tag{1.}\]
This takes the place of equation I. of the system. By introducing this expression we can also write equation III. in another form. At the same time we modify the remaining equations by introducing a new notation for the determinants. We make the expression \([1, 2, 3]\) symmetric in the indices \(1\), \(2\), \(3\) by multiplying it by the three alternating signs
\[(1\varepsilon|2\varepsilon),\quad (1\varepsilon|3\varepsilon),\quad (2\varepsilon|3\varepsilon).\]
Let \(F_{123}\) denote the determinant taken with this sign:
\[F_{123}=(1\varepsilon|2\varepsilon)(1\varepsilon|3\varepsilon)(2\varepsilon|3\varepsilon)[1, 2, 3].\tag{2.}\]
In the same way we put
\[[67\varepsilon, 4, 5]=(4\varepsilon|5\varepsilon)[67\varepsilon; 45].\tag{3.}\]
We then get the following modified system: \NFolio{SC88a}{335}\[\EqKey{en-eq-441-B}\left\{\begin{aligned}\text{I.}\quad &F_{123}^{2}=\Phi p_{\varepsilon}p_{456}p_{457}p_{467}p_{567},\\ \text{II.}\quad &[67\varepsilon; 45]^2=\Phi p_{167}p_{267}p_{367}p_{456}p_{457},\\ \text{III.}\quad &p_{\varepsilon}[67\varepsilon; 23][67\varepsilon; 45]=p_{167}F_{123}F_{145},\\ \text{IV.}\quad &\sum_{\alpha=1}^{3}\left\{(\alpha\varepsilon|\beta\gamma)\frac{F_{\beta\gamma 4}F_{\beta\gamma 5}}{p_{\alpha 67}}\right\}=0,\\ \text{V.}\quad &\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 56}p_{\alpha 57}\}=0.\end{aligned}\right.\tag{\(B\).}\]
Apart from the sign, equation III. already follows from I. and II.

Equations III. and IV. now have different signs from the original V. and IV. in the system \Go{en-eq-431-A}{(\(A\).)}. It is easy to see that the new signs are right. --- First, in equation III. we have
\[F_{123}F_{145}=(1\varepsilon|2345)(2\varepsilon|3\varepsilon)(4\varepsilon|5\varepsilon)[1, 2, 3][1, 4, 5]\]
and \(2345\) equals \(1\varepsilon 67\).

Further, in equation IV. we have
\[\begin{aligned}F_{\beta\gamma 4}F_{\beta\gamma 5}&=(\beta\gamma|45)[\beta, \gamma, 4][\beta, \gamma, 5],\\ (\beta\gamma|45)&=(\alpha\varepsilon|45)(\alpha\beta\gamma\varepsilon|45),\end{aligned}\]
hence
\[\begin{aligned}(\alpha\varepsilon|\beta\gamma)(\beta\gamma|45)&=(\alpha\beta\gamma\varepsilon|45)(\alpha\varepsilon|\beta\gamma 45)\\ &=(\alpha\beta\gamma\varepsilon|45)(\alpha\varepsilon|\alpha\varepsilon 67);\end{aligned}\]
and since we can drop \((\alpha\beta\gamma\varepsilon|45)\) as a common factor, the two formulas agree.

This arrangement already brings out the complete agreement with the theory of \emph{Abel}ian functions of three arguments. All the equations of the system \Go{en-eq-441-B}{(\(B\).)} hold also if we take \(p_m\) to mean the square of the zero value of an even theta function of three arguments, and \(A_m\), \(B_m\), \(C_m\) the coefficients of the first term in the expansion of one of the \(28\) odd ones in homogeneous functions of the variables. It is therefore natural that the conclusions we draw in this section from the system \Go{en-eq-441-B}{(\(B\).)} should also correspond exactly to familiar theorems.

To begin with, I. and II. determine, apart from their signs, the coefficients of the equations that hold between the root functions of the second degree
\[w_1=\Phi_1(x)\Phi_{1K}(x),\quad \ldots\quad w_{67\varepsilon}=\Phi_{67\varepsilon}(x)\Phi_{67\varepsilon K}(x).\]
\NFolio{SC88a}{336}By the definition of the expressions \([m, n, r]\) we have
\[\sum_{\alpha=1}^{4}\{\pm[\beta, \gamma, \delta]w_{\alpha}\}=0\]
or
\[\sum_{\alpha=1}^{4}\{\pm F_{\beta\gamma\delta}w_{\alpha}\}=0\]
and likewise
\[F_{123}w_{67\varepsilon}=\sum_{\alpha=1}^{3}\{\pm[67\varepsilon; \beta\gamma]w_{\alpha}\}.\]

If we substitute the values of the determinant expressions, we get
\[\sum_{\alpha=1}^{4}\{\pm\sqrt{p_{\alpha 56}p_{\alpha 57}p_{\alpha 67}}w_{\alpha}\}=0\tag{4.}\]
and
\[\sqrt{p_{\varepsilon}p_{456}p_{457}}w_{67\varepsilon}=\sum_{\alpha=1}^{3}\{\pm\sqrt{p_{\alpha 67}p_{\beta\gamma 6}p_{\beta\gamma 7}}w_{\alpha}\}.\tag{5.}\]

We can replace the quantities \(p_{\alpha\beta\gamma}\) and so also the coefficients of this last equation by expressions formed rationally from the seven systems of values \(A_{\alpha}\), \(B_{\alpha}\), \(C_{\alpha}\) \((\alpha=1, 2, \ldots 7)\). Formula I. in \Go{en-eq-441-B}{(\(B\).)} defines a system of \(35\) equations with which we can determine the \(35\) quantities \(p_{\alpha\beta\gamma}\). We have the following inversion of the formula.

If we denote by \(\Pi\) the product of all \(35\) quantities \(p_{\alpha\beta\gamma}\) and by \(\Pi_{\varkappa}\) the product of the \(15\) quantities \(p_m=p_{\varkappa\alpha\beta}\) for which the combination \(m\) contains the element \(\varkappa\), then
\[p_{123}^{2}=\frac{\Pi}{\Phi^3p_{\varepsilon}^{3}}\frac{F_{456}^{2}F_{457}^{2}F_{467}^{2}F_{567}^{2}}{\Pi_1\Pi_2\Pi_3F_{123}^{2}}\cdot\tag{6.}\]
To prove this equation we need only substitute for the five quantities \(F^2\) their values given by I.

It follows that
\[\EqKey{en-eq-449-7}p_{123}=R\cdot\frac{F_{456}F_{457}F_{467}F_{567}}{\sqrt{\Pi_1\Pi_2\Pi_3}F_{123}}\tag{7.}\]
where \(R\) denotes a factor independent of the indices whose sign we can choose at will. The sign of \(\sqrt{\Pi_1\Pi_2\Pi_3}\), on the other hand, is determined by this formula.

\NFolio{SC88a}{337}In equation (IV.) of the system we can now replace \(p_{\alpha 67}\) by
\[R\frac{F_{\beta\gamma 4}F_{\beta\gamma 5}F_{\beta 45}F_{\gamma 45}}{\sqrt{\Pi_{\alpha}\Pi_6\Pi_7}F_{\alpha 67}}\]
and the equation becomes
\[\sum_{\alpha=1}^{3}\{(\alpha\varepsilon|\beta\gamma)\sqrt{\Pi_{\alpha}\Pi_6\Pi_7}F_{\alpha 67}F_{\alpha 45}\}=0.\tag{8.}\]
Clearly the equation we get from this one by interchanging \(45\) and \(67\) must be identical with it, that is, the signs of the radicals must be such that we always have
\[\frac{\sqrt{\Pi_1\Pi_6\Pi_7}}{\sqrt{\Pi_2\Pi_6\Pi_7}}=\frac{\sqrt{\Pi_1\Pi_4\Pi_5}}{\sqrt{\Pi_2\Pi_4\Pi_5}}.\]
But this says nothing more than that we must be able to choose the signs of \(\sqrt{\Pi_1}\), \(\sqrt{\Pi_2}\), \(\ldots\) \(\sqrt{\Pi_7}\) so that in general
\[\sqrt{\Pi_{\alpha}\Pi_{\beta}\Pi_{\gamma}}=\sqrt{\Pi_{\alpha}}\sqrt{\Pi_{\beta}}\sqrt{\Pi_{\gamma}}.\tag{9.}\]
Thus
\[\EqKey{en-eq-450-10}\sum_{\alpha=1}^{3}\{(\alpha\varepsilon|\beta\gamma)\sqrt{\Pi_{\alpha}}F_{\alpha 45}F_{\alpha 67}\}=0.\tag{10.}\]
If we interchange \(4\) and \(6\) here, we get a second equation which together with the first determines the ratio of \(\sqrt{\Pi_1}\) to \(\sqrt{\Pi_2}\) rationally in terms of the quantities \(A_{\alpha}B_{\alpha}C_{\alpha}\). We can put
\[(\alpha\varepsilon|\gamma\varepsilon)(4\varepsilon|6\varepsilon)(5\varepsilon|7\varepsilon)\{F_{\alpha 45}F_{\alpha 67}F_{\gamma 65}F_{\gamma 47}-F_{\gamma 45}F_{\gamma 67}F_{\alpha 65}F_{\alpha 47}\}=G_{\beta}.\tag{11.}\]
Then \(G_{\beta}\) is the quadratic determinant whose vanishing expresses the condition that the points other than \(A_{\beta}B_{\beta}C_{\beta}\) in the series \(A_1B_1C_1\ldots A_7B_7C_7\) lie on a conic. We have multiplied it by a product of alternating signs so chosen as to make it symmetric in all six indices other than \(\beta\), so that \(\beta\) alone will serve to denote it.

From \Go{en-eq-450-10}{(10.)} it then follows that
\[\sqrt{\Pi_1}G_2-\sqrt{\Pi_2}G_1=0\]
or
\[\sqrt{\Pi_1}=cG_1\tag{12.}\]
where \(c\) again denotes a factor independent of the indices.

We can now replace the expression on the right of equation \Go{en-eq-449-7}{(7.)} by the rational expression \NFolio{SC88a}{338}\[\frac{R}{c^3}\frac{F_{456}F_{457}F_{467}F_{567}}{G_1G_2G_3F_{123}}\]
hence, if we put
\[\frac{R}{c^3}=p_{\varepsilon}G_1G_2G_3G_4G_5G_6G_7\cdot s\]
we have
\[\frac{p_{123}}{p_{\varepsilon}}=\frac{sG_4G_5G_6G_7F_{456}F_{457}F_{467}F_{567}}{F_{123}}\cdot\tag{13.}\]
Accordingly we also have
\[\frac{p_{167}}{p_{\varepsilon}}=s\cdot\frac{G_2G_3F_{234}F_{235}G_4G_5F_{452}F_{453}}{F_{167}}\]
and we can thus give equation (III.) of the system \Go{en-eq-441-B}{(\(B\).)} the following form:
\[\left\{\begin{aligned}&\frac{[67\varepsilon; 23]}{G_2G_3F_{231}F_{234}F_{235}F_{267}F_{367}}\cdot\frac{[67\varepsilon; 45]}{G_4G_5F_{451}F_{452}F_{453}F_{467}F_{567}}\\ &\quad=\frac{s}{F_{167}F_{267}F_{367}F_{467}F_{567}}=\frac{s}{F_{67}},\end{aligned}\right.\tag{14.}\]
where for brevity \(F_{67}\) denotes the product of the five factors \(F_{\alpha 67}\).

In this form of the equation we see at once that the two factors making up the expression on the left must have values independent of any permutation of the indices \(1\), \(2\), \(3\), \(4\), \(5\). The two factors must therefore also be equal. Hence
\[[67\varepsilon; 23]=\sqrt{\frac{s}{F_{67}}}G_2G_3F_{231}F_{234}F_{235}F_{267}F_{367}.\tag{15.}\]
But we have identically
\[F_{123}w_{67\varepsilon}=\sum_{\alpha=1}^{3}\{(\alpha\varepsilon|\beta\gamma)[67\varepsilon; \beta\gamma]w_{\alpha}\}\]
and consequently
\[w_{67\varepsilon}=\sqrt{\frac{s}{F_{67}}}\sum_{\alpha=1}^{3}\{(\alpha\varepsilon|\beta\gamma)G_{\beta}G_{\gamma}F_{\beta\gamma 4}F_{\beta\gamma 5}F_{\beta 67}F_{\gamma 67}w_{\alpha}\}.\tag{16.}\]
This agrees with the representation of the \(28\) bitangents of a curve of the fourth order in terms of \(7\) of their number corresponding to a principal series. The last formula thus makes the following theorem evident.

There exists a plane curve of the fourth order whose \(28\) bitangents are given by the equations \(w_m=0\).

\NFolio{SC88a}{339}\Head{\SecKey{3-s7}§ 7.}
In \Go{en-3-i432}{§ 5} we made two assumptions, of which we ruled out the second. But the first, too, leads to an equation, or rather to a system of equations, between the zero values of the even theta functions. We will set up this system and examine it in detail. We will see that, though the system of equations does not hold for arbitrary values of the moduli of periodicity \(\tau_{11}\) etc., it expresses only a single relation between them.

We start from the determinant identity
\[[2, 3, 5][1, 4, 5]+[3, 1, 5][2, 4, 5]+[1, 2, 5][3, 4, 5]=0\]
which we write in the form
\[\EqKey{en-eq-457-1}\sum\{\pm F_{\alpha\delta 5}F_{\beta\gamma 5}\}=0\tag{1.}\]
leaving the signs out of account. The several terms correspond to the three possible decompositions of \(\alpha\beta\gamma\delta=1234\) into \((12, 34)\), \((13, 24)\), \((23, 14)\). By equation (I.) of system \Go{en-eq-441-B}{(\(B\).)} we have
\[\begin{aligned}F_{\alpha\delta 5}&=\sqrt{\Phi p_{\varepsilon}p_{\beta 67}p_{\gamma 67}p_{\beta\gamma 6}p_{\beta\gamma 7}},\\ F_{\beta\gamma 5}&=\sqrt{\Phi p_{\varepsilon}p_{\alpha 67}p_{\delta 67}p_{\alpha\delta 6}p_{\alpha\delta 7}}.\end{aligned}\]
Hence, dropping the common factor
\[\Phi p_{\varepsilon}\sqrt{p_{\alpha 67}p_{\beta 67}p_{\gamma 67}p_{\delta 67}}\]
from \Go{en-eq-457-1}{(1.)}, we get
\[\EqKey{en-eq-457-2}\sum\{\pm\sqrt{p_{\alpha\delta 6}p_{\alpha\delta 7}p_{\beta\gamma 6}p_{\beta\gamma 7}}\}=0.\tag{2.}\]
We will look on this as an equation between the zero values of the even \(\Theta\), taking for these a principal series of nine functions. Of course this cannot simplify the equation itself, since we now have to replace each \(p\) by a product of two factors. --- Once again we denote the functions of the principal series by the first few integers
\[\Theta_1,\quad \Theta_2,\quad \Theta_3,\quad \ldots\quad \Theta_9\]
and put
\[K=89\]
of course this notation disagrees with the one we have used so far. But we will see at once how little we need to change the \NFolio{SC88a}{340}formulas we have given so far to make them hold in the new notation too.

Here the functions denoted by one, five and nine indices are even, those denoted by three and seven indices odd. But if we again introduce a special sign \(\varkappa\) for the combination of all nine indices, then
\[\Theta_{\varkappa},\quad \Theta_{\alpha}\text{ and }\Theta_{\alpha\beta\gamma\delta\varepsilon}\]
are the even functions and
\[\Theta_{\alpha\beta\varkappa}\text{ and }\Theta_{\alpha\beta\gamma}\]
the odd ones, where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) stand for any distinct numbers from \(1\) to \(9\). Thus
\[\begin{aligned}&\Theta_{\alpha 8\varkappa}\Theta_{\alpha 9\varkappa}\quad (\alpha=1, 2, \ldots 7),\\ &\Theta_{\alpha\beta 8}\Theta_{\alpha\beta 9}\quad (\alpha, \beta=1, \ldots 7, \alpha\gtrless\beta)\end{aligned}\]
are the \(28\) products of odd functions that belong to the period \(K=89\), and the first seven form a principal series, since any three of the functions \(\Theta_{\alpha 8\varkappa}\) are azygetic. The formulas we have given so far must therefore hold also in this notation, based on a principal series of nine theta functions, if we replace the indices
\[1,\quad 2,\quad 3,\quad \ldots\quad 7\]
by
\[18\varkappa,\quad 28\varkappa,\quad 38\varkappa,\quad \ldots\quad 78\varkappa\]
and take \(K=89\). In place of \(p_{\alpha\beta\gamma}\) we then have \(p_{\alpha\beta\gamma 8\varkappa}\) or, if we denote the zero value of an even \(\Theta_m\) by \(c_m\),
\[c_{\alpha\beta\gamma 8\varkappa}c_{\alpha\beta\gamma 9\varkappa}\]
equation \Go{en-eq-457-2}{(2.)} thus becomes
\[\EqKey{en-eq-458-3}\sum\{\pm\sqrt{c_{\alpha\delta 68\varkappa}c_{\alpha\delta 69\varkappa}c_{\alpha\delta 78\varkappa}c_{\alpha\delta 79\varkappa}c_{\beta\gamma 68\varkappa}c_{\beta\gamma 69\varkappa}c_{\beta\gamma 78\varkappa}c_{\beta\gamma 79\varkappa}}\}=0.\tag{3.}\]
Notice here that \(c_{\alpha\delta 68\varkappa}\) is identical with \(c_{\beta\gamma 579}\), etc. Incidentally, we could simplify matters a little by dropping the index \(\varkappa\) throughout. This would cause no ambiguity.

Equation \Go{en-eq-458-3}{(3.)} must hold for every permutation of the indices \(1\) to \(9\), and more than that, for every choice of the principal series, so long as the assumptions on which our investigation so far \NFolio{SC88a}{341}rests hold good. By choosing different functions to form the principal series we can get analogous formulas in which the quantities \(c_1\), \(c_2\), \(\ldots\) \(c_9\) and \(c_{\varkappa}\) also occur. But since our assumption can impose only a single condition on the essential constants \(\tau\), all the other equations of this system must follow from a single one if we make use of the relations that hold for arbitrary values of the \(\tau\) and follow from the general properties of the theta functions. This is a theorem we will also prove directly.

\Head{\SecKey{3-s8}§ 8.}
If we put the index of one of the quantities under the radical in equation \Go{en-eq-458-3}{(3.)} equal to \(a\), for example \(\alpha\delta 68\varkappa=a\), and combine it with the other seven in turn, we get the period indices
\[89,\quad 67,\quad 6789,\quad 1234,\quad 123489,\quad 123467,\quad 12346789.\]
Adding the period \(0\) gives us a period group of the third grade
\[\{89, 67, 1234\}.\]
This period group is syzygetic, since \(\Theta_a\), \(\Theta_{aK}\), \(\Theta_{aL}\), \(\Theta_{aKL}\) are even functions when \(K\), \(L\) stand for two of the three periods. But by \emph{Frobenius}'s theorem there are only three functions of the third grade in all that belong to any given period group of this kind and consist entirely of even factors, hence also only three constants, which we will denote by \(r_1\), \(r_2\), \(r_3\). These three constants must therefore be identical with the three products whose square roots occur in equation \Go{en-eq-458-3}{(3.)}. We can accordingly state the theorem we have to prove in this form:

To every syzygetic period group of the third grade there belong three constants \(r_1\), \(r_2\), \(r_3\). If for a particular group we have the equation
\[\sqrt{r_1}\pm\sqrt{r_2}\pm\sqrt{r_3}=0\]
then an equation of the same form holds for every such group.

But we can now state the theorem in a form that holds in the general theory:

\NFolio{SC88a}{342}\emph{The three constants of the third grade corresponding to a given \Sp{Göpel} or syzygetic period group satisfy the equation}
\[r_1^2+r_2^2+r_3^2-2r_1r_2-2r_1r_3-2r_2r_3=J\]
\emph{where \(J\) denotes a quantity that has the same value for all these period groups and is thus independent of how we group the periods.}

We can prove this without difficulty once we have written down in their general form the relations between the ten constants of the second grade corresponding to a given syzygetic period group \(\{K, L\}\).

There are \(16\) functions in all with the group \(\{K, L\}\) as basis. Once we form a principal series and denote its functions by the indices \(1\), \(2\), \(\ldots\) \(5\), the notation for the rest takes care of itself. The ten functions of the second kind are \(Q_{123}\), \(Q_{124}\), \(\ldots\) \(Q_{345}\), and so the ten constants belonging to the group are \(q_{123}\), \(\ldots\) \(q_{345}\), while the functions of the principal series, \(Q_1\), \(Q_2\), \(\ldots\) \(Q_5\), and also \(Q_{12345}\), are of the first kind.

To write down the relations between these quantities we introduced a sign
\[(M)=(M, MK, ML)=(ML|M)\]
at the end of \Go{en-3-s3}{§ 3} of the first part. We now make use of it.

\Head{\SecKey{3-s9}§ 9.}
\Sp{Theorem.} The ten constants of the second grade belonging to a given period group \(\{K, L\}\) satisfy five independent equations
\[\EqKey{en-eq-469-1}(2345)q_{234}+(3415)q_{341}+(4125)q_{412}+(1235)q_{123}=0,\quad\text{ etc.}\tag{1.}\]
The notation presupposes a principal series \(Q_1\), \(Q_2\), \(\ldots\) \(Q_5\). \((2345)\) is the sign just mentioned.

Each of the ten quantities \(q\) is the product of the zero values of four theta functions
\[q_a=c_ac_{aK}c_{aL}c_{aKL}\]
the equations themselves are known. It is only the form in which we have written the system of equations that calls for a proof.

\NFolio{SC88a}{343}In \Go{en-3-i411}{§ 2} we wrote down one such equation as a quadratic relation between the quantities \(p\) of the first grade. It stands at the same time for all those formed on the same pattern. We need prove only the following:

If \(L\) is a period syzygetic with \(K\), we can always choose the principal series of seven functions of the first grade
\[P_1,\quad P_2,\quad \ldots\quad P_7\]
so that the period \(L\) carries \(P_6\) into \(P_7\) and we can thus denote \(L\) by \(67\).

But we can show this as follows. We know that there are \(16\) functions
\[\Theta_a\Theta_{aK}\Theta_{aL}\Theta_{aKL}\]
that are products of \(\Theta\) of the same parity. Then
\[\Theta_a\Theta_{aK}=P_a,\quad \Theta_{aL}\Theta_{aKL}=P_{aL}\]
are also functions of the first grade whose factors have the same parity. Now whatever principal series of the \(P\) we start with, both must be among the \(64\) functions
\[P_{\alpha},\quad P_{\alpha\beta\varepsilon},\quad P_{\alpha\beta\gamma}\text{ and }P_{\varepsilon}\quad (\alpha, \beta, \gamma=1, 2, \ldots 7).\]
So the index \(L\) must come from combining the indices of two such functions. That is, we must be able to express \(L\) (or, what comes to the same thing, \(LK\)) as a combination of even order of the indices \(1\), \(2\), \(\ldots\) \(7\).

If this combination is of the second order, \(L=\alpha\beta\), we can make \(L=67\) by simply rearranging the functions \(P_1\), \(\ldots\) \(P_7\).

If \(L\) is of the fourth order, \(L=\alpha\beta\gamma\delta\), and \(\varkappa\), \(\lambda\), \(\mu\) are the three numbers in the sequence \(1\) to \(7\) distinct from \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), we form the following series
\[P_{\alpha\mu\varepsilon},\quad P_{\beta\mu\varepsilon},\quad P_{\gamma\mu\varepsilon},\quad P_{\delta\varkappa\varepsilon},\quad P_{\delta},\quad P_{\varkappa},\quad P_{\lambda\mu\varepsilon}.\]
This too is a principal series, since combining three indices always gives either a three-term index or the index \(\varepsilon\). Here the last function comes from the next to last by adding the half-period \(\varkappa\lambda\mu\varepsilon=\alpha\beta\gamma\delta=L\) to the arguments.

If, finally, \(L\) is a combination of six numbers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\lambda\), \(\mu\) of the sequence \(1\) to \(7\), and \(\varkappa\) is the seventh, we can choose
\[P_{\alpha\mu\varepsilon},\quad P_{\beta\mu\varepsilon},\quad P_{\gamma\mu\varepsilon},\quad P_{\lambda\mu\varepsilon},\quad P_{\varkappa},\quad P_{\delta},\quad P_{\delta\varkappa\varepsilon}\]
as the principal series. We then achieve just what we did before.

\NFolio{SC88a}{344}Thus when we put \(L=67\) we impose no restriction on the period \(L\). We merely make an assumption about the choice of the principal series \(P_1\), \(\ldots\) \(P_7\).

Now by equation V. of system \Go{en-eq-441-B}{(\(B\).)}, which we proved in \Go{en-3-i411}{§ 2} from the general properties of the theta functions,
\[\EqKey{en-eq-478-2}\sum_{\alpha=1}^{4}\{(\alpha\varepsilon|\alpha\varepsilon 67)p_{\alpha 56}p_{\alpha 57}\}=0.\tag{2.}\]
Since \(L=67\), we have
\[p_{\alpha 56}p_{\alpha 57}=p_{\alpha 57}p_{\alpha 57L}=q_{\alpha 57}\]
also
\[(\alpha\varepsilon|\alpha\varepsilon 67)=(\alpha\varepsilon|\alpha\varepsilon L)=(\alpha\varepsilon L)=(\alpha\varepsilon 67).\]
Thus equation \Go{en-eq-478-2}{(2.)} becomes
\[\sum_{\alpha=1}^{4}\{(\alpha\varepsilon 67)q_{\alpha 57}\}=0\tag{3.}\]
or, since \((1\varepsilon 67)=(2345)\), etc.,
\[\EqKey{en-eq-478-4}(2345)q_{157}+(3415)q_{257}+(4125)q_{357}+(1235)q_{457}=0.\tag{4.}\]
But this notation rests on a principal series of the \(P\) instead of one of the \(Q\). We can easily change that. Clearly
\[P_6P_7,\quad P_{16\varepsilon}P_{17\varepsilon},\quad P_{26\varepsilon}P_{27\varepsilon},\quad \ldots\quad P_{56\varepsilon}P_{57\varepsilon}\]
or
\[Q_6,\quad Q_{16\varepsilon},\quad Q_{26\varepsilon},\quad \ldots\quad Q_{56\varepsilon}\]
are the six of the \(16\) functions \(Q\) whose factors are odd. Thus
\[Q_{16\varepsilon},\quad Q_{26\varepsilon},\quad \ldots\quad Q_{56\varepsilon}\]
form a principal series for the functions \(Q\). If we now put
\[16\varepsilon=a,\quad 26\varepsilon=b,\quad 36\varepsilon=c,\quad 46\varepsilon=d,\quad 56\varepsilon=e\]
then
\[Q_a,\quad Q_b,\quad Q_c,\quad Q_d,\quad Q_e\]
are the functions of the principal series, and at the same time
\[\begin{gathered}bcd=2346\varepsilon=157,\\ cda=257,\quad dab=357,\quad abc=457;\end{gathered}\]
finally
\[2345=bcde,\quad 3415=cdae\quad\text{ etc.}\]
\NFolio{SC88a}{345}Hence equation \Go{en-eq-478-4}{(4.)} becomes
\[(bcde)q_{bcd}+(cdae)q_{cda}+\cdots+(abce)q_{abc}=0\]
and if we now put the numbers \(1\), \(2\), \(3\), \(4\), \(5\) back in place of \(a\), \(b\), \(c\), \(d\), \(e\), we have the equation we set out to prove. Since we can permute the indices \(1\) to \(5\), it stands for a system of five equations.

We can put these in a still simpler form. We set
\[12345=\lambda.\]
Then
\[\begin{gathered}(2345)=(1\lambda)\quad\text{ etc.,}\\ q_{234}=q_{15\lambda}.\end{gathered}\]
So equation \Go{en-eq-469-1}{(1.)} becomes
\[(1\lambda)q_{15\lambda}+(2\lambda)q_{25\lambda}+(3\lambda)q_{35\lambda}+(4\lambda)q_{45\lambda}=0.\]
If now for brevity we put
\[(\alpha\lambda)(\beta\lambda)q_{\alpha\beta\lambda}=k_{\alpha\beta}\quad \left(\begin{gathered}\alpha, \beta=1, 2, \ldots 5\\ \alpha\gtrless\beta\end{gathered}\right)\tag{5.}\]
we have the following equations between the ten quantities \(k\), which can stand for the system of ten constants of the second grade
\[\EqKey{en-eq-479-6}\left\{\begin{aligned}k_{21}+k_{31}+k_{41}+k_{51}&=0,\\ k_{12}+k_{32}+k_{42}+k_{52}&=0,\\ k_{13}+k_{23}+k_{43}+k_{53}&=0,\\ k_{14}+k_{24}+k_{34}+k_{54}&=0,\\ k_{15}+k_{25}+k_{35}+k_{45}&=0.\end{aligned}\right.\tag{6.}\]
Notice here that \(k_{\alpha\beta}=k_{\beta\alpha}\). --- We get a second system of much the same kind
\[k_{12}+k_{23}+k_{31}=k_{45}\quad\text{ etc.,}\tag{7.}\]
by adding three of these equations and subtracting the other two.

\Head{\SecKey{3-s10}§ 10.}
We now turn to the proof of the main theorem. At any rate, the value of the expression
\[F(r_1, r_2, r_3)=r_1^2+r_2^2+r_3^2-2r_1r_2-2r_1r_3-2r_2r_3\tag{1.}\]
in which \(r_1\), \(r_2\), \(r_3\) denote three associated constants of the third grade, is completely determined once we specify the three syzygetic periods \(K\), \(L\), \(M\) that represent the corresponding group, since after all only three constants of the third grade belong to each such group and \(F\) is a rational symmetric function. We can therefore \NFolio{SC88a}{346}put
\[F(r_1, r_2, r_3)=\Phi(K, L, M)\tag{2.}\]
and since \(\Phi\) depends only on the group, we can permute \(K\), \(L\), \(M\), replace \(K\) by \(KL\), \(KM\) or \(KLM\), and so on, without changing the value of \(\Phi\).

For the present let us take \(K\) and \(L\) as fixed and suppose that, as in the preceding section, we have formed a principal series
\[Q_1,\quad Q_2,\quad Q_3,\quad Q_4,\quad Q_5\tag{3.}\]
for the \(16\) functions \(Q\) belonging to the group \(\{K, L\}\). Since the periods \(K\), \(L\), \(M\) are to be syzygetic, there is \emph{one} function \(R_a\) with basis \(\{K, L, M\}\) that consists entirely of odd factors. But we can look on it as the product of two functions of the second grade with the common basis \(\{K, L\}\)
\[R_a=Q_aQ_{aM}.\]
Now apart from the functions \(Q\) of the principal series there is only one more, \(Q_{12345}\), that is a product of odd thetas. Hence \(Q_a\) and \(Q_{aM}\) must each be one of the six functions
\[Q_1,\quad Q_2,\quad Q_3,\quad Q_4,\quad Q_5,\quad Q_{12345},\]
that is, the series must contain two functions that the period \(M\) carries into one another. We must therefore be able to express either \(M\) or \(MK\) or \(ML\) or \(MKL\) as a combination of even order of the indices \(1\), \(2\), \(\ldots\) \(5\). But we can suppose \(M\) itself expressed in this form, since we are free to replace \(M\) by \(MK\), \(ML\) and \(MKL\) without changing the value of \(\Phi\).

With \(K\), \(L\) fixed there are therefore only \(15\) different values to substitute for \(M\), namely the ten combinations of the second order and the five of the fourth order of the numbers \(1\) to \(5\).

If we take first \(M=45\), then
\[\left\{\begin{aligned}q_{234}q_{235}&=r_1,\\ q_{314}q_{315}&=r_2,\\ q_{124}q_{125}&=r_3\end{aligned}\right.\tag{4.}\]
are the three constants of the third grade belonging to the group \(\{K, L, M\}\). But if we take \(M=1245\), the three corresponding constants are
\[\left\{\begin{aligned}q_{234}q_{135}&=s_1,\\ q_{314}q_{235}&=s_2,\\ q_{312}q_{345}&=s_3\end{aligned}\right..\tag{5.}\]

\NFolio{SC88a}{347}Substituting for the quantities \(q\) the values denoted by \(k\), we get
\[\left\{\begin{aligned}\alpha k_{14}k_{15}&=r_1,\quad &\beta k_{15}k_{24}&=s_1,\\ \alpha k_{24}k_{25}&=r_2,\quad &\beta k_{25}k_{14}&=s_2,\\ \alpha k_{34}k_{35}&=r_3,\quad &\beta k_{12}k_{45}&=s_3;\end{aligned}\right.\tag{6.}\]
where
\[\alpha=(4\lambda)(5\lambda),\quad \beta=(1\lambda)(2\lambda)(4\lambda)(5\lambda).\tag{7.}\]
It follows at once that
\[r_1r_2=s_1s_2.\tag{8.}\]
Further,
\[\EqKey{en-eq-485-9}\alpha(r_1+r_2-r_3)+\beta(s_1+s_2-s_3)=(k_{14}+k_{24})(k_{15}+k_{25})-k_{34}k_{35}-k_{12}k_{45}.\tag{9.}\]
But by the system of equations \Go{en-eq-479-6}{(6.)} of the preceding section we have
\[\begin{aligned}k_{14}+k_{24}&=-k_{34}-k_{54},\\ k_{15}+k_{25}&=-k_{35}-k_{45}.\end{aligned}\]
This changes the expression on the right of formula \Go{en-eq-485-9}{(9.)} into
\[(k_{34}+k_{54})(k_{35}+k_{45})-k_{34}k_{35}-k_{12}k_{45}=k_{45}(k_{34}+k_{35}+k_{45}-k_{12}).\tag{10.}\]
Now this is zero by the second system of equations, which we deduced from the first. Thus \Go{en-eq-485-9}{(9.)} gives
\[(r_1+r_2-r_3)^2=(s_1+s_2-s_3)^2.\tag{11.}\]
Since we have in addition \(r_1r_2=s_1s_2\), we have
\[F(r_1, r_2, r_3)=F(s_1, s_2, s_3)\tag{12.}\]
or
\[\Phi(45, K, L)=\Phi(1245, K, L).\tag{13.}\]
By successively interchanging the indices \(1\), \(2\), \(3\), \(4\), \(5\) we see from this last equation that the expression \(\Phi(K, L, M)\) has the same value for all \(15\) periods we can substitute for \(M\) when we keep \(K\) and \(L\) fixed. Its value is thus determined by \(K\) and \(L\) alone
\[\Phi(K, L, M)=\Psi(K, L).\tag{14.}\]
Since we can interchange \(L\) and \(M\) and can also replace \(L\) by \(LM\), it follows that
\[\EqKey{en-eq-485-15}\Psi(K, L)=\Psi(K, M)=\Psi(K, LM).\tag{15.}\]
\NFolio{SC88a}{348}In this equation we have assumed that \(L\) and \(M\) are syzygetic with \(K\) and also that \(M\) is syzygetic with \(L\). But we can drop this last condition. For if all we assume about a fourth period \(N\) is that it is syzygetic with \(K\), it is also syzygetic with at least one of the three periods \(L\), \(M\), \(LM\), and so \(\Psi(K, N)\) too is equal to one of the values \Go{en-eq-485-15}{(15.)}. Hence
\[\Psi(K, L)=\Psi(K, N)\]
whether \(L\) and \(N\) are syzygetic periods or not. If accordingly we put
\[\Psi(K, L)=X(K)\]
the same argument applies again. We have
\[X(K)=X(L)=X(KL)\]
if \(L\) and \(K\) are syzygetic periods. Any third period is syzygetic with either \(K\) or \(L\) or \(KL\), so \(X(K)\) has the same value for all periods.

The expression \(\Phi(K, L, M)\) is therefore completely invariant.

This proves the theorem stated in \Go{en-3-s8}{§ 8}. The various equations
\[\sqrt{r_1}+\sqrt{r_2}+\sqrt{r_3}=0\]
each of which corresponds to a syzygetic group of the third grade, thus express at most one condition on the moduli of periodicity. All we have still to show is that they express any condition at all, that is, that the quantity \(J\) is not identically \(0\). True, this already follows from the fact that in the general case the vanishing of two quantities \(c_m\), \(c_n\) must not entail that a third, \(c_p\), also vanishes. Still, here too it is worth giving a direct proof, based on expanding \(J\) in powers of one of the parameters that occur.

\Head{\SecKey{3-s11}§ 11.}
Let us suppose the theta functions reduced to the special form in which, apart from the \(\varrho\) arguments, only the essential constants occur, namely the moduli of periodicity \(\tau\). In place of the general quadratic function of \(2\varrho\) quantities
\[G(u_1, u_2, \ldots u_{\varrho}; n_1+\nu_1, \ldots n_{\varrho}+\nu_{\varrho})\]
\NFolio{SC88a}{349}(see \Go{en-3-s1}{§ 1} of the first part) we then have the reduced expression
\[\begin{aligned}g(v_1, \ldots v_{\varrho}; n_1+\nu_1, \ldots n_{\varrho}+\nu_{\varrho})&=\pi i\sum_{\alpha,\beta}^{\varrho}{}_{1}\{\tau_{\alpha\beta}(n_{\alpha}+\nu_{\alpha})(n_{\beta}+\nu_{\beta})\}\\ &\quad+2\pi i\sum_{\alpha=1}^{\varrho}(n_{\alpha}+\nu_{\alpha})v_{\alpha},\end{aligned}\]
where \(\tau_{\alpha\beta}=\tau_{\beta\alpha}\). In this form we denote the theta function by
\[\vartheta(v_1, \ldots v_{\varrho}; \mu, \nu).\]
Otherwise the notation stays as it was. Each of the quantities \(c_m\) is thus given by a series
\[\EqKey{en-eq-489-1}c_m=\sum_{(n)}\left\{e^{\pi i\chi(n_1+\frac{1}{2}\varepsilon_1, \ldots n_{\varrho}+\frac{1}{2}\varepsilon_{\varrho})+\pi i\sum\delta_{\alpha}(n_{\alpha}+\frac{1}{2}\varepsilon_{\alpha})}\right\}\tag{1.}\]
in which \(\chi\) denotes the quadratic function
\[\chi(x_1, \ldots x_{\varrho})=\sum_{\alpha,\beta}^{\varrho}{}_{1}(\tau_{\alpha\beta}x_{\alpha}x_{\beta})\tag{2.}\]
and
\[\EqKey{en-eq-489-3}\sum_{\alpha=1}^{\varrho}(\delta_{\alpha}\varepsilon_{\alpha})\equiv 0\quad\Mod{2}.\tag{3.}\]
To each \(c\) belongs a definite characteristic. A constant of the third grade is a product of eight quantities of the form \Go{en-eq-489-1}{(1.)}. The eight characteristics are all distinct, satisfy condition \Go{en-eq-489-3}{(3.)}, and have the following further property. If we form period characteristics by combining an even number of these eight systems, we get a group \(\{K, L, M\}\) of the third grade. Of course it must be syzygetic. Finally, we know that there are always three such systems of eight characteristics each with the same period group.

For \(\varrho=3\) too we can form systems of \(2^{\varrho}=8\) characteristics satisfying these conditions, for example the eight we get by putting every \(\varepsilon\) equal to zero and giving each \(\delta\) its two different values. Let
\[\EqKey{en-eq-490-4}\begin{pmatrix}\overset{\alpha}{\delta}_1&\overset{\alpha}{\delta}_2&\overset{\alpha}{\delta}_3\\ \overset{\alpha}{\varepsilon}_1&\overset{\alpha}{\varepsilon}_2&\overset{\alpha}{\varepsilon}_3\end{pmatrix}\quad (\alpha=1, 2, \ldots 8)\tag{4.}\]
be such a \emph{complete Göpel} system of eight characteristics for \(\varrho=3\). If we now append a pair of numbers
\[\overset{\alpha}{\delta}_4=\delta_4,\quad \overset{\alpha}{\varepsilon}_4=\varepsilon_4,\tag{5.}\]
the same for all eight characteristics \Go{en-eq-490-4}{(4.)} and satisfying the condition
\[\delta_4\varepsilon_4=0,\tag{6.}\]
\NFolio{SC88a}{350}we get for \(\varrho=4\) a system of eight characteristics for a constant of the third grade. And we get three systems corresponding to three associated constants of the third grade if we make the three different assumptions
\[\delta_4=0,\quad \varepsilon_4=0;\quad \delta_4=-1,\quad \varepsilon_4=0;\quad \delta_4=0,\quad \varepsilon_4=1.\tag{7.}\]

We will base the expansion on one such system of \(3\cdot 8\) characteristics. Which one makes no difference, since the invariant \(J\) is independent of the particular choice of the period group.

We split the function \(\chi\) into
\[\overline{\chi}(x_1, x_2, x_3)+2\sum_{\alpha=1}^{3}\tau_{\alpha 4}x_{\alpha}x_4+\tau_{44}x_4^2\tag{8.}\]
where
\[\overline{\chi}(x_1, x_2, x_3)=\sum_{\alpha,\beta}^{3}{}_{1}\{\tau_{\alpha\beta}x_{\alpha}x_{\beta}\}\tag{9.}\]
and put
\[\tau_{\alpha 4}=w_{\alpha}\quad (\alpha=1, 2, 3);\quad \tau_{44}=\tau\tag{10.}\]
further,
\[e^{\pi i\tau}=h.\tag{11.}\]
The exponent in equation \Go{en-eq-489-1}{(1.)} now becomes
\[\left\{\begin{aligned}&\pi i\overline{\chi}(n_1+\frac{1}{2}\varepsilon_1, n_2+\frac{1}{2}\varepsilon_2, n_3+\frac{1}{2}\varepsilon_3)\\ &+2\pi i(n_4+\frac{1}{2}\varepsilon_4)\sum_{\alpha=1}^{3}\{(n_{\alpha}+\frac{1}{2}\varepsilon_{\alpha})w_{\alpha}\}+\pi i\tau(n_4+\frac{1}{2}\varepsilon_4)^2\\ &+\pi i\sum_{\alpha=1}^{3}\delta_{\alpha}(n_{\alpha}+\frac{1}{2}\varepsilon_{\alpha})+\pi i\delta_4(n_4+\frac{1}{2}\varepsilon_4).\end{aligned}\right.\tag{12.}\]
Hence, arranging the series expansion of \(c_m\) in powers of \(e^{\pi i\tau}=h\), we find
\[c_m=\sum_{n=-\infty}^{+\infty}\{e^{\pi i\delta_4(n+\frac{1}{2}\varepsilon_4)}h^{(n+\frac{1}{2}\varepsilon_4)^2}\vartheta((n+\frac{1}{2}\varepsilon_4)w_1, \ldots (n+\frac{1}{2}\varepsilon_4)w_3)\}\tag{13.}\]
so that here the coefficients are theta functions of three variables with the same characteristic
\[\begin{pmatrix}\frac{1}{2}\delta_1&\frac{1}{2}\delta_2&\frac{1}{2}\delta_3\\[7pt] \frac{1}{2}\varepsilon_1&\frac{1}{2}\varepsilon_2&\frac{1}{2}\varepsilon_3\end{pmatrix}.\]
By the congruences \Go{en-eq-489-3}{(3.)} these theta functions are even if \(\delta_4\varepsilon_4=0\), odd otherwise.

\NFolio{SC88a}{351}Suppose first that \(\varepsilon_4=0\). We get
\[c_m=\vartheta(0, 0, 0)+2(-1)^{\delta_4}h\vartheta(w_1, w_2, w_3)+\text{etc.}\tag{14.}\]
But if \(\varepsilon_4=1\), the expansion begins with
\[c_m=2i^{\delta_4}h^{\frac{1}{4}}\vartheta(\frac{1}{2}w_1, \frac{1}{2}w_2, \frac{1}{2}w_3)+\text{etc.}\tag{15.}\]
We have to form three products \(r_1\), \(r_2\), \(r_3\) of eight such expressions each. The three products differ only in what we assume about \(\delta_4\), \(\varepsilon_4\). The functions of three arguments that occur as coefficients have the same characteristics (cf. \Go{en-eq-490-4}{(4.)}). So only eight theta functions of three arguments occur, all even and forming a complete \emph{Göpel} group. Calling them
\[\vartheta_1,\quad \vartheta_2,\quad \ldots\quad \vartheta_8\tag{16.}\]
we have
\[\left\{\begin{aligned}r_1&=\prod_{\alpha=1}^{8}\{\vartheta(0, 0, 0)_{\alpha}+2h\vartheta(w_1, w_2, w_3)_{\alpha}+\text{ etc.}\},\\ r_2&=\prod_{\alpha=1}^{8}\{\vartheta(0, 0, 0)_{\alpha}-2h\vartheta(w_1, w_2, w_3)_{\alpha}+\text{ etc.}\},\\ r_3&=\prod_{\alpha=1}^{8}\{2h^{\frac{1}{4}}\vartheta(\frac{1}{2}w_1, \frac{1}{2}w_2, \frac{1}{2}w_3)_{\alpha}+\text{ etc.}\}.\end{aligned}\right.\tag{17.}\]
We now denote by \(f\) the product of all the quantities
\[\vartheta(0, 0, 0)_1,\quad \ldots\quad \vartheta(0, 0, 0)_8\]
and by \(f_{\alpha}\) the product of all except \(\vartheta(0, 0, 0)_{\alpha}\), so that
\[\prod_{\alpha=1}^{8}\{\vartheta(0, 0, 0)_{\alpha}\}=f=f_{\alpha}\vartheta(0, 0, 0)_{\alpha}.\tag{18.}\]
Further we denote by \(S\) the sum
\[\sum_{\alpha=1}^{8}\{f_{\alpha}\vartheta(w_1, w_2, w_3)_{\alpha}\}=S\tag{19.}\]
and by \(P\) the product
\[\prod_{\alpha=1}^{8}\{\vartheta(0, 0, 0)_{\alpha}\vartheta(\frac{1}{2}w_1, \frac{1}{2}w_2, \frac{1}{2}w_3)_{\alpha}\}=P.\tag{20.}\]
Then the first terms in the expansions of \(r_1\), \(r_2\) and \(fr_3\) in powers of \(h\) are
\[\begin{aligned}r_1&=f+2Sh+\text{ etc.,}\\ r_2&=f-2Sh+\text{ etc.,}\\ fr_3&=2^8Ph^2+\text{ etc.}\end{aligned}\]
From this, since
\[J=(r_1-r_2)^2-2r_3(r_1+r_2)+r_3^2,\]
\NFolio{SC88a}{352}we have
\[J=16(S^2-64P)h^2+\text{ etc.}\tag{21.}\]
This expansion gives us one more curious theorem for theta functions of three variables. We may take \(w_1\), \(w_2\), \(w_3\) to be perfectly arbitrary quantities. The value of the first coefficient in this power series, or
\[S^2-64P=H\tag{22.}\]
cannot depend on our choice of \emph{Göpel} system. So this expression too is an invariant of the periods, though it still contains the variables themselves.

To see quite clearly that \(H\) is not identically zero, let us suppose the parameters \(\tau_{11}\), \(\tau_{22}\), \(\tau_{33}\), \(\tau_{12}\), \(\tau_{13}\), \(\tau_{23}\) subject to the equation
\[\vartheta(0, 0, 0)_1=0\]
which gives us hyperelliptic functions in place of the general functions of three variables, and let \(w_1\), \(w_2\), \(w_3\) be so chosen that
\[\vartheta(w_1, w_2, w_3)_1\]
differs from \(0\). Since in this case the zero value of just one even \(\vartheta\) vanishes, \(f\), \(f_2\), \(f_3\), \(\ldots\) \(f_8\) are indeed zero, but \(f_1\) differs from zero. Thus our two expressions reduce as follows:
\[P\text{ to }0,\quad S\text{ to }f_1\vartheta(w_1, w_2, w_3)_1\]
hence
\[H=f_1^2\vartheta^2(w_1, w_2, w_3)_1.\]

We see then:

We can indeed define \(\tau_{44}\) as a function of the other parameters in such a way that the equation \(J=0\) holds, but \(J\) is not identically \(0\).

\Right{Zürich, November 24, 1886.}
\ShortRule
\Center{Misprints.}
Page 326, line 9, read \((12|34)=(1\varepsilon|3\varepsilon)(1\varepsilon|4\varepsilon)(2\varepsilon|3\varepsilon)(2\varepsilon|4\varepsilon)\).

Page 328, formula \Go{en-eq-427-2}{(2.)}, read \([67\varepsilon, 2, 3]\) in place of \([67, 2, 3]\).

Page 333, formula \Go{en-eq-435-10}{(10.)}, read \((36|27)p_{356}p_{257}\) in place of \((36|27)p_{356}p_{267}\).

\selectlanguage{english}\frenchspacing
\UnitStart{4}{No. 4}{4. Functions of rank four (1888)}
\Source{\emph{J.\ reine angew.\ Math.} 103 (1888), pp.~185--203}
\PaperTitle{\NFolio{SC88b}{185}On Special Abelian Functions of the Fourth Rank.}
\Center{(By Mr. F. Schottky in Zürich.)}
As is well known, the derivatives of the four integrals of the first kind belonging to any nonhyperelliptic equation of rank \(4\) satisfy two homogeneous relations, one of the second degree, the other of the third. Their coefficients are subject to no restrictions. But if we make the special assumption about the quadratic relation that the determinant of its coefficients is zero --- geometrically speaking, that the corresponding surface degenerates into a cone --- we find a corresponding peculiarity in the associated system of theta functions. As Mr. \emph{Weber}\Fn{Ueber einige Ausnahmefälle in der Theorie der \emph{Abel}schen Functionen.\Qm{3} Math. Annalen, vol. 13.}\Qt{3}{``On Some Exceptional Cases in the Theory of Abelian Functions.''} has shown, there is then one --- and only one --- even \(\Theta\) that vanishes when the arguments vanish. This circumstance seems remarkable enough to justify a closer algebraic study of the case.

In an earlier paper, ``Zur Theorie der \emph{Abel}schen Functionen von vier Variabeln''\Qm{4}\Qt{4}{``On the Theory of Abelian Functions of Four Variables''}\Fn{This journal, vol. 102.}, certain relations between the root functions were given. They hold at any rate insofar as such quantities exist in the ordinary sense. Here we examine this system of equations more closely under the assumption already mentioned, that there is an even theta function \(\Theta_{\pi}\) that itself becomes zero when the arguments are set equal to zero. Such an assumption goes a long way toward simplifying the investigation. The problem I have tried to solve can be put like this. From among the expressions
\[\sqrt{\frac{u_au_b}{u_cu_{abc}}}\]
\NFolio{SC88b}{186}that can be formed from the \(120\) quantities \(\sqrt{u_m}\), choose two in terms of which all the others can be represented rationally and in a readily understandable form. We must also give the equation connecting the two quantities \(x\), \(y\) we have chosen. Clearly this equation cannot be of rank less than four, for any two quotients \(\frac{u_m}{u_p}\), \(\frac{u_n}{u_p}\) are among the quantities we are to express rationally in terms of \(x\), \(y\) and are known to be connected by an equation of the fourth rank.

\Head{\SecKey{4-s1}§ 1.}
If \(K\) denotes any half-period, there are \(36\) corresponding functions of the second kind, or products of even theta functions \(P_a=\Theta_a\Theta_{aK}\), whose zero values \(c_ac_{aK}\) we denoted by \(p_a\). There are also \(28\) products of odd thetas, hence as many root functions of the second degree \(w_a=\sqrt{u_au_{aK}}\). Any four of the latter satisfy a homogeneous linear equation with constant coefficients. If we choose any three azygetic functions of the first kind and denote them by \(P_1\), \(P_2\), \(P_3\), we can always complete them to a principal series by adding four others, \(P_4\), \(P_5\), \(P_6\), \(P_7\). At the same time all \(64\) functions now have definite indices, namely the seven primitive indices and their odd combinations. If \(\varepsilon\) is the highest combination, then
\[P_{\varepsilon},\quad P_{456},\quad P_{457},\quad P_{467},\quad P_{567}\text{ and }P_{123}\]
are the only functions of the second kind that are azygetic with any two of the given \(P_1\), \(P_2\), \(P_3\). --- Now the corresponding root functions
\[w_1,\quad w_2,\quad w_3\text{ and }w_{12345}=w_{\varepsilon 67}\]
satisfy the following equation
\[\EqKey{en-eq-507-1}w_1\sqrt{p_{167}p_{236}p_{237}}+w_2\sqrt{p_{267}p_{316}p_{317}}+w_3\sqrt{p_{367}p_{126}p_{127}}=w_{\varepsilon 67}\sqrt{p_{\varepsilon}p_{456}p_{457}}\FnM{en3}.\tag{1.}\]\FnT{en3}{See \Go{en-3-s6}{§ 6} of the paper cited.}If one of the three functions \(P_{\varepsilon}\), \(P_{456}\), \(P_{457}\) is identical with \(P_{\pi}=\Theta_{\pi}\Theta_{\pi K}\), the right side of this equation vanishes, since the corresponding \NFolio{SC88b}{187}\(p\) then has the value zero. So in this case there is a linear relation between \(w_1\), \(w_2\), \(w_3\) alone. The same holds if \(P_{\pi}=P_{467}\) or \(P_{567}\), since of course we can interchange the indices \(4\) and \(5\) with \(6\) and \(7\) in equation \Go{en-eq-507-1}{(1.)}. Thus if, in the first place, \(P_1\), \(P_2\), \(P_3\) are three azygetic functions of the first kind, and \(\Theta_{\pi}\Theta_{\pi K}\) is a function of the second kind distinct from \(P_{123}\) and azygetic with any two of the three given functions \(P_1\), \(P_2\), \(P_3\), then a linear equation connects the corresponding root functions \(w_1\), \(w_2\), \(w_3\).

According to this, then, the following conditions are necessary if we are to assume a three-term equation of this kind
\[A\sqrt{u_au_{aK}}+B\sqrt{u_bu_{bK}}+C\sqrt{u_cu_{cK}}=0.\]
First, the period \(K\) must be such that \(\Theta_{\pi K}\), like \(\Theta_{\pi}\) itself, is even. Second, the four quantities
\[\Theta_a,\quad \Theta_b,\quad \Theta_c,\quad \Theta_{\pi}\]
must be azygetic and \(\Theta_{abc}\) distinct from \(\Theta_{\pi}\) and \(\Theta_{\pi K}\). Since \(\Theta_a\), \(\Theta_b\) are odd functions and \(\Theta_{\pi}\) even, \(\Theta_a\), \(\Theta_b\), \(\Theta_{\pi}\) will be azygetic if \(\Theta_{ab\pi}\) is an odd function. On the other hand \(\Theta_{abc}\) must be even for \(\Theta_a\), \(\Theta_b\), \(\Theta_c\) to be azygetic. We can now state the theorem on which we base the investigation that follows:

\emph{The root functions}
\[\sqrt{u_au_{aK}},\quad \sqrt{u_bu_{bK}},\quad \sqrt{u_cu_{cK}}\]
\emph{satisfy a homogeneous linear equation with constant coefficients if}
\[\begin{gathered}\pi K\text{ and }abc\text{ \emph{are indices of even functions,}}\\ \pi ab,\quad \pi ac,\quad \pi bc\text{ \emph{are indices of odd functions,} and}\\ abc\text{ is distinct from }\pi\text{ and }\pi K\text{ \emph{alike.}}\end{gathered}\]

These are the simplest relations. With four terms, of course, all such restrictions drop out.

\Head{\SecKey{4-s2}§ 2.}
Let us now start with a principal series
\[\Theta_1,\quad \Theta_2,\quad \ldots\quad \Theta_9\]
for the whole system of \(256\) theta functions. To be precise, we suppose the nine quantities chosen, as is always \NFolio{SC88b}{188}possible, so that \(\Theta_{\pi}\) is just the function we can also denote by the combination of all nine primitive indices. Then
\[\Theta_{12\pi}, \ldots \Theta_{89\pi};\quad \Theta_{123}, \ldots \Theta_{789}\]
are the \(120\) odd thetas,
\[\sqrt{u_{12\pi}}, \ldots \sqrt{u_{89\pi}};\quad \sqrt{u_{123}}, \ldots \sqrt{u_{789}}\]
the corresponding radicals, and
\[\Theta_{\pi};\quad \Theta_1, \ldots \Theta_9;\quad \Theta_{1234\pi}, \ldots \Theta_{6789\pi}\]
the even functions, of which the first becomes zero when the arguments do. The half-periods that carry \(\Theta_{\pi}\) into functions that are likewise even are
\[1\pi, 2\pi, \ldots 9\pi;\quad 1234, \ldots 6789.\]
It is easy to give systems that meet the conditions of the preceding section. The coefficients of the equations we are to write down matter less to us here, so we may equally well suppose the quantities \(u_m\) replaced by others, \(v_m\), that differ from them by arbitrarily chosen constant factors.

It follows from the theorem of \Go{en-4-s1}{§ 1} that of the three root functions
\[\EqKey{en-eq-513-I}\sqrt{v_{129}v_{29\pi}},\quad \sqrt{v_{139}v_{39\pi}},\quad \sqrt{v_{149}v_{49\pi}}\tag{I.}\]
belonging to the period \(1\pi\), the third must be expressible as a homogeneous linear function of the first two. For if we write the three expressions in the form
\[\sqrt{v_av_{aK}},\quad \sqrt{v_bv_{bK}},\quad \sqrt{v_cv_{cK}}\]
where
\[a=129,\quad b=139,\quad c=149,\quad K=1\pi\]
we find
\[\pi K=1;\quad abc=12349=5678\pi;\quad ab\pi=23\pi,\quad bc\pi=34\pi,\quad ca\pi=24\pi.\]
Thus \(\pi K\) and \(abc\) are indices of even functions, and \(abc\) differs from \(\pi\) and \(\pi K\). The functions \(\Theta_{ab\pi}\), \(\Theta_{bc\pi}\), \(\Theta_{ca\pi}\) are odd. So all the hypotheses of the theorem hold.

We now single out the index \(9\) from among the others and for brevity put
\[v_{\alpha 9\pi}=s_{\alpha}\quad (\alpha=1, 2, \ldots 8)\tag{1.}\]
\[\EqKey{en-eq-514-2}\sqrt{s_{\alpha}}\sqrt{s_{\beta}}\sqrt{v_{\alpha\beta 9}}=F_{\alpha\beta}\quad \left(\begin{gathered}\alpha, \beta=1, 2, \ldots 8\\ \alpha\gtrless\beta\end{gathered}\right).\tag{2.}\]

\NFolio{SC88b}{189}We can choose the signs of the individual radicals arbitrarily. By system \Go{en-eq-513-I}{(I.)} we can then express \(F_{14}\) as a homogeneous linear function of \(F_{12}\), \(F_{13}\).

But if we add to this the fact that we can permute the indices \(1\) to \(8\) at will, it follows that we can express all \(28\) quantities \(F_{\alpha\beta}\) as homogeneous linear functions of three of them, for example \(F_{12}\), \(F_{13}\), \(F_{23}\). Since only the quotients of the \(u\) matter, we can put \(F_{23}=1\). Then \(F_{12}\) and \(F_{13}\) are the auxiliary quantities \(x\), \(y\) of the kind described at the outset. To preserve the symmetry, however, we take for \(x\), \(y\), \(z\) any three homogeneous linear functions of \(F_{12}\), \(F_{13}\), \(F_{23}\) with nonvanishing determinant. We can then write quite generally
\[F_{\alpha\beta}=a_{\alpha\beta}x+b_{\alpha\beta}y+c_{\alpha\beta}z\quad (\alpha, \beta=1, 2, \ldots 8; \alpha\gtrless\beta)\tag{3.}\]
where the coefficients are constant.

These constants must be such that the linear equations between the \(F_{\alpha\beta}\) hold identically. Now since there is a linear equation between \(F_{12}\), \(F_{13}\) and any other \(F_{1\alpha}\), there must be a set of values
\[a_1,\quad b_1,\quad c_1\]
for which all seven linear expressions \(F_{1\alpha}\) vanish at once. The same holds for every other index \(2\), \(3\), \(\ldots\) \(8\). In all, then, we have defined eight sets of three constants each
\[(a_1, b_1, c_1),\quad \ldots\quad (a_8, b_8, c_8)\]
such that in general \(F_{\alpha\beta}=0\) for
\[(x, y, z)=(a_{\alpha}, b_{\alpha}, c_{\alpha})\]
and
\[(x, y, z)=(a_{\beta}, b_{\beta}, c_{\beta}).\]

For convenience of expression we can picture these as the homogeneous coordinates of points in a plane. Then \((x, y, z)\) is a variable point, \(F_{\alpha\beta}=0\) the equation of a straight line through the fixed points \(\alpha\), \(\beta\). This determines the function \(F_{\alpha\beta}\) up to a constant factor.

We can subject all nine sets of values \((x, y, z)\) and \((a_{\alpha}, b_{\alpha}, c_{\alpha})\) to the same linear transformation. We can also take \(z\) and all the quantities \(c\) equal to \(1\), since only the ratios \NFolio{SC88b}{190}of the coordinates matter. Thus of the 24 constants \(a_{\alpha}\), \(b_{\alpha}\), \(c_{\alpha}\) only eight count as essential.

As we go on we will see clearly that we can express all the quantities
\[\sqrt{\frac{v_a v_b}{v_c v_{abc}}}\]
rationally in terms of \(x\), \(y\), \(z\) and that the only constants to occur here are the quantities \(a\), \(b\), \(c\). Now eight independent essential constants really must enter into the algebraic investigation. So we can rule out from the outset the assumption that any equation holds between these eight sets of values \(a\), \(b\), \(c\). Between \(x\), \(y\), \(z\), on the other hand, there must be an equation whose coefficients depend on the quantities \(a\), \(b\), \(c\). But by a remark we made at the outset its rank cannot be less than four, so its degree must in any case be greater than 4.

\Head{\SecKey{4-s3}§ 3.}
We now form a number of similar systems of three root functions each
\[\sqrt{v_a v_{aK}},\quad \sqrt{v_b v_{bK}},\quad \sqrt{v_c v_{cK}}\]
satisfying the same conditions as the first (as is easy to see in every case) and leading us to define functions or curves of higher degrees. First the following system
\[\sqrt{v_{678}v_{59\pi}},\quad \sqrt{v_{139}v_{249}},\quad \sqrt{v_{239}v_{149}} \tag{II.}\]
whose period is
\[K = 1234 = 56789\pi.\]
If we multiply all three quantities by the same factor
\[\sqrt{s_1}\sqrt{s_2}\sqrt{s_3}\sqrt{s_4}\]
and put
\[\sqrt{s_1}\sqrt{s_2}\sqrt{s_3}\sqrt{s_4}\sqrt{s_5}\sqrt{v_{678}} = G_{678} \tag{1.}\]
we get in their place
\[G_{678},\quad F_{13}F_{24},\quad F_{23}F_{14}.\]

\NFolio{SC88b}{191}Now since the \(F\) are linear expressions, \(G\) must be a quadratic function of \(x\), \(y\), \(z\). The way the terms are paired shows that this quadratic function vanishes at the points 1, 2, 3, 4. But since we can interchange 4 and 5 in the equation, we can also write down a second expression for the same quantity \(G_{678}\) that vanishes at the point 5. The two expressions must be identical, since there is no quadratic equation between \(x\), \(y\), \(z\). Thus if \(\alpha\), \(\beta\), \(\gamma\) stand for any three of the indices 1 to 8 and we put
\[\prod_{\alpha=1}^{8}(\sqrt{s_{\alpha}}) = P \tag{2.}\]
\[\EqKey{en-eq-523-3}P\frac{\sqrt{v_{\alpha\beta\gamma}}}{\sqrt{s_{\alpha}}\sqrt{s_{\beta}}\sqrt{s_{\gamma}}} = G_{\alpha\beta\gamma} \tag{3.}\]
then \(G_{\alpha\beta\gamma}\) is a quadratic function of \(x\), \(y\), \(z\) that vanishes at all the points of the sequence 1 to 8 distinct from \(\alpha\), \(\beta\), \(\gamma\). Or, what comes to the same thing, \(G_{\alpha\beta\gamma} = 0\) is the equation of the conic through the five principal points distinct from \(\alpha\), \(\beta\), \(\gamma\). This determines 56 functions of the second degree up to constant factors.

We now take the group
\[\sqrt{v_{12\pi}v_{89\pi}},\quad \sqrt{v_{419}v_{428}},\quad \sqrt{v_{519}v_{528}} \tag{III.}\]
with period 1289. By formula \Go{en-eq-514-2}{(2.)} of \Go{en-4-s2}{§ 2} and \Go{en-eq-523-3}{(3.)} of this section we have
\[\begin{aligned}\sqrt{v_{419}} &= \frac{F_{14}}{\sqrt{s_1}\sqrt{s_4}}, \\ \sqrt{v_{428}} &= \frac{\sqrt{s_4}\sqrt{s_2}\sqrt{s_8}G_{428}}{P},\end{aligned}\]
hence
\[\sqrt{v_{419}v_{428}} = \frac{\sqrt{s_2}\sqrt{s_8}}{P\sqrt{s_1}}F_{14}G_{428}.\]
Thus if we multiply the three quantities of the system by the common factor
\[\frac{P\sqrt{s_1}}{\sqrt{s_2}\sqrt{s_8}}\]
and put
\[\EqKey{en-eq-524-4}\frac{P\sqrt{s_1}}{\sqrt{s_2}}\sqrt{v_{12\pi}} = H_{1,2} \tag{4.}\]
\NFolio{SC88b}{192}we get an equation of the form
\[H_{1,2} = AF_{14}G_{428}+BF_{15}G_{528}\]
where \(A\) and \(B\) denote constants. Both terms that make up \(H_{1,2}\) are cubic functions that vanish to the second order at the point 1 and also to the first order at 3, 4, 5, 6 and 7.

Again we can express \(H_{1,2}\) in only one way as a cubic function of \(x\), \(y\), \(z\). But interchanging the indices 8 and 7 in the equation we have written down shows that this expression must also take the value 0 at the point 8. Thus \(H_{1,2}\) vanishes to the second order at the point 1 and to the first order at the points 3 to 8, and this again determines it apart from the constant factor. In general \(H_{\alpha,\beta} = 0\) is the curve of the third order that passes through all the principal points except \(\beta\) and has a double point at \(\alpha\). In this way we have defined 2 times 28 special curves of the third order.

We already have here the equation between \(x\), \(y\), \(z\), and in a great many different forms. But they must all represent the same plane curve \(\Phi = 0\) --- if the starting point of this investigation is sound. For equation \Go{en-eq-524-4}{(4.)} gives
\[\frac{H_{1,2}}{H_{2,1}} = \frac{s_1}{s_2} \tag{5.}\]
hence
\[\EqKey{en-eq-526-6}H_{1,2}H_{2,3}H_{3,1}-H_{2,1}H_{3,2}H_{1,3} = 0. \tag{6.}\]

This equation is of the ninth degree and cannot possibly be an identity, since \(H_{1,2}\), \(H_{2,3}\) etc. are six quite distinct irreducible functions of the third degree. If we take \(x\), \(y\), \(z\) as independent quantities, the product
\[H_{1,2}H_{2,3}H_{3,1}\]
vanishes to the third order at all eight principal points. At the point 1, for example, \(H_{1,2}\) vanishes to the second order and \(H_{2,3}\) to the first. At 4 all three factors vanish. The same holds for the other product. Thus \(\Phi = 0\) is the equation of a curve of the ninth order with eight triple points.

This alone does not yet define the curve, though it does determine the rank, which cannot exceed 4. We know that the rank \NFolio{SC88b}{193}cannot be less than 4 either. Consequently the curve can have no other singularities, and in particular \(\Phi\) cannot split into factors of lower degree. --- Yet the very form of the equation already brings out properties that distinguish this particular curve.

\(H_{1,2}\) and \(H_{2,1}\) have simple intersections at the points 3 to 8, though they do not meet at 1 and 2. Thus besides the principal points they intersect in three other points, which must also lie on the curve of the ninth degree. This holds for every pair of functions \(H_{\alpha,\beta}\), \(H_{\beta,\alpha}\). Equations of lower degree thus define a great many points that lie on the curve \(\Phi\).

\Head{\SecKey{4-s4}§ 4.}
We consider two more systems of the same kind as the preceding ones
\[\sqrt{v_{123}v_{49\pi}},\quad \sqrt{v_{14\pi}v_{239}},\quad \sqrt{v_{24\pi}v_{139}} \tag{IV.}\]
\[\sqrt{v_{129}v_{19\pi}},\quad \sqrt{v_{123}v_{13\pi}},\quad \sqrt{v_{124}v_{14\pi}}. \tag{V.}\]
Here we have (formula \Go{en-eq-524-4}{(4.)} of \Go{en-4-s3}{§ 3} and \Go{en-eq-514-2}{(2.)} of \Go{en-4-s2}{§ 2})
\[\begin{aligned}\sqrt{v_{14\pi}} &= \frac{\sqrt{s_4}\cdot H_{1,4}}{\sqrt{s_1}\cdot P}, \\ \sqrt{v_{239}} &= \frac{F_{23}}{\sqrt{s_2}\cdot\sqrt{s_3}}.\end{aligned}\]
Thus if we put
\[P\sqrt{s_1}\sqrt{s_2}\sqrt{s_3}\sqrt{v_{123}} = J_{123} \tag{1.}\]
the first system leads to an equation
\[J_{123} = AH_{1,4}F_{23}+BH_{2,4}F_{13}. \tag{2.}\]
We have in addition
\[\begin{aligned}\sqrt{v_{123}} &= \frac{\sqrt{s_1}\sqrt{s_2}\sqrt{s_3}}{P}G_{123}, \\ \sqrt{v_{13\pi}} &= \frac{\sqrt{s_1}H_{3,1}}{\sqrt{s_3}\cdot P};\end{aligned}\]
hence
\[\sqrt{v_{123}}\sqrt{v_{13\pi}} = \frac{s_1\sqrt{s_2}}{P^2}H_{3,1}G_{123}.\]
\NFolio{SC88b}{194}Here we must put
\[\frac{P^2\sqrt{v_{129}}}{\sqrt{s_1}\sqrt{s_2}} = K_{12} \tag{3.}\]
and the second system then leads to the equation
\[K_{12} = CG_{123}H_{3,1}+DG_{124}H_{4,1}. \tag{4.}\]
In this way we see that \(J_{123}\) and \(K_{12}\) become functions of the fourth and fifth degrees. In detail, the terms of \(J_{123}\) vanish to the second order at 1, 2 and 3 and also to the first at 5, 6, 7, 8. Those of the function \(K_{12}\) of the fifth degree vanish to the second order at 3, 4, 5, 6, 7, 8 and to the first at 2. For the same reasons as before it follows that \(J_{123}\) vanishes also at the point 4 and \(K_{12}\) also at 1. Thus the curve \(J_{\alpha\beta\gamma} = 0\) of the fourth degree passes through all eight principal points, with double points at \(\alpha\), \(\beta\), \(\gamma\). The curve \(K_{\alpha\beta}\) of the fifth degree has double points at all the principal points distinct from \(\alpha\), \(\beta\), but passes through \(\alpha\), \(\beta\) themselves as well. This determines both curves.

To complete the system we still need to introduce eight functions of the sixth order. \(P^2s_{\alpha}\) becomes a function of the sixth degree that vanishes to the third order at the point \(\alpha\) and to the second at the others. We see this from the following system
\[\sqrt{v_{19\pi}v_{59\pi}},\quad \sqrt{v_{192}v_{592}},\quad \sqrt{v_{193}v_{593}},\quad \sqrt{v_{194}v_{594}} \tag{VI.}\]
which is of a different kind from those we have considered so far but still has the common period 15, so that its members must satisfy a linear equation. We have
\[\begin{aligned}\sqrt{v_{19\pi}v_{59\pi}} &= \sqrt{s_1 s_5}, \\ \sqrt{v_{192}} &= \frac{F_{12}}{\sqrt{s_1}\sqrt{s_2}}, \\ \sqrt{v_{592}} &= \frac{\sqrt{s_5}\sqrt{s_2}}{P^2}K_{52};\end{aligned}\]
so we can put this equation in the form
\[P^2s_1 = AF_{12}K_{52}+BF_{13}K_{53}+CF_{14}K_{54}.\]
Here each term of the sum vanishes to the third order at the point 1 and to the second order at all the other points except 5. But of course the whole sum must vanish at this point too \NFolio{SC88b}{195}to the second order. We will denote this function of the sixth degree, again uniquely determined and irreducible, by \(L_{19\pi}\).

If now we look at the whole series of functions \(F\), \(G\), \(H\), \(J\), \(K\) of degrees one to five, we see that they go together in pairs to form products, functions of the sixth degree that vanish to the second order alike at all eight principal points. We denote these products too by \(L\). In this way the linear expression \(F_{\alpha\beta}\) has for its counterpart the function \(K_{\alpha\beta}\) of the fifth degree. The same relation holds between \(G_{\alpha\beta\gamma}\) and \(J_{\alpha\beta\gamma}\), and finally between the two cubic functions \(H_{\alpha,\beta}\) and \(H_{\beta,\alpha}\). We put
\[\begin{aligned}F_{\alpha\beta}K_{\alpha\beta} &= L_{\alpha\beta 9}, \\ G_{\alpha\beta\gamma}J_{\alpha\beta\gamma} &= L_{\alpha\beta\gamma}, \\ H_{\alpha,\beta}H_{\beta,\alpha} &= L_{\alpha\beta\pi}.\end{aligned}\]
To these we must add the eight functions \(L_{\alpha 9\pi}\), which are irreducible but in return vanish to the third order instead of the second at one of the principal points.

But there are only four linearly independent functions of the sixth degree that vanish to the second order at eight given points. If
\[X,\quad Y,\quad Z,\quad U\]
is such a system of four functions of the sixth degree, we can express all 120 quantities \(L_m\) as linear functions of them
\[L_m = A_mX+B_mY+C_mZ+D_mU. \tag{5.}\]
This leads us to the space curve on the cone.

We now collect all the equations by which we originally defined the quantities \(L\) and their factors
\[\left\{\begin{aligned} &F_{\alpha\beta} = \sqrt{s_{\alpha}}\sqrt{s_{\beta}}\sqrt{v_{\alpha\beta 9}},\quad K_{\alpha\beta} = \frac{P^2\sqrt{v_{\alpha\beta 9}}}{\sqrt{s_{\alpha}}\sqrt{s_{\beta}}},\quad L_{\alpha\beta 9} = F_{\alpha\beta}K_{\alpha\beta}; \\ &G_{\alpha\beta\gamma} = \frac{P\sqrt{v_{\alpha\beta\gamma}}}{\sqrt{s_{\alpha}}\sqrt{s_{\beta}}\sqrt{s_{\gamma}}},\quad J_{\alpha\beta\gamma} = P\sqrt{s_{\alpha}}\sqrt{s_{\beta}}\sqrt{s_{\gamma}}\sqrt{v_{\alpha\beta\gamma}},\quad L_{\alpha\beta\gamma} = G_{\alpha\beta\gamma}J_{\alpha\beta\gamma}; \\ &H_{\alpha,\beta} = \frac{P\sqrt{s_{\alpha}}\sqrt{v_{\alpha\beta\pi}}}{\sqrt{s_{\beta}}},\quad H_{\beta,\alpha} = \frac{P\sqrt{s_{\beta}}\sqrt{v_{\alpha\beta\pi}}}{\sqrt{s_{\alpha}}},\quad L_{\alpha\beta\pi} = H_{\alpha,\beta}H_{\beta,\alpha};\end{aligned}\right. \tag{6.}\]
\[s_{\alpha} = v_{\alpha 9\pi};\quad P^2s_{\alpha} = L_{\alpha 9\pi};\quad P = \prod_{\alpha=1}^{8}(\sqrt{s_{\alpha}}). \tag{7.}\]

\NFolio{SC88b}{196}Combining these equations gives first
\[P^2v_m = L_m \tag{8.}\]
for each of the 120 indices \(m\), and also various forms of the equation of the ninth degree \(\Phi = 0\). We have already considered one group of them. Besides these we have
\[L_{\alpha 9\pi}H_{\beta,\alpha} = L_{\beta 9\pi}H_{\alpha,\beta} \tag{9.}\]
\[J_{\alpha\beta\gamma}K_{\alpha\beta} = F_{\alpha\beta}G_{\alpha\beta\gamma}L_{\gamma 9\pi} \tag{10.}\]
\[\frac{K_{12}K_{34}K_{56}K_{78}}{F_{12}F_{34}F_{56}F_{78}} = \sqrt[3]{L_{19\pi}L_{29\pi}\ldots L_{89\pi}}. \tag{11.}\]
The middle equation shows that the three points where \(F_{\alpha\beta} = 0\) and \(K_{\alpha\beta} = 0\) meet apart from the principal points also lie on the curve of the ninth order. So do the three that \(G_{\alpha\beta\gamma} = 0\) and \(J_{\alpha\beta\gamma} = 0\) have in common. Finally, the determinant expressions for \(F\), \(G\), \(H\), etc. allow us to express every quotient
\[\sqrt{\frac{v_a v_b}{v_c v_{abc}}}\]
rationally in terms of the ratios of the quantities \(x\), \(y\), \(z\).

But this representation also makes it evident that the quantities
\[\sqrt{\frac{v_m}{v_n}} = \sqrt{\frac{L_m}{L_n}}\]
are functions that retain the character of rational functions throughout the configuration and become 0 at only three places and infinite at just as many. This is especially easy to see when \(L_m\) and \(L_n\) are among the reducible functions
\[L_m = QR,\quad L_n = ST.\]
We must then leave the principal points out of the count, since there the numerator and denominator become infinitely small to the same order. The remaining zeros of \(Q\) are at the same time zeros of \(R\), since we can always write the equation of the curve in the form
\[QR_1-RQ_1 = 0.\]
Since the number of zeros is always three,
\[A_mX+B_mY+C_mZ+D_mU = 0\]
are the equations of the tritangent planes of the space curve whose coordinates are \(X\), \(Y\), \(Z\), \(U\). From this alone we can already see that the curve must be of the sixth order.

\NFolio{SC88b}{197}\Head{\SecKey{4-s5}§ 5.}
So far we have deliberately taken no account of the constant factors we must think of as attached to the functions \(F\), \(G\), \(H\) etc., since we can settle this question more simply by algebra or with the help of elliptic functions. In this way we can also verify the results we have found, and in particular the most important point, that the relations between \(x\), \(y\), \(z\), different as their forms are, are after all equivalent to a single equation. The curve whose equation is \(\Phi = 0\) is familiar to geometers. It is the very one to which Mr. \emph{Bertini} was led in his studies of single-valued involutory transformations in the plane\Fn{\emph{Bertini}, Ricerche sulle trasformazioni univoche involutorie nel piano.\Qm{5} Annali di matematica 1877. In a note Mr. \emph{Bertini} mentions that Mr. \emph{Cremona} already knew properties of the curve before then.}\Qt{5}{``Research on Single-Valued Involutory Transformations in the Plane.''}.

Let eight points be given in a plane, so placed that no three lie on a straight line, no six on a conic, and no curve of the third degree can be drawn through all eight points with a double point at one of them\Fn{To these conditions correspond precisely the determinants in terms of which we can most simply express the zero values of the thetas in the present case.}. Let the ordinary rectangular coordinates of these eight fixed points be
\[a_1, b_1;\quad a_2, b_2;\quad \ldots\quad a_8, b_8\]
and those of a variable point \(x\), \(y\).

If we consider first the polynomials of the third degree in \(x\), \(y\) that vanish at these eight points, we can express them all as homogeneous linear functions of two of them, \(A\) and \(B\). The curves \(A = 0\), \(B = 0\) and likewise all those of the pencil \(A-\lambda B = 0\) then have in common a ninth point \(a_9\), \(b_9\), whose coordinates, as is well known, are rational functions of \(a_1\), \(b_1\), \(\ldots\) \(a_8\), \(b_8\).

Passing now to the functions of the sixth degree in \(x\), \(y\) that vanish to the second order at the eight given points, we find among them four linearly independent ones, \(X\), \(Y\), \(Z\), \(U\). But since \(A^2\), \(B^2\) and \(AB\) clearly belong to them, we can put directly
\[X = A^2,\quad Y = AB,\quad Z = B^2\]
\NFolio{SC88b}{198}and it follows that
\[Y^2-ZX = 0\]
that is, if we take \(X\), \(Y\), \(Z\), \(U\) as the homogeneous coordinates of a point in space, this point lies on a cone of the second degree.

If we form a function of the third degree that vanishes to the second order at the point 1 and also vanishes at the points 3 to 8, then under our assumptions it differs from 0 at the points 2 and 9. We determine it completely by adding the condition that it take the value 1 at the residual point 9. We now call this uniquely defined function \(H_{1,2}\). Let us suppose the whole group
\[H_{1,2},\quad H_{1,3},\quad H_{2,1}\quad \text{ etc.}\]
determined in the same way. The product
\[H_{1,2}H_{2,1} = L_{12\pi}\]
then also has the value 1 at the point 9. Since we must be able to express it linearly in terms of \(U\), \(A^2\), \(AB\), \(B^2\), and \(A\) and \(B\) vanish at the point 9, \(U\) too must have a value different from 0 at the point 9, which we may take \(= 1\).

We now put
\[\frac{A}{B} = \lambda.\]
By giving \(\lambda\) a fixed value we confine the point \(x\), \(y\) to a curve of the third degree
\[G = A-\lambda B = 0\]
which --- special values of \(\lambda\) excluded --- has no singularity and is therefore of rank 1. If we introduce a new variable \(u\) by the differential equation
\[du = \frac{dx}{\frac{\partial G}{\partial y}}\]
then \(x\) and \(y\) become elliptic functions of \(u\) of the third degree that become infinite at the same three points. Let \(c\) be the sum of these three values of \(u\) for which \(x\) and \(y\) become infinite. Further let
\[u_1,\quad u_2,\quad \ldots\quad u_9\]
be the values that \(u\) takes at the points \NFolio{SC88b}{199}\(a_1\), \(b_1\), \(\ldots\) \(a_9\), \(b_9\) on the curve. Then \(A\) and \(B\) are proportional to an elliptic function \(f(u)\) of the ninth degree that vanishes for \(u = u_1\), \(u_2\), \(\ldots\) \(u_9\) and becomes infinite to the third order for the values for which \(x\), \(y\) become infinite. Hence we must have
\[u_1+u_2+u_3+\cdots+u_9 = 3c.\]
To determine this elliptic function completely, we assume that its derivative takes the value 1 for \(u = u_9\)
\[f'(u_9) = 1.\]

\Head{\SecKey{4-s6}§ 6.}
Now \(H_{1,2}\) too becomes an elliptic function of the ninth degree, infinite for the same values as \(f(u)\) and to the same order. Eight of its zeros are given outright. In fact \(H_{1,2} = 0\) to the second order for \(u = u_1\), and also to the first for \(u = u_3\), \(u_4\), \(\ldots\) \(u_8\). The quotient
\[\frac{H_{1,2}}{f(u)} = \psi_{1,2}(u) \tag{1.}\]
is therefore an elliptic function of the second degree that becomes infinite for \(u = u_9\) and \(u = u_2\) and 0 for \(u = u_1\). It must therefore also become 0 for \(u = u_2+u_9-u_1\). Since for \(u = u_9\) we have
\[H_{1,2} = 1,\quad f(u) = 0,\quad f'(u) = 1\]
it follows that
\[(u-u_9)\psi_{1,2}(u) = 1 \text{ for } u = u_9.\]
If we now form the product
\[\psi_{1,2}(u)\psi_{2,1}(u) = \chi_{12}(u) \tag{2.}\]
the zeros and poles at \(u_1\) and \(u_2\) cancel one another. We again have a function of the second degree whose expansion near the point \(u_9\) begins with
\[\frac{1}{(u-u_9)^2}\]
and which becomes 0 for
\[u-u_9 = u_2-u_1 \text{ and } u-u_9 = u_1-u_2.\]
We can therefore express it in terms of the fundamental \emph{Weierstrass} function \(\wp(u)\) in the following \NFolio{SC88b}{200}way
\[\chi_{12}(u) = \wp(u-u_9)-\wp(u_1-u_2). \tag{3.}\]
Thus we find
\[\EqKey{en-eq-546-4}L_{12\pi} = H_{1,2}H_{2,1} = f^2\{\wp(u-u_9)-\wp(u_1-u_2)\}. \tag{4.}\]
We can express the other quantities \(L_m\) in much the same way.

If we now form the product
\[\psi_{1,2}(u)\psi_{2,3}(u)\psi_{3,1}(u) = \psi_{1,2,3}(u) \tag{5.}\]
this too becomes neither 0 nor \(\infty\) for \(u = u_1\), \(u_2\), \(u_3\). Indeed, though \(\psi_{3,1} = \infty\) for \(u = u_1\), at that very value we have \(\psi_{1,2} = 0\) for the first factor. Thus we have a function of the third degree that becomes \(\infty\) for \(u = u_9\) like
\[\frac{1}{(u-u_9)^3}\]
and 0 for \(u-u_9 = u_2-u_1\), \(u_3-u_2\), \(u_1-u_3\). So we must be able to express it in the form
\[\psi_{1,2,3}(u) = -\frac{1}{2}\wp'(u-u_9)+a\wp(u-u_9)+b\]
where \(a\), \(b\) are independent of \(u\).

If we interchange two indices, say 1, 2, we get a function that we must be able to express in the same form but that vanishes for the opposite values of \(u-u_9\)
\[u_1-u_2,\quad u_3-u_1,\quad u_2-u_3.\]
Thus for this function the coefficients \(a\), \(b\) must take opposite values. It follows that
\[\psi_{1,2,3}(u)+\psi_{2,1,3}(u) = -\wp'(u-u_9) \tag{6.}\]
or
\[\EqKey{en-eq-548-7}H_{1,2}H_{2,3}H_{3,1}+H_{2,1}H_{3,2}H_{1,3} = -f^3\wp'(u-u_9). \tag{7.}\]
From this equation we see that the expression on the left, which as a rational function of the independent quantities \(x\), \(y\) we can now denote by \(\Phi(x,y)\), stays the same when we replace the indices or points 1, 2, 3 by any others in the sequence 1 to 8. We have proved the identity for an arbitrary value of \(\lambda\) and thus for every point of the plane. If the sign in this equation disagrees with that in formula \Go{en-eq-526-6}{(6.)} of \Go{en-4-s3}{§ 3}, the reason is of course that here we have made special --- \NFolio{SC88b}{201}and more precise --- stipulations about the constant factors of the functions \(H\).

We take point 9 as the starting point of the integral \(u\), so that \(u_9 = 0\).

We can then put equations \Go{en-eq-546-4}{(4.)} and \Go{en-eq-548-7}{(7.)} in the following form
\[\EqKey{en-eq-550-8}\frac{L_{12\pi}}{B^2} = m\wp(u)+m' \tag{8.}\]
\[\EqKey{en-eq-550-9}\frac{\Phi(x,y)}{B^3} = n\wp'(u) \tag{9.}\]
where \(m\), \(m'\) and \(n\) are independent of \(u\), with \(m\), \(n\) different from 0. In equation \Go{en-eq-550-8}{(8.)} we can replace \(L_{12\pi}\) by any function \(U\) of the sixth degree that vanishes to the second order at the eight fixed points but does not vanish at the point 9. For then \(L_{12\pi}\) is identically equal to a linear function of \(U\), \(A^2\), \(B^2\), \(AB\), while the ratio \(A : B\) is constant for the points of the curve \(G\). Thus we also have
\[\EqKey{en-eq-550-10}\frac{U}{B^2} = c\wp(u)+c' \tag{10.}\]
where we are to take \(c\) and \(c'\) as constants provided we do not vary the quotient
\[\frac{A}{B} = \lambda.\]

Apart from the principal points, the points of the curve \(G\) where it meets the curve of the ninth order are defined by the equation \(\wp'(u) = 0\). By \Go{en-eq-550-10}{(10.)} we can replace this equation by
\[\EqKey{en-eq-551-11}d\left(\frac{U}{B^2}\right) = 0 \tag{11.}\]
which holds when \(\frac{A}{B}\) does not vary, that is, when we assume
\[\EqKey{en-eq-551-12}d\left(\frac{A}{B}\right) = 0. \tag{12.}\]
Now \(\frac{A}{B}\) and \(\frac{U}{B^2}\) are rational functions of \(x\) and \(y\). So we get the equation of the curve of the ninth degree by eliminating \(dx\), \(dy\) from \Go{en-eq-551-11}{(11.)} and \Go{en-eq-551-12}{(12.)} \NFolio{SC88b}{202}\[\begin{vmatrix} A & B & 2U \\ \frac{\partial A}{\partial x} & \frac{\partial B}{\partial x} & \frac{\partial U}{\partial x} \\[7pt] \frac{\partial A}{\partial y} & \frac{\partial B}{\partial y} & \frac{\partial U}{\partial y} \end{vmatrix} = 0. \tag{13.}\]
The equation becomes still more symmetric if we reintroduce homogeneous coordinates \(x\), \(y\), \(z\)
\[\begin{vmatrix} \frac{\partial A}{\partial x} & \frac{\partial B}{\partial x} & \frac{\partial U}{\partial x} \\[7pt] \frac{\partial A}{\partial y} & \frac{\partial B}{\partial y} & \frac{\partial U}{\partial y} \\[7pt] \frac{\partial A}{\partial z} & \frac{\partial B}{\partial z} & \frac{\partial U}{\partial z} \end{vmatrix} = 0. \tag{14.}\]

We can arrive in the following way at the equation of the space curve of the sixth order that lies on the cone
\[XZ = Y^2\]
and whose 120 tritangent planes the linear expressions \(L_m\) determine.

There are altogether 22 linearly independent functions of the eighteenth degree in \(x\), \(y\) that vanish to the sixth order at the eight principal points. Of these we can form 16 as cubic functions of \(U\), \(A^2\), \(B^2\), \(AB\). Seven others are
\[\Phi^2;\quad \Phi UA,\quad \Phi UB,\quad \Phi A^3,\quad \Phi A^2B,\quad \Phi AB^2,\quad \Phi B^3.\]
The 23 expressions must therefore satisfy identically a homogeneous linear equation with constant coefficients. If we denote the part of the sum that is a cubic form in \(U\), \(A^2\), \(AB\), \(B^2\) by \(M(U; A, B)\), we can give this equation the form
\[\EqKey{en-eq-553-15}M(U; A, B) = c\Phi^2+\Phi N(U; A, B) \tag{15.}\]
where \(N\) likewise denotes a polynomial expression.

If we now confine \(x\), \(y\) to an arbitrary curve of the pencil --- hence the point in space to a straight line on the cone --- formulas \Go{en-eq-550-9}{(9.)} and \Go{en-eq-550-10}{(10.)} turn equation \Go{en-eq-553-15}{(15.)} into a relation between \(\wp(u)\), \(\wp'(u)\), quadratic in \(\wp'(u)\) and of the third degree in \(\wp(u)\). This can only be the differential equation for \(\wp'(u)\). It follows that the term \(\Phi N\), which becomes linear in \(\wp'(u)\), \NFolio{SC88b}{203}must vanish identically for every value of \(\lambda\). We can therefore put directly
\[\Phi^2 = M(U; A, B).\]
--- Apart from constant factors there is no other polynomial in \(x\), \(y\) for which we could write down such an identity. For if we also had
\[\Phi_1^2 = M_1(U; A, B)\]
where \(M_1\) likewise denotes a cubic form in \(U\), \(A^2\), \(B^2\), \(AB\), then \(\Phi_1\) too would have to vanish to the third order at the eight principal points. It would follow that we could express \(\Phi_1\) in the form
\[\Phi_1 = c\Phi+N_1(U; A, B)\]
where \(N_1\) denotes an expression of the same kind as the one we denoted above by \(N\). We would then have for \(\Phi\) an equation
\[2c\Phi N_1 = M_1-c^2M-N_1^2\]
which is impossible except for \(N_1 = 0\). --- This gives us a way to define the plane curve and the corresponding space curve algebraically at the same time:

\emph{If we form four linearly independent homogeneous functions of the sixth degree in \(x\), \(y\), \(z\)}
\[X,\quad Y,\quad Z,\quad U\]
\emph{that vanish to the second order at eight fixed points in independent position, then in the first place they satisfy identically a quadratic equation with vanishing determinant (hence the equation of a cone)}
\[K = 0.\]
\emph{Among the rational functions of \(x\), \(y\), \(z\) there is then one --- determined by this condition up to a constant factor --- whose square we can express as a cubic polynomial in \(X\), \(Y\), \(Z\), \(U\)}
\[\{\Phi(x, y, z)\}^2 = M(X, Y, Z, U).\]
\emph{It is the common divisor of the four Jacobian determinants of \(X\), \(Y\), \(Z\), \(U\). Those special linear expressions in \(X\), \(Y\), \(Z\), \(U\) that, when we look on them as functions of \(x\), \(y\), \(z\), split into the factors \(F_{\alpha\beta}\), \(K_{\alpha\beta}\), or \(G_{\alpha\beta\gamma}\), \(J_{\alpha\beta\gamma}\), or \(H_{\alpha,\beta}\), \(H_{\beta,\alpha}\), or finally vanish to the third order at one of the eight points, define the 120 tritangent planes of the space curve \(M = 0\) of the sixth order on the cone \(K = 0\).}

\Right{Zürich, February 5, 1887.}
\selectlanguage{english}\frenchspacing
\UnitStart{5}{No. 5}{5. Picard’s theorem (1904)}
\Source{\emph{Sitzungsber.\ Preuss.\ Akad.\ Wiss.} (1904), pp.~1244--1262}
\PaperTitle{\NFolio{SC04}{1244}On Picard's Theorem and Borel's Inequalities.}
\Center{By F. \Name{Schottky}.}
\noindent The following considerations give a proof of \Name{Picard}'s well-known theorem on the values of a function near an essential singular point, a proof based solely on \Name{Cauchy}'s theorem. We see at once that up to the end of \Go{en-5-s2}{§ 2} this proof is simply a more precise version, modified in some particulars, of the one Mr. \Name{Borel} gave in the Comptes rendus of 1896. But we need the more precise formulation of \Name{Borel}'s inequalities to carry the investigation through to the end.

\Head{\SecKey{5-s1}§ 1.}
In the plane of the complex quantity \(x\) draw two concentric circles about the point \(x_0\) with radii \(r\) and \(r'\). Denote the disk of the larger circle of radius \(r\) by \(K\) and that of the smaller by \(K'\), counting the points of the bounding circles as part of the disks. Further we denote by \(q\) the quotient formed from the radii
\[\frac{r+r'}{r-r'} = q.\]

If \(F(x) = X+Yi\) is a function regular throughout the disk \(K\), \(X_0+Y_0i\) its value at the center, and \(x'\) any point in the interior of \(K\), then by \Name{Cauchy}'s theorem
\[\int(X+Yi)d\log\left(\frac{(x-x')^2}{x-x_0}\right) = 2\pi i\left(2F(x')-X_0-Y_0i\right)\]
if we integrate in the positive sense around the boundary of \(K\). If on the other hand \(x''\) is a point outside \(K\), we have
\[\int(X+Yi)d\log\left(\frac{(x-x'')^2}{x-x_0}\right) = -2\pi i(X_0+Y_0i).\]

\NFolio{SC04}{1245}In this second equation let \(x''\) be the image of the preceding point \(x'\) under inversion in the circle bounding the disk \(K\). If we then replace all the complex quantities in it by their conjugates, in particular \(x-x_0\) and \(x''-x_0\) by
\[\frac{r^2}{x-x_0} \text{ and } \frac{r^2}{x'-x_0}\]
then
\[\frac{(x-x'')^2}{x-x_0} \text{ becomes Const. } \frac{(x-x')^2}{x-x_0}.\]
So we have
\[\int(X-Yi)d\log\left(\frac{(x-x')^2}{x-x_0}\right) = 2\pi i(X_0-Y_0i).\]
Adding this equation to the first gives
\[\int Xd\log\left(\frac{(x-x')^2}{x-x_0}\right) = 2\pi i\left(F(x')-Y_0i\right)\]
or, if we introduce \(x-x_0 = re^{i\phi}\),
\[2\pi F(x') = 2\pi iY_0+\int\limits_{0}^{2\pi}\left(\frac{x+x'-2x_0}{x-x'}\right)Xd\phi.\]
In particular, if we let \(x'\) coincide with \(x_0\), this gives the familiar formula
\[\int\limits_{0}^{2\pi}Xd\phi = 2\pi X_0.\]
The equation we have written down solves the problem of finding the value of a function in the interior of a circle when we know the value of its real part on the boundary and that of its imaginary part at the center. We could easily extend it. In place of the center we could take any point, in place of the circle any domain whose mapping onto the disk is known. --- We use the formula to set up an inequality. To begin with we have
\[2\pi|F(x')|<2\pi|Y_0|+\int\limits_{0}^{2\pi}\left|\frac{x+x'-2x_0}{x-x'}\right||X|d\phi.\]

Let us now suppose that the point \(x'\) belongs to the smaller disk \(K'\). Since then \(|x-x_0| = r\), \(|x'-x_0| \leqq r'\), we have
\[\left|\frac{x+x'-2x_0}{x-x'}\right| \leqq \frac{r+r'}{r-r'}.\]
\NFolio{SC04}{1246}Consequently
\[2\pi|F(x')|<2\pi|Y_0|+q\int\limits_{0}^{2\pi}|X|d\phi.\]
We see then that throughout the disk \(K'\) the absolute value of the function \(F(x)\) is less than \(A+Bq\), where \(A\) and \(B\) denote two quantities independent of \(r'\)
\[A = |Y_0|,\quad 2\pi B = \int\limits_{0}^{2\pi}|X|d\phi.\]

We now take a function \(u\) of \(x\) that is regular in the disk \(K\) and vanishes at no point of \(K\), and put \(F(x) = \log(u)\).

When \(u\) denotes an arbitrarily given quantity, the expression \(\log(u)\) has infinitely many values differing from one another by multiples of \(2\pi i\). Among them there is one, \(\xi+\eta i\), whose second coordinate satisfies the condition \(-\pi<\eta \leqq \pi\). We call such a value \(\xi+\eta i\) a reduced value. Since for all the other, unreduced values of \(\log(u)\) the second coordinate is at least \(\pi\) in absolute value, the reduced value is the smallest in absolute value.

For reduced values of the logarithms we always have the equation
\[\left|\log\left(\frac{1}{u}\right)\right| = |\log(u)|.\]
For let \(\xi+\eta i\) be the reduced value of \(\log(u)\). If \(\eta\) differs from \(\pi\), then \(-\xi-\eta i\) is at the same time the reduced value of \(\log\left(\frac{1}{u}\right)\). But if \(\eta = \pi\), then
\[\log(u) = \xi+\pi i,\quad \log\left(\frac{1}{u}\right) = -\xi+\pi i.\]

When \(u\) is a function of \(x\), the expression \(\log(u)\) represents infinitely many functions of \(x\). For example, \(\log(e^x)\) may just as well be \(x\) as \(x+2\pi i\). Suppose in particular that \(u\) is a function regular in the disk \(K\) and vanishing nowhere in \(K\). Then the expression \(\log(u)\) gives infinitely many functions regular in \(K\) that differ from one another by multiples of \(2\pi i\).

From among them we choose the one definite function \(F(x) = \log(u)\) whose value at the center, \(X_0+Y_0i\), is a reduced value. Then we have \NFolio{SC04}{1247}\[\begin{gathered}A = |Y_0| \leqq \pi \\ 2\pi B = \int\limits_{0}^{2\pi}|X|d\phi,\quad X = \log|u|.\end{gathered}\]

If we assume that neither \(|u|\) nor \(\left|\frac{1}{u}\right|\) exceeds the value \(M\) in the disk \(K\), then throughout this disk, hence also on the circumference, \(|X| \leqq \log(M)\), and thus also
\[B \leqq \log(M).\]

But suppose instead only that \(|u|\) does not exceed the value \(M\) in the disk \(K\), further that \(M \geqq 1\) and that at the center \(|u| \geqq m\). Here too we can give a value greater than \(B\). Since \(\int\limits_{0}^{2\pi}Xd\phi = 2\pi X_0\), we can write
\[2\pi(B+X_0) = \int\limits_{0}^{2\pi}(|X|+X)d\phi.\]
Now \(|X|+X = 0\) or \(2\log|u|\) according as \(X = \log|u|\) is negative or positive, and so in either case the expression is at most \(2\log M\). We therefore have
\[B+X_0<2\log(M)\]
and since \(X_0 \geqq \log(m)\),
\[B<2\log\left(\frac{M}{\sqrt{m}}\right).\]

Thus we can state two different theorems, depending on which assumption we make.

\Sp{Let \(u\) be a regular function that vanishes nowhere in the disk \(K\), and let \(\log(u)\) be so defined that it has a reduced value at the center. Then the following holds:}

\SecKey{5-tI}\Sp{I. If neither \(|u|\) nor \(\left|\frac{1}{u}\right|\) exceeds the value \(M\) in the disk \(K\), then in the disk \(K'\) we have}
\[|\log(u)|<\pi+q\log(M).\]

\SecKey{5-tII}\Sp{II. If \(|u|\) in the disk \(K\) does not exceed a value \(M\) greater than or equal to 1, and if at the center \(|u| \geqq m\), then in the disk \(K'\) we have}
\[|\log(u)|<\pi+2q\log\left(\frac{M}{\sqrt{m}}\right).\]

\NFolio{SC04}{1248}The logarithms on the right of these inequalities are of course real values, and indeed positive ones.

We add a third lemma:

\SecKey{5-tIII}\Sp{III. If \(z\), \(a\), \(b\), \(c\) are any four distinct real or complex quantities, and}
\[w = \log\left(\frac{z-a}{z-c}\cdot\frac{b-c}{b-a}\right)\]
\Sp{is the reduced value of this logarithm, then}
\[\log\left|\frac{z-a}{z-b}\cdot\frac{c-b}{c-a}\right|\begin{aligned} &<1, \text{ if } |w| \geqq 1, \\ &<2+|\log(w)|, \text{ if } |w|<1 \text{ holds.}\end{aligned}\]
\Sp{This holds even if for \(\log(w)\) we take any one whatever of the infinitely many values of this expression.}

For we can put
\[\frac{z-a}{z-b}\cdot\frac{c-b}{c-a} = t,\quad \frac{z-a}{z-c}\cdot\frac{b-c}{b-a} = \frac{t}{t-1}.\]
It follows that
\[w = \log\left(\frac{t}{t-1}\right),\quad t = \frac{1}{1-e^{-w}}.\]
If \(|t|>1\), the reduced logarithm \(w\) is given by a power series in \(\frac{1}{t}\) with no constant term and with all its coefficients positive. Thus
\[|w| \leqq \log\left(\frac{e}{e-1}\right) \text{ for } |t| \geqq e.\]
But this value is less than 1. So if we are to have \(|w| \geqq 1\), we must necessarily have \(|t|<e\), \(\log|t|<1\).

If further we put
\[e^w = 1+w+wf(w)\]
then \(f(w)\) is again a power series in \(w\) with positive coefficients. Hence
\[|f(w)|<f(1) \text{ for } |w|<1.\]
But now \(f(1) = e-2\), so
\[|f(w)|<e-2,\quad |1+f(w)|>3-e.\]
Since the number \(e\) lies between \(2\frac{1}{2}\) and \(2\frac{3}{4}\), we have \(3-e>e^{-2}\). Thus we find
\[|e^w-1|>\left|\frac{w}{e^2}\right|\]
\NFolio{SC04}{1249}and on replacing \(w\) by \(-w\),
\[|1-e^{-w}|>\left|\frac{w}{e^2}\right| \text{ for } |w|<1.\]
Hence if \(|w|<1\) we have
\[\begin{gathered}|t|<\left|\frac{e^2}{w}\right|, \\ \log|t|<2-\log|w|;\end{gathered}\]
and since \(\log|w|\) is the real part of \(\log(w)\), a fortiori
\[\log|t|<2+|\log(w)|\]
however we choose the imaginary part of this logarithm. --- This completes the proof of \Go{en-5-tIII}{Theorem III}.

\Head{\SecKey{5-s2}§ 2.}
Let us now take a function \(z\) that behaves like a rational function in the disk \(K\) and at no point of the disk takes any of three given values \(a\), \(b\), \(c\). We make no assumption about the behavior of \(z\) outside the circle.

We first form the six linear functions of \(z\) that take the values 0, 1, \(\infty\) in some order for \(z = a\), \(b\), \(c\)
\[\frac{z-a}{z-b}\cdot\frac{c-b}{c-a} = (z, a, b, c), \text{ etc.} \tag*{I.}\]
and then their logarithms
\[\log(z, a, b, c),\quad \log(z, b, a, c), \text{ etc.} \tag*{II.}\]
The first row consists of six functions of \(x\) that are regular in the disk \(K\) and take neither 0 nor 1, any more than they take \(\infty\). Since the logarithm is many-valued, the second row contains infinitely many functions. All are regular and vanish nowhere in \(K\), for \(\log(u) = 0\) would imply \(u = 1\). But at each point of \(K\) the reduced values of these six logarithms are perfectly definite quantities different from 0, and their absolute values are equal in pairs, since
\[(z, a, b, c)(z, b, a, c) = 1.\]
Suppose that for the center \(x_0\) we have listed the absolute values of the reduced values, and let \(n\) denote the smallest of the three positive values we get in this way. We can then say that at \(x_0\) every one of the infinitely many functions in the second row has an absolute value greater than or equal to \(n\).

\NFolio{SC04}{1250}We also introduce the following notation. Let \(M\) be the greatest of the absolute values taken by the six functions \((z,\penalty300  a,\penalty300  b,\penalty300  c)\), etc., in the disk \(K\), and \(M'\) the corresponding number for the disk \(K'\). Let \(N\) be the greatest of the absolute values taken by the six functions \(\log(z,\penalty300  a,\penalty300  b,\penalty300  c)\), etc., in the disk \(K\) when we define them so that they take reduced values at \(x_0\), and again let \(N'\) be the corresponding number for the disk \(K'\).

A first relation between the quantities we have just defined follows at once from \Go{en-5-tI}{Lemma I}. Let \(u\) be one of the functions \((z,\penalty300  a,\penalty300  b,\penalty300  c)\), etc. Since \(\frac{1}{u}\) belongs to the same row, \(\left|\frac{1}{u}\right|\), like \(|u|\), is less than or equal to \(M\) throughout the disk \(K\). Hence in the disk \(K'\) each of the quantities \(|\log(z,\penalty300  a,\penalty300  b,\penalty300  c)|\) is less than \(\pi+q\log(M)\), and so is their maximum \(N'\).
\[N'<\pi+q\log(M).\]

A second relation follows by a rather unusual procedure that we will meet again in \Go{en-5-s3}{§ 3}. We take an arbitrary point \(x'\) in a domain and, with the help of functions of the variable \(x\) that depend on the position of \(x'\), prove a relation for this point in which the auxiliary functions do not occur. Then of course the relation must hold not only at \(x'\) but throughout the domain.

Accordingly, let \(x'\) be any point of the disk \(K'\). We form \(\log(z,\penalty300  a,\penalty300  c,\penalty300  b)\). If we define this function so that it takes a reduced value at \(x_0\), we call it \(v\). If, on the other hand, we define it so that it takes a reduced value at \(x'\), we will denote it by \(w\). \(w\) may be identical with \(v\), but need not be. All we know for certain is that their difference is a constant of the form \(2k\pi i\), where \(k\) is an integer. \(v\) and \(w\) are regular nonvanishing functions in the disk \(K\). At \(x_0\) both have absolute values greater than or equal to \(n\). Throughout the disk \(K\) we have \(|v| \leqq N\), while we cannot say as much for \(|w|\). We also introduce \(\log(w)\), choosing it so that \(\log(w)\) takes a reduced value at \(x_0\).

The value of \(w\) at \(x'\) is identical with the reduced value of
\[\log\left(\frac{z-a}{z-c}\frac{b-c}{b-a}\right)\]
at this point. Let us first assume that the absolute value of this number is less than 1.

\NFolio{SC04}{1251}Then the third lemma gives
\[\log\left|\frac{z-a}{z-b}\cdot\frac{c-b}{c-a}\right|<2+|\log(w)| \text{ at the point } x'.\]

Further, since \(|v-w| \leqq |v|+|w|\), and since \(|v|\) is less than or equal to \(N\) throughout the disk \(K\), while \(|w|\) is less than 1 at \(x'\), the absolute value of the constant difference \(v-w\) is less than \(N+1\). On the other hand, \(|w| \leqq |v-w|+|v|\). Hence throughout the disk \(K\) we have
\[|w|<2N+1.\]

Since we also have \(|w| \geqq n\) at the center, the second lemma gives
\[|\log(w)|<\pi+2q\log\left(\frac{2N+1}{\sqrt{n}}\right) \text{ in the disk } K'.\]

But the point \(x'\) also lies in the disk \(K'\). We can therefore combine the two inequalities and so get
\[\log\left|\frac{z-a}{z-b}\cdot\frac{c-b}{c-a}\right|<\pi+2+2q\log\left(\frac{2N+1}{\sqrt{n}}\right) \text{ at the point } x'.\]

We derived this inequality on the assumption that at \(x'\) we have \(|w|<1\). But if \(|w| \geqq 1\) at \(x'\), it holds a fortiori. For since \(N>n\), and since
\[\frac{2n+1}{\sqrt{n}} \geqq \sqrt{8}\]
even if we take \(n\) to be any positive quantity whatever, the logarithm on the right is certainly positive and the whole expression greater than 1. But by the third lemma the expression on the left is less than 1 when \(|w| \geqq 1\).

Thus the inequality we have found holds at every point of the disk \(K'\). It also holds for each of the six quantities
\[\left|\frac{z-a}{z-b}\cdot\frac{c-b}{c-a}\right| \text{ etc.}\]
and hence for their maximum \(M'\) as well. We now have the two inequalities
\[\begin{gathered}N'<\pi+q\log(M), \\ \log(M')<\pi+2+2q\log\left(\frac{2N+1}{\sqrt{n}}\right).\end{gathered}\]

\NFolio{SC04}{1252}We wish to deduce from these an inequality in which the quantities \(M\) and \(M'\) do not occur at all. For this purpose imagine a third circle about \(x_0\) whose radius \(r''\) is the geometric mean of \(r\) and \(r'\), and let \(M''\) denote the maximum of the quantities \(|(z,\penalty300  a,\penalty300  b,\penalty300  c)|\), etc., in the disk bounded by this intermediate circle. Applying the first inequality to the smaller and the intermediate circle, the second to the intermediate and the larger circle, we get
\[\begin{gathered}N'<\pi+q_1\log(M''), \\ \log(M'')<\pi+2+2q_2\log\left(\frac{2N+1}{\sqrt{n}}\right),\end{gathered}\]
where
\[q_1 = \frac{r''+r'}{r''-r'},\quad q_2 = \frac{r+r''}{r-r''}.\]
Since \(r''\) is the geometric mean of \(r\) and \(r'\), the two ratios are equal. Their common value is
\[\frac{\sqrt{r}+\sqrt{r'}}{\sqrt{r}-\sqrt{r'}} = \frac{r+r'+2\sqrt{rr'}}{r-r'}.\]

This value is less than \(2q\), since \(2\sqrt{rr'}<r+r'\). Thus we have
\[\begin{gathered}N'<\pi+2q\log(M''), \\ \log(M'')<\pi+2+4q\log\left(\frac{2N+1}{\sqrt{n}}\right).\end{gathered}\]

We write the first of these inequalities as follows.
\[2N'+1<2\pi+1+4q\log(M'').\]

We strengthen it by attaching the factor \(q\) to the constant term \(2\pi+1\).
\[2N'+1<q\left(2\pi+1+4\log(M'')\right).\]

We then give the second the form
\[2\pi+1+4\log(M'')<6\pi+9+16q\log\left(\frac{2N+1}{\sqrt{n}}\right).\]
Or, strengthening it again,
\[<q\left(6\pi+9+16\log\left(\frac{2N+1}{\sqrt{n}}\right)\right).\]
\NFolio{SC04}{1253}Combining the two gives
\[2N'+1<q^2\left(6\pi+9+16\log\frac{2N+1}{\sqrt{n}}\right).\]

In place of \(6\pi+9\) we write the larger value \(16\log(8)\). For \(8>e^2\), so that \(\log(8)>2\), \(16\log(8)>32\), whereas \(6\pi+9<32\). This gives us the simpler expression
\[2N'+1<16q^2\log\left(\frac{8(2N+1)}{\sqrt{n}}\right).\]

We can simplify this still further. Since in general \(\log(u)<2\sqrt{u}\), we have
\[2N'+1<32q^2\sqrt{\frac{8(2N+1)}{\sqrt{n}}}\]
or
\[2N'+1<q^2\sqrt{\frac{2^{13}(2N+1)}{\sqrt{n}}}.\]

Now take an increasing sequence of values between \(r'\) and \(r\), \(r_0\), \(r_1\), \(r_2\) and so on indefinitely, choosing them so that \(r_0 = r'\) and, in general, \(r_{\lambda+1}\) is the geometric mean of \(r_{\lambda}\) and \(r\). Imagine the circles about \(x_0\) with these radii, and suppose we have found for the disks they bound the maxima
\[N_0, N_1, N_2 \text{ and so on indefinitely}\]
corresponding to the values \(N\) and \(N'\) for the circles \(K\) and \(K'\). In this sequence \(N_0\) is identical with \(N'\), but all the terms are less than \(N\). --- Applying the last formula to two successive circles, we get
\[2N_{\lambda}+1<q_{\lambda}^2\sqrt{\frac{2^{13}(2N_{\lambda+1}+1)}{\sqrt{n}}},\quad (\lambda = 0, 1, 2 \text{ etc.})\]
where
\[q_{\lambda} = \frac{r_{\lambda+1}+r_{\lambda}}{r_{\lambda+1}-r_{\lambda}}.\]
Now
\[q_0 = \frac{r_1+r_0}{r_1-r_0} = \frac{\sqrt{r}+\sqrt{r'}}{\sqrt{r}-\sqrt{r'}}.\]

This is less than \(2q\), as we have already seen. Likewise, since \(r_{\lambda+1} = \sqrt{rr_{\lambda}}\), \(r_{\lambda+2} = \sqrt{rr_{\lambda+1}}\), we have
\[q_{\lambda+1} = \frac{\sqrt{r_{\lambda+1}}+\sqrt{r_{\lambda}}}{\sqrt{r_{\lambda+1}}-\sqrt{r_{\lambda}}}<2q_{\lambda}.\]
\NFolio{SC04}{1254}Since, then, \(q_0<2q\), \(q_1<2q_0\), etc., we have in general
\[q_{\lambda}<2^{\lambda+1}q.\quad (\lambda = 0, 1, 2 \text{ etc.})\]

We substitute this larger value for \(q_{\lambda}\) in the last inequality. We can then give it the form
\[\frac{(2N_{\lambda}+1)\sqrt{n}}{2^{4\lambda+21}q^4}<\sqrt{\frac{(2N_{\lambda+1}+1)\sqrt{n}}{2^{4(\lambda+1)+21}q^4}}\]
or
\[c_{\lambda}<\sqrt{c_{\lambda+1}},\quad (\lambda = 0, 1, 2 \text{ etc.})\]
if for the moment we use \(c_{\lambda}\) to denote the ratio
\[c_{\lambda} = \frac{(2N_{\lambda}+1)\sqrt{n}}{2^{4\lambda+21}q^4}.\]
Since \(N_{\lambda}<N\), we have
\[c_{\lambda}<\frac{(2N+1)\sqrt{n}}{2^{4\lambda+21}q^4}\]
and it follows that from some term on, at any rate, all the quantities \(c_{\lambda}\) are less than 1. But the inequality \(c_{\lambda}<\sqrt{c_{\lambda+1}}\) shows that if any \(c_{\lambda}\) is less than 1, the preceding term is also less than 1. Thus all the terms of the sequence, even the initial term \(c_0\), are less than 1. Now
\[c_0 = \frac{(2N'+1)\sqrt{n}}{2^{21}q^4},\quad q = \frac{r+r'}{r-r'}.\]
Hence
\[2N'+1<\frac{2^{21}}{\sqrt{n}}\left(\frac{r+r'}{r-r'}\right)^4.\]

Before we go on, let us drop an assumption we have kept to so far.

\(N'\) does not depend on \(r\) at all. But the expression on the right is a function of \(r\), which for the moment we will denote by \(f(r)\). We then have
\[2N'+1<f(r)\]
here \(r\) may be any value greater than \(r'\), provided only that the function \(z\) has the properties we have assumed both inside and on the boundary of the circle of radius \(r\).

Suppose now that these properties hold in the interior of the circle but fail at the boundary. We have in any case
\[2N'+1<f(\rho) \text{ for } r'<\rho<r.\]
\NFolio{SC04}{1255}But it follows that even in this case
\[2N'+1 \leqq f(r).\]
For \(f(\rho)\) is a function that approaches the value \(f(r)\) continuously as \(\rho\) goes to \(r\). If \(2N'+1>f(r)\), we should also have \(2N'+1>f(\rho)\) for \(\rho<r\), provided only that we took the difference \(r-\rho\) small enough. But this contradicts the inequality we have just found.

Thus we need no longer make any assumption about the behavior or the values of \(z\) on the boundary of \(K\). It is only in the interior that our previous assumptions must still hold.

From the formula
\[2N'+1<\frac{2^{21}}{\sqrt{n}}\left(\frac{r+r'}{r-r'}\right)^4\]
it follows, since \(r+r'<2r\), that
\[N'<\frac{2^{24}}{\sqrt{n}}\left(\frac{r}{r-r'}\right)^4.\]
We have thus found a value below which the absolute values of the six functions \(\log(z,\penalty300  a,\penalty300  b,\penalty300  c)\) stay when we restrict the variable \(x\) by the inequality
\[|x-x_0| \leqq r',\quad r'<r.\]
Let us take \(x\) on the boundary of this domain, so that \(|x-x_0| = r'\). Then we have
\[|\log(z, a, b, c)|<\frac{2^{24}}{\sqrt{n}}\left(\frac{r}{r-|x-x_0|}\right)^4\]
and this formula holds throughout the disk of radius \(r\). We can therefore state the following theorem.

\SecKey{5-tIV}\Sp{IV. Let \(z\) be a function of \(x\) that behaves like a rational function inside the circle \(|x-x_0|<r\) and takes none of the three values \(a\), \(b\), \(c\). We form the functions}
\[\lambda = \log(z, a, b, c),\quad \lambda' = \log(z, a, c, b) \text{ etc.}\]
\Sp{defining them so that at \(x_0\) all six functions take reduced values. The absolute values of the \(\lambda\) at \(x_0\) are equal in pairs. Let \(n\) denote the smallest of these three values --- or a still smaller number. Then \NFolio{SC04}{1256}throughout the interior of the circle and for each of the functions \(\lambda\) we have the inequality}
\[|\lambda|<\frac{\omega}{\sqrt{n}}\left(\frac{r}{r-|x-x_0|}\right)^4\]
\Sp{where \(\omega\) denotes the numerical factor}
\[\omega = 2^{24} = 8^8.\]
Of course we could replace the factor \(\omega\) by a smaller number, and the power \(q^4\) by a lower one, for example \(q^3\). But we have no need to change the formula.

\Head{\SecKey{5-s3}§ 3.}
\Name{Picard}'s theorem follows almost immediately from the last theorem, which has nothing hypothetical about it at all but can be applied to all functions. Admittedly, for the moment we have only the special case of \Name{Picard}'s theorem that deals with functions that behave like rational functions throughout the plane and lose this character only at infinity.

If we restrict \(x\) to the circle about \(x_0\) of radius \(\frac{r}{2}\), the last theorem gives the formula
\[|\lambda|<\frac{16\omega}{\sqrt{n}}.\]
Here the expression on the right is quite independent of \(r\) and \(x\). If \(z\) behaved like a rational function throughout the plane and nowhere took any of the values \(a\), \(b\), \(c\), each \(\lambda\) would be a transcendental entire function, and nowhere in the plane could it exceed the value we have found. This is impossible.

We also get a bound for the radius \(r\), as Mr. \Name{Landau} was the first to point out\Fn{Über eine Verallgemeinerung des \Name{Picard}'schen Satzes. Sitzungsberichte of July 21, 1904. Cf. also A. \Name{Hurwitz}, Über die Anwendung der elliptischen Modulfunctionen auf einen Satz der allgemeinen Functionentheorie. Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich, 1904, p. 242.}. Suppose for simplicity that \(\lambda'(x_0)\) differs from 0. Then by a well-known theorem \(|\lambda'(x_0)|\frac{r}{2}\) is less than the greatest value that \(|\lambda|\) takes on the circle about \(x_0\) of radius \(\frac{r}{2}\). Hence \NFolio{SC04}{1257}\[|\lambda'(x_0)|r<\frac{32\omega}{\sqrt{n}}\]
or
\[r<\frac{2^{29}}{\sqrt{n}|\lambda'(x_0)|}.\]

It does not follow directly from this argument that such a function \(z\), if it nowhere takes two values \(a\), \(b\) in the plane, takes any third value \(c\) at infinitely many points, but it is easy to prove. For suppose there were a function \(z\) that behaved like a rational function throughout the plane (apart from the point at infinity) and never took either of the values \(a\), \(b\) and took a third \(c\) at only finitely many points. If we then formed
\[\lambda(x) = \log\frac{z-a}{z-b}\cdot\frac{c-b}{c-a}\]
fixing the logarithm in any way we pleased, this would be a transcendental entire function that could take any of the infinitely many values \(2k\pi i\) only at points where \(z = c\). Thus there would be infinitely many values that the function \(\lambda\) never takes.

If a function \(z\) is not rational but behaves like a rational function near every finite point \(x = a\), we can say that \(x = \infty\) is an essential singular point for it. A linear transformation of the variable puts a finite value in place of \(x = \infty\). We can thus state \Name{Picard}'s theorem in this form as well. For a function \(z\) with just one essential singular point there are at most two values that \(z\) never takes.

Functions with just one essential singular point are necessarily single-valued. Functions with two essential singular points, \(x_0\) and \(x_1\), on the other hand, may be infinitely many-valued. Even so, \Name{Picard}'s theorem holds for them too. For on introducing the new variable
\[z = \log\left(\frac{x-x_0}{x-x_1}\right)\]
we turn them into single-valued functions of \(z\) with just the one essential singular point \(z = \infty\).

But \Name{Picard}'s theorem goes further. How the function \(z\) behaves in the whole plane is quite immaterial. All that matters \NFolio{SC04}{1258}is how it behaves in the neighborhood of a point. I will quote the theorem as Mr. \Name{Picard} stated and proved it in his Traité d'Analyse, vol. III, p. 354.

\SecKey{5-tV}\Sp{V. If \(F(z)\) denotes a function of \(z\), single-valued in the neighborhood of a point \(z = a\) that is an isolated essential singular point for it, then it cannot happen that the three equations}
\[F(z) = A_1, F(z) = A_2, F(z) = A_3\]
\Sp{taken together fail to have infinitely many roots in the neighborhood of \(a\), provided \(A_1\), \(A_2\), \(A_3\) denote three distinct constants.}

We can also give the theorem the following form.

If a function \(z\) of \(x\) is single-valued in a domain \(G\) with one or more interior points excluded, and if, apart from these points, \(z\) behaves everywhere in the domain like a rational function and nowhere takes any of three values \(a\), \(b\), \(c\), then \(z\) must behave like a rational function at the excluded points too.

We will now prove this with the help of the fourth theorem. For simplicity let one of the excluded points be \(x = 0\). About it we draw a circle \(L\) of radius \(r\), taking \(r\) so small that even a concentric circle of twice the radius would lie entirely in the domain \(G\) and enclose none of the other excluded points. We call the domain inside \(L\), with the origin excluded, \(K\). The inequality
\[0<|x| \leqq r\]
defines it. In this domain \(K\), and also in the larger disk of twice the radius, with the center excluded, \(z\) has by hypothesis the character of a single-valued rational function and takes none of the three values \(a\), \(b\), \(c\).

If, as before, we form the logarithms of the cross-ratios \((z,\penalty300  a,\penalty300  b,\penalty300  c)\) and denote them in general by \(\lambda\), these are regular functions throughout the domain \(G\) (we do not count the excluded points as belonging to \(G\)) and nowhere take the value 0. But they need not be single-valued, even in the little domain we have called \(K\). Each function \(\lambda(x)\) may change by a multiple of \(\pm 2\pi i\) along a closed curve around the origin. But at each point of \(G\) the reduced value of a function \(\lambda(x)\) is perfectly definite and different from 0.

\NFolio{SC04}{1259}If we follow these reduced values of the functions \(\lambda\) along \(L\) in the positive direction of the circle, we may come to points of discontinuity where, for one or more of the functions \(\lambda\), the imaginary part of the reduced value jumps from \(+\pi i\) to \(-\pi i\) or vice versa. We call the number of these points \(h\). It is necessarily finite, since the functions \(\lambda\) are regular. These \(h\) points, one of which we take as the first and denote by \(c_0\), divide the circumference into \(h\) intervals. Imagine a straight line \(L'\) drawn from the origin through \(c_0\). As long as we do not cross this line, the functions \(\lambda\) are single-valued in the region \(K\) and also in the disk of twice the radius.

On each interval of the circle \(L\) the reduced values of the \(\lambda\) vary continuously. But the absolute values of these reduced values vary continuously even as we pass from one interval to the next. For the real part stays continuous, and the imaginary part, when it is discontinuous, jumps from a value \(\pm\pi i\) to its opposite, so that its square too is continuous. We can therefore speak of the minimum of the absolute values of the reduced values of the functions \(\lambda\) over the whole circle \(L\), and we now denote this minimum by \(n\).

We have thus defined a quantity that is certainly positive and has the following property. If we take any point \(x_0\) on \(L\) and any one of the functions \(\lambda(x)\), then the absolute value of \(\lambda(x_0)\), and also that of the corresponding reduced value, is greater than or equal to \(n\).

Let us now define the functions \(\lambda(x) = \log(z,\penalty300  a,\penalty300  b,\penalty300  c)\) more precisely by stipulating that their values on the first interval of the circle \(L\) are to be reduced. We then have only six distinct functions \(\lambda\). Take one of them. On the first interval of \(L\) the value of \(\lambda\) is reduced. On the second, \(\lambda\) can evidently differ from the reduced value only by \(2\varepsilon_1\pi i\), where \(\varepsilon_1 = -1\), 0 or 1, on the third by \(2\varepsilon_1\pi i+2\varepsilon_2\pi i\), where the same holds for \(\varepsilon_2\), etc. Thus on each of the \(h\) intervals \(\lambda(x)\) can differ from the corresponding reduced value only by a quantity \(2h'\pi i\), where the integer \(h'\) has absolute value less than \(h\). When we return from the last interval through the point \(c_0\) to the first, the function \(\lambda(x)\) may have changed by \(2k\pi i\), but the absolute value of \(k\) must again be less than or equal to \(h\).

If we form the difference
\[\lambda(x)-k\log\left(\frac{x}{c_0}\right) = \phi(x)\]
\NFolio{SC04}{1260}this analytic function is regular and single-valued in the region \(K\) and in the larger circle of radius \(2r\) even when \(x\) crosses the line \(L'\). In considering the values that this single-valued function takes in the circle \(K\), we can evidently confine ourselves to the values of \(\lambda(x)\) and \(\log\left(\frac{x}{c_0}\right)\) that these functions take as long as we do not cross the line \(L'\). We therefore assume that the imaginary part of \(\log\left(\frac{x}{c_0}\right)\) lies between 0 and \(2\pi i\).

Now let \(x'\) be an arbitrary point of the region \(K\). From the origin we draw a straight line through \(x'\) meeting \(L\) at \(x_0\), and about \(x_0\) we draw a circle of radius \(r\).

The function \(\lambda(x)\) need not take a reduced value at \(x_0\) but may differ from it by \(2h'\pi i\). However, \(|h'|<h\), and if we introduce
\[\lambda(x) = 2h'\pi i+\lambda_1(x)\]
then \(\lambda_1(x)\) is one of the functions
\[\log(z, a, b, c)\]
defined so that it takes a reduced value at \(x_0\).

At \(x_0\) all these functions, and also their reduced values, have absolute values greater than or equal to \(n\).

Throughout the interior of the circle drawn with radius \(r\) about \(x_0\), \(z\) behaves like a rational function and takes none of the three values \(a\), \(b\), \(c\).

We can therefore apply \Go{en-5-tIV}{Theorem IV} to the function \(\lambda_1(x)\) and so get
\[|\lambda(x)|<2h\pi+\frac{\omega}{\sqrt{n}}\left(\frac{r}{r-|x-x_0|}\right)^4.\]

This holds throughout the disk about \(x_0\) and hence also at \(x'\). But since \(x'\) lies on the straight line between 0 and \(x_0\), and \(|x_0| = r\), we have
\[r-|x'-x_0| = |x'|.\]
Hence for the point \(x'\) in particular we have
\[|\lambda(x)|<2h\pi+\frac{\omega}{\sqrt{n}}\left|\frac{r}{x}\right|^4\]
\NFolio{SC04}{1261}and a fortiori, since \(|x'| \leqq r\),
\[|\lambda(x)|<\left(2h\pi+\frac{\omega}{\sqrt{n}}\right)\left|\frac{r}{x}\right|^4.\]
At \(x'\) the imaginary part of the function \(\log\left(\frac{x}{c_0}\right)\) has absolute value less than or equal to \(2\pi\). The real part is negative, and its absolute value is
\[\log\left|\frac{r}{x}\right|<\left|\frac{r}{x}\right|\]
so we get
\[\left|\log\left(\frac{x}{c_0}\right)\right|<2\pi+\left|\frac{r}{x}\right|\]
and a fortiori
\[\left|\log\left(\frac{x}{c_0}\right)\right|<(2\pi+1)\left|\frac{r}{x}\right|^4.\]
Since, further, \(|k| \leqq h\), it follows that
\[\left|k\log\left(\frac{x}{c_0}\right)\right|<h(2\pi+1)\left|\frac{r}{x}\right|^4.\]

For the value of the function
\[\phi(x) = \lambda(x)-k\log\left(\frac{x}{c_0}\right)\]
at \(x'\) we thus get
\[|\phi(x)|<\frac{T}{|x|^4}\]
where \(T\) denotes the constant
\[T = \left((4\pi+1)h+\frac{\omega}{\sqrt{n}}\right)r^4.\]
We have derived the inequality for a particular point \(x'\). But \(x'\) may be any point whatever of the region \(K\), so the inequality holds throughout \(K\). Thus, however close \(x\) comes to the origin, the absolute value of the function \(x^4\phi(x)\) stays below a certain quantity independent of \(x\).

By a very familiar theorem in the theory of functions, easily deduced from \Name{Cauchy}'s theorem, it follows that \(x = 0\) is no singular point for the function \(x^4\phi(x)\). At \(x = 0\), \(x^4\phi(x)\) must behave like an entire function and \(\phi(x)\) itself like a rational function. But we have \NFolio{SC04}{1262}\[\log\frac{z-a}{z-b}\cdot\frac{c-b}{c-a} = \phi(x)+k\log\left(\frac{x}{c_0}\right)\]
hence the derivative of this logarithm must also behave like a rational function at \(x = 0\). The same holds for the derivative of
\[\log\frac{z-a}{z-c}\cdot\frac{b-c}{b-a}\]
and hence also for the quotient of the two. This quotient is a linear function of \(z\), namely
\[\frac{z-b}{z-c}\cdot\frac{a-c}{a-b}.\]
Thus \(z\) itself must have the character of a rational function at \(x = 0\).

What holds at \(x = 0\) holds also at the other excluded points.

Incidentally, we can drop the assumption that \(z\) takes none of the values \(a\), \(b\), \(c\) anywhere in the domain \(G\). Suppose instead that \(z\) equals \(a\), \(b\) or \(c\) at some points, but that there are only finitely many of them. We add them to the excluded points, and the conclusion still holds that at all the excluded points \(z\) must behave like a rational function. Conversely we can say that if one of these points is an essential singular point, the equations \(z = a\), \(b\), \(c\) have infinitely many roots in the domain \(G\).

\selectlanguage{english}\frenchspacing
\UnitStart{5a}{No. 5a}{5a. Remark on Picard’s theorem (1906)}
\Source{\emph{Sitzungsber.\ Preuss.\ Akad.\ Wiss.} (1906), pp.~32--36. Supplement to no.~5.}
\PaperTitle{\NFolio{SC06}{32}A Remark on My Communication: On Picard's Theorem and Borel's Inequalities.}
\Center{(Sitzungsberichte 1904, XLII.)}
\Center{By F. \Name{Schottky}.}
\noindent One of the theorems stated in that paper contains the factor \(n\), defined as the least of the absolute values of the three expressions
\[\log\left(\frac{z_0-b}{z_0-c}\cdot\frac{a-c}{a-b}\right), \quad \log\left(\frac{z_0-c}{z_0-a}\cdot\frac{b-a}{b-c}\right), \quad \log\left(\frac{z_0-a}{z_0-b}\cdot\frac{c-b}{c-a}\right).\]

Here the symbol ``\(\log\)'' denotes the reduced logarithm, whose second coordinate is less than or equal to \(\pi\) but greater than \(-\pi\). \(a\), \(b\), and \(c\) are three distinct constants, and \(z_0\) is the value of the function \(z\) at the center \(x_0\).

This does determine the value of \(n\) from that of \(z_0\). But before we can say that \(n\) is defined analytically as a function of the two coordinates of \(z_0\), we must regard \(z_0\) as a variable and specify, for each of the three expressions just given, in what part of the \(z_0\)-plane its absolute value is the least of the three. At first one might suspect that the curves separating the three domains from one another are transcendental. This, however, is not the case. The first, second, or third expression has the least absolute value according as the first, second, or third term in the identity
\[(z_0-a)(b-c)+(z_0-b)(c-a)+(z_0-c)(a-b)=0\]
is the least in absolute value. Thus three circular arcs form the boundary of the three domains. They meet at their endpoints at an angle of \(120^{\circ}\).

Simple as this is, we must still prove that we have given the boundaries of the domains correctly. For \(a\), \(b\), \(c\) we may take the special values \(1\), \(0\), and \(\infty\). We will denote the variable \(z_0\) \NFolio{SC06}{33}by \(u\). We have to show, then, that \(|\log(u)|\) is the least of the three values
\[|\log(u)|, \quad \left|\log\left(\frac{1}{1-u}\right)\right|, \quad \left|\log\left(1-\frac{1}{u}\right)\right|\]
if and only if \(|1-u|\) is the least of the three values \(|1-u|\), \(|u|\), and \(1\).

We must first observe that although \(\log(u)\) is a discontinuous function, its absolute value is continuous even as we cross the negative real axis. For \(u=0\) and \(u=\infty\), \(|\log(u)|\) does become infinite, but its reciprocal tends continuously to \(0\) as we approach these points. Further, we have without exception
\[\left|\log\left(\frac{1}{u}\right)\right|=|\log(u)|\]
and also, if \(u\) and \(u'\) are complex conjugates, \(|\log(u')|=|\log(u)|\). In all these respects \(|\log(u)|\) behaves just as \(\left|u+\frac{1}{u}\right|\) does, for example.

The domain \(G\) in which we have
\[|1-u|\leqq|u| \text{ and } \leqq 1\]
is bounded by a circular arc and its chord. The arc is part of the circle drawn about the point \(1\) with radius \(1\). Its length is \(\frac{4\pi}{3}\). Its endpoints are the roots of the equation \(u^{2}-u+1=0\), and the midpoint of the arc is the point \(u=2\). Along the chord the real part of \(u\) is \(\frac{1}{2}\), so that here \(u\) and \(1-u\) are complex conjugates.

To show first that throughout the domain \(G\) we have \(|\log(u)|\leqq\left|\log\left(\frac{1}{1-u}\right)\right|\), let us consider the quotient
\[\frac{\log(u)}{\log\left(\frac{1}{1-u}\right)}=F(u).\]

This function is discontinuous along the two portions of the real axis from \(0\) to \(-\infty\) and from \(1\) to \(\infty\), of which the second, from \(u=1\) to \(u=2\), extends into the domain \(G\). Everywhere else \(F(u)\) is regular. The absolute value of \(F(u)\), on the other hand, is finite and continuous in every finite domain that does not contain the origin --- certainly, then, in the domain \(G\) and \NFolio{SC06}{34}beyond it. Hence \(|F(u)|\) must have a maximum in the domain \(G\) and must attain it either on the boundary or on the segment from \(1\) to \(2\).

On the segment from \(1\) to \(2\), \(\log(u)\) is real, positive, and \(\leqq\log(2)\), whereas \(\log\left(\frac{1}{1-u}\right)\) is imaginary and greater in absolute value than \(\pi\), since its imaginary part is \(\pi i\). Consequently \(|F(u)|\) is less than \(1\) all along this segment.

Along the chord \(u\) and \(1-u\) are conjugate values, and hence
\[|\log(u)|=|\log(1-u)|=\left|\log\left(\frac{1}{1-u}\right)\right|\]
thus \(|F(u)|\) is equal to \(1\) along the chord.

At the points of the arc we may put
\[\log\left(\frac{1}{1-u}\right)=i\phi\]
here \(\phi\) varies between \(\pi\) and \(\frac{\pi}{3}\) on one half of the arc, and between \(-\pi\) and \(\frac{-\pi}{3}\) on the other.

If we confine ourselves to one half, we have
\[\begin{gathered} \phi=\pi-2\omega, \quad 0\leqq\omega\leqq\frac{\pi}{3}; \\ \log\left(\frac{1}{1-u}\right)=i(\pi-2\omega), \quad 1-u=-e^{2i\omega}, \\ u=e^{i\omega}\cdot 2\cos(\omega), \quad \log(u)=i\omega+\log(2\cos(\omega)). \end{gathered}\]

Hence, if for brevity we denote the positive quantity \(\log(2\cos(\omega))\) by \(f(\omega)\), we have
\[\begin{gathered} |F(u)|^{2}=\frac{\omega^{2}+(f(\omega))^{2}}{(\pi-2\omega)^{2}}, \\ 1-|F(u)|^{2}=\frac{(\pi-\omega)(\pi-3\omega)-(f(\omega))^{2}}{(\pi-2\omega)^{2}} \end{gathered},\]
and so \(1-|F(u)|\) has the same sign as
\[g(\omega)=\sqrt{(\pi-\omega)(\pi-3\omega)}-f(\omega).\]

But we have
\[g'(\omega)=tg(\omega)-\frac{2\pi-3\omega}{\sqrt{(\pi-\omega)(\pi-3\omega)}}\]
\NFolio{SC06}{35}and for \(0\leqq\omega<\frac{\pi}{3}\),
\[tg(\omega)<\sqrt{3}, \quad \frac{2\pi-3\omega}{\sqrt{(\pi-\omega)(\pi-3\omega)}}>\sqrt{3}.\]

For
\[(2\pi-3\omega)^{2}=3(\pi-\omega)(\pi-3\omega)+\pi^{2}.\]
It follows that \(g'(\omega)\) is negative and \(g(\omega)\) increases as the argument decreases. Since \(g(\omega)=0\) for \(\omega=\frac{\pi}{3}\), \(g(\omega)\) is positive for smaller values. Again we find that \(|F(u)|\leqq 1\).

The same holds for the other half of the arc, since conjugate values of \(u\) give the same value of \(|F(u)|\).

Thus neither on the boundary of \(G\) nor on the segment from \(1\) to \(2\) does \(|F(u)|\) exceed \(1\), and so we have \(|F(u)|<1\) everywhere in the interior. That is,
\[|\log(u)|\leqq\left|\log\left(\frac{1}{1-u}\right)\right| \text{ for } |u-1|\leqq 1, \quad |u-1|\leqq|u|.\]
If we replace \(u\) by \(\frac{1}{u}\), it follows that under precisely the same conditions on \(u\) we have
\[|\log(u)|\leqq\left|\log\left(1-\frac{1}{u}\right)\right|.\]
Thus in the domain \(G\), \(|\log(u)|\) is the least of the three values \(|\log(u)|\), \(\left|\log\left(\frac{1}{1-u}\right)\right|\), and \(\left|\log\left(1-\frac{1}{u}\right)\right|\).

If we replace \(u\) by \(\frac{1}{1-u}\) or by \(1-\frac{1}{u}\), we get a second domain
\[|u|\leqq 1, \quad |u|\leqq|1-u|\]
in which the second value is the least, and a third
\[|u|\geqq 1, \quad |u-1|\geqq 1\]
in which the last is the least. Together the three domains cover the whole plane. This proves the theorem in question.

Mr. \Name{Vivanti} mentions my paper on \Name{Picard}'s theorem in his book ``Theorie der eindeutigen analytischen Funktionen'' (p. 293, note) and adds, ``According to the author, his proof is for the most part merely a recasting of \Name{Borel}'s.'' In reply I must point out that the remark to which \NFolio{SC06}{36}Mr. \Name{Vivanti} refers by no means gives a full account of what my paper contains. The subject of my paper is the proof of \Name{Picard}'s \Sp{general} theorem (cf. the summary on p. 1243 and the wording of the theorem on p. 1258 of the Sitzungsberichte for 1904). As is well known, Mr. \Name{Borel} did not prove \Sp{this} theorem, which is fundamental to the whole of analysis. His proof applies only to the special case of transcendental entire functions. The problem of proving the general theorem directly was posed ten years ago by Mr. \Name{Picard} immediately after \Name{Borel}'s communication\Fn{Remarques sur la communication précédente de M. \Name{Borel}. Par M. \Name{Émile Picard}. Comptes rendus 1896, p. 1048.}, and the conjecture Mr. \Name{Picard} expresses, ``that in this case an analysis of the kind Mr. \Name{Borel} used would not suffice to arrive at a proof,'' is borne out by my paper. For in \Go{en-5-s3}{§ 3} the proof of the general theorem requires, in addition to \Name{Borel}'s fundamental ideas, whose importance my own investigation brings out once again, a second chain of reasoning.

\ShortRule
\Center{Issued January 25.}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Schottky wrote in German. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
% \TermRow{number}{original}{English}{page of the print}{page, reference and remark}
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Conformal mapping and functions of a complex variable}
\TermRow{1}{absoluter Betrag; absoluter Wert; absoluter Werth}{absolute value}{SC77-325}{1, p.~325. \Go{ref-11}{[11] Harkness and Morley}, p.~13}
\TermRow{2}{Entwicklung}{expansion}{SC77-329}{1, p.~329}
\TermRow{3}{Bereich}{domain; region}{SC77-300}{1, p.~300}
\TermRow{4}{Stelle}{place}{SC77-301}{1, p.~301. The place of a prime number corresponds to the point of a Riemann surface.}
\TermRow{5}{Ordnungszahl}{order number}{SC77-309}{1, p.~309. The exponent of the highest power of a prime divisor in a number.}
\TermRow{6}{Nullpunkt; Nullpunct}{origin}{SC77-304}{1, p.~304. \Go{ref-17}{[17] Salmon, space}, p.~14; \Go{ref-19}{[19] Veblen and Young}, p.~13}
\TermRow{7}{Flächeninhalt}{area}{SC77-330}{1, p.~330. \Go{ref-17}{[17] Salmon, space}, p.~19; \Go{ref-16}{[16] Salmon, curves}, p.~246}
\TermRow{8}{Schar; Schaar}{family}{SC87-232}{2, p.~232}
\TermRow{9}{convex}{convex}{SC77-300}{1, p.~300}
\TermRow{10}{Begrenzung; Rand}{boundary}{SC77-300}{1, p.~300}
\TermRow{11}{innere Punkte}{interior point}{SC77-300}{1, p.~300}
\TermRow{12}{Eckpunkt}{vertex}{SC77-331}{1, p.~331. \Go{ref-17}{[17] Salmon, space}, p.~19; \Go{ref-19}{[19] Veblen and Young}, p.~37}
\TermRow{13}{obere Grenze; untere Grenze}{upper limit, lower limit}{SC88a-322}{3, p.~322. Of an integral.}
\TermRow{14}{Halbebene}{half-plane}{SC77-300}{1, p.~300. \Go{ref-10}{[10] Hardy and Riesz}, p.~19. The positive half-plane is the upper half-plane.}
\TermRow{15}{Fortsetzung; fortsetzbar}{continuation}{SC77-304}{1, p.~304. \Go{ref-20}{[20] Whittaker and Watson}, p.~141 (\emph{analytic continuation}); \Go{ref-6}{[6] Forsyth}, p.~54}
\TermRow{16}{Funktion; Function; Funktionen; Functionen}{function}{SC06-35}{5a, p.~35}
\TermRow{17}{ganze Function}{polynomial; entire function}{SC77-301}{1, p.~301. \Go{ref-7}{[7] Goursat~II}, p.~21 (\emph{integral function}); \Go{ref-20}{[20] Whittaker and Watson}, p.~139 (\emph{integral function}). In algebra \emph{ganze Funktion} is a polynomial, in the theory of functions a function without a finite singular point.}
\TermRow{18}{Integralfunction}{integral function}{SC77-311}{1, p.~311. Here \(dF/dp\) is rational in \(p,q\). R.~Le Vavasseur (1902), p.~81, calls \(F\) an Abelian integral. It may have periods. For the three kinds see paper~2, p.~253.}
\TermRow{19}{ganze rationale Function}{polynomial}{SC77-301}{1, p.~301. \Go{ref-13}{[13] Netto, tr. Cole}, p.~14; \Go{ref-12}{[12] Mathews}, p.~25}
\TermRow{20}{rationale Function; rationaler Functionen}{rational function}{SC77-301}{1, p.~301. \Go{ref-20}{[20] Whittaker and Watson}, p.~238; \Go{ref-11}{[11] Harkness and Morley}, p.~119}
\TermRow{21}{algebraische Function; algebraischen Functionen}{algebraic function}{SC77-310}{1, p.~310. \Go{ref-6}{[6] Forsyth}, p.~168; \Go{ref-11}{[11] Harkness and Morley}, p.~14}
\TermRow{22}{analytische Function}{analytic function}{SC77-333}{1, p.~333. \Go{ref-20}{[20] Whittaker and Watson}, p.~83; \Go{ref-11}{[11] Harkness and Morley}, p.~101}
\TermRow{23}{eindeutig; mehrdeutig; vieldeutig}{single-valued, many-valued}{SC77-300}{1, p.~300. \Go{ref-6}{[6] Forsyth}, p.~22 (\emph{uniform}); \Go{ref-11}{[11] Harkness and Morley}, p.~14 (\emph{one-valued})}
\TermRow{24}{singulärer Punkt; singuläre Stelle}{singular point}{SC77-331}{1, p.~331. \Go{ref-20}{[20] Whittaker and Watson}, p.~83; \Go{ref-11}{[11] Harkness and Morley}, p.~106}
\TermRow{25}{wesentlich singuläre Stelle; wesentlich singulären}{essential singular point}{SC77-341}{1, p.~341. \Go{ref-6}{[6] Forsyth}, p.~36 (\emph{essential singularity}); \Go{ref-20}{[20] Whittaker and Watson}, p.~138 (\emph{essential singularity})}
\TermRow{26}{Potenzreihe}{power series}{SC77-337}{1, p.~337. \Go{ref-20}{[20] Whittaker and Watson}, p.~31; \Go{ref-11}{[11] Harkness and Morley}, p.~86}
\TermRow{27}{Convergenz; convergent}{convergence, convergent}{SC87-231}{2, p.~231. \Go{ref-20}{[20] Whittaker and Watson}, p.~13; \Go{ref-11}{[11] Harkness and Morley}, p.~62}
\TermRow{28}{conforme Abbildung; conform}{conformal mapping}{SC77-300}{1, p.~300. \Go{ref-6}{[6] Forsyth}, p.~57 (\emph{conformal representation}). English said \emph{conformal representation} at the time.}
\TermRow{29}{Abbildung}{mapping}{SC77-300}{1, p.~300}
\TermRow{30}{mehrfach zusammenhängend; einfach zusammenhängend; zusammenhängend}{multiply connected, simply connected, connected}{SC77-300}{1, p.~300. \Go{ref-6}{[6] Forsyth}, p.~329; \Go{ref-11}{[11] Harkness and Morley}, p.~227}
\TermRow{31}{Gebiet}{domain}{SC77-300}{1, p.~300}
\TermRow{32}{Grenze; Grenzlinie}{boundary; limit; bound}{SC77-300}{1, p.~300}
\TermRow{33}{symmetrisch; Symmetrie}{symmetric, symmetry}{SC77-320}{1, p.~320}
\TermRow{34}{Substitution; Substitutionen}{substitution}{SC77-321}{1, p.~321. \Go{ref-4}{[4] Dickson, \emph{Equations}}, p.~19; \Go{ref-13}{[13] Netto, tr. Cole}, p.~14}
\TermRow{35}{lineare Transformation; lineare Transformationen; lineare Substitution; linearen Substitutionen}{linear transformation, linear substitution}{SC77-330}{1, p.~330. \Go{ref-6}{[6] Forsyth}, p.~595; \Go{ref-13}{[13] Netto, tr. Cole}, p.~27}
\TermRow{36}{Doppelverhältniss; Doppelverhältnis; Doppelverhältnisse}{cross-ratio}{SC87-241}{2, p.~241. \Go{ref-20}{[20] Whittaker and Watson}, p.~531; \Go{ref-15}{[15] Reye}, p.~65 (\emph{anharmonic ratio})}
\TermRow{37}{Nullfläche; Nullgebiet}{zero region, zero domain}{SC87-228}{2, p.~228. Schottky's words for the region of the plane outside the circles, the one with the index 0; today the fundamental domain of a Schottky group.}
\TermRow{38}{Logarithmus}{logarithm}{SC77-311}{1, p.~311}
\Subhead{Abelian and theta functions}
\TermRow{39}{Moduln}{moduli}{SC87-238}{2, p.~238. Also \emph{Periodicitäts-Moduln}, moduli of periodicity: the periods of an integral.}
\TermRow{40}{Norm}{norm}{SC77-317}{1, p.~317. \Go{ref-14}{[14] Reid}, p.~154; \Go{ref-12}{[12] Mathews}, p.~105}
\TermRow{41}{periodisch}{periodic}{SC77-311}{1, p.~311}
\TermRow{42}{Charakter; Charaktere}{character}{SC77-301}{1, p.~301. \Go{ref-12}{[12] Mathews}, p.~14; \Go{ref-5}{[5] Dickson~I}, p.~32}
\TermRow{43}{elliptischen Functionen; elliptische Function}{elliptic function}{SC77-323}{1, p.~323. \Go{ref-9}{[9] Hancock}, p.~170; \Go{ref-8}{[8] Greenhill}, p.~16}
\TermRow{44}{Stufe}{grade}{SC87-230}{2, p.~230. Schottky's word: an index of \(h\) elements is of grade \(h\), and so are the functions and constants that he forms from the theta functions.}
\TermRow{45}{Thetafunction; Thetafunctionen}{theta function}{SC87-228}{2, p.~228. \Go{ref-20}{[20] Whittaker and Watson}, p.~463 (\emph{theta-function}); \Go{ref-1}{[1] Baker}, p.~303}
\TermRow{46}{Integral erster Gattung; Integrale 1. Gattung; Integral dritter Gattung; Integrale 3. Gattung}{integral of the first, second, third kind}{SC77-316}{1, p.~316. \Go{ref-1}{[1] Baker}, p.~16 (\emph{integral of the first kind}); \Go{ref-6}{[6] Forsyth}, p.~394 (\emph{integral of the first kind})}
\TermRow{47}{Periode; halbe Periode}{period, half-period}{SC77-303}{1, p.~303. \Go{ref-1}{[1] Baker}, p.~297; \Go{ref-6}{[6] Forsyth}, p.~85}
\TermRow{48}{Abelsche Function; Abelsche Functionen}{Abelian function}{SC77-312}{1, p.~312. \Go{ref-1}{[1] Baker}, p.~32; \Go{ref-2}{[2] Baker, \emph{Multiply Periodic}}, p.~39}
\TermRow{49}{Wurzelfunction; Wurzelfunctionen}{root function}{SC88a-319}{3, p.~319. \Go{ref-1}{[1] Baker}, p.~400}
\TermRow{50}{Charakteristik}{characteristic}{SC88a-304}{3, p.~304. \Go{ref-1}{[1] Baker}, p.~32}
\TermRow{51}{syzygetisch; azygetisch}{syzygetic, azygetic}{SC88a-305}{3, p.~305. \Go{ref-1}{[1] Baker}, p.~487}
\TermRow{52}{Hauptreihe}{principal series}{SC88a-314}{3, p.~314. Schottky's word for \(2\varrho+1\) theta functions that are all even or all odd and azygetic three at a time.}
\TermRow{53}{gerade Function; gerade Functionen; ungerade Function; ungerade Functionen}{even function, odd function}{SC77-348}{1, p.~348. \Go{ref-20}{[20] Whittaker and Watson}, p.~313; \Go{ref-11}{[11] Harkness and Morley}, p.~470}
\TermRow{54}{gleichartig}{of the same parity}{SC88a-307}{3, p.~307}
\TermRow{55}{Index; Indices}{index, indices}{SC77-317}{1, p.~317}
\TermRow{56}{Rang}{rank}{SC77-315}{1, p.~315. Weierstrass's word for the genus of an algebraic equation. For the history of the word \emph{Geschlecht} see the note on paper~2, p.~260.}
\TermRow{57}{algebraisches Gebilde}{algebraic configuration}{SC77-312}{1, p.~312. Weierstrass's word; the totality of the pairs of values that satisfy an equation, now an algebraic curve or a Riemann surface.}
\TermRow{58}{hyperelliptisch}{hyperelliptic}{SC77-330}{1, p.~330. \Go{ref-1}{[1] Baker}, p.~40}
\TermRow{59}{Nullwerth; Theta-Nullwerthe}{zero, zero value}{SC87-270}{2, p.~270. \Go{ref-1}{[1] Baker}, p.~303. On p.~270 of paper~2 the word means a zero of a function. In paper~3, p.~316, a zero value is the value of a theta function at the origin, now called a theta constant.}
\TermRow{60}{Göpelsches System; Göpel}{Göpel system}{SC88a-349}{3, p.~349}
\TermRow{61}{Moduln}{moduli}{SC87-238}{2, p.~238. \Go{ref-1}{[1] Baker}, p.~39}
\TermRow{62}{Curve}{curve}{SC77-314}{1, p.~314}
\TermRow{63}{Doppeltangente}{bitangent}{SC88a-321}{3, p.~321. \Go{ref-16}{[16] Salmon, curves}, p.~220}
\TermRow{64}{Doppelpunkt; Doppelpunct}{double point}{SC77-349}{1, p.~349. \Go{ref-17}{[17] Salmon, space}, p.~49; \Go{ref-19}{[19] Veblen and Young}, p.~70}
\TermRow{65}{Kegelschnitt}{conic}{SC88a-337}{3, p.~337. \Go{ref-17}{[17] Salmon, space}, p.~14; \Go{ref-19}{[19] Veblen and Young}, p.~36}
\Subhead{Numbers and algebra}
\TermRow{66}{ganze Zahl}{integer}{SC77-303}{1, p.~303. \Go{ref-14}{[14] Reid}, p.~13; \Go{ref-12}{[12] Mathews}, p.~13}
\TermRow{67}{theilbar}{divisible}{SC77-300}{1, p.~300. \Go{ref-14}{[14] Reid}, p.~20; \Go{ref-12}{[12] Mathews}, p.~15}
\TermRow{68}{Theiler}{divisor}{SC77-300}{1, p.~300. \Go{ref-14}{[14] Reid}, p.~20; \Go{ref-12}{[12] Mathews}, p.~13}
\TermRow{69}{Vielfaches; Multiplum}{multiple}{SC87-257}{2, p.~257. \Go{ref-14}{[14] Reid}, p.~37; \Go{ref-12}{[12] Mathews}, p.~13}
\TermRow{70}{relativ prim}{relatively prime}{SC77-307}{1, p.~307. \Go{ref-12}{[12] Mathews}, p.~59; \Go{ref-18}{[18] Smith}, p.~242. The same as \emph{teilerfremd}, coprime; the two words are kept apart.}
\TermRow{71}{Zerlegung}{decomposition}{SC77-302}{1, p.~302. \Go{ref-18}{[18] Smith}, p.~223; \Go{ref-12}{[12] Mathews}, p.~71}
\TermRow{72}{unzerlegbar}{irreducible}{SC87-259}{2, p.~259. He says it of polynomials that are not a product of two others, and uses \emph{irreductibel} for equations in the same sense.}
\TermRow{73}{irreductibel; irreductiblen}{irreducible}{SC77-312}{1, p.~312. \Go{ref-4}{[4] Dickson, \emph{Equations}}, p.~46; \Go{ref-13}{[13] Netto, tr. Cole}, p.~174}
\TermRow{74}{congruent; incongruent}{congruent, incongruent}{SC77-320}{1, p.~320. \Go{ref-14}{[14] Reid}, p.~30; \Go{ref-12}{[12] Mathews}, p.~15}
\TermRow{75}{Congruenz}{congruence}{SC88a-308}{3, p.~308. \Go{ref-14}{[14] Reid}, p.~30; \Go{ref-12}{[12] Mathews}, p.~13}
\TermRow{76}{Rest}{remainder; residue}{SC87-240}{2, p.~240. \Go{ref-14}{[14] Reid}, p.~33; \Go{ref-12}{[12] Mathews}, p.~274. Remainder of a division, residue for a modulus.}
\TermRow{77}{unendlich viele}{infinitely many}{SC77-310}{1, p.~310}
\TermRow{78}{conjugirt}{conjugate}{SC77-304}{1, p.~304. \Go{ref-14}{[14] Reid}, p.~154; \Go{ref-12}{[12] Mathews}, p.~70}
\TermRow{79}{conjugirt imaginär; conjugirt complex}{complex conjugate}{SC77-313}{1, p.~313}
\TermRow{80}{Basis}{basis}{SC88a-311}{3, p.~311. \Go{ref-14}{[14] Reid}, p.~83}
\TermRow{81}{Fundamentalsystem}{fundamental system}{SC88a-308}{3, p.~308. Kronecker's word for a basis of the integers of a field.}
\TermRow{82}{Fundamentalgleichung}{fundamental equation}{SC88a-334}{3, p.~334}
\TermRow{83}{Einheit}{unit}{SC87-246}{2, p.~246. \Go{ref-14}{[14] Reid}, p.~13}
\TermRow{84}{Geschlecht}{genus}{SC87-261}{2, p.~261. \Go{ref-12}{[12] Mathews}, p.~135; \Go{ref-18}{[18] Smith}, p.~218}
\TermRow{85}{reducirt}{reduced}{SC87-237}{2, p.~237. \Go{ref-12}{[12] Mathews}, p.~66 (\emph{reduced form}). For the logarithm in paper~5, p.~1246, the reduced value (\emph{reducirter Werth}) is the principal value with argument in \((-\pi,\pi]\).}
\TermRow{86}{Determinante}{determinant}{SC88a-319}{3, p.~319. \Go{ref-13}{[13] Netto, tr. Cole}, p.~153; \Go{ref-3}{[3] Chrystal}, p.~489}
\TermRow{87}{äquivalent}{equivalent}{SC88b-197}{4, p.~197. \Go{ref-12}{[12] Mathews}, p.~13; \Go{ref-18}{[18] Smith}, p.~217}
\TermRow{88}{ganzzahlig}{integral}{SC77-304}{1, p.~304}
\Subhead{Words of general use}
\TermRow{89}{System}{system}{SC77-302}{1, p.~302}
\TermRow{90}{Vermutung}{conjecture}{SC06-35}{5a, p.~35}
\TermRow{91}{Satz; Theorem}{theorem}{SC77-300}{1, p.~300}
\TermRow{92}{Hülfssatz}{lemma}{SC04-1248}{5, p.~1248}
\TermRow{93}{Beweis}{proof}{SC77-300}{1, p.~300}
\TermRow{94}{Voraussetzung}{hypothesis; assumption}{SC77-321}{1, p.~321}
\TermRow{95}{Bedingung; nothwendig und hinreichend}{condition, necessary and sufficient}{SC77-300}{1, p.~300}
\TermRow{96}{Grösse}{quantity}{SC77-300}{1, p.~300. \Go{ref-11}{[11] Harkness and Morley}, p.~17; \Go{ref-7}{[7] Goursat~II}, p.~18}
\TermRow{97}{Veränderliche; Variable; Variabeln}{variable; indeterminate}{SC88a-318}{3, p.~318. \Go{ref-20}{[20] Whittaker and Watson}, p.~42; \Go{ref-11}{[11] Harkness and Morley}, p.~13}
\TermRow{98}{Coefficient}{coefficient}{SC77-301}{1, p.~301}
\TermRow{99}{Reihe}{series; row}{SC77-304}{1, p.~304}
\TermRow{100}{Glied; Anfangsglied}{term, initial term}{SC77-307}{1, p.~307}
\TermRow{101}{Ableitung; Differentialquotient}{derivative}{SC77-311}{1, p.~311. \Go{ref-20}{[20] Whittaker and Watson}, p.~439; \Go{ref-11}{[11] Harkness and Morley}, p.~13}
\TermRow{102}{Functionentheorie}{theory of functions}{SC04-1256}{5, p.~1256. \Go{ref-11}{[11] Harkness and Morley}, p.~18}
\TermRow{103}{Gesammtheit}{totality}{SC87-231}{2, p.~231}
\TermRow{104}{Gruppe}{group}{SC77-307}{1, p.~307. \Go{ref-4}{[4] Dickson, \emph{Equations}}, p.~19; \Go{ref-13}{[13] Netto, tr. Cole}, p.~21}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in these papers or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each paper; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here. The letters need to be read afresh in each paper. The \(J\) of paper~2 is an integral and the \(J\) of paper~3 a polynomial in theta constants. A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Conformal mapping and groups of circles}
\KSym{SC77-300}{1, p.~300}{\(A,\ L,\ x\)}{The domain, its boundary and the complex coordinate. The positive half-plane is the upper half-plane. The real line bounds it, and \(i\) lies inside it.}
\KSym{SC77-301}{1, p.~301}{\(K(x)\)}{A single-valued function with the prescribed singular parts in the interior and real values on the boundary. See also \Go{en-f-SC77-306}{1, p.~306}.}
\KSym{SC77-311}{1, p.~311}{\emph{Integralfunction}}{An integral function of \(p,q\) has the form \(\int R(p,q)\,dp\), with \(R\) rational on the curve. This is what \href{https://www.numdam.org/item/AFST_1902_2_4__45_0.pdf}{R.~Le Vavasseur, p.~81}, calls an Abelian integral. It may have periods. See also paper~2, \Go{en-f-SC87-264}{2, p.~264}.}
\KSym{SC77-315}{1, p.~315}{\(\varrho\), rank}{The number of gaps in the sequence of possible pole orders at a single place. It is the genus, Riemann's \(p\).}
\KSym{SC77-346}{1, p.~346}{\emph{Transformation der reciproken Radien}}{The transformation by reciprocal radii is inversion in the boundary circle. Inversion takes the domain into its reflected copy.}
\KSym{SC87-228}{2, p.~228}{\emph{Nullfl\"ache}, \emph{Nullgebiet}}{The zero region or zero domain, the region outside the given circles. It serves as a fundamental domain for the group.}
\KSym{SC87-236}{2, p.~236}{\(X\), limit point}{An infinite reduced sequence of indices specifies nested circles. Their interiors have just one point \(X\) in common. These points form the limit set of the group.}
\KSym{SC87-242}{2, p.~242}{\(E(x,\xi)\)}{The Schottky--Klein prime function. In the product (I.) the index runs over one transformation from each pair consisting of a nonidentity transformation and its inverse.}
\Subhead{Theta functions of four variables}
\KSym{SC88a-316}{3, p.~316}{\emph{Theta-Nullwerthe}}{The zero values of the theta functions are their values with all the arguments set to zero, now called theta constants. On \Go{en-f-SC87-270}{2, p.~270} the word \emph{Nullwerthe} by itself means the zeros of \(\sqrt{J'(x)}\).}
\KSym{SC88a-340}{3, p.~340}{\(c_m\)}{The zero value of the even function \(\Theta_m\). Several letters or digits together form a single index. In the new numbering \(K=89\) denotes a half-period.}
\KSym{SC88a-342}{3, p.~342}{\(r_1,\ r_2,\ r_3,\ J\)}{The three constants of the third grade depend on a choice of period group. Their combination \(r_1^2+r_2^2+r_3^2-2(r_1r_2+r_1r_3+r_2r_3)=J\) is independent of that choice.}
\Subhead{Picard's theorem}
\KSym{SC04-1244}{5, p.~1244}{Borel's inequalities}{The estimates in \S\,1 control a holomorphic function on a smaller disk by means of its real part and data at the centre. \href{https://archive.org/details/vierteljahrsschr51natu/page/265/mode/1up}{E.~Landau, p.~265}, calls them the Hadamard--Borel inequalities.}
\KSym{SC04-1246}{5, p.~1246}{\emph{reducirter Werth}}{The reduced value of \(\log u\) is the principal value \(\xi+i\eta\) with \(-\pi<\eta\leq\pi\). For a negative real number Schottky takes \(+\pi\). The convention is repeated in \Go{en-f-SC06-32}{5a, p.~32}.}
\KSym{SC04-1249}{5, p.~1249}{\((z,a,b,c),\ \lambda,\ n\)}{The cross-ratio is \(\frac{z-a}{z-b}\frac{c-b}{c-a}\). The six orders of \(a,b,c\) give six logarithms \(\lambda\), reduced at the centre of the disk. Their absolute values there agree in pairs. Schottky takes the least of the three for \(n\). Theorem~IV also allows a smaller positive number.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood twelve that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\MisW{1}{or-f-SC77-302}{1, p.~302}{Functionen \(K(x)\) \Hl{besteht}, führt also}{Functionen \(K(x)\) \Hl{bestehen}, führt also}{the subject is the plural Beziehungen}
\Mis{2}{or-f-SC77-307}{1, p.~307}{\(\mathfrak{K}_{\Hl{a}}(x)\)}{\(\mathfrak{K}_{\Hl{\alpha}}(x)\)}{\(\alpha\) is the lowest order; \(a\) is the place of the pole}
\Mis{3}{or-f-SC77-318}{1, p.~318}{\(\displaystyle v=\xi_{3}-\frac{1}{2}\Hl{G'}(\xi_{2})\)}{\(\displaystyle v=\xi_{3}-\frac{1}{2}\Hl{G_{1}'}(\xi_{2})\)}{\(G_{1}'\) is the coefficient of \(\xi_{3}\) in the equation before}
\Mis{4}{or-f-SC77-318}{1, p.~318}{\(G'\) vom \Hl{dritten} Grade sein. Diese}{\(G'\) vom \Hl{zweiten} Grade sein. Diese}{\(\xi_{5}^{2}\) is infinite of order 10, so \(\xi_{5}G'(\xi_{2})\) of order 9 at most}
\Mis{5}{or-f-SC77-319}{1, p.~319}{\(\xi_{5}\) durch \Hl{\(\xi_{5}'=\xi_{5}-\beta_{1}\)} \(\xi_{7}\) durch}{\(\xi_{5}\) durch \Hl{\(\xi_{5}'=\xi_{5}-\beta_{1}\),} \(\xi_{7}\) durch}{two substitutions; without the comma it reads as a product}
\MisW{6}{or-f-SC77-321}{1, p.~321}{ebenso \Hl{\(p'=K_{3}(x)\), \(q'=K_{4}(x)\)} die}{ebenso \Hl{\(p'=K_{3}(x')\), \(q'=K_{4}(x')\)} die}{the variable of \(A_{1}\) is \(x'\), as on p.~\Go{en-f-SC77-322}{322}}
\MisW{7}{or-f-SC77-322}{1, p.~322}{und \Hl{\(A'\)} gemeinsame charakteristische}{und \Hl{\(A_{1}\)} gemeinsame charakteristische}{the points that follow lie in \(A\) and \(A_{1}\); \(A\) and \(A'\) always have the same equations}
\MisW{8}{or-f-SC77-323}{1, p.~323}{\Hl{V}. Ist \(\mathfrak{A}\) eine einfach zusammenhängende}{\Hl{IV}. Ist \(\mathfrak{A}\) eine einfach zusammenhängende}{\emph{Uncertain.} III. stands on p.~\Go{en-f-SC77-321}{321} and no IV. in between; the number IV. may also have been left out before an earlier paragraph}
\Mis{9}{or-f-SC77-326}{1, p.~326}{\(\displaystyle \frac{h}{g}=e^{\Hl{-i\omega'}}\)}{\(\displaystyle \frac{h}{g}=e^{\Hl{i\omega'}}\)}{\(\omega'=i(\log(g)-\log(h))\) on p.~\Go{en-f-SC77-325}{325}}
\Mis{10}{or-f-SC77-328}{1, p.~328}{Umgange um \Hl{\(L_{1}\)} ändert sie sich}{Umgange um \Hl{\(L_{1}'\)} ändert sie sich}{the circle is called \(L_{1}'\); \(L_{1}\) is the ellipse}
\Mis{11}{or-f-SC77-328}{1, p.~328}{\(=i\log(x')+i\log(r)\)}{\(=\Hl{-}i\log(x')+i\log(r)\)}{so in the formula before}
\Mis{12}{or-f-SC77-330}{1, p.~330}{\(x-a_{0}\)}{\(x-a_{0}\Hl{i}\)}{\(a_{0}\) is the distance of the line \(L_{0}\) from the real line}
\Mis{13}{or-f-SC77-330}{1, p.~330}{Function von \Hl{\(u\)}. Daraus folgt,}{Function von \Hl{\((p,q)\)}. Daraus folgt,}{\emph{Uncertain.} No \(u\) occurs in this section; from the next sentence \(p\) and \(q\) seem to be meant}
\MisW{14}{or-f-SC77-334}{1, p.~334}{haben, wenn \(\lambda=2\) ist; in allen}{haben, wenn \Hl{\(\lambda=1\) oder }\(\lambda=2\) ist; in allen}{for \(\lambda=1\) the logarithm occurs too, pp.~\Go{en-f-SC77-332}{332} and \Go{en-f-SC77-337}{337}}
\MisW{15}{or-f-SC77-343}{1, p.~343}{ein zusammenhängendes Gebiet}{ein \Hl{einfach }zusammenhängendes Gebiet}{\(\varrho=0\) is the simply connected case; § 15 goes on with the doubly connected one}
\Mis{16}{or-f-SC77-343}{1, p.~343}{\(\displaystyle \frac{dw}{d\tau}=\tau^{-2}\)}{\(\displaystyle \frac{dw}{d\tau}=\Hl{-}\tau^{-2}\)}{\(w=p=\tau^{-1}\); the sign has no consequence}
\Mis{17}{or-f-SC77-343}{1, p.~343}{\(\Hl{G_{n-1}p^{n-1}+G_{n-2}p^{n-2}}\)}{\(\Hl{G_{n-3}p^{n-3}+G_{n-4}p^{n-4}}\)}{\(G(p)\) is of degree \(n-2\), as the text says}
\Mis{18}{or-f-SC77-346}{1, p.~346}{\(\Hl{2\varrho+1}\)}{\(\Hl{2\varrho}\)}{\(A\) and \(A'\) have \(\varrho+1\) circles each, and the common one is now inside}
\Mis{19}{or-f-SC77-347}{1, p.~347}{\(\displaystyle \sqrt{-\Hl{e}}u=\frac{1}{2}\log\frac{\alpha x+\beta}{\gamma x+\delta}\)}{\(\displaystyle \sqrt{-\Hl{c}}u=\frac{1}{2}\log\frac{\alpha x+\beta}{\gamma x+\delta}\)}{\(c\) is the constant of the differential equation}
\Mis{20}{or-f-SC77-347}{1, p.~347}{\(\displaystyle \Hl{du}=\int\frac{dp}{\sqrt{R(p)}}\)}{\(\displaystyle \Hl{u}=\int\frac{dp}{\sqrt{R(p)}}\)}{the integral itself, as on p.~\Go{en-f-SC77-344}{344}}
\Mis{21}{or-f-SC77-348}{1, p.~348}{\(-\tau^{\Hl{-2}}\)}{\(-\tau^{\Hl{2}}\)}{\(p=\tau^{-2}\), \(q=2\tau^{-5}+\cdots\); only so \(\psi\) begins with \(2\tau^{-6}\)}
\Mis{22}{or-f-SC77-348}{1, p.~348}{\(\mathfrak{G}(p,q)=q^{2}-R(p)\)}{\(\mathfrak{G}(p,q)=q^{2}-R(p)\Hl{=0}\)}{the equation is meant, as in (II.) and (III.)}
\MisW{23}{or-f-SC77-350}{1, p.~350}{nur ganze Potenzen von \(\tau\) enthalten}{nur ganze \Hl{positive }Potenzen von \(\tau\) enthalten}{negative powers must be excluded (p.~\Go{en-f-SC77-341}{341}: the expression stays finite); elsewhere he writes “ganze positive Potenzen”}
\Mis{24}{or-f-SC77-351}{1, p.~351}{\(\displaystyle dw=\frac{\Hl{dp}}{\mathfrak{G}_2}\)}{\(\displaystyle dw=\frac{\Hl{pdp}}{\mathfrak{G}_2}\)}{so on p.~\Go{en-f-SC77-350}{350}}
\Mis{25}{or-f-SC87-233}{2, p.~233}{\(c\), so ist \Hl{\(K\)} unabhängig von den}{\(c\), so ist \Hl{\(\overline{K}\)} unabhängig von den}{only the \(\overline{K}\) of the new circles could contain the \(\gamma\); so in the next sentence}
\Mis{26}{or-f-SC87-235}{2, p.~235}{\(\Hl{(h-1)^{\text{ter}}}\)}{\(\Hl{(h+1)^{\text{ter}}}\)}{the enclosed circle is of the higher grade, p.~\Go{en-f-SC87-231}{231}}
\Mis{27}{or-f-SC87-235}{2, p.~235}{\(R^{2}+r^{2}-e^{2}\Hl{>}2Rr\sqrt{1+\varkappa}\)}{\(R^{2}+r^{2}-e^{2}\Hl{\geqq}2Rr\sqrt{1+\varkappa}\)}{so on p.~\Go{en-f-SC87-234}{234}; \(\varkappa\) is the minimum and is attained}
\Mis{28}{or-f-SC87-252}{2, p.~252}{\(\displaystyle = \log(x, a\Hl{,} \xi_{n}, \xi) = \log\frac{E_{n}(x)}{E_{n}(a)}\)}{\(\displaystyle = \log(x, a\Hl{;} \xi_{n}, \xi) = \log\frac{E_{n}(x)}{E_{n}(a)}\)}{the symbol is \((x,y;\xi,\eta)\) everywhere else}
\MisW{29}{or-f-SC87-255}{2, p.~255}{dem Kreise \Hl{\(K_{\alpha}\)}. Man kann deswegen}{dem Kreise \Hl{\(K_{\alpha'}\)}. Man kann deswegen}{\(f_{\alpha'}\) carries \(K_{\alpha}\) over into \(K_{\alpha'}\), as said further down on the page}
\MisW{30}{or-f-SC87-255}{2, p.~255}{Summe \(2\omega_{\alpha}+2\omega_{\alpha'}\) \Hl{auf} ein einziges}{Summe \(2\omega_{\alpha}+2\omega_{\alpha'}\) \Hl{durch} ein einziges}{\emph{Uncertain.} “auf” does not go with “ersetzen”; “auf ... zurückführen” may also have been meant}
\Mis{31}{or-f-SC87-256}{2, p.~256}{\(\displaystyle [\Hl{\frac{dJ(x)}{dt}}-\frac{J'(\xi)}{x-\xi}\)}{\(\displaystyle [\Hl{-\frac{dJ(x)}{dt}\frac{\partial\log(x, y; \xi, \eta)}{\partial\xi}}-\frac{J'(\xi)}{x-\xi}\)}{from \(f(x)\) at the head of the page; the conclusion \(J'(\xi)=0\) stays, since the factor is finite for \(x=\infty\)}
\Mis{32}{or-f-SC87-259}{2, p.~259}{\(-1 > rmn, \text{ d. h. } r+3 > \Hl{mn}\)}{\(-1 > rmn, \text{ d. h. } r+3 > \Hl{2mn}\)}{\(\frac{(r+1)(r+2)}{2}-1=\frac{r(r+3)}{2}\)}
\Mis{33}{or-f-SC87-272}{2, p.~272}{\(\displaystyle \frac{dz}{dp}+(\Hl{\frac{1}{4}}(\frac{1}{H}\frac{dH}{dp}\)}{\(\displaystyle \frac{dz}{dp}+(\Hl{\frac{3}{4}}(\frac{1}{H}\frac{dH}{dp}\)}{put \(z=\sqrt{H}\,w\), where \(w=\sqrt{p'(x)}\) satisfies \(\frac{d^2w}{dp^2}=3(R_1-R)w\) by (X.), (XII.)}
\Mis{34}{or-f-SC88a-309}{3, p.~309}{Nun ist nach (\Hl{3}.):}{Nun ist nach (\Hl{2}.):}{the addition formulas are (2.); (3.) defines the exponent}
\Mis{35}{or-f-SC88a-309}{3, p.~309}{\(F_{\alpha} = \Hl{-2}\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha}(1+2\)}{\(F_{\alpha} = \Hl{2}\overset{L}{\delta}_{\alpha}\overset{M}{\delta}_{\alpha}(1+2\)}{from the two preceding formulas; modulo 4 the sign makes no difference}
\Mis{36}{or-f-SC88a-319}{3, p.~319}{\(x = \Hl{B}\)}{\(x = \Hl{B_{3}}\)}{the third term has to vanish, as \(y=-A_3\) shows; the page has a gap}
\MisW{37}{or-f-SC88a-320}{3, p.~320}{Hier \Hl{setzen wir wieder 3 statt 5} und}{Hier \Hl{vertauschen wir wieder 3 mit 5} und}{\emph{Uncertain.} (8.) contains 3 as well as 5; only the interchange of the two gives (9.). The formulas are right, the wording is uncertain.}
\Mis{38}{or-f-SC88a-326}{3, p.~326}{\(\varepsilon|3\varepsilon)\Hl{(2\varepsilon|4\varepsilon)}(2\varepsilon|3\)}{\(\varepsilon|3\varepsilon)\Hl{(1\varepsilon|4\varepsilon)}(2\varepsilon|3\)}{so in the list of misprints on p.~\Go{en-f-SC88a-352}{352}}
\Mis{39}{or-f-SC88a-328}{3, p.~328}{\([\Hl{67}, 2, 3]=[2, 3]\)}{\([\Hl{67\varepsilon}, 2, 3]=[2, 3]\)}{so in the list of misprints on p.~\Go{en-f-SC88a-352}{352}}
\Mis{40}{or-f-SC88a-333}{3, p.~333}{\(p_{357}+(36|27)p_{356}\Hl{p_{267}}\)}{\(p_{357}+(36|27)p_{356}\Hl{p_{257}}\)}{so in the list of misprints on p.~\Go{en-f-SC88a-352}{352}}
\Mis{41}{or-f-SC88a-333}{3, p.~333}{\(67)p_{356}\Hl{p_{267}}=\pm p_{167}\)}{\(67)p_{356}\Hl{p_{257}}=\pm p_{167}\)}{so in (6.) on p.~\Go{en-f-SC88a-332}{332}; not in the list on p.~\Go{en-f-SC88a-352}{352}}
\Mis{42}{or-f-SC88a-335}{3, p.~335}{\([67\varepsilon\Hl{,} 45]^2=\Phi p_{167}p_{267}\)}{\([67\varepsilon\Hl{;} 45]^2=\Phi p_{167}p_{267}\)}{so in (3.) on p.~\Go{en-f-SC88a-334}{334} and in III.}
\Mis{43}{or-f-SC88a-336}{3, p.~336}{\(\displaystyle =\sum_{\alpha=1}^{3}\{\pm[\Hl{67}; \beta\gamma]w_{\alpha}\)}{\(\displaystyle =\sum_{\alpha=1}^{3}\{\pm[\Hl{67\varepsilon}; \beta\gamma]w_{\alpha}\)}{so before (16.) on p.~\Go{en-f-SC88a-338}{338}}
\Mis{44}{or-f-SC88a-338}{3, p.~338}{\(\displaystyle \frac{\Hl{(67\varepsilon; 23)}}{G_2G_3F_{231}F_{234}F_{235}F_{267}F_{367}}\)}{\(\displaystyle \frac{\Hl{[67\varepsilon; 23]}}{G_2G_3F_{231}F_{234}F_{235}F_{267}F_{367}}\)}{so in (15.) and in (3.) on p.~\Go{en-f-SC88a-334}{334}}
\Mis{45}{or-f-SC88a-338}{3, p.~338}{\(\displaystyle \frac{\Hl{(67\varepsilon; 45)}}{G_4G_5F_{451}F_{452}F_{453}F_{467}F_{567}}\)}{\(\displaystyle \frac{\Hl{[67\varepsilon; 45]}}{G_4G_5F_{451}F_{452}F_{453}F_{467}F_{567}}\)}{so in (3.) on p.~\Go{en-f-SC88a-334}{334}}
\MisW{46}{or-f-SC88a-352}{3, p.~352}{davon \Hl{ahhängen}, welches \emph{Göpel}sche}{davon \Hl{abhängen}, welches \emph{Göpel}sche}{}
\Mis{47}{or-f-SC88a-352}{3, p.~352}{\(\text{ auf }f_1\vartheta(w_1, w_2, w_3)\)}{\(\text{ auf }f_1\vartheta(w_1, w_2, w_3)_1\)}{from (19.); so in the next formula}
\Mis{48}{or-f-SC88b-188}{4, p.~188}{\(bc\pi=\Hl{24\pi,\quad ca\pi=43\pi}\)}{\(bc\pi=\Hl{34\pi,\quad ca\pi=24\pi}\)}{from \(a=129\), \(b=139\), \(c=149\)}
\MisW{49}{or-f-SC88b-194}{4, p.~194}{Ausnahme von \Hl{2}; das ganze Aggregat}{Ausnahme von \Hl{5}; das ganze Aggregat}{at 5 the curves \(K_{52}\), \(K_{53}\), \(K_{54}\) have only a simple point; at 2 all three terms vanish to the second order}
\MisW{50}{or-f-SC88b-196}{4, p.~196}{Ordnung \Hl{unendlich} werden; die}{Ordnung \Hl{unendlich klein} werden; die}{the functions are entire and vanish in the principal points}
\Mis{51}{or-f-SC88b-197}{4, p.~197}{\(\ldots\) \Hl{\(a_9\), \(b_9\)} dargestellt werden}{\(\ldots\) \Hl{\(a_8\), \(b_8\)} dargestellt werden}{the eight given points determine the ninth}
\Mis{52}{or-f-SC04-1251}{5, p.~1251}{\(\displaystyle \frac{z-a}{z-b}\cdot\Hl{\frac{c-a}{c-b}}|\)}{\(\displaystyle \frac{z-a}{z-b}\cdot\Hl{\frac{c-b}{c-a}}|\)}{so in Theorem III on p.~\Go{en-f-SC04-1248}{1248} and in the other formulas of this page}
\Mis{53}{or-f-SC04-1251}{5, p.~1251}{\(|v-w \leqq |v|+|w|\)}{\(|v-w\Hl{|} \leqq |v|+|w|\)}{}
\MisW{54}{or-f-SC04-1252}{5, p.~1252}{ist kleiner \Hl{els} \(2q\), da \(2\sqrt{rr'}<r+r'\)}{ist kleiner \Hl{als} \(2q\), da \(2\sqrt{rr'}<r+r'\)}{}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in these papers, and where one can read about it.\par
\Subhead{Conformal mapping, 1877}
\KSym{SC77-300}{1, p.~300}{Three versions}{\href{https://archive.org/details/gesammeltemath03kleirich/page/579/mode/1up}{F.~Klein, \emph{Gesammelte mathematische Abhandlungen}~III (1923), p.~579}, reports what Schottky told him. A Latin manuscript went to the faculty in Berlin. A German dissertation was printed there in 1875. Schottky reworked it for the journal in 1877. It is this last version that we give here.}
\KSym{SC77-301}{1, p.~301}{Values on the boundary}{Schottky requires real boundary values. A rational expression in the functions \(K\) can have a pole there. For example, take \(1/(K-K(a))\) at a boundary point \(a\) where \(K\) is finite and \(K\) is nonconstant. \href{https://www.numdam.org/item/AFST_1902_2_4__45_0.pdf}{R.~Le Vavasseur (1902), p.~64, no.~14}, expressly excludes such poles. On \Go{en-f-SC77-306}{1, p.~306} Schottky takes a polynomial.}
\KSym{SC77-304}{1, p.~304}{Periods}{A path going round just one hole has winding number zero about each of the others. Le Vavasseur, p.~61, includes zero among the integer coefficients. On p.~67, no.~18, he requires the last coefficient \(C_m\) to be nonzero to keep the pole of order \(m\). In Schottky's argument on \Go{en-f-SC77-307}{1, p.~307} the homogeneous system of \(n-1\) equations in \(n\) unknowns has a solution with the coefficients not all zero. Take the greatest index with nonzero coefficient to get the pole order.}
\KSym{SC77-315}{1, p.~315}{The gaps and the normal forms}{\href{https://archive.org/details/abelstheoremalli00bake/page/32/mode/1up}{H.~F.~Baker (1897), p.~32, note}, cites this paper for the publication of Weierstrass's gap theorem. On pp.~317--319 Schottky gives Weierstrass's normal forms. Klein, III, p.~579, note~10, also points to Schottky's account of a lecture in Weierstrass's \emph{Mathematische Werke}, III, pp.~297~ff.}
\KSym{SC77-330}{1, p.~330}{Parallel slits}{The number of free constants agrees with the number needed for the mapping. Equality of the two numbers alone does not show that the parameters take every required value. Klein, III, p.~579, note~9, comments on this argument. For the later proofs by F.~Cecioni (1908) and D.~Hilbert (1909) see \href{https://arxiv.org/pdf/1211.3680v2}{A.~Gabard, \S\,13.1, p.~101}.}
\KSym{SC77-346}{1, p.~346}{Circles}{Section~16 starts with a domain already bounded by circles. Continuing \(p\) and \(q\) across them leads to the group of transformations. The assertion on p.~330 concerns parallel slits. Klein discussed the circles in his \href{https://henripoincarepapers.univ-nantes.fr/chp/text/klein-en-1881-07-02.html}{letter to Poincar\'e of 2~July 1881}, translated by R.~Burns, slightly revised in S.~A.~Walter's edition. In a letter to Klein printed in 1882 Schottky acknowledged Riemann's work and recalled that his own dissertation had appeared a year before the publication of Riemann's fragment. See the extract in \href{https://arxiv.org/pdf/1211.3680v2}{Gabard, p.~59, quotation~6.3}.}
\Subhead{The group and its functions, 1887}
\KSym{SC87-231}{2, p.~231}{Can the sum of the radii diverge?}{Yes. Schottky cuts the zero region into triply connected domains by auxiliary circles and leaves the other cases open on p.~232. The circles of each successive generation cover the limit set by their enclosed disks (pp.~236--237). If the sum over all generations were finite, the sums of the diameters in one generation would tend to zero. The limit set would then have one-dimensional measure zero. \href{https://doi.org/10.1017/S0027763000011338}{T.~Akaza, \emph{Nagoya Math.~J.}~24 (1964), Theorem~C, p.~62}, gives a group for which this measure is positive. He compares the conditions on pp.~63--64. For the related question of convergence of Poincar\'e series see his account of P.~J.~Myrberg's example on p.~47.}
\KSym{SC87-242}{2, p.~242}{The product (I.)}{\href{https://archive.org/details/abelstheoremalli00bake/page/343/mode/1up}{H.~F.~Baker, ch.~XII, pp.~343, 360}, calls this the Schottky--Klein prime function and refers to this very page. \href{https://archive.org/details/london-mathematical-society-proceedings_1892_23/page/290/mode/1up}{W.~Burnside (1892), pp.~290--291}, relates the product to Klein's prime form. For its use in computation and the question of convergence see \href{https://www.ma.imperial.ac.uk/~dgcrowdy/_publications/PubFiles/Crowdy1.pdf}{D.~Crowdy (2010), pp.~506--507, formula~(16)}.}
\KSym{SC87-260}{2, p.~260}{A local parameter}{\href{https://zbmath.org/2696369}{A.~Hurwitz, \emph{Jahrbuch}~19, p.~424~ff.}, drops the words ``necessary and'' in line~12. Indeed, put \(p=t^2,\ q=t^2+t^3\). Then \(t=q/p-1\) away from zero and by continuation at zero. Every monomial \(p^mq^n\) has even order \(2(m+n)\), whereas \(q/p-1\) has order one. In the same review Hurwitz attributes the word \emph{Geschlecht} (genus) to Clebsch. Schottky attributes it to Riemann on p.~261.}
\Subhead{Abelian functions of four variables, 1888}
\KSym{SC88a-340}{3, p.~340}{One relation}{On p.~321 Schottky counts nine parameters for a curve against ten entries of a symmetric period matrix. Equation~(3.) gives an explicit relation among theta constants. See \href{https://zbmath.org/2694210}{A.~Krazer's review}. Schottky reduces the conditions to \(J=0\) and concludes on p.~352 that \(J\) does not vanish identically. J.~Igusa (1981) and E.~Freitag (1983) proved irreducibility. Thus in dimension four the zero locus in the space of principally polarized abelian varieties is exactly the closure of the Jacobian locus. See \href{https://library.slmath.org/books/Book28/files/debarre.pdf}{O.~Debarre (1995), \S\,1}, and \href{https://arxiv.org/pdf/1009.0369v2}{S.~Grushevsky, pp.~5, 10, Theorem~3.8}, for the form of degree~16.}
\KSym{SC88b-185}{4, p.~185}{A special case}{Paper~4 supposes that an even theta function vanishes at the origin. Schottky begins with a nonhyperelliptic curve of genus four for which the associated quadric is a cone. He credits H.~Weber for the fact that exactly one even theta constant then vanishes. See also \href{https://zbmath.org/2694211}{Krazer's review of this second paper}.}
\Subhead{Picard's theorem, 1904 and 1906}
\KSym{SC04-1244}{5, p.~1244}{How far the argument follows Borel}{The qualifying words are ``up to the end of \S\,2''. Answering Vivanti on \Go{en-f-SC06-35}{5a, p.~35} and \Go{en-f-SC06-36}{5a, p.~36}, Schottky distinguishes the case of entire transcendental functions treated by Borel from the general theorem near an essential singularity. For the latter he needs the further argument of \S\,3.}
\KSym{SC04-1256}{5, p.~1256}{Schottky's theorem}{Schottky bounds the logarithms in Theorem~IV and then sets the smaller radius equal to \(r/2\). \href{https://archive.org/details/vierteljahrsschr51natu/page/267/mode/1up}{E.~Landau, \emph{\"Uber den Picardschen Satz} (1906), pp.~265--268, Theorems XIV and XV}, draws the familiar consequence. If \(F\) is holomorphic on \(|x|<r\) and omits \(0\) and \(1\), then \(|F(x)|\) on \(|x|\leq r/2\) has a bound depending only on \(F(0)\).}
\KSym{SC04-1259}{5, p.~1259}{Following the logarithm}{Continuation round the puncture can change the logarithm by an integral multiple of \(2\pi i\). \href{https://archive.org/details/vierteljahrsschr51natu/page/291/mode/1up}{Landau, \S\,11, pp.~291--293}, instead uses \(F'/F\), which is single-valued there.}
\KSym{SC06-33}{5a, p.~33}{Which logarithm gives the least value?}{With \(a=1,\ b=0,\ c=\infty\), put \(u=z_0\). For \(u\ne0,1\), compare \(|1-u|,\ |u|,\ 1\). Whichever is least gives, in the same order, the least of the absolute values of the reduced logarithms of \(u,\ 1/(1-u),\ 1-1/u\). In particular the first is least when \(|1-u|\leq |u|\) and \(|1-u|\leq1\). The three regions meet at the roots of \(u^2-u+1=0\). See pp.~32--35.}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{H.~F.~Baker, \emph{Abel’s Theorem and the Allied Theory Including the Theory of the Theta Functions} (Cambridge: University Press, 1897).\enspace\href{https://archive.org/details/abelstheoremalli00bakeuoft}{\sffamily\footnotesize [Online]}}{\Go{g-45}{45}, \Go{g-46}{46}, \Go{g-47}{47}, \Go{g-48}{48}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-51}{51}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-61}{61}}
\GRef{2}{H.~F.~Baker, \emph{An Introduction to the Theory of Multiply Periodic Functions} (Cambridge: University Press, 1907).}{\Go{g-48}{48}}
\GRef{3}{George Chrystal, \emph{Algebra: An Elementary Text-Book}, part~II, second edition (London: Adam and Charles Black, 1900; reprint of 1906).\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-86}{86}}
\GRef{4}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations} (New York: Wiley, 1903).\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-34}{34}, \Go{g-73}{73}, \Go{g-104}{104}}
\GRef{5}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~I, \emph{Divisibility and Primality} (Washington: Carnegie Institution, 1919).\enspace\href{https://archive.org/details/historyoftheoryo01dick}{\sffamily\footnotesize [Online]}}{\Go{g-42}{42}}
\GRef{6}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-15}{15}, \Go{g-21}{21}, \Go{g-23}{23}, \Go{g-25}{25}, \Go{g-28}{28}, \Go{g-30}{30}, \Go{g-35}{35}, \Go{g-46}{46}, \Go{g-47}{47}}
\GRef{7}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, \emph{Functions of a Complex Variable}, translated by Earle Raymond Hedrick and Otto Dunkel (Boston: Ginn, 1916).}{\Go{g-17}{17}, \Go{g-96}{96}}
\GRef{8}{Alfred George Greenhill, \emph{The Applications of Elliptic Functions}. London: Macmillan, 1892.}{\Go{g-43}{43}}
\GRef{9}{Harris Hancock, \emph{Lectures on the Theory of Elliptic Functions}, vol.~I. New York: John Wiley and Sons, 1910.\enspace\href{https://archive.org/details/lecturestheorell00hancrich}{\sffamily\footnotesize [Online]}}{\Go{g-43}{43}}
\GRef{10}{G.~H.~Hardy and Marcel Riesz, \emph{The General Theory of Dirichlet's Series} (Cambridge: University Press, 1915).\enspace\href{https://archive.org/details/generaltheoryofd029816mbp}{\sffamily\footnotesize [Online]}}{\Go{g-14}{14}}
\GRef{11}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-30}{30}, \Go{g-53}{53}, \Go{g-96}{96}, \Go{g-97}{97}, \Go{g-101}{101}, \Go{g-102}{102}}
\GRef{12}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-19}{19}, \Go{g-40}{40}, \Go{g-42}{42}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-69}{69}, \Go{g-70}{70}, \Go{g-71}{71}, \Go{g-74}{74}, \Go{g-75}{75}, \Go{g-76}{76}, \Go{g-78}{78}, \Go{g-84}{84}, \Go{g-85}{85}, \Go{g-87}{87}}
\GRef{13}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-19}{19}, \Go{g-34}{34}, \Go{g-35}{35}, \Go{g-73}{73}, \Go{g-86}{86}, \Go{g-104}{104}}
\GRef{14}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-40}{40}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-69}{69}, \Go{g-74}{74}, \Go{g-75}{75}, \Go{g-76}{76}, \Go{g-78}{78}, \Go{g-80}{80}, \Go{g-83}{83}}
\GRef{15}{Theodor Reye, \emph{Lectures on the Geometry of Position}, part~I, translated by Thomas F.~Holgate (New York: Macmillan, 1898). The projective geometry of von~Staudt, taught to engineers; its words are those of the generation after Steiner.\enspace\href{https://archive.org/details/lectgeomposition00reyerich}{\sffamily\footnotesize [Online]}}{\Go{g-36}{36}}
\GRef{16}{George Salmon, \emph{A Treatise on the Higher Plane Curves}, third edition (Dublin: Hodges, Foster, and Figgis, 1879).\enspace\href{https://archive.org/details/treatisehigherpl00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-7}{7}, \Go{g-63}{63}}
\GRef{17}{George Salmon, \emph{A Treatise on the Analytic Geometry of Three Dimensions}, fourth edition (Dublin: Hodges, Figgis, 1882).\enspace\href{https://archive.org/details/treatiseanalytic00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-6}{6}, \Go{g-7}{7}, \Go{g-12}{12}, \Go{g-64}{64}, \Go{g-65}{65}}
\GRef{18}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-70}{70}, \Go{g-71}{71}, \Go{g-84}{84}, \Go{g-87}{87}}
\GRef{19}{Oswald Veblen and John Wesley Young, \emph{Projective Geometry}, volume~I (Boston: Ginn, 1910).\enspace\href{https://archive.org/details/projectivegeomet01vebluoft}{\sffamily\footnotesize [Online]}}{\Go{g-6}{6}, \Go{g-12}{12}, \Go{g-64}{64}, \Go{g-65}{65}}
\GRef{20}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-15}{15}, \Go{g-17}{17}, \Go{g-20}{20}, \Go{g-22}{22}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-36}{36}, \Go{g-45}{45}, \Go{g-53}{53}, \Go{g-97}{97}, \Go{g-101}{101}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent These five papers of Friedrich Schottky appeared between 1877 and 1904. His remark of 1906 follows paper~5 as no.~5a. The first two papers pass from conformal mapping to functions unchanged by a group of linear transformations. The two papers of 1888 ask what distinguishes the theta functions of a curve of genus four. The last one proves Picard's theorem by inequalities. The edition from which this copy is made also has the three communications on symmetral functions that Schottky wrote with Heinrich Jung (1909, 1909 and 1912), as nos.~6 to~8. They are left out here. Jung died in 1953, and in Spain, where the term for authors who died before 7~December 1987 is 80 years, they may be protected until the end of 2033.\par
\Subhead{The author}
\noindent Friedrich Hermann Schottky was born in Breslau on 24~July 1851. He took his doctorate in Berlin in 1875 and held chairs in Z\"urich from 1882, Marburg from 1892 and Berlin from 1902. He died in Berlin on 12~August 1935. See the \href{https://mathshistory.st-andrews.ac.uk/Biographies/Schottky/}{life} by J.~J.~O'Connor and E.~F.~Robertson.\par
\Subhead{Earlier translations}
\noindent \href{https://www.numdam.org/item/AFST_1902_2_4__45_0.pdf}{R.~Le Vavasseur, \emph{Sur la repr\'esentation conforme de deux aires planes \`a connexion multiple, d'apr\`es M.~Schottky}, \emph{Annales de Toulouse} (2)~4 (1902), 45--100}, gives a French exposition of parts of paper~1. It follows the opening through the annulus and the confocal ellipses in \S\,8 (pp.~300--328), with changes of order and wording. Le Vavasseur omits the normal forms in ranks two and three and stops before the parallel slits, the differential equations and the groups of circles. \href{https://archive.org/details/abelstheoremalli00bake/page/343/mode/1up}{H.~F.~Baker, \emph{Abel's Theorem and the Allied Theory} (Cambridge, 1897), ch.~XII}, gives an English account of the groups and products of paper~2. We compared selected passages of the new English with these accounts afterwards. We found no complete English translation of these texts. We searched on 29~December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, Scribd and zbMATH, and on the web by the titles in both languages.\par
\Subhead{Reading the text}
\noindent The papers are numbered in the order of their dates. The \Go{list-1}{contents} give the page of each one in both languages. The words at the head of a page open the same paper in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words.\par
\noindent Schottky's references to numbered formulas, sections and theorems are links, also those from one paper to another. Each was read with the place it leads to. References in words, such as “in the previous section”, and references to other works have no link.\par
\Subhead{The original text}
\noindent The first four texts follow the \emph{Journal f\"ur die reine und angewandte Mathematik}, vol.~83, pp.~300--351, vol.~101, pp.~227--272, vol.~102, pp.~304--352, and vol.~103, pp.~185--203. The three corrections printed at the end of paper~3 belong to the original. Paper~5 and the remark follow the Berlin Academy's \emph{Sitzungsberichte}, 1904, pp.~1244--1262, and 1906, pp.~32--36.\par
\noindent The text is an AI transcription of 190 printed pages. Two AI models read each page independently of each other. On 179 pages the two readings were the same, apart from different ways of writing the same print; the 37 differences on the other 11 were decided on the photographs. At the end four runs of Claude Opus 5.6 at effort high read 48~pages of this volume and of three others, drawn at random, sign by sign against the photographs; a program had put 96~errors into them. They found all of them. What they noted besides concerns only the form of a dash, a comma and the indentation of some paragraphs. \par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 50 in all, and besides them 4 uncertain places.
\par
\noindent \emph{What was not checked.} Letters that look alike, such as \(a\) and \(\alpha\), can be mistaken for each other by both readers at once, and no special comparison of them was made. The misprints in the list are those that came to light; nobody went through all proofs.\par
\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear Schottky. It had the glossary and the sentences in which the author explains his own words. The formulas were not given to the model to write: a program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, 21 words had been changed on purpose so that the sense was wrong; they found all of them. Titles of works stay in their own language. The \Go{glossary}{glossary} names works in English that use the terms.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 29 and 31~December 2026. Claude Opus 5.6 at effort low, in seven runs, made the first reading, Claude Sonnet 5.6 at effort low, in seven runs, the second. Claude Opus 5.6 at effort medium decided the differences, in one run. OpenAI GPT-6.2 Sol at reasoning effort max in Codex translated the German into English, and OpenAI GPT-6.3 Astra in Codex at reasoning effort max checked and assembled the translation. Claude Opus 5.6 at effort medium, in seven runs, read the English beside the original; besides the words changed on purpose these readers had 15 suggestions, of which ten were taken in. Claude Opus 5.6 at effort high tested the notes on misprints in five runs. OpenAI GPT-6.3 Astra in Codex at reasoning effort ultra compared the English with earlier accounts and drafted the introduction, the guide to the notation and the notes. Claude Opus 5.6 at effort max read the remark of 1906, which came to the volume later, beside the original and worked through its proof. Claude Opus 5.6 at effort max wrote the programs, compiled the glossary, looked through the results of the others and set the reader.\par\smallskip
\noindent The journal copies are from the \href{https://gdz.sub.uni-goettingen.de}{G\"ottingen Digitization Centre} (PPN243919689, vols.~83 and 101--103), except for the Internet Archive copies used for \href{https://archive.org/details/sim_journal-fuer-die-reine-und-angewandte-mathematik_1877_83}{vol.~83, pp.~322--327}, and \href{https://archive.org/details/sim_journal-fuer-die-reine-und-angewandte-mathematik_1888_102}{vol.~102, p.~352}. The Internet Archive also supplied the Academy volumes of \href{https://archive.org/details/sitzungsberichte1904deut}{1904} and \href{https://archive.org/details/sitzungsberichte1906deut}{1906}. The text was newly transcribed and typeset from them. No photographs are reproduced here. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/schottky-papers}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}